\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{graphicx}
\usepackage{longtable,array}
\usepackage[hidelinks,hypertexnames=false,hyperfootnotes=false,pdftitle={A General Theory of Optimal Multi-Item Auctions: Virtual Values and Dominant Strategies for Any Number of Additive or Unit-Demand Bidders with General Value Densities},pdfauthor={Tohid Atashbar}]{hyperref}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newtheorem{ftheorem}{Theorem}  
\newtheorem{flemma}[ftheorem]{Lemma}
\newtheorem{fcorollary}[ftheorem]{Corollary}

\newtheorem{gtheorem}{Theorem}  
\newtheorem{glemma}[gtheorem]{Lemma}
\newtheorem{gproposition}[gtheorem]{Proposition}
\newtheorem{gcorollary}[gtheorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\prog}[1]{\expandafter\nolinkurl\expandafter{\detokenize{#1}}}  

\makeatletter   
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\esssup}{\operatorname*{ess\,sup}}
\newcommand{\es}{\operatorname*{ess\,sup}}  
\newcommand{\ei}{\operatorname*{ess\,inf}}

\newcommand{\dd}{\,{\rm d}}

\newcommand{\A}{\mathcal A}
\newcommand{\D}{\mathcal D}
\newcommand{\rev}{\mathcal R}
\newcommand{\opt}{R^*}
\newcommand{\detv}{R^{\rm det}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\ip}[2]{\left\langle #1,#2\right\rangle}
\allowdisplaybreaks[2]
\title{\vspace{-3em}A General Theory of Optimal Multi-Item Auctions\\[0.6ex] \large Virtual Values and Dominant Strategies for Any Number of Additive\\ or Unit-Demand Bidders with General Value Densities}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the
author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version 1.5, 23 December 2026\\[1.2ex] {\normalsize This is ongoing work. For the most recent version, check \url{https://github.com/tatashbar/general-theory-optimal-multi-item-auctions}.}}

\begin{document}
\maketitle

\begin{abstract}
\noindent We construct a revenue-maximizing auction among dominant-strategy incentive compatible and ex post individually rational auctions for any finite numbers of additive bidders and goods. Each value may have a different continuous positive density on its own compact interval. The construction also works for a joint density positive almost everywhere on a box. A weighted path and cycle calculation adjusts virtual values for incentive constraints. A finite stage gives a truthful auction and a certified revenue interval, accounting for errors in the input law. The rule is the limit of these stages and is implicit in general. The exact allocation is recovered in mean square and completed at every report. The continuous dual attains its minimum. We also solve the unit-demand problem with nonnegative values by replacing itemwise optimization with matching. For one good the scores can be chosen to be Myerson's ironed virtual values under independence. For one buyer we derive menu tests and explicit score certificates, including a menu with a strictly fractional allocation. The earlier numerical bounds and reserve results for two bidders and two goods concern independent unit uniforms. For that example we derive further conditions that a deterministic auction would have to satisfy in order to be optimal among all truthful auctions, without assuming that the two bidders are treated alike. Whether lotteries are necessary in that continuous example remains open. For one buyer and one good there is a smooth positive computable density for which no optimal auction, lotteries included, has an allocation that one program computes at all rational reports. An exact zero test, which no program can perform, would give the rule at every report, and for two bidders and two uniform goods it is explicit when one bidder reports both values at most 1/3. The paper has not yet been peer reviewed.
\end{abstract}


\section{Introduction}\label{sec:intro}
The same item can be scarce when one bidder reports a high value and remain
unsold when another reports that value. Which comparison should the seller
make? A score must account for the payments lost when a buyer can imitate
other reports. With heterogeneous values, a deviation ending at a common
type and passing through a rare type can have a large effect on the latter's
score. The probability ratio in Section~\ref{sec:weighted} measures that
effect. The allocation rule compares the
corrected scores across bidders and respects capacity at each joint report.
The general existence result requires a density positive almost everywhere
on a compact box. It makes no claim for arbitrary atoms or unbounded
supports. Sections~\ref{sec:gexcl}, \ref{sec:garrays}, \ref{sec:gentilt}
and~\ref{sec:gdiam} use independent additive bidders with continuous
positive densities.

\paragraph{Main finding.}
Theorem~\ref{thm:box} gives the general construction.
Theorem~\ref{thm:boxdual} supplies the corresponding optimality conditions
without a grid. The rule is implicit in general. For general laws there is a reason: with one buyer,
one good and a suitable smooth density, no program evaluates any optimal auction at all
rational reports (Theorem~\ref{thm:exact}). We give a stopping
criterion for revenue, a description of forced sales and ties in the
limit, and exact solutions in benchmark economies. A single multiplier per
item clears fractional demand at positive penalty in the additive model.
A bidder who can take just one item also faces a row constraint.
The proof in that case uses an implementable lottery over matchings.
Section~\ref{sec:detopt} returns to two bidders and two uniform goods. It
collects in Theorem~\ref{thm:detopt} what a deterministic auction would have
to satisfy in order to be optimal against lotteries. The proofs are in
Appendix~\ref{app:detopt}. The question itself stays open.
Section~\ref{sec:exactrule} asks whether one program can compute an optimal
auction at every report. Theorem~\ref{thm:exact} answers no for one constructed law
with one buyer and one good, and says what exact zero tests, special reports or special
laws make possible. The proofs are in Appendix~\ref{app:exact}.

\paragraph{How to read the two settings.}
We retain the numbering of the published uniform results. New results
start with Theorem~11, Proposition~11, Lemma~15 and Corollary~11 and
appear next to the arguments they extend. The unqualified notation in
the earlier results refers to the independent unit-uniform model, or
to the discrete law explicitly specified there. The table in
Section~\ref{sec:ledger} records the distributional scope of every earlier
numbered statement. In particular, the revenue interval
$0.87697798291547<R^*_{2,2}<0.87791789145341$, the constant $2/3$ in the
two-item reserve and the accompanying computational exclusions are
specific to the uniform setting.

\subsection{The problem and the allocation rule}\label{sec:model}

\paragraph{Unit-uniform baseline.}
Let $n,m\ge1$, $D=[0,1]^m$, $\Omega=D^n$, $d=nm$ and let $\mu$ be
Lebesgue probability on $\Omega$. Write $(t,z)$ for an own report and
all rival reports, restoring the joint order whenever allocations are
compared. For one item let
$\mathcal S=\{q\in\R_+^n:\sum_i q_i\le1\}$ and put $\A=\mathcal S^m$.
The unsold fraction belongs to the seller. Utilities are
$u_i(t,z)=t\cdot x_i(t,z)-p_i(t,z)$. We require $x(v)\in\A$ and
\begin{equation}\label{eq:support}
 u_i(t,z)\ge0,\qquad
 u_i(t,z)\ge u_i(r,z)+(t-r)\cdot x_i(r,z)
 \quad(t,r\in D,\ z\in D^{n-1}).
\end{equation}
All types are independent uniform draws. Dominance averages the seller's
randomization only. We maximize $\rev=\E\sum_i p_i$ over measurable rules.
For $0\le\tau\le1$ write
\[
 F_\tau=\rev-\tfrac{\tau}{2}\norm{x}_2^2,\quad
 V_\tau=\sup F_\tau,\quad V_0=\opt_{n,m},\qquad
 \norm{x}_2^2=\int\sum_{i,j}x_{ij}^2\,d\mu\le m.
\]
Regularization is a selection device. It is removed in the final rule.

For scores $s$ define
$H_\tau(s)=\max_{q\in\A}\{s\cdot q-\tau |q|^2/2\}$.
At $\tau>0$ the unique maximizer $P_\tau(s)$ has entries
\begin{equation}\label{eq:water}
 q_{ij}=\frac{(s_{ij}-\pi_j)_+}{\tau},\qquad
 \pi_j=\min\{a\ge0:\textstyle\sum_i(s_{ij}-a)_+\le\tau\}.
\end{equation}
Indeed the displayed rule has feasible columns and the inner product
$(s-\tau q)\cdot(y-q)$ is nonpositive for every feasible $y$.
At zero the maximum is the sum of the largest nonnegative scores by item.
A tie with the seller permits withholding.

\paragraph{Different supports and distributions.}
For the general model write $y\in[0,1]^d$ for the normalized profile.
In physical units the entries are
\[
 v_{ij}=a_{ij}+w_{ij}y_{ij},\qquad w_{ij}>0,\qquad
 K\ge \max(1,\max_{ij}\{|a_{ij}|,|a_{ij}+w_{ij}|\}).
\]
All intervals are compact. We use (\ref{eq:support}) on these physical
boxes. Each coordinate may have its own independent positive continuous
density. More generally we allow any integrable joint density $g$ on
the normalized cube with $g>0$ almost everywhere and integral one.
This latter assumption allows dependence even across bidders. Write
$\mu$ for its physical law and use this law for norms and objectives.
Additive values may be signed. Participation is imposed at every profile,
and payments can be realized to satisfy it for each truthful lottery outcome.
For the unit-demand extension, values are nonnegative and a nonempty
bundle is worth the maximum of its component values. The empty allocation
is worth zero. Withholding is always feasible.

Let $\mathcal P=\A$ for additive bidders. For unit demand intersect
$\A$ with $\{\sum_j x_{ij}\le1\ \forall i\}$. In the general results
$H_\tau,P_\tau$ refer to this polytope. The canonical utility vanishes
at the lower corner of each own box, conditional on rivals.
The following theorem treats the input distribution as a mathematical
object. The data needed for a finite numerical guarantee are specified
in Section~\ref{sec:transferbox}.

\setcounter{theorem}{10}\begin{theorem}[Heterogeneous values and general joint densities]\label{thm:box}
For every finite $n,m$ and every law just specified, in either allocation
model, the following rule attains maximum revenue among all measurable,
ex post individually rational, dominant-strategy truthful mechanisms.
\begin{enumerate}
\item At stage $k$ take $\tau=2^{-k}$, $\delta=2^{-2k}$.
Fix a common rational $K$ strictly above the required minimum, and use
only proxy boxes whose endpoints lie in $[-K,K]$ (possible for every
stage because the proxies converge).
Choose a positive rational histogram and rational box as in
Section~\ref{sec:transferbox} with input allowance $\Xi\le2^{-2k}$
and parameters converging to the original box.
Choose a compatible grid and smoothing width with $E_g\le2^{-2k}$.
\item Use the probability-weighted score iteration in Section~\ref{sec:weighted}.
Let $D$ be its upper objective. Let the lift be the all-report auction
of Lemma~\ref{lem:boxtransfer} for the repaired grid pair, moved to the
original box by the reverse map of Section~\ref{sec:transferbox}
($x=x'w'/((1+\rho)w)$, $u=u'/(1+\rho)$). It is dominant-strategy truthful
and ex post individually rational on the original box, and with $\rev$
evaluated under $\mu$ the lift and the optimal revenue satisfy
\[
 D-\delta-E_g-\Xi\ \le\ \rev(\text{lift})\
 \le\ R^*_{n,m}(\mu)\ \le\ D+\Xi+\tau m/2 ,
\]
where $R^*_{n,m}(\mu)$ is the optimum for the law $\mu$ on the original
physical box.
\item In normalized coordinates take the limits of normalized Lebesgue
averages over joint dyadic cells of the repaired allocation and utility
arrays. Apply the
completion of Lemma~\ref{lem:boxrestore} and charge the dot product
of reported values with allocation less the completed utility in
expectation. Use the outcome payments of that lemma.
\end{enumerate}
The result is a Borel auction at every profile. The score responses,
repaired step allocations and truthful lifts converge in $L^2(\mu)$
to the unique optimal allocation of least $L^2(\mu)$ norm. The values $D$ converge
to optimal revenue. No symmetry or restriction on the menu is assumed.
\end{theorem}

The next theorem retains the sharper constants of the original
unit-uniform calculation. In Sections~\ref{sec:incentives}--\ref{sec:accuracy}
each generalization is identified separately. Probability normalization
is always on reports, never on the differences of physical values that
determine incentives.
\setcounter{theorem}{0}
\begin{theorem}[Construction and global optimality]\label{thm:main}
For every finite $(n,m)$, apply the score iteration of Section~\ref{sec:alg} with grid step $h$,
regularization $\tau$ and tolerance $\delta$, and the transfer of Section~\ref{sec:transfer} with width $L$,
at stages $k=1,2,\ldots$ with
\[
 h=2^{-4k},\quad L=2^{-2k},\quad \tau=2^{-k},\quad \delta=2^{-2k}.
\]
It returns rational scores $S_k$, an upper value $D_k$, and truthful
grid rules $(Y_k,U_k)$. Write $X_k=P_\tau(S_k)$ as a step function.
Then $X_k$ and $Y_k$ converge in $L^2$ to the unique revenue-maximizing
allocation of least $L^2$ norm, $x^\dagger$, up to null sets. Box averages of $U_k$
converge to those of its normalized utility. Section~\ref{sec:recover} converts these
averages, together with those of $Y_k$, into allocations and payments at every report. This Borel
auction is feasible, DSIC, and individually rational even for each
realization at truth. Its revenue is
\begin{align}
 \opt_{n,m}&=\lim_k D_k,\label{eq:value}\\
 D_k-\delta-E(h,L)&\le \opt_{n,m}\le D_k+\tau m/2,\nonumber\\
 E(h,L)&=m(1+2d)L+mh+3nm^2h/L.\nonumber
\end{align}
No choice of symmetric rules, deterministic menus or separable prices is
required. Section~\ref{sec:dual} gives an equivalent attained score system in the
continuum. For fixed $\tau>0$ its solution in allocation space is unique.
\end{theorem}

The finite algorithm updates scores by following utility gains on walks
and cycles. Each step uses maximization over one item's simplex, finite
graph calculations and arithmetic. A score by itself can induce a
nontruthful allocation. The proof gives a correction for this defect,
a certificate for the error of the uncorrected scores, and truthful
finite mechanisms on the continuous domain.

\subsection{Scope of the claims}\label{sec:scope}

The next paragraph describes the uniform construction. For other laws, finite certification uses the input enclosures of Section~\ref{sec:transferbox}.
The rule is exact in the sense of specified limits of rational operations
and countable tests. There is a finite stopping rule for revenue and for
the regularized allocation in mean square. Under uniqueness of the optimum within the symmetric
class, Proposition~\ref{prop:symdiam} gives a terminating mean-square search for the unregularized
rule; we do not establish this hypothesis in general. No finite
stopping rule for an arbitrary report in the unregularized auction exists for general laws, by
Theorem~\ref{thm:exact}. For the unit-uniform law we claim none, and whether one exists is open. The
main results are analytic. The numerical interval and the finite-grid
examples use the accompanying certificates. Appendix~\ref{app:reserve} derives necessary conditions that
a deterministic optimum for two bidders and two goods would have to satisfy
(Theorems~\ref{thm:reserve} to~\ref{thm:common}); its numerical steps use certificates of their own.
Appendix~\ref{app:detopt} continues this analysis without assuming that the bidders are treated alike. It uses
certificates of its own and does not decide whether such an optimum exists. The paper has not yet been
peer reviewed.

\subsection{Relation to the literature}\label{sec:lit}
Myerson (1981) reduces a one-dimensional problem to ironed
virtual surplus. Rochet (1987) identifies implementability by
cyclical monotonicity. Rochet and Chon\'e (1998) describe how
convexity constrains multidimensional screening and creates bunching.
Here a cycle is conditional on a whole rival vector. The additional
cycle budget in Section~\ref{sec:alg} pays for an explicit correction of violated
cycles. The update is related to the conditional-gradient method of
Frank and Wolfe (1956). The use of virtual welfare also has a
finite Bayesian antecedent in Cai, Daskalakis and Weinberg (2012, 2013).
Cai, Devanur and Weinberg (2016) obtain virtual values from flows on
the graph of incentive constraints. They work with finite type spaces,
Bayesian incentive compatibility and interim participation, and use
the flows mainly for approximation. Carroll (2017) and Haghpanah and
Hartline (2021) use related generalized virtual values for a single
buyer. The walk and cycle scores here play the same role under
dominant-strategy incentive compatibility and ex post participation,
where every comparison is conditional on the whole rival profile. We
pass from grids to continuous compact supports, obtain the exact
optimum as a limit with a certified revenue interval at each stage,
and show that the continuous dual attains its minimum
(Theorems~\ref{thm:dual} and~\ref{thm:boxdual}).

For a monopolist, Daskalakis, Deckelbaum and Tzamos (2017)
derive a transport dual with convex order, and Kleiner and Manelli
(2019) give strong duality. Giannakopoulos and Koutsoupias
(2018) use geometric dual fields and prove optimality of the
straight-jacket menu through six goods. Yiheng Fang (2026) reports
an extension through 82. The separate claim of Thelen (2026) is not
used. Hart and Nisan (2026) study existence for multiple goods.
Basford and Condorelli \cite{BC} prove that the straight-jacket
auction is optimal, also against lotteries, for every finite number of
goods, with uniqueness almost everywhere and first-order robustness to
the density. Section~\ref{sj:one} rederives their result in the score
language of this paper and uses their geometric Theorem~6 for more
than 82 goods. Through 82 the required geometric input is verified
separately by integer inequalities. The general existence,
approximation and dual results are independent of that example.

Kolesnikov et al.\ (2022) develop
Beckmann transport for Bayesian incentive compatibility. Yin
(2026) reports an optimal Bayesian auction and a strict cost of
dominant strategies for $n,m\ge2$ in the uniform model. Bayesian
purification results such as Chen et al.\ (2019) concern interim
outcomes. In this paper the shared rival vector and all unilateral
comparisons survive the limit. This is why simple averaging cannot
establish deterministic attainment.

Jiang, Parkes and Wang (2026) construct DSIC upper certificates
by lifting discrete dual flows. Liu, Liu and Wang (2026) treat
iid finite distributions, including explicit deterministic optimality
for two support values. Okada and Mikami (2026) derive an explicit
two-by-two optimum for uniforms with a sufficiently high lower endpoint.
Their unconstrained theorem does not specialize to a zero lower
endpoint; their result for every nonnegative lower endpoint assumes that both items are always allocated. Jiarui Fang (2026), Butler (2026), and our earlier texts
(Atashbar, 2026a, 2026b) provide the directly comparable computational
benchmarks. We use the smoothing and exceptional-report ideas and the
stream array of our earlier text (Atashbar, 2026a), with the changes
specified below.
The general Hessian identity, the score iteration with its gap
bound, and the array proof are presented with proofs rather than
priority claims.

\subsection{Reading guide}\label{sec:guide}

For general laws the weighted calculation is in Section~\ref{sec:weighted},
the certified transfer is in Section~\ref{sec:transferbox} and the
convergence proof is in Section~\ref{sec:boxrecover}. The equivalent
unpenalized finite test is Corollary~\ref{cor:finitebox}.
Sections~\ref{sec:ironing} and~\ref{sec:ddt} derive the classical
reductions. Sections~\ref{sec:gkexp}, \ref{sj:one} and~\ref{sj:high}
work out explicit one-buyer menus.

\noindent\textit{Guide to the original results.}

Section~\ref{sec:model} and Sections~\ref{sec:incentives} to~\ref{sec:recover} give the construction
and its proof (Theorem~\ref{thm:main}, Lemmas~\ref{lem:restore} to~\ref{lem:loss} and
Proposition~\ref{prop:allface}). Section~\ref{sec:dual} gives the continuous virtual-value system
(Theorem~\ref{thm:dual}). Sections~\ref{sec:excl} and~\ref{sec:random} address exclusion, recursion,
lotteries and deterministic revenue (Propositions~\ref{prop:excl}, \ref{prop:jointlaw}, \ref{prop:selectdet}
and~\ref{prop:noquant}, Theorems~\ref{thm:recursive}, \ref{thm:gap} and~\ref{thm:tilt}, and
Corollaries~\ref{cor:jointcouple} to~\ref{cor:intensity}). Section~\ref{sec:accuracy} gives guarantees
for recovering allocations and payments (Theorem~\ref{thm:diameter}, Proposition~\ref{prop:symdiam} and
Corollary~\ref{cor:orbitgap}), and Section~\ref{sec:bench} gives benchmarks.
Appendices~\ref{app:lower} to~\ref{app:lottery} give the numerical proofs
(Propositions~\ref{prop:parity} and~\ref{prop:threebythree} to~\ref{prop:eight} in
Appendix~\ref{app:lottery}). Appendix~\ref{app:source} records the
relation to the source work and the verification scope. Appendix~\ref{app:reserve} gives the reserve
and the bundle-price floor that a deterministic optimum for two bidders and two goods would have to obey
(Theorems~\ref{thm:reserve} to~\ref{thm:common}). Section~\ref{sec:detopt} states what
is known about a deterministic optimum for two bidders and two uniform goods (Theorem~\ref{thm:detopt}), and
Appendix~\ref{app:detopt} proves it in 138 statements numbered F.1 to F.138. Section~\ref{sec:exactrule} says what can be computed about an optimal auction at a given report (Theorem~\ref{thm:exact}), and
Appendix~\ref{app:exact} proves it in 19 statements numbered G.1 to G.19. Section~\ref{sec:how} says how this work
was carried out and gives the status of every numbered statement.

\section{Incentives, normalization and compactness}\label{sec:incentives}
\paragraph{Payments and lotteries.}
By \eqref{eq:support}, each conditional utility is a supremum of its
supporting affine functions, convex, nondecreasing and 1-Lipschitz per
coordinate. Subtract $u_i(0,z)$ from the entire utility slice and add
it to the payments. This weakly increases revenue and gives
$0\le u_i(t,z)\le t\cdot x_i(t,z)$ by evaluating the support at zero.
For completed Lebesgue measurability, recover the origin trace almost
everywhere by shrinking own-cube means of truncated utilities followed
by removal of truncation. Continuity identifies the trace, so its
actual values are measurable in the completion. The old positive
payment parts were bounded. An infinite negative expected revenue cannot
help.

For each item use disjoint intervals of lengths $x_{ij}$ in bidder
order with an independent uniform draw, assigning the remainder to the
seller. At report $t$ let $w=t\cdot x_i$. If $w>0$, charge $p_i/w$ times
the reported value of the realized bundle. At $w=0$ charge zero.
Expected payments agree at every report, so every deviation payoff is
preserved. The truthful realized charge lies between zero and realized
value. More generally, before normalization one can preserve any expected
charge $p_i\le w$ by charging realized reported value minus the constant
$w-p_i$, allowing subsidies. Realized IR implies expected IR by averaging.
Universal truthfulness after disclosing a random seed is a different
constraint.

\setcounter{lemma}{0}\begin{lemma}[Relaxing and restoring comparisons]\label{lem:restore}
Treat bounded $x,u$ as equivalence classes in $L^2$. Impose capacity
and $0\le u_i\le t\cdot x_i$ almost everywhere and the second inequality
of \eqref{eq:support} almost everywhere in $(t,r,z)$. This is a weakly
compact convex set. Every member has a Borel version obeying all
constraints everywhere. If its allocations are integral almost everywhere,
a version can be chosen integral everywhere.
\end{lemma}
\begin{proof}
All the indicated inequalities are bounded linear pullbacks into $L^2$
followed by closed convex order constraints. The set is bounded, hence
weakly compact. Here and below all a.e.\ statements use product Lebesgue
measure. For each bidder, take dyadic averages $X_i^a,U_i^a$ of all the
fields on the joint cells of side $s=2^{-a}$. Use right-closed intervals
with zero included in the first one. Average the comparison over two
own boxes independently and the \emph{same} rival box with a common
rival draw in both terms. At every triple one has
\[
 U_i^a(t,z)\ge U_i^a(r,z)+(t-r)\cdot X_i^a(r,z)-2ms,\qquad
 0\le U_i^a(t,z)\le t\cdot X_i^a(t,z)+ms.
\]
Thus the modulus of continuity in own type is bounded by the $\ell^1$
distance plus $2ms$. Joint dyadic differentiation and Fubini give
convergence on a dense full-measure set of $t$ for almost every $z$.
Finite nets and the modulus give uniform convergence in $t$ on these
slices. Call a rival vector good for bidder $i$ precisely when the
utility sequence is uniformly Cauchy. This is Borel by comparison of
finite step functions. Use its uniform limit on good slices.

At each joint profile take a joint cluster point of the $X^a$.
Recursively bisect the allocation cube and retain the lexicographically
first closed child containing infinitely many terms, within the previous
child. The diameters tend to zero, and every test is countable and Borel.
The selected point satisfies capacity. For each good rival vector take
limits in the displayed inequalities along the selected subsequence
with the base report fixed and \emph{every} test type. For a bad rival
vector set the corresponding bidder's utility and allocation to zero
on its entire slice. This preserves the comparisons and only frees
capacity. At convergence points the selections agree almost everywhere
with the original fields.

For the integral refinement, start with these everywhere valid menus.
Write $f_{i,z}$ for their continuous own utilities. They are Borel maps
of $z$ into a compact metric family in uniform norm, as is seen by
testing at rational points and using equicontinuity. Retain as good
only those rivals at which the mean of
$\norm{f_{i,z'}-f_{i,z}}_\infty$ over shrinking dyadic rival cells tends
to zero. This holds almost everywhere by differentiation of distances
to a countable dense set and the triangle inequality. At any profile
choose a sequence of nearby profiles with integral joint allocations
and with all retained menus converging uniformly to the required menus.
Such profiles exist in the joint cells by the union bound and Markov's
inequality applied to the rival averages. A subsequence has one fixed
joint integral allocation. Its retained components support the limiting
menus by continuity and \eqref{eq:support}. Set the other components to
zero. Thus the first feasible integral vector passing the support tests
at all rational own types for retained bidders, with zero on discarded
slices, exists and is Borel. Almost everywhere it agrees with the
original allocations by differentiability of convex functions in their
interiors. The utility identity supplies payments.
\end{proof}

It follows that every $V_\tau$ is attained, by weak upper
semicontinuity. At positive $\tau$ strict concavity in $x$ gives a unique
allocation $x_\tau$. An allocation determines its normalized utility up
to null sets. Indeed the gradients agree almost everywhere on almost
every slice, the difference is constant there by absolute continuity on
coordinate lines and Fubini, and continuity and normalization fix the
constant. At zero choose the least-norm allocation on the optimal face.
It exists by weak compactness and is unique by strict convexity.
Relabeling bidders or goods preserves this selection, so it is symmetric
almost everywhere. Relabeling and averaging the final all-report rule
makes it symmetric everywhere if desired. This argument says nothing
about symmetry of all optimizers.

\subsection{General boxes and unit demand}\label{sec:restorebox}
\setcounter{lemma}{14}\begin{lemma}[Normalization, completion and matching]\label{lem:boxrestore}
In the model of Theorem~\ref{thm:box}, the relaxed feasible set with
\[
 0\le u_i(v)\le(v_i-a_i)\cdot x_i(v),\qquad x(v)\in\mathcal P
\]
and the support comparisons almost everywhere is a convex, weakly
compact subset of $L^2(\mu)$; ``almost everywhere'' refers to Lebesgue
measure, which has the same null sets as $\mu$ since $g>0$ almost
everywhere. Every member has a Borel implementation at every report.
Integral allocations can be kept integral. Every expected payment can
be implemented with truthful participation in each outcome.
\end{lemma}
\begin{proof}
For unit demand, replace every assigned nonempty set by its reported
favorite in that set, using fixed priority. Truthful value is unchanged
and deviation value can only fall. Keep payments. This reduction also
preserves realized IR at truth. Outcomes now have linear expected value
and their feasible marginals are precisely $\mathcal P$. To see the
converse, if a matrix has fractional entries, their bipartite graph
either contains a cycle or has a path joining leaves in a tree component.
Perturb alternately in opposite directions along that cycle or path.
Leaf capacities are slack since a leaf has one fractional entry and no
unit entry. The two feasible directions contradict extremality.
Thus every vertex is integral. A Borel decomposition follows by
enumerating affinely independent vertex lists and taking the first
containing the matrix in its convex hull, with its unique barycentric
weights. In the additive case the itemwise lottery suffices.

Allocation slopes are nonnegative. Subtracting the own lower-corner
utility raises revenue weakly and support there gives the displayed
bounds. At every normalized profile
$a_i\cdot x_i\le p_i\le v_i\cdot x_i$, so the absolute value of total
payment is at most $mK$ by column capacity. Charge the realized
reported value minus $u_i$ on that outcome. This preserves the expected
charge at every report, including deviations, and gives realized IR.
For nonnegative values one may instead use the proportional rule
of Section~\ref{sec:incentives} to avoid subsidies.

Use normalized Lebesgue measure for the linear pullbacks of
Lemma~\ref{lem:restore}. The incentive coefficient for a deviation
from $y'$ to $y$ is $w_i\odot(y-y')$ (entrywise product).
All modulus errors are multiplied by at most $W=\max w_{ij}$.
Zeroing a bidder preserves both sets of capacity constraints.
In the integral refinement use the finite set of feasible integral
matrices. All the remaining arguments of that lemma apply, since
normalized Lebesgue and the given law have identical null sets.
Equivalently the resulting bounded convex set in $L^2(\mu)$ is
norm closed by subsequence convergence almost everywhere, also for
the comparisons by Fubini, hence weakly compact there. Normalized
utilities are identified by gradients and the lower corner. The
attainment, strict concavity and least-norm conclusions follow as
before. Only permutations preserving the primitives are guaranteed
to preserve the selection.
\end{proof}

\section{Computing the virtual scores}\label{sec:alg}
Take $h=1/b$ with integer $b$, let $T=\{h,2h,\ldots,1\}^m$,
$N=b^m$, $P=N^n$, and use the uniform grid on $T^n$. Inner products
and squares of grid arrays include the weight $1/P$. Write $V$ for
the array of reported values. Use rational $0<\tau\le1$.
For any bidder and fixed rivals put an edge from report $r$ to true
type $t$. Its weight at allocation $X$ is
\[
 w(r,t)=(t-r)\cdot X_i(r,z).
\]
Let $U_X(t,z)$ be the largest weight of a walk of at most $N-1$
edges ending at $t$ with arbitrary starting point. Length zero is
allowed. Let $\eta(X)$ be the largest positive mean weight of a cycle
over all the graphs, or zero if none. It suffices to use lengths at
most $N$ because a repeated vertex splits a closed walk. Both calculations
are finite by dynamic programming, extending walks by one edge at a time.
If $\eta=0$, deleting repeated-vertex loops proves that $U_X$ gives the
least nonnegative implementing utility. Conversely \eqref{eq:support}
summed around cycles requires $\eta=0$. In this case $U_X$ vanishes at
the least grid point $h\one$: a walk from $r$ to $h\one$, closed by the edge
$h\one\to r$, is a cycle and has weight at most $0$, while that edge has weight
$(r-h\one)\cdot X_i(h\one,z)\ge0$. Prices are nonnegative by support at $h\one$.

\paragraph{How a walk changes scores.}
Start from $V$. For a unit of edge flow $r\to t$ add $r-t$ to bidder
$i$'s vector at $(r,z)$. The total correction for a walk is the sum
over its edges, counting multiplicities. Define
\[
 B=4nm/h^2.
\]
A permitted score array uses one walk ending at every bidder and
profile, of length at most $N-1$ each, and optionally a cycle of
length $\ell\le N$ carrying $PB/\ell$ units per traversal. Allow all
convex mixtures of these arrays. Length-zero walks give $V$.
Every permitted $S$ satisfies
\begin{equation}\label{eq:weak}
 D_\tau(S)=P^{-1}\sum_v H_\tau(S(v))
 \ \ge\ \ip{S}{Y}-\tfrac{\tau}2\norm{Y}_2^2\ \ge\ F_{\tau,h}(Y,U)
\end{equation}
for any feasible grid mechanism. Here $F_{\tau,h}$ uses grid averages.
Indeed each walk weight is bounded above by its endpoint utility,
and cycles have nonpositive weight. This is the economic purpose of
the corrections. They subtract rents implied by sequences of deviations.

\paragraph{Iteration.}
Start at $S=V$. In every round do the following.
\begin{enumerate}
\item Compute $X=P_\tau(S)$ by \eqref{eq:water}. Compute $Z$ by using
a maximizing walk to every endpoint at $X$, plus a cycle of largest
positive mean if one exists. Fix any consistent ordering of tied
choices. Then $Z$ minimizes $\ip{Z}{X}$ over permitted scores.
\item Compute $g=\ip{S-Z}{X}\ge0$. If $g\le\delta$, return $S$,
$D_\tau(S)$, $X$ and the repaired grid mechanism in
Lemma~\ref{lem:repair}.
\item Otherwise let $\gamma$ be the largest number in
$\{1,1/2,1/4,\ldots\}$ satisfying
$\gamma\norm{Z-S}_2^2\le\tau g$. Replace $S$ by $(1-\gamma)S+\gamma Z$.
\end{enumerate}

\setcounter{lemma}{1}\begin{lemma}[A truthful repair with no extra loss in the gap]\label{lem:repair}
Write $\eta=\eta(X)$, $\beta=2n\eta/(h^2+2n\eta)$ and
\[
 Y=(1-\beta)X+\beta V/n,\qquad U=U_Y .
\]
Then $(Y,U)$ is feasible and
\[
 D_\tau(S)-g\le F_{\tau,h}(Y,U)\le D_\tau(S),\qquad
 \tfrac{\tau}{2}\norm{Y-X}_2^2\le g .
\]
\end{lemma}
\begin{proof}
For $V/n$ the weight of a cycle is
$-\sum|t-r|^2/(2n)$ by telescoping. On any nontrivial simple cycle
its mean is at most $-h^2/(2n)$. This cancels the largest possible
positive mean in the mixture. Self loops have weight zero.
The allocation is feasible and the walk utilities implement it.

For arbitrary $Q\in\A$ profilewise define
\[
 T_\tau(Q)=\ip{V}{Q}-P^{-1}\sum_{i,v}U_{Q,i}(v)
                         -\tfrac{\tau}{2}\norm{Q}_2^2.
\]
This is concave, since each walk maximum is convex.
By construction $D_\tau(S)-g=T_\tau(X)-B\eta$. Also
$T_\tau(X)\le m$, and $T_\tau(V/n)\ge-\tau m/2$ by implementation
and nonnegative prices. Hence
\[
 F_{\tau,h}(Y,U)=T_\tau(Y)\ge T_\tau(X)-\tfrac32m\beta
 \ge T_\tau(X)-B\eta .
\]
The pointwise maximizing inequality in \eqref{eq:weak} has slack at least
$\tau\norm{Y-X}_2^2/2$ by expanding the square and using
\eqref{eq:water}. This proves both conclusions.
\end{proof}

\setcounter{lemma}{2}\begin{lemma}[Finite stopping]\label{lem:stop}
Let $C=4nm[1+P(N+B)]^2/\tau$. There are at most
$1+\lceil4mC/\delta^2\rceil$ rounds before return.
\end{lemma}
\begin{proof}
Each coordinate of a permitted score has magnitude at most
$1+P(N+B)$, counting all walks of a single bidder and the extra cycle.
Thus $\norm{Z-S}_2^2/\tau\le C$, and $g\le C$ by Cauchy--Schwarz.
Projection onto a closed convex set is nonexpansive, as follows
by adding its two variational inequalities. Consequently $D_\tau$ has
gradient $X$ of Lipschitz constant $1/\tau$ in the weighted inner
product. The derivative follows directly by bounding increments using
the old and new maximizers. Integrating along the update segment bounds
the next value by $D_\tau(S)-\gamma g+\gamma^2\norm{S-Z}_2^2/(2\tau)$.
Since $\gamma\ge g/(2C)$ the decrease is at least $g^2/(4C)$.
The starting value is at most $m$ and all values are nonnegative.
\end{proof}

This is a conditional-gradient method with an explicit graph calculation
in place of a linear optimization subproblem. The cost bound is
deliberately conservative. In particular it is not a polynomial-time
claim in the numbers of goods and bidders.

\subsection{Probability weights, arbitrary intervals and matching}\label{sec:weighted}
Work first on the exact physical box. Use the original normalized
right endpoints with spacing $h=1/b$, mapped into physical values.
Let $\pi_v>0$ be arbitrary joint grid probabilities. Use these weights
in the inner product and in $D_\tau=\sum_v\pi_v H_\tau(S(v))$.
The graph still has $N=b^m$ own vertices, and every edge uses
\emph{physical} differences. Fix
\[
 r_*=\begin{cases}n&\text{additive},\\\max(n,m)&\text{unit demand},\end{cases}
 \quad w_*=\min w_{ij},\quad
 \kappa=h^2w_* /(2r_*),\qquad B_w=(2mK+m)/\kappa .
\]
For each bidder and endpoint $v$ send mass $\pi_v$ along its chosen
walk. The optional cycle of length $\ell$ carries $B_w/\ell$ on
each traversal. An edge from physical report $s$ to $t$ of mass
$\lambda$ contributes
\[
              \frac{\lambda}{\pi_{(s,z)}}(s-t)
\]
at the base $(s,z)$ for that bidder. With these changes the steps
in Section~\ref{sec:alg} are unchanged. Walk contributions telescope
in utility with exactly their endpoint weights. For unit demand
the response maximizes a strictly concave quadratic over $\mathcal P$.
The multiplier equations give
\[
 X_{ij}=(S_{ij}-\theta_j^{\,c}-\theta_i^{\,r})_+/\tau
\]
with nonnegative column and row multipliers vanishing on slack
constraints. These conditions are sufficient by the projection
inequality and necessary by the normal cone of a polytope.
One can enumerate the positive coordinates and active constraints
and solve the resulting linear equalities and inequalities, including
ties. For additive values omit the row multipliers.

\setcounter{lemma}{15}\begin{lemma}[Weighted cycle repair]\label{lem:boxrepair}
For $X=P_\tau(S)$, put $Y=(1-\beta)X+\beta y/r_*$ on the normalized
grid, where $\beta=\eta/(\kappa+\eta)$ and $y/r_*$ means the allocation
$y_{ij}/r_*$ to bidder $i$ of good $j$ at grid profile $y$. With the
longest-walk utility $U_Y$ the conclusions of Lemma~\ref{lem:repair}
hold: $D_\tau(S)-g\le F_{\tau,h}(Y,U_Y)\le D_\tau(S)$ and
$(\tau/2)\|Y-X\|^2\le g$, in the $\pi$-weighted inner product.
\end{lemma}
\begin{proof}
The reference allocation $y/r_*$ is feasible. Its total weight
on a cycle is minus the sum of the squared normalized increments
weighted by $w_{ij}/(2r_*)$. Every nontrivial simple cycle therefore
has mean at most $-\kappa$. This proves the repair. The least grid
utility vanishes at the lower grid vertex by the closing-edge proof.
Support at the lower grid vertex $h\one$ then gives
$U_Y(t)\le(v(t)-v(h\one))\cdot Y(t)\le(v(t)-a)\cdot Y(t)$, and $U_Y\ge0$
by the length-zero walk. So the repaired pair meets the hypothesis of
Lemma~\ref{lem:boxtransfer}.
Even for cyclic $X$ the walk rent is nonnegative, so $T_\tau(X)\le mK$.
The implementing reference has $T_\tau\ge-mK-m/2$.
The identity $D_\tau-g=T_\tau(X)-B_w\eta$ follows by multiplying
each edge by its base probability. Here $g$ in the gap identity
denotes the scalar iteration gap, distinct from the joint density.
Concavity and $(2mK+m)\beta\le B_w\eta$ prove the first comparison.
The projection slack at $Y$ proves the second.
\end{proof}

\setcounter{lemma}{16}\begin{lemma}[Weighted stopping bound]\label{lem:boxstop}
Let $p=\min_v\pi_v$, $J_s=K+W(N+B_w)/p$ and $C_s=4dJ_s^2/\tau$.
The weighted iteration stops in at most
$1+\lceil4mK C_s/\delta^2\rceil$ rounds.
\end{lemma}
\begin{proof}
At base $(s,z)$ the walks leaving $s$ carry total mass at most
$(N-1)\sum_t\pi_{(t,z)}\le N$, and the cycle at most $B_w$.
Dividing by $\pi_{(s,z)}\ge p$ and using physical increments at most
$W$ gives $|S|\le J_s$. The squared step diameter divided by $\tau$ is at
most $C_s$, and $g\le 2\sqrt{dm}J_s\le C_s$. Nonexpansiveness
and the dyadic step give a decrease of at least $g^2/(4C_s)$ as
in Lemma~\ref{lem:stop}. The range from the initial value to the
lower bound zero is at most $mK$.
\end{proof}

\section{Bounds on the continuous auction}\label{sec:transfer}
We give the two transfers in full. They generalize the offset
and smoothing arguments of our earlier text (Atashbar, 2026a). The quadratic term
will also control the allocation error.

\paragraph{Upper comparison.}
Take any normalized continuous-domain auction, and offset each
grid coordinate down by an independent uniform draw on $[0,h]$.
Use the same offset vector for every report in the entire grid. Read
the original $x,u$ there. Deviations have unchanged differences of
types, capacity is simultaneous, and payments increase by the offset
dotted with allocations. The squared norm averages to the original
one. Thus $D_\tau(S)\ge V_\tau$. With the strong slack in
\eqref{eq:weak}, applied to $x_\tau$ before averaging the offsets,
\begin{equation}\label{eq:Ltwo}
 \tfrac{\tau}2\norm{X-x_\tau}_2^2\le D_\tau(S)-V_\tau ,
\end{equation}
where $X$ is extended by rounding each coordinate up, with zero sent
to $h$. This comparison retains the variance within cells.

\paragraph{Lower comparison.}
For any truthful grid mechanism $(Y,U)$ with $U\ge0$ and nonnegative prices,
for instance the repaired mechanism of Lemma~\ref{lem:repair}, let $Q$ be this
rounding map. Put $p_i(r,w)=r\cdot Y_i(r,w)-U_i(r,w)$ and form
\[
 M_i(y,w)=\max\{0,\max_{r\in T}(y\cdot Y_i(r,w)-p_i(r,w))\}.
\]
It agrees with the utilities at the grid points. For $0<L<1$ let
$a=1-L$, let $S'$ be uniform on $[0,L]^d$, let $Z=av+S'$ and $q=QZ$.
Use
\[
 f_i(v)=a^{-1}\E[M_i(Z_i,q_{-i})-M_i(S'_i,q_{-i})],\quad
 b_i(v)=\nabla_i f_i(v),\quad c=1+n(m-1)h/L .
\]
The gradient exists everywhere, even using extensions across own
boundary faces, by integrating the bounded slopes of a finite maximum
off its tie hyperplanes. The rival coordinates enter only the conditioning.
Write $\bar Y_i=\E Y_i(q)$. For each entry we have
\begin{equation}\label{eq:slope}
 -mh/L\le b_{ij}-\bar Y_{ij}\le(m-1)h/L.
\end{equation}
Indeed fix rival grid points and the other own coordinates. Integrate
the derivative in coordinate $j$ along an interval of length $L$.
Rounding the other own coordinates up changes each endpoint value
by a number in $[0,(m-1)h]$. On the rounded line the chosen grid
slope at $Q(t)$ lies between the derivatives at $t$ and $t+h$
almost everywhere, by convexity. Integrating this last difference
costs at most $h$, since slopes lie in $[0,1]$. This proves
\eqref{eq:slope} after division and averaging.

Use allocation $b_i/c$, utility $f_i/c$ and the payment identity.
Capacity follows from \eqref{eq:slope} at the common rounded profile.
Convexity and normalization give all comparisons. For rational
parameters and reports, intersecting boxes with the affine menu
regions gives rational polytope integrals.

\setcounter{lemma}{3}\begin{lemma}[Transfer error]\label{lem:loss}
The resulting auction has $F_\tau\ge F_{\tau,h}(Y,U)-E(h,L)$.
\end{lemma}
\begin{proof}
Write $R'$ for the lifted revenue, $R$ for the grid revenue.
Since $a f_i\le\E U_i(q)$ and $q_i-av_i\le L+h$ entrywise,
\[
 acR'\ge R-mdL-m(L+h)-nm^2 h/L.
\]
Here the total charge is in $[0,m]$ and, conditional on $S'$, $Z$
is uniform on a translated cube of volume $a^d$, at total variation
distance $1-a^d\le dL$ from uniform. The term $m(L+h)$ uses joint
capacity and the last term uses \eqref{eq:slope}. As $R'\le m$ and
$ac-1\le n(m-1)h/L$, the revenue loss is at most
$m(d+1)L+mh+2nm^2h/L$. For the norm, each unscaled slope and its
comparison lie in $[0,1]$. Thus
\[
 \norm{b/c}_2^2\le \norm{\bar Y}_2^2+2nm^2h/L
 \le \norm{Y}_2^2+mdL+2nm^2h/L .
\]
The last step uses Jensen and the same total variation comparison.
Since $\tau\le1$ the stated bound follows.
\end{proof}

\subsection{A certificate with errors in the law and the endpoints}\label{sec:transferbox}
Put primes on proxy parameters, let $\xi$ bound all endpoint
discrepancies, and put
$\rho=\max_{ij}\max(w_{ij}/w'_{ij},w'_{ij}/w_{ij})-1$.
Use nonnegative lower endpoints also in unit-demand proxies.
Take $K$ large enough for both boxes. Use a strictly positive rational
histogram $\bar g$ with rational masses on cells of side $1/J$,
$J$ dyadic, and let $\epsilon$ bound $\tfrac12\int |g-\bar g|$.
Our allowance is
\[
       \Xi=m\xi+(4mK+2m)\rho+(2mK+m)\epsilon .
\]
At the same normalized reports move a normalized auction to the proxy by
\[
   x'_{ij}=x_{ij}\frac{w_{ij}}{(1+\rho)w'_{ij}},
   \qquad u'_i=u_i/(1+\rho).
\]
All support comparisons scale exactly. Capacities hold by downward
closure. The reverse map interchanges primed and unprimed data.
The sum of allocation changes is at most $2m\rho$ since each multiplier
lies in $[(1+\rho)^{-2},1]$. Utilities sum to at most $2mK$.
Total payments change by at most $m\xi+4mK\rho$ ($w_{ij}\le2K$ on both boxes).
For any fixed feasible center $\chi(y)$ the half squared distance
changes by at most $2m\rho$, by the coordinate derivatives. Its range
is in $[0,m]$. Integrating bounded functions against the change of law
costs at most oscillation times total variation. Either transport
loses at most $\Xi$ in objective for any $\tau\in[0,1]$, including zero.

Exact cell averages converge in $L^1$ by continuous approximation and
contractivity. Rounding the masses with sufficiently large common
denominator preserves positivity and adds arbitrarily little total
variation. For independent continuous normalized densities $g_l$ with
$\omega_l(s)=\sup_{|x-y|\le s}|g_l(x)-g_l(y)|$, the averaging error
in total variation is at most $\frac12\sum_l\omega_l(1/J)$ by
telescoping the product. Add half the sum of absolute cell mass errors.
These estimates specify sufficient data for computation, as do certified
$L^1$ approximations and endpoint enclosures directly. For an abstract law
choose first admissible data in a fixed enumeration, using the true
integrals and also requiring $\xi,\rho\le2^{-2k}$. Computability of
arbitrary real primitives is not presumed.

Use proxy parameters below, omitting primes. Take $b$ a multiple of
$J$ and $\pi$ equal to the histogram probabilities of the fine cells.
Put $0<L<1$, $\alpha=1-L$ and
\[
 T=\min(1,dJL),\qquad e=m(W/w_*)h/L,\qquad c=1+r_*e,
\]
\[
 E_g=(2mK+m)T+m[(2K+W)L+Wh]+[d(K+1)+mKr_*]e.
\]
For each proxy these errors tend to zero as $L\to0$, $h/L\to0$.
One may first choose rational $L$ and then take $b$ sufficiently large.

\setcounter{lemma}{17}\begin{lemma}[Two weighted comparisons]\label{lem:boxtransfer}
For each Borel normalized proxy auction $(x,u)$ feasible at every report
(Lemma~\ref{lem:boxrestore}), with $F_\tau$ evaluated under the histogram
law $\bar g$ on the proxy box, and each permitted weighted grid score $S$
built with $\pi$ equal to the fine-cell histogram masses,
\[
  D_\tau(S)\ \ge\ F_\tau(x,u)+\tfrac{\tau}2
           \|P_\tau(S)-x\|^2_{L^2(\bar g)}
\]
using the step response and omitting the squared term when $\tau=0$. A normalized truthful grid pair $(Y,U)$
with $0\le U_i\le(v_i-a_i)\cdot Y_i$ has an all-report proxy lift
of objective at least $F_{\tau,h}(Y,U)-E_g$.
\end{lemma}
\begin{proof}
Subtract one common normalized offset vector, uniform on $[0,h]^d$,
from every grid profile. Physical differences are preserved and changing
the charge to reflect the unshifted report adds a nonnegative amount.
The averaged sampled law is precisely the histogram. Now integrate
the weighted form of \eqref{eq:weak}, retaining the squared distance.

Write $v(y)=a+w\odot y$, take independent uniform shifts $S'$ on $[0,L]^d$
independent of $y$, and set $Z=\alpha y+S'$, $q=QZ$ in normalized coordinates.
For fixed rounded rivals let $M_i(t,q_{-i})$ be the maximum of zero
and all grid menu utilities evaluated at $v_i(t)$ with the grid charges.
It vanishes at $t=0$ and agrees with $U_i$ on the grid. Set
\[
 f_i(y)=\alpha^{-1}\E_{S'}[M_i(Z_i,q_{-i})-M_i(S'_i,q_{-i})],
 \qquad b_{ij}(y)=w_{ij}^{-1}\partial_{y_{ij}}f_i(y).
\]
The own derivatives exist even at a boundary by extending the finite
maxima. Ties of distinct affine functions are null under the own shifts.
The proof of \eqref{eq:slope} changes the other-coordinate endpoint
values by at most $(m-1)Wh$, and the integral of the rounded-slope
error by at most $w_{ij}h$. Thus
$|b_{ij}-\E_{S'}Y_{ij}(q)|\le e$. Both required capacities hold for
$b/c$, since a constrained row or column has at most $r_*$ entries.
The utility $f_i/c$ is convex, increasing and zero at the lower corner,
with physical gradient $b_i/c$. This proves all incentives.

Condition on a coarse cell and on the shift. The contracted interval
in each coordinate overlaps the original interval in length at least
$1/J-L$. Indeed each endpoint moves by at most $L$, and when both
move inward their displacements sum to $L/J$. The new density on
the contracted box is higher. The common mass is at least
$(1-JL)_+^d$, giving total variation at most $T$ after mixing and
rounding. Write $R'$ for lifted revenue, $R$ for grid revenue.
Use $\alpha f_i\le\E_{S'} U_i(q)$ by monotonicity,
$|v_j(q)-\alpha v_j(y)|\le KL+W(L+h)$ in each coordinate, and
$\sum Y_{ij}\le m$. It follows that
\[
 \alpha cR'\ge R-2mKT-m[KL+W(L+h)]-dKe .
\]
Now $|1-\alpha c|\le L+r_*e$, $|R'|\le mK$. Jensen's inequality
and the entrywise bound give
$\E|b/c|^2\le\E_{\pi}|Y|^2+mT+2de$ since $0\le b_{ij}\le1$.
Combining proves the claim, with room in the coefficient of $T$.
\end{proof}

\section{Recovering the exact rule at every report}\label{sec:recover}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
The upper comparison of Section~\ref{sec:transfer} and
Lemmas~\ref{lem:repair} and~\ref{lem:loss} give
$0\le D_\tau(S)-V_\tau\le\delta+E(h,L)$.
As $V_\tau\le V_0\le V_\tau+\tau m/2$, this proves the value bounds.
For fixed $\tau$ we can compute $x_\tau$ to any $L^2$ tolerance from
\eqref{eq:Ltwo}. At the stated stages $(\delta+E)/\tau\to0$,
so both $X_k$ and $Y_k$ approach $x_{\tau}$ in norm.

Comparison with $x^\dagger$ gives
$\norm{x_\tau}_2\le\norm{x^\dagger}_2$ and
$\rev(x_\tau)\to V_0$ with normalized utilities understood.
Every weak cluster point of the pairs is feasible and optimal by
Lemma~\ref{lem:restore}. Weak lower semicontinuity of the norm forces
the allocation of each limit to equal $x^\dagger$. The norms then
converge, hence convergence is strong. In particular no subsequence
choice is needed.

For the step extensions of $(Y_k,U_k)$ the inequalities in
Lemma~\ref{lem:restore} hold before taking limits with errors $2mh$ and
$mh$ due to rounding. Every weak limit therefore lies in its feasible
set. Boundedness gives weak subsequences, and normalized utility
uniqueness identifies their common limit. For every dyadic joint box
$Q'$ the quantities
\[
  \lim_k |Q'|^{-1}\int_{Q'}(Y_k,U_k)\,d\mu
\]
therefore exist. These are limits of specified finite rational averages.
Use them as $(X^a,U^a)$ in the good-slice and joint bisection instructions
in Lemma~\ref{lem:restore}. Charge $t\cdot x_i-u_i$ and realize the lottery
as in Section~\ref{sec:incentives}. This determines an auction at every profile and proves
global optimality, including against asymmetric and randomized rules.
\end{proof}

A finite stage also supplies a truthful continuous auction by Section~\ref{sec:transfer},
with revenue at least $D_k-\delta-E(h,L)$. Its allocation converges
strongly to $x^\dagger$ by the strong concavity inequality
$V_\tau-F_\tau(x,u)\ge\tau\norm{x-x_\tau}_2^2/2$ on feasible pairs,
obtained by mixing with an optimizer and taking the one-sided derivative.
No finite precision assertion about an individual tie follows from this norm.

\subsection{Recovering the entire optimal face}\label{sec:face}
The construction also permits a specified preference among optimal
allocations. This addresses the possibility of economically different
optimizers and provides a way to investigate asymmetric optima.

\setcounter{proposition}{0}\begin{proposition}[All optimal allocations by changing the center]\label{prop:allface}
Let $\zeta$ be any rational, feasible allocation field constant on the cells
of a fixed dyadic partition. It need not satisfy incentives. In the
algorithm of Section~\ref{sec:alg} replace the response by $P_\tau(S+\tau \zeta)$
and evaluate the objective with penalty $\tau|q-\zeta|^2/2$. Keep the
edge corrections and the gap unchanged. On the stages of
Theorem~\ref{thm:main} fine enough to resolve $\zeta$, the repaired allocations
converge strongly to the nearest revenue maximizer to $\zeta$. The
closure of these outputs as $\zeta$ ranges over the specified countable
class is the entire optimal allocation set in $L^2$.
\end{proposition}
\begin{proof}
The new pointwise maximization is completion of the square.
The projection is still $1/\tau$-Lipschitz in scores, so the same
descent proof works. The dual objective can now be as low as $-m$
(by testing zero), which at most doubles the iteration bound.
In the repair proof $T_\tau(X)\le m$ still holds, while the reference
value is at least $-m$ since any two vectors of $\A$ have squared
distance at most $2m$. The budget $B$ covers $2m\beta$.

Let $x_\zeta$ denote the metric projection of $\zeta$ on the weakly compact
convex optimal allocation set. Offsetting this optimum to each fine
grid preserves the centered penalty on average because the center is
constant on grid cells up to null boundaries. Thus the returned
$Y_k$ has grid revenue $R_k$ satisfying
\[
 V_0-\tfrac{\tau}2\norm{x_\zeta-\zeta}_2^2-\delta
 \le R_k-\tfrac{\tau}2\norm{Y_k-\zeta}_2^2,\qquad
 R_k\le V_0+E(h,L),
\]
where the second inequality uses only the unpenalized transfer.
Hence $R_k\to V_0$ and
$\limsup\norm{Y_k-\zeta}_2^2\le\norm{x_\zeta-\zeta}_2^2$.
Every weak cluster point of the grid pairs is feasible by the rounded
support inequalities of Section~\ref{sec:recover}, and replacing grid values by actual
values changes revenue by at most $mh$. Thus every such limit is
optimal and projects to $x_\zeta$ in its allocation component. Norm
convergence follows as in Theorem~\ref{thm:main}. Dyadic averaging and
rational approximation in the simplex approximate any optimal field
$x$ by centers $\zeta$. Since $\norm{x_\zeta-x}_2\le2\norm{\zeta-x}_2$,
this proves density.
\end{proof}

In particular, a common exclusion field can be constructed from
these outputs. Mix their normalized all-report versions with weights
$2^{-j}$, $j=1,2,\ldots$, and average over permutations. At almost
every rival vector the set of own types at which the mixture's normalized
utility vanishes is contained in the zero
set of each other optimizer, allowing the exceptional set to depend
on that optimizer. Indeed every summand is nonnegative, and convergence
of allocations along a dense sequence implies convergence of normalized
utilities in integrated uniform distance in own type. To see this,
extract from any subsequence a further one with slice-wise $L^2$
convergence of allocations almost everywhere in rivals. On each such
slice compactness in uniform norm and passage of the support relations
identify every utility limit by its gradient and origin value.
Bounded convergence gives the assertion and a further subsequence
converges uniformly on almost every slice. The mixture is itself
optimal, so its zero-utility region is the largest region, up to null rival sets, on
which every optimizer gives zero utility.
This supplies explicit inputs for the mixture argument of
Theorem 253 of Atashbar (2026a).

\subsection{Recovery with a changing input law}\label{sec:boxrecover}
\begin{proof}[Proof of Theorem~\ref{thm:box}]
Write $D=D_\tau(S)$ at stopping. Applying Lemma~\ref{lem:boxtransfer}
to the transported original optimizer $x_\tau^\to$, then using
Lemma~\ref{lem:boxrepair}, lifting and transporting back, gives
\[
 V_\tau-\Xi+\tfrac{\tau}2\|X-x_\tau^\to\|^2_{L^2(\bar g)}
 \le D\le F_\tau(\text{lift})+\delta+E_g+\Xi .
\]
Since $V_\tau\le V_0\le V_\tau+\tau m/2$, this proves the interval.
The grid projection comparison gives
$\|X-Y\|_{L^2(\bar g)}^2\le2\delta/\tau$.
Replacing the histogram by the true law changes a squared allocation
distance by at most $2m\epsilon$. The transport multiplier tends
uniformly to one. Strong concavity bounds the squared distance of the
lifted allocation from $x_\tau$ by $2(\delta+E_g+2\Xi)/\tau$, by
directional differentiation at the optimizer. All three allocations
are within $o(1)$ of $x_{\tau_k}$ in norm; $x_{\tau_k}$ converges to
$x_0$ below. Every weak cluster point of the
normalized optimizers as $\tau\downarrow0$ is optimal, and
$\|x_\tau\|\le\|x_0\|$ for the least-norm optimizer $x_0$ by comparison
of objectives. Weak lower semicontinuity gives convergence of norms
and strong convergence.

For utility step functions use weak compactness in normalized Lebesgue
$L^2$. Bounded allocations converge strongly there too by equivalence
of the two finite measures. Evaluating the grid supports with the true
physical coordinates introduces errors at most $2m(Wh+\xi)$ in the
differences (take $W$ to bound both boxes), also for comparison with
the lower corner. The linear pullbacks are continuous in Lebesgue
spaces, so weak limits satisfy the exact comparisons. True normalized
utility is unique for the limiting allocation. This gives convergence
of all normalized Lebesgue averages over dyadic cells, followed by differentiation and the all-report
completion in Lemma~\ref{lem:boxrestore}.
\end{proof}

\setcounter{proposition}{10}\begin{proposition}[The weighted optimal face]\label{prop:boxface}
Proposition~\ref{prop:allface} holds in normalized coordinates with
metric $L^2(g)$ and centers in $\mathcal P$. Resolve the center's cells
and allow $1+\lceil4(mK+m)C_s/\delta^2\rceil$ iterations.
\end{proposition}
\begin{proof}
For center $\chi$ the response is $P_\tau(S+\tau\chi)$.
The score diameter is unchanged, the objective lies above $-m$
and initially at most $mK$. The reference objective is at least
$-mK-m$, so $B_w$ covers repair. Offset the transported nearest
optimizer $x_\chi$ as in Lemma~\ref{lem:boxtransfer}. Use only
the unpenalized lower comparison on $Y$. Its grid revenue satisfies
\[
 V_0-\tfrac\tau2\|x_\chi-\chi\|_g^2-\Xi-\delta
 \le R_h-\tfrac\tau2\|Y-\chi\|_{\bar g}^2,\qquad
 R_h\le V_0+E_g+\Xi .
\]
Weak limits in Lebesgue spaces pass the support test just proved.
They are also weak limits in the weighted space since fields are
uniformly bounded and integrable test densities can be truncated.
Replacing grid prices by true prices costs at most $m(Wh+\xi)$ and
changing law costs at most $2mK\epsilon$. Thus every limit is optimal.
Since $(E_g+2\Xi+\delta)/\tau\to0$, the comparison gives projection
and norm convergence. Rational centers are dense by dyadic averaging
and rational approximation in the polytope.
\end{proof}

\setcounter{corollary}{10}\begin{corollary}[A finite certificate without a penalty]\label{cor:finitebox}
For rational proxy data, let $D_0$ be the minimum of $\sum\pi H_0(S)$
over the convex hull of all weighted walk and optional cycle scores.
One finite linear program gives a truthful lift with
\[
    D_0-E_g-\Xi\le\rev(\text{lift})\le V_0\le D_0+\Xi .
\]
With certified input enclosures from Section~\ref{sec:transferbox}
one can attain any positive revenue tolerance in finitely many steps.
\end{corollary}
\begin{proof}
All walk choices have bounded length. Finite minimax over the score
list and the vertices of the product of the grid polytopes gives
\[
 D_0=\max_X\min_S\ip{S}{X}_\pi
    =\max_X\{T_0(X)-B_w\eta(X)\}.
\]
Here $T_0$ uses the bounded maximum walk rent even for cyclic $X$.
A positive $\eta$ gives strict improvement by repair, since
$2mK\beta<B_w\eta$. Thus a maximizing strategy gives a truthful grid
matrix by taking its mean and computing longest-walk rents.
Apply Lemma~\ref{lem:boxtransfer} at zero and both transports.
Minimax is a rational matrix-game linear program. Lift evaluations for
rational proxy reports use polytope integrals. With real endpoints the
fixed changes of coordinates and charges use the true endpoints.
Choose $E_g+2\Xi$ below the tolerance. The result bounds revenue
without promising a small program or a pointwise allocation error.
\end{proof}

\subsection{Can the exact rule be computed at every report?}\label{sec:exactrule}
Theorems~\ref{thm:main} and~\ref{thm:box} define an exact rule at every report by limits and countably many tests. The finite stages come with an error
bound for revenue, but with none for the allocation at a given report. Can a better method supply one? For general laws the answer is no,
already with one buyer and one good.

The reason is a choice among optimal prices. Suppose that many posted prices earn the maximal revenue. Every optimal auction is then a lottery over such
prices. A program for its sale probabilities at all rational reports would also find one of these prices. One can construct a smooth density whose optimal prices form a
set without any computable number.

A number is called computable if a program returns a rational approximation within $2^{-k}$ for every given $k$. The \emph{effective data} for a law consist of
the endpoints of the intervals as computable numbers and a program that returns, for each $k$, a rational polynomial within $2^{-k}$ of the normalized density in $L^1$.
From such data Corollary~\ref{cor:finitebox} computes the optimal revenue to any precision. The question here is about the auction itself.

\setcounter{theorem}{15}\begin{theorem}[What can be computed about an optimal auction]\label{thm:exact}
Optimal means revenue maximizing among all measurable, dominant-strategy truthful, ex post individually rational auctions, lotteries included.
\begin{enumerate}
\item \emph{An obstruction for one buyer and one good.} There is a fixed strictly positive $C^\infty$ density on $[0,1]$, computable together with all its derivatives,
with the following property. For no optimal auction does one program compute the allocation probability at all rational reports, and for none does one program compute the
expected payment at all rational reports. The optimal revenue is $1/8$. Moreover, no algorithm that asks finitely many exact questions about the law, of the kinds listed in Theorem~\ref{G:queries}, can guarantee an error below $1/2$ in
the optimal allocation probability at the report $1/2$ for all strictly positive polynomial densities with a unique optimal price.
\item \emph{A conditional exact rule, not an algorithm.} Take a law of Theorem~\ref{thm:box} with effective data, and additive bidders or unit-demand bidders with nonnegative values. Suppose that one may
test whether a nonnegative real number, given by approximations, is exactly zero. Then seven nested layers of this test determine, at every report, the allocation, a lottery over
integral assignments, the payments and the scores of an optimal auction. No program can perform this test on all inputs, and by item 1 no algorithm can replace it here on all inputs.
\item \emph{Two additive bidders, two goods, four independent unit uniforms.} There is an optimal auction on the whole type space with the following outcome at every profile in which at least one bidder reports both values
at most $1/3$. This event has probability $17/81$. That bidder receives and pays nothing. The other bidder buys nothing or buys from the menu with price $2/3$ for either good and $(4-\sqrt2)/3$ for both, which yields the
conditional expected revenue $4/9+2\sqrt2/27$ when the other bidder's report is uniform on the unit square. The scores (G.10) for these profiles belong to a minimizing dual certificate of the full
two-bidder problem. Up to null sets the outcome was already known for every optimal auction, by Theorem~\ref{thm:recursive} and Section~\ref{sec:unibench}. The scores and the validity at every single profile are added here.
\item \emph{An exact family.} Let $n\ge m\ge2$, let all values be independent, and let each good $j\ge2$ have its own designated bidder, whose value for good $j$ is uniform on $[H,H+L]$ and whose value for good 1 is uniform on $[0,D]$. Let the first values of the
other bidders have positive continuous densities on intervals $[0,B_i]$, and let all remaining values have positive continuous densities on intervals contained in $[0,\delta]$. If $H-2L>\delta$ and $H-L>D+\delta$, then in the additive and in the
unit-demand model the auction of Theorem~\ref{G:family} is optimal. It sells each good $j\ge2$ to its designated bidder at the price $H$, and good 1 by a one-good auction with the scores stated there.

For two bidders and two goods there is a law of this kind for which no optimal auction, in either model, has an allocation with computable moments.
\end{enumerate}
\end{theorem}
\begin{proof}
Item 1 is Theorems~\ref{G:smooth} and~\ref{G:queries}. Item 2 is Theorem~\ref{G:conditional}. Item 3 is Theorem~\ref{G:region} with the revenue of Lemma~\ref{G:onebuyer}. Item 4 is Theorem~\ref{G:family} and the first part of
Theorem~\ref{G:twotwo}.
\end{proof}

\paragraph{What item 1 does not say.}
It concerns one program for all rational reports. At a single given report some optimal auction has the allocation $0$ or $1$. It concerns one law, which was built for
this purpose from an enumeration of all programs. It says nothing about the uniform law, and nothing about other fixed numbers of bidders and goods. The last sentence of item 4 treats one further case.

\paragraph{How this fits with the construction.}
Theorems~\ref{thm:main} and~\ref{thm:box} stand as they are. They define the rule at every report, and the finite stages give truthful auctions with certified revenue. For general
laws no program can approximate this rule, or any other optimal one, with a known error at every rational report. The rule is therefore implicit in general for a reason that lies in the
problem. Item 2 needs a noncomputable operation. Compared with Theorem~\ref{thm:box} it adds a fixed number of layers of one test and scores that are selected jointly with the allocation.
How hard the selection is can be said exactly: choosing the moments of an optimal auction together with minimizing scores is as hard as choosing an optimal price for a smooth positive density (Theorem~\ref{G:select}).

\paragraph{What remains open.}
For two bidders and two uniform goods a closed formula at all reports may exist. Item 3 covers only the profiles at which one bidder reports both values at most $1/3$. For the other profiles we
know no explicit optimal rule, and item 1 does not decide whether an algorithm exists.

\section{An attained continuous dual and the meaning of a score}\label{sec:dual}
A high flow around a short cycle can have small economic effect. Keeping
the total transferred mass as the dual variable can therefore obscure
compactness. We retain its effect on linear and quadratic tests instead.

A certificate consists of a signed finite vector measure $\Phi_i$ on
$\Omega$ for each bidder, a nonnegative finite measure $\alpha_i$,
and a symmetric positive semidefinite matrix measure $M_i$ on $\Omega$.
The last condition means that $a^\top M_i a$ is a nonnegative measure
for every constant vector $a$. For every real $C^2$ function $f$ on a
neighborhood of the closed cube require
\begin{equation}\label{eq:balance}
 \int \nabla_i f\cdot d\Phi_i
 =\int (v_i\cdot\nabla_i f-f)\,d\mu
  +\int f\,d\alpha_i+\int D_i^2 f:dM_i .
\end{equation}
The matrix pairing is the trace inner product. Rival-only
tests force the rival marginal of $\alpha_i$ to be uniform. The closed
cube in this identity includes all boundary faces. Write
$\Phi=s\mu+\Phi^s$ for the vector of all scores and its Lebesgue
decomposition, $\nu=|\Phi^s|$, $s^s=d\Phi^s/d\nu$. Set
\begin{equation}\label{eq:dualobj}
 \D_\tau(\Phi)=\int H_\tau(s)\,d\mu+\int H_0(s^s)\,d\nu .
\end{equation}
A zero singular measure contributes zero. No point value of an
almost-everywhere allocation is paired with a singular score.

\setcounter{theorem}{1}\begin{theorem}[Virtual surplus and curvature]\label{thm:dual}
For $0\le\tau\le1$ one has
\[
                 V_\tau=\min_{(\Phi,\alpha,M)\ {\rm satisfying}\ \eqref{eq:balance}}
                                  \D_\tau(\Phi).
\]
For every minimizing certificate and every optimizer the allocation
maximizes $s\cdot q-\tau|q|^2/2$ on $\A$, $\mu$-almost everywhere.
Thus \eqref{eq:water} with the ordinary density of any minimizer gives
$x_\tau$ for $\tau>0$. At zero, every sale goes to a highest
nonnegative score, and positive top scores exhaust capacity, almost
everywhere. The complete equality conditions below include singular
and incentive slack.
\end{theorem}

\begin{proof}
For a smooth feasible utility $f_i$ with allocation $\nabla_i f_i$,
the last two terms of \eqref{eq:balance} are nonnegative. Maximizing
the score integrals under capacity proves the upper bound. To justify
this for arbitrary normalized auctions choose a smooth probability
density supported inside $(0,1)^d$, take a draw $W$, and put
\[
 f_{i,\epsilon}(v)=\frac{\E u_i((1-\epsilon)v+\epsilon W)}{1-\epsilon}.
\]
These utilities are smooth on a neighborhood, nonnegative on the cube
and convex in own types there. Their gradients $q_{i,\epsilon}$
are the averages of the original allocations, by differentiability
in own variables and bounded difference quotients. Hence they satisfy
capacity simultaneously. They need not be normalized. The fields and
gradients converge in $L^2$ to $u,x$ respectively. For continuous
inputs this follows from uniform continuity, and for general inputs
from density and the bound $(1-\epsilon)^{-d/2}$ on the averaging
operator by Jensen and change of variables. Thus the bound passes
to the limit.

For attainment embed grid scores in measures using the atomic uniform
grid law $\mu_h$. Regard each finite score update as mixing the flows
that produced it. Write $\lambda_{rt}$ for the resulting nonnegative
edge counts on one bidder's fixed rival slice, suppressing these two
indices. Let $a_r=1+\sum_t\lambda_{rt}-\sum_t\lambda_{tr}$.
Walk endpoints consume one unit each, so $a_r$ counts starts,
including trivial walks. Cycles leave these counts unchanged.
Consequently $a_r\ge0$ and $\sum_r a_r=N$. Put
$\alpha_{i,h}=a\mu_h$ and $\Phi_{i,h}=S_i\mu_h$.

For each edge put matrix mass along the segment from $r$ to $t$ at
the fixed rivals. Its contribution against a continuous matrix test $G$ is
\[
 \frac{\lambda_{rt}}P\int_0^1 (1-l)
 (t-r)^\top G(r+l(t-r),z)(t-r)\,dl .
\]
Sum these to form $M_{i,h}$. Taylor's formula with integral remainder
gives \eqref{eq:balance} exactly with $\mu_h$ throughout. In fact the
edge remainder is $f(t)-f(r)-(t-r)\cdot\nabla_i f(r)$, and its endpoint
terms cancel those of $a-1$.

Choose stages with $h,L,h/L,\delta\to0$ and the quadratic coefficient
fixed at $\tau>0$ or tending to zero for the case $\tau=0$. Their
objective values converge to $V_\tau$ by Sections~\ref{sec:transfer} to~\ref{sec:recover}. For an
irrational coefficient use rational approximants, since changing it
by $\xi$ changes the value by at most $m|\xi|/2$. The positive parts
of all score coordinates have uniformly bounded masses because
$\sum_{i,j}(S_{ij})_+\le n(H_\tau(S)+\tau m/2)$, with the coefficient
of the given stage. Testing with $f=t_j$ shows the signed total
of each coordinate is $\int t_j\,d\alpha_{i,h}\ge0$. This also bounds
negative parts. Testing with $f=|t|^2/2$ bounds the trace mass of
$M_{i,h}$ by the score variation. Positivity controls all entries.
Weak-star sequential compactness of bounded measures on a compact
metric space now gives a common limit. It satisfies \eqref{eq:balance}
because every test is continuous.

Finally, for any finite vector measure $\Psi$ and probability law
$\lambda$, the corresponding expression \eqref{eq:dualobj} relative
to $\lambda$ equals
\[
 \sup_{q\in C(\Omega,\A)}
 \left(\int q\cdot d\Psi-\frac{\tau}2\int |q|^2\,d\lambda\right).
\]
Choose pointwise Borel maximizers separately on the mutually singular
parts, approximate them in $L^1(\lambda+|\Psi|)$ by continuous fields,
and project onto $\A$. This proves equality and joint lower
semicontinuity in the two measures and the coefficient, as a supremum
of continuous expressions. The limiting objective is at most
$V_\tau$, proving equality and attainment.

For clarity, for any certificate and feasible normalized auction the
following four nonnegative quantities sum to
$\D_\tau(\Phi)-F_\tau(q_\epsilon,f_\epsilon)$ by \eqref{eq:balance}.
\begin{align*}
 &\int [H_\tau(s)-s\cdot q_\epsilon+\tau|q_\epsilon|^2/2]\,d\mu,\\
 &\int [H_0(s^s)-s^s\cdot q_\epsilon]\,d\nu,\qquad
 \sum_i\int f_{i,\epsilon}\,d\alpha_i,\qquad
 \sum_i\int D_i^2 f_{i,\epsilon}:dM_i .
\end{align*}
For a minimizing certificate, vanishing of each term in the limit
is necessary and sufficient for optimality. The first term converges
to the same expression at $x$, by boundedness, convergence in measure
and truncation of the $L^1$ density. This proves the asserted allocation
rule.
\end{proof}

This dual permits competition to change each bidder's score through
the rival argument. The scalar threshold $\pi_j$ of \eqref{eq:water}
prices scarcity. The matrix measure records which directions of
convexity constrain the auction. For a smooth maximizing menu the
participation measure is supported on zero utility, and the matrix
measure acts only in null directions of the Hessian, since both are
positive semidefinite. A fractional assignment in the zero-penalty
problem requires a tie with another recipient or the seller. A tie
alone does not require a lottery. The vanishing-penalty construction
selects compatible slopes across such regions.

\paragraph{Why nonlocal comparisons matter.}
For a single buyer in two dimensions, the field
$x(t)=(1-t_2,t_1)$ has
$(t-r)\cdot(x(t)-x(r))=0$ for every pair. The walk
$(0,0),(1,0),(1,1),(0,1),(0,0)$ has weight $2$.
It cannot be implemented. The example rules out replacing the cycle
step by pairwise monotonicity, even for smooth feasible fields.
The straight segments above give a transport representation of the
effect of flows, with their second moments retained. No assumption
that an optimal finite-mass edge kernel exists is needed.

\subsection{The dual on physical boxes}\label{sec:boxdual}
\setcounter{theorem}{11}\begin{theorem}[Attainment and allocation at a score margin]\label{thm:boxdual}
For either model of Theorem~\ref{thm:box}, the value, attainment, pointwise maximization
and four equality tests of Theorem~\ref{thm:dual} hold with the physical box, law $\mu$,
rival marginal $\mu_{-i}$ for $\alpha_i$, and polytope $\mathcal P$ in
\eqref{eq:balance}--\eqref{eq:dualobj}. At positive penalty use the multipliers in Section~\ref{sec:weighted}.
For any minimizing ordinary part $s$ at zero penalty every optimal
allocation is, almost everywhere, a convex combination of maximizing
vertices only, in any vertex decomposition. These vertices are maximum-weight matchings for unit demand.
All margin bounds below are unconditional integrals over the indicated events.
In the additive case,
on profiles where one item has a unique highest score with margin
at least $\gamma>0$ over every alternative, counting the seller at
zero, the expected fraction given to other alternatives on those
profiles is at most $(V_0-\rev)/\gamma$ for any normalized auction.
For matching the same bound holds for the probability of a different
matching on profiles with this margin between the top two matchings;
here matchings include partial and empty ones (all vertices of
$\mathcal P$), and negative-score pairs are never used by a top matching.
\end{theorem}
\begin{proof}
Smooth in normalized coordinates as in Theorem~\ref{thm:dual}, contracting
toward an interior draw of the normalized cube; physical gradients are
then averages of the allocations. Averaging preserves $\mathcal P$ and
Lebesgue convergence of bounded fields gives convergence in
$L^2(\mu)$ by absolute continuity. In particular this step does not
require a bounded density. It proves weak duality and the slack
decomposition with the new data.

Take proxy stages with errors tending to zero, fixing the positive
penalty or approximating the desired coefficient by positive rationals.
The two comparisons give convergence of dual values. On each rival
slice write $\lambda_{rt}$ for actual edge mass, including the convex
mixing of updates. With $\mu_h$ the atomic proxy law use
\[
 \Phi_{i,h}=S_i\mu_h,\qquad
 \alpha_{i,h}(\{(r,z)\})=\pi_{(r,z)}+\sum_t(\lambda_{rt}-\lambda_{tr}).
\]
These are start masses for $\alpha_{i,h}$, including trivial walks.
Use the Taylor segment formula above with coefficient $\lambda_{rt}$
in place of $\lambda_{rt}/P$. This gives exact balance on the grid.
Testing single-entry allocations gives
$\sum (S_{ij})_+\le d(H_\tau(S)+\tau/2)$, and the signed total
of each component is at least $-K$ by the linear test. The quadratic
test bounds the matrix traces as before. Work on one compact box
containing all proxies. The grid laws tend weakly to $\mu$ by
the mesh, total variation and endpoint controls. Every limit is
supported on the true box and satisfies balance there (smooth local
tests can be extended with a cutoff). The continuous-field supremum
proof applies unchanged with $\mathcal P$ and gives attainment.
Finally the ordinary score slack survives smoothing by bounded
convergence in measure against $|s|\,d\mu$. At zero this slack is
the average loss over any vertex decomposition. Each wrong choice
in the stated regions costs at least $\gamma$, proving both bounds.
\end{proof}

\paragraph{An unadjusted benchmark on the same scale.}
For fixed bidder and normalized rivals $z$, write $y$ for own normalized
type and $v=a+w\odot y$ for its physical value. A feasible ordinary
score, generally requiring further adjustment, is
\[
 s_j(v,z)=v_j-(v_j-a_j)
 \frac{\displaystyle\int_{\|y\|_\infty}^1g(y/t,z)t^{-m-1}\,dt}
 {g(y,z)} .
\]
Take $M_i=0$ and put $\alpha_i$ at the lower corner with rival law
$\mu_{-i}$. Indeed integrate the derivative of $f(a+t(w\odot y),z)$
from zero to one and change variables $y'=ty$. The resulting correction
is integrable by the same calculation with nonnegative constant
derivatives. Define the field arbitrarily on exceptional null sets.
This explains why a coordinatewise substitution of independent
one-dimensional virtual values is generally unjustified. Rent is
subtracted once for the entire vector.

\section{Exclusion, bundle prices and recursion}\label{sec:excl}
For fixed rivals, write $f$ for the conditional normalized utility
and let $T$ be a uniform type. Its expected charge equals
\begin{equation}\label{eq:boundary}
 \mathcal L(f)=\sum_{j=1}^m\int_{t_j=1} f\,d t_{-j}-(m+1)\int_D f\,dt
\end{equation}
by integration by parts along lines. Write $a=1/(m+1)$ and
$Q_a(q)$ for the lower $a$-quantile of $q\cdot T$, including
$Q_a(0)=0$.

\setcounter{proposition}{1}\begin{proposition}[A common exclusion region]\label{prop:excl}
For almost every rival vector of each bidder in any optimum, the zero
set has volume at least $a$. Every offered probability vector $q$ on
that slice costs at least $Q_a(q)$. Hence all such menus exclude
in utility the common convex set
\[
 E_m=\{t\in D:q\cdot t\le Q_a(q)\text{ for all }q\in D\}
 \ =\ [0,a]^m .
\]
The assertions hold also for optima within deterministic mechanisms.
\end{proposition}
\begin{proof}
On a slice charge an extra fee $l>0$ and assign zero to types with
$f\le l$. This implements $(f-l)_+$, reduces allocations pointwise
and preserves determinism when applicable. For each rational fee
one may make the change on exactly the profitable rival slices.
Optimality and continuity in $l$ give $\mathcal L(\min(f,l))\ge0$
for all $l>0$ on a common conull set. Divide by $l$ and let $l$
decrease to zero. Dominated convergence gives
$(m+1)|\{f>0\}|\le m$. Every menu plane is nonpositive on the zero
set, proving the quantile bound. To prove the cube inclusion normalize
the nonzero weights to sum to one. The weighted sum has a density
symmetric about $1/2$ and nondecreasing up to $1/2$. Indeed, after
centering, convolution with a centered uniform averages an even
decreasing-in-radius density over a moving interval and retains
these two properties by comparing the two endpoints. Start with
one nonzero weight. Thus its probability below $a\le1/2$ is at
most $a$, by comparing average densities on $[0,a]$ and $[0,1/2]$.
This gives the inclusion. The reverse follows by taking each coordinate vector as $q$.
\end{proof}

In particular every sure singleton has a reserve of at least $a$.
A sure bundle of $l$ goods costs at least the lower $a$-quantile of the
sum of $l$ independent uniforms. The actual menu can be recovered
from the normalized output by
$P(q,z)=\max_t\{t\cdot q-u_i(t,z)\}$. Each chosen slope pays that
price. This describes endogenous discounts and premiums through the
joint conditional utility, without requiring either sign.

\setcounter{proposition}{3}\begin{proposition}[A joint restriction on optimal menus]\label{prop:jointlaw}
Fix finitely many unrestricted optimizers and a bidder. For almost
every rival vector, write $f_k$ for the corresponding normalized conditional utilities. Let $t^J$ replace the coordinates in $J$ by zeros. Form
a vector $H(t)$ from any of the increments
\[
 H_{k,J}(t)=f_k(t)-f_k(t^J)
\]
that are coordinatewise nondecreasing. These include the $f_k$
themselves. All increments qualify for a supermodular $f_k$, by
increasing differences. Every continuous nondecreasing concave
$\Phi\colon\R_+^{\dim H}\to\R_+$ with $\Phi(0)=0$ satisfies
\[
 (m+1)\int_D\Phi(H(t))\,dt\le
      \sum_{j=1}^m\int_{t_j=1}\Phi(H(t))\,dt_{-j}.
\]
Equivalently the interior law of $H$ is below its law under the
equal mixture of the $m$ upper faces and the origin in the increasing
concave order tested with continuous functions.
\end{proposition}
\begin{proof}
Take the equal mixture of the optimizers with conditional utility
$U$. First use $\Phi(h)=\min_l(b_l+a_l\cdot h)$ with finitely many
nonnegative rational coefficients and $\min_l b_l=0$.
For sufficiently small $\epsilon>0$, $U-\epsilon\Phi(H)$ is the
maximum of nonnegative linear combinations of the $f_k(t)$ and
$f_k(t^J)$ plus constants. Thus it is convex, nondecreasing and
normalized. Its gradient is bounded above almost everywhere by that
of $U$ since the subtracted term is nondecreasing. Capacity follows,
and the restoration lemma applies. We may do this on just the
profitable rival slices, testing monotonicity on rational pairs.
By \eqref{eq:boundary}, optimality gives the inequality simultaneously
for all such rational tests and component lists.
On the compact range box every continuous $\Phi$ as above is a
uniform limit of these tests. Indeed supporting planes at interior
points have nonnegative slopes and intercepts. Their infimum equals
$\Phi$ also at a boundary point $h$, by taking planes at
$h+\delta\mathbf1$ and using monotonicity. Compactness gives a finite
approximation, whose coefficients can be rounded up. Include the
extra plane $K\sum h_j$ to enforce the value zero, with $K$ large,
using continuity at zero.
\end{proof}

\setcounter{corollary}{0}\begin{corollary}[One coupling for all optimal menus]\label{cor:jointcouple}
For each rival vector one can choose a coupling of a uniform interior
report $X$ and a report $Y$ drawn from the equal mixture of the
upper faces and the origin so that
\[
       \E[H_{k,J}(X)\mid Y]\le H_{k,J}(Y)
\]
almost everywhere in rivals for each unrestricted optimizer and qualifying increment in
Proposition~\ref{prop:jointlaw}. One family of couplings suffices. For each optimizer its conditional
inequalities hold off a rival null set that may depend on that optimizer.
\end{corollary}
\begin{proof}
First take a finite list $H$, and denote the two marginal laws by
$\lambda,\nu$. On probabilities on $D^2$ impose the marginal
equalities and the tests
$\E[b(Y)\cdot(H(X)-H(Y))]\le0$ for every continuous vector $b\ge0$.
These tests express exactly the conditional inequalities.
If infeasible, compactness gives a finite inconsistent list of tests,
using continuous tests also for the marginals. Strictly separate the
compact convex set of their residual vectors from the required
equalities and nonpositive orthant. Evaluating the resulting inequality
on point masses gives continuous $g,h$ and $b\ge0$ such that
\[
 g(x)+h(y)+b(y)\cdot(H(x)-H(y))
    >\int g\,d\lambda+\int h\,d\nu
          \qquad(x,y\in D).
\]
Set $\Phi(w)=\min_y[h(y)+b(y)\cdot(w-H(y))]$.
The strict inequality forces $\int\Phi(H)\,d\lambda>\int h\,d\nu$,
whereas $\Phi(H(y))\le h(y)$. This contradicts
Proposition~\ref{prop:jointlaw} applied to $\Phi-\Phi(0)$.

For the fixed bidder, record each optimizer by its normalized
utility in $L^1(dz;C(D))$ together with the finitely many indicators
in $L^1(dz)$ of the rival sets where each increment qualifies.
Take a countable dense subfamily in this separable product.
For almost every rival vector the finite-list result applies to
every finite subset, so compactness gives a common coupling.
For any other optimizer take a summably accurate sequence from the
subfamily. Almost everywhere in rivals the utilities converge
uniformly and the indicators eventually agree, so the tests pass
to the limit.
\end{proof}

For unrestricted optimizers whose menus are deterministic and supermodular, for example discounted
two-good menus, this couples purchases by inclusion. With the
canonical prices $P(q)=\max_t(t\cdot q-f_k(t))$, which are
nondecreasing, a bundle omitting $j$ maximizes at $t^{\{j\}}$.
Thus $H_{k,\{j\}}(t)>0$ exactly when every maximizing bundle at $t$
contains $j$. By nonnegativity and Corollary~\ref{cor:jointcouple},
every such purchase at $X$ is also required at $Y$, almost surely
simultaneously for any countable family. In particular every upward
event in these purchase patterns has probability at least as large
under the face-and-origin mixture as in the interior.

\setcounter{theorem}{2}\begin{theorem}[Deleting inactive bidders]\label{thm:recursive}
Let $E\subset E_m$ be Borel of volume $p>0$. In every optimal $n$-bidder auction, against almost every
fixed vector in $E^{n-k}$ of reports of $n-k$ specified bidders, the
remaining $k$ bidders play an optimal $k$-bidder auction up to null
sets. This holds within each of the two classes, unrestricted and
deterministic. In particular
\begin{equation}\label{eq:propagate}
 \Delta_{n,m}\ge p^{n-k}\Delta_{k,m}\qquad(1\le k\le n),
 \qquad\Delta_{n,m}=\opt_{n,m}-\detv_{n,m}.
\end{equation}
For fixed $m$ the bidder counts admitting a deterministic optimum
therefore form an initial segment, possibly empty or infinite.
\end{theorem}
\begin{proof}
Deterministic attainment is proved independently in Section~\ref{sec:random}.
Zero the allocations on zero-utility reports and zero entire exceptional
rival slices for each bidder. These changes preserve support, only
reduce capacity used, and preserve revenue by differentiability at
interior minima and Fubini. In this version any bidder in $E$ receives
and pays zero everywhere. When the specified outsiders are in $E$,
replace the remaining bidders' auction by any optimal $k$-bidder
auction. Each participating bidder's condition is independent of
its own report. The outsiders' own rules never change, so every
comparison survives. Optimality implies equality of the conditional
revenues almost everywhere, as each original conditional auction was
feasible. Starting with the deterministic optimum and inserting the
unrestricted optimum instead gives \eqref{eq:propagate}.
\end{proof}

There is also an exact binomial identity. Let $E$ and $p$ be as in Theorem~\ref{thm:recursive} and
write $R_n$ for $\opt_{n,m}$, or for $\detv_{n,m}$ in the deterministic class. Let $C_k$ be the supremum
of the unnormalized revenue of $k$ bidders subject to making no
allocations or charges whenever \emph{any} report belongs to $E$,
and set $C_0=0$. Use the same class throughout. Then
\[
 R_n=\sum_{k=0}^n \binom{n}{k}p^{n-k}C_k .
\]
For the upper bound take an optimal auction in the normalized version of the proof of
Theorem~\ref{thm:recursive}; it exists in both classes, and in it a bidder with report in $E$
receives and pays nothing. Condition on the inactive reports and zero the
remaining auction whenever another bidder becomes inactive. For
each bidder this either zeros a whole slice or keeps its previous
zero own outcomes. For the reverse bound use the corresponding
$k$-bidder rules among the active bidders, giving zero to all others.
Crossing into inactivity gives exactly the zero option in the
auction with that bidder included. In the reverse bound approximate the suprema
$C_k$ if needed.
This identity explains why a restriction to a low-rival region gives
exact information, whereas restricting an arbitrary active bidder
to a fixed report need not do so.

\subsection{Exclusion and inactive bidders for unequal laws}\label{sec:gexcl}
This subsection assumes additive bidders, independent across bidders, each with a positive continuous density on its own box.
Proposition~\ref{prop:gexcl} uses only $0<\min g\le\max g<\infty$; continuity matters only for the array argument cited below.
Write $y$ for the normalized own coordinates of a fixed bidder and
$t_j=a_j+w_jy_j$ for physical values. Let $g$ be the own density
in these normalized coordinates. Put
\[
 \theta=\frac{\min g}{\max g},\quad
 c_j=1+\frac{(a_j)_+}{w_j},\quad
 A=\max\{m+\theta,\textstyle\sum_j c_j\},\qquad
 p_i=1-\frac{\sum_jc_j}{A}.
\]
All these numbers may depend on the bidder $i$.

\setcounter{proposition}{11}\begin{proposition}[A common box and a coupling]\label{prop:gexcl}
On almost every rival slice, Proposition~\ref{prop:excl} holds with
zero-set volume in normalized coordinates, lower bound $p_i$,
box $[0,p_i]^m$, and price bound $a\cdot q+Q_{p_i}(w\odot q)$.
Here $w\odot q$ means coordinatewise multiplication and $Q_{p_i}$ uses
an auxiliary uniform type, with $Q_0=0$.
For the increments of Proposition~\ref{prop:jointlaw} use lower
endpoints in place of zeros. For its class of tests,
\[
 A\int_{[0,1]^m}\Phi(H)\,dy
 \le \sum_j c_j\int_{y_j=1}\Phi(H)\,dy_{-j}.
\]
The coupling of Corollary~\ref{cor:jointcouple} holds between the
auxiliary uniform interior and a mixture with mass $c_j/A$ on
the uniform upper face $j$ and mass $p_i$ at the lower corner.
\end{proposition}
\begin{proof}
For a nonnegative coordinatewise nondecreasing Lipschitz utility
deficit $D$, its contribution to conditional revenue is
\[
 \int\left[\sum_j(y_j+a_j/w_j)\partial_jD-D\right]g\,dy
 \le(\max g)\left[
    \sum_jc_j\int_{y_j=1}D-(m+\theta)\int D\right].
\]
Indeed discard the negative endpoint terms, bound the derivative
terms using $\max g$, the cost term using $\min g$, and integrate
the resulting unweighted derivatives along lines.
For $D=\Phi(H)$ with rational polyhedral tests the feasible
subtractions in Proposition~\ref{prop:jointlaw} force the left
side to be nonnegative. Approximate the other tests as there.
If $\sum c_j>m+\theta$, monotonicity alone proves the inequality
with $A=\sum c_j$. The separation and separability arguments of
Corollary~\ref{cor:jointcouple} now use these two auxiliary marginals.
The fee deficit $\min(f,l)$ is also admissible for deterministic
menus. Divide by $l$ and decrease $l$ to zero to get the volume
bound. For $p_i>0$ the rest is the uniform quantile argument in
Proposition~\ref{prop:excl} applied to the normalized cube.
Here $p_i\le\theta/(m+\theta)\le1/(m+1)\le1/2$.
For $p_i=0$ use normalization at the lower corner directly.
\end{proof}

Even when trading revenue against lottery frequency one may impose
inactivity throughout this box. For $p_i>0$, use the extra fee
$l=f(p_i\mathbf1)$ in normalized coordinates, suppressing all awards
where $f\le l$. If $l>0$ the supporting slope there is nonzero.
Under the auxiliary uniform law the supporting plane gives $f\ge l$
on volume at least $1-p_i$, by the weighted-sum calculation of
Proposition~\ref{prop:excl}. The preceding bound for $\min(f,l)$
is then nonpositive, so the modification weakly increases revenue.
If $l=0$, suppressing awards at the minimum has zero revenue cost
by differentiability almost everywhere. For $p_i=0$ use this last
modification at the corner. Each change only removes awards.
There need not be any positive-probability inactive box.
A single buyer uniform on $[1,2]$ optimally buys the item almost
surely at price one, as follows by maximizing $t(2-t)$ over this
interval and decomposing monotone allocations into thresholds.

For each bidder $i$ take a Borel set inside the box $[0,p_i]^m$ of
Proposition~\ref{prop:gexcl} (normalized coordinates), possibly empty,
with \emph{actual} probability $\varpi_i$.
For independent bidders indexed by $I$, the proof of
Theorem~\ref{thm:recursive} now gives
\[
 \Delta_I\ge\left(\prod_{i\in I\setminus S}\varpi_i\right)\Delta_S,
 \qquad
 Z_I=\sum_{S\subseteq I}\left(\prod_{i\in I\setminus S}\varpi_i\right)d_S,
 \qquad d_S\ge0 .
\]
Here $Z_I$ is any of the three quantities of Corollary~\ref{cor:amplify}, with $\opt$, $\detv$, $W(\lambda)$ and $\rho_*$ taken for the given independent laws of the bidders in $I$.
Indeed the deletion replacement applies for every pattern of
positive probability, since the other bidders' conditional law
is unchanged. For each active subset take the unnormalized
supremum with zero awards and charges when any member is inactive.
The assembly and conditioning arguments of Theorem~\ref{thm:recursive}
apply to these subsets without counting them by size. Differences
of their restricted suprema give nonnegative coefficients for
the first two quantities. For the last, divide the second identity
by the lottery penalty and let it decrease to zero as in
\eqref{eq:cost}. Each coefficient has a limit by induction on
subset size. Attainment and the slope identity here use the
array argument of Proposition~\ref{prop:garrays}, independent of
exclusion. The numerical binomial factors require identical
bidders and equal inactivity probabilities.

More explicitly, when $\prod_{i\in I\setminus S}\varpi_i>0$, in either
class almost every such inactive vector leaves an optimum for $S$,
up to null sets. Otherwise the replacement on the profitable slices
just described would give a strict gain. Along a nested sequence of
markets with positive inactive masses the initial-segment conclusion
follows. If $Z_S=0$ for all $|S|<r$, then for $n=|I|\ge k\ge r$,
\[
 Z_I\ge\binom{n-r}{k-r}^{-1}
 \sum_{\substack{K\subseteq I\\ |K|=k}}
 \left(\prod_{i\in I\setminus K}\varpi_i\right) Z_K .
\]
Indeed $d_S=0$ for $|S|<r$, and expansion counts each other term
with multiplicity at most $\binom{n-r}{k-r}$. This recovers the
binomial multiplier when the bidders and inactive masses coincide.

\section{When are lotteries necessary?}\label{sec:random}
Let $\rho$ be the probability that at least one allocation entry
is strictly between zero and one. Define
\[
 W(\lambda)=\sup(\rev-\lambda\rho),\qquad \lambda\ge0.
\]
Let $A_b$ denote the best deterministic revenue on the grid of
Section~\ref{sec:alg}, and $W_b(\lambda)$ the best penalized revenue on that grid.
These are finite arithmetic tests for rational $\lambda$. For $A_b$,
enumerate all assignments of each item to a bidder or seller at each
profile, reject positive cycles, and use the longest-walk prices.
For $W_b$, enumerate a set of profiles allowed to be fractional and
integral assignments on its complement. Maximize the remaining linear
revenue over the rational polytope of normalized grid rules, subtracting
the penalty for the whole allowed set. Finite vertex enumeration suffices.
The exact set of fractional profiles is among the choices. On a finite
grid the normalization used here means nonnegative utilities and
payments, attainable by subtracting the least own utility on each slice.

\setcounter{theorem}{3}\begin{theorem}[Finite obstructions and least lottery frequency]\label{thm:gap}
For every finite $n,m$,
\[
 \detv_{n,m}=\inf_{b\ge1}A_b=\lim_{b\to\infty}A_b,\qquad
 W(\lambda)=\inf_{b\ge1}W_b(\lambda)=\lim_{b\to\infty}W_b(\lambda).
\]
Both continuous suprema are attained. Write
$L_k=D_k-\delta_k-E(h_k,L^{\rm smooth}_k)$ for the lower certificates
in Theorem~\ref{thm:main}, where $L^{\rm smooth}_k=2^{-2k}$. Then
\begin{align}
 \Delta_{n,m}>0&\quad\Longleftrightarrow\quad
       \exists\,b,k\ \ L_k>A_b,\label{eq:gaptest}\\
 \Delta_{n,m}&=\sup_{b,k}(L_k-A_b)_+ .\nonumber
\end{align}
Thus equality amounts to a specified countable family of rational
inequalities depending only on $(n,m)$. Furthermore
\begin{equation}\label{eq:cost}
 \min_{\rev=\opt}\rho
 =\lim_{\epsilon\downarrow0}\inf_{\rev\ge\opt-\epsilon}\rho
 =\lim_{\lambda\downarrow0}\frac{\opt-W(\lambda)}{\lambda}.
\end{equation}
For every $\lambda>0$, any $\epsilon$-optimal auction obeys
$\rho\ge (L_k-\epsilon-W_b(\lambda))_+/\lambda$.
A strict gap implies some strictly positive such bound for all
sufficiently small $\epsilon$.
\end{theorem}

\begin{proof}
The common-offset comparison works before taking mixtures. For each
fixed offset an integral auction stays integral, and the occurrence
of a fractional outcome at a sampled point is unchanged. Integration
gives both finite upper bounds. Along refinements the same reasoning
uses finite offsets. The difficult direction is compactness, because
weak limits alone may average distinct integral allocations.

We use the separately exchangeable array theorem of Aldous and Hoover
in the form of Corollary 7.23 of Kallenberg (2005). In the needed
form, a standard Borel marked array indexed by $\mathbb N^n$, invariant
in law under independent finite permutations of each index axis, is
equal in distribution to a measurable function of independent uniform
seeds. At entry $(j_1,\ldots,j_n)$ these are one global seed, one
seed for each single axis and index, and one seed for each larger
subset $S$ of axes indexed by $(j_i)_{i\in S}$. The same seed is
shared precisely when its indices agree on that subset.

Take a sequence of optimal finite rules along a subsequence realizing
the limsup, with $b\to\infty$. On axis $i$ sample an infinite
independent sequence of grid types, independently across axes.
At each joint index record the profile, allocation and utilities.
These are marks in a compact metric space, so the laws on the
countable product have a weakly convergent subsequence. The limiting
array is separately exchangeable. Every fixed capacity, normalization
and unilateral support comparison passes to the limit by closedness,
simultaneously for all countably many indices. Integrality, if
required, also passes to the limit. Types on each axis are iid uniform
and independent across axes, and repeat identically at the same index.
Expected revenue converges by continuity. The indicator of a fractional
profile is lower semicontinuous, since integrality is closed. Its
limiting expectation is at most the lower limit of the expectations.

We detail the conversion back to an auction. In the representation,
the type in slot $i$ is a function of just the global and corresponding
singleton seed, almost surely. Indeed, compare two entries with only
that index shared. Their type marks agree and are conditionally
independent given these seeds, so their common conditional law is
a point mass. For $n=1$ this dependence is automatic. Conditional
on the global seed the type law is uniform almost surely, by applying
the zero-variance identity to probabilities of a countable generating
class using two distinct indices of the same axis. By regular
conditional distributions on standard Borel spaces, one can now
generate each singleton seed from its actual uniform type and a fresh
independent uniform variable, conditional on the global seed.
For example use the inverse conditional distribution function of the
original singleton seed. This preserves the array law.

One must take care in reusing the auxiliary seeds for two reports.
For a fixed bidder condition on all variables not involving its index,
at fixed rival indices. The tuples of own type, own allocation and
utility at two different own indices are conditionally iid. Their
pair satisfies both incentive comparisons almost surely. Since the
relation is closed, the entire square of the conditional support
satisfies it. Otherwise two open neighborhoods of positive conditional
probability contradict independence. Consequently the two draws
can use \emph{the same} auxiliary seeds involving the bidder, and
independent actual own types. Each marginal still lies in the
conditional support. This argument works for each bidder separately.

Now use one auxiliary seed per subset of axes, including the global
seed and the singleton auxiliaries, across the whole report domain.
Fubini gives for almost every fixed seed vector a measurable rule
satisfying the a.e.\ constraints of Lemma~\ref{lem:restore}. Its average
one-profile law over seed vectors equals the limiting law. Restore
each such rule everywhere, preserving integral outcomes when required.
No measurable selection over restored rules is needed, since their
objectives are the original a.e.\ integrals. Each is bounded above
by the continuous supremum, and their average is at least the
limsup of finite objectives. Together with the first comparison
this proves equality, convergence and attainment.

The same argument applies to a sequence of continuous-domain
auctions with revenues tending to $\opt$, using iid continuous types
at every stage. Along a subsequence realizing the lower limit of
$\rho$, the fixed-seed rules have mean revenue $\opt$. Almost all
must maximize revenue, and some have cost at most that lower limit.
This proves attainment of the least cost $\rho_*$ among optimizers
and the first equality in \eqref{eq:cost}. A maximizer of $W(\lambda)$
has revenue at least $\opt-\lambda\rho_*$, and its cost is at most
$(\opt-W(\lambda))/\lambda\le\rho_*$. Let $\lambda\downarrow0$
to obtain the remaining equality. Lemma~\ref{lem:restore} shows
$\rho_*=0$ exactly when a deterministic optimizer exists. The
quantitative bound follows from $\rev-\lambda\rho\le W(\lambda)\le W_b(\lambda)$ and
$\opt\ge L_k$, and becomes
positive when $\rho_*>0$ by choosing $\lambda$ first, then $b,k$
sufficiently large. Finally $L_k\to\opt$ proves \eqref{eq:gaptest}.
\end{proof}

A particularly simple quantitative witness uses $P=b^{nm}$.
Since one fractional grid profile costs $1/P$ in frequency and total
revenue is at most $m$, $W_b(mP)=A_b$. Consequently every single
strict witness gives
\[
       \rho\ge\frac{(L_k-A_b-\epsilon)_+}{m b^{nm}} .
\]
One can replace $L_k$ here by the revenue of any independently
certified continuous mechanism. This witness uses the equally weighted
grid. For other laws use the $m$-dimensional bound in the proof of
Proposition~\ref{prop:gentilt}:
$\rho\ge(L_k-A_b^--mK(1-s_b)-\epsilon)_+/(mK\sum_i(l_mv_i)^{-1})$.

The theorem gives a one-sided terminating search in the strict case.
The smallest bidder count with a witness in \eqref{eq:gaptest}, or
infinity if there is none, is the threshold for all larger counts by
\eqref{eq:propagate} (unit-uniform model; in general use
Section~\ref{sec:gexcl}, which needs positive inactive masses).
No finite decision algorithm for equality is proved.
A single finite-grid integrality failure alone does not meet
\eqref{eq:gaptest}. The deterministic grid bound must lie below a
\emph{continuous} feasible revenue.

\subsection{How one randomization gap affects higher bidder counts}\label{sec:amplify}

The exclusion argument applies to the whole tradeoff between
revenue and lottery frequency. In any normalized auction, on each
rival slice set $l=f(a\one)$, charge the extra fee $l$, and set the
allocation to zero where $f\le l$. This modification weakly improves
revenue and never increases $\rho$. Indeed if $l>0$, the supporting
slope there is nonzero and the weighted-sum bound of
Proposition~\ref{prop:excl} gives $\Pr(f(T)\ge l)\ge1-a$.
By \eqref{eq:boundary}, the gain is at least
$[(m+1)(1-a)-m]l=0$. Thus one may require the whole cube
$E_m$ to be inactive even for approximate auctions with a prescribed
upper bound on $\rho$.

\setcounter{corollary}{1}\begin{corollary}[Binomial amplification]\label{cor:amplify}
Fix $m$, take $E\subseteq E_m$ of measure $p>0$, and subscript
values by the number of bidders. Each of the three sequences
\[
 Z_n=\Delta_{n,m},\qquad Z_n=\opt_{n,m}-W_n(\lambda)
 \quad(\lambda>0),\qquad Z_n=\rho_{*,n}
\]
has a representation $Z_n=\sum_{j=1}^n\binom nj p^{n-j}d_j$
with $d_j\ge0$. If $Z_i=0$ for $i<r$ then for $n\ge k\ge r$,
\[
 Z_n\ge p^{n-k}\frac{\binom nr}{\binom kr} Z_k.
\]
In particular, for two goods, taking $E=E_2$ (so $p=1/9$) and $r=2$, the multiplier from two
to $n$ bidders is $\binom n2 9^{2-n}$.
\end{corollary}
\begin{proof}
For the first two cases use the binomial identity of Section~\ref{sec:excl},
also with the penalized objective. It applies because the fee
modification makes the cube inactive and the active bidder assembly
preserves both revenue and lottery frequency on each pattern.
Differences of the corresponding restricted values are nonnegative.
For the last case divide the second identity by $\lambda$ and take
the limit in \eqref{eq:cost}. Each coefficient has a limit by induction
in the triangular system. The first $r-1$ coefficients vanish and
$\binom nj/\binom kj$ is nondecreasing in $j$ for $r\le j\le k$.
The two-good monopoly in Section~\ref{sec:bench} has a deterministic optimum and
$|E_2|=1/9$.
\end{proof}

In particular an $\epsilon$-optimal $n$-bidder two-good rule satisfies,
for every $\lambda>0$ and any certified continuous lower bound $L$
for two bidders and two goods,
\[
 \rho\ge
 \frac{\big[\binom n2 9^{2-n}(L-W_{2,b}(\lambda))-\epsilon\big]_+}
 {\lambda},\qquad n\ge2,
\]
where $W_{2,b}$ uses two bidders, two goods and mesh $1/b$.
The bound is useful when the smaller problem supplies a strict witness.

\subsection{Recovering an optimal deterministic auction}\label{sec:selectdet}
The seed argument can be used without choosing an array representation
in the rule itself. In particular it selects all-report auctions in two
classes that need not be convex.

\setcounter{proposition}{4}\begin{proposition}[Constructing two optimal auctions]\label{prop:selectdet}
Nested limits of rational grid calculations and the countable tests
of Lemma~\ref{lem:restore} specify a deterministic revenue maximizer.
They also specify an unrestricted maximizer with the least possible
lottery frequency. In either case one can additionally minimize
$\norm{x-Z}_2$ among the indicated optimizers for any center $Z$ of
Proposition~\ref{prop:allface}. The resulting selections, as the center varies, are dense in allocation norm in the set of
deterministic revenue maximizers, respectively in the set of revenue maximizers with the least
lottery frequency.
\end{proposition}
\begin{proof}
In the deterministic class start a list of objectives with
$g_1=\rev$. In the unrestricted class start with $g_1=\rev$ and
$g_2=-\rho$. Optionally append $-\norm{x-Z}_2^2$, then append the
integrals of all allocation and utility coordinates over all joint
dyadic cells, ordered by level and lexicographically within levels.
For any nonnegative rational combination $f$ of finitely many listed
objectives put
\[
 H_0(f)=\lim_{k\to\infty}\max_{2^k\text{ grid}} f,\qquad
 H_j(f)=\lim_{a\to\infty}2^a
 \big[H_{j-1}(g_j+2^{-a}f)-H_{j-1}(g_j)\big].
\]
Use the indicated class, nonnegative grid utilities and payments,
and step extensions for the cell and center terms. In the offset
comparison keep utilities equal to the sampled utilities. This
preserves every term except revenue on average on aligned grids,
and revenue can only increase. The reverse limiting inequality follows
by the proof of Theorem~\ref{thm:gap}. The only new discontinuities are
dyadic boundaries of zero probability. Thus $H_0(f)$ is the attained
continuous maximum. The grid calculations are rational. With a center
term, after specifying the integral outcomes as in the computation of
$W_b$, maximize a concave rational quadratic over a rational polytope.
On each face solve the linear equations for vanishing tangential
derivatives and check feasibility on that face. A maximizer passes
this test on its minimal face, and a rational feasible solution then
has the same value.

Let $K_0$ be the chosen continuous class with normalized payments
and $K_j$ the subset of $K_{j-1}$ maximizing $g_j$. From any sequence
in $K_j$ the array argument, passing to a subsequence, realizes the
limits of the continuous moment objectives as averages over seeds,
with $-\rho$ at least its limiting value on average if present.
Almost every seed remains in $K_j$, by successively using maximality
of $g_1,\ldots,g_j$. In particular each next maximum exists.
Inductively $H_j(f)=\max_{K_j} f$. Indeed testing $K_j$ bounds the
displayed difference quotient from below by this maximum. It is
bounded above by $f$ at a maximizer of $g_j+2^{-a}f$ in $K_{j-1}$.
These maximizers approach the best $g_j$ value since $f$ is bounded,
so applying the seed argument along a limsup subsequence gives
the reverse bound.

Taking one rule from each successive $K_j$ and applying the argument
once more gives seeds in every $K_j$ simultaneously. The prescribed
numbers $H_{j-1}(g_j)$ therefore give all dyadic integrals of a single
rule. They determine its fields almost everywhere and suffice for the
all-report restoration of Lemma~\ref{lem:restore}, including its integral
refinement in the deterministic case. For any target optimizer $x$
of the indicated class a centered selection satisfies
$\norm{x_Z-x}_2\le2\norm{Z-x}_2$. Density follows as in
Proposition~\ref{prop:allface}. This selection procedure supplies no
effective stopping criterion for the nested limits.
\end{proof}

\subsection{Finite tests for nonconvex selections and recovery}\label{sec:garrays}
This subsection assumes additive bidders, independent across bidders, each with a positive continuous joint density on its own box.
Here the grids preserve integrality even with real endpoints.
Write physical coordinates as $t=a+Wz$ with $z\in[0,1]^d$ and
diagonal $W>0$. Let $H=\max W_{ij}$ denote the largest interval
width and $K$ bound one and the absolute endpoints. Use upper
corners of the normalized mesh $h=1/b$. With exact primitives use
the true endpoints and cell probabilities. For a rational calculation
choose increasing rational endpoint pairs within $\xi_b\downarrow0$
of the true ones, and positive rational product masses such that
the cellwise constant density has total variation distance at
most $v_b\to0$ from the actual normalized law. Use certified
approximations as in Theorem~\ref{thm:box}. For exact primitives
set $\xi_b=0$ but retain the histogram error $v_b$.
Compute physical grid points $\tilde t$ from the chosen endpoints.
Allow slack $2m\xi_b$ in the support inequalities and in
$U_i\le(\tilde t_i-\tilde a_i)\cdot X_i$, retaining $U_i\ge0$
and exact capacity. Grid charges are $\tilde t_i\cdot X_i-U_i$.

\setcounter{proposition}{12}\begin{proposition}[Weighted finite obstructions and selection]\label{prop:garrays}
The statements of Theorem~\ref{thm:gap} and
Proposition~\ref{prop:selectdet} hold with these weighted polytopes.
Add $m\xi_b+(2mK+\lambda)v_b$ to the penalized grid maximum
and the same correction at $\lambda=0$ to the deterministic maximum.
Use any converging certified lower bounds $L_k$ for revenue.
The center and dyadic-cell objectives are integrals under the true
law. The grid problems use the histogram masses. The change of measure
costs at most the oscillation of each bounded objective times $v_b$.
Finite rational tests use rational enclosures for all error terms
and lower certificates, with vanishing rounding error.
For other laws the family of inequalities in \eqref{eq:gaptest}
depends on $(n,m)$ and the supplied enclosures of the law.
\end{proposition}
\begin{proof}
Sample common uniform offsets in normalized coordinates as in
Section~\ref{sec:transfer}. Keeping the utilities, the true physical
differences change by at most $2\xi_b$ per coordinate at the
approximated grid. The upper utility inequality holds with the
stated slack since the sampled coordinate lies below the true
upper corner. Total revenue drops by at most $m\xi_b$, using
capacity. For the sampled fields before changing the prices,
the per-profile objective ranges from $-mK-\lambda$ to $mK$ by
lower-corner normalization. Integrating against the step density
therefore costs at most $(2mK+\lambda)v_b$. No lottery indicator
changes. This proves the corrected upper tests.

For the reverse limit in Theorem~\ref{thm:gap} sample each bidder
axis from its own grid law. The arrays are still separately
exchangeable. Their type marks converge in distribution to the
corresponding marginals. Constraints pass to the limit by closedness
since the slack vanishes. The conditional-support and fixed-seed
steps use these same marginals in the singleton disintegrations.
Positivity of the densities permits the same all-report restoration
by Lemma~\ref{lem:boxrestore}, including the integral case.
The fractional indicator is lower semicontinuous, so the upper
limit, attainment and slope arguments give exactly \eqref{eq:cost}.
Each corrected maximum bounds the continuous value from above and
converges to it, giving both the infimum identities and the gap test.
For Proposition~\ref{prop:selectdet}, on aligned dyadic grids the
extra objectives are bounded and unchanged on average under the
common offsets except for the vanishing change of measure.
Their limiting discontinuities are confined to cell boundaries of
probability zero. Thus the same nested difference quotients and
finite rational quadratic tests work. The resulting dyadic integrals
determine the normalized fields almost everywhere. Dividing by each
cell probability gives the means for restoration, since dyadic
differentiation applies under the true law too.
\end{proof}

\subsection{A two-sided deterministic bound for any number of bidders}\label{sec:tilt}

For two goods it is possible to compute the continuous deterministic
value to prescribed accuracy. The difficulty is a menu with a premium
for buying both goods. Rounding both reports up can switch a buyer
between the two singletons. Rounding the \emph{difference} of the two
values on its own grid avoids this problem.

\setcounter{theorem}{4}\begin{theorem}[Two goods, including bundle premiums]\label{thm:tilt}
Let $b\ge2$, $h=1/b$, $w=1-h$ and
\[
 G_b=\{(ih,jh):1\le i\le b,\ 2\le j\le b\}.
\]
For iid uniform draws from $G_b$, let $T_b$ be the supremum of
deterministic revenue over feasible posted menus with nonnegative
prices and a unique maximizing bundle at every report, including
the empty option at zero. Prices may depend on all rivals. This
rational number is computable by finite arithmetic. Then
\[
 w^n T_b-\tfrac92nhw^{n-1}\ \le\ \detv_{n,2}\ \le\ w^nT_b+2(1-w^n).
\]
The interval has length at most $13n/(2b)$. There is a deterministic
all-report auction earning at least the lower endpoint. In particular
$\Delta_{n,2}$ is a computable real, uniformly in $n$.
\end{theorem}
\begin{proof}
For each $r\in G_b$ use the open cell
\[
 t=(r_1-a,r_2-a-d),\qquad 0<a,d<h .
\]
The cell lies in the unit square. Its first coordinate and the
difference $t_1-t_2$ determine $r$ by rounding the former up and
the latter down to multiples of $h$. These disjoint cells each
have area $h^2$ and their union $U$ has area $w$.

\paragraph{Upper bound.}
Restrict a normalized deterministic auction to points in these
cells by drawing one pair $(a,d)$ per bidder, common to all its grid
reports. Keep the utilities and allocations. This adds $(a,a+d)$
dotted with each chosen bundle to its payment and preserves all
comparisons. Conditional on the rivals' shifts, every original
own menu has at most four distinct bundles. Its tie set is contained
in finitely many lines. The independent own shift has a density,
so all the sampled choices are strict simultaneously almost surely.
One may omit unchosen bundles. Averaging gives the bound on $U^n$,
and total revenue outside is at most two per profile.

\paragraph{Finite calculation.}
Enumerate the physically feasible assignments. For each bidder and
rival vector take as nodes the used bundles and $\varnothing$.
For each grid report $r$ assigned $A$, include every edge $B\to A$,
$B\ne A$, with length $r\cdot(\one_A-\one_B)$. Strict comparisons
require $p_A-p_B$ strictly below this length. Add weak edges
$A\to\varnothing$ of length zero for nonnegativity at nonempty
nodes. All nodes are reachable from $\varnothing$. Strict feasibility
is equivalent to positive length of every simple directed cycle.
Indeed every cycle contains a strict edge. Conversely positive cycle
lengths are at least $h$. Shorten all strict edges by $\xi$, where
$0<\xi\le h/4$. There are at most four nodes, so no negative cycle
results. Shortest distances from $\varnothing$ now give nonnegative
strictly implementing prices. At $\xi=0$ the distances give the
componentwise largest weak prices, and they are approached as
$\xi\downarrow0$ since simple paths suffice. This computes the
supremum, retaining only assignments that pass the strict test.
Price any missing nonempty bundle at three.

\paragraph{Lifting the prices.}
First take any strict grid menus. If any rival lies outside $U$,
offer this bidder only the empty option. Otherwise round the rivals to their
cell representatives and use the bidder's corresponding grid menu,
with the following change. Write its singleton prices as $P,B$
and its bundle price as $C$. Set $D=P-B$ and
\[
 \delta=h(\lfloor D/h\rfloor+1)-D,\qquad
 (P',B',C')=(P+\delta,B,C+\delta).
\]
Thus $0<\delta\le h$. For almost every $t$ in the cell at $r$, the new
choice is a subset of the old choice at $r$. Indeed if the new choice
is both goods, its strict comparisons with the singletons and empty
hold at $r$ under the old prices. For the first singleton, $r_1>P$
and $r_1-r_2>D$ because $t_1-t_2>D+\delta$ and $0<d<h$.
For the second, $r_2>B$ and $r_1-r_2\le D$ because
$t_1-t_2<D+\delta$. An equality in this last comparison cannot make
the first singleton the unique old choice. This proves the inclusion.
If one bidder lies outside $U$, only that bidder can receive anything.
Thus capacity holds almost everywhere. Lemma~\ref{lem:restore} supplies
all-report deterministic choices. Equivalently, within a cell take
any limiting choice from its interior avoiding ties. This still lies
in the old bundle. Off $U$ break ties in a fixed order.

\paragraph{Revenue loss.}
Fix the rival representatives. Compare the grid menu to its lift
over the bidder's \emph{whole} own square. This counts payments even
when this bidder alone is outside $U$. Extend the grid menu to the
missing row $r_2=h$ using any maximizing bundles, whose payments
are nonnegative. Let $u$ be the old menu utility on $\R^2$. The
new utility at $t$ is $u(t-\delta e_1)$, at most $u(r)$ at the
ordinary coordinatewise upper corner $r$ of the square mesh box
containing $t$. Thus, for comparing revenue to this full grid, it
suffices to bound the loss of expected allocated value.

For a fixed other coordinate $s$, the old threshold for item one is
\[
 \theta_1(s)=\min(P,C-s)+(s-B)_+ .
\]
It is monotone, in one direction or the other, since its two breakpoints
are $C-P$ and $B$. The analogous formula holds for item two.
The right grid sum for $x\mathbf1_{x>\theta_j(s)}$, allowing arbitrary
decisions at equality, exceeds the integral by at most $h$, by
monotonicity in $x$ and range at most one. The integral is monotone
in $s$ with range at most $1/2$, costing at most another $h/2$.
Over both items the full grid allocated value therefore exceeds the
continuous old value by at most $3h$. Under the toll the first
threshold rises by $\delta$, costing at most $\delta$ in expected
first value. For the second item the integral in its own coordinate
is translated in the other coordinate by $\delta$, costing at most
$\delta/2$ by cancellation on the overlap. This gives a total bound
$9h/2$. The old full grid sum dominates $w$ times the original
conditional grid average. Integrate over the rival cells of mass
$w^{n-1}$ and sum over bidders.

To attain the stated bound directly, let $\xi\downarrow0$ in the
maximizing assignment. Each shortest distance is eventually affine
in $\xi$, with integer slope. Thus the floor in the toll formula
is eventually constant on each slice. Use the limiting lifted prices.
Off the finitely many own tie lines on each slice, the chosen bundle
is eventually unchanged. Bounded convergence preserves the revenue
bound and the subset property there. The same all-report convention
applies. All prices and the cells are rational. The last assertion
now follows from Theorem~\ref{thm:main}.
\end{proof}

For example, if $L\le\opt_{n,2}\le H$ is any certified interval, then
\[
 \max\{0,L-w^nT_b-2(1-w^n)\}
 \le\Delta_{n,2}\le H-w^nT_b+\tfrac92nhw^{n-1} .
\]
Computing a real gap to any precision does not decide exact equality.
The finite enumeration is exponential even in the number of grid
profiles. No claim is made that it can resolve a gap of the scale
of the numerical examples below at practical cost.

\setcounter{corollary}{2}\begin{corollary}[A cubic bound on lottery frequency]\label{cor:cubic}
Every auction of revenue $R$ satisfies
$R\le A_b+mn b^m\rho$ for the original grid in arbitrary dimensions.
For two goods and $b\ge2$,
\[
 R-\detv_{n,2}\le\frac{13n}{2b}+2n b(b-1)\rho .
\]
Consequently every $\epsilon$-optimal auction for two goods satisfies
\[
 \rho\ge\frac{(\Delta_{n,2}-\epsilon)_+^3}{780n^3}.
\]
\end{corollary}
\begin{proof}
Normalize and take the common offsets. For each bidder mark a
rival grid vector if \emph{any} sampled own report there gives that
bidder a fractional allocation. Offer only the empty option on
marked slices. This preserves all other comparisons and frees capacity.
On the original grid the expected fraction of rival vectors marked
for each bidder is at most $b^m\rho$ by the union bound. Each
discarded payment is at most $m$, proving the first assertion.

On the tilted grid this fraction is at most $b(b-1)\rho/w^n$,
since the sampled profile law averaged over the grid is uniform
on $U^n$. On unmarked slices the retained choices are strict almost
surely. Indeed, even in the original randomized menu all occurrences
of the same integral bundle have the same price by the incentive
comparisons. Ties among these at most four options including the
free empty bundle lie on finitely many lines, avoided by the
independent own shift. Thus
\[
 R\le w^nT_b+2(1-w^n)+2n b(b-1)\rho .
\]
Apply Theorem~\ref{thm:tilt}. For $\gamma=\Delta_{n,2}-\epsilon>0$
take $b=\lceil13n/\gamma\rceil$. Then $\gamma\le2$ and
$b(b-1)\le(13n/\gamma+1)13n/\gamma\le195n^2/\gamma^2$ even for
$n=1$. Since $13n/(2b)\le\gamma/2$, rearranging proves the claim.
\end{proof}

\setcounter{corollary}{3}\begin{corollary}[How far the probabilities must be from zero or one]\label{cor:intensity}
For two goods put
$\nu=\E\sum_{i,j}\min(x_{ij},1-x_{ij})$. If an auction of revenue
$R$ has $\gamma=R-\detv_{n,2}>0$, then
\[
 \nu\ge\frac{\gamma^3}{800000n^2}.
\]
In particular $\gamma$ in this bound can be replaced by
$(\Delta_{n,2}-\epsilon)_+$ for an $\epsilon$-optimal auction.
\end{corollary}
\begin{proof}
Normalize first, which only increases revenue. Round each entry
to one if strictly above $1/2$, and to zero otherwise. This preserves
capacity. At a fixed rival vector write $f$ for the original
utility and $p_S=\max_t(t(S)-f(t))$ for each of the four binary
options, with $t(S)=\sum_{j\in S}t_j$. If $S$ is the rounded choice
at $t$ and $e_i(t,z)=|x_i(t,z)-\one_S|_1$, support implies
\[
 0\le f(t)-(t(S)-p_S)\le e_i(t,z),\qquad
 p_i(t,z)\le p_S+e_i(t,z).
\]
Indeed apply support at $t$ to every candidate in the maximum
defining $p_S$. If every sampled own choice at fixed rivals
uniquely maximizes among these four planes after rounding, use
the prices $p_S$ plus the common offset dotted with the bundle,
losing at most $e_i$ per kept report. On discarded slices offer
only the empty option.

Fix $b\ge4$, $h=1/b$. Keep just the tilted
cells with representatives $(ih,jh)$ for
$2\le i\le b-1$ and $3\le j\le b-1$. Every sampled type is at
least $h$ from the boundary. Write $U'$ for their union,
$w'=(1-2h)(1-3h)$ for its area and $T'_b$ for the corresponding
strict grid value. The lift in Theorem~\ref{thm:tilt} applies unchanged,
extending the old menu to all missing grid rows and columns with
nonnegative payments in the revenue comparison. Thus
\[
 (w')^n T'_b\le\detv_{n,2}+\tfrac92 nh .
\]

\paragraph{A bound along a diagonal.}
Fix a bidder and rivals. Write $e(t)=e_i(t,z)$ and
$\sigma=\int_D e(t)\,dt$. Suppose
$\sigma<h^2/64$, $t\in U'$ and $e(t)\le1/16$. Let $S$ be the
rounded bundle. Reflect the coordinates outside $S$ by $x\mapsto1-x$
so the vertex $\one_S$ becomes $c=(1,1)$. Denote the reflected
point by $r$ and the function $f(x)-x(S)+p_S$ in reflected coordinates
by $F$. It is convex, nonnegative, nonincreasing and $F(c)=0$,
since $x(S)-f(x)$ is maximized at $\one_S$. Write $-\beta(y)$
for the supporting slope of $F$ obtained from the auction.
Then $0\le\beta_j\le1$, $\sum_j\beta_j(r)=e(t)$, and the
distance integrand after reflection is
$E(y)=\sum_j\min(\beta_j(y),1-\beta_j(y))$.

Put $a=r+(h/4)c$, $u=r+(h/2)c$ and $v=(u+c)/2$.
The support at $r$ gives $F(r)-F(u)\le h/32$. For any $y$ in the
rectangle $[a,c]$ such that $F(y)\ge F(u)-h/16$,
the support at $y$ gives
\[
 (h/4)\textstyle\sum_j\beta_j(y)
 \le\beta(y)\cdot(y-r)\le F(r)-F(y)\le 3h/32 .
\]
Thus $E(y)=\sum_j\beta_j(y)$ there.

Put $l=v-a$ and take a coordinate $j$ where $l_j$ is smallest.
For $0\le s\le h/4$, the segment from $a+s\mathbf e_j$
to $v+s\mathbf e_j$ lies in $[a,c]$, where $\mathbf e_j$ denotes
a unit vector. It starts coordinatewise below $u$ and ends above
$v$. The drop in $F$ is at least $F(u)-F(v)\ge F(u)/2$ by
convexity. Count only the initial drop of
$\min(h/16,F(u)/2)$, where the preceding bound applies.
In the parametrization $a+s\mathbf e_j+q l$, $0\le q\le1$, the
Jacobian is $\norm{l}_\infty$ and the negative derivative along
$q$ on the counted part is $\beta\cdot l\le\norm{l}_\infty E$
almost everywhere. Integration gives
\[
 \sigma\ge(h/4)\min(h/16,F(u)/2),\qquad F(u)\le8\sigma/h ,
\]
the latter since $\sigma<h^2/64$.

Along the diagonal segment from $r$ to $u$, monotonicity of supporting
slopes gives $\sum_j\beta_j\le\sum_j\beta_j(r)\le1/16$.
Consequently, writing $\omega=r_2-r_1$,
\[
 F(r)\le 8\sigma/h+J(\omega),\qquad
 J(\omega)=\int_{x:(x,x+\omega)\in D} E(x,x+\omega)\,dx .
\]
These line integrals are needed only almost everywhere. For a fixed
ordered pair $S,A$ of distinct bundles, let
$M=t(A)-p_A-t(S)+p_S$ be the binary advantage of $A$.
It is at most $F(r)$ since the binary planes lie below $f$.
As $r=(x,x+\omega)$ varies, $M$ decreases with slope of magnitude
$|A\mathbin{\triangle}S|\ge1$. Hence the set of these reports
rounding to $S$ with $M>8\sigma/h$ has area at most
$\int J(\omega)\,d\omega=\sigma$. Indeed at fixed $\omega$ its $x$-length
is at most $J(\omega)$.

\paragraph{Discarding slices.}
Discard a bidder's rival slice if
$\sigma\ge h^2/64$. On the rest discard it if any sample has
$e>1/16$, if any pair of binary planes at any sample differ by
at most $8\sigma/h$, or if a competing bundle beats the rounded
bundle by more than $8\sigma/h$. On retained slices the rounded
assignment is strictly implemented.
For a fixed rival vector the near-tie test has probability at most
$96\sigma/h^2$ over the own shift. Each contrast vector $(k_1,k_2)$ is nonzero with entries in $\{-1,0,1\}$. Modulo $h$ the
contrast takes the same value at every sampled own report, and this common residue is uniform
on $[0,h)$ over the own shift, since one of the two shift coefficients $k_1+k_2,k_2$ equals
$\pm1$. As $16\sigma/h<h$, some sample lies within $8\sigma/h$ of a tie with probability at
most $16\sigma/h^2$. Apply a union bound over the six pairs.

The fraction discarded, averaged over shifts and rival grid vectors,
weighted by $(w')^n$ and summed over bidders, is at most
\[
 (64+16+96+12)\nu/h^2 .
\]
Indeed the first and third bounds follow by integrating $\sigma$
over the restricted rival domain. For the other two, use at most
$h^{-2}$ own samples, Markov's inequality for $e$, and the area
bound for the twelve ordered pairs. The weight cancels the
conditioning on the cells. Each discarded payment costs at most
two, and retained reports cost at most $\nu$. Consequently
\[
 \gamma\le 2(1-(w')^n)+\tfrac92nh+(1+376h^{-2})\nu
 \le15nh+377h^{-2}\nu .
\]
Take $b=\lceil30n/\gamma\rceil$. Since $\gamma\le2$,
$4\le b\le32n/\gamma$ and $15nh\le\gamma/2$, giving
$\nu\ge\gamma^3/(754\cdot32^2 n^2)$ as claimed.
\end{proof}

The variance cost $\int\sum_{ij}x_{ij}(1-x_{ij})$ used in
Theorem 5 of Atashbar (2026a) lies between $\nu/2$ and $\nu$. Hence the
cubic estimate gives an explicit lower bound on that cost as well.

\setcounter{proposition}{5}\begin{proposition}[A limit of common representative rounding]\label{prop:noquant}
Let $m\ge3$, $V=(1/2,3/4)^m$, and let $q:V\to[0,1]^m$ be measurable
with finite range and $\norm{q(t)-t}_\infty\le1/64$. Consider all
menus selling either singleton $i$ or singleton $j$ at prices
$d_+,(-d)_+$, respectively, with $|d|<1/3$ and
$d\notin(q_i-q_j)(V)$. It is impossible to lift every such menu to
fixed prices on $V$ with the empty option still free, so that both
singleton prices stay below $1/2$
and almost every chosen bundle is contained in the old choice at
$q(t)$.
\end{proposition}
\begin{proof}
Both old and new choices must be nonempty. For each pair $i,j$
all values of $q_i-q_j$ lie in $(-1/3,1/3)$. Test one cutoff $d$
in each gap between successive values. Up to null sets each test
$q_i-q_j>d$ must agree with the comparison of $t_i-t_j$ to the
new price difference, since a nonempty subset of a singleton equals
that singleton. Consequently $q_i-q_j=f_{ij}(t_i-t_j)$ almost
everywhere for a finite-valued step function $f_{ij}$. Taking
$a=t_1-t_2$, $b=t_2-t_3$ gives
\[
 f_{12}(a)+f_{23}(b)=f_{13}(a+b)
 \quad\text{for almost every }(a,b)\in I^2,\qquad I=(-1/12,1/12).
\]
Indeed every such pair admits an interval of middle coordinates
$t_2$ in $V$, so the linear change of variables and Fubini apply.
Averaging over $b\in I$ gives a continuous version of $f_{12}$ on
$I$, since the integral on the right has continuously moving endpoints.
A continuous function with finite essential range on an interval is
constant. This contradicts $|f_{12}(a)-a|\le1/32$ almost everywhere
on $I$.
\end{proof}
The obstruction concerns a single representative map independent
of the menu and the subset requirement. It does not preclude other
deterministic approximations.

\subsection{Two goods on unequal supports}\label{sec:gentilt}
This subsection assumes additive bidders, independent across bidders, each with a positive continuous joint density on its own box.
Here we extend the deterministic approximation and the two lottery
bounds without imposing regularity of the virtual values. The grid must
use a common step in the \emph{physical} values of the two goods.
Rescaling each interval to unit length separately would change the
direction of a tie between the singletons.

For this subsection let $[a_{ij},u_{ij}]$ be the physical intervals,
$W_{ij}=u_{ij}-a_{ij}$, $W=\max W_{ij}$,
$K=\max(1,\max|a_{ij}|,\max|u_{ij}|)$ and
$0<l\le f_i\le M$ for the physical two-coordinate densities.
Take $0<h<\min W_{ij}/5$, set $b_{ij}=\lfloor W_{ij}/h\rfloor$
and use for bidder $i$ the representatives
\[
 r=a_i+h(k,j),\qquad 2\le k\le b_{i1}-1,\quad 3\le j\le b_{i2}-1.
\]
Assign the open tilted cell $t=r-(v,v+d)$, $0<v,d<h$, to $r$.
The cells are disjoint and their points are at distance at least
$h$ from every boundary face. On each cell take a constant
$0<c_{ir}\le\inf_{\rm cell} f_i$ within $\eta_h$ of that infimum,
where $\eta_h\to0$. The Lipschitz remark takes $\eta_h=h$.
Give the representative mass $h^2c_{ir}$ and write $s$ for the
product of the resulting total masses over bidders. These
\emph{unnormalized} weights give the objective $T_h$ of the strict
deterministic grid problem of Theorem~\ref{thm:tilt}, with
$p_S\ge a_i(S)=\sum_{j\in S}a_{ij}$ in place of $p_S\ge0$.
This is the lower-corner normalization. Subtract $a_i(S)$ from
prices and $a_i$ from own types in each feasibility test.
The cycle and shortest-path calculation then applies verbatim.
Only the objective must use the original prices. In particular
one may take rational lower weights with certified density bounds,
and the finite maximum of the limiting price objectives is evaluable
to arbitrary precision with computable endpoints. For a finite
implementation one may replace each $b_{ij}$ by any certified integer
with $W_{ij}/h-2<b_{ij}\le W_{ij}/h$, avoiding a floor test on
a possibly integral real number.

\setcounter{proposition}{13}\begin{proposition}[A weighted deterministic interval and lottery bounds]\label{prop:gentilt}
Put $J_h=192KnMW h$ and $\Gamma_h=4K(1-s)+J_h$. Then
\[
 T_h-2K(1-s)-J_h\ \le\ \detv_{n,2}\ \le\ T_h+2K(1-s).
\]
The lower bound is attained or exceeded by a deterministic rule.
For any auction put $\gamma=\rev-\detv_{n,2}$ and
$\nu=\E\sum_{ij}\min(x_{ij},1-x_{ij})$. Then
\[
 \gamma\le\Gamma_h+\frac{2Kn}{lh^2}\rho,\qquad
 \gamma\le\Gamma_h+K\left(1+\frac{376}{lh^2}\right)\nu .
\]
In particular $\Gamma_h\to0$ for continuous densities.
\end{proposition}
\begin{proof}
The product of the cell densities, taken as zero elsewhere,
defines a submeasure of the prior with mass $s$. The absolute
total normalized charge is at most $2K$ by capacity and
$a_i\cdot x_i\le p_i\le t_i\cdot x_i$. Restrict to the submeasure
and sample the common independent tilted shifts of
Theorem~\ref{thm:tilt}, one per bidder. Integrating the shifted
grid sums gives exactly the restricted integrals before the
nonnegative offset increment in payments. The strict-choice
argument of that theorem gives the upper bound.

For absent bundles omit the option or use a prohibitive price above $2K$.
For the lift, keep the same outside-cell and tie conventions.
With $D$ the old singleton price difference, round
$D-(a_{i1}-a_{i2})$ to the next strictly higher multiple of $h$
and add the increase to prices containing the first item.
The subset proof is unchanged after subtracting lower endpoints.
A strict old grid choice can change under the lift only if
two distinct old menu planes, evaluated at $t$, differ by at most
$4h$. Indeed moving from $r$ to $t$ changes any pairwise
contrast by at most $3h$ and the toll costs at most $h$.
Each of six tie strips has area at most $8hW$, by slicing
in a coordinate with contrast coefficient $\pm1$. On their
union the individual charge loss is at most $4K$, and elsewhere
there is no loss. Fixing rival cells, integrating against the
own submeasure, then summing gives $J_h$. The omitted mass costs
at most $2K(1-s)$ even with signed values. Pass to the limiting
strict prices as in Theorem~\ref{thm:tilt}. The area omitted per
bidder is at most $9Wh$ by the counts of rows and columns, including
the optional one-step reduction in each. Each cell has sup-norm
diameter at most $2h$, so uniform continuity gives $s\to1$.

For the first lottery bound normalize, which can only increase
revenue. Discard a bidder's rival slice if any sampled own report
has a fractional award to that bidder. Every retained integral
choice is strict among the integral options almost surely, by the
independent own shift. At fixed rivals the probability of a discard
is at most the area of own fractional reports divided by $h^2$,
by a union bound over disjoint tilted cells. This area is at most
the own probability divided by $l$. Integrating the rival
submeasure and charging $2K$ per discarded bidder gives the result.
The identical argument in $m$ dimensions with ordinary coordinate
cells of volume $v_i$ on the upper-corner grid of
Section~\ref{sec:garrays} at true endpoints, own cell weights
$v_ic_{ir}$ with $0<c_{ir}\le\inf_{\rm cell}f_i$, product mass $s_b$,
lower-corner normalization $p_S\ge a_i(S)$, $l_m=\min_i\inf f_i$, and
$A_b^-$ the best deterministic grid objective with these unnormalized
weights, gives
\[
 \rev\le A_b^-+mK(1-s_b)
           +mK\rho\sum_i(l_m v_i)^{-1}.
\]

For the second lottery bound use Corollary~\ref{cor:intensity}'s
rounding and binary prices $p_S=\max_t(t(S)-f(t))$, writing $f$
here for conditional utility. They satisfy $p_S\ge a_i(S)$,
$p_\varnothing=0$. At a report rounding to $S$ the retained
payment loss is at most $K e$, where
$e=|x_i-\one_S|_1$, since $p_S\ge t(S)-f(t)$.
Use $\sigma=\int e(t)\,dt$ in physical area at fixed rivals.

We spell out why the geometric discard test there still has its
original constants. Reflect coordinates outside $S$ in their
interval midpoints, so that $t(S)-f(t)$ is maximized at the
reflected upper corner $c$. For the reflected report $r'$ use
$a'=r'+(h/4)\mathbf1$, $u'=r'+(h/2)\mathbf1$ and $v'=(u'+c)/2$.
These points and the translated segments in the diagonal argument
remain in the box because $c-r'\ge h\mathbf1$.
The reflected deficit is convex, nonincreasing with slopes in
$[-1,0]$, and vanishes at $c$. No rescaling has occurred.
Thus the support, Jacobian and line integral bounds in
Corollary~\ref{cor:intensity} give the same area bound $\sigma$
per ordered pair for a rounded choice beaten by more than
$8\sigma/h$ when $e\le1/16$, $\sigma<h^2/64$.
The diagonal parameter still has contrast slope of magnitude at
least one. The common residue modulo $h$ in the near-tie test
is merely translated by a fixed lower-corner contrast and stays
uniform. Consequently for each fixed rival vector the probability
of discarding the slice is at most
$(64+16+96+12)\sigma/h^2$ by those four tests. Integrating against
the rival submeasure and summing gives at most $188\nu/(lh^2)$.
Each discarded slice loses at most $2K$ and the retained losses
total at most $K\nu$. Adding the same two deterministic comparison
errors proves the last inequality.
\end{proof}

If the physical densities are $L$-Lipschitz in the sup norm, then
$1-s\le nh[9MW+(2L+1)W^2]$. Put
\[
 C=\max\left\{\frac{6K}{\min(1,\min W_{ij})},
       4Kn[9MW+(2L+1)W^2]+192KnMW\right\}.
\]
For $0<\gamma\le2K$ use $h=\gamma/(2C)$ to obtain
\[
 \rho\ge\frac{l\gamma^3}{16KnC^2},
 \qquad \nu\ge\frac{\gamma^3}{8K(1+376/l)C^2}.
\]
These cubic constants use the additional Lipschitz bound.
For continuous densities the displayed bounds with $\Gamma_h$
still give positive quantitative witnesses at every positive gap.

\subsection{A bound for any number of goods under bundle discounts}\label{sec:submod}
Suppose that for each bidder and rival report the menu lists every
bundle, with nondecreasing nonnegative prices $P$, $P(\varnothing)=0$,
and
\[
 P(S\cup T)+P(S\cap T)\le P(S)+P(T).
\]
For two goods this last condition is the usual bundle discount. Write
$B,B_b$ for the supremum revenues from such deterministic menus in the
continuum and on the original grid of Section~\ref{sec:alg}. Then
\[
 B_b-m[1-(1-1/b)^{nm}]\le B\le B_b .
\]
These grid values are rational finite tests. One can cap prices at
$2m$ since truncation from above preserves monotone submodularity
and affects no maximizing option. Enumerate feasible assignments
and solve the linear menu inequalities. For the upper bound the
common offset adds a nonnegative additive function to each menu,
preserving the assumptions.

In both domains these prices correspond to supermodular own utility.
For two types take their winning bundles. At the coordinatewise maximum
and minimum of the types, test the union and intersection of the
bundles respectively. Adding gives the supermodular inequality.
Conversely, for deterministic supermodular utility $f$ with minimum
zero, the canonical price of $S$ is $|S|-f(t^S)$, where $t^S$ has
coordinates one on $S$ and the domain minimum elsewhere. This follows
from the coordinate slope bounds. These prices are nondecreasing and
submodular, and the winning bundles retain their prices.

For the lower bound, round rivals up, retain the old menu, and choose an
inclusion-minimal maximizing bundle at the actual own type $t$.
If $t\le q$ and $S,T$ maximize at $t,q$, respectively, submodularity
gives
\[
 [t(S\cap T)-P(S\cap T)]+[q(S\cup T)-P(S\cup T)]
 \ge [t(S)-P(S)]+[q(T)-P(T)]+(q-t)(S\setminus T),
\]
where $t(A)=\sum_{j\in A}t_j$. Thus $S\cap T$ also maximizes at $t$,
so a minimal $S$ is contained in every such $T$. This proves capacity
against the grid outcome at the rounded profile. If $t<q$ strictly in
every coordinate, the inclusion holds for every $S$. Hence almost
everywhere the actual charge to bidder $i$ dominates the old charge
with its own rounded report lowered by $1/b$ in every coordinate,
whenever that report stays on the grid. Averaging loses at most the
old revenue on profiles having some coordinate equal to one, which
is at most the claimed error since total charges never exceed $m$.

\subsection{Can a deterministic auction be optimal for two bidders and two uniform goods?}\label{sec:detopt}
Take two additive bidders, two goods and four independent values uniform on
$[0,1]$. Can an auction without lotteries earn as much as every truthful
auction, lotteries included? The question is equivalent to asking whether the
best deterministic revenue equals the optimal revenue, because a best
deterministic auction exists (Proposition~\ref{prop:selectdet}).

\paragraph{What was known.}
If the auction treats the two bidders alike, the answer is no. Every
bidder-symmetric optimal auction uses lotteries on a set of positive
probability (Theorem 67 of Atashbar, 2026a, with computer-assisted steps).
This does not settle the general case. Exchanging the bidders at random turns
any optimal auction into a symmetric one, but the mixture can contain
lotteries even if the original auction has none. Appendix~\ref{app:reserve}
drops the symmetry assumption. It shows that a deterministic optimum would
charge more than $2/3$ for a good alone whenever the rival values that good
above $2/3$, and at least $(4-\sqrt2)/3$ for the pair.

\paragraph{Notation.}
Fix one of the two goods as the first good and one bidder $i$, with rival $j$.
Let $P_i(t,r)$, $B_i(t,r)$ and $C_i(t,r)$ be the prices offered to $i$ for the
first good alone, the second good alone and the pair when the rival's values
are $t$ for the first good and $r$ for the second. Put
\[
 q_i(t)=\esssup\{x:\ P_j(x,y)<t\},
\]
the largest value $x$ of bidder $i$ for the first good at which the rival is
offered that good for less than $t$. The \emph{pure menu} at $t$ is the best menu for a
single buyer who may not be given the first good at reports $(x,y)$ with
$P_j(x,y)<t$, with the second good unrestricted. It describes the offers against a
rival with a low value for the second good.
Write $H_i(t)$ for the bundle price of the pure menu at $t$ just above $2/3$, and
$U_i$ for the limit of $H_i(t)-q_i(t)$ as $t$ falls to $2/3$. This is the limiting
price of adding the second good. All statements about prices hold up to sets of measure zero.

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{theorem}{14}\begin{theorem}[Conditions on a deterministic optimum]\label{thm:detopt}
Let two additive bidders have independent uniform values on $[0,1]$ for two
goods. Items 1 to 4 assume that a deterministic auction earns the maximum
expected revenue among all dominant-strategy truthful, ex post individually
rational auctions, lotteries included. They do not assume that the bidders are
treated alike.
\begin{enumerate}
\item \emph{Just above two thirds.} There is $\eta>0$ such that, for either good
taken first and for both bidders,
\[
 q_i(t)=t\quad\text{and}\quad P_i(t,r)\ge t
 \qquad\text{for almost every }\tfrac23<t<\tfrac23+\eta,\ 0<r<1 .
\]
Moreover $\min(U_1,U_2)<1/2$ for either good taken first.
\item \emph{Up to one half.} Put $G(k)=5/6+3k^2/4$. There is one nondecreasing
function $K$ on $(0,1/2]$, the same for both bidders and both choices of first
good, such that the pure menu at $s$ charges
\[
 \tfrac23,\qquad G(K(s))-K(s),\qquad G(K(s))
\]
for the first good, the second good and the pair.
\item \emph{Low prices.} There are constants $\kappa<2/3$ and $\beta>1/2$ such that
$P_i(t,r)<1/2$ is possible only if $t\le\kappa$, $r>\beta$ and $B_i(t,r)>2/3$. In
particular every price of a good alone is at least $1/2$ whenever both values of
the rival are below $\beta$.
\item \emph{Floors at all reports.} There are constants $\tfrac{15}{32}\le a<\tfrac23$ and
$\tfrac{4-\sqrt2}{3}<c<\tfrac{109}{96}$ such that, for both bidders and almost every $(t,r)$,
\[
 P_i(t,r)\ge\min(t,a),\qquad B_i(t,r)\ge\min(r,a),\qquad C_i(t,r)\ge\min(t+r,c).
\]
\end{enumerate}
Items 5 and 6 hold for every optimal auction, with or without lotteries.
\begin{enumerate}\setcounter{enumi}{4}
\item \emph{Both bidders receive goods.} With probability greater than
$122/10^6$ both bidders receive positive expected quantities and the larger of
the two sums of values exceeds $3/2$. With $4/3$ in place of $3/2$ the
probability exceeds $0.00371$.
\item \emph{Unequal quantities.} Fix a bidder and a good. Let $d$ be the
positive part of the difference between this bidder's probabilities of receiving
that good and the other good. The integral of $d$ over the profiles at which
the rival values that good above $2/3$, and both goods together above $4/3$,
exceeds $1/50000$. If the auction is deterministic, this integral is the
probability that the bidder buys that good alone at such a profile.
\end{enumerate}
Item 7 assumes neither optimality nor symmetry.
\begin{enumerate}\setcounter{enumi}{6}
\item \emph{A revenue ceiling under price conditions.} Fix the first good and
suppose that a deterministic, dominant-strategy truthful, ex post individually
rational auction, with prices normalized as in Appendix~\ref{app:detopt},
satisfies for both bidders and almost every rival report $(t,r)$
\begin{gather*}
 P_i,B_i\ge\tfrac13,\qquad C_i\ge 0.86192,\\
 t>\tfrac23\Rightarrow P_i\ge\tfrac23,\qquad
 r>\tfrac23\Rightarrow B_i\ge\tfrac23,\qquad
 t,r<\tfrac23\Rightarrow P_i,B_i\ge\tfrac{15}{32},\\
 t>\tfrac23\Rightarrow C_i\ge\tfrac{109}{96},\qquad
 \bigl(t>\tfrac23,\ C_i-B_i<\tfrac23\bigr)\Rightarrow C_i\ge\tfrac76 .
\end{gather*}
Then its revenue is at most
\[
 \frac{61017344880033675584}{69578470195200000000}<0.87695727 .
\]
This is less than $0.87697798291547$, a lower bound for the revenue of the feasible auction of
Appendix~\ref{app:lower}.
\end{enumerate}
\end{theorem}
\begin{proof}
Item 1 is Corollary~\ref{F:identityproved}, which rests on Corollary~\ref{F:halflocal}; the price bound is
(F.1) in Theorem~\ref{F:main}, with $q_i(t)=t$. Item 2 is Theorem~\ref{F:fourhalf}. Item 3 is
Corollary~\ref{F:enlarged}. In item 4, $a$ is the lowest price of a good alone at rival values below $2/3$. The first two
bounds are Theorem~\ref{F:diagK}, and $a$ has the stated range by Lemmas~\ref{lem:discountlow} and~\ref{F:fundsquare}.
The bound for the pair is Theorem~\ref{F:limitprice} with $c=d_*$, where the range of $d_*$ is given by
Theorem~\ref{F:paircap} and by $d_*=G(K(a))$ with $K(a)>(2-\sqrt2)/3$ from Lemma~\ref{F:fundsquare}. Item 5 is
Theorem~\ref{F:splitcharge}, item 6 is the first bound of Theorem~\ref{F:imbalance}, and item 7 is
Theorem~\ref{F:conditional-ceiling}. Items 1 to 4 also use the results of
Appendix~\ref{app:reserve} and of Atashbar (2026a) that are cited in
Appendix~\ref{app:detopt}. The integer and rational computations
are named there as well.
\end{proof}

\paragraph{How the pieces fit.}
Item 7 is the source of item 1. If the two limits $U_1$ and $U_2$ were both at least
$1/2$, a deterministic optimum would meet every price condition of item 7. Its
revenue would then be below that of an auction that is known to be feasible. So one limit
is below $1/2$, and a comparison of the two bidders' offers then forces both schedules to equal $t$ just
above $2/3$. Near the value one, Theorems~\ref{F:reverseforce} and~\ref{F:quadprice} give further
restrictions of the same kind as item 6.

\paragraph{What remains open.}
The question at the start of this section is open. We construct no optimal deterministic auction and exclude none. So we
do not know whether every optimal auction must use lotteries when the bidders may be treated differently. A deterministic optimum would have to
violate, on a set of positive area for at least one bidder and one choice of first good, at least one
of the comparisons
\[
 P_i(t,r)\ge t\quad(t>\tfrac23),\qquad C_i(t,r)\ge t+r
\]
(Corollary 66 of Atashbar, 2026a). Item 1 gives the first comparison only just above
$2/3$, and item 4 gives weaker forms of both. It leaves rival values farther above $2/3$, and the bundle comparison at arbitrary reports. The
pure menus in item 2 solve a problem with one prohibition, whereas a rival who can also buy the
second good or the pair imposes more. The number in item 7 bounds revenue only under its
price conditions. It is not an upper bound for all deterministic auctions. A feasible deterministic auction described in
Section~\ref{F:sec:computer} earns more than $0.87697466$ and violates the last two conditions.

\section{How accurately can we recover allocations and payments?}\label{sec:accuracy}
\subsection{Stability and a finite error test for unregularized rules}\label{sec:diameter}
There is a way to certify allocation and payment accuracy without
assuming a rate for vanishing regularization. Write $\mathcal O$ for
the optimal allocation set in $L^2$, and $P_b$ for the normalized
grid polytope in Section~\ref{sec:alg}, including $0\le U_i\le t\cdot Y_i$.
For integers $k,b\ge1$ and the lower certificates $L_k$ above put
\[
 B_{k,b}=\max_{A,A'\in P_b}
 \left\{\norm{Y_A-Y_{A'}}_{2,b}^2+
 k\big(\rev_b(A)+\rev_b(A')-2L_k\big)\right\}.
\]
The norm uses uniform grid weights. This is a rational finite test,
since a convex objective on a polytope has a maximizing vertex.
Any certified lower bound can replace $L_k$ in an individual test.

\setcounter{theorem}{5}\begin{theorem}[Diameter and effective recovery]\label{thm:diameter}
For any two feasible normalized auctions with allocations $x,x'$
and revenue deficits $e,e'$,
\[
 \norm{x-x'}_2^2\le B_{k,b}+k(e+e'),\qquad
 \max_{x,x'\in\mathcal O}\norm{x-x'}_2^2
 =\inf_{k,b} B_{k,b}=\lim_{k\to\infty}\lim_{b\to\infty}B_{k,b}.
\]
Consequently uniqueness up to null sets is equivalent to
$\forall r\ge1\ \exists k,b\ge1\ B_{k,b}<2^{-r}$.
When unique, the unrestricted allocation and normalized payments
admit a terminating search for any prescribed $L^2$ accuracy.
\end{theorem}
\begin{proof}
Sample both auctions with the same offsets. Their mean squared
difference is unchanged on average, and both expected revenues
weakly increase. This gives the bound.

For fixed $k$ let $B_k$ be the continuous supremum of the same
expression. Offsetting gives $B_k\le B_{k,b}$. Apply the array
argument of Theorem~\ref{thm:gap} to a maximizing sequence of grid pairs,
recording the two auctions as marks on the same profile. Each
conditional support now satisfies both sets of comparisons, and the
same auxiliary seeds are used for both rules. The one-profile
objective is bounded and continuous. The limiting expectation is
therefore an average over feasible continuous pairs. This proves
$\lim_b B_{k,b}=B_k$ and attainment.

Taking an optimal auction twice gives $B_k\ge2k(\opt-L_k)$.
Since $\norm{x-x'}_2^2\le 2m$, the deficits of a maximizing
continuous pair sum to at most $2m/k$. Apply the paired array
argument again along a subsequence realizing the upper limit as
$k\to\infty$. Almost every resulting pair is optimal in both
components, since neither revenue can exceed $\opt$ and both have
mean $\opt$. Also $k(\opt-L_k)\to0$ by \eqref{eq:value}. Thus the
limsup is at most the mean squared distance of these optimal
pairs. Every such distance is bounded by every $B_{k,b}$, which
proves the equalities and attainment.

For the truthful continuous lift at stage $j$ the revenue deficit
is at most $e_j=\delta_j+E(h_j,L^{\rm smooth}_j)+m\tau_j/2$.
Its squared distance to \emph{every} optimal allocation is bounded
by $B_{k,b}+ke_j$. If the diameter is zero, search first for
$k,b$ and then for $j$ to make this bound as small as desired.
The same tests remain valid with several optima, without a claim
of arbitrary precision in that case.
\end{proof}

\paragraph{From allocation error to payment error.}
For $0\le\tau\le1$ compare a feasible normalized pair $(y,f)$ to
any $F_\tau$ optimizer $(x,u)$, with $e=V_\tau-F_\tau(y,f)$.
For every $0<c<1/(m+1)$,
\begin{equation}\label{eq:paymenterror}\tag{14}
 \norm{f-u}_2\le
 \sqrt{\frac{mc\,e}{1-(m+1)c}}+
 \sqrt m\,c^{-m/2}\norm{y-x}_2.
\end{equation}
The payment error is at most this bound plus
$\sqrt m\norm{y-x}_2$. To prove it, use the fee
$l=f_i(c\one,z)$ on each bidder's rival slice, simultaneously
for all bidders. For $l>0$ the slope $q$ there is nonzero.
The weighted-sum argument in Proposition~\ref{prop:excl} gives
$\Pr(q\cdot T\ge c\sum_jq_j)\ge1-c$.
Hence $f_i(T,z)\ge l$ with at least this probability by support.
Replacing $f_i$ by $(f_i-l)_+$ increases conditional revenue by
at least $[1-(m+1)c]l$ by \eqref{eq:boundary}. The operation only
reduces allocations, so it weakly reduces the quadratic penalty.
Integrating gives $\sum_i\E_z f_i(c\one,z)\le e/[1-(m+1)c]$.
In particular $u_i(ct,z)=0$ for all $t$ on almost every rival slice.

Integrate the utility difference along $s\mapsto st$ from $c$
to $1$. The initial term $f_i(ct,z)$ lies in
$[0,f_i(c\one,z)]\subset[0,mc]$. The derivative term is
$t\cdot(y_i-x_i)(st,z)$ almost everywhere, by absolute continuity
and support. Its $L^2$ norm over profiles and bidders is at most
$\sqrt m\,s^{-m/2}\norm{y-x}_2$ by change of variables.
Integrating over $s\in[c,1]$ gives at most
$\sqrt m\,c^{-m/2}\norm{y-x}_2$, and $f_i(ct,z)^2\le mc\,f_i(c\one,z)$ bounds the initial term.
The triangle inequality proves \eqref{eq:paymenterror}. This completes
the payment assertion in Theorem~\ref{thm:diameter}. At fixed positive
$\tau$ the same bound with $\norm{y-x}_2\le\sqrt{2e/\tau}$ is
unconditional.

\paragraph{What the least-norm selection requires.}
Even if there are multiple optima, a single real number controls a
modulus for this selection. Put $J=\norm{x^\dagger}_2^2$. Then
\[
 \norm{x_\tau-x^\dagger}_2^2\le
 J-\frac{2(V_0-V_\tau)}{\tau},\qquad
 J=\lim_{\tau\downarrow0}\frac{2(V_0-V_\tau)}\tau .
\]
The inequality is strong concavity tested at $x^\dagger$.
The quotient lies between $\norm{x_\tau}_2^2$ and $J$, proving
the limit. Thus $J$ has computable lower bounds increasing to it
by \eqref{eq:value} and the fixed-penalty bounds. Computable upper
bounds converging to $J$ are necessary and sufficient for
$L^2$ computability of this selection. Necessity follows by
continuity of the norm with a known bound. Sufficiency follows
from the displayed inequality and \eqref{eq:Ltwo}, or by using the
truthful lift with its additional allocation error
$\sqrt{2(\delta+E)/\tau}$. This equivalence does not supply the
missing upper bounds in full generality.
For general laws no method can always supply them. For the density of Theorem~\ref{G:smooth} the least-norm rule posts the largest
optimal price, which is not a computable number. For the uniform law the question stays open.

The same distance proof works for the deterministic class with two
goods. Use integral grid pairs, and for the lower bound use
Theorem~\ref{thm:tilt} at resolution $2^k$. This error is $O(n2^{-k})$,
so its product with $k$ tends to zero. The deterministic lift there
replaces the regularized lift, and the fee argument preserves
integrality. Thus one can also recover the best deterministic
two-good rule in mean square with a stopping test if it is unique.

\paragraph{A closed test in one dimension.}
For $n=m=1$ use the exact lower bound $1/4$, achieved by price $1/2$
and proved optimal in the next section. On the grid the allocation
is any increasing vector in $[0,1]^b$. Its least implementing
utility at $t_j=j/b$ is $b^{-1}\sum_{i<j}x_i$ by adding adjacent
constraints and using monotonicity to verify all constraints.
The resulting revenue is linear, so the paired convex maximum
is attained at two threshold vectors. With $j$ initial zeros,
the revenue is $g(j)=(j+1)(b-j)/b^2$, and two such vectors have
squared distance $|j-l|/b$. By symmetry the two maximizations
separate into $\max_j(kg(j)\pm j/b)$, with total constant
$-k/2$. The continuous vertices are $(b-1)/2\pm b/(2k)$.
At $b=k^2$ both are half-integers, and at least one nearest integer of each lies in $[0,b]$, so
completing the squares gives $B_{k,k^2}=3/(2k)$.
The accompanying \prog{code/stability.py} checks this formula and
implements the general rational test for tiny grids.

\paragraph{An unconditional finite stability guarantee.}
For $0<\sigma<\tau$ adding the strong concavity gaps for each
optimizer tested at the other gives
\[
 \norm{x_\sigma-x_\tau}_2^2
 \le \frac{\tau-\sigma}{\tau+\sigma}
 \big(\norm{x_\sigma}_2^2-\norm{x_\tau}_2^2\big).
\]
Consequently at most $m/\epsilon^2$ disjoint successive index
intervals along the regularization schedule can each contain
two allocations more than $\epsilon$ apart. A finite certificate
also follows. Prescribe $\epsilon>0$ and take the initial index
large enough that all stage allocation errors
$\sqrt{2(\delta_j+E_j)/\tau_j}$ are at most $\epsilon/4$.
For any increasing chain of more than $4m/\epsilon^2$ consecutive
windows, one window has endpoint squared norms of the regularized
optimizers differing by strictly less than $\epsilon^2/4$.
Find such a window by approximating the finitely many endpoint
norms in parallel. All truthful lifts in it are then within
$\epsilon$ of each other. The window lengths can be prescribed
as any computable function of their starting indices.
This guarantee controls finite windows even in the absence of
uniqueness. It does not certify distance to the limit.

\subsection{Recovery under uniqueness only among symmetric rules}\label{sec:symdiam}
The least-norm selection is symmetric. Thus even in the presence of
asymmetric optima a weaker uniqueness hypothesis can suffice.
Let $G$ permute bidders and, simultaneously across bidders, goods.
Write $\mathcal O_G$ for its fixed points in $\mathcal O$.
In the definition of $B_{k,b}$ restrict the grid rules to be
$G$-equivariant, but allow additive slack $2m/b$ in every incentive
comparison, keeping all other constraints. Add to this finite maximum
the correction
\[
 2m(1+k)p_b,\qquad p_b=n\binom m2/b+\binom n2 m!/b^m,
\]
and denote the result by $C_{k,b}$.
\setcounter{proposition}{6}\begin{proposition}[Symmetric diameter]\label{prop:symdiam}
For symmetric normalized rules the distance bound of
Theorem~\ref{thm:diameter} holds with $C_{k,b}$ in place of $B_{k,b}$.
Moreover
\[
 \sup_{x,x'\in\mathcal O_G}\norm{x-x'}_2^2=\inf_{k,b}C_{k,b}.
\]
Hence the same finite search recovers $x^\dagger$ and its normalized
payments to any $L^2$ accuracy if $\mathcal O_G$ is a singleton.
Use the group average of the truthful lift in this search.
\end{proposition}
\begin{proof}
Use everywhere symmetric versions by group averaging. For every
orbit of a grid type with distinct coordinates, sample one uniform
point in its representative cell and transport the choice to the
orbit by permutations. Use independent draws across orbits, the grid
point itself for repeated coordinates, and the same table for both
rules and all bidders. The stated slack covers the two rounding
errors. Unless coordinates repeat or two bidders have types in the
same orbit, sampling gives the correct independent cell laws.
The exceptional grid probability is at most $p_b$ by a union bound.
Payments weakly increase on rounding back up. The distance and
revenue part of the test before subtracting $2kL_k$ lies between
zero and $2m(1+k)$, proving the bound.

As $b\to\infty$, the largest grid revenue with this slack has
limsup at most $\opt$ by the array proof of Theorem~\ref{thm:gap},
since the slack vanishes. For each $k$ take $b_k\ge k$ large enough
that this revenue is at most $\opt+k^{-2}$ and $p_{b_k}\le k^{-2}$.
Consider maximizing grid pairs. Since $C_{k,b_k}\ge0$ and the distance
term is bounded, both revenues tend to $\opt$. The penalty contribution
has limsup at most zero by $k(\opt-L_k)\to0$.

We show the limiting mean squared distance is bounded by the
symmetric supremum. Use a subsequence realizing its limsup. Sample
one iid sequence of sorted grid types, obtained by sorting uniform
draws. At all ordered tuples of distinct indices record the sorted
types and the two rules for \emph{every} choice of a coordinate
permutation separately at each slot. This is a jointly exchangeable
array. Pass to a limit as in Theorem~\ref{thm:gap}, now using
Theorem 7.22 of Kallenberg (2005): one common function uses independent
uniform seeds indexed by unordered subsets of the indices, including
the empty set. Repeated-index tuples may be filled with a dummy mark.
As before, a sorted type depends only on its singleton and global
seeds, with its conditional law fixed. Generate the singleton from
the sorted actual report and an auxiliary uniform, using the same
map in every slot. Select the recorded orientation of each actual
report, unique almost surely. This restores uniform reports.
The resulting pair $F(v,r)$ uses a global seed and one auxiliary
seed $r_S$ per nonempty bidder subset $S$. Its equivariance under
$G$, permuting the subset seeds along with bidders, holds almost
surely, since the corresponding equalities hold between the marked
entries and are closed. Its expected revenues are both $\opt$.

To avoid breaking symmetry by freezing seeds, color the sorted
types by a finite dyadic partition. For each nonempty $S$ and
ordered list of colors on $S$ use a separate independent uniform
in a finite table, keeping the global seed. Use the indicated entry
as $r_S$. At every profile the seed law is unchanged. In a unilateral
comparison all entries without the deviator are unchanged, and
each draw still belongs to the conditional support from
Theorem~\ref{thm:gap}. Thus almost every table gives two feasible rules
up to null sets, and both are optimal by their mean revenues.
This remains true for any absolutely continuous change of table law.

Give each \emph{multiset} of colors an independent uniform base.
Use its value plus a separate independent uniform jitter in
$[0,\eta]$ modulo one at each table entry with that multiset.
For $\eta>0$ the joint law is absolutely continuous. Average each
resulting optimal rule over $G$. On profiles with distinct colors
the bases at different subsets are independent, and before jitter
they are transported exactly by permutations. As $\eta\downarrow0$
the jittered outputs on these profiles converge in mean square
to the unjittered ones, by approximating $F$ in $L^2$ by continuous
functions and using the unchanged product seed marginals there.
The unjittered outputs on this event are already equivariant.
Thus the expected squared distance of the symmetrized optimal
pairs tends on that event to the original limiting contribution.
The complement has vanishing probability as the coloring is refined,
since sorted uniform types are atomless. Each symmetrized pair
is bounded in squared distance by the asserted supremum, proving
the reverse inequality.
\end{proof}

\setcounter{corollary}{4}\begin{corollary}[Orbit denominators and asymmetric lotteries]\label{cor:orbitgap}
Let $g=n!m!$, $\A_g=\{q\in\A:gq\text{ has integer entries}\}$
and $d_g(Z)=\norm{\operatorname{dist}(Z,\A_g)}_2$,
using pointwise Euclidean distance.
At stage $j$ put $a_j=\sqrt{2(\delta_j+E_j)/\tau_j}$ with
$E_j=E(h_j,L^{\rm smooth}_j)$.
Every $e$-optimal auction, including asymmetric ones, with lottery frequency $\rho$ satisfies
\[
 d_g(X_j)\le a_j+\sqrt{C_{k,b}+k(m\tau_j/2+e)}
                +\sqrt{m\rho/g}.
\]
Thus the frequency is at least $g/m$ times the squared positive
part of the left side minus the first two terms. In particular
\[
 \Delta_{n,m}\ge
 \left(\frac{(d_g(X_j)-a_j)_+^2-C_{k,b}}{k}
             -\frac{m\tau_j}{2}\right)_+ .
\]
If the symmetric optimum is unique and lies outside $\A_g$ on a
set of positive probability, some such finite bound is positive.
\end{corollary}
\begin{proof}
Normalize the auction and let $\bar y$ be its group-averaged
allocation. At a fixed profile, independently round each of the
$g$ relabeled allocations to an integral outcome with its prescribed
marginals. Their average lies in $\A_g$ and has mean $\bar y$.
Independence adds the squared errors of the summands in expectation.
A summand $q$ contributes $\sum_{ij}q_{ij}(1-q_{ij})$, at most $m$
and zero for integral $q$. Integrating and dividing by $g^2$ gives
$d_g(\bar y)^2\le m\rho/g$. By \eqref{eq:Ltwo},
$\norm{X_j-x_{\tau_j}}_2\le a_j$. The symmetric rule
$x_{\tau_j}$ has deficit at most $m\tau_j/2$.
Apply Proposition~\ref{prop:symdiam} to it and $\bar y$, and use
the triangle inequality. Setting $\rho=0$ proves the gap bound.
The quantity $d_g(X_j)^2$ is a finite rational computation.
For the last claim first make $C_{k,b}$ small, then let $j$ increase
using $d_g(X_j)\to d_g(x^\dagger)$.
\end{proof}

The distance bound of Proposition~\ref{prop:symdiam} and the inequalities of
Corollary~\ref{cor:orbitgap} apply to any subgroup of the bidder and good permutations, with its
own size $g$ and its own equivariance constraints. The common sampling table still respects the
subgroup and the same upper bound on exceptional probability works. The equality in
Proposition~\ref{prop:symdiam}, and hence the last claim of the corollary, holds for every such
subgroup. The color table built from multisets is invariant under all bidder and good
permutations, so the unjittered outputs are equivariant under any subgroup over which the grid
rules are equivariant.

\paragraph{Counting fractional reports within an orbit.}
A complementary estimate uses all slot counts.
Adjoin the seller $q_{0j}=1-\sum_i q_{ij}$ to each item and define
\[
 h_g(q)=1-g^{-1}\min_j\sum_{i=0}^n\lfloor gq_{ij}\rfloor .
\]
This is the least possible fractional proportion among $g$
feasible allocations averaging to $q$, without incentives.
Indeed every fully integral summand uses one slot per item,
and there are at most $\sum_i\lfloor gq_{ij}\rfloor$ usable
slots for item $j$. Conversely, use this minimum number of
slots for every item across the same initial summands, and
divide the residual masses equally among the remaining ones.
In particular $\rho\ge\int h_g(\bar y)\,d\mu$.
For $r>0$ let $h_{g,r}$ replace every floor argument $gq_{ij}$
by $g(q_{ij}+nr)$ and clip the answer below at zero.
This bounds $h_g(q')$ from below whenever $|q'-q|\le r$,
including the seller coordinate by summing errors.
Markov's inequality gives the finite test
\[
 \rho\ge\int h_{g,r}(X_j)\,d\mu
 -r^{-2}\left(a_j+\sqrt{C_{k,b}+k(m\tau_j/2+e)}\right)^2.
\]
For a unique symmetric optimizer and $e=0$, these bounds certify
every value strictly below $\int h_g(x^\dagger)\,d\mu$.
Indeed, for fixed $r$, except on a set of vanishing probability
$|X_j-x^\dagger|\le r$, so the integrand dominates
$h_{g,2r}(x^\dagger)$. Let $j$ grow, take the infimum of
$C_{k,b}$ and then send $r$ to zero.

\subsection{Recovery for heterogeneous bidders}\label{sec:gdiam}
This subsection assumes additive bidders, independent across bidders, each with a positive continuous joint density on its own box.
Use the notation and grid polytopes of Section~\ref{sec:garrays}.
\setcounter{proposition}{14}\begin{proposition}[Weighted diameter and orbit tests]\label{prop:gdiam}
Take $L_k$ with $k(\opt-L_k)\to0$. Use the weighted grid pair
maximum defining $B_{k,b}$ in Theorem~\ref{thm:diameter}, with the
preceding relaxed polytopes, and add
\[
          2km\xi_b+(2m+4kmK)v_b .
\]
With this substitution the conclusions of that theorem hold.
In the search use $e_j=\delta_j+E_{g,j}+2\Xi_j+m\tau_j/2$.
Let $G$ be any group of maps that permute bidders and apply one
common permutation of goods to all bidders, and that preserve the law
and the endpoints. For the symmetric test take endpoint and mass
approximations respecting $G$, impose equivariance and enlarge the
incentive slack to $2m(\xi_b+Hh)$. Add to the same correction
\[
           (2m+4kmK)p_b,
\]
where $p_b$ is the weighted grid probability that some bidder has
two equal normalized coordinate indices or two bidders have the same
sorted list of normalized indices. Then
Proposition~\ref{prop:symdiam} holds for $G$ and
Corollary~\ref{cor:orbitgap} applies with $g=|G|$ and any certified
bound $a_j\ge\|X_j-x_{\tau_j}\|_2$ tending to zero.
\end{proposition}
\begin{proof}
For a pair the pre-rounding objective, apart from the constant
$-2kL_k$, has range of length at most $2m+4kmK$.
The common-offset proof just given thus yields the first correction.
The corresponding paired array proof for fixed $k$ is unchanged,
and the final diameter equality uses $k(\opt-L_k)\to0$.
For the group test sample one uniform within-cell position for
each distinct-coordinate sorted grid type and transport it to
the coordinate permutations as in Proposition~\ref{prop:symdiam}.
The physical rounding error accounts for the enlarged slack.
Outside the exceptional event the joint samples have the correct
independent uniform conditional positions under the step density.
On the event charge the range times its probability. We have
$p_b\to0$ since under the true bounded density these events have
vanishing probability, and the total variation errors vanish.

For clarity, exchangeability in the reverse proof does not require
the bidders to have the same law. In the joint array argument of
Proposition~\ref{prop:symdiam} draw the sorted normalized types
from the auxiliary iid uniform grid, and mark all the orientations
for both auctions. When evaluating expectations, weight the
randomly oriented one-profile mark by the step density relative
to uniform. This weight can be replaced by the true continuous
normalized density evaluated at the grid corner with an error
tending to zero in the mean of every bounded mark. Indeed its
$L^1$ error is at most $2v_b$ plus the modulus of continuity of
the density on mesh cells. The true weight is continuous in the
unsorted type, so passes through the weak limit. The auxiliary
uniform and true laws are equivalent. Thus the same color tables
give feasible rules, and their expected revenues and distances
under the true law are exactly the limiting weighted expectations.
The jittered tables converge in mean square on the distinct-color
event also under the true bounded density. Average only over $G$,
which preserves the prior and constraints. As in the original
proof the resulting optimal pairs achieve the limiting distance
in the supremum. The independent rounding of the $g$ summands
then proves the orbit inequalities.

For payment recovery, for any two normalized rules integrate
their utilities from $a_i+c(t_i-a_i)$ to $t_i$,
where $0<c<1$. With
$\kappa_g=\max_i(\max g_i/\min g_i)$ over the normalized bidder densities,
\[
 \|u-u'\|_2
 \le \sqrt n\,mHc+\sqrt m\,H\sqrt{\kappa_g}\,c^{-m/2}\|x-x'\|_2 .
\]
The first term bounds the difference of two numbers in $[0,mHc]$
on each slice. The second follows by the change of variable
$z_i\mapsto s z_i$ for $c\le s\le1$ and the density ratio bound.
For payments add $\sqrt m K\|x-x'\|_2$. First choose $c$ small
and then require a sufficiently accurate allocation.
\end{proof}

To implement the orbit test take, with the notation of
Section~\ref{sec:transferbox},
\[
 a_j=\sqrt{2(\delta_j+E_{g,j}+2\Xi_j)/\tau_j+2m\epsilon_j}
           +2m\rho_j .
\]
Here $\rho_j$ measures width error, distinct from lottery frequency.
The upper comparison in the proof of Theorem~\ref{thm:box} and the
triangle inequality give this bound. For a lower bound on $d_g(X_j)^2$,
compute it under the histogram, subtract $2m\epsilon_j$ and take the
positive part. The subtracted error bounds the change in the integral
of a function in $[0,2m]$. For effective searches take the group as
supplied, and approximate within its orbits by the same data.

The unnumbered estimates in Sections~\ref{sec:random} and~\ref{sec:accuracy}
use the unit-uniform grid. For other laws, the orbit counting test of
Section~\ref{sec:symdiam} holds with the corrected $C_{k,b}$, the $a_j$
above and a law-preserving $G$. Deterministic recovery holds with $h_k$
chosen so that $k\Gamma_{h_k}\to0$.

\section{Benchmarks and economic implications}\label{sec:bench}

\subsection{One good, including irregular bidders}\label{sec:ironing}
Throughout this section a score reduction identifies a minimizing
certificate. Minimizers of the dual need not be unique. The limiting
allocation is identified by optimality and the least-norm criterion,
without a claim that every numerical score sequence converges to the
displayed certificate.

\setcounter{theorem}{12}\begin{theorem}[The ironed scores]\label{thm:iron}
Suppose the bidders are independent and each has a continuous strictly
positive density on its own compact interval. Suppress the bidder index
and write $F,f$ for its distribution and density. In upper-tail
coordinates set
\[
 q=1-F(t),\quad R(q)=qF^{-1}(1-q),\quad
 \widehat R=\text{least concave majorant of }R,\qquad
 \bar\phi(t)=\widehat R'(q).
\]
Use the right derivative in the interior and inward derivatives at the
endpoints. Since $R$ is $C^1$, $\widehat R$ is $C^1$ on $(0,1)$, so the
convention matters only at $q\in\{0,1\}$. With
$\alpha_i=\delta_{a_i}\otimes\mu_{-i}$ and
$dM_i=G_i(1-F_i(t))\,dt\,d\mu_{-i}$, $G_i=\widehat R_i-R_i$, the
certificate $\Phi_i=\bar\phi_i\mu$ is minimizing in
Theorem~\ref{thm:boxdual} at every penalty $0\le\tau\le1$. At zero, sell to a highest strictly
positive score, breaking ties by fixed priority, and charge the winner
the infimum winning value holding rivals fixed. This recovers
Myerson's auction \cite{myerson}. Equal division of positive top ties
and withholding at zero give the least-norm selection.
\end{theorem}
\begin{proof}
At fixed rivals the two support inequalities imply monotonicity of
$x(t)$ and squeeze increments of $u$ between left and right sums of
$x$. Thus $u(t)=\int_a^t x(s)\,ds$ under normalization, and conversely
this identity implements any nondecreasing allocation. Fubini gives
expected revenue as the sum of expected raw scores times allocations,
where the radial formula becomes
\[
       \phi(t)=t-(1-F(t))/f(t)=R'(q).
\]
The concave envelope is obtained by maximizing $\E R(Q)$ subject to
$\E Q=q$. Compactness gives attainment. The upper boundary of the
convex hull of the graph lies on the graph or on a segment between
two contact points (intersect the hull with a supporting line).
Thus endpoints agree and each open gap is affine. The slopes are
bounded by the Lipschitz constant of $R$, by the chord formula.
The adjusted score is nondecreasing in type. With $G=\widehat R-R$,
integration by parts yields
\[
 \int_a^{a+w}(\bar\phi-\phi)x f\,dt
     =\int_a^{a+w}G(1-F(t))\,dx(t)\ \ge0.
\]
Endpoint choices have no effect. Taking $x$ to be a smooth test
derivative gives exactly \eqref{eq:balance}, with
$\Phi_i=\bar\phi_i\mu$, $\alpha_i=\delta_{a_i}\otimes\mu_{-i}$ and
$dM_i=G_i(1-F_i(t))\,dt\,d\mu_{-i}$.

For positive penalty the response $P_\tau(\bar\phi)$ is monotone in
each bidder's own score by adding the two maximizing inequalities when
just that score changes. At zero either stated convention is monotone
as well. All are constant on each open ironing interval for fixed rivals.
Thus the curvature slack vanishes; the participation slack vanishes by
normalization. Charging
$t x(t)-\int_a^t x(s)\,ds$ gives the critical price for a deterministic
winner, including the case of an always winning bidder. The pointwise
maximization bound is attained. At zero every optimal allocation
maximizes $\bar\phi\cdot q$ almost everywhere by
Theorem~\ref{thm:boxdual}. The equal split minimizes squared norm among
the maximizing vectors, by Cauchy--Schwarz on each positive tie, and it
is monotone and constant on ironing intervals, hence implementable.
In the regular case $G=0$. For the unit uniform the
score is $2t-1$.

This allocation is also optimal under Bayesian truthfulness with
interim participation in this independent one-good environment.
Indeed the same two comparisons now apply to interim allocations and
utilities. The lower endpoint utility is nonnegative. The raw score
calculation therefore gives an upper bound, and interim monotonicity
gives the same nonnegative ironing slack. Independence identifies the
expected virtual surplus of those interim allocations with that of the
actual allocation. Capacity bounds this by the same pointwise maximum,
already attained by the dominant-strategy rule.
\end{proof}

\paragraph{A smooth example in which ironing changes revenue.}
Take two independent bidders with the same decreasing upper-tail quantile
$Q(q)=6-11q+16q^2-8q^3$. Since $Q'(q)=-1/3-24(q-2/3)^2$, the density
$f(Q(q))=-1/Q'(q)$ is continuous and strictly positive on $[3,6]$.
The revenue curve is
\[
 R(q)=3q+9/32-8(q-1/4)^2(q-3/4)^2.
\]
Replace the middle half of the curve by the displayed affine part.
The replacement is tangent at both endpoints, and
$R''(q)=2-96(q-1/2)^2$ is negative on both outer intervals.
Any concave majorant dominates this chord, proving minimality.
The adjusted score is therefore $3$ on the middle half and $R'$ elsewhere.
It is positive except at $q=1$, where it vanishes.
With fair tie breaking, two reports in the middle half split the good.
Under the efficient rule each bidder wins with interim probability $1-q$.
In the ironed rule this probability becomes $1/2$ on the middle half,
whose average of $1-q$ is exactly $1/2$. Writing $\widehat R$ for the
majorant, optimal revenue is consequently
$2\int_0^1 (1-q)\widehat R'(q)\,dq=2\int_0^1\widehat R(q)\,dq=209/60$.
The efficient rule with normalized payments earns
$2\int_0^1R(q)\,dq=52/15$, a loss of $1/60$.

\subsection{One additive buyer and the transport dual}\label{sec:ddt}
Let $B$ be the closed physical box. The menu is equivalently a convex,
coordinatewise increasing utility $u$ with slopes in $[0,1]^m$, normalized
at $a$. Indeed supporting planes at interior differentiability points
recover the function by continuity. At a boundary take limits of such
planes, choosing measurably from the compact supporting slopes (one can
minimize their norm). The price at a report $t$ is $t\cdot x-u(t)$.

For a $C^1$ density $f$ on $B$, positive almost everywhere, use the signed measure
\[
 \sigma=\delta_a+(t\cdot n)f\,dS-( (m+1)f+t\cdot\nabla f)\,dt,
\]
where $n$ is the outward normal. Its mass is zero and
$\sigma(u)=u(a)+\int(t\cdot\nabla u-u)\,d\mu$ by slicing. This is the
transformed measure of Daskalakis, Deckelbaum and Tzamos \cite{ddt}.
The argument also applies whenever this functional is represented by a
finite measure with the same identity for Lipschitz convex utilities.

\setcounter{theorem}{13}\begin{theorem}[One-buyer scores and convex order]\label{thm:ddt}
Write $c(d)=\sum_j(d_j)_+$. If $\succeq_{\rm cx}$ denotes dominance
on continuous convex functions (Daskalakis, Deckelbaum and Tzamos use only
increasing convex functions; the stronger order gives the same value
because the optimal $\gamma$ is barycentric), the revenue optimum equals
\[
 \min_{\gamma\ge0,\ \gamma_1-\gamma_2\succeq_{\rm cx}\sigma}
       \int c(x-y)\,d\gamma
   =\min_{\pi\in\Pi(\sigma^+,\sigma^-)}
       \int c(x-\bar y(x))\,d\sigma^+(x),
 \qquad \bar y(x)=\E_\pi[Y\mid X=x].
\]
All measures are finite on the indicated compact spaces. Conditional
expectations use disintegration of the common mass. For a minimizing
$\pi$, push the vector $x-\bar y(x)$ uniformly along the segment
from $\bar y(x)$ to $x$, integrating against $\sigma^+$. The resulting
$\Phi$ is a minimizing score measure. Its density relative to $\mu$
on the ordinary part gives the adjusted virtual values.
\end{theorem}
\begin{proof}
For every feasible $\gamma$, $\sigma(u)\le\int(u(x)-u(y))\,d\gamma
\le\int c(x-y)\,d\gamma$. For each coupling $\pi$, the measure of
$(X,\bar y(X))$ is feasible by Jensen. To prove the reverse inequality
write the barycentric cost as
\[
 \sup_{q\in C(B,[0,1]^m)}\int q(x)\cdot(x-y)\,d\pi .
\]
Indeed choose the maximizing indicators of positive components and
approximate in $L^1(\sigma^+)$. This supremum is lower semicontinuous
on the compact coupling set, so the minimum is attained. Minimum and
supremum commute by convex minimax. Explicitly, below the minimum
a finite list of continuous fields suffices to exceed that level at
every coupling by compactness. Separate their compact convex set of
integral vectors from the lower orthant at that level. The separating
normal is nonnegative and can be normalized to give a mixture of
fields beating that level uniformly.

For a fixed continuous $q$, partition the two copies of $B$ into
small cells and put their masses at representatives $x_i,y_j$.
The minimum of the resulting discrete cost differs from the continuous
minimum by at most the common mass times the modulus of continuity
of the integrand at the mesh. Indeed one can project a coupling
or lift each cell pair by the product of its conditional marginals.
Finite transportation duality gives potentials with
$A_i+B_j\le q(x_i)\cdot(x_i-y_j)$ attaining that discrete cost.
Then
\[
        u(t)=\max_i\{A_i+q(x_i)\cdot(t-x_i)\}
\]
has legal slopes, $u(x_i)\ge A_i$ and $u(y_j)\le-B_j$. Its integral
against $\sigma$ exceeds or equals the discrete optimum up to a
vanishing mesh error by the common Lipschitz bound. Subtract $u(a)$,
which leaves this integral unchanged. Refinement proves the reverse
bound.

Finally take $\alpha=\delta_a$. Average the Taylor matrix
$(1-l)(y-\bar y)(y-\bar y)^\top\,dl$ at $\bar y+l(y-\bar y)$
against $\pi$, $0\le l\le1$. The linear terms cancel conditionally,
so $\int D^2f:dM=\int(f(y)-f(\bar y))\,d\pi$.
The segment formula for $\Phi$ proves \eqref{eq:balance}. Its cost
is at most the barycentric cost by the continuous-field supremum
formula. Weak duality forces equality.
\end{proof}

\setcounter{corollary}{11}\begin{corollary}[The finite-menu test]\label{cor:ddt}
Take a normalized menu with finitely many affine pieces, omitting
redundant pieces. Partition into their active cells $C$ by a fixed
tie convention. If $q$ is the allocation on $C$, the menu is optimal
if and only if
\[
 \int_C h\,d\sigma\le0
\]
for every continuous convex $h$ on $B$ weakly increasing in coordinates
where $q_j=0$, decreasing weakly where $q_j=1$, and unrestricted
otherwise. In particular pure bundling requires and suffices to have
the increasing test below the price and the decreasing test above it.
\end{corollary}
\begin{proof}
Subtract the cell's affine function from any alternative utility.
Its difference has the indicated properties. Sum over cells for
sufficiency. For necessity first take $h$ a maximum of finitely many
affine functions with the indicated slope signs. Add $\epsilon h$
to the chosen plane alone and maximize again. All new slopes are
legal for small positive $\epsilon$. Normalize by a constant.
Using $\sigma(B)=0$, the directional derivative of revenue is obtained
before normalization. Off ties the integrand is $h$ on the chosen
cell and zero elsewhere. Distinct indispensable planes cannot agree
on an entire boundary facet, since then one dominates the other on
the whole box. Thus ties are null for the volume and surface terms.
At the positive atom $a$ the derivative is at least the contribution
of any assigned maximizing branch. Bounded convergence and optimality
give the test. For general $h$ contract toward an interior point and
approximate uniformly by finite maxima of supporting planes. The
contracted functions have bounded slopes of the required signs on
the box and converge uniformly by continuity.

Constants force $\sigma(C)=0$. For an explicit score description repeat
the coupling proof for $\sigma|_C$ using slopes in $[0,1]^m-q$.
The test makes its minimum zero, so $x-\bar y$ is nonpositive at
$q_j=0$, nonnegative at $q_j=1$ and zero at $0<q_j<1$, coordinatewise.
The segments stay in the closed cells by convexity. Summing their
measures gives minimizing scores, since the shifted cost is
$c(d)-q\cdot d$ and the affine payment planes attain the resulting
bound. This also explains zero adjusted scores on fractional regions.
\end{proof}

\paragraph{Continuous densities without derivatives.}
The one-buyer score construction has an additional interpretation
when the density on the physical box is merely continuous and
strictly positive. Approximate it uniformly by positive normalized
polynomial densities, for example by Bernstein approximation after
affine rescaling and normalization. The uniform payment bound gives
$|V_0(f_k)-V_0(f)|\le mK\int|f_k-f|$. For each polynomial take the
minimizing segment scores and Taylor matrices just constructed.
The transformed signed measures themselves need not be bounded in
variation. The scores are bounded in variation by their objective
and signed totals, and the matrices by the quadratic test, as in
Theorem~\ref{thm:boxdual}. Any joint weak-star cluster point therefore
satisfies the balance with the true density, participation at $a$
and minimal cost by lower semicontinuity and weak duality.
This passage uses no derivative of the limiting density.

\paragraph{An asymmetric menu that forces randomization.}
For Example~2 of \cite{ddt}, let $(x,y)$ be uniform on
$[4,16]\times[4,7]$. The optimal utility is
\[
        u=\max(0,x/2+y-8,x+y-12).
\]
Here is a direct certificate with all measures multiplied by 36.
On the strip $4\le x\le8$ let $l=8-x/2$, $Z=\{y\le l\}$
and $A=\{y>l\}$ within that strip. On $Z$ put participation mass
$3\,dx\,dy$ plus $4$ times length on its left and bottom edges.
This totals $36$. Take ordinary scores zero on $Z$, $(0,3(y-l))$
on $A$, and $(2(x-8),y)$ on $x>8$. Add vertical score measure
$4(y-6)\,dy$ on the left face above $6$. The only nonzero curvature
measure is $M_{11}=P(x)\,dx$ on $y=7$, $4\le x\le8$, where
$P=(x-4)(8-x)^2/4$.

Indeed the volume divergence on the selling regions is three, and
the interface normal fluxes vanish. The vertical face contributes
$4f(4,7)-4\int_6^7 f(4,y)\,dy$ against a test gradient.
The remaining top-edge discrepancy is accounted for by
\[
 \int_4^8 P f_{xx}(x,7)\,dx
   =4f(4,7)+\int_4^8(3x/2-10)f(x,7)\,dx
\]
by two integrations by parts. These are exactly \eqref{eq:balance}.
The score cost is $(324+26+2)/36=88/9$, equal to
$(24\cdot12+8\cdot8)/36$ from the two paid regions.
Every normalized optimum vanishes on $Z$ by participation slack
and continuity (the smoothed utilities converge uniformly here).
On $A$ its vertical derivative must be one almost everywhere.
Integrating from $l$ gives $u=y-l$, forcing the horizontal
allocation $1/2$ on a set of probability $2/9$. Both derivatives
are one on the right strip, where continuity fixes the price.

\subsection{A continuum of lotteries for two truncated exponentials}\label{sec:gkexp}
The next application recovers Corollary~2 of Giannakopoulos and
Koutsoupias \cite{gkexp} (numbered as in arXiv:1510.03399v2), the case of two
goods with independent truncated exponential values. We give a direct proof of the mass inequalities
needed for the score construction.

\setcounter{proposition}{15}\begin{proposition}[Two truncated exponentials]\label{prop:gkexp}
One additive buyer has two independent values on $[0,1]$ with common
density $f(t)=\lambda e^{-\lambda t}/(1-e^{-\lambda})$,
$0<\lambda\le1$. Write
\[
 G(t)=\frac{\lambda t}{1-e^{-\lambda(1-t)}},\quad
 s(x)=G^{-1}(2-\lambda x),\quad
 h(x,y)=(3-\lambda x-\lambda y)f(x)f(y),\quad b(x)=f(1)f(x).
\]
Let $c=s(c)$. There is a unique $a\in(0,c)$ such that, for
$p=a+s(a)$ and $W=\{(x,y)\in[a,1]^2:x+y\ge p\}$,
\[
                    \int_W h=2\int_a^1 b.
\]
An optimal utility and hence a full payment and allocation rule are given by
\[
 u(x,y)=\max\{0,\ y-s(x),\ x-s(y),\ x+y-p\}.
\]
Use the gradient of any active branch, with fixed priority, and
subtract utility from reported expected value to obtain the payment.
\end{proposition}
\begin{proof}
The geometric series for $G$ gives $G'>\lambda$, $G''>0$ on $[0,1)$,
and $G$ increases from zero to infinity. Thus $s$ is strictly concave,
$-1<s'<0$, and the fixed point is unique. Direct integration gives
\[
                \int_{s(x)}^1 h(x,y)\,dy=b(x).
\]
Consequently the difference of the two sides of the price equation
decreases strictly as $a$ moves from zero to $c$. Indeed the two moving
coordinate boundaries each remove mass $b(a)\,da$ to first order,
cancelling the change on the right. The moving diagonal contributes
$-(1+s'(a))\int_a^{s(a)}h(x,p-x)\,dx$ to the derivative. At $c$
each column integral is at most $b(x)$ because $s(x)\le c$ for $x\ge c$.
At zero the difference is $1-\int_{x+y<s(0)} h$ since $\int h=1+2f(1)$.
With $q=\lambda s(0)\in(0,1)$ we have
$e^{-\lambda}=(1-q/2)e^{-q}$. Integrating by the sum $x+y$, this
difference times $(1-e^{-\lambda})^2$ is
\[
 e^{-q}\big[(1-q/2)^2e^{-q}-(1-q)^2\big]>0
\]
by $(1-q/2)e^{-q/2}>(1-q/2)^2>1-q$. This proves existence and uniqueness.

The branches are convex with legal slopes. Since $x+s(x)$ is increasing,
apart from boundaries the bundle branch sells on $W$. On
$A=\{x<a,\ y>s(x)\}$ the buyer gets item two for sure and item one
with probability $-s'(x)$, paying $s(x)-xs'(x)$. The transposed region
has the reversed allocation. Elsewhere the buyer pays and receives
nothing. Write $Z$ for that no-sale region.

To construct the scores we split the mass $h$ on $W$ between its two
coordinates. The share sent to a fixed column must integrate vertically
to $b(x)$ and the row share horizontally to $b(y)$. For measurable
$S,T\subset[a,1]$ put $F(S)=\int_S f$ and $B(S)=f(1)F(S)$. We claim
\[
              \int_{(S\times T)\cap W} h\le B(S)+B(T).
\]
Suppose the excess is positive. Adding all missing columns in
$[s(a),1]$ preserves positivity. Indeed, writing
$J(x)=\int_T (3-\lambda x-\lambda y)f(y)\,dy$, the violation implies
$\int_S (J(x)-f(1))f(x)\,dx>f(1)F(T)$. But
\[
 \int_S (J(x)-J(1))f(x)\,dx
 \le F(T)\lambda\int_0^1 (1-x)f(x)\,dx
 =F(T)(\lambda-1+f(1))\le F(T)f(1).
\]
Thus $J(x)\ge J(1)>f(1)$, and each added column meets every row of $T$.
We may now add all missing rows in $[s(a),1]$ by the same argument.

Let $l=s(a)$. Adding all remaining columns and rows simultaneously
cannot reduce the excess. For any missing column $x\in[a,l]$ count
its mass above $l$ and half its mass between $p-x$ and $l$.
The result is at least $b(x)$ because, after division by $f(x)$,
the shortfall above $l$ relative to $f(1)$ is
$\lambda(x-a)\int_l^1 f$, whereas the half share is at least
$(x-a)(3-2\lambda l)f(l)/2$. Here $f$ decreases and
$3-2\lambda l\ge2\lambda(1-l)$. The same accounting for rows
counts every new point at most once. This contradicts zero excess
on the full square.

For completeness partition $[a,1]$ dyadically. Each rectangle supplies
its mass in $W$ to its two incident interval nodes, one for each axis,
with capacities given by $B$. For every collection of rectangles
the displayed inequality on the unions of their projections bounds
supply by the sum of adjacent capacities. Max-flow min-cut therefore
routes all mass, saturating every interval. Split each rectangle's
mass proportionally. Along a weakly converging subsequence the two
shares still sum to $h\,{\bf1}_W\,dx\,dy$ and have the prescribed
marginals, by testing continuous functions approximated by interval
constants. Thus both have densities.

Write $w_2$ for the column share and $w_1$ for the row share.
Extend $w_2$ by $h$ on $A$, $w_1$ by $h$ on its transpose and both
by zero wherever still undefined. In \eqref{eq:balance} take
$M=0$, $d\alpha=h{\bf1}_Z\,dx\,dy$ and $d\Phi=(z_1,z_2)\,dx\,dy$,
where the adjusted virtual values are
\[
 \frac{(z_1,z_2)}{f(x)f(y)},\qquad
 z_1(x,y)=\int_0^x w_1(t,y)\,dt,\qquad
 z_2(x,y)=\int_0^y w_2(x,t)\,dt .
\]
Indeed the upper boundary fluxes are $b$, the lower ones vanish,
and the divergence is $h{\bf1}_{Z^c}$. Integration by parts proves
the identity, also for Lipschitz utility by slicing. Wherever $z_j>0$
the proposed rule awards item $j$ for sure, almost everywhere,
and $u$ vanishes on $Z$. Hence revenue equals the dual cost
$\int(z_1+z_2)$, proving optimality.
\end{proof}

\subsection{One additive buyer and uniform goods in any finite dimension}
\label{sj:one}
We derive the straight-jacket auction of Giannakopoulos and Koutsoupias \cite{gk}
and identify an ordinary minimizing score in \eqref{eq:balance}.
The result is due to Basford and Condorelli \cite{BC}; we give it in
score form.
We use the geometric arguments of Basford and Condorelli \cite{BC}
to prove the reduction, optimality and uniqueness here.
For more than 82 goods the sole additional input to this argument
is their geometric Theorem~6, specified below. For one through 82
goods the accompanying integer calculation supplies an independent
proof of the needed geometric input. The calculation concerns exact
volumes of polytopes, without discretizing the type distribution.

\paragraph{Result.}
Let $n=1$, let the $m$ values be independent uniform on $[0,1]$,
and put $M=m+1$. Set $p_0=0$. In increasing order of $r$ choose
the price $p_r$ from
\[
 \Pr\{x(I)\le p_{|I|}\ \text{for every nonempty }I\subseteq[r]\}
       =1-r/M,\qquad x(I)=\sum_{i\in I}x_i .
\]
The prices exist uniquely. For the full market put $q_r=\min(p_r,p_m)$.
The unique optimal normalized utility is
\[
 u_*(x)=\max_{J\subseteq[m]}\{x(J)-q_{|J|}\}.
\]
Deliver a maximizing set $J$ and charge $q_{|J|}$, breaking ties in
any fixed order. Thus the allocation selected by Theorem~\ref{thm:main}
agrees almost everywhere with this deterministic rule. In particular
$\Delta_{1,m}=0$ in this uniform setting. Revenue is
$\sum_J q_{|J|}|\Omega_J|$, with $\Omega_J$ the region where $J$
maximizes. We give the score formula below, including how its
zero-score ties are resolved by incentives.

\paragraph{Geometry of the purchased coordinates.}
For a nondecreasing list $a=(a_1,\ldots,a_j)$ of positive numbers
with partial sums $A_i$ and $A_0=0$, define
\[
 K(a)=\{y\ge0:y(I)\le A_j-A_{j-|I|}\ (I\subseteq[j])\}.
\]
Write $V(a)$ for its volume, $P(a)=jV(a_2,\ldots,a_j)$ for
the sum of its coordinate projection volumes and $D=V-P$.
The projection formula follows by setting the deleted coordinate
to zero. For the empty list use $V=D=1$, $P=0$.
Call the list feasible if every nonempty prefix has $D\ge0$,
and calibrated if all these deficiencies are zero.
Let $Q(a)$ be the volume of the face of maximal total $A_j$
measured by omitting one coordinate, with $Q(a_1)=1$.
This face is the convex hull of the permutations of $a$.
Indeed a linear functional is maximized on the face by matching
the ordered coefficients and entries, by summing the constraints
on the successive largest coordinates with weights equal to the
coefficient differences. For $K$ itself use the same rule with
zero in positions of nonpositive coefficients. This proves the
vertex descriptions by separation. In particular every point
is dominated coordinatewise by some point of the maximal face.
Also $Q>0$ for nonconstant lists, since differences of the
permutations then span the zero-sum subspace.

\paragraph{Line shares.}
We need two geometric facts. The feasible lists of a given length
form a convex set. If a feasible list has $D(a)=0$, then there
are measurable shares $w_i\ge0$ on $K$ summing to one almost
everywhere, with integral one on almost every fibre parallel to
axis $i$, for each $i$. Here and below a fibre is taken over
the projection of the body.

To prove both facts take $e>0$. On $K$ iterate from $G=0$ the map
\[
 G\longmapsto\frac{\sum_i\max\{G,\kappa_i(G)\}}{j+e},
 \qquad
 \kappa_i(G)(y)=
 \inf_{0<r\le\ell_i(y_{-i})}\left\{\frac er+
                   \int_0^1G(y_{-i},rs)\,ds\right\},
\]
inserting $rs$ in slot $i$. Each fibre is $[0,\ell_i]$ with
$\ell_i\ge a_1$, by the differences of consecutive caps.
The map contracts the uniform norm by a factor at most $j/(j+e)$
and preserves the bounds $0\le G\le j/a_1$ by testing $r=a_1$.
It preserves coordinatewise monotonicity, since fibres shorten
when the other coordinates grow. The iterates are jointly convex
in $(a,y)$ on their domain. Indeed the admissible triples $(a,y,r)$
are convex by the linear inequalities defining $K$, and the infimum
here is partial minimization of a jointly convex function.
All these properties pass to the fixed point. At fixed $a$ the
functions are Borel, being convex and continuous on each relative
face interior. Put $g_i=(\kappa_i-G)_+/e$. Then
$\sum_i g_i=G$, and each $g_i$ has integral one on its fibre.
The supremum of the prefix integrals of $\kappa_i-G$ is $e$ by
the infimum formula and bounded fibre length, and this integrand
is nonincreasing. Moreover $g_i(y)>0$ implies $G\ge G(y)/(1+e)$
everywhere along the same fibre, since $\kappa_i\le(1+e)G$.

The maximum $H_e(a)$ of $G$ is convex in $a$ because it is the
maximum over a finite list of vertices depending linearly on $a$.
For feasible $a$ we claim $\limsup_{e\downarrow0}H_e(a)\le1$.
Otherwise pass to a sequence on which every vertex value converges
and the largest limit is $h>1$. Take a maximizing limiting vertex
$v$ with as few positive coordinates as possible. Write $S$ for
their indices and $k=j-|S|$. Fixing them leaves exactly the body
$B$ of the first $k$ entries. This follows by adjoining $S$
to each constraint on the remaining coordinates and, conversely,
by bounding each mixed sum separately on the two lists.
Choose $0<\theta<1$ with $\theta^kh>1$. On $\theta B$ the
total integral of $G(v_S,\cdot)$ is at least
$\theta^k|B|G(v)$, whereas shares outside $S$ integrate to
at most $P(B)\le|B|$ since their full fibres on $B$ are
unchanged. This also holds at $k=0$ in dimension zero.
Thus after taking a subsequence some fixed $i\in S$ has positive
$g_i$ at $(v_S,\theta y_e)$ with $y_e\in B$. Setting coordinate
$i$ to zero there and using convexity gives
\[
 G(v)/(1+e)\le (1-\theta)G(v-v_i{\bf e}_i)+\theta H_e(a).
\]
The first term's function value must tend to $h$. The face
where all coordinates outside $S\setminus\{i\}$ vanish has a
vertex with limiting value at least this high, a contradiction.

Now $P(a)=\int_K G\le H_e(a)V(a)$. Applying this also at every
prefix of a convex combination proves feasibility by convexity
of $H_e$ and the upper limit just proved. If $D(a)=0$, take
a weakly convergent subsequence of $(g_i)$ in $L^2(K)$ as
$e\downarrow0$. The limits are nonnegative with sum at most one.
Fibre totals persist by testing against bounded functions of the
other coordinates. Their summed integral is $P(a)=V(a)$,
so their sum is one almost everywhere. Use these limits as $w_i$.

\paragraph{Volume formulas and geometric input.}
Write $V_k,D_k$ for prefix values, $Q_{ik}=Q(a_{i+1},\ldots,a_k)$,
and $V_0=D_0=1$. Use
\begin{align*}
 (j-1)Q_{0j}&=\sum_{k=1}^{j-1}\binom jk
       (kA_j/j-A_k) Q_{0k}Q_{kj}\qquad (j\ge2),\\
 jV_j&=\sum_{k=0}^{j-1}\binom jk(A_j-A_k)Q_{kj}V_k,\\
 dD_j&=\sum_{k=0}^{j-1}\binom jk Q_{kj}D_k(dA_j-dA_k).
\end{align*}
Indeed, at a binding cap on $j-k$ coordinates the face is the
product of the maximal face for the last $j-k$ entries and the
body for the first $k$, by the same adjoining argument as above.
On the maximal face itself the second factor must also have
maximal total. Partition into pyramids with apex the constant
mean on the maximal face and the origin on the whole body.
Using the sum on one block as a coordinate has unit Jacobian
when the remaining coordinates omit one entry per block.
The two heights in these coordinates are $kA_j/j-A_k$ and
$A_j-A_k$, giving the first two formulas. For constant lists
the first identity has both sides zero. For the differential,
varying a cap adds its face volume times its displacement, by
slicing in that sum coordinate. For strictly increasing entries
this can be done one cap size at a time, as a set giving the
largest sum at that size is unique off ties. The volume derivative
has the displayed form with $V_k$ replacing $D_k$. Subtract
the corresponding derivative of $jV(a_2,\ldots,a_j)$, using
$j\binom{j-1}{k-1}=k\binom jk$. The polynomial recursions
extend the differential to lists with repeats by continuity.

We use a strictly increasing calibrated list
$\alpha_1=1,\ldots,\alpha_m$. The geometric result needed in
unrestricted dimension is Theorem~6 of Basford and Condorelli
\cite{BC}, a preprint of 21 December 2026, not yet refereed. In particular, they prove that
for a strictly increasing calibrated list ending at $\alpha_j$,
appending a copy of $\alpha_j$ gives negative deficiency and there
is a zero at an appended value strictly larger than $\alpha_j$.
We need only existence of that extension. Uniqueness follows from
the differential above, since the derivative in the appended value
is $Q_{0,j+1}>0$ above $\alpha_j$. No auction optimality theorem
is used as an input.

Here is a separate verification through 82 goods. The integer
witnesses in \prog{buyer/sja_roots.txt} have denominator
$10^{315}$. Start at $\alpha_1=1$. For the $j$th record of
kind \texttt{a} with $j\ge2$, take its last integer plus and
minus $r_j$ in numerator units, with $r_2=10^4$ and
$r_j=2j^2r_{j-1}$ thereafter. The supplied
\prog{buyer/verify_sja.py} checks strict ordering of the
intervals and strictly opposite signs (negative, positive)
of $D_j$ at the endpoints for every previous entry in its
enclosing interval. The two volume recursions use nonnegative
factors. Bound the linear factor multiplied by $j$ in the
first recurrence as
$k(A_j-A_k)-(j-k)A_k$, with the two disjoint sums bounded
separately, clipping the lower bound at zero. Round down and up
after each recurrence, then subtract the projection term in
the adverse direction. These integer checks and continuity prove
the induction. The remaining records independently check the
final price adjustment described next.

\paragraph{Imposing the upper bound on discounts.}
We give the price argument so the rule remains well defined even
when some quantities have zero demand. In a list, $b^{[k]}$
denotes $k$ copies of $b$.

First, a nonconstant feasible list $c$ of length $j$ with $D_j=0$
whose partial derivatives in all entries coincide must equal
the calibrated prefix of length $j$. The common derivative at
$c$, as at the calibrated prefix, is positive, since that in
the first entry is $Q_{0j}$. On the segment from the calibrated
prefix to $c$, the function $D_j$ is nonnegative by feasibility,
and zero at both ends. Put $s_k=\sum_{\ell\le k}(c_\ell-\alpha_\ell)$.
The two endpoint derivatives along the segment are positive
multiples of $s_j$ with opposite weak sign requirements, so
$s_j=0$. At segment parameter $t$ near zero the differential gives
$D_k(t)=tQ_{0k}(\alpha)s_k+O(t^2)$ for $1\le k<j$. Hence
\[
 D_j'(t)=-t\sum_{k=1}^{j-1}\binom jk
 Q_{kj}(\alpha)Q_{0k}(\alpha)s_k^2+O(t^2).
\]
All coefficients in the sum are positive, forcing every $s_k=0$.

For $b\ge1$ consider the path of length-$j$ lists
\[
 c=(\alpha_1,\ldots,\alpha_{i-1},\sigma,b^{[j-i]}),
 \qquad 1\le i<j,\quad \alpha_i\le\sigma\le b.
\]
In increasing order of $i$, decrease $\sigma$ from $b$ to
$\alpha_i$, starting at the cube. Along this path both
$D_j(c)$ and $D_{j+1}(c,b)$ decrease strictly, since their
derivatives in $\sigma$ are the maximal-face volumes by calibration
of the earlier entries. Only the cube can have zero such volume.
We claim that whenever $D_j(c)\le0$, then $D_{j+1}(c,b)<0$
(for $2\le j<m$). Induct on $j$. For $b\le j$ this holds already
at the initial cube, whose extended deficiency is $b^j(b-j-1)$.
For $b>\alpha_j$ the endpoint has positive $D_j$ by strict
increase in the last entry on a calibrated prefix.

In the remaining range $j\le b\le\alpha_j$, the path starts at
$D_j=b^{j-1}(b-j)\ge0$ and ends at a nonpositive value. Indeed
after the last calibrated entry, the first copy of $b$ is at
most the next calibrated entry. Further copies, if any, give
strict negativity by induction. For $j=2$ no further copy is
needed. Thus there is a unique zero $c(b)$. Its prefixes are
feasible. Up to $\sigma$ this follows from calibration and
monotonicity, and any longer proper prefix with nonpositive
deficiency would force $D_j<0$ by induction. The zero depends
continuously on $b$ by uniqueness and the compact graph given
by the finitely many closed parameter ranges. At $b=j$ the
extended deficiency is strictly negative. At $b>j$ the zero
is not the cube and can be written with $\sigma<b$.
If $D_{j+1}(c(b),b)=0$, its entry derivatives would all coincide.
Indeed each intermediate term in the differential vanishes
by calibration before $\sigma$, by a constant suffix of length
at least two thereafter, or by $D_j=0$. This would identify
the extended list with the strictly increasing calibrated one,
contradicting its two final copies of $b$. The sign thus stays
negative, and strict decrease along the path proves the claim.

Set $b=M$ and $L=\max\{i\le m:\alpha_i\le M\}$. For each
$r\le L$ take $a^{(r)}=(\alpha_1,\ldots,\alpha_r)$.
For $r>L$, take the unique zero of $D_r$ on the preceding
length-$r$ path. Indeed it starts positive and ends strictly
negative, since $M<\alpha_{L+1}$ and further copies preserve
negativity. Every prefix of the zero has nonnegative deficiency
by the same induction. In the direct check for $m\le82$, records
of kind \texttt{s} give $m,i$ and a numerator for $\sigma$
with radius $10^{285}$ in numerator units. The program verifies
$\alpha_i<\sigma<M$ throughout that interval, strict opposite
endpoint signs for the full deficiency and positive deficiency for
all intermediate prefixes from $i$ through $m-1$. For $m\le4$
the calibrated list itself satisfies the cap. The numerical check
is redundant for the cap once the preceding argument is used.

\paragraph{From the lists to the recursion.}
Set $p_r=\sum_{k=1}^r(1-a^{(r)}_k/M)$. These prices increase
weakly to $L$ and decrease weakly thereafter. For the latter
claim delete the last copy of $M$ at a zero. On the shorter
path the truncated list has nonnegative deficiency, hence lies
no later than its zero. If the shorter length is $L$, use
the path including segment $i=L$, which ends at the calibrated
list. The price sum grows along the path and deletion has left
it unchanged. Thus for $k\le r$ the partial price sums are
\[
 q_k^{(r)}=\sum_{\ell\le k}(1-a^{(r)}_\ell/M)=\min(p_k,p_r).
\]
Indeed on a capped segment they equal $p_k$ before $i$ and
$p_r$ thereafter, with $p_i\ge p_r$ by $\sigma\ge\alpha_i$.
The marginal prices are below one and decrease strictly while
positive. All later increments are zero.

In the $r$-good market replacing $p_k$ by $q_k^{(r)}$ cannot
alter the maximum, since the full bundle dominates any reduced
option at the same price. A nonempty set $J$ of $j$ goods is
chosen precisely when all losses of value on dropping goods
are at least the corresponding price savings and all gains
from adding goods are at most the price increases. These tests
suffice even for swaps because adding after dropping costs
weakly more by decreasing marginal prices. The region is therefore
a product. In $y_i=M(1-x_i)$ on $J$ the drop tests give
$K(a^{(r)}_1,\ldots,a^{(r)}_j)$, and the omitted coordinates
range over a set $C_J$ given by the addition tests. Every upper
face $x_i=1$ buys $i$ since the cost of adding it is below one.
Ties are null in volume and in face area, as competing bundles
on that face both contain $i$ and differ in other coordinates.
Consequently, writing $t_r$ for the trade probability,
\[
 Mt_r-r=\sum_{J\ne\varnothing}|C_J|M^{1-j}
                 D_j(a^{(r)}),\qquad j=|J|\ \text{in each term}.
\]
This simply subtracts area on the upper faces from $M$ times
purchase volume. A proper active size has $q_j^{(r)}<p_r$
and hence a calibrated prefix. Inactive sizes have zero
contribution. The full deficiency vanishes by construction,
so $t_r=r/M$, proving the recursion. Uniqueness follows in
order of $r$. At the constant type $p_r/r$ each proper nonempty
subset inequality is strict, since its average price is larger.
For $r>1$ the list is nonconstant, as the cube has positive
deficiency. A small neighborhood thus changes no-sale volume
strictly with the full price, and monotonicity gives global
uniqueness. For $r=1$ the solution is immediate.
In particular $p_1=1-1/M$. For $m\ge2$ the square of side
$p_1$ loses a triangle of area $1/M^2$ to the bundle constraint,
giving $p_2=2-(2+\sqrt{2})/M$. For $m=2$ the singleton and
bundle prices are $2/3$ and $(4-\sqrt{2})/3$.

\paragraph{The adjusted values and the allocation.}
Use the full market, abbreviating $q_j^{(m)}$ by $q_j$.
In each active nonempty region choose the line shares just
constructed on its purchased body and pull them back to $x$,
writing $w_i(x)$ for the share of $i$ and using zero for
unbought goods and on the no-sale region $\Omega_\varnothing$.
Write $T_i x$ for replacing $x_i$ by one. For bounded Borel $f$,
\[
 M\int w_i(x) f(T_i x)\,dx=\int_{x_i=1} f(x)\,dx_{-i}.
\]
Indeed the omitted coordinates are unchanged and the fibre
integral on purchased coordinates is $1/M$ in value units.
The disjoint regions on the face cover it up to area zero.
An ordinary score certificate in \eqref{eq:balance} is
\[
 s_i(x)=M\int_0^{x_i} w_i(x_{-i},z)\,dz,\quad
       d\Phi_i=s_i(x)\,dx,\quad
       d\alpha=M\one_{\Omega_\varnothing}\,dx,\quad
       M_{\rm curvature}=0.
\]
Here $i$ indexes goods of the one buyer and $d\Phi_i$ denotes
a component of that buyer's vector. In fact each score has
traces zero and one, and their divergence is
$M\one_{\{u_*>0\}}$ almost everywhere. Coordinate integration
by parts proves the balance, including total participation mass
one. A positive score implies purchase of its good up to null
sets, since raising that coordinate preserves a strict purchase.
The menu therefore maximizes pointwise virtual surplus and
its participation term vanishes. This proves optimality against
all lotteries. For another verification, the revenue gap at any
feasible utility $u$ equals
\[
 M\int_{\Omega_\varnothing}u(x)\,dx+
 M\sum_i\int w_i(x)[1-x_i-u(T_i x)+u(x)]\,dx.
\]
This follows from the face identity and integration by parts.
All terms are nonnegative and vanish for $u_*$.

\paragraph{Why the remaining ties give the same rule.}
At equality $u$ vanishes throughout the no-sale polytope by
continuity. In any active $\Omega_J$ the purchased shortfalls
can be increased to their maximal face, keeping omitted values
fixed. The resulting type is indifferent to no sale. The slope
bound gives $u\le u_*$ on $\Omega_J$. Thus $g=u_*-u$ there
is nonnegative, concave and nondecreasing in purchased values.
The gap identity gives $g(x)=\min_{i\in J}g(T_i x)$ almost
everywhere there, hence everywhere by continuity. Take a type
with each purchased coordinate $q_j/j$ and all omitted coordinates
small and positive. Exactly $J$ and empty tie, by the strict
average price comparison and activity. Thus $g=0$ there, and
along the segment increasing some purchased coordinate to one.
Interior points of this segment are interior to $\Omega_J$.
A nonnegative concave function vanishing at an interior point
is identically zero by extending each chord beyond that point.
The active regions and no sale cover almost all types, giving
utility uniqueness everywhere and allocation and payment
uniqueness almost everywhere. This also identifies the limit
selection, without asserting uniqueness of the certifying scores.

\paragraph{Stability of these prices.}
The same argument also recovers the first-order stability conclusion
of \cite{BC}. On the unit cube let $\rho$ be any continuous positive
joint probability density. Write $P_u=x\cdot\nabla u-u$ and let
$u_\rho$ optimize revenue for $\rho$ with $u_\rho(0)=0$.
Such an optimum exists directly by uniform compactness of these
normalized utilities. Indeed the convex, monotone, coordinatewise
$1$-Lipschitz class is closed, uniformly bounded and equicontinuous.
Uniform convergence in this class implies convergence of gradients
almost everywhere, by sandwiching each component between difference
quotients at common differentiability points and then shrinking the
step. Thus the payments converge in $L^1$ by boundedness.
For $\|\rho-1\|_\infty\to0$ every uniform subsequential limit of
$u_\rho$ must optimize at density one, by the same payment continuity.
By uniqueness, $\|P_{u_\rho}-P_{u_*}\|_1\to0$. Consequently
\[
 0\le\int(P_{u_\rho}-P_{u_*})\rho\,dx
 \le\|\rho-1\|_\infty\,\|P_{u_\rho}-P_{u_*}\|_1
 =o(\|\rho-1\|_\infty).
\]
The bound allows dependence in this one-buyer comparison.

\subsection{One buyer and the grand bundle on shifted boxes}
\label{sj:high}
We recover the high-shift bundling result of Daskalakis, Deckelbaum
and Tzamos \cite{ddt} by constructing the adjusted values explicitly.
We allow different intervals. Let $m\ge2$ and $x_i=c_i+y_i$, with
$c_i\ge0$ and the $y_i$ independently uniform on $[0,b_i]$, $b_i>0$.
Put $B=\prod_i b_i$, $C=\sum_i c_i$. Let $t>0$ be the unique root
\[
 C\,\frac{t^{m-1}}{(m-1)!}+(m+1)\frac{t^m}{m!}=B.
\]
Require $t<\min_i b_i$. Define
\[
 \beta_i=\frac{c_i t^{m-1}/(m-1)!+t^m/m!}{B-t^m/m!},
 \qquad k_i=1+\beta_i .
\]
Then $\sum_i\beta_i=1$. A sufficient condition for optimal sale
of the entire bundle at price $C+t$ is
\[
 c_j\ \ge\ \sum_{i\ne j}\frac{t(c_i+k_i t)}{b_i-t}
 \qquad\text{for each }j .
\]
In particular, with fixed widths and $c_i=\lambda d_i$ for any
fixed $d_i>0$, the conditions hold for all sufficiently large
$\lambda$. Indeed $t\to0$, $k_i\le2$ and division by $\lambda$
sends the right side to zero. This includes identical $[c,c+1]$
intervals for large $c$.

\paragraph{Score construction.}
Use the sale region $W=\{\sum_i y_i>t\}$. Put $h_i=\sum_{\ell\ne i}y_\ell$,
$D_i=\one_{\{h_i<t\}}[c_i+k_i(t-h_i)]$ and
$\theta_i=(y_i-t)_+/(b_i-t)$. Integrating over the simplex gives
\[
 \E D_i=\frac{b_i}{B}\left[c_i\frac{t^{m-1}}{(m-1)!}
                + k_i\frac{t^m}{m!}\right]=b_i\beta_i .
\]
Start with scores zero outside $W$ and, on $W$, with
\[
 U_i=c_i+k_i y_i-D_i+\theta_i(D_i-b_i\beta_i).
\]
The upper trace is $c_i+b_i$. If $h_i<t$, this field starts at
zero on the sale boundary, rises with slope $k_i$ until $t$ and
then interpolates linearly to its positive upper trace. If
$h_i>t$, it starts at $c_i$ and stays at least $c_i+y_i$ since
$b_i\theta_i\le y_i$. The sum of own derivatives on $W$ is
\[
 m+1+\sum_i\frac{\one_{\{y_i>t\}}}{b_i-t}(D_i-b_i\beta_i).
\]

For each $i$, fix an order of the other indices $j_1,\ldots,j_{m-1}$.
Starting with $D_{i,0}=D_i$, let $D_{i,r}$ be the uniform average
of $D_{i,r-1}$ over coordinate $j_r$. For $j=j_r$ add to score $j$
the term
\[
 \frac{\one_{\{y_i>t\}}}{b_i-t}\int_0^{y_j}
   (D_{i,r}-D_{i,r-1})(y_{j\leftarrow z})\,dz ,
\]
where $y_{j\leftarrow z}$ replaces coordinate $j$ by $z$.
This correction vanishes on both $j$-faces. Its magnitude on the
negative side is at most $t(c_i+k_i t)/(b_i-t)$ since $D_{i,r-1}$
is bounded by $c_i+k_i t$ and vanishes for $y_j\ge t$.
Wherever a correction to $j$ is active, $h_j>t$ so $U_j\ge c_j+y_j$.
The sufficient condition thus makes the resulting scores $s_j$
nonnegative. They vanish off $W$ and are absolutely continuous
on almost every own-coordinate line. Since $D_{i,m-1}=b_i\beta_i$,
the derivative corrections telescope to give
$\sum_j\partial_j s_j=(m+1)\one_W$ almost everywhere.

\paragraph{Balance and attainment.}
Take $d\Phi_j=s_j\,dy/B$, zero curvature multiplier and
\[
 d\alpha=(m+1)\one_{W^c}\,dy/B+
 \sum_i c_i\one_{\{h_i\le t\}}\,
            \delta_0(dy_i)\,dy_{-i}/B .
\]
Its mass is one by the root equation. The lower trace of $s_i$
is $c_i\one_{\{h_i>t\}}$ almost everywhere and the upper trace
is unchanged. Thus integration by parts along the coordinate
lines gives, for every Lipschitz utility $u$ evaluated at $x=c+y$,
\[
 \int s\cdot\nabla u\,dy/B
 =\int(x\cdot\nabla u-u)\,dy/B+\int u\,d\alpha .
\]
This proves the score bound directly. The bundle utility
$(\sum_i y_i-t)_+$ vanishes on the support of $\alpha$ and
maximizes score surplus almost everywhere. The menu with the
outside option and the bundle at $C+t$ therefore attains optimal
revenue $(C+t)(1-t^m/(m!B))$ among all DSIC, ex post IR menus.

This also proves uniqueness of the utility. In fact every $s_j$
is strictly positive almost everywhere on $W$. Where $h_j>t$ the
preceding estimates leave at least $y_j$, and where $h_j<t$
the uncorrected interpolation is positive inside $W$.
At equality the buyer therefore receives all goods almost everywhere
on $W$, and the utility is zero throughout $W^c$ by participation
and continuity. The difference from the bundle utility has zero
gradient almost everywhere on the convex sale interior, so is
constant there. Continuity at the sale boundary sets the constant
to zero, giving the unique allocation and payment almost everywhere.

\subsection{A heterogeneous two-bidder calculation}\label{sec:computed}
For each coordinate with normalized value $y$ use density
$1+s(2y-1)$ on $[0,1]$. Draw independently. The matrices below list
the physical lower endpoints, widths and density parameters respectively,
with bidders indexing rows.
\[
 a=\begin{pmatrix}1&0\\0&1\end{pmatrix},\qquad
 w=\begin{pmatrix}1&1\\1&2\end{pmatrix},\qquad
 s=\begin{pmatrix}1/4&-1/8\\-1/5&1/6\end{pmatrix}.
\]
The table below gives a grid optimum at step $1/b$, $b=2$, and a lift
revenue at smoothing width $L=1/3$. The first two columns are exact
rationals; only the third gives rigorous outward bounds on the
continuous optimum.
\[
\begin{array}{lccc}
\toprule
 &\text{Grid optimum at }b=2 &\text{Lift revenue at }L=1/3
 &\text{Continuous optimum}\\
\midrule
\text{Additive} &2283/640&68561/898560 &[2.286856,2.444491]\\
\text{Unit demand} &7/2&2131/14976 &[2.191231,2.444491]\\
\bottomrule
\end{array}
\]
The first two columns illustrate the cost of coarse smoothing; the
grid value exceeds the continuous optimum because the error term $E_g$
is large at this step. At this coarse stage the certified interval
that \prog{weighted_code/unpenalized.py} computes from the grid optimum
is $[-308887/1920,\,599/128]$ in the additive case and
$[-38627/240,\,369/80]$ for unit demand, so it is uninformative.
The third column uses stronger feasible menus and a separate dual bound.

\paragraph{First two columns.}
Use the true cell masses as histogram weights and the compact
primal linear program equivalent to Corollary~\ref{cor:finitebox}.
Indeed maximizing grid revenue over nonnegative allocations and
utilities with all capacities and support comparisons gives the
same value. A grid optimum uses least utilities by strict positivity
of all probabilities, and the minimax proof identifies this optimum
with $D_0$. The program \prog{weighted_code/unpenalized.py} checks
primal and dual feasibility and equality in rational arithmetic.
Bland's rule fixes the grid solution in the stated variable order.

The program \prog{weighted_code/integrate_lift.py} integrates that
solution's lift under the true continuous law. For fixed rounded
rivals integrate in $(y_i,S'_i)$. On a region of one active normalized
plane $x\cdot Z_i-p$, the physical award before scaling is
$Y_j=x_j/w_{ij}$. Multiplying the expected charge by $\alpha c$
gives the mean of
$\alpha a_i\cdot Y+p-x\cdot S'_i+M_i(S'_i,q_{-i})$.
The baseline term integrates separately on its own box.
Triangulate each bounded region cut out by the affine inequalities,
ignoring ties of measure zero. The report density is a product of
affine factors. On a $k$-simplex the mean of a barycentric monomial
$\prod z_j^{d_j}$ equals $k!\prod d_j!/(k+\sum d_j)!$ by successive
one-dimensional beta integrals. For each rival coordinate integrate
the clipped conditional probability
$\min(1,\max(0,(t-\alpha y)/L))$ against its linear density to get
the CDF of $Z$ at a grid boundary $t$. Multiply the resulting
interval masses by independence. This proves the integration rule.

\paragraph{Last column.}
For item $i$ offer first to bidder $i$. In the additive case if
declined offer to the other bidder. The ordered pairs of prices are
$(617/512,121/256)$ and $(867/512,495/1024)$.
These single-item posted prices compose by additivity. For unit
demand make just the two diagonal offers at $1147/1024$ and $407/256$.
No bidder can receive two goods. Integrating with the normalized CDF
$F_s(y)=y+s(y^2-y)$ gives the two lower endpoints rounded down.

For the upper bound integrate each bidder's utility along just the
diagonal coordinate, holding all other reports fixed. In
\eqref{eq:balance} take the participation measure on its lower face
with all other coordinates unchanged in law, and zero curvature.
The diagonal score is
\[
     \phi(y)=a+wy-w(1-F_s(y))/(1+s(2y-1)),
\]
with $a=1$ for both diagonal coordinates here.
The other score is the actual value. This follows from the same
envelope calculation as Theorem~\ref{thm:iron}. Dropping the row
constraints when present, each item contributes at most
$\E\max(\phi(y),z)$, with $z$ the other bidder's value.
The diagonal parameters have $s>0$, so $\phi$ increases by direct
differentiation. Round $y$ up to multiples of $1/1024$ using exact
cell probabilities, and integrate the maximum in $z$ exactly by
splitting at the clipped score. Summing and rounding up gives the
stated upper endpoint. The rational calculation for this column is
in \prog{weighted_code/face_bound.py}.
\subsection{Uniform benchmarks and the Bayesian comparison}\label{sec:unibench}
\paragraph{One good.}
In \eqref{eq:balance} take $\Phi_i=(2t-1)\mu$,
$\alpha_i=\delta_0(dt)\,dz$, $M_i=0$. Integration by parts proves
the identity. Allocate above $1/2$ to the highest bidder, with fixed
priority at ties, and charge the larger of the reserve and the best
other report (zero if none). This maximizes virtual surplus, with
zero origin utility, and realizes
\[
 r_n=\opt_{n,1}=\detv_{n,1}
 =\int_{1/2}^1(2t-1)nt^{n-1}\,dt
 =\frac{n-1+2^{-n}}{n+1}.
\]
This is Myerson's uniform auction (Myerson, 1981). In contrast,
already for one buyer with two goods the optimal reserve is a
boundary in a two-dimensional type space.

\paragraph{One buyer and two goods.}
Put $A=2/3$, $B_*=(4-\sqrt2)/3$, $k=B_*-A$.
The unique normalized optimal utility is that of the menu which Daskalakis, Deckelbaum and
Tzamos (2017, Section 5.1, Example 1) attribute to Manelli and Vincent,
$f=\max(0,x-A,y-A,x+y-B_*)$.
For completeness we verify the calibration of Annex E.2 of Atashbar (2026a), a symmetric version
of a conditional field of Jiarui Fang (2026).
For $x<A$ put $\ell(x)=\min(A,B_*-x)$ and $h(x)=3\ell(x)-2$,
and for $x\ge A$ put $h(x)=1$. Let $H(x)=\int_x^1h(s)\,ds$.
The identity $3(A-k)^2/2=1-A$ gives $H=0$ below $k$ and
$H>0$ on $(k,1)$. Use
\[
 W_1=3(x-A)_++3H(x)\one_{\{y>A\}},\qquad
 W_2=3(y-\ell(x))_+\one_{\{x<A\}}+3h(x)(y-A)_+ ,
\]
with the first term of $W_2$ zero for $x\ge A$. Both components are
nonnegative. For $x<A$, above $y=A$ the second interpolates from
$3(A-\ell(x))$ to one. Each is absolutely continuous in its own
coordinate, with traces zero and one. Differentiation cancels the
$h$ terms and gives divergence $3\one_{\{f>0\}}$. Average with the
coordinate-swapped field, also swapping components, to obtain $\bar W$.
For any normalized menu $u$, integration by parts gives
\[
 \mathcal L(u)=\int\bar W\cdot\nabla u-3\int_{\{f=0\}}u
 \le \int (\bar W_1+\bar W_2).
\]
The positive components are exactly the goods awarded by $f$ off the
tie lines. Indeed both are positive in the central triangle above
$x+y=B_*$ below $A$ in both coordinates, while for $x>A$ the second
averaged component $\bar W_2$ is positive exactly when $y>k$, up to boundaries. Thus equality holds.
It requires zero utility on the exclusion polygon and slope one for
every allocated good. Integrating from $x=A$ or $y=A$ fixes the two
singleton regions. On the connected bundle interior the difference
from $x+y$ is constant, fixed by continuity. This proves uniqueness.
Direct area integration gives
$\opt_{1,2}=2A(1-A)k+B_*[(1-k)^2-(2A-B_*)^2/2]$.
Section~\ref{sec:excl} supplies this very menu when all the other bidders are
in the exclusion region, up to null rival sets.

\paragraph{More goods and the Bayesian relaxation.}
The one-buyer reduction in Section~\ref{sj:one}, which rederives the
result of Basford and Condorelli \cite{BC}, identifies the
least-norm limit of \eqref{eq:value} and yields $\Delta_{1,m}=0$
for independent unit-uniform values. Its geometric input is
unnecessary for the next relaxation.

For a check valid even for Bayesian IC with interim IR, apply the
line envelope to the interim utility and allocation $\bar x$.
Integrate $u(t)-u(0)=\int_0^1 t\cdot\bar x(lt)\,dl$,
then change variables $y=lt$. The integral of $l^{-m-1}$ from
$\norm{y}_\infty$ to 1 gives the rent term. Thus a pointwise upper
score per item is
\[
 s_j(t)=t_j(1+1/m-\norm{t}_\infty^{-m}/m)
\]
with arbitrary value at the origin. It is integrable. Taking the
largest nonnegative score by item after returning to the joint
allocation gives an upper bound for the Bayesian relaxation.
The positive part of a single coordinate has law
$g(R)J$, where $g(r)=[((m+1)r-r^{1-m})/m]_+$,
$\Pr(R\le r)=r^m$, and independently $J$ is one with probability
$1/m$ and otherwise uniform. This follows by conditioning on the
largest coordinate and its index. Round $R,J$ and the final product
up on a mesh $1/2048$. Monotonicity gives a rigorous upper sum for
$m$ times the expected maximum of $n$ draws. In the continuous
two-by-two case the separate Bayesian checks of Atashbar (2026b) give the
much tighter interval $[0.893600608274,0.893926593180]$ for the
Bayesian optimum, consistent with our DSIC bounds, since its lower
end exceeds $0.87791789145341$.

\begin{table}[ht]
\centering
\caption{Continuous examples. Bounds round outwards. The upper column
uses only the radial relaxation.}\label{tab:bench}
\begin{tabular}{ccrrr}
\toprule
Bidders & Goods & Separate sales & DSIC lower & Bayesian upper\\
\midrule
2 & 3 & $5/4$ & 1.293644 & 1.464923\\
3 & 2 & $17/16$ & 1.073411 & 1.140780\\
3 & 3 & $51/32$ & 1.604661 & 1.780212\\
\bottomrule
\end{tabular}
\end{table}

For the lower column use $\lfloor m/2\rfloor$ disjoint pairs of goods.
Within each pair sell separately unless bidders 3 through $n$ are
all below $1/2$ on both goods. In that event these bidders already
receive and pay zero, and bidders 1 and 2 face the auction of
Appendix~\ref{app:lower}. The condition does not use the reports of bidders 1 and 2
and no outside bidder's own allocation or payment changes. Additive
composition preserves DSIC. The resulting lower bound for $n,m\ge2$ is
\[
 m r_n+\lfloor m/2\rfloor\,4^{2-n}
                 (0.87697798291547-5/6).
\]
For $n,m\ge2$ the construction strictly improves separate reserves, even using the
deterministic version in Appendix~\ref{app:lower}. With one bidder and $m\ge2$
the two-good monopoly above likewise improves separate sales.

\appendix
\section{A combined two-bidder menu and its exact revenue}\label{app:lower}

\noindent\textbf{Uniform values only.} Appendices A and B use independent uniform values on the unit interval.
We reoptimize the reciprocal price change of Section B.2.1 of Atashbar (2026a) and
combine it with both variations of its Section E.6, the lottery of E.6.1 and the
deterministic change of E.6.2. We give the full rule and feasibility proof because small
changes to conditional prices can make the two demands incompatible.

\paragraph{Parameters.}
All finite decimals are rational. Define
\[
\begin{gathered}
 A=2/3,\quad k=.440107,\quad q=.189654,\quad b_0=.861983,\quad
 G(x)=5/6+3x^2/4,\\
 d_0=G(k)-k,\quad c=d_0-q,\quad T=k+q,\quad b=A+c,\quad
 L=b_0-A,\quad U=1-q,\\
 D_0=3q^2/4-d_0+1/2,\qquad E=.012,\qquad H=.05823 .
\end{gathered}
\]
Use knots $x_j=jH/64$, $0\le j\le64$. At each knot take the greatest
multiple of $10^{-12}$ in $[0,E]$ satisfying
\[
 a(x)-2w(x)y-3xy^2/2\ge0,\quad
 a(x)=-2D_0L-(3qx-9x^2/8)(c-L),\quad
 w(x)=L-3qx/2+9x^2/8,
\]
using zero if none. Interpolate linearly to obtain $e(x)$ and extend
by zero for $x\ge H$. These heights decrease weakly and only the last
is zero. Set $h(t)=t+c-e(t-A)$ for $t\ge A$ and let $\pi(z)$
be its inverse above $h(A)$ and $A$ below or at that value.
The following checks are by substitution and integer comparisons,
implemented in \prog{code/lower.py}.
\[
\begin{gathered}
 0<c<k<d_0<T<A<U<b_0<1<b<2d_0,\quad G(c)<2d_0,\\
 G(A-q)<b,\quad G(U)<1+c,\quad A-q<d_0,\quad d_0+q<1,\\
 G(c)>b_0,\quad E<\min(q,c-L,A-T),\quad h(A)>b_0,\\
 A-H/2>d_0,\quad 3H/2<q,\quad A+H+q<1,\\
 d_0-E>1/2,\quad b_0-T<1/2,\quad G(A-q)-(A-q)>1/2 .
\end{gathered}
\]

\paragraph{Rule.}
Against $w$ write $t=\max w$, $r=\min w$, $z=t+r$. The item with
value $t$ is called scarce (item 2 in a tie) and the other safe.
Set initial singleton prices
\[
 P_j=\max(A,w_j,\min(w_j+q,\pi(z))).
\]
When $t\le d_0$, keep both and charge $C=\max(b_0,z)$ for the pair.
When $t>d_0$, keep the scarce price $P$ and replace the safe price
by $B=C-t+q$, with
\[
 C=\begin{cases}
 h(t)&t>A,\ r<L,\\
 G(t-q)&T<t<A,\ z<b_0,\\
 \max(z,t+c,G(t-q))&\text{otherwise}.
 \end{cases}
\]
Empty costs zero. This is the deterministic version. For the full
menu, if $t=A+x$, $0<x<H$, $L\le r\le c-e(x)$, also offer
\[
 (1,\theta)\ \text{in scarce, safe order at price }t+\theta(c-e(x)),
 \qquad \eta=3x/2,\quad\theta=\eta/(e(x)+\eta).
\]
At zero maximum utility retain only empty. Otherwise retain all
maximizing rows. Select the first jointly feasible pair in bidder order,
with empty, physical singleton 1, singleton 2, pair, lottery in that
order. Charge the selected prices using Section~\ref{sec:incentives}.

\paragraph{Compatibility of deterministic choices.}
Always $C\ge\max(z,b_0)$, using $h(t)>t+L$ and
$G(T-q)=T+c>b_0$. Every singleton costs at least its rival coordinate
and exceeds $1/2$. For the safe price $C\ge z$ gives $B\ge r+q$. For its floor use
$d_0-E$ in the first special case and $G(A-q)-(A-q)$ in the
second, since $G(l)-l$ is decreasing up to $A-q$.
Consequently two positive singletons cannot conflict and the two bidders
cannot both buy the pair with positive utility.

A bundle buyer has both coordinates at least $L$ by comparison with
the singletons. Indeed $C-B=t-q>c$ for the replaced price. For an
initial price attained at $A$ use $C\ge b_0$, at $w_j>A$ use
$C\ge t+c-E$, and otherwise a price above $A$ is bounded by
$\pi(z)$ so $C-P_j\ge z-\pi(z)\ge c-E$. Suppose $v$ buys the
bundle positively against $w$. Its total exceeds $b_0$ and its lower
coordinate is at least $L$, so neither exceptional bundle formula
applies in the reverse menu. All reverse singletons cost at least
$d_0$. Only a coordinate $w_j>d_0$ could conflict. Then $t>d_0$
and comparison of $v$'s bundle with the other singleton gives
$v_j\ge w_j-q$. For the scarce item this uses $C-B=t-q$, for the
safe item it uses $C\ge z$ and $P\le t+q$.
If the reverse price for $j$ is replaced, it is at least
$v_j+q\ge w_j$. Otherwise it is at least $A$ and, when $w_j>A$,
$\sum v_j>C(w)\ge h(t)\ge h(w_j)$ forces the inverse price above
$w_j$. Thus the singleton has no positive gain.

\paragraph{The additional row.}
On its region the deterministic prices are $t,d_0,t+c$ because
$z\le h(t)$ and $G(t-q)\le t+c$ on $[T,1]$ by convexity and
the endpoint checks. In scarce and safe order write the buyer as
$(a,y)$. A strict improvement over the old maximum requires
\[
 c-e<y<c+\eta<d_0,\qquad
 a>t-\theta(y-c+e)>t-\eta>d_0,\qquad a+y>h(t)>b_0 .
\]
These follow by comparing with the scarce row, pair and empty.
The reverse menu sees neither exceptional price region because
$y>L$ and $a+y>b_0$. Its scarce price is at least $t$ since
$a+q>t$ and $\pi(a+y)>t$, its safe price is at least $d_0>r$,
and its pair costs more than $t+r$. The reverse buyer previously
chose empty. Both buyers cannot strictly improve, since each would
need a lower coordinate larger than the other's. With no strict
improvement the old pair is retained. Therefore the selection exists
at all reports. Every chosen row maximizes utility from a list
independent of one's own report, which proves DSIC, including ties.

\paragraph{Reproducible integral.}
For singleton prices clipped to one and
$\max(P,B)\le C\le P+B$, conditional deterministic revenue is
\begin{equation}\label{eq:menuR}
 F(P,B,C)=P(1-P)(C-P)+B(1-B)(C-B)
 +C[(1-C+P)(1-C+B)-(P+B-C)^2/2].
\end{equation}
The singleton regions are rectangles and the pair occupies the
rectangle above the two upgrade thresholds with the triangle below
the sum threshold removed. Clipping only affects null edges. The
inequalities follow from the upgrade bounds, $P\ge t$ for $t>d_0$,
and $C\le t+1$ if the safe price clips. Below $d_0$ use $C\le2d_0<2A$.

First set $e=0$, omit the lottery and omit the second special case
$T<t<A,\ z<b_0$. The base integral is four times the following sum,
accounting for both bidders and both orientations.
\begin{align*}
 &\int_0^{2d_0}\frac{\min(z,2d_0-z)}2
 F(\max(A,z-c),\max(A,z-c),\max(b_0,z))\,dz\\
 &\quad+\int_{d_0}^1\int_0^t F\left(
 \min(1,\max(A,t+\min(q,(r-c)_+))),\min(1,C-t+q),C\right)\,dr\,dt ,
\end{align*}
where $C=\max(t+r,t+c,G(t-q))$ in the second integral.
For the first integrand split at $d_0,b_0,b$. Above $d_0$ split
the outer variable at $T,A,U$. For $d_0<t\le A$ the inner
breaks are $\max(c,G(t-q)-t), b-t,d_0$ in that order, by the
parameter checks and $G(t-q)\le G(A-q)<b$. For $A<t\le1$ they
are $c,\min(d_0,1+c-t),d_0,\min(t,U)$. The inner polynomial
degree is at most three and the outer degree after integration is at
most eight. Additional redundant subdivisions do not change the sum.

On the second special region the old prices are $A,d_0,t+c$.
The inverse-price adjustment has no effect there since $z<b_0<h(A)$.
Differentiation of \eqref{eq:menuR} gives
$\frac{d}{dC}F(A,C-l,C)=2(G(l)-C)$.
This yields the exact gain
$4\int_T^A(b_0-t)(t+c-G(t-q))^2dt$.

In the first special region $t=A+x$, the scarce price stays $t$
and the safe and bundle prices each fall by $e=e(x)$. The gain per
orientation and bidder at $x$ is
$L[(-2D_0+3qx)e-e^2]$ by \eqref{eq:menuR}. Elsewhere the cost
of increasing an initial singleton through level $a=A+x$ has
density $(3a-2)(C-a)$ because $\partial_P F=(P-C)(3P-2)$.
For an opposing coordinate $w_j$ to cross this level requires and
suffices, off endpoints,
\[
 a-q<w_j<a,\qquad h(a)<z<a+c .
\]
In fact the other coordinate lies below $d_0$ and above $c-E>L$,
so the initial price applies and both exceptional bundle modifications
are absent. Set $w_j=a-r'$, $z=a+c-s$. Then
$0<r'<q$, $0<s<e$, and $C=a+c-\min(r',s)$.
If $w_j\le d_0$, both coordinates are at most $d_0$, so $C=\max(b_0,z)=z$ because
$z>h(a)>b_0$; this equals $a+c-\min(r',s)$ since $r'=a-w_j\ge A-d_0>E\ge s$.
Otherwise the coordinate is high and for $w_j\le T$ one has
$G(w_j-q)\le T+c<h(A)$, while above $T$ use convexity as before.
Integration over the rectangle gives cost
$3x(qce-qe^2/2+e^3/6)$ per physical item and bidder. The partial
derivative is independent of the other singleton, so costs add.

Finally put $s=y-c$. Where the lottery helps, $-e<s<\eta$ and
the safe singleton has negative utility. Write $g=\theta(s+e)$,
$g_0=s_+$. The new and old utilities there are
$(a-t+g)_+$ and $(a-t+g_0)_+$. Formula \eqref{eq:boundary} gives gain
\[
 \int_{-e}^{\eta}\big[3x(g-g_0)-3(g^2-g_0^2)/2\big]ds
 =e\eta(3x-\eta)/2=9ex^2/8 .
\]
Multiply by the rival width $c-L-e$. Thus the combined change beyond
the base and second special region is precisely
$4\int_0^H(a(x)e-w(x)e^2-xe^3/2)\,dx$, of degree at most four
on each interval. The code separately integrates the actual transaction
prices on both lottery strips. The results, rounded down, are
\[
 R_{\rm constructed,det}>0.87697786058277,\qquad
 R_{\rm constructed,lot}>0.87697798291547 .
\]
The price search was numerical. The inequalities use only the rational
rule, the preceding proof and exact quadrature with verified moments.

\section{An independent calculation of the joint threshold bound}\label{app:upper}
We use the integer array of Atashbar (2026a), with a finer offset mesh
and smaller outward rounding. This section specifies everything
required to check its application to the continuous auction.

\paragraph{Construction and orientation.}
Use $N=36$, $\kappa=10^8$ locally, with zero-based own cells $(i,j)$
and rival cells $(k,l)$. On the vertical face at $i/N$ set
\[
 F^1_{ij;kl}=b_{ij}+(H_{i,j+1;k,l}-H_{i,j;k,l})/\kappa,\quad
 b_{ij}=\frac{3i}{2N}-\frac N2
 \begin{cases}
 0&i=0,\\
 1/i&i>j,\\
 i/[j(j+1)]&0<i\le j .
 \end{cases}
\]
Interpolate linearly in the first coordinate and exchange the two
items in both own and rival indices for the second component.
Exchange bidders for the other score field.
The zlib stream \prog{certificates/stream.z} gives the strictly upper triangular
part in row order, signed little-endian 32-bit values. The row is
$(i-1)N+k$ and column $(j-1)N+l$ on the interior vertices.
Complete by antisymmetry, with zero diagonal and zero on the
boundary vertices of the own square.

Normal components agree on own cell interfaces. Lower and upper
traces are zero and one. The mixed differences of $H$ cancel.
For the subtracted term in braces, away from the diagonal the
forward differences in the two components are opposite, with
magnitude $1/[j(j+1)]$ if $i<j$. On the positive diagonal both
are zero, and at $(0,0)$ both are one. Hence divergence is three
except in the first own cell, where it is $3-N^2$. By
\eqref{eq:boundary} and integration by parts on each cell,
$\int F\cdot\nabla u-\mathcal L(u)=\int(3-\operatorname{div} F)u\ge0$
at fixed rivals. Only after this step round $b_{ij}$ upwards
to the mesh $1/(4\kappa)$. Raising scores preserves the bound. Replace a
decreasing affine segment in own value by its mean. The own allocation
is nondecreasing in that coordinate by \eqref{eq:support}, so the covariance
on such a segment is nonpositive. These operations bound all truthful
auctions regardless of asymmetry.

\paragraph{Two simultaneous threshold restrictions.}
Fix the two second-item cells $j,l$ and hold the values anywhere
inside them. For item 1 put $K=128$, $M=NK$ and sample first values
$((x+\alpha)/M,(y+\beta)/M)$ for $0\le x,y<M$ with the same
$\alpha,\beta\in(0,1)$ throughout. Averaging the array mean over
the offsets recovers the continuous integral. Write $A_{xy},B_{xy}$
for the scores. The first allocation is nondecreasing along each
row, the second along each column. For a common uniform $r$ assign
the first bidder when $x_1>r$ and the second when $x_2\ge1-r$,
where $x_i$ denotes the original probability for bidder $i$.
These disjoint suffix selections reproduce both marginals. Thus
their best deterministic weighted sum bounds every allocation here.

A path of right and up steps from $(0,0)$ to $(M,M)$ allows a row
suffix beginning at or after the horizontal coordinate of its up
step and a column suffix beginning at or above the vertical coordinate
of its right step. They cannot overlap, by the order of those steps.
Conversely if disjoint row and column suffixes start at $\ell_y,J_x$
(including $M$ for empty), place up step $y$ at $\min_{s\ge y}\ell_s$.
These positions are nondecreasing. All $\ell_s$ with $s\ge J_x$ exceed
$x$ when $J_x<M$, so the right step for column $x$ occurs by height
$J_x$. This proves exactness of the recursion, with zero on the
top and right edges,
\[
 \Lambda(x,y)=\max\left\{
 \Lambda(x,y+1)+\max_{a\ge x}\sum_{t=a}^{M-1}A_{ty},\
 \Lambda(x+1,y)+\max_{b\ge y}\sum_{t=b}^{M-1}B_{xt}\right\}.
\]
Only the affine extensions of the scores from within each cell are
evaluated at offset endpoints. The optimum is convex in the offsets
as the maximum of finitely many affine functions. Its integral is
at most the average of its four corner values, by the secant
inequality twice.

The code evaluates scores in units $1/(2\kappa'K)$, $\kappa'=4\kappa$.
Sum the integer optima at the four corners over all ordered $(j,l)$.
Transposition permits weighting off-diagonal pairs twice. Divide
by $4\kappa'N^4K^3$, incorporating two items, four corners, $N^2$
second-value cells and $M^2$ entries. The result is
\[
 \opt_{2,2}\ \le\
 \frac{4947818891390187310632}{5635856085811200000000}
 <0.87791789145341 .
\]
The program \prog{code/upper.cpp} checks endpoints and bounds each
signed suffix by $M$ times the absolute endpoint bound in array
units. It bounds a path by $2M^2$ times the maximum positive endpoint
in those units. These fit in signed 64 bits. The sum, denominator
and decimal comparison use signed 128 bits. Running with $K=64$,
$\kappa'=\kappa$ returns the previous fraction
$154619366160837650896/176120502681600000000$ exactly.

\section{Which finite grids require lotteries?}\label{app:lottery}

\noindent\textbf{Uniform finite grids only.} All four propositions in this appendix use the specified equal point masses.
For two goods the smallest equally spaced grids requiring lotteries
have eight values with two bidders and five with three. For three
goods the corresponding number is three in both cases. Each entry
below covers every asymmetric deterministic auction. The gap column
gives a certified lower bound.

\begin{center}
\begin{tabular}{ccrrr}
\toprule
Bidders & Goods & First $b$ & Unrestricted value & Gap at least\\
\midrule
2 & 2 & 8 & $8663/8192$ & $3/16384$\\
3 & 2 & 5 & $110107/78125$ & $1/78125$\\
2 & 3 & 3 & $1490/729$ & $1/2187$\\
3 & 3 & 3 & $141770/59049$ & $3/59049$\\
\bottomrule
\end{tabular}
\end{center}
At eight values with two bidders and two goods the stated gap is exact.
The grid starts at $1/b$, with no zero type. The first occurrence
does not imply persistence on all finer grids.

The grid checks use $b$ equally likely values $1/b,\ldots,1$ per
coordinate. Utilities and payments are stored in units $1/b$.
For each file \prog{code/check_grids.py} checks every capacity, participation
and support comparison, nonnegative payments, and the equality of
revenue with a dual bound. For the latter it multiplies the capacity
and support inequalities, in less-than-or-equal form, by stored
nonnegative rationals. The resulting coefficients dominate the
revenue coefficients entrywise, so the unused slacks multiply
nonnegative variables. Equality proves global grid optimality.

\paragraph{Optimal grid revenues.}
\begin{center}
\begin{tabular}{ccrr}
\toprule
Bidders & Goods & Two values & Three values\\
\midrule
2 & 2 & $25/16$ & $109/81$\\
2 & 3 & $305/128$ & $1490/729$\\
3 & 2 & $227/128$ & $1160/729$\\
3 & 3 & $2745/1024$ & $141770/59049$\\
\bottomrule
\end{tabular}
\end{center}

\noindent All two-value files have integral witnesses. In the three-value
column the witnesses for $(2,3)$ and $(3,3)$ use lotteries.
The proof below distinguishes necessity from use by a particular
witness. Additional verified two-by-two values for $b=4,5,6,7,8$
are $1257/1024$, $3637/3125$, $4333/3888$, $2600/2401$ and
$8663/8192$. Some search runs reduced the problem by symmetries.
The stored certificates are expanded back to the unrestricted
coordinates and the checker uses no symmetry assumption.
With three bidders and two goods the values for four and five
levels are $12083/8192$ and $110107/78125$. The four-level certificate
is integral.

\noindent\textit{Equal grid masses only.}\par\nobreak
\setcounter{proposition}{2}\begin{proposition}[Three-point obstruction]\label{prop:parity}
With two bidders, three items and iid uniform draws from
$\{1/3,2/3,1\}$, the unrestricted revenue exceeds the deterministic
supremum by at least $1/2187$.
\end{proposition}
\begin{proof}
If an integral allocation attains the optimum, it also does so with
the least nonnegative utilities. These are integer in our scaled
units by the longest-walk formula. Every row of positive dual
weight must be tight, and every variable with strictly positive
coefficient slack must vanish. These equalities have integer
coefficients. They hold at \emph{every} optimal solution, including
those that distinguish the bidders or items. Relabeling goods 2
and 3 gives another optimal dual and hence more necessary equalities
on the very same variables.

Reduce the two sets of equalities modulo two. In \prog{code/parity.py}
the constant is bit zero and variable $(v,i,j)$ is bit
$1+4(2\,\mathrm{index}(v)+i)+j$ with zero-based indices, lexicographic
profiles and $j=3$ for utility. Insert rows by cancelling the highest
variable bit against previously stored rows with that leading bit.
When no such row exists store the row. The computation produces
the single constant bit $1$ after 4937 independent variable rows have
been stored. Thus a sum of necessary equations says $0=1$ over
$\mathbb F_2$. No integral optimizer exists. The unrestricted objective
is $4470/2187$ and deterministic revenue with least utilities is in
multiples of $1/2187$. This proves the gap.
\end{proof}

\paragraph{A slice test.}
Here and below we work in grid units, summing rather than averaging
over profiles. Let $c_j(v)$ be the stored dual capacity multipliers.
On each bidder's fixed-rival slice the net
\[
 N_i(z)=\sum_t\{p_i(t,z)-c(t,z)\cdot x_i(t,z)\}
\]
is nonpositive. Indeed the remaining dual inequalities consist only
of support and nonnegativity on that slice. The total shortfall from
the dual bound is exactly
\[
 \sum_{i,z}(-N_i(z))+
 \sum_{v,j} c_j(v)\Big(1-\sum_i x_{ij}(v)\Big).
\]
For a deterministic optimizer within its class use least utilities,
so $U(\mathbf 1)=0$ and every utility is integral. Its menu can be
filled in at all bundles $A$ by
$P(A)=\max_t\{t\cdot\mathbf 1_A-U(t)\}$.
These integers lie in $[|A|,b|A|]$. Taking the maximum of the
corresponding planes recovers $U$ and every assigned bundle still
pays its assigned price. Conversely any choice of maximizing bundles
implements the menu. Thus to upper bound $N_i(z)$ one may maximize
the net separately among utility ties at each type and enumerate
the integer menus. Discard a menu if forming the utility and taking
these maximum prices back changes it.

\noindent\textit{Equal grid masses only.}\par\nobreak
\setcounter{proposition}{7}\begin{proposition}[Three bidders and three items]\label{prop:threebythree}
For three bidders and three goods on the three-point grid,
the unrestricted revenue exceeds the deterministic supremum by
at least $3/59049$.
\end{proposition}
\begin{proof}
Call a bidder active if its report differs from $\mathbf 1$.
The exact check \prog{code/idle.py} applies the slice test with the
lowest type required to take a nonempty bundle. There are 267 candidate
menus and 2187 slices. The largest net is $-9$. Thus any such assignment
already costs at least nine units. Otherwise all inactive bidders get
and pay zero. Partition by the exact set of active bidders. Each part
has revenue at most the sum of its capacity prices, since for every
active bidder the omitted lowest term of its conditional net is zero.

For each of the three parts with exactly two active bidders the price
sum is 4240. Its two-bidder rule can be extended to the whole
two-bidder grid by using the one-buyer menu with singleton, pair and
triple prices $3,4,5$ when only one bidder is active, breaking ties
towards higher prices. It collects 115 units on each such part and
excludes the lowest report. Give inactive bidders zero throughout.
With an active rival, the lowest own outcome remains exactly as in the
original slice. With an inactive rival, the one-buyer menu applies to
the entire slice. Hence the extension is truthful and deterministic.
The preceding two-bidder obstruction gives at most
$4469-2\cdot115=4239$ for the original part. Adding three disjoint
unit shortfalls and returning to expected unscaled revenue proves
the claim.
\end{proof}

\noindent\textit{Equal grid masses only.}\par\nobreak
\setcounter{proposition}{8}\begin{proposition}[Two goods suffice on finite grids]\label{prop:twogoods}
With two goods and two bidders the first equally spaced grid
$\{1/b,\dots,1\}$ requiring lotteries is $b=8$. There the
deterministic revenue is at most $34651/32768$, versus unrestricted
revenue $34652/32768$. With two goods and three bidders the first
such grid is $b=5$, with deterministic revenue at most
$110106/78125$, versus unrestricted revenue $110107/78125$.
\end{proposition}
\begin{proof}
The stored primal and dual certificates give the unrestricted values
and integral optima for all smaller grids starting at $b=2$.
In particular the three-bidder four-point value is $12083/8192$.
At $b=1$ sell all goods to one bidder at full value.

For either claimed obstruction assume an integral rule attains the
optimum. Every slice must have zero net and every good of strictly
positive capacity price must be assigned. Apply the slice test,
retaining only menus of maximum net zero and only utility ties giving
the highest net at each report. Any other choice has strictly negative
net on the slice, since all maximizing selections of a menu are
truthful.

Here is the elimination in \prog{code/two_goods.py}. At each profile
form the union of remaining possible bundles separately for each
bidder. Enumerate tuples from these unions, keeping disjoint tuples
covering the positive-price goods. Delete any menu whose possible
bundles at this report occur in no such tuple for its bidder.
Revisit affected profiles until a list empties or no deletion is
possible. Every solution survives each deletion by its own assigned
tuple.

For two bidders there are 344 price lists, 722 choices of zero net
across the 128 slices, and 270 choices after the deletions.
For bidder one facing $(1,5)$ in grid units there are two choices.
Fixing either in turn and repeating the deletions produces an empty
list.

For three bidders there are 85 price lists, 9318 choices of zero net
across the 1875 slices, and 4401 after the deletions.
For bidder one facing $(1,3),(3,2)$ there are four choices.
Fix each in turn and repeat the deletions. In each branch visit
bidder one's slices in lexicographic order of rival reports.
Temporarily fix each remaining option and run the same deletions.
If a list empties, permanently remove that option in the branch
and propagate the removal. Every branch reaches an empty list.
All computations use integer arithmetic after clearing the
capacity-price denominators. The asserted gaps follow by
integrality of the scaled deterministic objective.
\end{proof}

\noindent\textit{Equal grid masses only.}\par\nobreak
\setcounter{proposition}{9}\begin{proposition}[Exact two-bidder eight-point gap]\label{prop:eight}
For two bidders and two goods on the eight-point grid the optimal
deterministic revenue is $34646/32768$. The gap is $3/16384$.
\end{proposition}
\begin{proof}
For attainability, \prog{certificates/menu8.txt} gives the 64 price lists of
bidder one followed by those of bidder two, in lexicographic order
of rival types. The bundles are $00,01,10,11$ in this order.
Among disjoint pairs of utility maximizers choose one maximizing
total payment, resolving any remaining tie lexicographically as in
\prog{code/menu8.py}. That script checks existence at all profiles and
the sum 34646. Every bidder gets a maximizing bundle at its menu
price and can always obtain at least the utility of the empty bundle.

To prove the upper bound, assign one menu to each of the 128 slices.
At profile $v$ write $s,t$ for the two slices meeting there.
For a candidate menu $x$ at $s$, let $h_s(v,x)$ be the highest
payment less capacity cost among its utility maximizers.
The individual cost $a_s(x)=-\sum_{v\in s}h_s(v,x)$ is nonnegative
by the slice test. For a pair of menus $x,y$, let $J_v(x,y)$ be
the highest total charge among disjoint utility maximizers,
or $-\infty$ if none exist. The pair cost
\[
 B_{st}(x,y)=\sum_j c_j(v)+h_s(v,x)+h_t(v,y)-J_v(x,y)
\]
is nonnegative since the chosen bundles use at most the full
capacity. Each pair of opposing slices meets just once.
Summing all individual and pair costs cancels the $h$ terms,
giving exactly 34652 minus the highest achievable charge sum for
these menus. The joint choices at different profiles are compatible
because every chosen bundle maximizes utility on its own menu.

Here are the finite search details for \prog{code/eight.py}.
Only costs up to six in total are of interest. Discard any menu
with individual cost over six and cap each pair cost at a common
value strictly above six. Discard a menu lacking a partner at any
one profile with pair cost plus both individual costs at most six.
At any stage one may remove a menu $x$ at $s$ if a different
remaining menu $y$ there satisfies
\[
 a_s(y)-a_s(x)+\sum_{t\sim s}\max_z
 \{B_{st}(y,z)-B_{st}(x,z)\}\le0
\]
over the remaining choices $z$ at each neighbor. Indeed this
substitution never increases the capped total. Remove one at a
time so that mutual substitutes cannot both be lost.

On the current lists, subtract row minima of every pair table
and then column minima of the remainder, adding them to the
respective individual tables. Transfer individual minima to a
constant $C$. Denote the resulting nonnegative tables by $a',B'$.
The cost of any choice with $x$ at $s$ is bounded below by
\[
 C+a'_s(x)+\sum_{t\sim s}\min_z
       \{a'_t(z)+B'_{st}(x,z)\}.
\]
This just omits nonnegative terms. Delete choices exceeding the
budget by this bound, repeat reductions to stability, then branch
on every remaining option at a nonsingleton slice. Empty lists
reject a branch. With singleton lists the bound is exact because
all pair and individual residuals vanish. Arithmetic is integral
after clearing the price denominators. Following preliminary
reductions at six, the search rejects a budget of five in 179 nodes
and recovers a witness at six in 13 nodes. Since the optimum
deterministic charge sum is integral, this proves equality.
\end{proof}

\paragraph{Exact minimum lottery frequency on three values.}
With two bidders, two goods and equal probabilities on
$\{1/5,4/5,1\}$, \prog{code/check_unequal.py} verifies an unrestricted
primal and dual of value $1841/1215$ and a deterministic rule
earning $613/405$. Indeed, sum over the 81 profiles in units of
$1/5$. The unrestricted optimum is $1841/3$, so the integer
deterministic objective is at most 613, attained by the witness.
The gap is exactly $2/1215$.

Every optimal rule uses lotteries on at least two profiles, and the
stored rule attains this minimum. To see necessity, write
$a=(4,1)$ and $b=(5,1)$ in grid units. The positive dual rows and
zero variables forced by positive coefficient slacks imply
\[
 x_{22}(a,b)+x_{12}(b,a)=1/3.
\]
The checker verifies this implication by rational elimination,
using the largest remaining variable as pivot and reducing the sum
on the left to the constant $1/3$. Thus one of these two profiles
uses a lottery. Apply the same identity to the optimum obtained by
exchanging the goods. It forces a lottery on a disjoint pair
of profiles. No symmetry of the original rule is needed.
Consequently the minimum lottery frequency is $2/81$.

In fact the best expected revenue when lotteries may occur on at
most $k$ profiles is
\[
 \frac{1839+\min\{k,2\}}{1215}.
\]
Only $k=1$ remains. Let $S=x_{22}(a,b)+x_{12}(b,a)$.
With at most one fractional profile, either this pair or its
item-swapped counterpart is integral. Relabel goods if needed.
Then $S=0$ or $S\ge1$. The exact checker \prog{code/frontier.py}
appends respectively $S\le0$ or $-S\le-1$ to the unrestricted
grid inequalities. Nonnegative rational row multipliers in
\prog{certificates/frontier.json.gz} give upper bounds $1840/1215$ and
$1822/1215$ respectively. The same file supplies a truthful rule
with one fractional profile earning $1840/1215$. Thus the least
lottery probability at revenue loss at most $\epsilon\ge0$ is
$2/81$ for $\epsilon<1/1215$, $1/81$ for
$1/1215\le\epsilon<2/1215$, and zero thereafter.

\paragraph{A robustness check outside the uniform model.}
Any grid gap $G>0$ proved here (in expected unscaled units,
with $b$ the common denominator of the labels) also gives a strict gap with iid draws from some smooth density bounded away
from zero on $[0,1]$, constructed below. Put $\alpha=G/(4m)$,
$\delta=\alpha/(4mnb^2)$ and $\eta=G/(4m^2 n)$.
In each coordinate independently, with probability $1-\eta$ take
a uniform grid label minus an independent offset with a common smooth
bump density in $(0,\delta)$, and otherwise draw a uniform value.
Conditional on no uniform draws, every deterministic auction earns
at most the deterministic grid optimum by the shared-offset argument
of Section~\ref{sec:transfer}. Elsewhere its total charge is at most $m$.

Mix a normalized optimal grid rule with weight $\alpha$ on the
truthful rule $x_i=t_i/n$, $p_i=|t_i|^2/(2n)$. Comparisons with
other grid labels and with the outside option have slack at least
$\alpha/(2nb^2)$. Thus throughout the cell $[t_i-\delta,t_i]$
(coordinatewise) the same row remains a best response and individually
rational, since comparisons change by at most $m\delta$.
Whenever all rivals are in cells offer that grid menu and zero,
choosing a maximizing row. Otherwise give zero. This is feasible
since at a profile outside the cells at most one bidder can receive
anything. Charges are nonnegative. With no uniform draws the revenue
loss from mixing is at most $\alpha m$, so the gap is at least
$(1-mn\eta)(G-\alpha m)-m^2n\eta\ge5G/16$.
In particular the two-bidder two-good smooth example from the
three-value grid has a gap of at least $1/1944$. This does not
transfer the gap to continuous uniform values.

\section{Source comparison, checks and remaining limits}\label{app:source}
The starting repository was that of our earlier text (Atashbar, 2026a), version 1.3, commit
\prog{7020d174044517f2403c779f59fd1a09c8bd0fb2}. It contains a
463-page paper. The replication package includes a full source
inventory with digests, the run logs, and a script for replaying the
upstream checks against that commit. The analytic dependency review
concentrated on the following arguments. No claim of a line-by-line
independent proof audit of all 287 numbered results is made.

\begin{itemize}
\item Annex A's normalization, outcome-wise implementation, shared
offsets, smoothing and exceptional-slice repair extend in dimension.
Sections~\ref{sec:incentives} to~\ref{sec:recover} rederive them. That paper minimizes a norm on both
utilities and allocations. Here only allocations are penalized and
the correction comes from walks, cycles and itemwise scores. The
selectors need not agree in a nonunique problem.
\item The closed-graph product argument of Annex E.1 uses disjoint
rival arguments for two bidders. With three bidders, the menus of
bidders 1 and 2 both depend on report 3. Taking closures independently
can lose this common argument. Section~\ref{sec:random} retains the entire indexed
array. The entry-fee argument of E.2 extends to all dimensions.
The two-dimensional calibration is given explicitly in Section~\ref{sec:bench}.
Like the capacity-price dual of Theorem 10, Annex E.5 of Atashbar (2026a), the dual in
Section~\ref{sec:dual} allows singular measures. It differs in using bidder-specific scores,
participation measures and matrix measures in place of conditional menu values. Theorem 213 in Annex M
already uses a positive semidefinite matrix measure in two dimensions.
There the common item price is corrected by lower-face measures.
Equation~\eqref{eq:balance} instead constructs bidder-specific scores
and participation measures as limits of weighted paths, allows an
arbitrary number of coordinates and handles the quadratic selection.
Theorem 253 of that source obtains a common rival-dependent exclusion
field by mixing optimal auctions. The explicit set in Section~\ref{sec:excl} is
a uniform inner bound.
\item Annexes B, C and E.6 use two-dimensional rectangles, paired
reciprocal prices, and a threshold path with exactly two competing
bidders. Appendices~\ref{app:lower} and~\ref{app:upper} verify the changes used here. The
four-corner argument uses affine scores within cells, and the
single random threshold implements both marginal probabilities
on each such array. Generalization of that path formula is not
assumed.
\item The original scripts reproduced the grid values, the
interpolated deterministic revenue, both joint threshold
recursions, and the stored structural checks. The separate integration
of Jiarui Fang's earlier rule gave $0.8765143484197\ldots$.
The upstream Bayesian numerical checks were replayed as benchmarks.
We did not rebuild third-party Lean projects. The long conditional
price analysis in Annexes F--O, including the source's Theorems 65
and 67, is not a premise of any theorem here.
\end{itemize}

The source reports (Theorem 67 of Atashbar, 2026a), through computer-assisted steps, that a
bidder-symmetric optimizer in the two-by-two problem must use lotteries. The canonical selection
above is symmetric up to null sets, so by that result it uses lotteries on a set of positive
probability. An asymmetric
deterministic solution is a separate possibility. A proof or
disproof would decide whether the explicit tests in \eqref{eq:gaptest}
ever succeed for $(2,2)$. The finite examples in Appendix~\ref{app:lottery} and permutation averaging leave
this question open. Two supplementary notes in the repository,
\prog{supplements/singleton_floor.tex} and \prog{supplements/upper_edge.tex}, derive
necessary price restrictions that a deterministic optimum of this continuous case would
have to satisfy. They assume that such an optimum exists and take results of the source's
Annexes as premises. They play no role in the results of this paper.

\paragraph{Calculations used in Appendix~\ref{app:detopt}.}
The folder \prog{deterministic/} holds the programs and stored data. The stored certificates are checked with integers and
rational numbers.
\begin{itemize}
\item \prog{deterministic/check.py} checks 295 identities, derivatives and numerical comparisons used in the proofs
of Appendix~\ref{app:detopt}, with a computer algebra system.
\item \prog{deterministic/corner/check_corner.py} recomputes an upper certificate on 36 intervals and the two savings used in
Theorem~\ref{F:splitcharge}, and integrates the menu of Appendix~\ref{app:lower} exactly.
\item \prog{deterministic/verifyforce/} bounds the corrected revenue in Theorem~\ref{F:imbalance}, with two
implementations of the path recursion.
\item \prog{deterministic/bound/} gives the bound and the four sums behind Theorem~\ref{F:quadprice} and
Corollary~\ref{F:nosaturated}, with a second program that integrates in a different way.
\item \prog{deterministic/menu/} computes the revenue ceiling of Theorem~\ref{F:conditional-ceiling} from a stored
integer field and stored charges, with two implementations, and the exact revenue of the comparison auction.
\end{itemize}
These programs check the stated arithmetic for the stored data. They do not check the passage to continuous
values, the feasibility of the changed menus, the arguments about sets of measure zero, or the cited results. The
results of Atashbar (2026a) that Appendix~\ref{app:detopt} uses, among them the conditional uniqueness of its Theorem 220 and
the threshold bounds of its Theorems 93 and 94, are inputs and were not proved again here.
The remark above that the source's Annexes F to O are not a premise of any theorem here concerns the statements of
versions~1.0 to~1.3. Theorem~\ref{thm:detopt} and Appendix~\ref{app:detopt} do use results from those annexes.

\paragraph{Calculations used in Appendix~\ref{app:exact}.}
The folder \prog{exact/} holds three programs, which use exact arithmetic with a computer algebra system, and their stored output \prog{exact/checks.txt}.
\begin{itemize}
\item \prog{exact/verify.py} checks the two polynomial laws of Proposition~\ref{G:poly} by counting roots of polynomials with rational coefficients. It checks the score formula (G.10), its balance identity, the revenue $R_1$ and the
probability of the region in Theorem~\ref{G:region}, and the lotteries and payments at six reports. It checks the
divergence and boundary identities for the designated additive bidder in the proof of Theorem~\ref{G:family}. For the example of Corollary~\ref{G:high} it compares the auction with all other assignments and with
misreports of the first value on a grid, at 150 profiles in each of the two models.
\item \prog{exact/uniform_region.py} evaluates the auction and the scores of Theorem~\ref{G:region} at exact reports. It refuses profiles at which no bidder reports both values at most $1/3$. It is an evaluator, not a check.
\item \prog{exact/separated.py} evaluates the auction of Corollary~\ref{G:high} in both models. It is an evaluator as well.
\end{itemize}
These programs check algebra and special cases. The obstruction, the reductions, the conditional rule and the optimality proofs are analytic, and no program checks them.

\section{The two-thirds reserve with two bidders and two goods}\label{app:reserve}

\noindent\textbf{Uniform values only.} Every numbered result in this appendix assumes independent unit uniforms. See Section~\ref{sec:ledger} for the uses of that assumption.
Suppose a deterministic auction earns as much as any truthful lottery.
We prove that whenever the rival values an item above $2/3$, the price
of that item alone must exceed $2/3$ almost everywhere. The conclusion
allows different menus for the bidders and allows bundle premiums.
The bundle price is at least $(4-\sqrt2)/3$ at almost every
rival report. It exceeds this floor by a uniform positive margin
if either rival value exceeds $2/3$. We also identify where the
largest purchase threshold first exceeds $2/3$ and rule out a
jump there. The proof combines a change in two menus
at once with computable bounds for the revenue lost under particular
purchase restrictions. Two integer calculations check each continuous
bound. Whether a deterministic auction can attain the unrestricted
optimum remains unresolved.

\subsection{Result and proof strategy}\label{sec:Eresult}
Two bidders have independent values uniform on $[0,1]^2$. Values are
additive. Utilities are quasilinear, the outside option is zero,
and truthfulness and individual rationality hold in dominant strategies,
in expectation over mechanism randomization at every profile.
A mechanism may withhold goods. An \emph{order} specifies a bidder
and which physical good is first. There are four orders.

In each order write $(x,y)$ for bidder $i$'s values and $(t,r)$ for
bidder $j$'s values. The first singleton, second singleton and bundle
prices offered to $i$ are $P_i(t,r), B_i(t,r), C_i(t,r)$. Write $P_j(x,y)$ for the first
singleton price offered to $j$ for the same physical good when $i$ reports $(x,y)$, and put
\[
 A=2/3,\qquad R=\sqrt{2/3},\qquad
 E_i(t)=\{(x,y):P_j(x,y)<t\},\qquad q_i(t)=\esssup_{E_i(t)}x ,
\]
using zero for an empty essential supremum. A rival report is
\emph{pure} if $0<r<\min(1/3,R-t)$. On this strip the only possible
competing award is the first singleton.

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{theorem}{6}\begin{theorem}\label{thm:reserve}
Suppose a deterministic auction attains maximum expected revenue
among all feasible mechanisms, including lotteries. In all four orders,
\[
 q_i(A)\le A,\qquad q_i(A+)=A,\qquad q_i(t)>A\quad(A<t\le1).
\]
In particular $P_i(t,r)>A$ for almost every $(t,r)$ with $t>A$.
For some $\eta>0$, on almost every pure report with $t<A+\eta$
one has
\[
       C_i\le P_i+B_i,\qquad P_i=\max(A,q_i(t)).
\]
\end{theorem}
The strict inequality for a singleton says what the bidder would pay
to buy that item alone. It imposes no such minimum on the price of
adding the item to a purchase of the other one.

\paragraph{Why both bidders matter.}
If a first price falls below the proposed floor, it creates an
obstruction to selling the good to the other bidder. At the first
onset of this obstruction there are two possibilities. A sudden rise
in price would require a positive-area set of identical prices in the
opposite order. A small lottery bounds the cost of removing those
obstructions. Continuous onset would put all four orders in a region
where their combined revenue falls below that of a known feasible
auction. The two arguments meet at the exponent three in the jump
estimate. Section~\ref{sec:Ebundle} uses the resulting local comparison
of the two bidders to obtain a global bundle price bound.

\paragraph{Relation to earlier work.}
The starting point is our earlier text (Atashbar, 2026a), especially the
one-item prohibition, premium tests, shifts of reports and joint
score bound. Its Theorems 87 and 277 derive related conclusions with
additional restrictions on premiums. We adapt those arguments under
CC BY 4.0 and give the variations used here explicitly. The new certificates use the feasible deterministic lower bound of
Appendix~\ref{app:lower}. Lemma~\ref{lem:restore} gives an all-report restoration for any numbers of goods and
bidders. The supplementary note \prog{supplements/singleton_floor.tex} with its price floor $11/18$
is superseded for that floor. The present proof does not assume the numerical restrictions of that note.

\subsection{Conditional menus and prohibited purchases}\label{sec:Ebasic}
At a fixed rival report, DSIC forces a common price for every
allocation actually chosen. Subtracting utility at zero from the
utility of a bidder preserves incentives and increases revenue weakly,
so at an optimum utilities at zero vanish almost everywhere. In a
deterministic mechanism the conditional utility has the form
\[
      f(x,y)=\max(0,x-P,y-B,x+y-C).
\]
Indeed one can include all chosen options and the outside option.
The canonical prices $1-f(1,0),1-f(0,1),2-f(1,1)$ leave this
maximum unchanged by monotonicity and the coordinate slope bounds.
They are measurable and
$P,B,C-P,C-B\in[0,1]$. We call $C\le P+B$ a discount, allowing
equality. The conditional revenue of any normalized menu with
convex utility and slopes in $[0,1]^2$ is
\begin{equation}\label{eq:edge}\tag{E.1}
 {\cal L}(f)=\int_0^1[f(1,y)+f(y,1)]\,dy-3\int_{[0,1]^2} f .
\end{equation}
Integration by parts in the payment $v\cdot\nabla f-f$ proves the
identity. All changed utilities below are convex and normalized with
the indicated slopes. They give truthful menus by the supporting
plane inequality. Conditional allocations are gradients off null sets.

\paragraph{Null sets and conditional tests.}
We use comparisons almost everywhere. To restore feasibility at every
report, average utility and allocations over joint dyadic cells of
side $h$. Comparing two own cells with the same rival cell using the
same rival draw shows that the averaged supporting inequalities err
by at most $4h$. Averaged utility is therefore equicontinuous up to
$4h$ in the own coordinates. Joint differentiation and Fubini give
convergence on a dense set of own types for almost every rival.
Finite nets then give uniform convergence in own type on each such
slice. At every profile select a joint cluster point of the averaged
allocations by nested closed subcubes, always choosing the first
child visited infinitely often. This is measurable and preserves
capacity. Pass to the limit in every supporting inequality at each
base point on the uniformly convergent slices. On any remaining
rival slice set that bidder's utility and awards to zero. The Cauchy
test is Borel since the averages are step functions. This restores
all comparisons and changes no integral. See also Lemma~\ref{lem:restore}.

A \emph{regular} report will mean a report in the common
full-measure domain of the comparisons being used. At almost
every rival report a bidder maximizes conditional revenue
subject to the other bidder's actual claims. Here is a justification
that includes competitors outside a countable family. The normalized
convex utility functions with the specified slope bounds form a compact
metric space in uniform norm. Uniform convergence implies convergence
of gradients almost everywhere by the supporting inequalities.
Consequently the integral of positive capacity violations is continuous
in the utility and measurable in the report. For any closed subset
of the compact space, maximizing revenue less an integer times that
integral gives a measurable value by a countable dense subset.
Taking the integer to infinity gives the constrained maximum there,
with value minus infinity if infeasible, by compactness. Nested finite
closed covers of shrinking diameter, retaining the first child with
unchanged value, select a measurable optimizer. This proves the
conditional assertion by replacement. For the explicit perturbations
in mixtures below one can equivalently test rational step sizes and
select the first strict gain on the measurable set where it is possible.

\paragraph{Common exclusion.}
Charging a small additional fee for any nonempty purchase changes
utility to $(f-\epsilon)_+$. By \eqref{eq:edge} its revenue derivative is
at least $1-3|\{f=0\}|$. Thus the area of the no-sale set is at least
$1/3$. This also holds for the intersection of the four no-sale sets
at a common report, by mixing the relabeled optimal auctions. In
particular $PB\ge1/3$, $P,B\ge1/3$ and $C\ge R$ since the zero
set lies in the price rectangle and below $x+y=C$.
This proves the claim about pure reports. On them the conditional
optimum $V_i(t)$ has the sole extra constraint of no first award on
$E_i(t)$ and is nonincreasing in $t$.

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{lemma}{4}\begin{lemma}\label{lem:prices}
On a pure report a discounted menu has $P=\max(A,q_i(t))$,
$B\le A$. A premium $s=C-P-B>0$ satisfies
\[
 Q=P+s=q_i(t)>A,\qquad P>16/25,\qquad
 A-P\le\frac{s^3}{3(B+s)^2}.
\]
The premium conclusions and the discounted inequality $P\ge A$
hold even throughout $r<1/3$.
\end{lemma}
\begin{proof}
The first sale threshold is
\[
 T(y)=\min(P,C-y)+(y-B)_+ .
\]
Under discount it decreases weakly from $P$ to $C-B$.
The revenue from the three purchase areas is
\begin{align*}
 F(P,B,C)&=P(1-P)(C-P)+B(1-B)(C-B)\\
 &\quad+C[(1-C+P)(1-C+B)-(P+B-C)^2/2].
\end{align*}
Its singleton derivatives are $(2-3P)(C-P)$ and $(2-3B)(C-B)$.
For $r<1/3$, raising $P<A$ slightly adds only second awards
replacing first purchases. There was no reverse bundle against
such a purchase and $r<1/3$ precludes its second singleton.
This is profitable since $C\ge R$. At pure reports $P\ge q_i(t)$
by the threshold formula. A cut above both $A,q_i(t)$ only
introduces first purchases at $x>q_i(t)$ and is profitable.
Reducing $B>A$ only removes first awards and is also profitable.
At an initially zero upgrade use the derivative just after the cut.
At a separate price the same first derivatives hold for a cut
into premiums by the formulas below, provided the other price is
less than one. With the other price equal to one, cutting a price
$p>A$ at separation simply reduces a one-good price, giving
gain rate $2p-1>0$.

For a premium put $U=B+s$. The singleton areas are
$(1-P)U-s^2/2$ and $(1-B)Q-s^2/2$, and the bundle area is
$(1-Q)(1-U)$. On $r<1/3$ the reverse buyer receives the first
item wherever $P_j<t$. Hence $q_i(t)\le Q$.
If strictly smaller, reduce $C$ a little. Only replacements
of positive purchases can change the allocation, new first sales
have $x>q_i(t)$, and the second singleton in reverse is impossible.
When $C$ is lowered, $Q=C-B$ and $U=C-P$ decrease together. At crossed values $k$ of $Q$
and $l$ of $U$ the gain rate is $2(k+l)-1-3kl$, positive in the interior of $[1/3,1]^2$ and
nonnegative on its boundary, by the four corner values.
This proves equality.

Replace the first offer by $x-P+\delta(y-U)$.
No first award is added, and the second good is safe as before.
The derivative from \eqref{eq:edge} on the first singleton cell is
\[
 \int_0^U (U-y)[3(1-P-(y-B)_+)-1]\,dy
       =[(2-3P)U^2-s^3]/2\le0 .
\]
This gives the cubic estimate and $A-P<s$.
For $P\le1/2$, $s\le1-1/(3P)\le1/3$ would give
$A-P\le s/3\le1/9$, impossible. On $1/2<P<A$ use
$B>1/2$, giving $A-P\le (1-P)^3/[3(3/2-P)^2]$.
This decreasing bound at $1/2$ first gives $P\ge5/8$,
and at $5/8$ gives $P>16/25$.
\end{proof}

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{lemma}{5}\begin{lemma}\label{lem:contact}
If $T(\ell)>A$ at $\ell=C-P$ on the pure strip, then
$(T(\ell),\ell)$ is in the essential closure of $E_i(t)$.
Thus a discounted menu with $P>A$ has contact at $(P,\ell)$,
and a premium has contact at $(Q,U)$.
\end{lemma}
\begin{proof}
Write $f=\max((y-B)_+,x+a(y))$, $a=-P+(y-\ell)_+$.
Add $\delta(e-|y-\ell|)_+$ to $a$ for $0<\delta<1/2$.
The resulting slopes are nondecreasing in $[0,1]$, including
one-sided endpoint cases. Any extra first sale is within $2e$
of the contact in both coordinates. With no prohibition there the
gain derivative is at least
$\int(3T-2)(e-|y-\ell|)_+\,dy>0$ for small $e$, by the right
edge and area contributions. The top edge cannot lose.
\end{proof}

\subsection{Three revenue exclusions}\label{sec:Etests}
Section~\ref{sec:Efields} below gives exact integrals for the numerical
exclusions. On the pure strip write $s,Q,U$ as in Lemma~\ref{lem:prices}
and put
\[
 H=\lim_{\epsilon\downarrow0}\esssup
       \{y:(x,y)\in E_i(t),\ x>Q-\epsilon\}.
\]
For a premium $H\ge U$. Write $V$ for the chosen pure revenue.

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{lemma}{6}\begin{lemma}\label{lem:prem}
For a pure premium,
\begin{align*}
 B&\le1/2+s(3P+s-2)/4\le17/32,\qquad Q+H\ge5/4,\\
 V&\le17/36-s/4,\qquad
 V\le17/36-s/3\quad(0<s\le27/200).
\end{align*}
If $\limsup P\le A$ along such menus and $s$ tends
to $s_0\le17/200$, every other order at the same reports has
limiting upper revenue at most $4977/10000+17s_0/100$.
\end{lemma}
\begin{proof}
Consider the utility
\[
 \max(0,x-P,x-P+\delta(y-B),y-B+\delta s,x+y-C+\delta s).
\]
No first good is added. Below $B$ the first plane is unchanged.
Between $B$ and $U$ its increase is at most the second singleton
increase and the tilted plane beats the changed bundle. Above $U$
the bundle dominates the tilt and its comparison with the second
singleton is unchanged. The second good is free.
Compared with reducing all nonempty prices by $\delta s$, the
first-order utility increment is smaller on the first singleton cell
by $s$ below $B$ and $U-y$ above it. Formula \eqref{eq:edge} gives
\[
 0\ge s(3PB-1)+(2-3P)(sB+s^2/2)-s^3/2
    =(2B-1)s+(2-3P-s)s^2/2 .
\]
Both upper edges are active almost everywhere because $P,B<1$.
Now $P+s\le1$ and $s(1-2s)\le1/8$ give the second bound on $B$.

\paragraph{Height of the prohibition.}
For $H<c<A$, perturb the no-first and first branches
$(y-B)_+$ and $-P+(y-U)_+$ by subtracting respectively
\[
 \delta\min((y-B)_+,A-B),\qquad
 \delta\min(\max(s,y-B),c-B).
\]
The new slopes are ordered in $[0,1]$. The first threshold rises
weakly below $U$, stays at $Q$ up to $c$, then falls by at most
$\delta(A-c)$. This is safe by the definition of $H$. Taking the
revenue derivative and then $c\downarrow H$ gives, when $H<A$,
\begin{equation}\label{eq:height}\tag{E.2}
 (H-1/2)^2\ge(B-1/2)^2+\tfrac32 Q(A-H)^2
                +(2-3P)s(B+s/2)-s^3/2 .
\end{equation}
Indeed the common increment $-\min((y-B)_+,c-B)$ contributes
$(B-1/2)^2-(c-1/2)^2$. The extra subtraction on $x<Q,y>c$
adds $3Q(A-c)^2/2$ by integrating the area and top terms.
The remaining adjustment on the first singleton cell is
$-s$ below $B$ and $y-U$ between $B$ and $U$,
giving the final two terms. If $Q=1$, retaining the larger
edge increment gives the same lower bound on the gain.

If $H\le1/2$, then $s\le1/6$ and
\[
 1/36\le\tfrac32Q(A-H)^2
 \le -s^2+(1-3s)s(1/2-s/2)+s^3/2
 \le s/2-8s^2/3\le3/128,
\]
impossible. If $Q+H<5/4$, write $z=Q-A>0$.
Then $1/2<H<7/12-z$, so $z<1/12$.
By \eqref{eq:height},
\[
 z/3<(A-H)^2-(H-1/2)^2
          \le (3P-2)s(B+s/2)+s^3/2 .
\]
For $P\ge A$ the right side is at most $3zs(7/12)+s^3/2<z/3$
because $s\le z$. Otherwise $z\ge 2s/3$ by the cubic estimate,
and $s<9/25$ gives the contradiction.

\paragraph{Revenue.}
As a polynomial in $P,B,s$ the premium revenue at $P=A$ is
\[
 17/36-(B-1/2)^2-s/3+s^2(-1+3B/2+s).
\]
Its derivative in $P$ is $1-2P+(3B-2)s+3s^2/2$, negative
above $A$ for $s\le1/3$. For $P<A$ one has $B>1/2$,
so on $[P,A]$ the derivative is at least $-3/8$.
By Lemma~\ref{lem:prices}, $A-P\le s^3/[3(1/2+s)^2]<3s/50$.
Use $s<9/25$ and
$(9/25)(-1+51/64+9/25)+(3/8)(3/50)<1/12$ for the first
bound. For $s\le27/200$ the extra term from lowering $P$ is
at most $s^3/2$. Now $-1+51/64+3s/2<0$.

For the last claim take limits along a convergent subsequence of all
prices. The common zero set lies in the rectangle of sides
$A$ and $1/2+s_0^2/4$ and under every bundle-price line. Its
area is at least $1/3$ by continuity of the polygon areas. Thus
each bundle price is at least $7/6-s_0/\sqrt3$, by cutting the
upper corner of this rectangle. For any discounted pure menu with
$C\ge c$, $1\le c\le5/4$, revenue is bounded by
\[
 F(A,A,c)=4/9+z/3-z^3/2,\qquad z=2A-c .
\]
Indeed increase $B$ to $A$ and decrease $P$ to $\max(A,C-A)$
using the derivative signs. If $C>2A$ the result is separate
with revenue at most $4/9$. Otherwise decrease $C$ to $c$,
using the displayed polynomial. These moves compare values of the polynomial $F$ only; the intermediate prices need not
form feasible menus. At $c=7/6$ its value is below $4977/10000$ and the slope
in $s_0$ on $c=7/6-s_0/\sqrt3$ is at most $7/(24\sqrt3)<17/100$.
Premium revenues already obey a smaller bound.
\end{proof}

\paragraph{Propagation to a region of rival reports.}
For $a\ge A$ define
\[
 {\cal W}(a)=\{(v,w):v>a,\ w-v<1/(3a)-a\}.
\]
At $(x,y)\in E_i(t)$, the rival first price is below $t$ and
its second price exceeds $1/(3t)$. If $t\le a$, every rival in
$\mathcal W(a)$ therefore takes the first item. Fubini implies that
almost every corresponding forward menu obeys the same first
prohibition, and earns at most $V_i(t)$. This conclusion also
passes to a sequence with $\limsup t\le a$ by strictness of both
wedge inequalities, applying Fubini to countably many reports.

If prohibitions approach a point $(Q,H)$ with $Q\ge A$ and
$Q+H\ge c$, a discounted response must have $P'\ge Q$ and
either $C'\ge Q+H$ or $C'-B'\ge Q$. Hence it makes no first
sale on $x<A,x+y<c$. If a prohibition also approaches $(Q',U')$
with $Q'\ge A,\ U'-Q'\le d$, then a premium response with
$P'<A$ must satisfy
\[
       1/(3P')-P'\le B'-P'\le d .
\]
Otherwise its first singleton strictly beats empty and the second
singleton at that point. These statements hold also for limits of
pressure points by the same strict comparisons.

In the premium case $d=B-P\le 1/2-P+(1-P)(2P-1)/4$ by
Lemma~\ref{lem:prem} and convexity in $s$ on $[0,1-P]$.
For $P<A$ the cubic bound with $s<9/25$, $B>1/2$ gives
$P>129/200$. Thus $d<-119/1000<1/(3p)-p$ at $p=23/36$.
Use the two points $(Q,U),(Q,H)$ to conclude that the response
in that order cannot give the first item on
\begin{equation}\label{eq:banp}\tag{E.3}
               x<23/36,\quad x+y<5/4 .
\end{equation}

For a discounted pure menu with $P>A$ we will use
$\ell-P<-1/12$. Otherwise $z=A-\ell\le1/12-(P-A)$.
Raising $B$ to $A$, the excess of the resulting numerical revenue
over feasible separate prices $(P,1/2)$ is
\[
 \tfrac32(P-A)z^2-z^3/2+z/3-1/36<0 .
\]
It increases in $z$ on the stated interval. Substituting
$z=1/12-v$, $v=P-A$, gives
$2v^3-3v^2/8-5v/16-1/3456<0$.
This proves the claim. With $C\ge7/6$ the point $(P,\ell)$
therefore excludes first sales in the response on
\begin{equation}\label{eq:band}\tag{E.4}
                x<22/36,\quad x+y<7/6 ,
\end{equation}
since $1/(3p)-p>-1/12$ at $p=22/36$.

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{lemma}{7}\begin{lemma}[Three exclusions]\label{lem:exclusions}
Put $r_*=1498/10000<R-A$ and
\[
       D(s)=\min\{61/1000,\ s^3/[6r_*(1/2+s-r_*)]\}.
\]
The following configurations are impossible. Each statement about
a sequence includes a constant sequence.
\begin{enumerate}
\item A sequence of pure premium menus with sizes tending to
$s\ge17/200$ and $\limsup t\le A+D(s)$.
\item A sequence of pure premium menus with sizes tending to
$0\le s\le17/200$, $\limsup P\le A$ and $\limsup t\le A+D(s)$.
\item At a single regular $t<A$ all four pure menus are either
premium or discounted with $P>A,C\ge7/6$. This also holds for
sequences of common reports tending to $t=A$ from either side,
where every discounted menu has $P>A$ and limiting lower
bundle price at least $7/6$.
\end{enumerate}
\end{lemma}
\begin{proof}
In the first case use \eqref{eq:banp} and the premium revenue
bounds on $\mathcal W(A+D(s))$. In the second case
$D(17/200)<1/600$, so use $\mathcal W(A+1/600)$, \eqref{eq:banp},
and all four caps in Lemma~\ref{lem:prem}. In the third case
each order has the prohibition \eqref{eq:band} and revenue at most
$4977/10000$ on $\mathcal W(A)$. In passing to limits take a
subsequence with a fixed pattern of premiums and discounts and
converging prices. The strict contact comparisons just proved
pass to the limit as weak bounds. Section~\ref{sec:Efields} gives the contradictions; they rest on the certified integer
computations described there.
\end{proof}

\subsection{How a jump would be paid for}\label{sec:Ejump}
The functions $q_i$ are nondecreasing and left continuous by continuity
from below of their defining sets. We study the first onset of
$q_i>A$, distinguishing the largest first threshold from the price
of the singleton. Weights in the smoothing below are deliberately
unequal. This lets the bound on the price jump use the full width
of the opposing strip.

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{lemma}{8}\begin{lemma}\label{lem:jump}
Suppose $\mu=\inf\{t:q_i(t)>A\}\le A$ and every pure premium
just to the right of $\mu$ is at most $17/200$.
Then $P$ has an essential right limit $b$ there, and
\[
       q_i(\mu+)=b+\sigma_*,\qquad
       \sigma_*=\lim_{t\downarrow\mu}(C-P-B)_+\in[0,17/200]
\]
in the same sense. If $b>A$, put $s=q_j(b)-\mu$. Then
$16/25<\mu\le A$, $A-\mu<s\le1-\mu$ and
\begin{align}
 (3b-2)(R-\mu)
 &\le \frac{s^3-(2-3\mu)(1/2+s)^2}{2(1/2+s-R+\mu)},\label{eq:jumpcubic}\tag{E.5}
\end{align}
In particular
\[
 b\le A+\frac1{162(3/2-R)(R-A)}<0.727.
\]
There are regular pure reverse premium menus at $x\uparrow b$ with
first price exactly $\mu$ and premium tending to $s$.
If $b\le A$, a strict jump $q_i(\mu+)>A$ requires
$\sigma_*>0$ and the upper menus are eventually premium.
\end{lemma}

\begin{proof}
\textbf{Right limits.}
Write the upper pure utility as
\[
 g(x,y)=\max\{b_g(y),x+a_g(y)\},\quad
 b_g=(y-B)_+,\quad a_g=-P+(y-C+P)_+.
\]
Its first threshold $T_g=b_g-a_g$ is 1-Lipschitz, with
$T_g(0)=P$. It is constant on $[A,1]$ since $B,C-P\le A$,
using $17/32+17/200<A$ for premiums.
For any two regular upper pure menus average their $a$ branches
and their $b$ branches separately and take the maximum.
The resulting utility is convex, normalized and has legal slopes.
Its threshold is the mean of the two thresholds, so it is
feasible for the smaller first rival value by nesting of $E_i$.

The revenue of a normalized utility equals the two upper-edge
integrals minus three times the area integral. Integrating first
in $x$ for $g=b_g+(x-T_g)_+$ gives
\[
 b_g(1)-2\int_0^1 b_g+
 \int_0^1 [(1-T_g)-3(1-T_g)^2/2]\,dy
 + (1-T_g(1))^2/2 .
\]
Consequently the mixed-branch gain above mean revenue is
$3\int_0^A(T_g-T_{g'})^2/8$, by cancellation on $[A,1]$.
It is at most half the difference of the two pure optimal values.
These values are bounded and nonincreasing in $t$, by nesting.
The thresholds are therefore Cauchy in $L^2[0,A]$ as $t\downarrow\mu$,
uniformly over regular slices. The common Lipschitz bound and
constancy above $A$ give uniform convergence to a threshold $T_*$.
Put $b=T_*(0)$. Since $q_i(t)>A$ above $\mu$,
$q_i(t)-P=(C-P-B)_+$ there. This proves the limiting assertions,
including the case $b\le A$.

\paragraph{Crossing the jump.}
Suppose $b>A$. Fix $0<\lambda<1$, $\alpha=(1-\lambda)/\lambda$,
$0<r_0<\min(1/3,R-\mu)$, and for small $h>0$ set
\[
 T_-=t-\alpha h(1-t),\qquad T_+=t+h(1-t),\qquad
 H_h=\frac{h(1-\mu)}{\lambda(1+\alpha h)} .
\]
The interval $T_-<\mu<T_+$ has length $H_h/(1-h)$
and $T_+\le\mu+H_h$ there.
Smooth with weights $\lambda,1-\lambda$, giving $i$ the
weighted mean of its two conditional menus at $(|T_\pm|,r)$,
and $j$ the weighted mean of its utilities evaluated at
$((T_\pm)_+,r)$. A reverse modification specified below is
made before smoothing and is feasible on its own.
The first allocation of $j$ does not exceed its ordinary
weighted mean, since the chain-rule factors $1+\alpha h,1-h$
have mean one and the allocations are ordered by monotonicity.
Clamping gives zero first allocation at a negative shifted value.
The second allocation at first value zero persists at the
reflected value since a first singleton cannot sell that close
to zero. This verifies capacity. Convexity and normalization
hold, since positive first prices are bounded away from zero.

Smoothing costs $o(h)$ for fixed $\lambda$.
The reflected first-value density is
\[
 \lambda\frac{1+\one_{t<\alpha h}}{1+\alpha h}
 +(1-\lambda)\frac{\one_{t>h}}{1-h}.
\]
It integrates to one and differs from one by $O(h^2)$ outside
an $O(h)$ strip at zero. For $i$ subtract the limiting conditional
revenue at zero and use bounded convergence. This limit exists
for almost every $r$. Indeed for $t<1/3$ the reverse first
singleton cannot win and both reverse awards are nondecreasing
in $t$, since only the bundle can become more attractive. Thus
the best responding revenue is nonincreasing there up to null
sets, by conditional optimization.
For $j$ apply the same calculation to utility, using the uniform
Lipschitz bound, including on the top edge. Clamping instead of
reflecting costs $O(h^2)$ and the right edge is fixed.

\paragraph{Adding an offer.}
On the crossing with $0<r<r_0$ write $f,g$ for the lower
and upper pure menus of $i$. The lower menu is discounted
with first price $A$ and $l=C_f-A\ge R-A$.
Take $0<w<\min(R-A,1/3,(b-A)/4)$.
Replace its first plane by $x-A-\delta(l-y)$ for small
$\delta>0$, calling the result $f_\delta$.
Above $l$ the bundle dominates this plane. Below $l$ the
threshold rises by $\delta(l-y)$, at exact loss
$\delta^2l^3/2$ by horizontal integration since $3A-2=0$.
Replace the mean by the maximum of
\[
 \lambda f_\delta+(1-\lambda)g,\qquad
 \lambda[x-A-\delta(l-w)]+(1-\lambda)[x+a_g(y)] .
\]
Both branches are convex with legal slopes and the maximum
is normalized. A strict utility gain requires $y<w$ and
$x>T_g(y)-e(w-y)$, $e=\lambda\delta/(1-\lambda)$,
by comparison with the tilted first offer paired with each
branch of $g$. Here the tilted first offer wins in $f_\delta$
since $x\ge b-w-ew-o(1)>A+\delta$.
The increment is at most $\lambda\delta(w-y)$ and attains
it at $x=1$. Thus the gain per slice net of the tilt is at least
\[
 \lambda\delta\left\{\int_0^w(w-y)
 [3T_g(y)-2-3e(w-y)]\,dy-\delta/2\right\}.
\]
Additional first capacity is needed only on
$T_g(y)-e(w-y)<x\le T_g(y)$ with $0<y<w$.

\paragraph{Paying for capacity.}
Define $D=\{0<y<w,\ T_*(y)-e(w-y)\le x\le T_*(y)\}$.
Enlarge it horizontally on both sides by a width tending to zero
that bounds $|T_g-T_*|$ throughout the regular crossing slices.
On this enlarged set $x>A$, so $P_j\ge\mu$ by definition
of the onset. Before smoothing change only those reverse menus
there with $\mu\le P_j\le\mu+H_h$. For $P_j>\mu$ charge an
entry fee $H_h$, removing purchases only. At $P_j=\mu$,
a discount requires $\mu=A$ by Lemma~\ref{lem:prices} since $y<1/3$.
Set $U=C_j-A\ge R-A>r_0$ on such discounts.
On a premium atom, Lemma~\ref{lem:prices} gives
$s_x=q_j(x)-\mu>0$, $q_j(x)>A$, $\mu>16/25$.
Set $U=B_j+s_x$, with $B_j\ge1/(3\mu)\ge1/2$.
In both atom cases change the reverse first offer to
\[
              t-P_j-\tau(U-r),\qquad \tau=H_h/(U-r_0).
\]
This is legal for small $h$. Below $U$ the plane falls and above
$U$ the bundle dominates it. New second allocations can only replace
first purchases, against which $i$ could not buy the bundle,
and $y<1/3$ excludes $i$'s second singleton.
At either shifted report on the crossing with $r<r_0$, the
changed reverse buyer demands nothing. Indeed $T_+\le\mu+H_h$,
$r<B_j$, and on the atom $T_++r-P_j-U<0$ for small $h$. The same absence holds on
the enlarged set where $P_j>\mu+H_h$. Outside the enlarged set
the reverse buyer can only take the first good on these pure
slices. This verifies capacity for all changes. The menus are
measurable and the simultaneous repair applies.

On the premium atom $P_j=\mu$ the reverse loss per $H_h$ tends to
\[
             W=\frac{s_x^3-(2-3\mu)U^2}{2(U-r_0)}\ge0.
\]
Indeed at height $r<U$ the first singleton region has width
$1-\mu-(r-B_j)_+$ and reaches the right edge. Integrating
$(U-r)[3(1-\mu-(r-B_j)_+)-1]$ from zero to $U$ gives the
revenue derivative in $\tau$, as in Lemma~\ref{lem:prices}.
On discounted atoms the width is $1-A$ throughout $r<U$,
so $W=0$. All loss rates are uniformly bounded since
$U-r_0\ge\min(1/6,R-A-r_0)>0$ on the atom when $\mu=A$,
and $U-r_0>1/6$ on premiums. The fee loss rate is at most five.
Off the atom the changed sets have vanishing area.
Divide by $H_h$ and let $h\downarrow0$. Bounded convergence
and optimality imply
\begin{multline*}
 r_0\lambda\delta\left\{\int_0^w(w-y)
 [3T_*(y)-2-3e(w-y)]\,dy-\delta/2\right\}
 \\ \le \int_{D\cap\{P_j=\mu\}} W\,dx\,dy .
\end{multline*}

For arbitrarily small $w$ and then small $\delta$ the left side
is positive. The premium atom thus has positive area arbitrarily close
to $x=b$ from below, because $b-y\le T_*(y)\le b$ for $y<w$
by $B\ge1/3$. In particular $\mu>16/25$ and
$s=q_j(b)-\mu>A-\mu$. On the premium atom $s_x\to s$ uniformly
as $x\to b-$ by left continuity.
On premiums replace $U$ by $1/2+s_x$ in $W$ for an upper bound,
using nonnegativity. Divide by $|D|=ew^2/2$, then let
$\delta\downarrow0$, $w\downarrow0$, $\lambda\downarrow0$
and $r_0\uparrow R-\mu$ in that order.
This proves \eqref{eq:jumpcubic}.

\paragraph{Numerical bound.}
The right side of \eqref{eq:jumpcubic} increases in $s$ where
positive. Indeed writing $a=1/2+s$, $r^\circ=R-\mu<1/4$,
the numerator in the quotient rule is proportional to
$3s^2(a-r^\circ)-s^3-(2-3\mu)a(a-2r^\circ)\ge 3s^2(a-r^\circ)-2s^3>0$.
Take $s=1-\mu$. The numerator
$(1-\mu)^3-(2-3\mu)(3/2-\mu)^2$ increases with $\mu$
by differentiation. The denominator is then $2(3/2-R)$.
Taking $\mu=A$ for an upper bound proves the numerical inequality.
Furthermore \eqref{eq:jumpcubic} implies $b\le A+D(s)$, since
$z(1/2+s-z)$ increases for $r_*\le z\le R-\mu<1/4$,
where $r_*=1498/10000$ as in Lemma~\ref{lem:exclusions}.
Thus $b<R$, and the atom sequence can be chosen on the
reverse pure strip.

\end{proof}

\subsection{Comparing orders and proving the reserve}\label{sec:Eorders}

All comparisons in this section are at a common regular pure report
$(t,r)$, after relabeling the bidders and items into a common order.
A mixture earns the same unconditional revenue as its two components,
so a strict conditional gain on a positive measure set is impossible.
We work in units of the sum of two menus, dividing by two at the end.
Write $\ell=C-P$.

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{lemma}{9}\begin{lemma}[A free rectangle]\label{lem:rectangle}
For two discounted orders $f,g$ let $P_f<P_g$.
Suppose that for some $e>0$ and $0<w<\min(\ell_f,\ell_g)$,
both prohibitions are absent almost everywhere on
$P_g-e<x<P_g$, $0<y<w$. Then
\[
             (3P_g-2)w^2\le(3P_f-2)\ell_f^2 .
\]
\end{lemma}
\begin{proof}
Tilt the first plane of $f$ to $x-P_f-\delta(\ell_f-y)$,
giving $f_\delta$. It adds no first awards and the second item
is free. By \eqref{eq:edge} its loss rate is $(3P_f-2)\ell_f^2/2$,
from the singleton width $1-P_f$ below $\ell_f$. Take
\[
       \max\{f_\delta+g,\ 2x-P_f-P_g-\delta(\ell_f-w)\}.
\]
A strict gain needs $y<w$ and $x>P_g-\delta(w-y)$ by comparison
with the tilted offer paired with the first offer or empty.
This region is free for small $\delta$, by the rectangle below
$P_g$ and the two thresholds above it. The maximum is normalized
and convex with legal slopes. On the right edge the increment
is $\delta(w-y)$ below $w$, even at $P_g=1$. Its interior increment
is no larger and vanishes below $P_g-\delta w$. Thus the gain
rate is at least $(3P_g-2)w^2/2$. Optimality proves the result.
Rational $e,w,\delta$ and limits suffice throughout.
\end{proof}

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{lemma}{10}\begin{lemma}[Price comparison]\label{lem:rank}
Consider discounted orders $f,g$ with $P_f,P_g>A$ and positive
$\ell_f,\ell_g$. Suppose $v<P_g$, $0<h\le\ell_g$, and $E_g(t)$
is absent almost everywhere on $x>v,\ y-x<h-P_g$. Then
\begin{align*}
 P_f<P_g&\quad\Longrightarrow\quad\ell_f\ge h,\\
 P_f\ge P_g,\quad C_f<P_g+h
     &\quad\Longrightarrow\quad (P_g-A)\ell_f\le3(P_f-P_g)^2/16 .
\end{align*}
\end{lemma}
\begin{proof}
If $P_f<P_g$ and $\ell_f<h$, apply Lemma~\ref{lem:rectangle} with
$w\uparrow\ell_f$. The prohibition for $f$ is absent above
$P_f$, so the rectangles exist. The conclusion is impossible.
For the second case put
\[
 a=P_f-P_g,\qquad u=\min(C_f-P_g,B_f),\qquad z=u-\ell_f .
\]
Then $0\le z\le a$ and $u<h$.
Mix the two relabelings equally. In sum units put
\[
 a_i=-P_i+(y-\ell_i)_+,\qquad b_i=(y-B_i)_+,
 \qquad T_i=b_i-a_i.
\]
The sum of the utilities is
\[
 \max\{b_0(y),x+b_1(y),2x+b_2(y)\},\quad
 b_0=b_f+b_g,\quad b_1=\max(a_f+b_g,a_g+b_f),\quad
 b_2=a_f+a_g .
\]
For $0\le y\le u$, $b_0=0$, $b_1=-P_g$,
$T_g=P_g$ and $T_f=P_f-(y-\ell_f)_+\ge P_g$.
At $u$ the convex function $b_1$ has an upward slope jump of at
least one. In fact $a_f+b_g$ reaches $-P_g$ and begins or continues
to rise there if $u=C_f-P_g$, while $a_g+b_f$ begins to rise
there if $u=B_f$. Both arguments work in case of equality.
Also $b_2$ has an upward slope jump at $\ell_f$.

For $c>0$ let $H_{v,c}(y)=\min(1,(v+c-y)_+/c)$.
Choose small $\eta>0$ and increase $b_1$ by
$\delta H_{u,\eta}$ and $b_2$ by
$\delta H_{\ell_f,z}$ if $z>0$, or by
$\delta H_{u,\eta}$ if $z=0$. For fixed $\eta$ choose $\delta>0$
sufficiently small. The downward slope changes are absorbed by
the indicated jumps and the new slopes stay in $[0,2]$.
The maximum remains normalized and convex. The increase in $b_2$
is no larger than the increase in $b_1$.

To check capacity, set $T_- =\min(T_f,T_g)$.
Before the change the middle branch is weakly best on
$T_-\le x\le\max(T_f,T_g)$. The new comparison between
the full and middle branches can only favor the middle branch.
In particular, if $x<T_-$, the full branch cannot become
a strict winner since it previously lost to the middle
branch. The only new first award is therefore a single unit
in sum units, and requires
\[
 y<u+\eta,\qquad T_-(y)-\delta\le x\le T_-(y).
\]
The 1-Lipschitz property of the thresholds gives
$x\ge P_g-\eta-\delta$ throughout this region. Choose
$2\eta+\delta<h-u$ and $\eta+\delta<P_g-v$.
Then $x>v$ and $y-x<h-P_g$, so at least one first unit is
available in the mixture, even when $x<P_g$. The second good
is free of competing demand. Divide the new utility by two.

In sum units the utility revenue identity weights the two upper
edges by one and the interior by $-3$. The top edge does not
change. On the right edge the full branch was weakly best so
its increment is a lower bound even if $P_f=1$.
Write $D_1,D_2$ for the two added functions divided by $\delta$.
The middle branch wins on a section of width $|T_f-T_g|$
and the full branch on a section of width $1-\max(T_f,T_g)$.
The right derivative of revenue, divided by three, is thus at least
\[
 \int_0^1\Big[(\max(T_f,T_g)-A)D_2-|T_f-T_g|D_1\Big]dy .
\]
Take $\eta\downarrow0$ after taking this derivative.
Bounded convergence gives the lower bound
\[
 (P_g-A)\ell_f+
 \int_0^z\big[(P_f-A-v)(1-v/z)-(a-v)\big]dv
 =
 (P_g-A)(\ell_f+z/2)-az/2+z^2/3,
\]
with a zero integral for $z=0$. The last two terms together
are at least $-3a^2/16$.

Optimality makes the displayed lower bound nonpositive.
This proves the second implication. All tests can use strict
rational inner approximations to the free regions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reserve}]
By Lemma~\ref{lem:exclusions}(1)--(2) and subsequence compactness,
in a common neighborhood $t<A+\epsilon$ every regular pure
premium has $P>A$ and size below $17/200$. Moreover no sequence
of such premiums with $\limsup t\le A$ can have $P\to A$.
Consequently on the reverse strip $x$ near $A$, $0<y<1/8$,
we have $P_j(x,y)\ge A$, since these reports are pure.
In particular for $t<A$ there is no prohibition on this rectangle.

\paragraph{Continuous onset is the only candidate.}
Suppose some $q_i(A)>A$ and take the earliest onset
$\mu=\min_i\inf\{t:q_i(t)>A\}$ over the four orders.
Left continuity gives $\mu<A$, and $P_j\ge1/3$ gives $\mu\ge1/3$. For each order changing
there apply Lemma~\ref{lem:jump}. If $b>A$, its conclusion supplies
a sequence of reverse pure premiums with first price $\mu\le A$,
size tending to $s$, and rival first value tending to
$b\le A+D(s)$. This contradicts Lemma~\ref{lem:exclusions}(1) or (2).
If $b\le A$ and $q_i(\mu+)>A$, the forward pure premiums
approaching the onset contradict the same exclusions. Thus
$q_i(\mu+)=A$. As $P\le q_i(t)$ above the onset, premiums
cannot even accumulate there. The other orders still have
$q_i(t)\le A$ on a right interval and necessarily use discounted
menus with $P=A$. Hence all four orders have discounts with
$P\to A$ on the right and at least one has $P>A$.

\paragraph{Ruling out continuous onset below $A$.}
Take a common regular sequence $t\downarrow\mu$, $t<A$, and
$r$ in the common pure strip. All four $\ell$ exceed $1/8$
eventually since $R-A>1/8$. Compare the smallest and largest
prices by Lemma~\ref{lem:rectangle} on the reverse strip above.
Using $\ell\le B\le A$ gives
\[
 0<P_{\max}-A\le (8A)^2(P_{\min}-A)
\]
also in case of equality of prices. For the two bidder orders
of one physical good, at least one order $g$ satisfies
\[
 E_g(t)\cap\{x>t,\ y-x<d_0(t)\}\ \text{is null},
 \qquad d_0(t)=1/(3t)-t .
\]
Otherwise the product of two violating subsets of positive
area forces both first awards, since each reverse first price
is below $t$ and the other singleton price exceeds $1/(3t)$.
By Lemma~\ref{lem:contact}, $\ell_g\ge h=P_g+d_0(t)>1/2$.
Apply Lemma~\ref{lem:rank} with $v=t$ to every other order $f$.
If $P_f<P_g$ we have $\ell_f\ge h$. For $P_f\ge P_g$,
$C_f<P_g+h$ would give
\[
 (P_g-A)/8\le 3(P_f-P_g)^2/16=O((P_g-A)^2),
\]
impossible eventually. Thus all four bundle prices are at
least $7/6$, contradicting Lemma~\ref{lem:exclusions}(3).

\paragraph{Behavior at the reserve.}
We have $q_i(A)\le A$ in every order. All regular pure reports
with $t<A$ therefore have discounted first price $A$.
Their reverse counterparts with $x$ approaching $A$ from below
imply $q_i(t)\ge A$ for $t>A$. Any $q_i(A+)>A$ would give
onset $\mu=A$, and the jump argument just given applies unchanged.
Hence all $q_i(A+)=A$. On pure reports just above $A$ the first
price is at most $\max(A,q_i(t))$ and tends to $A$, excluding
premiums by the initial compactness argument. For every $t>A$
the reverse price is consequently below $t$ on almost every
$(x,y)$ with $x$ in a sufficiently short right interval at $A$
and $0<y<1/8$. This gives $q_i(t)>A$. Finally, the set
$P_j(x,y)\le A$ lies in every $E_i(A+1/n)$ for $n\ge3$.
Its first coordinate is essentially at most $A$.
\end{proof}

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{corollary}{5}\begin{corollary}[Strict discount on the pure strip]\label{cor:strict}
For some $\eta,\gamma>0$, on almost every pure report with
$t<A+\eta$ one has $P+B-C\ge\gamma$ in every order.
\end{corollary}
\begin{proof}
Otherwise take regular pure reports with $\limsup t\le A$ and
discount tending to zero. We have $P\to A$. Separate prices
$(P,1/2)$ are feasible since $P\ge q_i(t)$. Passing to a
subsequence in the revenue comparison at the limit gives
$B\to1/2$ by strict maximization of $B(1-B)$. Thus the revenues
tend to $17/36$.

Along a subsequence the prohibitions must approach a point
$(A,H)$ with $H\ge7/12$. Indeed if they do not, compactness and
$q_i(t)\le P\to A$ give $1/2<c<7/12$ and $\xi>0$ such that
the prohibitions are eventually null for $x>A-\xi,\ y>c$.
Apply the two-branch variation of \eqref{eq:height} to the feasible
separate menu $(P,1/2)$ with $s=0$. Its first threshold is
unchanged up to $c$ and above $c$ drops by
$\delta\min(y-c,A-c)$, hence is safe for small fixed $\delta$.
The gain derivative at the limit is
$\tfrac32 A(A-c)^2-(c-1/2)^2>0$. Fixing a sufficiently small
step and using continuity contradicts the limiting revenue.

On $\mathcal W(A+1/600)$ the discounted responses now obey
\eqref{eq:banp} by this point. Premium responses obey it by the
strict price conclusion of Theorem~\ref{thm:reserve}, since their
first threshold is never below their singleton price.
The other three orders have limiting revenue at most $4977/10000$
by the common zero set calculation in Lemma~\ref{lem:prem}, using
limiting sides $A,1/2$. This gives exactly the second numerical
test of Section~\ref{sec:Efields} at size zero, a contradiction.
\end{proof}

\subsection{Local reciprocity above the reserve}\label{sec:Elocal}
Put $w=2/25$, $d_i(t)=q_i(t)-A$ and write $p_i(x,y)$ for the
opponent's first price in order $i$, so $E_i(t)=\{p_i<t\}$.
The next comparison pays for reduced competing purchases directly.
It is important that it makes no assumption about densities or
derivatives of the threshold schedules.

Shrink a common interval $(A,A+\eta)$ so that for all four orders
$q_i(t)<R-w$ and $t<R-w$ there. On its regular pure reports $\ell_i=C_i-P_i\ge R-q_i(t)>w$, since $C_i\ge R$ and
$P_i=q_i(t)$, and $\ell_i\le B_i\le A$ by Lemma~\ref{lem:prices}.
In particular, if $A<x\le\max_i q_i(T)$ for $T$ in this interval
and $0<y<w$, the reverse report $(x,y)$ is pure.
By shrinking $\eta$ further we may ensure that all such $x$ are
in the range of the pure discount hypothesis. This last step uses
$q_i(A+)=A$ and does not require $q_i(T)\le T$.

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{lemma}{11}\begin{lemma}\label{lem:compare}
For any two orders $f,g$ and every $T\in(A,A+\eta)$,
\[
 d_f(T)\ \le\ \frac{A^2}{w^2}d_g(T)+\frac{T-A}{w}.
\]
\end{lemma}
\begin{proof}
Suppose $q_f(T)>q_g(T)$, since otherwise the claim is immediate.
Choose $q_g(T)<c<q_f(T)$ and put
$I=\{t\in(A,T):q_f(t)>c\}$. It is a positive-length upper interval
by left continuity. Take $0<\delta<1$ so small that
$c-\delta w>q_g(T)+\delta$.
Write $I_\delta=\{t\in I:q_f(t)>c+2\delta\}$.

\paragraph{Clearing the first good.}
Work with two copies relabeled into orders $f$ and $g$, and mix them
equally. In copy $f$ raise the rival's first price $p_f(x,y)$ to
$\max(p_f(x,y),b(x,y))$, where for $0<y<w$
\[
 b(x,y)=\esssup\{t\in I_\delta:x>q_f(t)-\delta(w-y)\}.
\]
Use zero for null sets and elsewhere. This function is measurable
by integrating indicators. A changed menu has $x>c>q_g(T)>A$,
$p_f<T$, hence $x\le q_f(T)$ almost everywhere.
It is therefore a discounted pure menu with original first price
at least $A$. Throughout the change the bundle price stays fixed
above $R-w>T$, and discount is preserved. First demand can only
decrease. A new second award must replace a first purchase, against
which the other bidder could not obtain the bundle. Its value
$y<w<1/3$ excludes a competing second singleton. This proves
feasibility before modifying any forward menus.

At any crossed first price $v$, the loss rate is
$(3v-2)(C-v)$ by the discounted revenue derivative, where $C$
is the reverse bundle price. This is at most $3(T-A)$ since
$C-v\le1$. For almost every crossing $p_f(x,y)<v<b(x,y)$,
\[
 v\in I,\qquad q_f(v)-\delta(w-y)<x\le q_f(v).
\]
Indeed $x\le q_f(v)$ follows by Fubini and $x>c$ then gives
$v\in I$. A target $t>v$ in the definition of $b$ gives the lower
bound by monotonicity. Thus the width in $x$ is at most
$\delta(w-y)$ at each crossed level. Integrating first in $x,y$
and then in $v$ bounds the entire reverse cost by
$3(T-A)|I|\delta w^2/2$, without any slope assumption on $q_f$.

\paragraph{Gaining revenue in the mixture.}
Work in sum units before division by two.
On $t\in I_\delta$, $0<r<w$, let $f,g$ also denote the two
forward utilities. In $g$ tilt the first singleton to
$x-P_g-\delta(\ell_g-y)$, giving $g_\delta$.
The bundle still dominates above $\ell_g$ and no first awards
are added. The second good is uncontested in this copy.
Use the forward utility
\[
 \max\{f+g_\delta,\ 2x-P_f-P_g-\delta(\ell_g-w)\}.
\]
The maximum is convex, normalized, with slopes in $[0,2]^2$.
A new strict winner requires $y<w$ and
$x>P_f-\delta(w-y)>q_g(T)+\delta$, by comparison with the
two first offers and the tilted offer paired with empty.
There is full first capacity there. Indeed $E_g(t)$ is absent
at $x>q_g(T)$, and the changed reverse price in copy $f$ is at
least $t$ by the definition of $b$ and Fubini.
Neither reverse buyer can win the second good at this pure
report. In particular the reverse price rise preserves the
original lower bounds on the second and bundle prices.
The construction is feasible almost everywhere, followed by repair.

In sum units the tilt has first-order loss
$(3P_g-2)\ell_g^2/2$. This follows by integrating the utility
change $-(\ell_g-y)$ on the singleton section of width $1-P_g$
below $\ell_g$, with upper-edge weight one and area weight $-3$.
The additional plane gains $(3P_f-2)w^2/2$ to first order, since
its incremental utility rate is $w-y$ on $y<w$, $x>P_f$,
and zero elsewhere off ties. In fact the new plane only wins
where the tilted first singleton of $g$ wins. Both rates use
bounded convergence, with slice differences uniformly $O(\delta)$
by the bounded changes of the planes. The moving intervals
$I_\delta$ exhaust $I$. Divide the optimality comparison
by $3\delta w^2/2$ and take $\delta\downarrow0$, obtaining
\[
 |I|w\left[c-A-\frac{A^2}{w^2}d_g(T)\right]
 \le |I|(T-A).
\]
Cancel $|I|>0$ and let $c\uparrow q_f(T)$.
\end{proof}

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{theorem}{7}\begin{theorem}[Local inverse schedules]\label{thm:inverse}
For each physical good, let $g,f$ denote the two bidder orders.
There exists $\epsilon>0$ such that for almost every
$t,u\in(A,A+\epsilon)$,
\[
                q_g(t)<u\quad\Longleftrightarrow\quad q_f(u)>t.
\]
In particular on pairs of these high first values with both
second values below $w$, exactly one bidder gets the first good
almost everywhere.
\end{theorem}

\begin{proof}
Both inequalities $q_g(t)<u$ and $q_f(u)<t$ together are impossible
almost everywhere by capacity, since both first offers then win
on the indicated low second values. Equality graphs are null by
Fubini. It suffices to exclude a sequence of regular pairs
$t,u\downarrow A$ with
\[
                    q_g(t)>u,\qquad q_f(u)>t .
\]
At each such pair both $E_g(t)\cap\{x>u\}$ and
$E_f(u)\cap\{x>t\}$ have positive area. On at least one of them,
say the former, we have
\[
             y-x\ge d_0(u):=1/(3u)-u\qquad\text{almost everywhere}.
\]
Otherwise take positive-area violating subsets from both orders,
using $d_0(t)$ for the second set. On their product both buyers
would strictly prefer their first singleton to both empty and their
second singleton, since the respective first prices are below
$u,t$ and the respective second prices therefore exceed
$1/(3u),1/(3t)$. This violates capacity. Pass to a subsequence
with the displayed order fixed, exchanging $t,u$ if necessary.

At the common pure report $(t,r)$ write $P_g=q_g(t)$ and put
$h=P_g+d_0(u)$, so $h\to1/2$. Then $\ell_g\ge h$.
Indeed the pure contact is at
$(P_g,\ell_g)$, with $P_g>u$. Lemma~\ref{lem:contact} covers separate menus as well.
For discounted and separate menus alike $E_g(t)$ is absent near $x=P_g$ at heights
below any fixed cutoff strictly smaller than $h$.

We use Lemma~\ref{lem:rank} with $v=u$ and this $h$.
If $P_j<P_g$ it gives $\ell_j\ge h$. For $P_j\ge P_g$ its
alternative when $C_j<P_g+h$ is
\[
             (P_g-A)\ell_j\le 3(P_j-P_g)^2/16 .
\]
We show that this alternative is impossible for all sufficiently
late pairs.

Put $K=A^2/w^2$. At the opposing first value $u$,
Lemma~\ref{lem:compare} and $u-A<d_g(t)$ give, if $u<t$,
\[
 t-A<d_f(u)\le K d_g(u)+(u-A)/w\le (K+1/w)d_g(t).
\]
When $u\ge t$ this bound follows from $t-A\le u-A<d_g(t)$.
Applying the lemma again at $t$, we obtain simultaneously
\[
             0<d_j(t)\le [K+(K+1/w)/w]d_g(t)
                  \qquad\text{for every order }j.
\]
Since $d_g(t)\to0$, division by $d_g(t)$ contradicts
$\ell_j>w$ in the indicated alternative. Hence every order has
$\liminf C_j\ge7/6$ at the same regular pure reports, since
$h\to1/2$. This contradicts Lemma~\ref{lem:exclusions}(3).
The countable comparisons are made on a common conull domain,
using Fubini for the two reports and rational limits in the
height parameters.
\end{proof}
\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{corollary}{6}\begin{corollary}\label{cor:twosided}
After further reducing $\epsilon$, there is a finite constant $M_0$
such that every order satisfies
\[
             (t-A)/M_0\le q_i(t)-A\le M_0(t-A)
                \qquad (A<t<A+\epsilon).
\]
\end{corollary}
\begin{proof}
For a pair of orders $f,g$ with the same first good, the theorem
implies $\min(d_f(t),d_g(t))\le t-A\le\max(d_f(t),d_g(t))$
at common continuity points. Otherwise the same strict inequalities
persist on a neighborhood in the two-variable test.
Pass to all $t$ by left continuity. Lemma~\ref{lem:compare} gives
the upper bound with $M_0=K+1/w$ in every order.
If $d_g(t)<(t-A)/M_0$ then choose a positive interval of
$u$ with $d_g(t)<u-A<(t-A)/M_0$. The upper bound gives
$q_f(u)<t$. For almost every $t$ this contradicts the theorem
by Fubini, and left continuity again suffices.
\end{proof}
\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{corollary}{7}\begin{corollary}[A price comparison on full coordinate bands]\label{cor:fullband}
For some $\rho>0$, every order satisfies
\[
 P_i(t,r)\ge q_i(t)\quad\text{for a.e. }A<t<A+\rho,\quad 0<r<1 .
\]
Consequently on the whole square $0<t,r<A+\rho$ almost every
menu with $\max(t,r,P_i,B_i)\ge A$ is discounted.
\end{corollary}
\begin{proof}
Take $\rho<\epsilon$ sufficiently small that $q_i(A+\rho)<A+\epsilon$
for all orders. Let $j$ be the bidder exchange of $i$.
For almost every $t$ in the band, $q_j(x)<t$ at almost every
$A<x<q_i(t)$ by the theorem and the nullity of equality graphs.
But $q_j(x)$ is the essential supremum of $t'$ on $P_i(t',r')<x$.
Hence for almost every $(t,r,x)$ with these inequalities,
$P_i(t,r)\ge x$. Fubini proves the first claim.

We localize the premium exclusion argument of Theorem 142 of Atashbar (2026a).
In the smaller square a menu in the stated class has a singleton
price at least $A$, apart from null boundaries. Put that good first.
Then $P_i\ge q_i(t)$, also when $t\le A$ by monotonicity and
$q_i(A+)=A$. Thus $x>P_i$ precludes an opposing first singleton,
up to null sets. Suppose $s=C_i-P_i-B_i>0$. For arbitrarily small $0<\alpha<s$ there must be positive-area
reports $x>P_i+s-\alpha$, $y>B_i+s-\alpha$ with positive opposing
utility. To see this, lower $C_i$ by $\alpha$. Only a switch
to the bundle in this region can occur. From the premium sale
areas the derivative in $s$ at fixed singleton prices is
$1-2Z+3(P_i+s)(B_i+s)$, where $Z=P_i+B_i+2s$.
It is at most $1-2Z+3Z^2/4<0$ for $2/\sqrt3\le Z<2$,
and remains strictly negative when decreasing from $Z=2$.
Thus a cut would strictly improve revenue absent a competing
sale on positive area. At these reports
the opponent cannot have a bundle against the old positive sale.
It must therefore take the second singleton. This is impossible
for $y>A$. Indeed if $r\le A$, a competing second price below $r$
requires $y\le A$ by the exchanged reserve bound. If $r>A$,
the same price inequality requires $y\le q_{iY}(r)\le B_i$,
where $iY$ is the order with the second good first.
It follows that $B_i+s\le A$.

Raise $B_i$ slightly at fixed $P_i,C_i$, preserving the premium.
New first awards require $x>P_i$ and replace a second singleton,
so neither an opposing first singleton nor an opposing bundle
can interfere. Second demand cannot increase. The revenue
derivative is
\[
 (2-3B_i)(P_i+s)-3s^2/2\ge 3sP_i+3s^2/2>0 .
\]
Rational increments on measurable sets and simultaneous repair
give the contradiction.
\end{proof}

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{corollary}{8}\begin{corollary}[The remaining obstruction on a full band]\label{cor:bandform}
Write $S(x,y)$ and $D_2(x,y)$ for the opponent's bundle and
second singleton prices, respectively. For some $\rho>0$, on almost
every $0<t<A+\rho$, $0<r<1$,
\begin{align*}
 \max(A,P_i(t,r))&=\max(A,q_i(t),m(t,r)),\\
 m(t,r)&=\esssup\{x>A:S(x,y)<t+r,\ S(x,y)-D_2(x,y)<t\}.
\end{align*}
The supremum uses area in $(x,y)$, with zero for a null set.
In particular the truncated first price has a version nondecreasing
in both rival coordinates on the band.
\end{corollary}
\begin{proof}
The preceding corollary and monotonicity up to $A$ give the
lower bound involving $q_i(t)$. At $x>\max(A,P_i(t,r))$ the
opposing first singleton has nonpositive surplus almost everywhere.
The two strict inequalities in $m$ would make the rival strictly
prefer the bundle against a positive purchase. This proves the
other lower bound.

If the price exceeds the right side, lower it by a sufficiently
small amount holding $B,C$ fixed. A new first singleton requires
$x$ above the right side. An opposing first purchase is impossible
there by the two tests, and second demand only decreases.
At a crossed price $p$ the singleton can win for
$0<y<d=\min(1,C-p,1-p+B)$ on a section of width
$1-p-(y-B)_+$. The right edge and interior give gain rate
\[
           \int_0^d[3p-2+3(y-B)_+]\,dy .
\]
The top edge cannot lose. This is positive at almost every
crossed price since $p>A$ and $d>0$ after leaving a possible
zero-width endpoint. Integrate in $p$ to contradict optimality.
Both suprema increase weakly with the relevant rival values.
\end{proof}

\subsection{A global lower bound for the bundle price}\label{sec:Ebundle}
Write
\[
        b_*=(4-\sqrt2)/3,\qquad L_*=b_*-A .
\]
These are the bundle price and the upgrade price in the single-buyer
uniform monopoly menu. The argument below extends the bundle floor
of Theorem 278 of Atashbar (2026a) to arbitrary premiums. The key
point is that a change involving a small fraction of the second
item requires control of only a short interval of first values.
A large second value can be handled directly by the price of
the competing bundle.

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{theorem}{8}\begin{theorem}\label{thm:bundlefloor}
Under the assumptions of Theorem~\ref{thm:reserve}, both bidders satisfy
\[
                    C_i(t,r)\ge b_* \qquad\text{almost everywhere}.
\]
More generally let $b_*\le c_0<1$. If in every order the essential
lower limit of $C$ on the pure strip as $t\downarrow A$ is at least
$c_0$, then almost everywhere
\[
          C_i(t,r)<c_0\quad\Longrightarrow\quad
                   t,r,P_i(t,r),B_i(t,r)\le A .
\]
\end{theorem}

\begin{proof}
\textbf{The limiting price.}
The hypothesis about the pure strip always holds for $c_0=b_*$.
Indeed $P\to A$, $B\le A$ there by Theorem~\ref{thm:reserve}. In the
limit the no-sale set lies in $[0,A]^2$ below the bundle line.
The area at price $b_*$ is $A^2-(2A-b_*)^2/2=1/3$, and at
a strictly smaller price it is smaller. This proves the assertion
by compactness.

\paragraph{Low prices require two low rival values.}
Fix a regular report $(t,r)$ with $t>A$, and suppose its bundle
price $C<c_0$. Choose regular pure reports with first value
$u\downarrow A$, $u<t$, in this same order. At such reports,
$P=q_i(u)>A$ tends to $A$, $\ell\le A$, and
$\liminf(P+\ell)\ge c_0$. Lemma~\ref{lem:contact} and small
neighborhoods of $(P,\ell)$ therefore give a positive area of
reports $(x,y)$ satisfying
\[
   A<x<A+\rho,\qquad 0<y<A+\rho,\qquad x+y>C,\qquad
                        P_j(x,y)<u ,
\]
with $\rho$ from Corollary~\ref{cor:fullband}. The rival's menu there is discounted,
so at $(t,r)$ it must give the first item to the rival.
But $B\ge1/3$ implies $C-B<A<x$, so the forward bundle beats
both empty and the second singleton. This forces both first
awards. Thus $t\le A$, and the exchanged argument gives $r\le A$.

\paragraph{A singleton above $A$ would create an improving lottery.}
Suppose $C<c_0$ and $P_i(t,r)>A$. Write $P=P_i(t,r)$.
By Corollary~\ref{cor:bandform} and $q_i(t)\le A$ we have
$m(t,r)=P$. For $A<x<d<P$ there is consequently a positive
area of witnesses $(u,z)$ with
\begin{equation}\label{eq:witness}\tag{E.6}
 u>d,\qquad S(u,z)<H<t+r,\qquad S(u,z)-D_2(u,z)<t
\end{equation}
for some $H<t+r$, using a countable union. Here $S,D_2$ are
the rival's prices as in Corollary~\ref{cor:bandform}.

Choose $(x,y)$ in the positive-area region
\[
          A<x<\min(P,A+\rho),\qquad C-x<y<c_0-x .
\]
We may take $x$ as close to $A$ as needed and $d$ strictly
between $x$ and $P$. Here $0<y<1/3$. The forward buyer takes
the bundle at $(t,r)$, since $x<P$, $y<B$ and $x+y>C$.
Write $p=P_j(x,y)$ and $S=S(x,y)$ for this reverse menu.
By the preceding paragraph $S\ge c_0$ and by capacity
$S\ge t+r$. The reverse menu is discounted by Corollary~\ref{cor:fullband}. By Corollary~\ref{cor:bandform} applied in reverse,
\[
                p=q_j(x)>A .
\]
Indeed a reverse witness with first coordinate above $A$ would
require a forward bundle price below $x+y<c_0$, which the
preceding paragraph excludes. Shrink the interval of $x$ so
$p<A+\rho<1$ and $p<c_0$, using $q_j(A+)=A$.

Fix $0<a<S-p$ with $p+a>H$. Offer the rival the additional
allocation $(1,\theta)$ for payment $p+\theta a$ at this
reverse menu. At rival values $(v,w)$ a new strict winner
satisfies
\[
            w>a,\qquad v>p-\theta>A,\qquad v+w>H
\]
for $0<\theta<\min(1,p-A,p+a-H)$, by comparison with the
original first singleton and empty. If $v>p$ the old rival
already took the first item by discount. No competing bundle
was possible and $y<1/3$ excludes the competing second singleton.
It remains to consider $p-\theta<v\le p$.

For almost every such $(v,w)$ with $w\le A$, the forward menu
is discounted since $v<A+\rho$. Against almost every witness
in \eqref{eq:witness} the rival at $(v,w)$ must take the first
item, since its bundle beats empty and its second singleton.
Thus $P_i(v,w)\ge d$ almost everywhere on this region by
discount and capacity on the product with the positive-area
witness set. If $w>A$, the same rival must even take the bundle
against the witnesses. Indeed $P_j(u,z)>A$ since $u>d>A$,
and hence
\[
           S(u,z)-P_j(u,z)<H-A<t+r-A\le A<w.
\]
This again forces $P_i(v,w)\ge d$, even for a premium forward
menu, since a profitable first option would imply a nonempty
sale. In both cases $x<d$, $y<1/3$ and $x+y<c_0\le C_i(v,w)$
show the forward buyer demands nothing. This verifies feasibility.

For clarity, on the old rival first singleton region the utility
gain rate is $(w-a)_+$. The region has width $1-p$ below
$S-p$ and zero above, by discount. The right edge contributes
at least the integral of this rate below $S-p$ and the top edge
cannot lose. Formula~\eqref{eq:edge} gives a gain rate of at least
\[
                    (3p-2)(S-p-a)^2/2>0 .
\]
All arguments hold on regular slices. One may fix rational
$d,H$ on a smaller interval of $x$ and test rational $a,\theta$.
The positive-area set of improving reverse menus contradicts
conditional optimality. Thus $P\le A$ and by exchange $B\le A$.

Finally at $C<b_*$ both singleton prices are at most $A$,
contradicting the no-sale area as in the first paragraph.
\end{proof}

\subsection{Uniform separation above the reserve}\label{sec:Esep}

We now prove that one can use $c_0>b_*$ in
Theorem~\ref{thm:bundlefloor}. The argument rederives the part of the
common threshold theorem of Atashbar (2026a) needed here, using the new
reserve and bundle floor. This avoids assuming the earlier analytical
threshold theorem. We use its integer witness as a fourth
computation, with the two checks specified in Section~\ref{sec:Efields}.

For each order let $M_i$ be the smaller of $A$ and the essential
infimum of $P_j(x,y)$ on the set
\[
        D_X=\{x>A\}\cup\{x>L_*,\ x+y>b_*\}.
\]
This is the first-item demand region of the menu $(A,A,b_*)$.
Put $M=\min_i M_i$. On pure reports $t<M_i$ this menu is feasible,
and the optimal auction offers exactly this menu there. In fact this
last assertion holds whenever the monopoly menu is feasible at
$t,r\le A$ with $t+r<b_*$. By Corollary~\ref{cor:bandform} applied
twice and the global bundle floor, both prices are then at most
$A$. A premium has revenue at most $1/2$ by decreasing the
premium to zero in the revenue formula of Corollary~\ref{cor:fullband}.
For a discount we can increase both prices to $A$ numerically,
since $C\ge b_*>A$. Now $F(A,A,C)$ decreases strictly from its
maximum at $b_*$ to $C=2A$, by the polynomial in Lemma~\ref{lem:prem},
and the maximum exceeds $1/2$. Hence the optimal menu is $(A,A,b_*)$.
For the pure assertion $t+r<R$ and $r<1/3$, so the sole competing
first purchase avoids $D_X$.

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{lemma}{12}\begin{lemma}\label{lem:discountlow}
Every discounted price for a singleton is at least $15/32$.
Consequently a first price strictly below $15/32$ requires
the second rival value above $A+\rho$ almost everywhere, for
some common $\rho>0$.
\end{lemma}
\begin{proof}
Write $p,b$ for the prices and $d=p+b-C\ge0$, $k=p-d$.
Suppose $p<15/32$. For $d>0$ raise $p,C$ by $\epsilon$,
keep the second singleton and empty, and add the two offers
\[
 (1-\epsilon/d,0)\ \text{at}\ p-\epsilon k/d,\qquad
 (1-\epsilon/d,1)\ \text{at}\ C-\epsilon k/d .
\]
For $0<\epsilon<d$ they leave a nonbuyer of item one unchanged,
up to ties. Indeed below $x=k$ both are dominated, and above
$k$ the best utility among offers containing item one falls
by $\epsilon\min(1,(x-k)/d)$. A buyer previously taking just
item one cannot gain the second since $y\le C-p\le b$.
This is a feasible reduction of allocations. For $d=0$ just
raise the two prices together.

At level $0<s<1$ the limiting utility loss divided by $\epsilon$
exceeds $s$ on the old first demand with $x>k+ds$.
Its area is
\[
 1-p+(1-b)d+d^2/2-(1-b)ds-d^2s^2/2
\]
by the vertical sections. Its right and top lengths are
$1$ and $1-k-ds$ respectively, with the same limiting lengths
at separation. Integrating three times the area minus these
lengths gives revenue derivative
\[
  1-2p+(1-3b/2)d+d^2\ \ge\ 1-2p-1/16>0.
\]
This proves the price bound. If a first price were smaller
with first rival value at most $A$ and second rival value below
$A+\rho$, the second price
would exceed $A$ by $pb\ge1/3$, forcing discount by Corollary~\ref{cor:fullband}. If the first coordinate exceeds $A$, the reserve
already excludes a low price.
\end{proof}

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{lemma}{13}\begin{lemma}\label{lem:localtilt}
In every order $P_j(x,y)>16/25$ almost everywhere on $y<M$.
Moreover $M<23/36$.
\end{lemma}
\begin{proof}
Write $p,b,c$ for this menu and $(v,w)$ for its customer's
values. A second award replacing a first purchase is safe if
$w>L_*$ and $v+w>b_*$. The opposing second singleton price
is at least $M$ there and an opposing bundle was impossible.
Suppose $p\le16/25$. In a discounted menu, raising $p$ slightly
can add the second good only through the bundle, giving
$w>c-p-\epsilon>L_*$ and $v+w>c\ge b_*$. This is profitable.
For a premium $s=c-p-b>0$ we have $x\le A$ and $b\le A$
by the reserve and Corollary~\ref{cor:fullband}, so $p\ge1/2$.
Put $d=b_*-p\in(L_*,0.362)$ and $U=b+s$. Since $b>d$,
replace the first singleton plane by the maximum of
\[
        v-p-\epsilon(U-d),\qquad v-p+\epsilon(w-U).
\]
The bundle dominates both above $U$. First sales can only
decrease. On new second awards $v>p$ and $w>d$, including
a switch to the second singleton or bundle, so they are safe.
The derivative of revenue is
\[
 \int_0^U (U-\max(w,d))[2-3p-3(w-b)_+]\,dw
       =\tfrac12[(2-3p)(U^2-d^2)-s^3].
\]
Nonpositivity bounds $A-p$ by $s^3/[3(U^2-d^2)]$.
This ratio increases up to $s=1-p$, since $b>d$.
There $(b+1-p)^2-d^2>(25/48+0.36)^2-0.362^2>0.64$
with the first inequality understood using $d<0.362$.
Starting with $p\ge1/2$ and iterating
$p\ge A-(1-p)^3/1.92$ three times gives $p>16/25$.

If $M\ge23/36$, any report in $D_X$ gives a reverse first
price at least $23/36$. The same follows when its second
coordinate is below $23/36$ by the preceding calculation.
On rival reports with both values below $23/36$ and sum below
$R$, the monopoly response is feasible since both reverse
singletons avoid the corresponding monopoly demands and the
bundle is impossible. The uniqueness calculation at the start
of this section forces that response. These are exactly the
conditions for the fourth certificate in Section~\ref{sec:Efields},
a contradiction.
\end{proof}

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{theorem}{9}\begin{theorem}\label{thm:common}
The four thresholds $M_i$ coincide, with common value $M<23/36$.
There exists $\beta>0$ such that almost everywhere
\[
      C_i(t,r)<b_*+\beta\quad\Longrightarrow\quad
             \max(t,r,P_i(t,r),B_i(t,r))\le A .
\]
\end{theorem}
\begin{proof}
Suppose the thresholds differ. Fix an order with threshold
strictly above $M$ and another with threshold $M$.
On a right interval at $M$, at a common pure report the first
order offers $f=(A,A,b_*)$. The other offers a discount
$g=(A,B,C)$ by Theorem~\ref{thm:reserve}. The common zero set has
area at least $1/3$, already the entire zero area of $f$.
Thus $B=A$, since otherwise a positive area of that set would
be lost. We have $C>b_*$ since $D_X$ now meets $E_g(t)$ in
positive area. Write $c=C$. It is a nondecreasing function of
$t$ up to null sets by the strictly decreasing formula for
$F(A,A,c)$ and nesting of the constraints.

If $M<15/32$, restrict to $t<15/32$. By
Lemma~\ref{lem:discountlow} the prohibition for $g$ lies at heights
above $A$. Lower $B,C$ together a little. The first threshold
there stays $C-B$, so this is feasible. It strictly increases
revenue by $F_B=0$ and $F_C<0$. Hence $M\ge15/32$.

\paragraph{Comparing the monopoly menu with its first change.}
Restrict to $t<16/25$, so by Lemma~\ref{lem:localtilt} all
prohibitions for $g$ have $y\ge M$. Let
\[
 K(c)=\{x,y<A,\ b_*<x+y<c\},\quad
 \mu(c)=\frac1{|K(c)|}\int_{K(c)} y\,dx\,dy
       = A-\frac{(A-L_*)^3-(2A-c)^3}
                    {3((A-L_*)^2-(2A-c)^2)} .
\]
If $\mu(c)<M$, choose $\mu(c)<a<M$. In the sum of $f$ and $g$
subtract $\delta(A-a)$ from every pair of planes using the
$f$ bundle. In its pairing with empty in $g$ add back
$\delta(y-a)$. This is a legal convex menu in sum units.
The exceptional plane never exceeds the old maximum, since
above $A$ the second singleton of $g$ covers its excess.
Off the old $f$ bundle region an unchanged winner remains.
On that region $f$ has no prohibition. At a prohibition for
$g$, holding the $f$ component fixed, a best no-first choice
in $g$ still beats any first choice, as the extra increment
for empty is nonnegative there. Hence at most one first unit
is awarded. Second units are free.

The derivative from the common subtraction is zero by
$F_C(A,A,b_*)=0$. The exceptional pair is active on $K(c)$
with no upper-edge contribution. Thus the extra derivative
is $3|K(c)|(a-\mu(c))>0$, impossible. The expression for $\mu$
follows by triangle subtraction. It increases with $c$ by the
ordering of the sums, and $\mu(1)<15/32$, $\mu(2A)<51/100$.
Therefore $M<51/100$ and $c>1$ throughout this interval.

\paragraph{Ruling out a large initial change.}
Let $c_*$ be the right limit of $c$ at $M$, so $c_*\ge1$.
Fix a small $\tau>0$ and take $h>0$ sufficiently small that
$c_*\le c\le c_*+\tau^2$ almost everywhere on $M<t<M+h$.
On this strip of pure reports decrease $B,C$ for the chosen
order $g$ together by $\tau$. This preserves discount and
$C-B$. Any newly competing first award needs $x>c_*-A$,
$y<A$, and $c_*-\tau<x+y\le c_*+\tau^2$, since the old first
threshold is unchanged for $y\ge A$. The reverse first price
$p=P_j(x,y)$ must obey $M\le p<M+h$ by membership in $D_X$,
and $y\ge M$ by Lemma~\ref{lem:localtilt}. Also $x\le A$
by Theorem~\ref{thm:reserve}. Thus the area requiring reverse changes
is at most $(\tau+\tau^2)(A-M)$.

On this set of reverse reports with the indicated price range
raise $p$ and the reverse bundle price by $h$ for a discounted
menu. This only removes awards and, with $b$ the reverse
second price and $d$ its discount size, the revenue derivative
at crossed first price $p'$ is
\[
      1-2p'+(2-3b)d+3d^2/2\ge1-2p'-1/6.
\]
For a premium instead charge an entry fee $h$. Here $b\le A$
by Corollary~\ref{cor:fullband}, as both reverse report coordinates
are at most $A$. The fee loss rate is
at most $3pb-1\le2p-1$ initially, since the no-sale set lies in $[0,p]\times[0,b]$. Along the fee change, the no-sale area is at most
$(p+h)(b+h)$ and both upper edges remain active almost everywhere,
so the rate is at most $2M-1+O(h)$.
These changes suppress the reverse first singleton on the whole
forward strip. No reverse bundle or second singleton can appear
there and the reverse modifications add no purchases elsewhere.

The forward gain per unit cut tends uniformly to at least $1/6$
as $\tau\downarrow0$, since $-F_C(A,A,c)=3|K(c)|\ge1/6$
for $c\ge1$ and $F_B=0$. Comparing total gain and loss, dividing
by $h\tau$ and taking $h\downarrow0$ then $\tau\downarrow0$,
optimality requires
\[
      \min(1/3,R-M)/6\le(2M-1+1/6)(A-M).
\]
The minimum accounts for the cap on the pure-strip width.
The left side exceeds $0.051$ while the right side is at most
$(0.02+1/6)(A-15/32)<0.037$. This proves the common threshold
claim.

Finally in every order $E_i(A)$ now contains positive area with
$x>L_*$ and $x+y>b_*$, since $M_i<A$ and its part at $x>A$
is null. Both strict inequalities hold with fixed positive
margins on a smaller set of positive area. If pure prices along
$t\downarrow A$ converged to $C=b_*$, the area argument in
Theorem~\ref{thm:bundlefloor} would force $B\to A$. Then $C-B\to L_*$
and all those reports would take the first good despite being
prohibited. Thus the lower limit strictly exceeds $b_*$ in
every order. Apply Theorem~\ref{thm:bundlefloor} with a common
$c_0=b_*+\beta<1$.
\end{proof}

\noindent\textit{Independent unit uniforms only.}\par\nobreak
\setcounter{corollary}{9}\begin{corollary}[Allocation beyond the pure strip]\label{cor:wide}
There are constants $\epsilon>0$ and $w_0>L_*=(2-\sqrt2)/3$
such that when both first values lie in $(A,A+\epsilon)$ and
both second values lie in $(0,w_0)$, exactly one bidder buys
the first item and neither buys the second, almost everywhere.
\end{corollary}
\begin{proof}
Shrink $\beta$ so $b_*+\beta<1$ and take $w_0=L_*+\beta/2$.
For $A<t<A+\epsilon$, $r<w_0$ we may require $t+r<b_*+\beta$
and $q_i(t)<A+\beta/2$ in every order. A bundle witness in
Corollary~\ref{cor:bandform} with $x>A$ is impossible by
Theorem~\ref{thm:common}. Thus $P_i=q_i(t)$ and
$C_i-P_i>b_*+\beta-A-\beta/2=w_0$, since $C_i\ge b_*+\beta$.
The other value is below both this upgrade and $1/3\le B_i$.
Only the first singleton or empty can win. Now apply
Theorem~\ref{thm:inverse} after reducing $\epsilon$ again.
\end{proof}

\subsection{Continuous revenue certificates}\label{sec:Efields}
This section supplies the numerical parts of
Lemmas~\ref{lem:exclusions} and~\ref{lem:localtilt}.
All computations bound integrals on the original unit cubes. The
cells specify a field to integrate, with no discretization of the
buyers' reports or incentive constraints.

\subsubsection{A bound for arbitrary truthful mechanisms}
Write $N=36$, $D=10^8$, $L=10^6$ and $S=10^{10}$ locally.
Let $(i,j)$ be the zero-based buyer cell and $(k,l)$ the zero-based
rival cell. For each bidder and rival report choose a matrix of
integers $H$ on the own grid vertices, zero at boundary vertices.
On the vertical face at $i/N$ define the normal component
\[
 F^1_{ij}=b_{ij}+(H_{i,j+1}-H_{i,j})/D,\qquad
 b_{ij}=\frac{3i}{2N}-\frac N2
 \begin{cases}
 0&i=0,\\
 1/i&i>j,\\
 i/[j(j+1)]&0<i\le j .
 \end{cases}
\]
Interpolate linearly across the cell in the first coordinate.
For the second coordinate exchange $i,j$ and use $-H^{\mathsf T}$
with the physical rival report fixed. Traces on lower and upper
faces are zero and one respectively, and interior normal components
agree. Mixed differences of $H$ cancel in the divergence. For
the term in cases the forward differences in the two components
cancel off the diagonal, vanish on its positive cells, and are
both one at $(0,0)$. Hence the divergence is three except in that
first cell, where it is $3-N^2$. Integration by parts in own
coordinates gives, for utility $f$ and allocation $X$,
\[
       \int F\cdot X-{\cal L}(f)=\int(3-\operatorname{div} F)f\ge0 .
\]
This step uses individual rationality and the envelope identity.

Round each $b_{ij}$ upward to mesh $1/D$; this preserves the inequality since allocations
are nonnegative. On any original
own-coordinate interval where the resulting affine score decreases,
replace it by its mean. This preserves the inequality since the
allocation is nondecreasing in that coordinate, so its covariance
with the decreasing score is nonpositive. Perform this operation
before further subdivision. On an area where first awards are
forbidden the corresponding score may then be set to zero.

Suppose conditional revenue is also bounded by $c$ at this rival
report. For a supplied integer $0\le h\le L$, multiply \emph{both}
own scores by $1-h/L$ and add $(h/L)c$ to the bound. This is a
convex combination of the two conditional bounds. Use $h=0$ when
no cap is specified. Sum over bidders and integrate. For each good,
capacity bounds its total score contribution by the maximum of
zero and the two scaled scores. No symmetry of the mechanism has
entered this calculation.

\paragraph{Exact integration.}
Within a product subcell the two scores of a given good are
independent uniforms on affine endpoint intervals $[a,b],[c,d]$,
possibly points. In units clearing endpoint denominators, put
$z=\max(0,b,d)$. Their expected maximum with zero is
\[
       z-\int_0^z\Phi_{a,b}(t)\Phi_{c,d}(t)\,dt ,
\]
where $\Phi$ is the uniform distribution function. Integrate the
piecewise quadratic exactly and round the result up to mesh $1/S$
in these units. The second implementations start from
$\mathbb E[Y_+]+\mathbb E[(X-Y_+)_+]$, using a difference of
squares after the first integration and cubics after the second.
Point intervals use the corresponding exact limits. Finally multiply
by the subcell volume and restore units. These computations use
integers and fractions throughout.

\subsubsection{Three families of fields}
All witness files here are zlib-compressed signed little-endian
32-bit integers in lexicographic order, last index fastest.
Orient each cited wedge with the indicated good first.
The cells for the exchanged good have the two coordinates exchanged.
The conditions on own cells below use upper endpoints so the
excluded sets hold up to null boundaries.

\paragraph{Four orders.}
In \prog{reserve/certificates/sym22.z} the first entries give $h$ for
$k\ge24,\ l<k-6$ in order, a subset of $\mathcal W(A)$.
Use those weights also for the transposed region and the other
bidder. The cap is $4977/10000$. Set the first score to zero
on $i<22,\ i+j+2\le42$ in its region by \eqref{eq:band}.
The remaining integers are the strict upper triangle of an
antisymmetric matrix of size $N(N-1)$ with zero diagonal.
Its row $(i-1)N+k$ and column $(j-1)N+l$ give $H_{ij}$
at interior vertices. This representation gives the same bound
for the two goods. The integrated weight per order is
$11761/8100000$.

\paragraph{Small premiums and the limiting separate menu.}
Relabel the affected order as the first bidder and first good.
Split cell 24 after $3/50$ of its width, i.e.\ at $A+1/600$.
Use $k\ge24,\ l<k-7$ above that cut, a subset of
$\mathcal W(A+1/600)$, and its transpose.
In \prog{reserve/certificates/small.z} the first $2N^2$ entries give $h$ by
bidder and physical rival cell, ignored outside the indicated
regions. The remaining array gives $H$ with dimensions
$(2,35,35,36,36)$ indexed by bidder, interior own vertices and
physical rival cells. These matrices apply on the entire domain.
Only in the affected order set the first score to zero on
$i<23,\ i+j+2\le45$ by \eqref{eq:banp}. The cap there is
$17/36-s/3$. In the other three orders it is
$4977/10000+17s/100$. The integral of the weight in the first
region is $259159009/16200000000$ and in the remaining three
combined it is $767612513/32400000000$. The bound is affine
in $s$, so its two endpoint checks suffice.

\paragraph{Larger premiums.}
Use the same affected order. For $j_0=17,\ldots,71$ and
$j_0/200\le s\le(j_0+1)/200$ set
\[
 a=\frac{\lceil3600(A+D((j_0+1)/200))\rceil}{3600},\qquad
 d=\lfloor36(1/(3a)-a)\rfloor ,
\]
where $D(\cdot)$ is the function of Lemma~\ref{lem:exclusions},
nondecreasing by differentiation. The size bound $s<9/25$
suffices. On $v>a,\ l<k+d$ in the affected order we are inside
$\mathcal W(A+D(s))$. Use the same first-score prohibition as
for small premiums and cap revenue by
\[
       17/36-\frac{j_0}{200}
       \begin{cases}1/3&j_0<27,\\1/4&j_0\ge27.\end{cases}
\]
In \prog{reserve/certificates/large431.z} the first 270 entries give weights on
$k\ge24,\ l<k-7$, followed by one $35$ by $35$ interior matrix
per listed cell. Use them only above the cut and within the
indicated wedge cells. Elsewhere, including for the other bidder,
use the triangular field \prog{certificates/stream.z}
with zero weights. Its original integral is below $0.877964$.
One implementation subtracts the guaranteed savings from this
rounded ceiling, subtracting one rounding unit from each old
rounded-up cell value when lower bounding the savings. The other
recomputes the absolute integral, including both portions of
each split cell.

\subsubsection{The active threshold check}
For completeness this fourth test reproduces the integer witness
of Theorem 93 of Atashbar (2026a). Suppose $M\ge23/36$. After
the same rounding and averaging, take the triangular field
\prog{reserve/certificates/newfield.z} and add $z_{ijkl}/D$ to the first score,
and $z_{jilk}/D$ to the second, where \prog{reserve/certificates/prices.z} stores
$z$ in row-major order. Use bidder exchange for the other field.
The first singleton alone is impossible in the following cells
by Lemma~\ref{lem:localtilt} and the monopoly response calculation.
\begin{align*}
 &i<23,\qquad
       [l<23\ \text{or}\ (k\ge8,\ k+l\ge32)],\\
 &k<23,\quad l<23,\quad k+l\le27,\quad
                  [i<24\ \text{or}\ j\ge8].
\end{align*}
Indeed $8/36>L_*$ and $32/36>b_*$ ensure membership in
$D_X$ for the first line's second alternative. For the second line
$(k+l+2)/36\le29/36<R$, and the monopoly menu sells the
first singleton alone only at $x>A,\ y<L_*$. A bundle cannot sell for
$i+j\le27$, since $x+y<29/36<b_*\le C$ by Theorem~\ref{thm:bundlefloor}. The two programs check
$z_{ijkl}\ge0$ whenever the first singleton has not been excluded
and $z_{ijkl}+z_{jilk}\ge0$ whenever $i+j\ge28$. Thus a
deterministic allocation has nonnegative total correction on
each bidder's purchased set. Integrating the maxima as before,
once using the distribution functions and independently by
exact Simpson integration on each quadratic piece, gives
\[
       \frac{1471794429624923374898178}{1679616000000000000000000}
          <0.876908 .
\]
The programs \prog{reserve/code/check_threshold.py} and
\prog{reserve/code/replay_threshold.py} adapt the original checkers of Atashbar (2026a) to the paths of this
repository. These calculations are conditional on the
displayed cell restrictions.

\subsubsection{Results and interpretation}
\begin{center}
\begin{tabular}{lrr}
\toprule
Restriction & First check & Independent replay\\
\midrule
All four orders & $0.876967642843$ & $0.876967642843$\\
Small, $s=0$ & $0.876912936191$ & $0.876912936191$\\
Small, $s=17/200$ & $0.876802020254$ & $0.876802020254$\\
Largest of 55 interval bounds & $0.876936918152$ & $0.876936873281$\\
\bottomrule
\end{tabular}
\end{center}
The table reports the three new tests. Each entry is rounded upward. Each is below $0.87697786058277$,
itself strictly below the revenue of the feasible deterministic
construction in Appendix~\ref{app:lower}. The program
\prog{code/lower.py} checks this benchmark using
rational arithmetic. This completes the numerical exclusions.
Run \texttt{sh reserve/verify.sh} for the two sets of checks.
The files under \prog{reserve/certificates/} include the individual
interval results. The checks certify the arithmetic given the
mathematical restrictions. The proofs of those restrictions are
analytical.

\paragraph{What remains.}
The largest number in the table bounds only mechanisms subject
to its indicated restrictions. None of these conditional ceilings, nor the threshold computation, is an
upper bound on the revenue of every deterministic auction. The two-thirds reserve does not
order a singleton price relative to every rival value above the
reserve. The local inverse relation allows different schedules
for the two bidders. Moreover, the bundle obstruction in
Corollary~\ref{cor:bandform} leaves room for different bundle prices
and for premiums outside the proved region. To establish strict
necessity of lotteries one still has to rule out all deterministic
optimizers consistent with these restrictions, or to refute it by
exhibiting one attaining unrestricted revenue. The existence of a
best deterministic auction used in that equivalence follows from Proposition~\ref{prop:selectdet}.

\section{What a deterministic optimum would have to satisfy with two bidders and two goods}\label{app:detopt}

\noindent\textbf{Uniform values only.} Every numbered result in this appendix assumes two additive bidders, two goods and four independent
values uniform on the unit interval.

\paragraph{Standing assumption.}
A deterministic auction attains the maximum revenue among all truthful auctions, lotteries included. We do not know whether this is
true. Every statement below assumes it and says what would follow, unless the statement says otherwise. The bidders need not be
treated alike. The exceptions are Theorems~\ref{F:splitcharge} and~\ref{F:imbalance}, which hold for every optimal auction,
Theorem~\ref{F:conditional-ceiling}, which assumes price conditions instead of optimality, and results about a single
conditional problem such as Lemma~\ref{F:bundlesupport}.

\paragraph{What is proved.}
Appendix~\ref{app:reserve} gave a reserve and a bundle floor under the same assumption. This appendix goes further.
It proves that just above $2/3$ both schedules of first prices follow the rival's
value, that the four menus of the problem with one prohibition agree up to $1/2$, and that every optimal auction must
serve both bidders at some profiles with a high sum of values. It also gives a revenue ceiling for deterministic auctions
under explicit price conditions. Whether a deterministic auction can be optimal stays open; Section~\ref{F:s86} says what is missing.
The main conclusions are collected in Theorem~\ref{thm:detopt}.

\paragraph{How to read this appendix.}
The \emph{local identity} says that both schedules $q_1$ and $q_2$ of Section~\ref{F:s1} equal the rival's value on an interval just above
$2/3$. Corollary~\ref{F:identityproved} proves it at every deterministic optimum, for both goods. Its proof is by contradiction,
and many earlier statements are steps toward it. They describe a case that does not occur.
\begin{itemize}
\item These assume that the local identity fails: F.5, F.7, F.8, F.12, F.14, F.22, F.23, F.27 to F.29, F.39, F.94, F.108, F.117 and
F.119 to F.121, the second half of F.107 and the last sentence of F.123.
\item These restrict a failure, or prove the local identity under hypotheses of their own: F.21, F.38, F.40, F.41, F.46, F.68 to F.70, F.84 and F.95 to F.97.
For a deterministic optimum Corollary~\ref{F:identityproved} gives more.
\end{itemize}
The other statements hold for a deterministic optimum as they stand, under the hypotheses they name. A \emph{drop} far from $2/3$, as in (F.2), is
not excluded when the local identity holds, so the statements about drops alone are not empty.

The statements are numbered F.1 to F.138 on one counter for theorems, lemmas and corollaries. The equations are
numbered (F.1) to (F.85); the numbers (F.64) and (F.65) are not used.

\subsection{The question and the implication proved here}\label{F:s1}
There are two goods $X,Y$, two additive bidders and four independent $U[0,1]$ values. Supply of each good is one and withholding is allowed. The constraints are dominant-strategy truthfulness in expectation over the seller's randomization and ex post individual rationality. Write $V$ for optimal revenue and $V_{\rm d}$ for the deterministic supremum. Theorem 5 of Atashbar (2026a) gives deterministic attainment and repair. Consequently the assertion in question is equivalent to $V_{\rm d}<V$. Indeed, equality gives a deterministic maximizer. Conversely, an optimum with integral allocation probabilities almost everywhere would have a deterministic version with the same revenue. Randomizing payments alone cannot close a strict gap.

Theorem 67 of Atashbar (2026a) already implies positive-probability allocation lotteries for every bidder-symmetric optimum. Randomly permuting the bidders of any optimum gives a symmetric optimum. If the original rule were deterministic and the two labelings gave different allocations on a positive measure of profiles, the relabeled mixture would itself have fractional marginals there. Thus symmetry of the environment alone cannot transfer that conclusion to each original optimum.

Assume throughout the arguments below that a deterministic auction attains $V$. All four choices of bidder and first physical good are allowed. For a fixed first good, write $i$ for the forward bidder, $j$ for the other, $(x,y)$ and $(t,r)$ for their reports. Their respective price triples are
\[
 (P,B,C)=(P_i,B_i,C_i)(t,r),\qquad
 (p,D,S)=(P_j,B_j,C_j)(x,y).
\]
The first two entries price $X,Y$ individually, the third prices both. Define
\[
 A=\tfrac23,\quad L=(2-\sqrt2)/3,\quad
 q_i(t)=\es_{\{(x,y):\,p(x,y)<t\}} x .
\]
Use zero for empty essential suprema of nonnegative quantities. Schedules are nondecreasing and left continuous by increasing union. Price and allocation assertions are almost everywhere unless limits or explicit versions are specified.

For $t$ in a sufficiently short interval to the right of $A$, the menu at low $r$ has the form
\[
            (a,b_i(t),H_i(t)),\qquad a=q_i(t)>A.
\]
Write $u_i(t)=H_i(t)-a$ and $U_i=\lim_{t\downarrow A}u_i(t)$. We justify this notation below. Theorem~\ref{F:main} is the starting implication. Corollary~\ref{F:identityproved} below forces its local identity alternative. The conclusion is about the same physical good in both bidder orders.

\begin{ftheorem}\label{F:main}
There are $\eta,\gamma_0>0$ such that for both orders, on $A<t<A+\eta$ and $0<r<1$,
\[
 P_i(t,r)\ge q_i(t),\qquad C_i(t,r)\ge H_i(t),\qquad
 B_i(t,r)\ge b_i(t)\ge U_i+\gamma_0 . \tag{F.1}
\]
Either both schedules agree with the identity on some right neighborhood of $A$, or in at least one order $i$ the set
\[
 \{(t,r):\, t>A+\eta,\ r>U_j-e,\ B_i(t,r)<U_i+e\} \tag{F.2}
\]
has positive area for every $e>0$. In particular for $0<e<\gamma_0/2$, the prices in (F.2) are lower by more than $\gamma_0/2$ than the local floor in (F.1).
\end{ftheorem}

Thus a purely local asymmetry in the schedules would have consequences at distant reports. The obstruction in (F.2) involves specified second reports. A low price somewhere in the square is insufficient to establish it.

\paragraph{Where to read the proof.}
Sections~\ref{F:sec:computer} and~\ref{F:sec:fournew}, starting on page~\pageref{F:sec:computer}, contain the two main steps. Theorem~\ref{F:conditional-ceiling} gives the numerical exclusion with all its hypotheses. Corollary~\ref{F:identityproved} applies it to both physical items and rules out a failure of the local identity. Theorem~\ref{F:fourhalf} then gives agreement of the pure menus through $1/2$. Those menus describe the case in which only first-item sales face a prohibition. Corollary~\ref{F:enlarged} gives a consequence on the two-dimensional square. The last section identifies the gap to an unrestricted result.

\paragraph{Intermediate results.}
Sections~\ref{F:s2} to~\ref{F:s83} hold statements F.2 to F.132 and equations (F.3) to (F.80). The opening of this appendix says which of them assume a failure of the local identity. For the general price comparisons see Theorems~\ref{F:horfloor}, \ref{F:fullaxis}, \ref{F:paircap} and~\ref{F:onesideclip}. Write $M$ for the common essential infimum of the opposing singleton price on the monopoly allocation region, as in Theorem 93 of Atashbar (2026a). Put $q=A+L$ and write $a$ for the lowest essential singleton price over the four orders on $(0,A)^2$. Lemma~\ref{F:fundsquare} and Lemma~\ref{lem:discountlow} give $M<a<A$ and $a\ge15/32$. In this section and in a few proofs the letter $a$ has another meaning, which is given there. We use $G(k)=5/6+3k^2/4$ for the pure bundle price at an unconstrained optimum with fixed upgrade $k$.

\subsection{Inputs and slice comparisons}\label{F:s2}
We use the following results of Appendix~\ref{app:reserve}: Lemmas~\ref{lem:prices} to~\ref{lem:prem}, \ref{lem:discountlow} and~\ref{lem:localtilt}, Theorems~\ref{thm:reserve} to~\ref{thm:common} and Corollaries~\ref{cor:strict} to~\ref{cor:bandform}. From Atashbar (2026a) we use mainly the conditional classification in Theorem 12, the common threshold in Theorems 93 and 94, deterministic maximizers on the axes in Corollary 198 and conditional uniqueness in Theorem 220. Other results of that text are cited where they are used. They include computer-assisted results. No price ordering between bidders is assumed.
\begin{itemize}
\item The normalized forward utility is $\max(0,x-P,y-B,x+y-C)$, with canonical prices $P,B,C-P,C-B\in[0,1]$. The product bound $PB\ge1/3$ holds by the common fee test of Appendix~\ref{app:reserve} and of Atashbar (2026a). The singleton prices are at least $1/3$, and $C\ge A+L$. There is a uniform $\beta>0$ with $C\ge A+L+\beta$ when $t>A$. Write $k=C-B$, $\ell=C-P$. On a discount, meaning $C\le P+B$, getting $X$ is equivalent off ties to
\[
                  x>P\quad\text{or}\quad x>k,\ x+y>C .
\]
The rule for $Y$ interchanges the two coordinates.
\item On $0<r<\min(1/3,\sqrt{2/3}-t)$ the only prohibition is giving $X$ on $\{p<t\}$. Call this the pure problem at $t$. Conditional uniqueness and Fubini give one triple for almost every such $t$ with a nonempty strip. Locally above $A$ it has the form stated before Theorem~\ref{F:main}, with $b_i(t)\le A$ and $b_i(t)-u_i(t)\ge\gamma>0$. Its corner $(q_i(t),u_i(t))$ lies in the essential closure of $\{p<t\}$. We can take these triples measurably by averaging over the pure strip.
\item We have $q_i(A+)=A$, $P>A$ for $t>A$, and locally $q_i(t)<x$ if and only if $q_j(x)>t$ for almost every pair above $A$. With $t>A$ local, $P\ge q_i(t)$ for all second reports off a null set. Such menus are discounted when $r\le A$. On the full band,
\[
 P=\max\left(q_i(t),\ \es_{\{x>A:\ S<t+r,\ S-D<t\}}x\right). \tag{F.3}
\]
The supremum is over $(x,y)$. In particular $P$ is nondecreasing in $r$. The same formula with the low side truncated at $A$ gives monotonicity of $\max(A,B)$ on $r\le A$.
\end{itemize}
The edge identity for any normalized conditional utility $f$ is
\[
 {\cal R}(f)=\int_0^1[f(1,y)+f(y,1)]\dd y-3\int_{[0,1]^2}f .
 \tag{F.4}
\]
For discounted menus $F_P=(2-3P)\ell,\ F_B=(2-3B)k$, where $F$ is revenue at the three prices. Here the discounted revenue polynomial is
\[
 F(P,B,C)=P(1-P)\ell+B(1-B)k
       +C\big[(1-\ell)(1-k)-(P+B-C)^2/2\big] .
\]
The identities follow by differentiating (F.4) on singleton cells. The revenue is Lipschitz in the utility norm with constant five. We can use comparisons feasible off null sets by the simultaneous restoration in Lemma~\ref{lem:restore} and Appendix~\ref{app:reserve}. All menu changes below are convex normalized utilities with slopes in the unit square. At a truthful report with positive expected gross value one can charge the realized gross value times the ratio of expected payment to expected gross value. This implements ex post participation. Use zero when expected gross value vanishes.

We use regular sections throughout. For instance, a slice test with strict margins and gain can be applied on a measurable set using countably many rational steps. Feasibility is checked by integrating the positive part of excess demand. Comparisons using a later menu at the same $t$ hold for almost every ordered pair of second reports by Fubini. If they gave strict profit on positive measure, a fixed second report as source on a positive measure of targets would suffice. All essential limits below are measurable, using shrinking rational neighborhoods and section integrals.
 
A menu with $C>P+B$ is a \emph{premium}. The \emph{reserve} is Theorem~\ref{thm:reserve}: almost everywhere $t>A$ implies $P>A$ and $r>A$ implies $B>A$, for both bidders. A report or level is \emph{regular} if it lies in the common full-measure set on which the countably many comparisons in use hold. A value is \emph{local} if it lies in the short interval to the right of $A$ fixed above.

\begin{flemma}[Contact and the first rise]\label{F:first}
Locally $H_i$ has a nondecreasing version, $L<U_i<A$, and at regular local $s$ one has
\[
        t\ge s,\quad C-B<q_i(s)\quad\Longrightarrow\quad C\ge H_i(s). \tag{F.5}
\]
Here $t$ can be outside the local band. For almost every local $t$ put $a=q_i(t)$ and $R_i(t)=H_j(a+)-t$. Then $0<R_i(t)<A$ and
\[
          r<R_i(t)\ \Longrightarrow\ P=a,\qquad
          r>R_i(t)\ \Longrightarrow\ P>a. \tag{F.6}
\]
\end{flemma}
\begin{proof}
At the pure corner for $s$ the reverse menus nearby are discounted since $x>A$ is local and $y<A$. On sets approaching this corner with $p<s$, the reverse buyer gets $X$ at $t\ge s$. If (F.5) failed, the forward bundle would beat both empty and $Y$ near the corner, forcing $X$ as well. For $t=s$ use that very section. For limits in $s$ a countable dense set of regular levels suffices. On pure menus the upgrade $k\le q_i(t)-\gamma$. Shrink the interval until the oscillation of $q_i$ is below $\gamma$. Applying (F.5) to two pure menus proves monotonicity. The bounds follow from the uniform bundle floor above $A$, the discount margin and $q_i(A+)=A$.

For almost every local $t$, $q_j(s)>t$ for almost all local $s>a$ by inversion. If $x>a$ and $S-D<t$, (F.5) in reverse along such $s\downarrow a$ gives $S\ge H_j(a+)$. Equation (F.3) proves the first implication of (F.6). For the second, pure reverse menus at $x$ just above $a$ have $S<t+r$ and $S-D\le q_j(x)-\gamma<t$ on positive area. Here the whole band has been chosen so the $q$ values stay sufficiently close to $A$. Apply (F.3) again.
\end{proof}

\subsection{The minimum over all second reports}\label{F:s3}
\begin{flemma}\label{F:floor}
The three bounds in (F.1) hold.
\end{flemma}
\begin{proof}
Fix regular local $t$, abbreviate $H=H_i(t)$, $b_i=b_i(t)$, $u=H-a$, and put
\[
 K(c)=\es_{\{p<t,\ x+y>c\}}x .
\]
On discounted slices at this $t$,
\[
 k\ge K(C),\qquad B<A\ \Longrightarrow\ k=K(C). \tag{F.7}
\]
Indeed $p<t$ implies $x\le a\le P$ almost everywhere, so at $x>k,\ x+y>C$ the forward bundle would win against a strictly positive reverse purchase. If slack and $B<A$, raise $B$ slightly at fixed $P,C$. New first awards replace second singletons with bundles. The old sale excludes a reverse bundle and $K(C)$ excludes a reverse first singleton. Second demand decreases and the derivative $k(2-3B)$ is positive under slack. In particular $K(H)\le H-b_i\le a-\gamma$.

\paragraph{Below the pure price.}
If $C<H$, (F.5) gives $k\ge a$. Thus $B<u<A$, so $r\le A$ by the reserve. We have discount and $k=a$ by (F.7). If $P=a$ the menu sells separately at $a,B$. This is feasible for the pure problem. Conversely the pure reply is feasible here. It adds no $Y$ because $u>B$. New first sales respect the pure prohibition and occur where the old menu sold something, since $H>C$. This excludes reverse bundles. The resulting two distinct pure maximizers violate uniqueness. Thus a slice below $H$ has
\[
               r>R_i(t),\quad P>a,\quad k=a,\quad B<u . \tag{F.8}
\]

\paragraph{Separation of the upgrades.}
Suppose these slices have positive length. Choose a regular density point $r'$ of them and a lower density point in the pure strip. Write $(P',B',C')$ for the menu at $r'$. Between the points $B\le A$ and $P\le P'$ by the truncated monotonicities. On $C\ge H$ in this interval we claim $k\le a-\sigma$ for some $\sigma>0$. For $B<A$ use (F.7). For $B=A$ and $k\ge a-\sigma$, replace $k$ by $k^*=\max(k,a)$ at fixed $P,C$, reducing $B$ by at most $\sigma$. Then reduce $B,C$ together by a fixed $s>0$. Choose $s$ first and $\sigma$ sufficiently small that
\[
 A-s-\sigma>B',\qquad H-s>C',\qquad s+\sigma<1/24 .
\]
These prices are legal and discounted since $k^*\le P\le P'\le C'$. The first adjustment costs at most $5\sigma$ by (F.4). At the moving $B$ the gain rate from the joint cut is
\[
        2B-1+(3k^*-2)(P-k^*)+\tfrac32(P-k^*)^2>1/4 .
\]
Hence the net gain is strict for small enough $\sigma$.

Every new first sale requires $x>k^*\ge a$ and $x+y>C'$, so the menu at $r'$ gave $X$. Here $p\ge t$ by definition of $a$. Thus an opposing first purchase at the earlier report would have to be a bundle and would persist at $r'$, even under a premium. Every final second sale is covered at $r'$ since the final $B,C,C-P$ are at least $B',C',C'-P'$, respectively. Reverse demand for the second good is nondecreasing in its own second value. This proves feasibility and the claimed separation without assuming monotonicity of reverse first demand in the second value.

\paragraph{Ruling out separated sets.}
We adapt the comparison in Atashbar (2026a) entitled \emph{Smoothing the other rival coordinate}. Suppose the exceptional $t$ have positive measure. For $0<\epsilon<1/3$ set $r_\pm=r\pm\epsilon(1-r)$. Use the mean of the forward menus evaluated at $|r_\pm|$. For the reverse buyer take the mean of the reverse utilities at $(t,(r_\pm)_+)$ as a function of $(t,r)$.

These utilities are convex in own reports. When $r_->0$, reverse second marginals have weights $(1-\epsilon)/2,(1+\epsilon)/2$ on the upper and lower evaluations, so the result is at most their ordinary mean. Reverse first marginals have ordinary weights. For $r_-<0$ the clamped branch gives zero second marginal. Its first marginal at second value zero is no larger than at $|r_-|$, below the second singleton floor. Thus capacity holds. The cost is $O(\epsilon^2)$. Indeed the mean reflected distribution has density $1/(1+\epsilon)$ below $\epsilon$ and $1/(1-\epsilon^2)$ above it, with $L^1$ distance $2\epsilon^2/(1+\epsilon)$ from uniform. This bounds the change of forward payments. Apply (F.4) to reverse utility, using the same estimate on the interior and moving edge. The edge at $r=1$ is unchanged. Replacing reflection by clamping costs $O(\epsilon^2)$ by Lipschitz continuity on a strip of width at most $\epsilon$.

Take any pair inside the chosen interval crossing the two sets, indexing the menu below $H$ by 1 and the other by 2 regardless of order. In the mean utility raise the price of the plane pairing $Y$ in menu 1 with the bundle in menu 2. Its strict cell before the change is
\[
 k_2<x<k_1=a,\qquad
             \max(B_1,C_2-x,C_2-P_2)<y<1 .
\]
Indeed $k_1\le P_1$ and $k_2<P_2$. The reverse buyer buys nothing at both evaluations there. The bundle in menu 2 excludes $p<t$ independently of the second coordinate. Menu 1 excludes a reverse purchase containing $Y$, and a reverse $X$ singleton is already excluded. Only this cell can change off ties. Thus the alteration is feasible, even for premium reverse menus.

Its revenue derivative per unit price in the mean equals three times the area minus the top length. There is no right edge contact. The vertical sections have length strictly greater than $1/3$ since $B_1<u<A$, $B_2\le A$ and $x>k_2$. The gain is uniform when the upgrade gap, $A-u$ and $1-a$ have fixed positive lower bounds. On the right half of $(k_2,a)$ the section length exceeds $1/3$ by a uniform amount. At parameter limits the same strict-cell argument applies since $P_2-k_2$ stays positive. The revenue of a finite maximum of planes is continuous in their parameters by (F.4), so compactness gives finitely many price increments with uniformly positive best gain.

Finally the crossing pairs have area at least $c\epsilon$ for small $\epsilon$. In coordinates $z=-\log(1-r)$ choose two disjoint rational intervals inside the span of the density points with frequencies of $C<H$ differing by at least $1/2$. One-sided differentiation and countable selection give a common pair on a positive measure of $t$, with the preceding gaps bounded below uniformly on the hull. These conditions are measurable by section integration. The evaluations in $z$ are separated by $h=\log((1+\epsilon)/(1-\epsilon))$. Test the translation difference of the indicator of $C<H$ against the compactly supported piecewise linear primitive of the difference of the two normalized interval indicators. After division by $h$, the absolute integral is at least $1/2-O(h)$ by moving the translation to the test function. Its derivative is a step function with $L^1$ translation error $O(h)$. Pairs leaving the hull cost $O(h^2)$ before division since the primitive vanishes at the ends. The Jacobian is bounded below on the compact hull. This proves the area assertion. The linear gain contradicts the quadratic cost. Hence $C\ge H$.

If $B<A$ then $r\le A$ and (F.7) yields
\[
                 B=C-K(C)\ge H-K(H)\ge b_i .
\]
For $B\ge A$ this is immediate. Since $b_i\ge u+\gamma$, shrinking the interval gives (F.1), for example with $\gamma_0=\gamma/2$.
\end{proof}

\subsection{An exact formula on the initial interval}\label{F:s4}
\begin{flemma}\label{F:formula}
For regular local $t$, let $a=q_i(t)$ and $0<r<R_i(t)$. Define
\[
 E=\es_{\{x>a,\ D(x,y)<r\}}y,\qquad
 J=\lim_{\theta\downarrow0}\es_{\{a-\theta<x<a,\ S(x,y)<t+r\}}y.
\]
Then
\[
       C=a+\max\{u_i(t),E,J\},\qquad
       \min(A,B)=\min(A,C-K(C)). \tag{F.9}
\]
All three prices have nondecreasing versions in $r$ on this interval. If $H_j(a-)=H_j(a+)$ then $J=0$.
\end{flemma}
\begin{proof}
Here $P=a$ and there is a discount. For $x>a$, $y>\ell$ the forward buyer gets both goods, so $E\le\ell$. For $x$ sufficiently close to $a$ from the left, (F.1) in reverse gives $D\ge U_j+\gamma_0>r$, after shrinking the band. If $y>\ell+\delta$ and $x>a-\theta$ with $0<\theta<\min(\delta,\gamma)$, the forward buyer gets at least one good. The pure menu sells $X$ there since $y>u_i(t)+\delta$, excluding $p<t$. Thus $S<t+r$ would force a reverse bundle, impossible. This proves $J\le\ell$.

For a strict excess of $\ell$ over the maximum in (F.9), choose $d$ strictly between them. Add $(1,\theta)$ at price $P+\theta d$. New strict winners have $x>P-\theta,\ y>d,\ x+y>P+d$. For $x>a$, $p\ge t$ and $D\ge r$ there, and the old first purchase excludes a reverse bundle. For $x<a$ the same pure-menu comparison excludes $p<t$, the local floor excludes $D<r$, and $J<d$ excludes $S<t+r$ for small $\theta$. This is feasible. On the first singleton cell the first variation of utility is $(y-d)_+$ and it vanishes elsewhere off ties. The right edge and interior in (F.4) give gain rate $(3P-2)(\ell-d)^2/2>0$ and the top cannot lose. This proves equality. The formula for $B$ follows from (F.7), including $B\ge A$ by $k\ge K(C)$. Monotonicity follows from (F.6), the truncated second-price formula, nesting of the sets and the fact that $K$ is nonincreasing. The final assertion follows from $S\ge H_j(x)$ near $a$.
\end{proof}

\subsection{Why a discrepancy requires a distant price drop}\label{F:s5}
\begin{proof}[Proof of Theorem~\ref{F:main}]
Lemma~\ref{F:floor} proves (F.1). Fix $\eta$ as there. Suppose (F.2) fails for at least one $e>0$ in each order. Taking the smaller of the two margins and using (F.1), there exists $\tau>0$ such that
\[
 \begin{array}{ll}
 B\ge U_i+4\tau & (t>A,\ r>U_j-4\tau),\\
 D\ge U_j+4\tau & (x>A,\ y>U_i-4\tau).
 \end{array} \tag{F.10}
\]
Take $4\tau$ smaller than both limiting heights and both gaps from $A$. Shrink the working bands so that all local quantities $H_i(s)-q_i(v)$ and $H_i(s)-v$, including one-sided limits, differ from $U_i$ by less than $\tau$ and likewise in reverse. We keep a larger band for applying (F.1) and inversion to the resulting prices. This is possible since both schedules tend to $A$.

If local identity fails, after exchanging bidders as necessary choose a continuity point $x_0$ of $q_j$ arbitrarily close to $A$ with $b=q_j(x_0)>x_0$. Indeed a strict downward discrepancy gives an upward one in reverse by inversion on a rectangle of positive area, using left continuity. An upward discrepancy persists on an interval to the right. Set $a=q_i(b)$. Then
\[
          A<a\le x_0<b,\qquad q_j(a+)=b,\qquad q_i(t)>a\quad(t>b).
          \tag{F.11}
\]
For regular $t<b$, inversion at $x>x_0$ gives $q_i(t)\le x_0$. Take left limits. At almost every $x>a$, locally, inversion at $t\uparrow b$ gives $q_j(x)\ge b$, while continuity at $x_0$ bounds $q_j(a+)$ from above by $b$. For regular $t>b$, use a positive interval just above $a$ on which $q_j(x)<t$, then use monotonicity to obtain the last claim for every $t>b$.

\paragraph{Case 1. The schedule approaches $a$ strictly from below.}
Suppose $q_i(t)<a$ for all $t<b$. Then $q_j(a-)=b$. Indeed for regular $t<b$ inversion gives $q_j(x)>t$ almost everywhere on $(q_i(t),a)$, and (F.11) gives the upper bound. Put
\[
              U=H_i(b-)-a,\qquad R=H_j(a-)-b.
\]
For each fixed small $\epsilon>0$, as $t\uparrow b$ we have almost everywhere
\[
                   r<R-\epsilon\quad\Longrightarrow\quad
                   P=q_i(t),\quad C=H_i(t). \tag{F.12}
\]
The first claim follows from (F.6) since $q_i(t)\uparrow a$ strictly from below in the sense of remaining below $a$. In (F.9), $E\le U_i-4\tau$ by (F.10), and $J=0$ since $H_j(q_i(t)-)>t+r$ for $t$ sufficiently close to $b$. Also $r>R+\epsilon$ implies $P\ge a$ near $b$. Use (F.3) with pure reverse witnesses at $x$ approaching $a$ from below, where $S\to b+R$ and $S-D\le q_j(x)-\gamma<t$.

Fix $0<w<U$, set $t_0=b-h$, $I=(q_i(t_0),a)$, $T=(t_0,b)$. Raise $P$ to $\max(P,a)$ on $T$, keeping $B,C$ fixed. A change requires $r\le R+o(1)$ uniformly up to null sets. The changed menus are discounted and remain so, with $C>a$ by (F.1). Any added $Y$ replaces a first singleton at $x>P>A$ and $y>C-a>U_i-4\tau$. The old first sale excluded a reverse bundle and (F.10) excludes a reverse second singleton.

Simultaneously on $I\times(0,w)$ put
\[
                  p'=\min(p,t_0),\qquad S'=\min(S,D+p').
\]
The original reverse menus are discounted there, since $x$ is local and $w<A$. This change adds no $Y$. Until separation, lowering $p$ can only remove second awards. If the final menu sells separately, it gives $Y$ exactly above $D$, where the original discount already gave it. Every new $X$ requires $t>t_0$, including any new bundle award after separation. For all these changes the final $P\ge a$ when $t>t_0$, using $q_j(x')\le b$ for $x'<a$ tending to $a$ and the definition of $q_j$ when $t>b$. A competing forward bundle with $x<a$ would require $C-B<x$ and $C<x+y<a+w$. On $T$ this is impossible by (F.1), and above $b$ it is impossible by (F.5) at regular $s\uparrow b$. Thus even the simultaneous changes respect capacity.

Normalize by the positive area of
\[
                  \mathcal E=\{(x,t)\in I\times T:q_i(t)<x\}.
\]
At each such pair up to a null set the reverse cut crosses $t$ for almost every $y<w$, since $p\ge q_j(x)>t$ by inversion and (F.1). Its gain per unit cut at that level is $(3t-2)(S-t)$ until separation, with $S-t\ge R-o(1)$ by (F.1) in reverse. After separation the gain is $2t-1\ge(3t-2)R$. Other levels crossed have nonnegative gain. Each forward crossing $P<x<a$ belongs to $\mathcal E$ almost everywhere. For $r<R-\epsilon$ the cost rate is $(3x-2)(C-x)\le(3a-2)(U+o(1))$ by (F.12). The other changed length is at most $2\epsilon$ for small $h$ and the cost rate is bounded. These estimates integrate first over price levels, so no derivative of $q_i$ is used. Sending $h$ to zero and then $\epsilon$ to zero gives
\[
                       (3b-2)wR\le (3a-2)UR .
\]
Letting $w\uparrow U$ contradicts $b>a$.

\paragraph{Case 2. A constant interval ends at $b$.}
Suppose $q_i(t)=a$ just to the left of $b$. Put
\[
 R=H_j(a+)-b,\qquad
 Z=\lim_{\delta\downarrow0}\ei_{\{t>b-\delta,\ r>R-\delta\}}(C-a).
\]
We claim
\[
                    U_i-\tau\le Z\le H_i(b+)-a<U_i+\tau. \tag{F.13}
\]
For the lower bound take a regular point of the constant interval below $b-\delta$ and use (F.5) if $C-B<a$. Otherwise use (F.10). For the upper bound, take regular $t$ just above $b$ and $r<R-(t-b)$. By (F.11), $q_i(t)>a$ and $R_i(t)\ge R-(t-b)$. In (F.9), (F.10) controls $E$ and $J=0$ since $H_j(q_i(t)-)\ge b+R$. Thus $C=H_i(t)$ on these sets, which approach $(b,R)$ on positive area. This proves (F.13).

Fix $0<w<Z$ and $c=R-\delta>0$ with $\delta>0$ sufficiently small that
\[
              t>b-\delta,\quad r>c
          \quad\Longrightarrow\quad C>a+w+\lambda,\quad B>w+\lambda \tag{F.14}
\]
for some $\lambda>0$, by the definition of $Z$ and (F.10). For small $h>0$ choose $0<d<h^2$ with $q_j(a+d)\le b+h^2$ and $q_i(b+h^2)>a+d$ using (F.11). On $a<x<a+d,\ 0<y<w$ we have
\[
                  b\le p\le b+h^2,\qquad S\ge b+R . \tag{F.15}
\]
The lower bounds are from (F.1) and (F.11). A violation of the upper bound would require witnesses in (F.3) in reverse, at values $v>b+h^2$ with $C_i(v,z)<x+y$ and $C_i(v,z)-B_i(v,z)<x$. By left continuity take a regular $s\in(b,b+h^2)$ with $q_i(s)>a+d$. Formula (F.5) forces $C_i(v,z)\ge H_i(s)\ge a+Z$ by (F.13), impossible for $d<Z-w$.

On these reverse menus add $(1,h)$ at $p+hc$. Strict winners require $r>c$, $t>b-h(r-c)$. On forward menus with
\[
           r>c,\qquad b-h(r-c)<t<b+h^2
\]
raise $P$ to at least $a+d$ at fixed $B,C$. Here $P\ge a$. Above $b+h^2$ the price already exceeds or equals $a+d$ by $q_j(a+d)\le b+h^2$. At new reverse winners the forward menu sells nothing by (F.14) and the final first price. Forward changes require $r\le R+o(1)$ by (F.3) with pure reverse witnesses just above $a+d$, since $H_j(a+)=b+R$ and $q_j(a+)=b$. Hence the changed menus are discounted and the rise stays below $C$. Any added second award replaces a first sale at $x>P\ge a$, $y>C-a-d>U_i-4\tau$ by (F.1), so (F.10) and the old first sale give feasibility.

On the changed region below $t=b,\ r=R$ one has $C-P\le Z$. Otherwise take $Z<z<C-P$. There are comparison menus at $(v,l)$ with $v>t,l>r$, $C_i(v,l)<a+Z+\xi$ and $B_i(v,l)\ge U_i+4\tau$ for arbitrarily small $\xi>0$, on positive area by the definition of $Z$ and (F.10). They satisfy $P_i(v,l)\ge a$ by the constant interval and the definition of $q_j$ above $b$. Their first upgrades are below $a$ by a fixed margin. On the original forward menu add $(1,\theta)$ at $P+\theta z$. Its new winners have $x>P-\theta$, $y>z$, $x+y>P+z$. The comparison menus sell the bundle there for small $\xi,\theta$, by comparing against each singleton and empty. Thus the reverse buyer has no positive purchase at those larger reports, hence none at $(t,r)$. The strict gain from the lottery calculation of Lemma~\ref{F:formula} is impossible.

The reverse utility increment is nondecreasing in $t$, vanishes below $b-h$ and equals $h(r-c)$ on the right edge for $c<r<R-h^2$ by (F.15) and discount. Hence by (F.4) the gain divided by $dh$ is at least
\[
             (3b-2-3h)w\int_c^{R-h^2}(r-c)\dd r .
\]
The part of the forward change on $r\ge R$ or $t\ge b$ has area $o(h)$ and cost $o(dh)$ by (F.4). Elsewhere the rate is at most $(3(a+d)-2)(Z+d)$, the length in $t$ is at most $h(r-c)$ and the rise at most $d$. Let $h\downarrow0$ and cancel the positive integral to get $(3b-2)w\le(3a-2)Z$. Taking $w\uparrow Z$ again contradicts $b>a$. The two cases exhaust the possibilities.
\end{proof}

\subsection{What the distant reports imply for the other good}\label{F:s6}
A failure of the local identity, which is assumed in Corollary~\ref{F:other}, is excluded later by Corollary~\ref{F:identityproved}. For this section keep $U_i,U_j$ defined using $X$ first. On the pure strip with $Y$ listed first, denote the reverse menu at first-coordinate value $s$ by $(a_Y(s),b_Y(s),H_Y(s))$. Thus $b_Y$ is the price of $X$ alone. Write $k_Y=H_Y-b_Y$ for the price of adding $Y$ to $X$. Put
\[
 G(k)=\tfrac56+\tfrac34 k^2,\qquad W(k)=F(A,G(k)-k,G(k)).
\]

\begin{fcorollary}\label{F:other}
If the identity fails arbitrarily close to $A$ for the physical good $X$, then one of its two bidder orders $i$ satisfies all of the following conditions, where $M$ is the common threshold of Theorem~\ref{thm:common}.
\begin{align*}
 &M<U_i<7/12,\qquad L<U_j<7/12,\\
 &k_Y(s)\ge U_j\qquad\text{for almost every }s\in(U_i,A+\eta') ,\\
 &H_Y(s)\ge G(U_j),\qquad
    F(A,b_Y(s),H_Y(s))\le W(U_j)< W(L)
                \quad\text{for almost every }U_i<s<A.
\end{align*}
In addition, there exist $T\ge A+\eta$ and $\lambda>0$ such that throughout the rectangle $x<A+\lambda,\ y>U_i$ the original reverse prices satisfy
\[
             S(x,y)\ge U_j+\min(p(x,y),T),\qquad
             D(x,y)\ge U_j-(T-p(x,y))_+ . \tag{F.16}
\]
Here $\eta'>0$ can be chosen small enough that the pure strip is nonempty. In particular, if $U_{jY}$ denotes the corresponding limiting height for $j$ with $Y$ first, then
\[
             \limsup_{s\downarrow A}^{\rm ess} b_Y(s)
                         \le A+U_{jY}-U_j .
\]
\end{fcorollary}
\begin{proof}
For the upper bound on either height, separate prices $q_i(t),1/2$ are feasible in the pure problem. In its actual discounted menu increasing the second price to $A$ at fixed $C$ only increases the revenue polynomial, whether or not that hypothetical menu is feasible. Pass to the limit $t\downarrow A$. Writing $z=A-U_i$, the excess of this numerical upper bound over the limiting separate revenue is
\[
                    -z^3/2+z/3-1/36 .
\]
For $0\le z\le1/12$ the expression is increasing and at $1/12$ equals $-1/3456$. This is impossible, so $U_i<7/12$. Apply the same argument to $j$.

Use the order $i$ from (F.2). As $U_j>L$, the sets there stay a fixed distance inside $\{r>L,\ t+r>A+L\}$ for all small $e$. Theorem 93 of Atashbar (2026a) therefore gives $B_i\ge M+\xi$ on them for some $\xi>0$, so $U_i>M$.

To prove (F.16), choose $\lambda>0$ with $q_j(A+\lambda)<A+\eta$ by right convergence. By definition of $q_j$, $P_i(t,r)\ge A+\lambda$ almost everywhere when $t>A+\eta$. Take positive-area subsets of (F.2) for $e=1/n$ with the $t$ coordinates in intervals of length $1/n$. Pass to a subsequence such that these intervals converge to $T\in[A+\eta,1]$. For almost every $(x,y)$ in the indicated rectangle and every sufficiently late subset, the forward buyer has a positive $Y$ option and no positive $X$ singleton. Thus this buyer must get $Y$ and the reverse buyer cannot buy anything containing it. In particular
\[
              \max(r-D,t+r-S)\le (t-p)_+ .
\]
Fubini allows this comparison with almost every point of each of the countably many subsets. Use $r>U_j-1/n$ and take limits, proving (F.16). The argument does not impose a discount on any reverse menu.

On the pure strip in the other physical order, $a_Y=A$ at $s\le A$ and $b_Y\le A$ throughout the stated interval by Appendix~\ref{app:reserve}. In (F.16) take $y=s>U_i$ and $x$ sufficiently small for this pure strip. Then $p=b_Y(s)\le A<T$, $S=H_Y(s)$, giving $k_Y(s)\ge U_j$. The limiting assertion follows by taking the essential upper limit of $b_Y(s)\le H_Y(s)-U_j$.

Finally at $s<A$ write $k=k_Y(s)\in[U_j,A]$ by discount. We have
\[
       F(A,C-k,C)=W(k)-(C-G(k))^2,\qquad
       W'(k)=-k[2-3(G(k)-k)] .
\]
If $C<G(k)$, raising the second and bundle prices by the same small amount keeps $k$ fixed, never increases first demand, and improves revenue. This change is legal since $G(k)-k=1/2+3(A-k)^2/4\le A$ on $[L,A]$. Thus $C\ge G(k)$. The derivative of $W$ is strictly negative on $(L,A]$, proving the claimed cap.
\end{proof}

\subsection{The boundary value of the first upgrade}\label{F:s7}

\begin{ftheorem}[A constant bundle price forced by a limiting upgrade]\label{F:atom}
Take any essential cluster point $(T,R,P_*,B_*,C_*)$ of the reports and prices in (F.2) as $e\downarrow0$. Thus $T\ge A+\eta,\ R\ge U_j,\ B_*\le U_i$, and every neighborhood is attained on positive area for arbitrarily small $e$. Put $k_*=C_*-B_*$, $H_0=A+U_i$. Then $k_*\ge A$. Equality implies
\[
 B_*=U_i,\quad C_*=H_0,\quad P_*>A,\quad U_i\ge17/36,
 \qquad H_i(s)=H_0\ \text{locally to the right of }A .
\]
In this equality case, fix $A<t_0<T$. For all sufficiently small $d>0$ the following estimates hold.
\begin{align*}
 A<x<A+d,\ y>H_0-x &\ \Longrightarrow\
             p\ge T,\quad D\ge R,\quad S\ge T+R,\\
 A<x<A+d,\ y<H_0-x &\ \Longrightarrow\ p=q_j(x)<t_0,\\
 \left|\{t>t_0,\ C=H_0,\ C-B<A+d\}\right|
     &\ \ge d(T-t_0)(3t_0-2)R/5 .
\end{align*}
The area in the last line is in the $(t,r)$ plane.
\end{ftheorem}
\begin{proof}
If $k_*\le A$, (F.5) at any regular local $s<T$ gives $C_*\ge H_i(s)\ge H_0$, whereas $C_*\le A+U_i$. This proves the first assertions and constancy. From $q_j(A+)=A$ choose $\lambda>0$ with $q_j(A+\lambda)<t_0$. The definition of $q_j$ gives $P\ge A+\lambda$ on $t>t_0$. Thus $P_*>A$ and nearby menus are strictly discounted when $k_*=A$. The allocation reduction in the proof of Lemma~\ref{lem:discountlow}, applied to $Y$, has derivative $1-2B+(1-3P/2)z+z^2$ where $z=P-k$. It is nonpositive by optimality. In the limit $z=P_*-A$, giving $1-2U_i-(P_*-A)^2/2\le0$ and the claimed bound since $P_*\le1$.

Take a regular local $s<t_0$ and choose $d<\min(\lambda,q_i(s)-A,U_i)$ small enough that $q_j(A+d)$ is inside the constant interval. At $A<x<A+d,\ x+y>H_0$ the forward buyer gets both goods against all sufficiently close reports in the cluster, since $k<x<P$ and $x+y>C$. The reverse buyer has no positive purchase, giving the three stated bounds by taking limits. This argument uses Fubini with a countable sequence of positive-area neighborhoods of the cluster point. The lower side follows from (F.6) in reverse because $H_i(q_j(x)+)=H_0$.

For small $h>0$ on $A<x<A+d,\ H_0<x+y<H_0+h$, set $p'=t_0$ and $S'=\min(S,D+t_0)$, keeping $D$. Originally these menus were discounted by the local band property since $y<A$. The cut adds no $Y$ even after separation. Each new $X$ requires $t>t_0$. The gain rate at price $v$ between $t_0$ and $T$ is $(3v-2)(S-v)\ge(3t_0-2)R$ until separation, then $2v-1\ge(3t_0-2)R$. Further crossed levels above $T$ have nonnegative gain. Thus the gain is at least $dh(T-t_0)(3t_0-2)R$.

On the forward side, at $t>t_0,\ k<A+d,\ C<H_0+h$ raise only $C$ to $H_0+h$. Here (F.5) gives $C\ge H_i(s)=H_0$. This change only removes awards, even if the bundle offer becomes redundant. No new reverse first sale can conflict with a first singleton as $P\ge A+\lambda$. A conflicting bundle would require $k<x<A+d$ and $C<x+y<H_0+h$ before the rise and is now excluded. By (F.4) the cost is at most $5h$ times the changed area. Divide the optimality comparison by $h$ and take $h\downarrow0$ by continuity of measure from above to get the atom bound.

On this atom where $B<A$, the upgrade is determined by $t$ alone.
\[
 k=\mathop{\rm ess\,sup}_{x<A+d,\ p(x,y)<t,\ x+y>H_0}x .
\]
Indeed $k<A+d<P$ so the menu is discounted. The right side cannot exceed $k$ by bundle feasibility. If strictly smaller, raising $B$ slightly at fixed $P,C$ adds $X$ only at former second singletons with $x<k,\ x+y>H_0$ above the new upgrade. The reverse bundle was impossible and the supremum excludes a reverse first singleton, giving a strict gain $k(2-3B)>0$ per unit. In particular if $t<T$ and $k\ge A$ on the atom, then $B\le U_i<A$ and $k=A$ by the first line of the theorem.
\end{proof}

\subsection{A comparison at one pair of prices}\label{F:s8}
A failure of the local identity, which is assumed in Lemma~\ref{F:pair}, is excluded later by Corollary~\ref{F:identityproved}. We now use margins at just one pair, so different bidder orders can be handled separately.

\begin{flemma}\label{F:pair}
Use a pair $(a,b)$ obtained as in (F.11) sufficiently close to $A$. Set
\[
 U_-=H_i(b-)-a,\quad U_+=H_i(b+)-a,\quad a'=q_i(b+),\qquad
 R_0=\begin{cases}
 H_j(a-)-b&\text{in Case 1},\\
 H_j(a+)-b&\text{in Case 2}.
 \end{cases}
\]
Suppose for some $\delta,\delta_1>0$ that
\[
 D\ge R_0+\delta_1\quad (x>A,\ y>U_- -\delta). \tag{F.17}
\]
Case 1 is then impossible. In Case 2 the following configurations are each impossible.
\begin{enumerate}
\item $U_+=U_-$ and $a'-a<\delta$.
\item $a'\le b$ and, for some $\epsilon>0$,
\[
       B\ge U_++(a'-a)+\epsilon
       \quad(t>A,\ r>R_0-\epsilon). \tag{F.18}
\]
\end{enumerate}
\end{flemma}
\begin{proof}
In Case 1, (F.17) gives $E\le U_- -\delta$ on the part $r<R_0-\epsilon'$ in (F.12), for fixed $\epsilon'>0$. The forward price increase adds second awards only at $x>A$, $y>C-a\ge U_- -o(1)$, with $r\le R_0+o(1)$. These are the only uses of (F.10) there. The comparison gives the impossible $b\le a$.

Write $R_0=R$ in Case 2. For regular $v$ just above $b$, at $l<R-(v-b)$, (F.6) and (F.9) give
\[
 P_i(v,l)=q_i(v)>a,\qquad
 C_i(v,l)\le\max\{H_i(v),q_i(v)+U_- -\delta\}. \tag{F.19}
\]
Indeed $H_j(q_i(v)-)\ge H_j(a+)=b+R$, so $J=0$, and (F.17) controls $E$.

\emph{First configuration.} Put $U=U_-=U_+$. By (F.19), $C_i(v,l)=H_i(v)$ just above $b$. On the constant interval just below $b$, for $r<R$, (F.6) gives $P=a$. We claim $C\le a+U$. If $C>a+U$, take $U<z<C-a$. Comparison menus from (F.19) with $v>b$, $l>r$ have $C_i(v,l)\to a+U$ and $C_i(v,l)-B_i(v,l)$ bounded strictly below $a$ by (F.1) for pairs sufficiently close to $A$. They give the bundle at every strict new winner of $(1,\theta)$ at $a+\theta z$ for small $\theta$, since $x>a-\theta$, $y>z$, $x+y>a+z$. As at the end of Case 2, this implies feasibility and a strict gain.

For $0<w<U$, choose $0<d<h^2$ as in Case 2. On $a<x<a+d$, $0<y<w$, cut $p$ to $b-h$ and put $S'=\min(S,D+b-h)$. Here $p\ge b$ and $S\ge b+R$ by (F.1). The cut adds no second awards and adds first awards only at $t>b-h$. On $b-h<t<b+h^2$ raise $P$ to at least $a+d$ at fixed $B,C$. The rise is at most $d$. At $t>b+h^2$ the same lower bound on $P$ already holds by the choice of $d$. A competing forward bundle in the changed reverse strip would need $C<x+y<a+d+w$, impossible by (F.1) in the short interval and by (F.5) above it, testing a regular $s\in(b,b+h^2)$ with $q_i(s)>a+d$. As in Case 2, forward changes require $r\le R+o(1)$ by pure witnesses just above $a+d$. New second awards require $x>A$ and $y>C-a-d\ge U-o(1)$, so are safe by (F.17) and the old first sale.

The reverse gain is at least $dh\, w(3(b-h)-2)R$ by the cut derivative in Case 1. Below $b$ and $R$ the forward cost rate is at most $(3(a+d)-2)U$ by $C\le a+U$. The other changed area is $o(h)$ and costs $o(dh)$. Divide by $dh$, let $h\downarrow0$, and take $w\uparrow U$ to get $b\le a$.

\emph{Second configuration.} Use $Z$ from Case 2. Formula (F.5) and (F.18) give the lower bound and (F.19) gives the upper bound in
\[
                U_-\le Z\le U_++a'-a .
\]
In (F.14)--(F.15) now take $0<w<\min(Z,U_+)$. For (F.14) use (F.18) and the definition of $Z$. In (F.15) the test level $s>b$ only gives $H_i(s)\ge a+U_+$, which suffices since $d<U_+-w$. All new forward second awards require $y>U_- -o(1)$ and $r\le R+o(1)$, so (F.17) applies. In the comparison proving $C-P\le Z$, (F.18) puts the first upgrade of the comparison menus strictly below $a$ by a uniform margin. The remainder of the Case 2 calculation gives
\[
        (b-A)\min(Z,U_+)\le(a-A)Z .
\]
This is impossible if $Z\le U_+$. Otherwise $Z\le U_++b-a$ gives $U_+\le a-A$, impossible sufficiently close to $A$ since $U_i>L$.
\end{proof}

\subsection{Which bidder can have the drop?}\label{F:s9}
A failure of the local identity, which is assumed in Theorem~\ref{F:direction}, is excluded later by Corollary~\ref{F:identityproved}. Let $\mathcal D_i$ be the compact set of all essential cluster points from (F.2) in order $i$. Equivalently take the intersection over $n$ of the closed supports of the pushforwards of area on (F.2) at $e=1/n$ under $(t,r)\mapsto(t,r,P,B,C)$. This set is nonempty exactly when the drop occurs in that order. We use $\mathcal D_j$ with the bidders interchanged.

\begin{ftheorem}[Direction and size of a necessary drop]\label{F:direction}
Fix a physical good $X$ and suppose the local identity fails arbitrarily close to $A$.
\begin{enumerate}
\item The two orders cannot both have a cluster with $k_*=A$.
\item Suppose there is no cluster in either order with $k_*>A$. Exactly one order, say $i$, has a drop. Locally $q_j(x)\le x\le q_i(x)$ and $H_i=A+U_i$. There exists $T\in[A+\eta,1)$ such that for every $e>0$ a set of positive area satisfies
\[
 \begin{gathered}
 T<t<T+e,\qquad 0<U_j-r<U_i-B_i(t,r)<e,\\
 A+(U_j-r)<C_i(t,r)-B_i(t,r)<A+e,\qquad
 A+U_i\le C_i(t,r)<A+U_i+e .
 \end{gathered} \tag{F.20}
\]
Here $T$ is the largest first coordinate of any cluster in order $i$ with $R=U_j$. In particular the prices in (F.20) are strict discounts for small $e$.
\end{enumerate}
\end{ftheorem}
\begin{proof}
Suppose first that order $i$ has a cluster with $k_*=A$. By Theorem~\ref{F:atom}, $H_i$ is locally constant. There is a $c>0$ such that
\[
                 D\ge U_j\quad (x>A,\ y>U_i-c). \tag{F.21}
\]
Indeed (F.1) applies for $x<A+\eta$. For $x>A+\eta$ take $c<\min(\eta,P_*-A)$. Then $x>A$, $x+y>H_0$, $y>H_0-P_*$. The limiting bundle beats all three alternatives strictly, so the reverse buyer has no positive purchase and $D\ge R\ge U_j$. The same countable neighborhood argument as in Theorem~\ref{F:atom} applies.

If both orders have such clusters then both bundle prices are locally constant. At a pair (F.11) in either order, $R_0=U_j-(b-A)$ and $U_-=U_+=U_i-(a-A)$. Thus (F.21) gives (F.17) with $\delta=c/2$, $\delta_1=(b-A)/2$ sufficiently close to $A$. Also $a'-a\to0$. Lemma~\ref{F:pair} excludes both cases. This proves the first assertion even if there are other clusters with higher upgrades.

Now assume no higher upgrades occur. Theorem~\ref{F:main} and Theorem~\ref{F:atom} leave exactly one order $i$ with clusters. Since $\mathcal D_j$ is empty, (F.1) and the failure of (F.2) for $j$ give a fixed $\sigma>0$ with
\[
               D\ge U_j+\sigma\quad (x>A,\ y>U_i-\sigma). \tag{F.22}
\]
If $q_j(x)>x$ arbitrarily close to $A$, take pairs (F.11) with $q_j$ the higher schedule. In this order $U_-=U_+$, and (F.22) gives (F.17) with two fixed positive margins for all sufficiently close pairs. Lemma~\ref{F:pair} again excludes both cases. We conclude $q_j(x)\le x$ locally. By inversion $q_i(x)\ge x$ locally, using left continuity to pass from almost every level.

Consequently there are pairs (F.11) tending to $A$ with the roles interchanged, $b=q_i(x_0)>x_0$ and $a=q_j(b)$. Now $a'=q_j(b+)\le b$. In this application of Lemma~\ref{F:pair},
\[
 R_0=U_i-(b-A),\qquad U_-=H_j(b-)-a\ge U_j-(a-A).
\]
Condition (F.18) holds with a fixed margin by (F.22), since the forward field in this application is that of $j$. Hence (F.17) must fail for every choice of positive margins. In the original coordinates this gives positive area with
\[
 t>A+\eta,\qquad r>U_j-(a-A)-\xi,\qquad
 B_i(t,r)<U_i-(b-A)+\xi   \tag{F.23}
\]
for all small $\xi>0$, using (F.1) to discard the local band.

There is zero area at $t>A+\eta,\ r\ge U_j,\ B_i<U_i$. Otherwise one can fix a positive gap below $U_i$ on a positive-area subset, giving a cluster with $B_*<U_i$, contrary to Theorem~\ref{F:atom} and the absence of higher upgrades. Take $\xi<(b-a)/3$ in (F.23). This gives
\[
                0<U_j-r<U_i-B_i(t,r) .
\]
Along shrinking pairs, the reports in (F.23) have $r\to U_j$, and all essential limits have $B_*=U_i$, $C_*=H_0$, $k_*=A$. The convergence to these three values is uniform off null sets by compactness of the closed supports. In particular some cluster has $R=U_j$ and we may take the maximum $T$ in the statement.

It remains to prove the direction of approach in $t$. On (F.23) for pairs sufficiently close, $k=C-B<q_i(s)$ at one fixed regular local $s$, so $C\ge H_0$ by (F.5). Thus $k>A+(U_j-r)$. We have $P\ge A+\lambda$ there for a fixed $\lambda>0$ by $q_j(A+)=A$ and $t>A+\eta$. The menu is strictly discounted with $B<A$. Raising $B$ a little at fixed $P,C$ is strictly profitable unless there is positive area with
\[
                      A<x<k,\qquad x+y>C,\qquad p<t .
\]
Indeed new first awards replace second singletons, ruling out a competing bundle, and the step may be taken smaller than $k-A$. But by the cluster at the maximum $T$, Theorem~\ref{F:atom} gives $p\ge T$ throughout this set for $k$ sufficiently close to $A$. Thus $t>T$ almost everywhere on these positive-area sets. This proves $T<1$, and all their essential limits have $t=T$ by maximality. This gives (F.20).
\end{proof}

One implication of (F.20) is that in this case the pressure on the other physical order in Corollary~\ref{F:other} starts from below $U_i$. With $Q(s)=\es_{B_i(t,r)<s}r$, one has $Q(U_i)\ge U_j$ and
\[
 \text{there are }s_n\uparrow U_i\text{ with }\quad
 Q(s_n)>U_j-(U_i-s_n).
\]
Indeed choose $B_i<s_n<U_i-(U_j-r)$ at a point in (F.20). By countable selection one rational $s_n$ works on positive area for each $e$, and a subsequence suffices. The next estimates put this pressure in terms of prices on the other axis.

\subsection{A restriction on low reports in the other physical order}\label{F:s10}
Retain the notation of Corollary~\ref{F:other}. In the next statement the first physical item of the pure problem is $Y$. In the pressure set, $t$ continues to denote the value for $X$, as in the original order. Put
\[
 Q(s)=\operatorname*{ess\,sup}_{B_i(t,r)<s}r,
 \qquad \widehat Q(s)=\max(L,Q(s)).
\]
Empty suprema are zero. The limit $U_j$ is the one with $X$ first.

\begin{flemma}\label{F:low}
For almost every $s<1/2$, write $k=k_Y(s)$, $H=H_Y(s)$ and $b=b_Y(s)$. Then
\[
 k\ge \max\{L,\min(Q(s),U_j)\}.
\]
If $H\le A+U_j$ then
\[
 k=\widehat Q(s),\qquad H=G(k),\qquad b=G(k)-k .
\]
In particular, if the distant drop (F.2) occurs and $U_i<1/2$, then on $U_i<s<1/2$ either the exact formula holds with $k\ge U_j$, or $k>U_j$ and
\[
 F(A,b,H)<F(A,A,A+U_j)<W(U_j).
\]
\end{flemma}
\begin{proof}
The first price in this pure menu is $A$, the second is $b\le A$, and the menu is discounted. Its only prohibition on the first item is at reports $(t,r)$ with $B_i(t,r)<s$. We show that almost every such report satisfies
\[
                    t>A\qquad\text{or}\qquad t+r>A+U_j .
\]
Indeed if $t\le A$, then the product bound $P_iB_i\ge1/3$ yields $P_i>A$. Corollary~\ref{cor:bandform} and $q_i(t)\le A$ imply the existence of a positive area of reverse witnesses with $x>A$, $S(x,y)<t+r$ and $S(x,y)-D(x,y)<t$. Now (F.5) applied in reverse at regular levels $v\downarrow A$ with $v<x$ gives $S(x,y)\ge A+U_j$, since $q_j(v)>A\ge t$. The levels can be chosen from one countable sequence. This proves the asserted restriction.

If $H\le A+U_j$, any pressure point with $r>k$ would have $t+r>H$. This follows directly from the restriction for $t\le A$, and for $t>A$ follows from $t>b$ and $H=k+b$. Hence the pure buyer would get $Y$, an impossibility. Thus $k\ge Q(s)$. Also $k=H-b\ge L$ by the bundle floor. In the other case $H>A+U_j$ we instead have $k>U_j$, proving the general inequality.

For the exact claim, $Q(s)\le A$ by the reserve, and $G(z)-z=1/2+3(A-z)^2/4\le A$ on $[L,A]$. The discounted menu at $(A,G(\widehat Q)-\widehat Q,G(\widehat Q))$ is therefore legal and feasible for the pure problem, since it never awards $Y$ for $r<\widehat Q$. Its revenue is $W(\widehat Q)$. When $H\le A+U_j$, the actual revenue is $W(k)-(H-G(k))^2$ with $k\ge\widehat Q$. Strict decrease of $W$ on $[L,A]$ gives equality in both parameters.

Under (F.2), $Q(s)\ge U_j$ for every $s>U_i$, by taking $e\downarrow0$ with $U_i+e<s$. If $H>A+U_j$, raising the second price numerically to $A$ at fixed $H$ cannot reduce the revenue polynomial. The function $F(A,A,c)$ is strictly decreasing for $A+L<c\le2A$, by its derivative $1-2(c-A)+3((c-A)^2-A^2)/2$ on this interval. Finally $F(A,A,A+U_j)=W(U_j)-(A+U_j-G(U_j))^2<W(U_j)$ since $U_j>L$.
\end{proof}

\subsection{Comparison across the four pure menus}\label{F:s11}
Index the four choices of bidder and first good by $f$. At a common
pure first value $s$, write the menus in their own orders as
$(A,b_f,H_f)$ with $k_f=H_f-b_f$ and $\ell_f=H_f-A$.
Write $u_f$ for the limiting height above $A$ for the same bidder
with goods interchanged. In these coordinates the pressure set
$E_f$ is the set of $(x,y)$ where the opposing first singleton
price is less than $s$, and $Q_f$ is the essential supremum of $x$
there. All statements below are for almost every $M<s<1/2$.

\begin{ftheorem}[Coincidence or a restricted contact]\label{F:common}
All choices $f$ with $H_f\le A+u_f$ have the same pure menu
and the same $Q_f=k_f>L$. Their second price is no greater than
that in any other choice.

If $k_f<u_f+(A-b_f)/2$ for one choice $f$, then
\[
 b_g=b_f=G(k_f)-k_f=:b,\qquad k_g\ge k_f=Q_f>L
\]
for all four choices $g$. Each $g$ with $H_g\le A+u_g$ has
$k_g=k_f=Q_g$ and hence the identical menu.
For any $g$ with $k_g>k_f$ put $z=A-k_f$, $w=A-k_g$.
Then
\[
 H_g>A+u_g,\qquad
 \max(M,\ell_g)\le
 \mu:=b-\frac{z^2+zw+w^2}{3(z+w)},\qquad
 w\ge \frac{\sqrt3-1}{2}z .
\]
For each $\epsilon>0$ there must be positive area in $E_g$ with
\[
 x<A,\quad y<\mu+\epsilon,\quad H_g-\epsilon<x+y\le H_g .
\]
In particular if $M<1/2$ then on some interval immediately to the
right of $M$ all four menus coincide, with
$Q_g=k_g>L$ in every order.
\end{ftheorem}
\begin{proof}
For $H_f\le A+u_f$ the axis restriction gives $H_f=G(k_f)$ and
$k_f=\max(L,Q_f)$.
The monopoly menu is infeasible for $s>M$ by the definition of
$M$ in Theorem~\ref{thm:common}, so $k_f>L$ and $b_f<A$.
Also $E_f$ is null at $y\le b_f$. Indeed $x\le k_f$ on $E_f$,
while the same axis argument requires $x+y>A+u_f$ when $y\le A$.

The condition $k_f<u_f+(A-b_f)/2$ implies $H_f=k_f+b_f<u_f+(A+b_f)/2\le A+u_f$, so the preceding formulas apply to such an $f$ as well.

For any $g$ mix the relabeled optimizers in equal weights. We use the intersection of their positive-width pure strips. If a strict improvement is available on a positive length of levels, countable choices of the test parameters and repair produce an unconditional improvement.
If $b_g<b_f$, take $(b_g+b_f)/2<a<b_f$.
Alternatively, if $b_f<b_g$ and $k_f<u_f+(A-b_f)/2$,
choose $(A+b_f)/2<a<\min(A,A+u_f-k_f)$.
In either case $E_f$ is absent at $y\le a$ by the same argument.
Denote the cheaper and dearer menus by subscripts $c,d$,
respectively. Modify the paired plane using
the cheaper second singleton with empty in the dearer menu by
adding $\delta(y-a)$ for small $\delta>0$. This varies the test
in \emph{Common menus on the low strip} of Atashbar (2026a).
Its original strict cell has vertical range $b_c<y<b_d$ and
horizontal sections $0<x<\min(k_c,H_d-y)$, so its area is positive
and the mean of $y$ is at most $(b_c+b_d)/2<a$ since the
width is nonincreasing. It misses both upper edges by a fixed
margin because empty in $d$ is strictly beaten there.
Above $a$ only the altered plane can newly win and it uses no
first item. Below $a$ a change can occur only inside the old
strict cell. A competitor requiring both first awards cannot
win there, since retaining its dearer choice and using the cheaper
second singleton strictly beats it, and this alternative was
unchanged. Half a first item is available since $E_f$ is absent.
The second is free. The gain derivative is three times the
integral of $a-y$ on the cell, strictly positive and impossible.
It follows that every $f$ with $H_f\le A+u_f$ has a minimum
second price and hence all such menus coincide by strict
decrease of $G(k)-k$. Under the stronger condition on $k_f$
the second price $b$ is common to all four menus. Since $b\ge G(k_g)-k_g$ and $G(k)-k$ strictly decreases
on $[L,A]$, we have $k_g\ge k_f$. Equality follows when
$H_g\le A+u_g$ from the exact formula in the axis restriction.

Suppose $k_g>k_f$. In the averaged utility add $\delta(y-a)$ to
the plane pairing the bundle in $f$ with empty in $g$, for
$\mu<a<b$ and $0<\delta<1/2$. Its strict cell before the change is
\[
                 x<A,\qquad y<b,\qquad H_f<x+y<H_g .
\]
Indeed the conditions imply $x>k_f$ and $y>\ell_f$.
The mean of $y$ on the cell is $\mu$, by subtracting the
right triangle with legs $w$ from that with legs $z$, both with
right angle at $(A,b)$. The plane misses both upper edges by
a fixed margin since empty in $g$ is strictly beaten there.
Consequently the revenue derivative is three times the area
multiplied by $a-\mu>0$.

Above $a$ the altered plane is the only possible new winner.
Comparing with the pair retaining the bundle in $f$ and giving the
second singleton in $g$ requires $y<b+2\delta<(A+b)/2$ for small
$\delta$. Thus half the first item is available and the second
is uncontested. Below $a$ a change can only occur inside the
old strict cell. A capacity conflict there requires both first
awards, since $E_f$ is absent. At $x<A$ this requires the
bundle in each component, hence $H_g-x-y\le 2\delta$ by
comparison with the perturbed plane. It also requires $(x,y)\in E_g$.
Taking $a$ arbitrarily close to $\mu$ from above and $\delta$
arbitrarily small proves the asserted positive-area condition.
The tests may use countably many rational choices and the usual
repair. Since $x<A$, we obtain $\ell_g\le\mu$. The opposing
first price exceeds $16/25$ at $y<M$ by Lemma~\ref{lem:localtilt}, so $M\le\mu$ as well.
Substituting $\ell_g=b-w$ gives the stated bound on $w$.

Also $\ell_g\le b-(\sqrt3-1)z/2<1/2$ in the strict case, because $b=1/2+3z^2/4$, $z\le\sqrt2/3$, and $\sqrt2/4<(\sqrt3-1)/2$. Thus $u_g<1/2$ is necessary for this discrepancy.

Finally Theorem 94 of Atashbar (2026a) gives $k_g\to L$ essentially as
$s\downarrow M$. Each $u_g>L$ by the local contact lemma.
Thus $k_g\le u_g$ in all four orders on a common interval, proving
the last assertion.
\end{proof}

\begin{fcorollary}[When pressure reaches the rival value]\label{F:pressureeq}
For almost every $M<s<1/2$, let $g,h$ refer to different bidders in the same
physical order. If $Q_g\ge s$ and $Q_h\ge s$, with at least one
strict inequality, then
\[
 Q_g=Q_h=k_g=k_h>s,\qquad H_g=H_h=G(k_g),\quad b_g=b_h .
\]
The menus of any two such pairs coincide, even across physical
orders. Under the stronger hypothesis $k_f<u_f+(A-b_f)/2$
of the preceding theorem, $k_f\ge s$ suffices for all four menus
and all four $Q_g$ to coincide.
\end{fcorollary}
\begin{proof}
Always $Q_g\ge k_g$ for $s>M$. Indeed $k_g\ge L$ and
$F(A,b_g,H_g)\le W(k_g)$, while a feasible candidate earns
$W(\max(L,Q_g))$. Also $k_g>L$ since $k_g=L$ forces
$H_g=A+L$, the infeasible monopoly menu.

Suppose $Q_h>s$. On a positive area of $E_h$ we may require
$x'>s$ and opposing first price $p'<s-\epsilon$ for some
$\epsilon>0$. On $E_g$ with $y\le A$, we have $x\le A$ by
the reserve. The menu at $(x,y)$ with first price $p<s$
has other price greater than $A$ by the product bound, so is
discounted by Corollary~\ref{cor:fullband}. Thus the buyer
$(x',y')$ must take the first good. But at $x>s-\epsilon$,
$y\le A$, the buyer $(x,y)$ must also take it, since the
other price paired with $p'$ exceeds $A$. This proves
\[
 |E_g\cap\{x>s-\epsilon,\ y\le A\}|=0.
\]
If $Q_h=s$, the same argument gives the exclusion at $x>s$
by first fixing $x>s$, $p<s$ and using $x'>p$ on positive
area of $E_h$.

For the pair in the statement, pressure approaching $Q_g$ in
the first coordinate must therefore have $y>A$. It forces
$k_g\ge Q_g$, and the feasible revenue comparison then gives
$H_g=G(k_g)$. The same holds for $h$. In either case, for
each member $g$ of any such pair, $E_g$ is absent on
$x>k_g-\delta$, $y\le A$ for some $\delta>0$.

Compare any two such members by raising the price of the
cheaper second singleton paired with empty in the other menu,
if the second prices differ. This cell has positive area,
misses both upper edges, and requires $x<A$, $y<b_d\le A$
with $d$ the dearer member. At a price increase of size
$\theta$ in the mixture, any newly winning pair requiring
a first item must use a bundle in some component $g$.
Comparison with the second singleton in that component shows
$x\ge k_g-2\theta$. On the original cell the cheaper choice
was a second singleton and the dearer choice was empty,
so all component utility losses are nonnegative and sum
to at most $2\theta$. Hence for small $\theta$ no such
component meets its pressure set. This change is feasible
and has positive gain derivative, impossible. Strict
decrease of $G(k)-k$ now proves coincidence.

Finally under the stronger hypothesis with $k_f\ge s$
we have $Q_g\ge k_g\ge k_f\ge s$ for every $g$. Any pair with
strict excess in either $Q$ therefore has the exact formula
just proved, with the common $b_f$, hence $Q_g=k_g=k_f$.
For a pair without strict excess the same equalities follow
by squeezing, and the common second price fixes the menus.
\end{proof}

\subsection{Excluding one ordering of the limiting heights}\label{F:s12}

A failure of the local identity, which is assumed in Theorem~\ref{F:eliminate}, is excluded later by Corollary~\ref{F:identityproved}. The pressure below the limiting price can be found exactly in the boundary case of Theorem~\ref{F:direction}. The key is to examine a reverse bundle price just \emph{below} the line $x+y=A+U_i$. This also rules out the ordering $U_i\le U_j$ when $U_i\le 1/2$.

\begin{ftheorem}\label{F:eliminate}
Under the hypotheses of part 2 of Theorem~\ref{F:direction}, with $i$ the unique order having a drop, one has
\[
 B_i(t,r)\ge\min(U_i,1/2)\qquad\text{for almost every }t\le A,\ 0<r<1. \tag{F.24}
\]
Let $g$ and $h$ be the orders with $Y$ first in which the menu is offered to bidder $j$ and to bidder $i$, respectively. Thus $u_g=U_j$ and $u_h=U_i$. Write
\[
 Q_g(s)=\es_{B_i(t,r)<s}r,\qquad Q_h(s)=\es_{D(x,y)<s}y .
\]
For almost every $M<s<\min(U_i,1/2)$ the menu in order $g$ is
\[
 k_g=Q_g(s)\le U_j,\qquad H_g=G(k_g),\qquad b_g=G(k_g)-k_g .
 \tag{F.25}
\]
All four second prices are $b_g$ and all four first upgrades are at least $k_g$. In particular
\[
        U_i\le 1/2\quad\Longrightarrow\quad
        Q_g(U_i)=U_j,\qquad L<U_j<U_i,\qquad
        f(1/3)\le U_i . \tag{F.26}
\]
Here $f(1/3)=1/2-(\sqrt{7/6}-1)/3>0.47329$, as proved in Theorem~\ref{F:propagate} below.
\end{ftheorem}
\begin{proof}
On the part of the reverse band with $x>A$ close enough to $A$ and $y<A+U_i-x$, the formula (F.9) in reverse gives
\[
     p=q_j(x),\qquad S\le q_j(x)+\max(u_j(x),U_j) . \tag{F.27}
\]
In fact $H_i$ is constant at $q_j(x)$, so the first rise occurs at $A+U_i-x$ and the term $J$ is zero. The term $E$ takes a supremum of $r$ over $t>q_j(x)>A$ with $B_i(t,r)<y<U_i$. All such reports have $r<U_j$ up to null sets, by (F.1) and the zero-area conclusion after (F.23). The upper bound in (F.27) tends essentially to $A+U_j$.

Now take any regular forward menu at $t\le A$ with $B_i<\min(U_i,1/2)$. By the product bound $P_i>A$. By the pressure argument in the proof of Lemma~\ref{F:low}, $t+r>A+U_j$. Choose $x>A$ sufficiently close to $A$ and
\[
                 B_i<y<A+U_i-x .
\]
On a positive area of such reports $x<P_i$ and $S<t+r$ by (F.27). The forward buyer must get $Y$ since its second singleton is positive and its first singleton negative. The reverse buyer must also get $Y$ since the bundle is positive and $t\le A<p$. This contradicts capacity and proves (F.24).

For $s$ in (F.25), all the pressure defining $Q_g(s)$ therefore has $t>A$ and $r<U_j$. Since $t>A\ge b_g$, any such point with $r>k_g$ would force a prohibited award. Thus $k_g\ge Q_g(s)$ and the feasible candidate earning $W(\max(L,Q_g(s)))$ forces equality, $H_g=G(k_g)$, and $k_g>L$ since $s>M$. Theorem~\ref{F:common} applies with $f=g$ because $k_g\le u_g=U_j$ and $b_g<A$.

Suppose $U_i\le1/2$. By (F.20) and (F.24), $Q_g(U_i)=U_j$. The pure monopoly is infeasible for every regular $s\in(M,U_i)$, so $U_j>L$. Suppose $U_j\ge U_i$. Choose a regular report from (F.20) with $e$ small, writing its second coordinate and price as $r_0,B_0$. Then $B_0<r_0$ and $B_0<U_i$. We may require the point to be in the support of the joint law of reports and prices and its menu to be strictly discounted. Choose a regular level
\[
              \max(M,B_0)<s<\min(r_0,U_i) .
\]
Then $Q_g(s)\ge r_0$ by support. But $Q_h(s)\le B_0$. Indeed at $y>B_0$ the forward menu gives $Y$. If $D<s$ there, then $y\le A$ by the reserve. For $x\le A$, $p>A$ by the product bound and the reverse menu is discounted by Corollary~\ref{cor:fullband}. Hence $r_0>D$ would force a second award of $Y$. For $x>A$, (F.22) precludes $D<s$ since $s\le U_i\le U_j$ and $B_0>U_i-\sigma$ for $e$ small. This proves the bound. The four-menu conclusion and the feasible comparison instead give
\[
                Q_h(s)\ge k_h\ge k_g=Q_g(s)\ge r_0>B_0 ,
\]
a contradiction. The lower bound on $U_i$ comes from Theorem~\ref{F:propagate}.
\end{proof}

\subsection{How far the constant price must extend}\label{F:s13}
Retain the limiting upgrade case $k_*=A$ and write
\[
 \ell_*=H_0-P_*,\qquad
 f(v)=\tfrac12-v\big(\sqrt{1+v/2}-1\big)\quad(0\le v\le1/3).
\]
Here $f$ is strictly decreasing. We use the full conditional problem on the horizontal axis. At parameter $t$ its only restriction beyond truthfulness and participation is no first award on $E_t=\{p<t\}$, with the second item unrestricted. By Corollary 198 of Atashbar (2026a) this problem has a deterministic maximizing menu, even against lotteries, at every $0<t\le1$. Thus the following result does not require a positive width of pure reports at the given $t$.

\begin{ftheorem}[Propagation along the axis]\label{F:propagate}
If $k_*=A$ then
\[
 U_i\ge f(P_*-A)\ge f(1/3)=\tfrac12-\tfrac13(\sqrt{7/6}-1)>17/36 .
\]
For $A<t<T$ put $a=q_i(t)$. Every deterministic maximizing menu for the axis problem obeys the following restrictions.
\begin{enumerate}
\item Separate prices are impossible. A premium requires both $\ell_*>1/2$ and $a+\ell_*\ge5/4$.
\item If $a\le P_*$, the menu is strictly discounted and has first price $a$ and bundle price $C\le H_0$. In fact
\[
               U_i\le f(a-A)\quad\Longrightarrow\quad C=H_0 .
\]
Consequently when $U_i<1/2$ the constant price extends over the entire portion $A<t<T$ with $q_i(t)\le A+f^{-1}(U_i)$. This includes every $A<t<T$ if $U_i=f(1/3)$.
\item If $R\le M$, the menu is strictly discounted even for $a>P_*$, and $C\le\max(H_0,a+L)$. In particular $C\le H_0$ on $a\le H_0-L$.
\end{enumerate}
\end{ftheorem}

\begin{proof}
\emph{An allocation reduction.} For any discounted maximizing menu with prices $P>A>B$ and $k=C-B\ge A$ put $v=P-A$, $z=P-k$, so $0\le z\le v$. Such a menu must pass the third test in Theorem 12 of Atashbar (2026a), since any reduction of both allocations almost everywhere preserves feasibility. This applies also to conditional maximizers on the axis. In that test $\Delta=z$, $\delta=v$ and $W=z\sqrt{1+3v/2-z}$. The necessary condition there is
\[
  2(G(k)-C)\le \int_0^1\Phi(Ws)\,ds,\qquad
  \Phi(w)=\tfrac32(\min(w,z)-v)^2+2(w-z)_+ .
\]
For $z>0$, direct integration gives
\[
 \begin{aligned}
 \int_0^1\Phi(Ws)\,ds
 &=\tfrac32(z-v)^2+\frac{3vz^2/2-z^3+(W-z)^2}{W}\\
 &=\tfrac32(z-v)^2+2(W-z).
 \end{aligned}
\]
The final expression holds at $z=0$ by substitution in the integral. Since $G(k)-k=1/2+3(k-A)^2/4$, this gives $B\ge 1/2+z-W$ and
\[
  C-A\ge\tfrac12+v-z\sqrt{1+3v/2-z}\ge f(v).
\]
The last inequality uses the positive derivative $(1+3v/2-3z/2)/\sqrt{1+3v/2-z}$ of $z\sqrt{1+3v/2-z}$ on $[0,v]$. For the cluster point itself, the menus approaching it might have $k<A$. They are nevertheless strictly discounted and have $P>A>B$ near the limit. The same test passes to the limit by continuity, since $z\to P_*-A>0$ and the branch $\Delta<3\delta/2$ is strict there. Substituting $C_*=A+U_i$ proves the first bound. The last numerical comparison follows from $\sqrt{7/6}<13/12$.

\emph{The upper edge of pressure.} Define
\[
  m(t)=\lim_{\epsilon\downarrow0}
       \es_{E_t\cap\{x>a-\epsilon\}}y .
\]
The limiting cluster sells the bundle strictly whenever $x>A$, $x+y>H_0$ and $y>\ell_*$. Thus $p\ge T$ almost everywhere there by the same positive-area argument as for the atom. Since $a>A$ we obtain
\[
                m(t)\le\max(H_0-a,\ell_*)<7/12 . \tag{F.28}
\]
In particular $m(t)\le H_0-a$ if $a\le P_*$.

The price and contact tests in Lemmas~\ref{lem:prices} to~\ref{lem:prem} apply to the axis problem. Their pure-menu proofs use just the prohibition $E_t$ and the free second item. For clarity, the premium proof also uses the singleton floors. A premium has both singleton prices strictly below one, so both upper edges have strictly positive utility almost everywhere. Adding a common fee $h$ to nonempty options gives derivative $1-3PB$ from (F.4) and preserves the prohibition. Hence $PB\ge1/3$, providing these floors. For a premium the proof of Lemma~\ref{lem:prem} gives $m(t)>1/2$ and $a+m(t)\ge5/4$. Together with $H_0<5/4$ and (F.28) this proves the asserted necessary conditions on a premium.

For a discount, Lemma~\ref{lem:prices} gives $P=a$, $B\le A$. If separate, the free second good must have price $1/2$ by comparison with separate prices at $a,1/2$. Take $\max(m(t),1/2)<c<7/12$. In the two utility branches $(y-1/2)_+$ and $x-a+(y-1/2)_+$ subtract respectively
\[
 \theta\min((y-1/2)_+,A-1/2),\qquad
 \theta\min((y-1/2)_+,c-1/2)
\]
for small $\theta>0$, then take their maximum. The branch slopes remain ordered within each branch and lie in $[0,1]$. The first threshold only falls above $c$, by at most $\theta(A-c)$, which is safe by the definition of $m(t)$. The derivative from (F.4) is at least
\[
                   \tfrac32 a(A-c)^2-(c-1/2)^2>0.
\]
Indeed the common change contributes $-(c-1/2)^2$ and the additional loss of utility on $x<a$, $y>c$ contributes $a[3\int_c^1\min(y-c,A-c)\,dy-(A-c)]$. This calculation allows $a=1$ because the right edge keeps the larger branch. This contradiction rules out separation. With a strict discount Lemma~\ref{lem:contact} gives $C-a\le m(t)$ by contact.

For $a\le P_*$ these comparisons force strict discount and $C\le H_0$. If $C<H_0$ then $k\ge A$. Indeed if $k<A$, choose a regular local $s<t$ with $q_i(s)>A$. The pure contact in the closure of $E_s\subset E_t$ would force $C\ge H_i(s)\ge H_0$ as in (F.5). Consequently $B=C-k<U_i<A$ and the allocation reduction gives $U_i>C-A\ge f(a-A)$. This proves the propagation claim, using $A+f^{-1}(U_i)\le P_*$ when $U_i<1/2$.

Finally if $R\le M$ and $x>A$, $y>L$, then $D>M$ almost everywhere by Theorem 93 of Atashbar (2026a) applied on countably many regions with positive margins. For $x+y>H_0$ the limiting cluster gives $X$ since the bundle beats both empty and $Y$. If $p<T$, the reverse buyer would necessarily get $X$ too, since $D>R$. Thus $m(t)\le\max(H_0-a,L)$. This excludes a premium by the two pressure bounds and gives the final estimate by strict discount contact.
\end{proof}

\subsection{A further consequence below one half}\label{F:s14}
A failure of the local identity, which is assumed in Corollary~\ref{F:rate}, is excluded later by Corollary~\ref{F:identityproved}. The next conditional result gives a quantitative estimate. Theorem~\ref{F:bothX} below rules out the premise of (F.26) under part 2 of Theorem~\ref{F:direction}.

\begin{fcorollary}\label{F:rate}
In the setting of (F.26), $Q_g(s)<U_j$ for every $0<s<U_i$, and
\[
 0\le\liminf_{s\uparrow U_i}\frac{U_j-Q_g(s)}{U_i-s}\le1 .
\]
If in addition $U_j\ge5/18$, there is an interval immediately below $U_i$ on which both bidder orders with $Y$ first have identical pure menus and $Q_h(s)=Q_g(s)$ almost everywhere. In particular both pure bundle prices converge essentially to $G(U_j)$ as $s\uparrow U_i$.
\end{fcorollary}
\begin{proof}
By (F.24) and (F.1) the reports with $B_i<s$ have $t>A+\eta$ up to null sets. Equality $Q_g(s)=U_j$ would yield a cluster with $B_*\le s<U_i$, contrary to Theorem~\ref{F:atom}. The bound on the lower limit now follows from the sequence after (F.20) and monotonicity.

Put $\alpha=(\sqrt3-1)/2$. By (F.25) and left continuity, $z=A-k_g(s)$ converges essentially to $A-U_j$, which under the extra hypothesis belongs to $[1/6,7/18]$. If $k_h>k_g$ then the strict case of Theorem~\ref{F:common} gives
\[
 U_i<\ell_h\le\tfrac12+\tfrac34 z^2-\alpha z .
\]
The last quadratic is convex and both endpoint values on $[1/6,7/18]$ are strictly below $17/36$, as is seen using $\alpha> 73/200$. This contradicts $U_i>17/36$ for $s$ close enough to $U_i$. Thus $k_h=k_g$ and $b_h=b_g$. In particular $H_h=G(k_g)\le A+k_g\le A+U_j<A+U_i$, so Lemma~\ref{F:low} gives $Q_h=k_h$ as well.
\end{proof}

\subsection{Two restrictions when the first upgrade is high}\label{F:s15}

In this section $k=C-B$, $\ell=C-P$ refer to the forward menu in the original order. Keep $T,R,P_*,B_*,C_*$ and $k_*$ from the limiting upgrade argument. Write
\[
 w=\frac{2+\sqrt{22}}6,\qquad
 m_\dagger=\tfrac12-(\tfrac32-w^2)(w-1)>\frac{47}{100}.
\]
The pressure sets below have positive area in the reverse menu indices $(x,y)$. All statements about a given menu are for regular sections.

\begin{ftheorem}[A discounted price bound and two contacts]\label{F:higher}
For any cluster as above with $k_*\ge A$ approached through discounted menus, put $d_*=P_*-k_*$. Then
\[
 U_i\ge B_*\ge \tfrac12-d_*\big(\sqrt{k_*+P_*/2}-1\big)
 \ge \tfrac12-(1-k_*)\big(\sqrt{k_*+1/2}-1\big)\ge m_\dagger .
\]
Equality with $m_\dagger$ forces $P_*=1$ and $k_*=w^2-1/2$.
At $k_*=A$ the lower bound is $1/2-(\sqrt{7/6}-1)/3>17/36$.

At any actual discounted slice with $k>A$, $B<A$ and $d=P-k>0$, the following two tests hold.
\begin{enumerate}
\item For each $h>0$ the set $p<t$, $k-h<x<k$, $x+y>C$ has positive area.
\item The essential closure of the set where the rival makes a purchase meets at least one of
\[
 \{x\le k,\ y=B\},\qquad
 \{k\le x\le P,\ x+y=C\},\qquad
 \{x\ge P,\ y=\ell\}.
\]
In the first and third alternatives the approaching purchases can be required to contain $Y$. A limit at an endpoint of the middle segment may use that middle alternative.
\end{enumerate}
\end{ftheorem}
\begin{proof}
Apply Theorem 12 of Atashbar (2026a), the conditional classification against allocations reduced coordinatewise. Its integrated third test, as computed in that paper in the subsection on the location of the lowest price, gives
\[
 B\ge \tfrac12+d-d\sqrt{3P/2-d}
 \qquad (P>A>B,\ 0\le d<3(P-A)/2).
\]
Any violation would permit a profitable change with neither marginal increased. The test applies eventually in the cluster since $P_*>A$ and $d_*\le P_*-A$, and passes to the limit. At fixed $k\ge A$ the subtracted product $(P-k)(\sqrt{k+P/2}-1)$ is increasing for $k\le P\le1$. At $P=1$, put $v=\sqrt{k+1/2}$. The product is $(3/2-v^2)(v-1)$, whose derivative $3/2+2v-3v^2$ changes sign from positive to negative at $w$ in this interval. The stated rational comparisons follow by squaring, or by $11150/10000<w<11151/10000$ for the first one.

For the first contact raise $B$ a small amount with $P,C$ fixed. Its gain rate is $k(2-3B)>0$. Each new first award replaces a second singleton with the bundle, so a reverse bundle was impossible. A reverse first singleton requires $p<t$ on the indicated set. If absent for some $h$, a smaller increase is feasible.

For the other contact reduce $B,C$ together. The gain rate from the revenue polynomial is
\[
 2B-1+(3k-2)d+\tfrac32d^2\ge \tfrac32(k-A)d+d^2>0 ,
\]
by $2(\sqrt{1+z}-1)\le z$ with $z=3(k-A)/2+d/2$. This variation is legal for small steps since $B>0$ and $\ell>0$. Indeed $k>A$, $d\le1-k<1/3$ and $B\ge1/3$. At $x<k$ it adds only $Y$ when $y$ crosses $B$. For $k<x<P$ it adds the bundle where $x+y$ crosses $C$. Above $P$ it adds only $Y$ when $y$ crosses $\ell$. Thus there must be conflicting purchases on a positive area for each small step. Compactness and a subsequence give the claim.
\end{proof}

\begin{ftheorem}[Pressure at a premium corner]\label{F:premcorner}
On any strict premium menu with $t>A$ and $B<A$, let $s=C-P-B>0$, $k=P+s$ and $\ell=B+s$. At least one of the following holds.
\begin{enumerate}
\item For every $e>0$,
\[
  |\{x>k-e,\quad \ell-e<y<\ell,\quad D(x,y)<r\}|>0 .
\]
In this case $\ell\le A$, $\widetilde Q(r)\ge\ell$ where $\widetilde Q(r)=\es_{D<r}y$ is the prohibition threshold with $Y$ listed first, and $r\ge M+\xi$ for some common $\xi>0$.
\item For every $e>0$,
\[
  |\{k-e<x<k,\quad |y-\ell|<e,\quad p(x,y)<t\}|>0 .
\]
Moreover for a positive area of such $(x,y)$, the reverse price satisfies $p(x,y')\ge t$ for almost every $y'$ in a common nonempty open interval below $y$. Thus the reverse first price falls as the second value increases on a positive measure of ordered triples $(x,y',y)$. In particular $k>A+\rho$ for any full-band width $\rho$ of Corollary~\ref{cor:bandform}.
\end{enumerate}
\end{ftheorem}
\begin{proof}
We have $r\le A$ by the reserve. In the first alternative $\ell\le A$ by the same reserve. Since $k>P>A$ and $\ell>B\ge1/3$, sufficiently small $e$ gives $x>A$ and $y>1/3$ on the indicated set. These reports stay at a fixed positive distance inside $y>L,\ x+y>A+L$. Theorem 93 of Atashbar (2026a) gives $D\ge M+\xi$ there, with $\xi$ independent of the slice. The supremum bound is immediate.

Suppose instead that the first set is null for some $e_0>0$. Adapt the corner test of Atashbar (2026a) for a premium on the low strip. Write the original utility as
\[
 \max\{(y-B)_+,\ x-P+(y-\ell)_+\}.
\]
To the second branch add $\delta(e-|y-\ell|)_+$ with $0<\delta<1/2$ and $e<\min(s,k-A,e_0)/4$. Its successive second slopes lie in $[0,1]$ in increasing order. The old first threshold is $T(y)=P+\min(s,(y-B)_+)$. New first awards have $k-2e<x<k$, $|y-\ell|<e$ and replace old second singletons. A reverse bundle is excluded by the old sale, and a conflicting first singleton requires $p<t$. An increase in the second marginal is possible only for an old first singleton at $x>k-e$ and $\ell-e<y<\ell$. Again a reverse bundle was impossible, and the first set being null excludes $D<r$. If the second displayed pressure set is absent at any radius, take $e$ smaller still. This gives feasibility. By (F.4) the gain rate at $\delta=0$ is at least
\[
 \int_0^1 (3T(y)-2)(e-|y-\ell|)_+\,dy>0 .
\]
The right edge gains the tent, the top cannot lose, and the interior term uses the old first-sale width $1-T(y)$. This also works for $k=1$ or $\ell=1$. Hence the second pressure set is positive at every radius.

Finally choose $0<a<\min(e_0,s)/4$. At $k-a/4<x<k$ and $\ell-2a<y'<\ell-a$, the initial buyer gets $X$ since $T(y')<k-a$. The reverse second price there is at least $r$ because the first set is null. Thus $p(x,y')\ge t$, as a strictly profitable reverse first option could only be superseded by a bundle. Combine this with the second pressure set at radius smaller than $a/4$ and use Fubini. If $k\le A+\rho$, take the pressure radius small enough that $x>A$. The resulting fall contradicts monotonicity of $\max(A,p)$ in the full band, as $t>A$.
\end{proof}

\subsection{A global comparison with two different bidder menus}\label{F:s16}
At each rival report $z$, let $T_s=(P_s,B_s,C_s)$, $s=1,2$, be the two original canonical price triples, with $k_s=C_s-B_s$ and $\ell_s=C_s-P_s$. Use subscripts $-$ and $+$ for coordinatewise minima and maxima over $s$. Define
\[
 L_0=(P_-,B_-,C_-),\qquad K=(P_+,B_+,C_+),\qquad H=(h,b,c),\]\[
 h=\max(P_+,k_+),\quad b=\max(B_+,\ell_+),
 \quad c=\max(h+\ell_+,b+k_+).
\]
All three triples are canonical by the original canonical inequalities and $c\le h+b$. Let $F_T$ denote the conditional revenue of triple $T$ and $J$ a measurable highest-revenue choice among $L_0,T_1,T_2$, breaking ties in a fixed order.
\begin{ftheorem}\label{F:twomenus}
Without a discount or symmetry hypothesis,
\[
 \int (F_{L_0}-\max(F_{T_1},F_{T_2}))_+
 \ \le\ \int(\min(F_{T_1},F_{T_2})-F_H).
\]
The right integrand is nonnegative almost everywhere. Equality requires a positive area on which simultaneously
\[
 c-C_J>(h-P_J)+(b-B_J),\qquad (c-b)(c-h)>1/3 .
\]
\end{ftheorem}
\begin{proof}
Off ties the first good sells above the first-coordinate threshold
$T(y)=\min(P,C-y)+(y-B)_+$. For $L_0$ this is at least the minimum of the two original thresholds, since the minimum of $\min(P_s,C_s-y)$ is taken before adding the largest nonnegative correction. Thus $L_0$ only allocates goods in the union of the old allocations.

The discounted menu $H$ has threshold $\max(c-b,\min(h,c-y))$. This dominates each original discounted threshold by $c-b\ge k_+$, $c\ge C_+$ and $h\ge P_+$. It also dominates every original premium threshold since the latter never exceeds $k_s$. It dominates the threshold of $L_0$ by the same proof, since $C_- - B_-\le k_+$ by testing the menu with $B_s=B_-$. Exchanging the goods gives the second comparison, using $C_--P_-\le\ell_+$. Thus the awards of $H$ are contained in each of the other three, including at premium menus off null ties.

Consequently $H$ is feasible against either original opposing field and conditional optimality gives the pointwise bound. Assign $J$ to bidder one and $H$ to bidder two. If a good were sold twice, the sale by $J$ would occur in at least one original labeling, and the sale by $H$ in both, violating original capacity. Restore all reports as usual. Hence $\int(F_J+F_H)\le\int(F_{T_1}+F_{T_2})$, precisely the stated inequality.

At equality the comparison and its bidder exchange are unrestricted optimizers, comparable on every regular rival slice. They cannot coincide by Theorem 67 of Atashbar (2026a). Apply its corollary entitled \emph{Upgrade prices of comparable optimizers}, with $J$ the larger-award menu and $H$ the smaller, to obtain the strict tests.
\end{proof}
For an explicit calculation put $d_T=(C_T-P_T-B_T)_+$. The discounted revenue polynomial continued to premiums must be corrected by $d_T^3/2$, by integrating the two singleton regions and the bundle rectangle. Expansion yields
\begin{align*}
 F_{L_0}+F_K-F_{T_1}-F_{T_2}
 &=\sum_{Z=P,B}[(Z_1-Z_2)(C_2-C_1)]_+
              [2-\tfrac32(Z_1+Z_2)]\\
 &\quad+\tfrac12(d_{L_0}^3+d_K^3-d_{T_1}^3-d_{T_2}^3).
\end{align*}
The integral of this expression plus $(\max(F_{T_1},F_{T_2})-F_{L_0})_+$ is at most $\int(F_K-F_H)$.  The coordinatewise maximum $K$ alone need not have the required allocation containment.

\subsection{Pointwise comparison and the location of disagreements}\label{F:s17}
Retain the notation $J,H,T_s$ of the preceding comparison. Put
$F_s=F_{T_s}$ and write $a_{T,m}(v)$ for the award of item $m$ by
a triple $T$ off ties, suppressing the dependence of the triple on the
rival report $z$.

\begin{ftheorem}[A comparison at each rival report]
For almost every $z$,
\[
  0\le F_J-\max(F_1,F_2)
     \le \min(F_1,F_2)-F_H .
\]
On the equality set in the second inequality, if
$a_{J,m}+a_{H,m}=a_{T_1,m}+a_{T_2,m}$ for almost every own report
for either one of the items, this equality holds for both items.
\end{ftheorem}
\begin{proof}
Mix the original optimum with its bidder exchange in equal weights.
For bidder one, on any measurable set of rival reports replace the
conditional mixture by the equal mixture of $J$ and $H$. For each
item the sum of the new awards is at most the sum of the old awards.
Indeed $J$ uses only their union and $H$ only their intersection.
Thus capacity holds off null sets, and we may repair. A positive
revenue gain on any such set contradicts optimality, giving the
pointwise result. On the equality set restrict the replacement
further to the slices where the indicated award equality holds for
one fixed item. This slice condition is measurable by integration.
The two mixed mechanisms are now optimizers having identical awards
of that item to both bidders almost everywhere. Apply
\emph{One good determines the other} in Atashbar (2026a), then repeat
with the items exchanged.
\end{proof}

There is also a restriction coupling different rival reports. For
$s=1,2$ and item $m$, let $E_s^m$ consist of pairs $(z,v)$ such that
the menu $T_s(z)$ strictly requires item $m$ at $v$, and $T_s(v)$
strictly requires the same item at $z$. Here an item is strictly
required if the best option containing the item beats every option
omitting it, allowing ties within the winning group. For a Borel set
$D$ of rival reports put
\[
 N_s(D)=\{v:\ |\{z\in D:(z,v)\in E_s^X\cup E_s^Y\}|>0\},
\]
where $|\cdot|$ denotes area.

\begin{ftheorem}[Bounds from pairs of conflicting reports]
There are measurable functions $I_s$ such that almost everywhere
\[
 I_1-I_2=F_1-F_2,\qquad
 (F_J-F_{3-s})_+\le I_s\le F_s-F_H .
\]
For every Borel $D$ and either $s$,
\[
 \int_D (F_J-F_{3-s})_+
 \le \int_D I_s \le \int_{N_s(D)} I_s
 \le \int_{N_s(D)}(F_s-F_H).
\]
In particular, a positive revenue advantage requires a positive area
of conflicting reports, and that area must have enough aggregate
revenue above $F_H$ to meet the indicated lower bound.
\end{ftheorem}
\begin{proof}
Use the finite minimizing item measures $\pi_m$ of
\emph{Prices that cover the full revenue} in Atashbar (2026a). The same
measures certify both the original optimum and its bidder exchange.
At $\pi_m$-almost every profile the item is exhausted in each,
and each bidder's award of it is fixed across all supporting slopes,
by \emph{Item prices and own allocations} in Atashbar (2026a). Use
pointwise feasible Borel versions throughout. For either bidder,
the total actual charge, projected onto its rival report, is its
conditional revenue times area measure by conditional equality.
This fact holds even when the price measures have singular parts.

Write the profiles as $(z,v)$ with $v$ the own report of bidder one.
For item $m$, restrict $\pi_m$ to profiles where the award of that
item to bidder one differs in the two optima. Both projections of
this restriction are absolutely continuous with respect to area.
Indeed each projection weighted by the absolute award difference
is dominated by the sum of that bidder's two projected charges,
using exhaustion for the other bidder. The weight is strictly
positive on the restriction. Thus on it both reports are regular
for the two deterministic conditional menus, and the fixed awards
are zero or one, even on priced ties involving the other item.

On these profiles, if the award to bidder one is one in the original
and zero in the exchange, then $T_1(z)$ requires $m$ at $v$ and
$T_1(v)$ requires $m$ at $z$ by exhaustion in the exchange.
The opposite switch gives $E_2^m$. Write $\omega_s$ for the sum over
items of the restrictions with the indicated direction $s$.
These measures need not yet be symmetric.

For the projection to $z$, write $I_s^{(1)}$ for the density of the
projection of $\omega_s$. The remaining common charge to bidder one
has density $F_1-I_1^{(1)}=F_2-I_2^{(1)}$. It covers the revenue
of $H$, and the union charge, with density $F_{3-s}+I_s^{(1)}$,
covers that of $J$. To see this on singular prices, fix a regular
rival slice in the conditional price inequality of Atashbar (2026a).
At a priced own report take a sequence of nearby interior reports
avoiding all ordinary menu ties, and pass to constant chosen options
along a subsequence. The limiting options are active. In each
positively weighted coordinate the two original awards are fixed
across active options. Hence the limiting option of $H$ uses only
their intersection, and that of $J$ only their union. The minimum
charges in the conditional inequalities are no larger than these
charges. Integrating proves both bounds. Exceptional rival slices
have zero area and contribute no actual charge to this bidder.
For the projection to $v$ the same proof for bidder two, reading
the exchange first, gives the identical bounds for $I_s^{(2)}$.

Replace $\omega_s$ by its average with its transpose. Its two
projections now have common density
$I_s=(I_s^{(1)}+I_s^{(2)})/2$, preserving all inequalities.
Finally $E_s^m$ is a countable union of measurable rectangles.
Indeed lift each report $z$ to $(z,T_s(z))$ and pull back a
countable union of basic open rectangles describing the strict
tests on the product of the lifted spaces. On each such rectangle
$U\times V$, either $|U\cap D|=0$, giving zero measure above
$U\cap D$ by absolute continuity of the projection, or
$V\subseteq N_s(D)$. Consequently all mass with first report in
$D$ has second report in $N_s(D)$ up to a null set. Integrate the
bounds on the common projection.
\end{proof}

\subsection{An obstruction to eliminating asymmetry by relabeling}\label{F:s18}
The strict comparisons above give a way of localizing any unresolved asymmetry. Put $E=\bigcup_{s,m}E_s^m$ on the square of report types. Work modulo null sets. Call $D$ isolated if $E$ is null on $D\times D^c$.

\begin{ftheorem}\label{F:graph}
The set where $T_1\ne T_2$ is, up to a null set, a countable union of disjoint positive-area isolated sets, each with no further positive-area split into isolated sets. On every such set both goods' allocation rules must differ between labels on positive volume. The singleton price pairs must differ on positive area there and so must the upgrade pairs.

At least one set in this decomposition admits an odd cycle of conflicts in the following sense. For some odd $l\ge 3$, a positive measure of $l$-tuples $(v_1,\ldots,v_l)$ in that set satisfy $(v_a,v_{a+1})\in E$ for all $a$ with $v_{l+1}=v_1$. If the local identity fails, one can find sets $R$ of positive area, with first rival values arbitrarily close to $A$ from above, such that $R\times R\subset E_s^X$ up to a null set for one label $s$.
\end{ftheorem}
\begin{proof}
First, at almost every $z$ with $T_1(z)\ne T_2(z)$ and $F_s(z)\ge F_{3-s}(z)$ the section of $E_s^X\cup E_s^Y$ has positive area. Otherwise $T_s(z)$ is feasible against the field with its own label, giving an alternative to $T_{3-s}(z)$, which violates optimality or conditional uniqueness. This test uses only ordinary area, since menu ties are null in the product by Fubini. Conversely no positive-area section occurs at almost any report with equal menus, by original capacity.

Write $E$ as a countable union of rectangles and their transposes as above, discarding rectangles with a null side. Use the two sides of each rectangle as vertices of a countable graph, with an edge joining the paired sides. Also join any sides with positive-area intersection. Each connected component gives the union of its sides. These unions are isolated, pairwise disjoint up to null sets, and cover the disagreement set up to null sets. In an isolated split each positive-area rectangle forces both sides to belong essentially to the same part. Positive intersections propagate this requirement throughout a component. This proves the decomposition.

Exchange the two labels at rival reports in any one component, keeping both fields unchanged elsewhere. Across its boundary a new conflict would require an edge of $E$. Within the component both menus are exchanged, preserving feasibility. The sum of the conditional revenues is unchanged pointwise in the rival argument. Thus, after repair, this is a different deterministic optimizer. Apply \emph{One good determines the other}, \emph{Singleton prices identify a deterministic unrestricted optimizer}, and \emph{Upgrade prices identify a deterministic unrestricted optimizer} in Atashbar (2026a) to the original and the modified optimum. All changes are confined to the component, giving the three claims.

For the cycle assertion, require different colors for paired rectangle sides and the same color for positive-area intersections. If this can be done throughout, the countably many sides give a measurable coloring of reports off null sets. On the complement take an arbitrary color. Give both bidders the menu of the selected color at each rival report. Also form the auction using the opposite color at every report. Conflicts are impossible almost everywhere, since different colors give original or exchanged capacity and equal colors can only conflict on $E$. The two revenues sum to twice the optimum. Both auctions would therefore be deterministic and bidder symmetric up to null sets, violating Theorem 67 of Atashbar (2026a). One can symmetrize the repaired versions without affecting their almost everywhere deterministic allocations.

Consequently some finite closed walk has odd parity in paired-side edges. Indeed if every walk returning to its starting point had even parity, coloring by parity of paths from a fixed vertex in each component would work. A positive intersection between two sides can be traversed by two conflict steps through the partner of the first side, ending in the intersection. More explicitly, a move from a general point in side $U$ to a point of $U\cap V$ uses the partner of $U$ as intermediate side. To continue to a general point in $V$, use its partner and then $V$. Thus each intersection edge can be replaced by four rectangle steps with all intermediate choices in positive-area sets. A paired-side edge requires just one step. Closing the walk gives the claimed product of positive measure. If the walk has length one, a positive-area square suffices for three steps.

Finally take a continuity point $v$ near $A$ with $q_s(v)<v$ for some order $s$, available by inversion when local identity fails. There is a short interval $I$ about $v$ with $\sup_I q_s<\inf I$. Choose $0<d<\ei_{t\in I}R_s(t)$ using the positive limiting height. On $I\times(0,d)$ the first price is $q_s(t)$ by (F.6) and the menu is discounted. Every pair from this rectangle, up to null sets, therefore gives a conflict in $E_s^X$.
\end{proof}

\subsection{An exchange in the mixture of the two bidder orders}\label{F:s19}
We now exclude the ordering left in (F.26). The useful change is to offer a lower price for receiving the first good in \emph{both} components of the mixture. This confines the new demand to the shorter of the two intervals of first singleton purchases. A price cut in just the more expensive component would create demand up to its own longer cutoff.

\begin{ftheorem}\label{F:bothX}
Suppose $q_i(x)>x$ arbitrarily close to $A$ from above, and $U_i>U_j$. There exists a cluster in $\mathcal D_i$ with
\[
                   B_*\le U_j<U_i,\qquad k_*>A . \tag{F.29}
\]
This holds even when $H_i$ varies near $A$ and higher upgrades are allowed in either order.
\end{ftheorem}
\begin{proof}
Suppose there is no such cluster. By Theorem~\ref{F:atom}, $B_*<U_i$ already implies $k_*>A$. Compactness, (F.1) and the definition of $\mathcal D_i$ give some $\sigma>0$ with
\[
       B_i(t,r)\ge U_j+4\sigma\qquad(t>A,\ r>U_j-4\sigma).
       \tag{F.30}
\]
Indeed a failure for every $\sigma$ would give positive-area sets with $B_i<U_j+4\sigma$ and $r>U_j-4\sigma$ outside the local band, hence a cluster as in (F.29). Take $5\sigma<\min(U_i-U_j,U_j,A-U_i)$.

For $v>A$ sufficiently close to $A$ and $z<U_j+2\sigma$, (F.6) and (F.9) give
\[
            P_j(v,z)=q_j(v),\qquad C_j(v,z)=H_j(v). \tag{F.31}
\]
In fact the first rise for $j$ converges to $U_i$. In (F.9) the term $E$ is at most $U_j-4\sigma$ by (F.30), while $J=0$ since $H_i(q_j(v)-)>v+z$. We also have $C_i(v,z)\ge H_i(v)$ and $P_i(v,z)\ge q_i(v)$ by (F.1). Shrink the interval so that $|u_j(v)-U_j|<\sigma/2$ and all the one-sided limits used below are in their corresponding bands. Both menus are discounted here.

\paragraph{Two sets of reports.}
Take a pair as in (F.11), exchanging bidder names in that construction. Thus $a=q_j(b)<b$, $q_i(a+)=b$, $q_j(t)>a$ for $t>b$. Fix
\[
                  0<w<U:=H_j(b-)-a .
\]
For small $h>0$ let $t_0=b-h$. We describe the two cases with one notation.
\begin{itemize}
\item If $q_j(t)<a$ for $t<b$, let $I=(q_j(t_0),a)$, $T_h=(t_0,b)$, $a_h=a$. Here $q_i(a-)=b$ as in Case 1, and $q_i(x)\le b$ on $I$.
\item If $q_j(t)=a$ immediately to the left of $b$, choose $0<d<h^2$ with $q_i(a+d)\le b+h^2$ and $q_j(b+h^2)>a+d$. Use $I=(a,a+d)$, $T_h=(t_0,b+h^2)$ and $a_h=a+d$.
\end{itemize}
Throughout $I$ we have $q_i(x)\to b$ uniformly as $h\downarrow0$. For almost every $x\in I$, $q_i(x)>t_0$ by inversion or monotonicity. For $0<y<w$ the menu of $i$ against $(x,y)$ has $P_i(x,y)=q_i(x)$ by (F.6), since $\liminf_{x\to a,\,x\in I} H_j(q_i(x)+)\ge H_j(b-)$ in the essential sense. Its second upgrade is at least $U_i-\sigma$ by (F.1) for pairs sufficiently close to $A$. The corresponding first price of $j$ is $q_j(x)\le a<t_0$, since $x<b$. Its second upgrade is $u_j(x)$ by (F.31). Write
\[
               V=\lim_{x\to a,\,x\in I} u_j(x)>0,
 \qquad       v_h=\es_{x\in I}u_j(x)+2h .
\]
The limit is one-sided and essential. It exists by monotonicity of $H_j,q_j$ separately. The intervals $I,T_h$ are disjoint and $v_h\to V$.

\paragraph{The two price changes.}
Randomly exchange the bidders with equal probabilities in the original optimum. Use sums of utilities and allocations for the calculation, so that the capacity of each good is two. Make the following changes to the conditional menu of either bidder.
\begin{enumerate}
\item Against $(x,y)\in I\times(0,w)$, add the plane
\[
                         2t-t_0-q_j(x)
\]
to the summed utility by taking the maximum. This raises the plane pairing two first singletons by $q_i(x)-t_0$. It can only remove second awards. To add a first unit, it must beat the first singleton of $j$ paired with empty, and also the latter bidder's bundle paired with the first singleton of $i$. Consequently
\[
          t_0<t<q_i(x),\qquad
          r<u_j(x)+q_i(x)-t_0<v_h. \tag{F.32}
\]
The upper bound on $t$ holds because above $q_i(x)$ both old discounted components already gave the first good. At most one first unit is added, since $t>q_j(x)$.
\item Against $(t,r)\in T_h\times(0,v_h)$, in component $j$ alone increase $P_j$ to $\max(P_j,a_h)$ at fixed second and bundle prices. The result remains discounted and the first price stays below the bundle price. Each new second award replaces a first singleton at $x>P_j>A$ and $y>C_j(t,r)-a_h>U_j-4\sigma$. The original first award excluded a reverse bundle in component $i$ and (F.30) excludes its second singleton, since $r<v_h<U_j+2\sigma$.
\end{enumerate}
The second change alone is feasible on both sides. In each original assignment only the bidder in role $j$ is changed, and its opponent in role $i$ is unchanged. After summing, the first change never increases second demand.

On (F.32) the opposing first singleton in role $j$ has final price at least $a_h>x$. In role $i$ it has price at least $q_i(t)\ge q_i(x)>t>x$. Neither bundle can win, because $x+y<a_h+w$ is strictly below both $H_j(t)$ and $H_i(t)$ for sufficiently small $h$, by $w<U$ and the gap in limiting heights. Thus the added first unit is feasible. This verifies the comparison for both bidders, including profiles on which both conditional menus change.

\paragraph{Exact costs without differentiating an inverse.}
Set $D_h=\int_I(q_i(x)-t_0)\,dx>0$. At each $(x,y)$ in the first change, the utility increment is nonnegative, nondecreasing in $t$, and zero for $t\le t_0$. On $t=1$ and $r<u_j(x)$ it equals $q_i(x)-t_0$ since both second upgrades are at least $u_j(x)$. Formula (F.4) bounds the gain from below, per bidder in sum units, by
\[
                  (3t_0-2) w\big(V-o(1)\big)D_h.
\]
For the second change, each crossed price $x$ belongs to $I$ and satisfies $q_j(t)<x$, so $t<q_i(x)$ almost everywhere. Its cost rate is $(3x-2)(H_j(t)-x)$ by (F.31). For $t<b$ this is at most $(3a-2+o(1))(U+o(1))$. In the second case the part above $b$ costs $O(dh^2)=o(D_h)$ since $D_h\ge dh$. Integrate first in the crossed price, then in $t$ and $r$. Dividing the optimality inequality by $D_h$ and letting $h$ decrease to zero gives
\[
                    (3b-2)w V\le(3a-2)U V .
\]
Taking $w\uparrow U$ contradicts $b>a$. All summed slopes are divided by two for implementation. The usual repair applies.
\end{proof}

A failure of the local identity, which is assumed in the next corollary, is excluded later by Corollary~\ref{F:identityproved}. 

\begin{fcorollary}\label{F:leftover}
If the local identity fails and no cluster has $k_*>A$, then the unique order $i$ having a drop satisfies
\[
                     1/2<U_i\le U_j<7/12. \tag{F.33}
\]
\end{fcorollary}
\begin{proof}
By Theorem~\ref{F:direction}, $q_i$ has upward discrepancies arbitrarily close to $A$. Theorem~\ref{F:bothX} rules out $U_i>U_j$. Theorem~\ref{F:eliminate} now rules out $U_i\le1/2$, and Corollary~\ref{F:other} supplies the upper bound.
\end{proof}

\subsection{How large the one-sided drop must be}\label{F:s20}
Corollary~\ref{F:onlyhigh} below excludes the hypothesis of part 2 of Theorem~\ref{F:direction}, and Corollary~\ref{F:identityproved} excludes every failure of the local identity. The results stated under that hypothesis are intermediate steps. Under (F.33) we can quantify the obstruction by allowing an expensive but feasible change precisely where the price constraint interferes. Put
\[
 D_*(s)=\ei_{\{v>A,\ z>s\}} B_i(v,z),
 \qquad D_*(s-)=\lim_{c\uparrow s}D_*(c) .
\]
This is nondecreasing in $s$. For $s=U_j$ we have $D_*(U_j-)=U_i$. Indeed, a smaller limit would give a cluster with $B_*<U_i$, and (F.20) gives the other inequality. For the pairs of (F.11) in which $a=q_j(b)<b$, write
\[
          R=U_i-(b-A),\qquad U=H_j(b-)-a .
\]

\begin{ftheorem}\label{F:pricepressure}
Suppose part 2 of Theorem~\ref{F:direction} holds. At every sufficiently close such pair obtained as in (F.11),
\[
      U<U_j,\qquad D_*(U-)\le R-\Lambda (b-a). \tag{F.34}
\]
In particular, for every sufficiently small $\epsilon>0$ there is positive area with
\[
 t>A+\eta,\quad r>H_j(b-)-a-\epsilon,\quad
 B_i(t,r)<U_i-(b-A)-\Lambda (b-a)+\epsilon .
\]
The factor $\Lambda=3RU/[2a-5/6-(3a-2)U]$ tends to $6U_iU_j>3/2$ along pairs shrinking to $A$.
\end{ftheorem}
\begin{proof}
Use the intervals $I,T_h$, endpoint $a_h$, and number $D_h$ of the proof of Theorem~\ref{F:bothX}. We now work directly with the original labeled menus. In the low-price role $j$, for $t$ local, (F.6), (F.9) and constancy of $H_i$ give
\[
 \begin{gathered}
 r<A+U_i-t\quad\Longrightarrow\quad P_j(t,r)=q_j(t),\\
 C_j(t,r)=q_j(t)+\max\{u_j(t),E(t,r)\}
 \quad\text{on the same region},\\
 E(t,r)=\es_{\{v>q_j(t),\,B_i(v,z)<r\}} z .
 \end{gathered}
 \tag{F.35}
\]
For $r<U_i$, $E(t,r)\le U_j$ by the zero-area assertion after (F.23). At $r>A+U_i-t$ Theorem~\ref{F:atom} gives $P_j(t,r)\ge T$ with fixed $T>A$. Shrink the region about $A$ first, so that these assertions hold and $\max(u_j(t),U_j)< B_j(t,r)-\gamma_0/2$ by (F.1).

For $0<w<U$, at $x\in I$, $y<w$ lower the first price in role $i$ to $t_0=b-h$ and cap its bundle price at the sum of its new singleton prices. Here $P_i(x,y)=q_i(x)>t_0$ by (F.6) as in the proof of Theorem~\ref{F:bothX}. We have $C_i(x,y)\ge A+U_i=b+R$. The change adds no second awards and adds first awards only at $t_0<t<q_i(x)$ by the original discount. As in Case 1 of Theorem~\ref{F:main}, the gain is at least
\[
                         (3t_0-2)w(R-h^2)D_h .
\]

Against reports $(t,r)$ with $t\in T_h$, raise the first price in role $j$ to at least $a_h$. No change is needed above the line in (F.35) since $a_h<T$. For $t<b$, take $0<\delta<U$ and put $d=D_*(U-\delta)$. For $r<d$ keep the bundle price fixed. For $r\ge d$ raise it by exactly the increase of the first price. For $t\ge b$ always use the joint rise when a change is needed. The increases vanish uniformly as $h\downarrow0$ and preserve canonical discounts by the margin above, $q_j(t)\to a$ from below on the nonconstant side, and $P_j\ge a$ for $t\ge b$.

The joint rise adds no awards since it holds the second upgrade fixed and raises the first upgrade. In the fixed-bundle part, for small $h$ we have $C_j(t,r)-a_h\ge H_j(t)-a_h>U-\delta$. Any added second award replaces a first singleton at $x>A$ and $y>U-\delta$. The old sale excludes an opposing bundle, and $B_i(x,y)\ge d>r$ excludes a second singleton. The opposing change never adds a second award. At new first awards from the cut, the other first price is at least $a_h$ and $C_j(t,r)>a_h+w$ by (F.1) and $w<U$. This proves simultaneous feasibility.

On the fixed-bundle part $E(t,r)\le U-\delta$ by the definition of $d$, so $C_j(t,r)=H_j(t)$ there for $h$ small. The cost rate at a crossed level $p$ is at most $(3a-2)U+o(1)$. On the joint part at $t<b$, write $\ell=C-p$ and $k=C-B$ for the intermediate upgrades. Write $d'=p-k=B-\ell\in[0,1-\ell]$. The joint cost rate is
\[
 -F_P-F_C=2k-1+3d'\ell+\tfrac32(d')^2
          =2p-1+d'(3\ell-2)+\tfrac32(d')^2 .
\]
The correction to $2p-1$ is convex in $d'$. Its endpoint values are zero and $(1-\ell)(3\ell/2-1/2)=1/6-3(\ell-A)^2/2$. Thus the rate is at most $2a-5/6+o(1)$, even if the second price exceeds $A$.

For each price crossing in role $j$ the price belongs to $I$ and the rival first level satisfies $t_0<t<q_i(p)$ almost everywhere. The length in $r$ of the whole changing part is at most $R+h$, and that of the joint part at $t<b$ is at most $(R+h-d)_+$. For $t\ge b$ the cost is $o(D_h)$ as before. Dividing by $D_h$, taking $h\downarrow0$, then $w\uparrow U$ and $\delta\downarrow0$ yields
\[
   3(b-a)UR\le\big[2a-5/6-(3a-2)U\big](R-D_*(U-))_+ .
\]
The coefficient is positive. Since $R<U_i=D_*(U_j-)$, both conclusions of (F.34) follow. The final area statement follows by (F.1) and the essential infimum. The limit follows from $a,b\to A$.
\end{proof}

\subsection{A common upgrade schedule beyond the local interval}\label{F:s21}
The first contact in Theorem~\ref{F:higher} allows the opposing purchases to concentrate arbitrarily close to $y=B$. A simultaneous change of the two utility branches rules this out. In particular the conclusion below applies on either side of $C=A+U_i$.

Put
\[
 c_0=48/19,\qquad h(B)=c_0(A-B)^2,\qquad
 b_0=A-1/(4c_0)=109/192,\qquad
 K_i^v(t)=\es_{\{p<t,\ y>v\}}x .
\]
Each $K_i^v$ is nondecreasing and left continuous. We work with regular sections throughout.

\begin{ftheorem}\label{F:highcommon}
At each discounted menu with $k=C-B\ge A$ and $B<A$ there is positive area, for every $e>0$, with
\[
             k-e<x<k,\qquad y>B+h(B)\ge b_0,\qquad p(x,y)<t .
\]
Consequently
\[
        k=K_i^v(t)\qquad (B\le v\le B+h(B)).
\]
At every later regular report $(t',r')$ with $t'\ge t$ and $\max(B',C'-P')\le B+h(B)$, the upgrade $C'-B'$ is at least $k$, including when the later menu has a premium. In particular all discounted menus with $B\le b_0$ and $k\ge A$ have upgrade $K_i^{b_0}(t)$ over the entire report square.
\end{ftheorem}
\begin{proof}
Let $z=P-k\ge0$, $\ell=B-z$, $d=A-B$ and $h=h(B)$. By Lemma~\ref{lem:discountlow}, $B\ge15/32$, so $0<h<d$. Write the utility as
\[
 \max\{b(y),x+a(y)\},\qquad b(y)=(y-B)_+,\qquad a(y)=-P+(y-\ell)_+.
\]
The first allocation threshold is $T(y)=k+\min(z,(B-y)_+)$. For $0<\theta<1$ subtract from the two branches respectively $\theta D_b$ and $\theta D_a$ with
\[
 D_b=\min((y-B)_+,d),\qquad
 D_a=\frac{h}{z+h}\min((y-\ell)_+,z+h).
\]
Both branches stay convex with second slopes in $[0,1]$ and the maximum is normalized. For $y\le B+h$, $D_a\ge D_b$, so first awards can only decrease. At these heights any switch to the no-first branch cannot increase the second award since $\ell\le B$. Above $B+h$ new first awards require $k-\theta d<x<k$ and replace old second singletons. There too the second award cannot increase. A competing bundle was excluded by the old second award, and a conflicting first singleton requires $p<t$. Thus if the stated set is null for any $e$, all sufficiently small changes are feasible.

The right-edge loss per unit $\theta$ is at most $\int D_a$, since the original first branch wins weakly at $x=1$. The top-edge loss rate is $kd+(1-k)h$. By (F.4) the gain rate is therefore at least
\[
 \left(3\int_0^1 T D_b\,dy-kd\right)
 -\left((1-k)h+\int_0^1(3T-2)D_a\,dy\right).
\]
The first parenthesis equals $3kd^2/2$. Dividing the second by $h$ gives
\[
\begin{aligned} &1-k+(3k-2)(1-B+z/2-h/2)+\frac{z^3}{2(z+h)}\\
 &\quad <1-k+(3k-2)\big(17/32+(1-k)/2\big)+\tfrac12(1-k)^2
 =\tfrac{19}{32}k-(k-3/4)^2 .\end{aligned}
\]
Indeed $0\le z\le1-k$ and $3k-2\ge0$. Strictness follows from the $h/2$ term if $k>A$, and otherwise from $z^3/(z+h)<(1-k)^2$. Thus the rate is positive by the choice of $h$, impossible. Countable step choices and repair justify this slice test as above. Completing the square in $B+h(B)$ yields its lower bound $b_0$.

At $x>k$ and $y>B$ the original menu gives the bundle. Hence $K_i^B(t)\le k$, and the contact gives $K_i^{B+h(B)}(t)\ge k$. For the later menu, at $x>C'-B'$ and $y>\max(B',C'-P')$ the bundle strictly beats both singletons and empty. Thus $C'-B'\ge K_i^{B+h(B)}(t')\ge k$. The thresholds can be tested simultaneously in $v$ by using strict inequalities on the underlying regular section.
\end{proof}

\begin{fcorollary}\label{F:highcluster}
At a drop cluster with $k_*>A$, $B_*<109/192$ approached by discounted menus,
\[
        K_i^{b_0}(T)\le k_*\le K_i^{b_0}(T+).
\]
Here the right limit at one means the value at one. In particular away from countably many first coordinates the upgrade is prescribed by $T$ alone. At every regular $t'>T$ with $\max(B',C'-P')\le b_0$ one has $C'-B'\ge k_*$. Two such clusters with $T_1<T_2$ satisfy $k_{*,1}\le k_{*,2}$. If in addition $C_*\le A+U_i$ then $k_*-A\le U_i-m_\dagger$ by Theorem~\ref{F:higher}.
\end{fcorollary}
\begin{proof}
Choose regular approximants from successively shrinking positive-area neighborhoods. Eventually $k>A$ and $B<b_0$, so the schedule and later-report comparisons apply. Pass to the limit using monotonicity and left continuity. The exceptional coordinates are jumps of a bounded monotone function.
\end{proof}

\begin{ftheorem}[A second test at high premiums]\label{F:prtiltnew}
On any strict premium slice with $P>A$ and $B\le b_0$ put $s=C-P-B$, $d=A-B$, $h=d^2/4$ and $T(y)=P+\min(s,(y-B)_+)$. At least one of the following requirements holds for every $e>0$, in each case on positive area.
\begin{enumerate}
\item $y>B+h$, $T(y)-e<x<T(y)$, $p(x,y)<t$.
\item $B<y<B+\min(h,s)$, $T(y)<x<T(y)+e$, $D(x,y)<r$.
\end{enumerate}
In the first case $K_i^{B+h}(t)\ge P+\min(s,h)$. In the second $r>M$ and indeed $r\ge M+\xi$ with a uniform $\xi>0$.
\end{ftheorem}
\begin{proof}
Use the same two branches as in Theorem~\ref{F:highcommon} with $\ell=B+s$ but take $D_a=h$ constant, leaving $D_b$ unchanged. Again both branches are convex with allowed slopes after the subtraction. At $y>B+h$ any additional first award replaces a second singleton. At $y<B+h$ the first award can only decrease. A new second award then needs $B<y<B+s$ and replaces a first singleton. Each switch occurs within $\theta d$ of the threshold, so a rival bundle was impossible and failure of both tests permits all sufficiently small changes.

Here $k=P+s$, $T(y)=k-(s-(y-B)_+)_+$. The same edge derivative bound applies. The gain from the no-first branch equals
\[
 3kd^2/2-3\int_0^s(s-v)\min(v,d)\,dv .
\]
The subtracted quantity divided by $kd^2$ is at most $9001/7296<5/4$. Indeed $k\ge A+s$ and the integral divided by $A+s$ increases with $s$ since $(s-v)_+/(A+s)$ does. Also $\min(v,d)/d^2$ decreases with $d$. Thus set $s=1/3$, $d=19/192$, giving $1/(6d)-1/2+d/2$. The loss from the first branch is at most $h(2k-1)\le hk$ since $T\le k$. The gain is therefore strictly positive, impossible. The bound on $K_i^{B+h}$ follows from $T(y)\ge P+\min(s,h)$ above $B+h$. The second test uses $x>A$, $y>B\ge1/3$, giving the uniform margin by Theorem 93 of Atashbar (2026a).
\end{proof}

The schedule in Theorem~\ref{F:highcommon} also identifies which side of a level $v\in(0,1)$ contains the local height. Indeed for all sufficiently small $t-A>0$,
\[
 U_i<v\ \Longrightarrow\ K_i^v(t)\le A,\qquad
 U_i>v\ \Longrightarrow\ K_i^v(t)=q_i(t).
\]
For regular $t$ the first statement follows because $H_i(t)<A+v$ and the pure upgrade is below $A$ by the discount margin. Thus at $x>A$, $y>v$ the pure buyer gets $X$. For the second, use contact at $(q_i(t),u_i(t))$ with $u_i(t)>v$. Left continuity gives both assertions throughout. In particular, for $U_i<b_0$ a discounted cluster with $B_*<b_0$ and $k_*>A$ requires $K_i^{b_0}$ to rise from at most $A$ to strictly above $A$ between the local interval and the right limit at $T$.

\subsection{A full interval of second reports at a distant threshold}\label{F:s22}
The hypothesis of part 2 of Theorem~\ref{F:direction}, used in this section, is excluded later by Corollary~\ref{F:onlyhigh} and Corollary~\ref{F:identityproved}. The two-branch test identifies the height of the first price jump in (F.20) even though $P_j$ need not be continuous in either coordinate.

\begin{ftheorem}\label{F:identified}
Under part 2 of Theorem~\ref{F:direction}, let $H_0=A+U_i$ and use the maximal $T$ in (F.20). There exists $\epsilon>0$ such that
\[
 \lim_{\delta\downarrow0}
 \es_{\{A<x<A+\delta,\ H_0-x<y<U_i+\epsilon\}}
                |p(x,y)-T|=0 . \tag{F.36}
\]
There are regular reports $(t_n,r_n)$ satisfying (F.20) for $e\downarrow0$ with $k_n=C_n-B_n\downarrow A$ and $t_n\downarrow T$, strictly in each case. On a fixed interval $A<x<A+\delta_0$, almost everywhere,
\[
      B_n<y<U_i+\epsilon
       \quad\Longrightarrow\quad
       \big(p(x,y)<t_n\ \Longleftrightarrow\ x<k_n\big).
       \tag{F.37}
\]
The same $\epsilon$ works for every sufficiently late $n$.
Moreover, there exists $c>0$ such that for every $t_0>T$ there is a $\lambda(t_0)>0$ with
\[
 t>t_0,\quad C_i(t,r)<H_0+c
       \quad\Longrightarrow\quad C_i(t,r)-B_i(t,r)\ge A+\lambda(t_0)
       \quad\text{almost everywhere}.
\]
\end{ftheorem}
\begin{proof}
Choose the reports in the full-measure set of regular sections, passing to strictly decreasing subsequences by (F.20). Choose $\epsilon>0$ with $U_i+3\epsilon<\min(A,U_i+h(U_i))$, using the function $h$ in Theorem~\ref{F:highcommon}. The test gives positive areas with $x<k_n$ arbitrarily close to $k_n$, $y>U_i+2\epsilon$ and $p<t_n$. By Corollary~\ref{cor:bandform}, the truncated first price $\max(A,p)$ is nondecreasing in both coordinates on a fixed local band in $x$. Hence $p<t_n$ on $A<x<k_n,\ y<U_i+2\epsilon$ up to null sets. Conversely for $x>k_n,\ y>B_n$ the forward discounted menu gives the bundle. This forces $p\ge t_n$, proving (F.37). By Theorem~\ref{F:atom}, $p\ge T$ for local $x>A$ and $x+y>H_0$. The upper bound $p<t_n$ for $\delta<k_n-A$ proves (F.36).

For $t>t_0$ the first price satisfies $P_i(t,r)\ge A+\lambda_0$ with some $\lambda_0>0$ independent of $t_0$, by $q_j(A+)=A$ and $T\ge A+\eta$. Choose $0<c<\epsilon$ and use $n$ large with $t_n<t_0$ and $k_n<A+\lambda_0$. If $k=C_i-B_i<k_n$ and $C_i<H_0+c$, take
\[
              \max(A,k)<x<k_n,\qquad U_i+\epsilon<y<U_i+2\epsilon .
\]
The forward buyer gets both goods by $x<P_i$, $x>k$ and $x+y>C_i$. But the reverse first price is below $t_n<t$, a contradiction on a positive area. Thus one may use $\lambda(t_0)=k_n-A$.
\end{proof}

Together (F.6) in reverse and (F.36) put the limiting price $A$ on the lower side of $x+y=H_0$ and $T>A$ on the upper side. Both are essential limits. Equation (F.37) identifies an entire common interval of heights for each threshold crossing, without asserting that $p$ is constant in $y$ between successive crossings.

\subsection{A second price jump across the constant bundle line}\label{F:s23}

The hypothesis of part 2 of Theorem~\ref{F:direction}, used in this section, is excluded later by Corollary~\ref{F:onlyhigh} and Corollary~\ref{F:identityproved}. Assume part 2 of Theorem~\ref{F:direction}. Hence (F.33) holds. Put $H_0=A+U_i$ and let $T$ be the maximum in that theorem. For regular $x>A$ close to $A$ put $y_0=H_0-x$ and define
\[
 K_x(c)=\es_{\{(t,r):P_i(t,r)<x,\ t+r>c\}}t,\qquad
 S_-=\lim_{y\uparrow y_0}S(x,y),\qquad D_-=\lim_{y\uparrow y_0}D(x,y),
 \quad k_-=S_--D_- .
\]
Limits from below use the monotone versions of (F.9).

\begin{ftheorem}\label{F:secondjump}
One has $S_-\to A+U_j$ essentially as $x\downarrow A$. For almost every such $x$,
\[
 D(x,y)\ \ge\ \min\{A,D_-+T+U_j-S_-\}
             \qquad(y_0<y<A).
\]
Moreover one of the following holds at almost every such $x$.
\begin{enumerate}
\item $D(x,y)\ge A$ on $y_0<y<A$ up to a set of right density zero at $y_0$.
\item $D_-<A$ and $K_x(c)=k_-$ for every $S_-\le c\le T+U_j$.
In particular, for every $\epsilon>0$ there is positive area with
\[
 k_--\epsilon<t\le k_-,\qquad P_i(t,r)<x,\qquad
 r>T+U_j-k_- .
\]
\end{enumerate}
\end{ftheorem}
\begin{proof}
By (F.1) and (F.27), $H_j(x)\le S_-\le q_j(x)+\max(u_j(x),U_j)$, proving convergence. Choose the band so that $S_-<T+U_j$ and $y_0<A$. Theorem~\ref{F:atom} gives $S\ge T+U_j$ for $y>y_0$. By (F.7) in reverse, $K_x(S_-)\le k_-$ since $S_-$ dominates every earlier bundle price. For $y_0<y<A$ the menu is discounted. If $D<A$ then
\[
       S-D=K_x(S)\le K_x(T+U_j)\le K_x(S_-)\le k_- .
\]
This gives the price bound, and $D_-<A$ if the first alternative fails.

It remains to exclude $K_x(T+U_j)<k_-$ on a positive length of $x$ where the first alternative fails. Suppose otherwise. By countable selection take a positive length of $x$ where this gap and $A-D_-$ have a common strictly positive lower bound. Just below $y_0$ the upgrade is then separated above $K_x(T+U_j)$ by a uniform positive margin, and the second price is uniformly below $A$. We may take a common left width by convergence. Every regular point between $y_0$ and $A$ with $D<A$ has upgrade at most $K_x(T+U_j)$, strictly below its first price by a uniform margin because $k_-\le q_j(x)$ and $p\ge T>q_j(x)$.

Smooth the other rival coordinate as in Lemma~\ref{F:floor}, now in reverse. For $y_\pm=y\pm h(1-y)$ the original averaging and clamping costs $O(h^2)$. Whenever $y_-$ belongs to the indicated left interval and $y_0<y_+<A$ has $D(x,y_+)<A$, raise the paired plane consisting of the second singleton in the lower evaluation and the bundle in the upper. The uniform gain argument in Lemma~\ref{F:floor} applies verbatim. It requires the larger upgrade to be weakly below its own singleton price, the smaller to be strictly below its own singleton price by a uniform margin, and the two second prices to be respectively uniformly below $A$ and at most $A$. These conditions were just checked. Hence the total area of these pairs is $O(h^2)$.

For every $y_+\in(y_0,y_0+h/4)$ the corresponding $y_-$ lies in the chosen left interval for all small $h$, since $y_+-y_-=2h(1-y_+)/(1-h)$ and $y_0<A$. The Jacobian of $y\mapsto y_+$ is $1-h$. Thus the integral over the selected $x$ of the fraction of this right interval with $D<A$ is $O(h)$. Summing over dyadic $h$ and using Tonelli gives convergence of the fractions to zero almost everywhere. Nesting and the bounded ratio of successive lengths give the same conclusion for arbitrary lengths. This contradicts the choice of $x$. Consequently $K_x(T+U_j)=k_-$ wherever required, up to null sets. Monotonicity supplies the plateau, and the last assertion follows from the defining supremum since $k_->0$ by the strict bundle floor and $D_-\le A$.
\end{proof}

\subsection{Three necessary alternatives above one half}\label{F:s24}
The hypothesis of part 2 of Theorem~\ref{F:direction}, used in Theorem~\ref{F:centralpressure}, is excluded later by Corollary~\ref{F:onlyhigh} and Corollary~\ref{F:identityproved}. The ordering in (F.33) puts the second price in (F.20) above $1/2$. The product bound need no longer put the first price above $A$. We localize how the proof of (F.26) can then fail. Write $D(t,r)$ for bidder $j$'s second singleton price evaluated at the same rival report as $B_i(t,r)$, and similarly write $p(t,r)$ for its first price. Keep $g,h$ as in Theorem~\ref{F:eliminate}, so $g$ is the pure menu of bidder $j$ with $Y$ first and $h$ that of bidder $i$ in that order.

\begin{ftheorem}\label{F:centralpressure}
Assume part 2 of Theorem~\ref{F:direction} with $1/2<U_i\le U_j$. Choose a regular report from (F.20) sufficiently close to the limit, with first value $t_0$, second value $r_0$ and second price $B_0$. For almost every
\[
              \max(M,B_0)<s<\min(U_i,r_0)
\]
one has $k_g\ge r_0>s$. At least one of the following holds.
\begin{enumerate}
\item On positive area in $x,y\le A$ there are strict premiums for bidder $j$ with
\[
 y>B_0,\qquad 1/2<D<s,\qquad 1/(3s)<p<A,\qquad
 S-p\ge r_0,\qquad S-p-D>r_0-s .
\]
\item $b_g>G(k_g)-k_g$ and for every $\epsilon>0$ there is positive area with
\[
 k_g<r<A,\qquad t<b_g,\qquad H_g-\epsilon<t+r\le H_g,\qquad
 B_i(t,r)<s,\quad 1/(3s)<P_i(t,r)\le A .
\]
\item $b_g=G(k_g)-k_g<b_h$, $k_h\le B_0$ and for every $\epsilon>0$ there is positive area with
\[
 \begin{gathered}
 b_g<t<(b_g+b_h)/2+\epsilon,\qquad k_h<r\le B_0,\qquad
 H_h-\epsilon<t+r\le H_h,\\
 1/2\le B_i(t,r),D(t,r)<s,\qquad
 1/(3s)<P_i(t,r),p(t,r)\le A .
 \end{gathered}
\]
In alternative 1 one must have $t_0>1/(3s)+r_0-s$. If this alternative recurs along (F.20) then $T\ge 1/(3U_i)+U_j-U_i$. In alternative 3, $k_h+(b_h-b_g)/2\le B_0$.
\end{enumerate}
\end{ftheorem}
\begin{proof}
Take the report in the closed support of the joint law of reports and prices. This is allowed almost everywhere. The interval is nonempty by (F.20) and $U_i>M$. As in Theorem~\ref{F:eliminate}, the forward menu gives $Y$ at every $y>B_0$ off ties. In the pure problem $g$, its rival's pressure $B_i<s$ reaches $r_0$ at reports with $t>A$. Since $b_g\le A$, any $k_g<r_0$ would assign $Y$ on positive area of that pressure, an impossibility. We use here the discounted pure menu with first price $A$ for $s<A$, as in Corollary~\ref{F:other}. As there $H_g\ge G(k_g)$, and the same statements hold for $h$ except for the bound by $r_0$.

If $Q_h(s)>B_0$, on positive area $D<s$, $y>B_0$. This requires $y\le A$ by the reserve and $x\le A$ by (F.22) for $B_0>U_i-\sigma$. The reverse menu cannot give $Y$ at the chosen report, despite the profitable second option. It must give $X$ alone, hence $S-p\ge r_0>D$, a strict premium. Corollary~\ref{cor:fullband} implies $p<A$, and the other strict bounds follow from $pD\ge1/3$. Also $t_0-p\ge r_0-D>r_0-s$, giving the bound on $t_0$ and hence on $T$ by taking limits. Thus absent alternative 1, $k_h\le Q_h(s)\le B_0$ by the feasible comparison earning $W(\max(L,Q_h(s)))$ and $s>M$.

We will use the implication
\[
         t\le A,\quad B_i(t,r)<s\quad\Longrightarrow\quad P_i(t,r)\le A.
\]
Indeed $P_i>A$ implies $t+r>A+U_j$ by the reverse witnesses in the proof of Lemma~\ref{F:low}. Formula (F.27) then gives the same double sale as in Theorem~\ref{F:eliminate}, since $B_i<U_i$. Hence $P_i>1/(3s)$ and $B_i\ge1/2$ on this set.

If $H_g>G(k_g)$, decrease $H_g,b_g$ by the same small amount at fixed $k_g$. The revenue increases strictly by the square identity in Corollary~\ref{F:other}. The change is legal even if $k_g=A$. Every new first award in the $Y$ order has $k_g<r<A$, $t+r$ within the change below $H_g$, and $t<b_g$. It must encounter the pressure $B_i<s$ on positive area, giving alternative 2. If $k_g=A$ there can be no such pressure, so strict excess is impossible in that case.

It remains to treat $H_g=G(k_g)$. Since $k_h\le B_0<s<k_g$, strict decrease of $G(k)-k$ gives $b_g<b_h$. In the equal mixture use the paired plane of the second singleton in $g$ and empty in $h$. As in Theorem~\ref{F:common}, its cell is
\[
              b_g<t<b_h,\qquad 0<r<\min(k_g,H_h-t).
\]
Add $\delta(t-a)$ to this plane in average units, with $(b_g+b_h)/2<a<b_h$ and $0<\delta<1/2$. The revenue derivative is strictly positive by the nonincreasing section width and absence of upper edges. Above $a$ only this plane can newly win and it uses no $Y$. Below $a$ a new winner can require at most one $Y$ in sum units, since retaining the choice in $h$ and using the cheaper second singleton in $g$ beats a pair using two first goods. Hence a conflict requires both $B_i<s$ and $D<s$, so $r\le Q_h(s)\le B_0$. The bundle in $g$ loses to its second singleton by at least $k_g-B_0>0$, and $r<A$ excludes first singletons. Thus for small $\delta$ only the bundle in $h$ can create a conflict. Its utility in $h$ must be within $2\delta$ of zero, so $H_h-2\delta<t+r\le H_h$. For fixed $a<b_h$ and small $\delta$ this implies $r>k_h$. Taking $a$ down to the midpoint and $\delta$ arbitrarily small proves the positive-area assertion by optimality. All mixture comparisons can be made on the intersection of the two pure strips with countably many test parameters and simultaneous repair.

Here $t+r\le A+B_0<A+U_i$. A reverse price $p>A$ would instead require $t+r>A+U_i$ by the exchanged witness argument of Lemma~\ref{F:low}. The two first price bounds and both second price bounds now follow by the preceding implication and the product tests. Finally $r\le B_0$ and $t+r>H_h-\epsilon$ yield $B_0\ge k_h+(b_h-b_g)/2$ in the limit.
\end{proof}

\begin{fcorollary}\label{F:centralfeedback}
Each alternative in Theorem~\ref{F:centralpressure} supplies menus with the following restriction. Use the bidder owning the indicated central menu as $i$, interchanging the labels if necessary. At almost every report with $t,r\le A$, $P\le A$ and $B<s<7/12$,
\[
 q_i(t)\ge\min(P,C-B)> A-\sqrt{2As-2/3}>1/3,
 \qquad t\ge M+\xi
\]
for some fixed $\xi>0$. If $P<A$ then also $r\ge M+\xi$. In alternative 3 the lower bound on $q_i$ holds for both schedules evaluated at any $a>(b_g+b_h)/2$ in their domain.
\end{fcorollary}
\begin{proof}
We have $B\ge1/2$, $P>4/7$. On a discount the fee test gives $PB-(P+B-C)^2/2\ge1/3$ by the no-sale area bound proved in Appendix~\ref{app:reserve} under \emph{Common exclusion}. Thus
\[
 k=C-B\ge P-\sqrt{2PB-2/3}>A-\sqrt{2As-2/3},
 \qquad C>A+s-\sqrt{2As-2/3}>11/12.
\]
Indeed $P+B-\sqrt{2PB-2/3}$ decreases in both arguments on this range because the square root is at most $1/3$. For a premium use the same calculation with $P+B$ in place of $C$ and $P$ in place of $k$. Write $d=(C-P-B)_+$. If $d>0$, the proposition \emph{What a bundle premium must protect} in Atashbar (2026a) requires $\min(P+d,B+d)\le A$. Otherwise both coordinates of the contact reports exceed $A$, precluding reverse singleton profit by the reserves, while a reverse bundle is excluded by the forward sale. Thus $d\le1/6$.

Raising $B$ at fixed $P,C$ has positive revenue derivative $k(2-3B)-3d^2/2$ by the menu polynomials. The second allocation cannot increase. Only a new first award replacing a second singleton can cause a conflict. The reverse buyer must then buy the first singleton, so $p<t$ and $x\le A$. Writing $T(y)=\min(P,C-y)+(y-B)_+$, for every small $e>0$ this forces positive area with
\[
 y>B,\qquad T(y)-e<x\le T(y),\qquad p<t .
\]
Indeed the first threshold changes by at most $e$ under the price increase, and a profitable change with null conflicts is ruled out by simultaneous repair using countably many steps. This proves $q_i(t)\ge\min(P,k)$. Also $T(y)+y\ge\min(P+B,C)>11/12$ there, so the contacts stay uniformly inside $x>L$, $x+y>A+L$. Theorem 93 of Atashbar (2026a) gives $p\ge M+\xi$.

For $P<A$ and $d\le A-P$, the derivative for raising $P$ is $(C-P)(2-3P)-3d^2/2>0$ by $C-P>11/12-A$ and $d\le1/6$. Exchange the two coordinates in the contact argument. The new contacts have $y\ge\min(B,C-P)-e>1/4-e$ and the same sum bound up to $e$, so $D\ge M+\xi$ after reducing the common constant. If $d>A-P$ the premium contacts instead have $x>A$, $y>B$ and force a reverse second singleton with $D<r$. This gives the same conclusion. The last claim follows by monotonicity, taking $\epsilon$ sufficiently small in alternative 3.
\end{proof}

\subsection{A bundle bound beyond the initial interval}\label{F:s25}

We adapt the simultaneous bundle rise and reverse singleton cut in \emph{Bundle and upgrade floors under high comparisons} of Atashbar (2026a). The cut uses a generalized inverse of a lower price bound. The comparison here does not assume the high singleton inequalities in that result, and needs information about just one bidder in one physical order.

For $A<t<1$ define
\[
 m_i(t)=\min\left(t,\ \ei_{\{(u,w):\,u>t\}} P_i(u,w)\right),
 \qquad d_0=\frac{3-\sqrt5}{6}.
\]
This function is nondecreasing, and $A<m_i(t)\le P_i(t,r)$ almost everywhere. Indeed the strict lower bound follows by taking $x>A$ with $q_j(x)<t$. For the upper bound take a countable dense set of lower levels and use continuity of the monotone function away from its jumps.

\begin{ftheorem}[A bound on the entire high range]\label{F:thm:newrange}
For almost every $(t,r)$ with $t>A$,
\[
 C_i(t,r)\ \ge\ m_i(t)+d_0 .
\]
More generally, replace $m_i(t)$ by any nondecreasing $m(t)\in[A,t]$ bounded above by $P_i(t,r)$ almost everywhere. The same conclusion holds. In particular at any distant cluster with $T>A$,
\[
 C_*\ge m_i(T-)+d_0 .
\]
\end{ftheorem}
\begin{proof}
Fix such a function $m$ and $0<d<d_0$. At $t>A$ raise $C$ to $\max(C,m(t)+d)$. If $B<A$, raise $B$ by the same increment, stopping at $A$. Only discounted menus change. Indeed $P\ge m(t)$, $B\ge1/3>d$ and the final bundle price at a changed menu is below $P+B$ even with the old $B$. The bundle price, $C-B$ and $C-P$ only rise weakly, so these changes only remove allocated goods. The prices remain canonical, since the final first upgrade is at most $m(t)+d-1/3<1$ and the second at most $d$.

For the reverse bidder cut $p$ at fixed $D,S$ to at most
\[
 \psi(x,y)=\sup\big(\{A\}\cup
 \{v\in(A,1):m(v)\le \max(x,x+y-d)\}\big).
\]
This function is measurable by monotonicity. Use the new three offers even if the resulting bundle offer is redundant. Any added first award requires $t>\psi(x,y)$ and hence $x<m(t)$ and $x+y<m(t)+d$. The changed forward menu cannot award the first good there. No reverse second award is added, so capacity holds.

We record the lower bound on reverse gain at a crossed price $a>A$. Its rate is at least $(3a-2)\min(D,S-a)$. For $S-a\le1$ this follows from the derivative
\[
                 -F_p=(3a-2)(S-a)+\tfrac32(S-a-D)_+^2
\]
since $S-D\le1$. For $S-a>1$ we have $D>a$ and the bundle is inactive. The rate is $2a-1/2-2D+3D^2/2$, exceeding or equaling $(3a-2)D$ because
$2a-1/2-3aD+3D^2/2\ge2a-1/2-3a^2/2\ge0$.
These are the singleton cut formulas of Atashbar (2026a). They also follow by integrating the singleton sections in (F.4).

At a forward report $(t,r)$ use the intermediate price level $C<s<m(t)+d$. Write $M'=m(t)$, $l=s-M'$, and $B_s$ for the intermediate second price. For
\[
             s-B_s<x<M',\qquad y=s-x
\]
the original forward menu gives the bundle. In fact $x<P$, $x>C-B$, $x+y>C$. These reports are inside the square since $0<l<d<B_s\le1$. Thus the original reverse menu must satisfy $p\ge t$, $D\ge r$, $S\ge t+r$ there up to null sets. At continuity points of $m$, $\psi(x,y)<t$ since $\max(x,s-d)<m(t)$. Therefore the cut crosses $t$ for almost every such $(t,s,x,r)$, disregarding $p(x,s-x)=t$ by Fubini.

For fixed $(t,s,x)$ denote the indicated set of $r$ by $V$. If it has positive length, $\min(D,S-t)\ge\es V\ge |V|$, where $\es V$ denotes the essential upper endpoint. Thus the reverse gain at level $t$ pays at least $(3t-2)|V|$. Integrate first in $x$, using the unit Jacobian of $(x,s)\mapsto(x,s-x)$. The gain covers $(3t-2)(B_s-l)$ per unit $\dd t\,\dd r\,\dd s$ of the forward change. This counts a crossed price at a given reverse report only once.

Put $e=P-M'$, $z=M'-A$. By the discounted polynomial the forward revenue derivative per unit increase in $s$, plus this lower bound on the reverse gain, is
\[
 \begin{aligned}
 &1-2B_s+\tfrac32(B_s-l)^2+(M'+l-B_s)(3B_s-2)_+\\
 &\qquad -3ze-\tfrac32e^2 + 3(t-M')(B_s-l).
 \end{aligned}
\]
The final term is nonnegative. For $B_s\le A$ the first line is minimized at $A$. Above $A$, writing $\alpha=B_s-A$, its excess over the value at $A$ is $3z\alpha-3\alpha^2/2$. Since $\alpha\le z+l$, the first line is at least
\[
        \tfrac13-2l+\tfrac32l^2+\tfrac32\min(0,z^2-l^2).
\]
Now $0\le e\le l$ and $z\le 1/3-e$. When $z\ge l$, the subtracted cost $3ze+3e^2/2$ is at most $e-3e^2/2\le l-3l^2/2$. When $z<l$ the cost including $3(l^2-z^2)/2$ is at most $9l^2/2$ by completing the square in $z-e$, and $9l^2/2\le l-3l^2/2$ since $l<d_0<1/6$. In either case the combined rate is at least
\[
                 1/3-3l+3l^2\ge 1/3-3d+3d^2>0 .
\]
Optimality and simultaneous repair rule out a positive area of changed forward menus. Taking $d\uparrow d_0$ proves the result. The cluster assertion follows by testing levels strictly below $T$.
\end{proof}

\begin{fcorollary}[Consequences of identity up to an arbitrary point]\label{F:cor:newrange}
Suppose for one physical good both $q_i(t)=q_j(t)=t$ throughout $A<t<c$ with $c\le1$. In both orders, almost everywhere,
\[
 \begin{aligned}
 C_i(t,r)&\ge \min(t,c)+d_0 &&(t>A),\\
 \min(P_i(t,r),c)&\le\max(A,t,t+r-d_0) &&(t<c),\\
 C_i(t,r)&\ge\min(P_i(t,r),c)+d_0 &&(P_i(t,r)>A).
 \end{aligned}
\]
In particular $P_i(t,r)=t$ for $A<t<c,\ r<d_0$, and the whole of this strip has the pure problem at $t$. Its menu is discounted. If $c<1$ is the supremum of the endpoints of such intervals and $q_i(c+)>c$, then a positive jump must be witnessed at reports with first value above $b$ in the following precise sense. For every $c<b<q_i(c+)$ there are positive areas with $x>b$ and $c\le p(x,y)<c+\epsilon$ for every $\epsilon>0$, and all their limiting bundle prices as $\epsilon\downarrow0$ are at least $c+d_0$.
\end{fcorollary}
\begin{proof}
The definitions of the schedules give $P_i(t,r)\ge\min(t,c)$ at $t>A$ by using countably many levels below $\min(t,c)$. Apply Theorem~\ref{F:thm:newrange} to get the first inequality. To prove the second, if the displayed cap is below both $c$ and $P_i$, cut the price to that cap. A new first singleton at $x$ above the cap excludes a reverse first singleton since $p\ge\min(x,c)>t$, and the reverse bundle is excluded by $S\ge\min(x,c)+d_0>t+r$. No second awards are added and the gain is strict by the crossed-price formula. In particular $P_i=t$ on the stated strip.

For the last inequality suppose at a regular report that
\[
             \max(A,t,C-d_0)<a<\min(c,P)
\]
for some rational $a$. This is the only case still needed by the first inequality. A cut to $a$ must meet a positive area of reverse witnesses $(u,z)$ with
\[
             u>a,\quad S(u,z)<H<t+r,\quad S(u,z)-D(u,z)<t
\]
for a fixed $H$. Indeed a reverse first singleton there is impossible by $p(u,z)\ge\min(u,c)>a$, and a conflict requires a reverse bundle. Against those witnesses the reverse buyer receives the bundle for every $t<v<a$, $v+w>H$, since $v<p(u,z)$. Fubini therefore forces $P_i(v,w)\ge a$ for almost all such reports.

Now take $x$ strictly between $\max(A,t,C-d_0)$ and $a$, and $C-x<y<d_0$. This is a positive area. We have $x<P$, $y<B$ and $x+y>C$, so the forward menu gives the bundle. Hence $S(x,y)\ge t+r$. We already know $p(x,y)=x$, and $S(x,y)\ge x+d_0$. Choose
\[
                  \max(0,H-x)<b<S(x,y)-x .
\]
Add the reverse lottery $(1,\theta)$ at $x+\theta b$. A strict new winner satisfies $v>x-\theta$, $v+w>x+b>H$, so $v>t$ for small $\theta$. The opposing first singleton is excluded by $P_i(v,w)\ge a$ below $a$ and by $\min(v,c)\ge a$ above it. The second singleton is excluded by $y<1/3$, and the bundle by $C_i(v,w)\ge\min(v,c)+d_0>x+y$ when $\theta<d_0-y$ and $v>A$. Thus the variation is feasible. Its gain is strict by the same derivative as in (F.9), since $x>A$ and the second price is at least $1/3$. More explicitly the derivative on the first singleton cell integrates $(w-b)_+$ against the right-edge weight minus three times the horizontal width. The width is at most $1-x$ and positive only when the first singleton is also optimal on the right edge. The edge contribution is strictly positive on $b<w<\min(S-x,1)$ under discount. To see discount already at $(x,y)$, a premium would permit a profitable small bundle cut. Any new award would require $v>p=x$, $w>D$, where the opposing first price is at least $\min(v,c)>x$ and its second price exceeds $y$. A competing bundle is excluded by the old positive sale. The premium cut derivative is positive as in Lemma~\ref{lem:prices}. This establishes discount independently of the third inequality. Countably many rational tests at the regular sections justify the contradiction.

Finally, for $A<t<c$, $r<d_0$, reverse singletons on the second item are impossible. If $p\le A$, then $S-p\ge L>d_0$ by the bundle floor. If $A<p<c$, use the third inequality, and if $p\ge c$ then $S\ge c+d_0>t+r$. Thus the reverse buyer takes only the first item on $p<t$, giving exactly the pure restriction. The premium exclusion just proved applies on this entire strip. The positive-area assertion at a jump follows directly from $q_i(c+)>b$ and $p\ge c$ on $x>b$, with the lower bound on $S$ from the first inequality.
\end{proof}

\begin{fcorollary}[A pure interval past the endpoint]\label{F:cor:beyondnew}
For the same $c$, the conditional problem remains pure on the larger region
\[
         A<t<\min(1,c+d_0),\qquad 0<r<d_0-(t-c)_+ .
\]
For almost every such $t$ with $q_i(t)>A$, put $a=q_i(t)$ and
\[
         m^{\rm top}_i(t)=\lim_{\epsilon\downarrow0}
           \es_{\{p<t,\ x>a-\epsilon\}} y .
\]
If $a+m^{\rm top}_i(t)<5/4$ the menu on this strip is discounted and $P_i(t,r)=a$. If further $m^{\rm top}_i(t)<7/12$, the discount is strict.
\end{fcorollary}
\begin{proof}
In the last paragraph of the preceding proof, excluding the reverse bundle uses only $r<d_0$ and $t+r<c+d_0$. Hence the pure region extends as stated. Lemmas~\ref{lem:prices} to~\ref{lem:prem} apply to the same conditional problem. A premium would imply $a+m^{\rm top}_i(t)\ge5/4$ by its pressure height test. Under discount the first price is $a$. If the prices are separate then the free good is priced at $1/2$ and the separation variation in the proof of Theorem~\ref{F:propagate} applies whenever $m^{\rm top}_i(t)<7/12$.
\end{proof}

\subsection{An exact interior bound and an endpoint alternative}\label{F:s26}
Both physical orders now enter. Suppose the identity holds for both bidders and both goods on $(A,c)$, where $A<c\le1$. Define
\[
 D_c=\min\left(L,\ \min_i\ei_{\{t>A\}}\,[C_i(t,r)-\min(t,c)]\right),
 \qquad \beta=c+D_c .
\]
Here the minimum is over all four orientations. Define $\phi(l)=1/3-2l+3l^2/2$, so that $L$ is its smaller root.

\begin{ftheorem}\label{F:bootstrap}
We have $d_0\le D_c\le L$ and $\beta>A+L$. For either bidder and either first good, almost everywhere,
\[
 \begin{aligned}
 C_i(t,r)&\ge\min(\beta,t+L) &&(t>A),\\
 C_i(t,r)&\ge\min(\beta,P_i(t,r)+L) &&(P_i(t,r)>A).
 \end{aligned} \tag{F.38}
\]
Consequently all menus with bundle price below $\beta$ have both upgrades at least $L$. The conditional problem is pure on $A<t<1$, $r<L$, $t+r<\beta$.

If $D_c<L$, set $\delta=\phi(D_c)/16>0$. Then in at least one orientation the following set has positive area.
\[
      t>A,\qquad C_i(t,r)<\beta+\delta,\qquad
                \max(P_i(t,r),B_i(t,r))>c+\delta . \tag{F.39}
\]
In particular $\delta<1-c$. If $c=1$ this gives the global upgrade bounds, as in Atashbar (2026a) under the two high comparisons.
\end{ftheorem}
\begin{proof}
Corollary~\ref{F:cor:newrange} gives the lower bound on $D_c$. The strict bundle floor on $t>A$ proves $\beta>A+L$, since $C_i-\min(t,c)\ge A+L+\beta_1-c$ there for some $\beta_1>0$, and $c>A$.

\paragraph{From rival values to actual prices.}
For $D_c\le d\le L$ let $\mathcal B(d)$ assert in all four orientations
\[
             C\ge \min(t,\beta-d)+d\qquad(t>A).
\]
It holds at $D_c$. If it holds at $d$, we also have
\[
                C\ge\min(P,\beta-d)+d\qquad(P>A). \tag{F.40}
\]
Indeed $A<\beta-d\le c$, and the argument in Corollary~\ref{F:cor:newrange} for its second and third inequalities uses only first-price dominance up to the endpoint, the first bundle inequality there and $d<1/3$. To make the substitution explicit, cut to the cap $\max(A,t,t+r-d)$ when that cap is below $\min(P,\beta-d)$. At an added first singleton with $x$ above the cap, $p\ge\min(x,\beta-d)>t$ and $S\ge\min(x,\beta-d)+d>t+r$. This proves the cap inequality, hence $p=x$ at $A<x<\beta-d$, $y<d$. These menus are discounted by the same premium cut as in that corollary. If (F.40) fails, take its witness level $a$ strictly between $\max(A,t,C-d)$ and $\min(P,\beta-d)$. The same witnesses with $u>a$, $S<H<t+r$ and $S-D<t$ force $P_i(v,w)\ge a$ at $t<v<a$, $v+w>H$. For $x$ strictly between $\max(A,t,C-d)$ and $a$, $C-x<y<d$, the old forward bundle forces $S(x,y)\ge t+r$. The lottery there at $x+\theta b$ with $\max(0,H-x)<b<S(x,y)-x$ is safe since $v>x-\theta$ gives $\min(v,\beta-d)+d>x+y$ for small $\theta$. The strictly positive gain proves (F.40). Here $D$ in the witness inequality denotes the reverse second price.

\paragraph{Increasing the bound.}
Take the largest $d\in[D_c,L]$ satisfying $\mathcal B(d)$, which exists by continuity and a countable limiting sequence. If $d<L$, use the comparison of Theorem~\ref{F:thm:newrange} at target $d'=d+\epsilon<L$ with $m(t)=\min(t,\beta-d')$. We use its construction and its exact combined rate before the final estimates, which are valid for any target below $1/3$. Every changed menu has $C<\beta$. Hence (F.40), also with goods exchanged, bounds $P\le C-d$ and $B\le C-d$ when the corresponding singleton exceeds $A$. In the notation of that proof $e=P-m(t)$ satisfies $0\le e\le\epsilon$, because $P>A$ and $C<m(t)+d'$. Also, if $B_s>A$, then $B_s=B$ and $\alpha=B_s-A\le z+\epsilon$ with $z=m(t)-A$. Thus
\[
     3z\alpha-3\alpha^2/2\ge-3\epsilon^2/2 ,
     \qquad 3ze+3e^2/2\le\epsilon+3\epsilon^2/2 .
\]
The combined rate is at least $\phi(d')-\epsilon-3\epsilon^2>0$ for small $\epsilon$, since $\phi(d)>0$. There can be no positive area of changes in any orientation, yielding $\mathcal B(d')$, a contradiction. This proves (F.38). When a singleton does not exceed $A$, the corresponding difference from the bundle price is at least $L$ by the global bundle floor. On the claimed pure region, if $p\le A$ then $S\ge p+L$, and otherwise $S\ge\min(\beta,p+L)$ by (F.38). Thus no reverse bundle can beat both the first singleton and empty, and a second singleton is unprofitable because $r<L$.

\paragraph{The endpoint.}
Suppose $D_c<L$ and (F.39) is null in all orientations. Use the same comparison at $m(t)=\min(t,c)$, $d'=D_c+\epsilon$, where $0<\epsilon<\min(\delta,L-D_c)$. Now changed menus satisfy $C<\beta+\delta$, so $P,B\le c+\delta$. Apply (F.40) at $D_c$ in both orders. If $P>c$, then $C\ge c+D_c$, which gives $P\le C-D_c+\delta$, and the same holds for $B>c$. Consequently $e\le\epsilon+\delta$ and $\alpha\le z+\epsilon+\delta$ when $B_s>A$. The combined rate is at least
\[
       \phi(d')-(\epsilon+\delta)-3(\epsilon+\delta)^2.
\]
This is strictly positive for small $\epsilon$ since $\phi(D_c)=16\delta$ and $\delta\le1/48$. Thus $C\ge\min(t,c)+D_c+\epsilon$ in all orientations, contradicting the defining infimum. This proves (F.39).
\end{proof}

\subsection{A quantitative test at arbitrary rival reports}\label{F:s27}

The conflict sets of Theorem~\ref{F:graph} indicate where a label change can fail. There is a quantitative inequality on the complementary slices. It does not assume a discount. Write $z$ for the rival report. For a triple $T$ set
\[
 b_T(y)=(y-B_T)_+,\qquad a_T(y)=-P_T+(y-\ell_T)_+,
 \qquad \tau_T(y)=b_T(y)-a_T(y).
\]
The utility is $\max(b_T,x+a_T)$ and $\tau_T$ is its first threshold. Use the same notation with the labels $1,2$.

\begin{ftheorem}\label{F:freechord}
Fix a label $s$. At almost every $z$ for which $E_s^X\cup E_s^Y$ has a null section, assume that, in both orderings $f,g$ of the two labels,
\[
 \tau_f(y)<\tau_g(y),\quad y<\min(\ell_f,B_g)
        \quad\Longrightarrow\quad y\le\min(B_f,\ell_g)
 \qquad\text{for almost every }y .
\]
Then
\[
 F_{3-s}-F_s\ \ge\
 \frac12\left(3\int_0^1(\tau_1-\tau_2)^2\,dy-(k_1-k_2)^2\right).
\]
All price tests are at the single report $z$. The implication can be checked on finitely many intervals by linear comparison. For two discounts it holds, in particular, when the smaller first price has the smaller second upgrade, allowing equalities. If both second singleton prices in that case are at most $A$, the bound is $\tfrac32\int_0^A(\tau_1-\tau_2)^2\,dy$. Either physical item can be used first.
\end{ftheorem}
\begin{proof}
Consider the bidder assigned $3-s$, leaving the opposing field $s$ unchanged. Either menu is feasible at the slice, by the null section and original capacity, with ordinary ties discarded by Fubini. Interpolate the two $b$ functions and the two $a$ functions separately, with weight $\theta$ on label $s$, and take the maximum of the resulting branches. This is the branch comparison of Appendix~\ref{app:reserve}, here with a test for feasibility on both items. The first threshold interpolates linearly, so a first award occurs only in the union of the two original first-sale regions. To check the second item it suffices to consider points where both menus withhold it. If the same branch wins in both, the new branch has zero second slope. If $\tau_f<x<\tau_g$, the two old choices have zero second slopes exactly when $y<\min(\ell_f,B_g)$ off ties. By the hypothesis the other two branches then also have zero second slopes. Thus each item remains within its old union and capacity holds. For the discount criterion, a violation would require $\ell_g<y<\ell_f$, $\tau_f=P_f<\tau_g\le P_g$, contrary to the stated order.

Integrating (F.4) first in $x$ gives
\[
 b(1)-2\int_0^1 b(y)\,dy+\int_0^1\left[(1-\tau)-\tfrac32(1-\tau)^2\right]dy
 +\tfrac12(1-\tau(1))^2 .
\]
The gain over mean revenue with weights $1-\theta,\theta$ is $\theta(1-\theta)$ times the proposed bound, since $\tau(1)=k$. Apply conditional optimality, divide by $\theta$ and let $\theta\downarrow0$. If the two discounted second prices are at most $A$ the thresholds are constant above $A$, giving the cancellation claimed.
\end{proof}

\subsection{A four-order restriction independent of the pressure levels}\label{F:s28}

Compare any two of the four pure menus at a common first report $s<A$. Use $(A,B_i,A+u_i)$ for their prices in their respective orders within this section, and put $d_i=B_i-u_i=A-k_i$. Here $i$ indexes the orders. The notation $u_i$ in this comparison denotes the second upgrade on the indicated pure slice. We use that $B_i\le A$ and $d_i>0$ by Appendix~\ref{app:reserve}.

\begin{ftheorem}\label{F:taper}
Label the orders so that $u_1\le u_2$ and put $w=\min(d_1,d_2)$, $J=u_2+w$. At almost every such $s$,
\[
 \tfrac12\left[(J-u_1)^3-(J-B_1)_+^3\right]
 \le \tfrac13 w-(2-3u_2)w^2+2w^3.
\]
The same inequality holds between limits along common regular levels, including the four limiting pure menus from above $A$. In this last use take simultaneous cluster points of their second prices. Also for every order on the lower strip, and for these limits,
\[
 d_i^3+3(A-B_i)d_i^2+(B_i-1/2)^2\ \le\ d_i/3 .
\]
\end{ftheorem}
\begin{proof}
Relabel copies of the optimal mechanism by bidder and item permutations so the two selected orders occupy the same position and mix the copies equally. On the common pure strip the second allocation of the opposite bidder vanishes in both copies. Use the sum of the two pure utilities, dividing by two after the comparison. Write it as
\[
 \max\{a_0(y),\ x+a_1(y),\ 2x+a_2(y)\}.
\]
The branch $a_0$ uses both no-first choices, $a_2$ both first choices, and $a_1$ the better pairing with exactly one first choice. Directly,
\[
 a_1=-A+(y-u_1)_++(y-J)_+,\qquad
 a_2=-2A+(y-u_1)_++(y-u_2)_+ .
\]
Indeed the two alternatives for $a_1+A$ are $(y-u_1)_++(y-B_2)_+$ and $(y-u_2)_++(y-B_1)_+$. Their maximum has first slope increase at $u_1$ and final intercept $-\min(u_1+B_2,u_2+B_1)=-u_1-J$.

Keep $a_0$ fixed. Subtract $\theta D_1$ and $\theta D_2$ from $a_1$ and $a_2$, respectively, for small $\theta>0$, with
\[
 D_1=(J-\max(y,u_1))_+,\qquad D_2=\max(D_1,w).
\]
The slope decreases in the added terms at $J$ and $u_2$ are absorbed by the original upward jumps there. Both branches are convex with slopes between zero and two, including when $u_1=u_2$. Normalization holds. Since $0\le D_1\le D_2$, the first allocation cannot increase and the second good is free in both pure problems.

Write $g_i(y)=\min(d_i,(y-u_i)_+)$, $g_-=\min(g_1,g_2)$, $g_+=\max(g_1,g_2)$. The one-unit branch wins on a horizontal section of length $g_+-g_-$, and the two-unit branch on a section of length $1-A+g_-$. On the right edge the two-unit branch wins strictly. At the top the loss rate is $w(1-A+w)$ since $D_1(1)=0$ and $D_2(1)=w$. Thus the gain rate by (F.4) is
\[
 3\int_0^1(g_+-g_-)D_1\,dy
 +3\int_0^1g_-D_2\,dy-w(1-A+w).
\]
On $u_1<y<J$, $g_+=\min(d_1,y-u_1)$ and $g_-=(y-u_2)_+$. Also $g_-=w$ above $J$. Consequently the first integral with its factor three is
$[(J-u_1)^3-(J-B_1)_+^3-w^3]/2$
and the second is $3w^2(1-u_2)-3w^3/2$. Nonpositivity gives the result. The same rate bound applies at simultaneous limits from above $A$. Otherwise a fixed small step is profitable at the limit. To see that it can be implemented nearby, for first prices $P_1,P_2$ replace the expression for $a_1$ by
\[
 -\min(P_1,P_2)+(y-u')_++(y-J')_+
\]
when its intermediate slope is present. This form follows by collecting the three possible slopes $0,1,2$ in the maximum of the two pairings. The knots $u',J'$ converge to $u_1,J$ since the limiting intermediate segment has length at least $w>0$. For $a_2$ the knots remain the two ordered upgrades. Use the first taper with the perturbed knots $u',J'$ and for the second use
$D_2'=\max(J'-\max(y,u'),\,J'-\min(J',\max(u_1',u_2')))$,
where $u_1',u_2'$ are the current upgrades. This second taper is nonnegative, dominates the first, and is convexity-compatible because it ends either at the larger upgrade or at $J'$ if that is smaller. In fact the latter case cannot occur sufficiently near the limit since $J>u_2$. All changed utilities converge uniformly, so the fixed positive gain persists by (F.4), a contradiction.

Finally compare any one pure menu to the feasible separate sale at $P_i,1/2$ by interpolating the two branches as in Theorem~\ref{F:freechord}. Here second supply is free, so no order test is needed. At $P_i=A$ the revenue advantage over separate sale equals
\[
 d_i/3-d_i^3/2-3(A-B_i)d_i^2/2-(B_i-1/2)^2
\]
by the discounted polynomial. It must be at least
$\tfrac32\int_0^A g_i^2=d_i^3/2+3(A-B_i)d_i^2/2$.
The comparison passes to upper limits by continuity with $P_i\to A$. This proves the final inequality.
\end{proof}

\begin{fcorollary}\label{F:uppernumber}
Every pure limiting second upgrade $U_i$ from above $A$ satisfies $U_i<349/600$. In Theorem~\ref{F:taper}, if $B_1=B_2=B$ then
\[
 d_1^3\le 2d_2/3-2(2-3B)d_2^2-2d_2^3 .
\]
\end{fcorollary}
\begin{proof}
With $a=A-B_i$ and $z=a+d_i=A-U_i$, the last inequality in Theorem~\ref{F:taper} gives
\[
 z/3-1/36\ge a^2+3ad_i^2+d_i^3=z^3+a^2(1-a-3d_i).
\]
For $0\le z\le17/200$ the final term is nonnegative, while $z/3-1/36-z^3$ is increasing and strictly negative at $17/200$. Thus $z>17/200$. For equal second prices substitute $w=d_2$, $J=B$ in the pair inequality.
\end{proof}

\subsection{Eliminating the last ordering at the boundary upgrade}\label{F:s29}
Increasing the price of a single first good in a mixture of the two bidder orders can induce a switch to a first singleton paired with a bundle. Even a bundle with slightly negative surplus can enter this way. We prevent that switch by offering a small share of the second good near the transition. A separate change on a narrow strip provides first supply for this new option.

\begin{ftheorem}\label{F:tiltclose}
Suppose $U_i\le U_j$, $q_j(s)\le s\le q_i(s)$ locally to the right of $A$, and $\mathcal D_i$ contains a cluster with $k_*=A$. Both schedules agree with the identity on a right neighborhood of $A$. Other clusters are allowed to have higher upgrades.
\end{ftheorem}
\begin{proof}
Suppose local identity fails. By Theorem~\ref{F:atom}, $H_i$ is locally constant. Inequality (F.21) in the proof of Theorem~\ref{F:direction} uses just the given cluster. In particular, for some $\sigma>0$,
\[
             B_j(x,y)\ge U_j\qquad(x>A,\ y>U_i-\sigma). \tag{F.41}
\] In this section $c_0$ and $h$ have new meanings. Put $c_0=A+U_i$ and
\[
       l(t)=q_j(t),\qquad h(t)=q_i(t),\qquad g(t)=t-l(t).
\]
For $t>A$ local we have $l(t)\le t\le h(t)$, $g(t)>0$ arbitrarily close to $A$, and $l(t)<x$ if and only if $t<h(x)$ almost everywhere. In particular $h(x)\le A+K(x-A)$ locally by Corollary~\ref{cor:twosided}.

On $t>A$ local and $r<c_0-t$, the two menus have prices
\[
    P_j=l(t),\quad P_i=h(t),\qquad C_j\ge c_0,\quad C_i=c_0. \tag{F.42}
\]
Indeed $H_j\ge A+U_j\ge c_0$ and $H_i=c_0$. This gives both first prices by (F.6). For bidder $i$ in (F.9) the term $J$ vanishes since $t+r<c_0$. By (F.41) the term $E$ is at most $U_i-\sigma$ since $r<U_i\le U_j$. This proves the bundle assertion. The second singleton prices of both labels exceed $U_i$ by a fixed margin from (F.1). In this range both menus are discounted, the shorter second upgrade is $w_t=c_0-h(t)$ and the other is at least $c_0-l(t)$. On the other side $r>c_0-t$, still with $t>A$ local, $P_j$ is at least $A$ plus a fixed positive margin by Theorem~\ref{F:atom}.

\paragraph{Choosing the range of prices.}
We use levels $b\downarrow A$ with $a=l(b)$ and $m=b-a>0$. They can be chosen so that, for all sufficiently small $\delta>0$ at each chosen level,
\[
 |l(t)-a|<\delta\quad\Longrightarrow\quad
       |t-b|+|h(t)-b|\le G,\qquad G=K_1m ,
\]
with a fixed $K_1\ge 4$, for local $t>A$. In fact if $\limsup g(t)/(t-A)>0$, take $m$ comparable to $b-A$ and apply the bound on $h$ twice, using inversion at $x$ just above $a+\delta$. Otherwise $g(t)=o(t-A)$ and we can choose $b$ with $g(v)\le2m$ over $b<v<b+8m$. To see this, begin arbitrarily close to $A$ in a band where $g(t)<(t-A)/40$. If no suitable point is reached, iterate $b'\in(b,b+8g(b))$ with $g(b')>2g(b)$. The total distance up to and including the next step is at most $16g(b)$, so all iterates stay within twice the starting distance from $A$. Unbounded doubling is impossible. At such a $b$, monotonicity gives $t\ge a-\delta$, $t\le b+3m$ since $l(b+3m)\ge b+m$, and $h(t)\le b+6m$ by inversion at levels above $b+5m$. Almost-everywhere bounds suffice throughout.

Choose $\delta<a-A$ and $4\delta<m$. Use the tent $d(t)=(\delta-|l(t)-a|)_+$, supported in the local band for sufficiently small $\delta$. Define it as zero outside the band. Both $l+d$ and $l-d$ are nondecreasing, since the two scalar maps applied to $l$ have slopes in $\{0,1,2\}$. Put $Z=\int d(t)\,dt>0$, using left continuity. By choosing $\delta<m^2$ small enough,
\[
                 \int d(t)g(t)\,dt\ge mZ/3.
\]
Indeed if the level set $l=a$ has positive length, division by $\delta$ and dominated convergence give limiting average gap at least $m/2$, because this level interval contains $b$ and begins at or above $a$. Otherwise the support shrinks to $b$ by monotonicity.

Let $h_\pm(x)$ be the right endpoint of the interval of local $t$ with $l(t)\pm d(t)<x$, using the left endpoint of the working band for an empty interval. For almost every $x$ in $I=(a-\delta,a+\delta)$, $h_+\le h\le h_-$ by inversion. All three levels lie within $O(G)$ of $b$ whenever either change is nonzero, since the crossed $t$ lie in the support of $d$. Fubini gives
\[
 \int_I(h-h_+)\,dx=\int_I(h_--h)\,dx=Z,\qquad
 \int_I\int_{h_+(x)}^{h(x)} t\,dt\,dx=\int t d(t)\,dt. \tag{F.43}
\]
These formulas use strict comparisons only off the null graphs of the price levels in the product.

\paragraph{The change.}
Take the equal mixture of the two labelings, in sum units. Physical bidder one reports $(x,y)$ and physical bidder two reports $(t,r)$. The sum of the two old indirect utilities is the maximum of all pairs of their original affine options at the given rival report. A single first award means one copy of $X$ and a double first award means two copies of $X$. Write $R=c_0-b$, $\eta=8G$, $W=R-12G$. On physical bidder one, against $(t,r)$ with $d(t)>0$ and $r<c_0-t$, increase the price of the first singleton of label $j$ paired with empty, and of the two first singletons paired together, by $d(t)$. Preserve all other pairs and add the tilted option with utility
\[
             x-l(t)+\beta_t(y-w_t),\qquad \beta_t=d(t)/\eta . \tag{F.44}
\]
The new first-singleton option paired with empty has effective price increase $\min(d(t),\beta_t(w_t-y))$. On physical bidder two against $(x,y)$ with $x\in I$, alter only the price of the two first singletons paired together, originally $h(x)+l(x)$, as follows.
\begin{enumerate}
\item At $y<W$ replace $h(x)$ by $h_+^*(x)=\min(h(x),\max(a,h_+(x)))$.
\item At $W\le y<c_0-x$ replace $h(x)$ by $h_-(x)$.
\end{enumerate}
No other changes are made. In the first part the lost crossings have area at most $\int_{t\le a}d(t)\,dt\le m^2Z$ on taking $\delta$ small enough. This follows by the same level-set argument as before. In either menu the resulting maximum is convex with slopes in $[0,2]^2$, and its value at the origin is zero. The changes are measurable by monotonicity and section integration. We verify capacity in sum units and divide by two for implementation.

\paragraph{First awards.}
Consider first the change to bidder one. When $x>h(t)$ both components already gave $X$. At $x<h(t)$ an award of two first units can become new only if the old menu gave at most one. If $y\ge w_t$ the tilted option weakly improves the old single-first plane, so this cannot arise by replacing that plane. If $y<w_t$, the paired bundle of $i$ with first singleton of $j$ loses against the tilted option since
$c_0-x-y>w_t-y\ge\beta_t(w_t-y)$. The other pairing of one first singleton with one bundle is no better, since the first price of $i$ is no lower and the bundle price of $j$ no lower. In this lower region the pair of two bundles cannot win since both bundle utilities are negative, and the two increased-price first singletons together lose to the increased-price single award. Thus there is no such new award.

A new single first award from zero must be from the tilt at $y>w_t$. Indeed the original winning option would otherwise be retained. It requires
\[
 x>l(t)-\beta_t(y-w_t),\qquad x+y\le c_0.
\]
For the latter inequality note first that $x$ is arbitrarily close to $A$ as $b\downarrow A,\delta\downarrow0$ since $x\le l(t)$ under the old no-first outcome. As $B_i$ is at least $U_i$ plus a fixed positive margin, $x>C_i-B_i$. An old failure to take $X$ therefore gives the claimed sum bound. Now $y-w_t\le (h(t)-l(t))/(1-\beta_t)<4G$, and $x>l(t)-d(t)$. Thus $x\in I$, $W<y<c_0-x$ and $t<h_-(x)$. Bidder two cannot give two first units. Indeed the modified price excludes the double first singleton by comparison with the $j$ singleton, and the bundles have negative utility because $t+r<c_0$. Each paired first-singleton and bundle also loses to a single first award since $l(x)\le h(x)$. So these awards are feasible.

A new first award of bidder two under the low strip requires $h_+^*(x)<t<h(x)$ and can add at most one unit since $t>a\ge l(x)$, where $x<b$ gives $l(x)\le l(b)=a$. By the choice of $h_+$ and inversion, $l(t)<x<l(t)+d(t)$, with $h(t)>x$ since $t>l(x)$. At $y<W$ we have $y<w_t-\eta$ and $x+y<c_0$. Thus when $t+r<c_0$ the first bidder gives neither first singleton, any pairing with a bundle loses since $c_0-x-y>10G$ while the cheaper first surplus is less than $\delta$, and the tilted option is no better than the increased first price. When $t+r>c_0$, the price of $j$ is at least $A$ plus a fixed positive margin and the price of $i$ is at least $h(t)$, so no first award occurs either.

\paragraph{Second awards.}
Whenever the old winning pair is among those increased in price, giving $Y$ twice cannot be new because one may retain one of the old first singletons and pair it with the other component's chosen option containing $Y$. This unchanged alternative strictly beats a proposed double second award, off original ties. The new tilt alone gives at most one second unit. For the first bidder's old single award the coordinate $x$ lies between $l(t)$ and $h(t)$, hence is local. Both opposing singleton prices for $Y$ exceed $r<U_i$, and the old single award excluded a bundle in one component. Thus there was at least one spare second unit. For an old double first award, any new second demand by an unchanged option requires $y\ge w_t-d(t)$ since both second upgrades are at least $w_t$ and the price increase is only $d(t)$. The tilted option can introduce second demand only at $y\ge w_t-\eta$, as it loses to the raised single award below that level. In either case $x>A$, $y>U_i-\sigma$ for sufficiently small windows. Since $r<c_0-t<U_i\le U_j$, (F.41) prevents the opposing second singleton in label $j$. Both opposing bundles are excluded by the original double first award. Thus at least one second unit is free. For bidder two the low change adds no second award and the high change can add only at $t\ge h(x)>A$, $r>c_0-h(x)-(h_-(x)-h(x))$. Here $r>U_i-\sigma$ for small windows and $y<c_0-x<U_i\le U_j$. Again (F.41) and the two old first awards leave one unit spare. If both bidders face a change and each adds second demand, both first coordinates are local and both rival second values are below $U_i$. Neither side can originally have a second singleton, and when both old selections are the altered pairs they give no second awards. In the sole other case involving the new tilt, $x+y<c_0$ and $t+r<c_0$, so neither side originally has a bundle either. Thus capacity holds.

\paragraph{Revenue.}
For bidder one, write $d=d(t)$, $h=h(t)$ and $l=l(t)$ on a modified slice. The right edge loses at most $dw_t$ and the top edge cannot lose. The interior loses at least $d$ per unit area on
\[
 \{x>l+d,\ y<w_t-\eta\}
 \quad\text{and}\quad
 \{x>h+d,\ w_t-\eta<y<w_t-d\}.
\]
In the first region the tilt is dominated. Giving up the $j$ first singleton loses at least $d$ since $x>l+d$, the second singleton has negative surplus, and the second upgrade exceeds $y$ by at least $\eta$. Keeping the $j$ first singleton while adding $Y$ in $i$ also loses at least $d$, since $w_t-y>\eta>d$ and the second singleton price has a fixed margin above $U_i$. In the second region both first singletons win before the change. Dropping either or upgrading either loses at least $d$, and the tilt trails the original double first option by at least $x-h>d$. A positive utility gain requires the tilt, $y>w_t$ and $x< h(t)$, with $x>l(t)-\beta_t(y-w_t)$ and $x+y<c_0+\beta_t(y-w_t)$ by comparison with the bundle paired with the first singleton of $j$. Together these give $(1-2\beta_t)(y-w_t)<h(t)-l(t)$. Thus both widths are $O(G)$ and the gain is $O(d)$. The two displayed interior rectangles have total area
\[
 (1-l-d)(w_t-\eta)+(1-h-d)(\eta-d)
  =(1-l)w_t-(h-l)\eta-d(w_t+1-h-d).
\]
Formula (F.4) therefore bounds the cost by
\[
 d\big[(3l-2)w_t+O(G^2+\delta)\big].
\]
After integrating over $r<c_0-t$, this is at most $d[(3l-2)R^2+O((b-A)G+G^2+\delta)]$.

The reverse price increase has cost per unit at most $O(b-A+G)$ since on the right edge the old two-first region has height $c_0-h(x)$, and at an intermediate upper price $v$ the paired option still wins throughout $t>v,\ r<c_0-v$. Indeed it beats the $j$ singleton and its margin against a pair containing a bundle follows from $C_i=c_0$, $C_j\ge c_0$, $l(x)\le h(x)\le v$. Both second singletons have negative surplus on this rectangle. Thus the edge cost less three times the area reduction is at most $c_0-h(x)-3(1-v)(c_0-v)=O(b-A+G)$. Integrating over a $y$ interval of length $O(G)$ and using the crossing identity gives cost $O((b-A+G)GZ)$. For the reverse cut, at each intermediate upper price $v$ the gain rate is at least $(3v-2)(c_0-h(x))$ by (F.4), since the winning region starts only above $t=v$ and fills the right edge up to $c_0-h(x)$. At each height its horizontal section reaches the right edge whenever it has positive length, because two is the largest first slope. Any further right-edge heights therefore contribute nonnegatively as well. Upon integration over $y<W$ and then $x$, Fubini bounds the gain from below by
\[
                  R^2\int(3t-2)d(t)\,dt-O(((b-A)G+G^2+m^2)Z).
\]
Since $R\to U_i>0$, $G=K_1m$ and $\delta<m^2$, the net gain in sum units is bounded below by
\[
      3R^2\int g(t)d(t)\,dt-o(mZ)
           \ \ge\ R^2mZ-o(mZ)>0. \tag{F.45}
\]
The edge computations use (F.4) on finite maxima of planes. Thus price-level derivatives hold almost everywhere and integrate by Lipschitz continuity. The usual simultaneous repair and division by two give an actual improvement, contradicting optimality.
\end{proof}

A failure of the local identity, which is assumed in the next corollary, is excluded later by Corollary~\ref{F:identityproved}. 

\begin{fcorollary}\label{F:onlyhigh}
If the local identity fails for either physical good, some distant cluster for that good has $k_*>2/3$.
\end{fcorollary}
\begin{proof}
Otherwise Theorem~\ref{F:direction} gives one order $i$ with a drop, an equality cluster in that order and $q_j(s)\le s\le q_i(s)$ locally. Corollary~\ref{F:leftover} gives $U_i\le U_j$. Theorem~\ref{F:tiltclose} then proves the local identity, a contradiction.
\end{proof}

\subsection{A variable bundle price when the two heights differ}\label{F:s30}
The premise that local identity fails is excluded later by Corollary~\ref{F:identityproved}. The next comparison no longer requires a cluster with upgrade $A$. We use it when the lower first schedule belongs to a bidder whose distant prices stay high. The oscillation test below permits jumps and constant intervals in either schedule.

\begin{ftheorem}\label{F:movingwindow}
Suppose $U_i<U_j$ and $\mathcal D_j$ is empty. Then locally $q_j\le {\rm id}\le q_i$ and both schedules satisfy
\[
                       q_s(t)-t=o(t-A)\qquad(t\downarrow A).
\]
If local identity fails there exist $b\downarrow A$, $g=b-q_j(b)>0$, and a fixed $K>0$ with
\[
 \liminf_{b\downarrow A\ \text{along these levels}}
     \frac{b-A}{g}\left[H_i((b+Kg)+)-H_i((b-Kg)-)\right]>0 .
\]
In particular a locally Lipschitz $H_i$ with a common Lipschitz constant on an initial right interval forces local identity.
\end{ftheorem}
\begin{proof}
If $q_j(t)>t$ arbitrarily close to $A$, Theorem~\ref{F:bothX} with labels exchanged contradicts emptiness of $\mathcal D_j$. Inversion gives the other ordering. Write $l=q_j$, $h=q_i$, $c_0=A+U_i$. By absence of a drop in $j$ and (F.1), for some $\sigma>0$,
\[
              B_j(x,y)\ge U_j+\sigma\qquad(x>A,\ y>U_i-\sigma).
\]
Thus for some $\kappa>0$ and local $t>A$,
\[
       t+r<c_0+\kappa\quad\Longrightarrow\quad
         P_i(t,r)=h(t),\qquad C_i(t,r)=H_i(t).
\]
Indeed take $\kappa$ sufficiently small relative to $U_j-U_i$, the margins in (F.1) and $A-U_i$. Apply (F.6), then (F.9) with $J=0$ by $H_j\ge A+U_j$, and $E\le U_i-\sigma$. On this region $P_j\ge l(t)$ and $C_j\ge A+U_j$, and both menus are discounted.

\paragraph{The windows.}
Write $s=b-A$, $g=b-l(b)>0$, $t_0=b-g/4$, $m=b-g/2$, $I=(l(t_0),m)$ and $J=\{t>t_0:l(t)<m\}$. Choose $b\downarrow A$ so that $I,J$ and the values of $l,h$ there lie within $K_0g$ of $b$ for a fixed $K_0$. Indeed if $\limsup g/s>0$ choose $g$ comparable to $s$ and apply Corollary~\ref{cor:twosided} as in Theorem~\ref{F:tiltclose}. Otherwise $v-l(v)=o(v-A)$, and we choose $b$ so that
\[
            \sup_{A<v\le b+12g}(v-l(v))\le2g .
\]
If this fails throughout a short interval, start at a point there with positive gap and repeatedly move to a point, possibly earlier, with gap more than doubled and with rightward movement at most 12 times the current gap. The distance above $A$ after each step is at most the starting distance plus 24 times the gap just before the step, by the geometric sum. Where all gaps are less than $1/50$ of distance above $A$, the iteration therefore stays within twice its starting distance. Unbounded doubling is impossible. Now $l(b+3g)\ge b+g$, so $J$ ends by $b+3g$, and $h(v)\le b+6g$ for $v\in I\cup J$ by inversion using $l(b+5g)\ge b+3g$. Lower bounds follow from the supremum and $h\ge{\rm id}$.

For $K>K_0+2$ sufficiently large let $c_-,c_+$ be the extreme one-sided limits of $H_i$ in the window $(b-Kg,b+Kg)\cap(A,1)$, using $c_0$ at the left endpoint $A$. Write $\omega=c_+-c_-$. We will rule out any such sequence satisfying $s\omega=o(g)$. This excludes $g$ comparable to $s$ since $\omega\to0$. Once $t-l(t)=o(t-A)$, inversion gives the same conclusion for $h(t)-t$ by testing any $v=A+(1+\epsilon)(t-A)$ with $l(v)>t$. Thus the windows in the remaining case lie strictly above $A$, and the asserted positive lower limit follows by passing to a subsequence if necessary.

Suppose then $s\omega=o(g)$. Choose $\eta>0$ with
\[
              g+\omega=o(\eta),\qquad s\eta=o(g),\qquad \eta=o(1)
\]
for example $\eta=\sqrt{(g+\omega)g/s}$. Let $R=c_--b$, $W=R-3\eta$. As before all estimates have fixed implied constants. With $d_0(t)=m-l(t)$ on $J$ we have
\[
 Z=\int_Jd_0(t)\,dt=\int_I(h(x)-t_0)\,dx,\qquad
                  g^2/8\le Z=O(g^2).
\]
The integrals describe $t>t_0$, $l(t)<x<m$, and the interval $(t_0,b)$ gives the lower bound.

\paragraph{The first physical bidder.}
Use sum units in the mixture of the two labelings with the same report notation as Theorem~\ref{F:tiltclose}. Against $(t,r)$ with $t\in J$, $t+r<c_+$, let $p=P_j(t,r)$, $P=h(t)$, $w=H_i(t)-P$. Change only if $p<m$. Then $p<P$ since $P\ge t>t_0$. Write $d=m-p\le d_0(t)$ and $\beta=d/\eta$. On the lower region $t+r<c_-$ let $\zeta=0$, $v=w$. On the upper region $c_-\le t+r<c_+$ let
\[
                     \zeta=\beta(P-p),\qquad v=H_i(t)-p .
\]
In both cases add $\zeta$ to the prices of every pair with $X$ in component $j$. In place of the resulting $j$ first singleton paired with empty and the two first singletons together, use the following three planes.
\[
              x-m,\qquad 2x-m-P,\qquad x-p+\beta(y-v).
\]
Here $\zeta=o(d)$, and the tilted plane has second slope in $[0,1]$. All other pairs are kept with the stated surcharge. These are normalized convex utilities after division by two.

There is no new double first award. Indeed the surcharge alone can only decrease first awards. For $x<P$ the changed double first plane loses to the changed single. The $i$ bundle paired with the $j$ singleton has advantage over the tilted option equal to
\[
              x-P+(1-\beta)(y-w)
\]
because $\beta(v-w)=\zeta$. This is negative for $y<w$. At $y\ge w$ the tilted option weakly improves the surcharged $j$ singleton. The other pairing of a bundle with a first singleton loses to the $j$ bundle alone when $x<P$. If $y<w$, both bundles have negative surplus there. If $x>P$ the original menus already give two first units. These comparisons cover every switch since all the options apart from the two specified pairs remain available after the surcharge.

A new single first award from zero requires the tilt to win with $x<p$, $y>v$. On the upper region this cannot happen since the $i$ bundle alone beats the tilt by $(1-\beta)(y-v)$. On the lower region comparison with empty and the $i$ bundle gives
\[
       0<y-w\le(P-p)/(1-\beta)=O(g),\qquad
       p-\beta(y-w)<x<p .
\]
Here $p=l(t)$ by (F.6), since $H_i(l(t)+)\ge c_-$. Hence $x>A$ by Corollary~\ref{cor:twosided} and $g/\eta=o(1)$, $|x-b|\le(K_0+1)g$, and $|y-w|=O(g)$. In particular $y>W$.

\paragraph{The second physical bidder.}
For $x\in I$, $y<W$ cut just the $i$ component's first price from $h(x)$ to $t_0$, leaving both other prices unchanged. This preserves discount with the new price below the bundle and creates no second award. Any new first purchase requires
\[
                     t_0<t<h(x),\quad t+r\le H_i(x),
\]
since $t>A$ and the original first upgrade is bounded below $A$ by a fixed margin by (F.1) and the local formula for $C_i$. Thus $t\in J$ and $l(t)<x<m$. The opposing $i$ first singleton has negative surplus as $P\ge t>m$. Both opposing bundles have negative surplus with margin at least $\eta$, and neither second singleton can win. Even paired with a positive $j$ first surplus of size at most $d_0(t)$ a bundle loses. When $p<m$ the new single price $m$ and the tilt exclude the remaining first option because $y<v-\eta$. If $p\ge m$ no change was needed. Hence this cut is feasible.

To supply the first unit in the tilt on the lower region, choose a fixed $K_2$ sufficiently large and set $\rho=K_2g^2/\eta$. On $|x-b|\le(K_0+1)g$, $x>A$, $|y-R|\le K_2(g+\omega)$, let
\[
             u(x)=\sup\big(\{h(x)\}\cup\{t\in J:l(t)<x+\rho\}\big).
\]
In the $i$ component raise the first price from $h(x)$ to $u(x)$ and raise its bundle price by the same amount. This region is disjoint from $y<W$ for small windows. It lies where $x+y<c_0+\kappa$, so the stated $i$ prices apply. The change cannot add either award. It prevents the $i$ first purchase at every possible new single first award above, since $t\le u(x)$, while $t+r<c_-\le H_i(x)$ excludes the bundle. A large enough $K_2$ covers all such awards by the two inequalities on $x,y$ and the choice of $K$. The area integral of $u(x)-h(x)$ in $x$ is $O(g\rho)$. Indeed on levels $t\in J$ crossed, $l(t)\le x+\rho$ by monotonicity while $x\le l(t)$ by inversion. For levels below $t_0$, $x$ lies between $l(t_0+)-\rho$ and $l(t_0+)$, by the same tests, and the additional length in levels is $O(g)$ since $h(x)\ge x$. The reverse rise therefore costs
\[
                   O\big(g\rho(g+\omega)\big)=o(g Z)
\]
by (F.4).

\paragraph{Second supply.}
The surcharge alone removes first demand while leaving the choice between the two no-first options unchanged and the choice between the two first options unchanged. Since the menu was discounted, switching from a first option to a no-first option cannot add a second award. The two subsequently altered pairs, when originally winning after the surcharge, use no second good. A new pair with two second goods is impossible, since keeping the $j$ first singleton and pairing it with the other component's proposed second option beats that pair. The tilt adds at most one second unit. If the old choice after surcharge is the single first award then $p\le x\le P$, so $x$ is local. For new demand from the tilted option with $x<p$ we have already checked locality. In these cases both opposing second singleton prices exceed $r$ by (F.1). The opposing $j$ bundle is excluded by $t+r<c_+$ and the fixed gap for $C_j$, leaving one second unit free. Here we used $t+r<c_0+\kappa$ and chose $\kappa$ smaller than the local second margins. If instead the original double first award is affected then $x>A$ and a new second unit requires $y\ge w-\eta$ since the smaller second upgrade is $w$ and the tilt is dominated below this range. In this case both opposing bundles were excluded by the two original first awards and $B_j(x,y)\ge U_j+\sigma>r$. For clarity, if the tilt beats an unchanged original option while $x>P$, the same $y\ge w-\eta$ bound follows from its comparison with $x-m$. For $p\le x\le P$ the preceding local argument applies in any case. Both changes on physical bidder two can only reduce second awards. This verifies capacity off null sets.

\paragraph{Revenue.}
The first bidder's surcharge costs $O(\zeta)$ per slice and occurs on $r$-length at most $\omega$. Its integrated cost is $O(Zg\omega/\eta)=o(g Z)$. Relative to the surcharged menu put $D=d-\zeta$. Then the tilt is exactly
\[
                      x-(p+\zeta)+\beta(y-w).
\]
First add this tilt to the surcharged utility. Any positive utility increment has both widths $O(g)$ by comparing with empty and the $i$ bundle paired with the surcharged $j$ first singleton. In fact $y>w$, $x>p+\zeta-\beta(y-w)$ and $x+y<H_i(t)+\beta(y-w)$, so $(1-2\beta)(y-w)<P-p-\zeta$. Its height is $O(d)$ there. Thus by (F.4) this initial step costs at most $O(dg^2)$.

Now increase the two specified prices together by $D$ while retaining the tilt. At a price increment $0<z<D$ the two raised planes, before taking the maximum with the tilt, give a right edge loss rate at most $w-z$ for the double first award. At that edge the $i$ bundle paired with the surcharged $j$ first singleton beats the double first plane above $w-z$, since its advantage is $y-w+z$. The single first plane and tilt cannot win on this edge since $P$ stays bounded away from one and $\beta=o(1)$. For $y<w-\eta$, the union of the two affected cells contains every $x>p+\zeta+z$. Indeed the $j$ first surplus before the increment exceeds $z$, replacing the $j$ singleton with its bundle loses at least $\eta$, and switching the $i$ choice to contain the second item also loses at least $\eta$ by the upgrade and singleton margins. The tilt cannot win either. On the remaining interval of heights from $w-\eta$ to $w-z$ the double first award wins for $x>P+z$. Thus the loss rate net of the interior term is at most
\[
       (3(p+\zeta+z)-2)(w-z)+3(P-p-\zeta)\eta .
\]
On the lower strip $p=l(t)$ and $D=d_0(t)$, while on the upper strip $D\le d_0(t)$ and the strip width is at most $\omega$. In either region $w=R+O(g+\omega)$ and $c_+-t=R+O(g+\omega)$. Integrating and using $p+\zeta+z\le m$ bounds total forward cost by
\[
                     (3m-2) R^2 Z+o(g Z),
\]
since $s(g+\omega)=o(g)$ and $g\eta=o(g)$. On the reverse low strip the $i$ component's first price cut gains at rate $(3v-2)(H_i(x)-v)$ at level $v\in(t_0,h(x))$ by the discounted polynomial. Hence total reverse gain before the upper correction is at least
\[
       (3t_0-2)W(R-O(g)) Z\ \ge\ (3t_0-2)R^2 Z-o(g Z)
\]
since $s\eta=o(g)$. The difference is at least $3gR^2 Z/4-o(g Z)>0$. Simultaneous repair and division by two contradict optimality.
\end{proof}

\subsection{A necessary sequence of short constant intervals and large jumps}\label{F:s31}
The premise that local identity fails is excluded later by Corollary~\ref{F:identityproved}. We can replace the oscillation test by an actual jump at a specified price. The estimate obtained is of second order. To prove this we match the leading revenue terms separately at each crossed level.

\begin{ftheorem}\label{F:stair}
Suppose $U_i<U_j$ and $\mathcal D_j$ is empty. In the notation of Theorem~\ref{F:movingwindow}, for both orders
\[
                   q_s(t)-t=o((t-A)^2) \qquad(t\downarrow A). \tag{F.46}
\]
If the local identity fails, there are arbitrarily close levels $b>A$, with $s=b-A$, $g=b-l(b)>0$, having the following property. Up to null sets the interval $(b-g/4,b)$ is covered by finitely many constant intervals of $l$. Each full constant interval meeting that open interval in positive length has length at most $Csg$, and at each distinct value $a$ of these intervals one has
\[
                    H_i(a+)-H_i(a-)\ge c g/s . \tag{F.47}
\]
The constants $c,C>0$ are independent of the selected levels. Consequently continuity of $H_i$ on an initial interval, or absence of constant intervals of $q_j$ there, suffices for local identity under these hypotheses.
\end{ftheorem}

\begin{proof}
Write $F=H_i$ locally in this proof, and keep $h=q_i$, $l=q_j$. Theorem~\ref{F:movingwindow} gives $v-l(v)=o(v-A)$ and local ordering. We use all sufficiently near levels $b$ with $g>0$ and
\[
                 \sup_{A<v\le b+12g}(v-l(v))\le2g . \tag{F.48}
\]
Their existence in case of discrepancy follows by the same doubling argument. All implied constants are uniform along these levels. In particular $l(t),h(t)=b+O(g)$ for $|t-b|\le 4g$, using (F.48) and inversion as before.

Fix $b-g/4<u<b$ and put $a=l(u)$, so $u-a\ge3g/4$ and $a\ge b-3g$. We exclude two possibilities along sequences of these choices.
\begin{enumerate}
\item $l(t)<a$ for every local $t<u$.
\item The value $a$ has a nontrivial level interval $(d,e)$, ignoring endpoints, and with $N=e-d$, $J=F(a+)-F(a-)$, either $sJ=o(g)$ or $sg=o(N)$.
\end{enumerate}
In the second case $a\le d\le u\le e\le b+3g$ by ordering and (F.48). Also $h(a-)=d$, $h(a+)=e$ by inversion.

In each window take a parameter $\delta>0$ arbitrarily small after fixing the level and its interval. All errors vanishing with $\delta$ can therefore be made smaller than any prescribed positive multiple of $g$ for the given window. Use the physical bidders of Theorem~\ref{F:movingwindow}. In particular whenever $z>A$ is local and $z+v<c_0+\kappa$, we know $P_i(z,v)=h(z)$, $C_i(z,v)=F(z)$, both second prices have a fixed margin above $U_i$, and the other bundle price is at least $A+U_j$.

\paragraph{The crossed prices.}
For case 1 restrict the levels $t$ to the local band, setting $d_t=0$ outside it. Take $I=(a-\delta,a)$ and
\[
 d_t=\max\{0,\min(l(t)-a+\delta,a-l(t))\}.
\]
The levels $t$ with $d_t>0$ tend uniformly to $u$ from below by the strict approach and left continuity. Put $m_t=l(t)+d_t$ and $Z=\int d_t\,dt>0$. As in (F.43), $m_t$ and $l(t)-\alpha d_t$ are nondecreasing for every $0\le\alpha\le1$. For $x\in I$ the cut from $h(x)$ to the inverse endpoint for $m_t<x$ crosses precisely the levels with $l(t)<x<m_t$ almost everywhere. The integrated cut length is $Z$. Choose common bounds $c_-,c_+$ for $F$ on $I$ tending to $F(a-)$, with $c_+-c_-<g^2$. Take $\eta=g/\sqrt{s}$.

For case 2 put $t_0=e-\min(N/2,g/4)$ and $T=(t_0,e)$. Then $t-a\ge g/2$ on $T$ and $|T|$ is bounded below by a fixed positive multiple of $N$. Take $I=(a,a+\delta)$, $m_t=a+\delta$, $d_t=\delta$ on $T$, and $Z=\delta|T|$. Set $d_t=0$ off $T$. For $x\in I$, $h(x)\to e$ from above or equals $e$. The extra length above $e$ contributes $o_\delta(Z)$ in crossed area. Take $c_-=F(a-)-\delta$ and $c_+$ an upper bound for $F$ on $I$ tending to $F(a+)$.
\begin{itemize}
\item If $sJ=o(g)$ take $\eta=\sqrt{(g+J)g/s}$. Then $J=o(\eta)$.
\item Otherwise use $sg=o(N)$ and take $\eta=\sqrt{(g+g^2/N)g/s}$. Then $g^2/N=o(\eta)$, since $sg=o(N)$.
\end{itemize}
In every case $g=o(\eta)$, $s\eta=o(g)$ and $\eta=o(1)$.

\paragraph{First bidder and low reverse cut.}
Against levels $t$ with $d_t>0$ and $t+r<c_+$, use the comparison in Theorem~\ref{F:movingwindow} with target $m_t$ and with $w_t=F(t)-h(t)$. As there, set $p=P_j(t,r)$, $P=h(t)$, and change only when $p<m_t$, using $\beta=(m_t-p)/\eta$. Then $p\ge l(t)$ and $P\ge t>m_t$. Use the lower rule when $t+r<c_-$ and the surcharged rule above it. There is one exception. In case 2 with $sg=o(N)$ and the second choice of $\eta$, use the lower rule everywhere that $t+r<F(a+)$, and use a direct joint rise of the $j$ first and bundle prices by $m_t-p$ on $F(a+)\le t+r<c_+$. This last part costs $o_\delta(Z)$ and adds no awards. On every use of the lower rule $p=l(t)$ by (F.6). When used, the surcharge costs $O(Z g(c_+-c_-)/\eta)=o(gZ)$ by choice of $\eta$ and $\delta$.

In case 1 take
\[
       W=F(u-)-b-3\eta .
\]
For $x\in I$, $y<W$, make the indicated inverse cut in the $i$ first price. In case 2 put $W(t)=F(t)-b-3\eta$ on $T$. For each $x\in I$ and each $y$ for which $\{t\in T:y<W(t)\}$ has positive length, cut $h(x)$ in the $i$ component to the lower endpoint of this set. This is a suffix interval by monotonicity of $F$. Thus at almost every $t\in T$ the cut crosses $t$ precisely on $y<W(t)$. These cuts take place in the band $x+y<c_0+\kappa$, keep both other prices fixed, and preserve discount since the old discount has a fixed positive margin. For the excess levels $e<t<\sup_{x\in I}h(x)$ in case 2, whenever $t+r<c_+$ raise the $j$ first price to at least $a+\delta$ with the same rise of its bundle price. This is at most $\delta$ since $l(t)\ge a$. It costs $o_\delta(Z)$.

As in Theorem~\ref{F:movingwindow}, every added reverse first award requires $t+r\le F(x)\le c_+$, since the original $i$ upgrade for adding the first good is uniformly below $A$. At every ordinary crossing $l(t)<x<m_t$ and $y<w_t-\eta$ for small windows. In case 1 use convergence from the left at $u$, in case 2 use $h(t)=b+O(g)$. Thus the opposite menu cannot sell the first good. At the excess levels in case 2 the same is true by the joint rise and $x+y<F(t)$, since $t>e$ and $y<W(v)$ for some $v<e$. As usual, strict tests suffice off null sets.

\paragraph{Clearing the extra award from the tilt.}
Only the lower rule can add a first unit. Its new first awards satisfy, with a uniform constant $K_2$,
\[
    l(t)-\alpha d_t<x<l(t),\qquad
    |x+y-F(t)|\le K_2g,\qquad
    \alpha=K_2g/\eta=o(1).
\]
This is the comparison with empty and the $i$ bundle in Theorem~\ref{F:movingwindow}. All such $x$ are local and $x>A$ for small $\delta$. The second supply check of Theorem~\ref{F:movingwindow} still applies at these reports. The reverse changes add no second purchases. The following corrections ensure that the opposite menu gives at most one first unit.

In case 1 the added awards have $x\in I$ and $y>W$. Raise the opposite $i$ first price to the inverse endpoint for $l(t)-\alpha d_t<x$ with an equal rise of its bundle price, using only the indicated strip $|x+y-F(u-)|\le (K_2+1)g$. Its original prices there are $h(x),F(x)$ for the first singleton and bundle, and $t+r<c_-\le F(x)$. The integrated first-price increase in $x$ is $\alpha Z$ by (F.43) with the scaled tent. Its cost is $O(g\alpha Z)=o(gZ)$.

In case 2 the added awards have $a-\alpha\delta<x<a$, outside the reverse cut. Against such $(x,y)$ write $p_0=P_j(x,y)$ and retain only $y$ for which some positive length of $t\in T$ satisfies $|x+y-F(t)|\le K_2g$. Denote the essential upper endpoint of these $t$ by $v_*$. Whenever $p_0<v$ for a regular local $v$, (F.3) gives
\[
             x+y\le F(v+).
\]
For clarity, if $x+y>F(v+)$, take pure $i$ menus just above $v$ with bundle below $x+y$ and first upgrade below $A<x$. Formula (F.3) gives $p_0\ge v$, a contradiction. This argument uses only (F.3) and the local discount margin. Hence for every $p_0<v<v_*$,
\[
             F(v+)-K_2g\le x+y\le F(v+),
\]
by choosing eligible $t>v$.

We can raise the $j$ first price to at least $v_*$, with the same rise of its bundle price, whenever this correction is specified below. Throughout the correction region $x\to A$, $y\to U_i$, and the reverse menu is discounted with first price between $A$ and $b+O(g)$ whenever a change is needed. The joint rise keeps the second upgrade fixed and raises the first upgrade, so it stays canonical and discounted and adds no award of either good. By (F.4) it costs $O(1)$ per unit of price. The correction is disjoint from the other reverse modifications.

If $p_0\ge d$, make this $j$ correction. Its bundle price before the change is at least $A+U_j>c_+$ for sufficiently small windows, so the first good is not sold in component $j$ at the levels $t\le v_*$ under consideration. The cost is at most $O(\alpha\delta Ng)$, by integrating at each crossed $v\in(d,e)$ over the displayed $y$ interval. If $p_0<d$ and the surcharged rule is used on the upper region, raise the $i$ first price to at least $e$ with equal bundle rise. Here $t+r<c_-$ at the new awards, and $F(x)\ge c_-$ for $x\in(a-\alpha\delta,a)$ on choosing $\delta$ small and, if necessary, lowering $c_-$ to the left infimum on $(a-\delta,a)$. This adjustment adds an arbitrarily small width to the surcharge region. The $y$ interval is within $K_2g$ of $F(d+)-x$, and $h(x)\to d$, so this costs $O(\alpha\delta Ng)$ also. Since $\alpha\to0$ and $\delta N=O(Z)$, both costs are $o(gZ)$. Finally in the version with $sg=o(N)$, use the $j$ rise even if $p_0<d$. The levels below $d$ have total length $O(g)$ since $p_0\ge l(x)\ge b-O(g)$ by (F.48). Their extra cost $O(\alpha\delta g^2)$ is $o(gZ)$ by $g^2/N=o(\eta)$. All these joint increases only remove awards. This proves simultaneous feasibility.

\paragraph{Matching the revenue terms.}
Use $R_0=F(a-)-b$ in case 1, $R_0=F(a+)-b$ in case 2. In case 1 write $W(t)=W$. The reverse cut at price $t$ earns $(3t-2)(F(x)-t)$ per unit. For ordinary crossings $F(x)-t=R_0+O(g)$ by choosing $\delta$ small for the relevant one-sided limit. Its integrated gain is therefore at least
\[
           \int d_t(3t-2)R_0 W(t)\,dt-o(gZ).
\]
For the opposite direction, the price-increment bound of Theorem~\ref{F:movingwindow} uses $w_t$ on the individual slice and hence requires no bound on its oscillation. More explicitly, apart from the already charged costs, its integrated upper bound per $(t,r)$ is
\[
             d_t\big[(3m_t-2)w_t+O(g\eta+g^2)\big] .
\]
Here the tilt alone costs $O(d_t g^2)$, and on the two raised cells the end of the short vertical integration interval is $w_t$ minus the current increment. Since $c_+-t=R_0+O(g)$ up to an arbitrarily small one-sided error and $w_t=W(t)+O(\eta)$, the total cost is at most
\[
           \int d_t(3m_t-2)R_0 W(t)\,dt+o(gZ).
\]
In these bounds $s\eta=o(g)$, and we take all $o_\delta(Z)$ errors smaller than $g^2Z$ by the final choice of $\delta$. In case 1 $t-m_t\ge g/2$ for sufficiently small $\delta$, and in case 2 $t-m_t\ge g/3$. Both $R_0$ and $W(t)$ tend uniformly to $U_i>0$. This gives a strict improvement after repair, a contradiction.

\paragraph{Counting jumps.}
The exclusions hold uniformly in every sufficiently near window satisfying (F.48), since otherwise one could take a violating sequence. Thus each $u$ as above has a nontrivial level interval with $N\le Csg$ and $J\ge c g/s$. There are only finitely many such levels in the window by bounded variation. At least $1/(4Cs)$ are needed to cover the indicated interval. Their jumps sum to at least $cg/(4Cs^2)$ but at most the oscillation of $F$ between $b-4g$ and $b+4g$, which tends to zero. Hence $g=o(s^2)$ on these windows.

To pass to all levels, start with any positive gap near $A$ and run the doubling argument until (F.48) holds. The terminal distance above $A$ is at most twice the starting distance by the small first-order bound, and the terminal gap is no smaller than the starting one. This proves the second-order estimate for $l$. Inversion then gives the estimate for $h$, by testing $l$ at $t+\epsilon(t-A)^2$ for arbitrary $\epsilon>0$. The final assertions follow immediately.
\end{proof}

\subsection{Propagation of higher upgrades toward the axis}\label{F:s32}

The next comparison carries a high upgrade to earlier reports at the same first coordinate, or locates a strict premium for the other bidder. The latter alternative requires a specific change of purchase as the second value rises.

\begin{ftheorem}\label{F:verticalhigh}
Fix almost any $(t,r')$ with $t>A$, a discounted menu $(P',B',C')$, $B'<A$ and $k'=C'-B'>A$. Write $\ell'=C'-P'$ and $h'=h(B')$ as in Theorem~\ref{F:highcommon}. At least one of the following holds.
\begin{enumerate}
\item There is positive area of reverse menus with
\[
 x>P'+h'/2,\qquad y<\ell',\qquad
 p<t,\qquad r'-D>t-p,\qquad S-D>t.
\]
In particular $S>p+D$.
\item Almost every $0<r<r'$ has
\[
 P_i(t,r)\le P'+h'/2,\qquad k=C_i(t,r)-B_i(t,r)\ge k'.
\]
On earlier discounted menus one also has
\[
 B\le\max\{1/2,B'+(P-P')_+\}.
\]
Whenever $k>k'$, $B_i(t,r)\le B'$ and $C_i(t,r)-P_i(t,r)\le B'$. If $B'\le109/192$, every discounted menu on this interval has $k=k'$ almost everywhere.
\end{enumerate}
The first alternative is impossible if $P'+h'/2\ge1$.
\end{ftheorem}
\begin{proof}
At $(t,r')$ the forward bidder gets $Y$ at every $y>B'$ and gets the bundle at $x>k',\ y>B'$. At all earlier levels $r<r'$, a reverse purchase containing $Y$ is still impossible on the former region, by monotonicity in the reverse buyer's own second value. No reverse purchase at all is possible on the latter region, by monotonicity of the utility. These statements also apply on the entire original bundle region at $r'$ for the prohibition of any reverse purchase.

Suppose alternative 1 fails. If the earlier $P>P'+h'/2$, cut it to $P'+h'/2$ at fixed $B,C$. The crossed-price formula in Theorem~\ref{F:thm:newrange} gives strictly positive gain and the only new awards are first singletons at $x>P'+h'/2$. At $r'$ the forward bidder gets $X$ there, so a reverse bundle at $r$ is excluded by its persistence at $r'$. A conflicting first singleton at $r$ requires $p<t$. At $r'$ the reverse buyer must then buy $Y$ alone, which forces $y<\ell'$ and exactly the remaining inequalities of alternative 1. This is impossible. Here and below ties are discarded on regular sections. Also $B\le A$ for almost every earlier report by the reserve and the monotonicity of $\max(A,B)$ up to $r'\le A$.

\paragraph{Separation of the upgrade levels.}
The positive-area contacts of Theorem~\ref{F:highcommon} at $r'$ have $x$ arbitrarily close to $k'$ from below, $y>B'+h'$ and $p<t$. At every earlier report, the reverse buyer on these contacts can only buy $X$. A premium with $k<k'$ would give $X$ at all $x>k$, which is impossible. Any menu with $k<k'$ must therefore be discounted and satisfy
\[
                     C\ge k'+B'+h'.
\]
Indeed at $x>k$ and $x+y>C$ it gives $X$. In particular $B>B'+h'\ge109/192$.

We claim there exists $\rho>0$ such that $k<k'$ implies $k\le k'-\rho$, up to null sets. Otherwise take regular levels with $k\uparrow k'$. Put $\bar P=\max(P,k')$, $\bar B=B-\xi$, $\bar C=k'+\bar B$ for a fixed $0<\xi<\min(h'/4,1/32)$. These menus are legal and discounted, with $\bar C>C'$ and $\bar C-\bar P>\ell'$ since $\bar P\le P'+h'/2$. Every bundle under the new prices was a bundle at $r'$, and every new second singleton has $y>B'$. The first singleton requires $x>\bar P\ge P$, where $X$ was already awarded. Hence the comparison is feasible. Changing $P,k$ to $\bar P,k'$ initially at fixed $B$ costs $O(k'-k)$ by (F.4). At these fixed new $P,k$ the subsequent joint cut in $B,C$ has gain rate
\[
 2B_s-1+(3k'-2)(\bar P-k')+\tfrac32(\bar P-k')^2>1/16
\]
throughout, using $B_s\ge109/192-1/32$. This proves the claim.

On $k<k'$ there is also a uniform gap $\ell\le A-\nu$ for some $\nu>0$. Otherwise $B\to A$, $P-k\to0$ on a sequence of these discounts. Selling separately at $P$ and $(A+\max(B',1/2))/2$ is feasible, since $x>P$ already received $X$ and $Y$ is free above $B'$. The gain has a strictly positive limit by comparison with separate prices $P,A$, a contradiction.

On $k\ge k'$ the second singleton price similarly satisfies $B\le A-\nu$ on reducing $\nu$ if necessary. For discounts with $B\to A$, cut $B,C$ together a small fixed amount keeping $P,k$ fixed. The preceding bundle comparison applies again since $\bar B>B'+h'/2$ for a sufficiently small cut, and the same rate is strictly positive. For premiums put $s=k-P>0$. A joint cut of $B,C$ at fixed $P,s$ adds no first awards and adds second awards only above the new $B$. Its gain rate is
\[
                    2B-1-(3P-2)s-\tfrac32s^2
        \ \ge\ 2B-1-\tfrac32(P-A)(1-P)-\tfrac12(1-P).
\]
Here $s\le1-P$ and the right side is at least $2B-1-1/6$ because $(1-P)(3P/2-1/2)$ decreases from $1/6$ on $[A,1]$. The rate formula follows by differentiating the premium polynomial in Appendix~\ref{app:reserve}. This again gives strict gain near $B=A$.

\paragraph{Crossing a premium menu.}
We now exclude coexistence of the two groups on $(0,r')$. Use the smoothing in the proof of Lemma~\ref{F:floor}. In a crossing pair, denote the high upgrade by subscript 1, the low one by 2, regardless of which second report is earlier. In sum units the plane for $Y$ alone in menu 1 and the bundle in menu 2 has strict cell
\[
     k_2<x<k_1,\qquad m(x)<y<1,\qquad
     m(x)=\max\{B_1+(x-P_1)_+,\, B_2-(x-k_2),\,\ell_2\}.
\]
This follows by individual choice in the two menus. Both reverse evaluations have zero purchases there. A reverse second purchase is excluded by the two sales of $Y$, and $p<t$ is impossible because of the bundle in menu 2.

If $\ell_1\le A$ raise this plane's price slightly. Its gain rate is
$3\int_{k_2}^{k_1}(A-m(x))\,dx>0$.
Indeed $B_1,\ell_2\le A-\nu$, $B_2\le A$ and for $k_2<x<k_1$ one has $\ell_1-(k_1-x)<A$. The right edge cannot lose since the bundle in menu 1 weakly beats its second singleton there.

If $\ell_1>A$ then menu 1 is a premium. Take
\[
                  \tau=\max(k_2,P_1+A-B_1)
\]
and add $\theta(x-\tau)$ to the paired plane, $0<\theta<1$. This remains a legal allocation in sum units. For $x<\tau$ only its old cell can change. For $x>\tau$, a newly winning tilted plane requires
\[
               y\ge B_1+x-P_1-\theta(x-\tau)>A,
\]
by comparison with the first singleton in menu 1 paired with the bundle in menu 2. At $x>k_2$ and $y>A$ menu 2 gives the bundle, so $p\ge t$. Both reverse evaluations have second values at most $A$ and the reverse second price is at least $A$ by the reserve. A reverse bundle is impossible at both evaluations since the forward buyer makes a positive purchase in each original menu, using $y>A>B_1$ in the first. Thus both reverse evaluations are empty on the newly winning region, and the tilt is feasible.

The right edge cannot lose. On the top edge only the old cell need be counted for a lower bound on the directional derivative, since ties can only improve the derivative of a maximum. Thus the gain rate is at least
\[
               3\int_{k_2}^{k_1}(\tau-x)(A-m(x))\,dx>0 .
\]
The two factors have matching signs, with strict positivity on the portion above $\tau$ since $\tau<k_1$. These tests cover even a limiting $k_1=1$. The parameters in both tests range over compact sets with $k_1-k_2\ge\rho$, $B_1,\ell_2\le A-\nu$, $B_2\le A$. At $\ell_1=A$ one may use the tilt with $\tau=k_1$, whose gain is strict on the interior. Continuity by (F.4) and finite subcovers therefore give a uniform positive gain on crossing pairs. As in Lemma~\ref{F:floor}, if coexistence occurred on a positive length of first reports, one could first select uniform positive $\rho,\nu$ and two intervals of different frequencies by countable selection. Crossing pairs of area at least a positive constant times the smoothing scale would contradict the quadratic cost. This works with variable $r'$ by choosing a common rational subinterval strictly inside $(0,r')$ containing the two density points, and using the actual division into groups at a fixed second endpoint $r'$ by Fubini.

For almost every fixed $t$, at almost every choice of $r'$ the earlier levels approaching $r'$ have $k$ arbitrarily close to $k'$ on sets of positive length, by approximate continuity. Thus the high group occurs and the low group is null there.

For an earlier discount with $k\ge k'$ and $B>\max(1/2,B')$, necessarily $\ell\le\ell'$. Otherwise one can cut $B,C$ jointly a little with the positive rate already calculated. All bundles would have been bundles at $r'$ because $k\ge k'$, $C>C'$ and $\ell>\ell'$ persist, and second singletons have $y>B'$. This gives $B\le B'+P-P'$ in that case, proving the additional bound.

Finally if $k>k'$ for a discounted earlier menu then $B+h(B)<B'$ by Theorem~\ref{F:highcommon} and the absence of $p<t$ at $x>k',y>B'$. For a premium $k>k'$ requires $\ell\le B'$ by the premium corner test in Theorem~\ref{F:premcorner}, since both of its contact sets would otherwise be excluded by the bundle at $r'$. These comparisons give the asserted bounds. 
\end{proof}

\begin{fcorollary}\label{F:verticallimit}
Let $(T,R,P_*,B_*,C_*)$ be a drop cluster with $k_*>A$ approached on positive-area sets of discounted menus. Put $h_*=h(B_*)$ and $\ell_*=C_*-P_*$. At least one of the following holds.
\begin{enumerate}
\item For every $e>0$ there is positive area of strict reverse premiums with
\[
 x>P_*+h_*-e,\quad y<\ell_*+e,\quad
 p<T+e,\quad R-D>T-p-e,\quad S-D>T-e .
\]
\item For every sufficiently small $e>0$, a positive length of $t$ within $e$ of $T$ satisfies for almost every $0<r<R-e$
\[
             C_i(t,r)-B_i(t,r)>k_*-e .
\]
If $B_*<109/192$, one can also require $|C_i(t,r)-B_i(t,r)-k_*|<e$ there whenever the earlier menu is discounted.
\end{enumerate}
In particular the second alternative holds if $P_*+h_*>1$.
\end{fcorollary}
\begin{proof}
In Theorem~\ref{F:verticalhigh} one may replace $h'/2$ throughout by $\alpha h'$ for any fixed $0<\alpha<1$, choosing $\xi< (1-\alpha)h'/2$ as well in the separation argument. Take $\alpha=1-1/n$ and positive-area sets of discounted approximants in neighborhoods shrinking to the cluster. If the first alternative of the theorem occurs on positive area for infinitely many $n$, its strict tests imply the first assertion on taking $n$ sufficiently large for each $e$. Otherwise take the remaining sets and project onto $t$ using Fubini. For large $n$, $r'>R-e$ and $|k'-k_*|<e$ throughout. This gives the second assertion, using the final equality in the theorem when $B_*<109/192$.
\end{proof}

\subsection{A second obstruction to propagation}\label{F:s33}

The reverse premium test can be supplemented by a test where the rival reports have a large sum. These two tests may use different sets of reports.

\begin{ftheorem}\label{F:verticalpressure}
Use the notation of Theorem~\ref{F:verticalhigh}. Suppose $k<k'$ on a positive length of earlier levels $r<r'$. In addition to its first alternative, for every $\epsilon>0$ one has positive area with
\[
       x+y>C'+h'-\epsilon,\qquad y<\ell',\qquad D(x,y)<r'.
\]
For $\epsilon<h'$ this forces $x>P'+h'-\epsilon$ and the reverse buyer takes $Y$ alone at $(t,r')$ on these sets. In particular $r'\ge M+\xi$ with a common $\xi>0$.

If the second alternative of Corollary~\ref{F:verticallimit} fails, then for every $\epsilon>0$ there is positive area with
\[
 x+y>C_*+h_*-\epsilon,\quad y<\ell_*+\epsilon,\quad
 D(x,y)<R+\epsilon .
\]
Consequently $R\ge M+\xi$, $\ell_*\ge C_*+h_*-1\ge15/64$ and $Q_h(R+)\ge C_*+h_*-1$, where $Q_h(v)=\es_{D<v}y$.
\end{ftheorem}
\begin{proof}
Assume the proposed set is null for some $0<\epsilon<h'$. Then for almost every $(x,y)$ with
\[
                    x>k',\qquad x+y>C'+h'-\epsilon
\]
the reverse buyer makes no purchase at $(t,r')$, hence none at the earlier second levels. Indeed the forward buyer gets $X$ by discount. Unless both goods are awarded, $x>P'$ and $y<\ell'$, so the only possible positive rival purchase would require $D<r'$ on the excluded set.

Repeat the separation and smoothing argument of Theorem~\ref{F:verticalhigh} without any bound on the earlier $P$. The contacts giving $C\ge C'+h'$ on $k<k'$ do not use such a bound. For $k\uparrow k'$ take the same comparison
\[
 \bar P=\max(P,k'),\quad \bar B=B-\alpha,\quad
                  \bar C=k'+\bar B
\]
with $0<\alpha<\min(\epsilon/2,1/32)$. Thus $\bar C>C'+h'-\epsilon$. The new prices remain canonical since $k'>A$, $\bar B>1/2$ and $\bar P\le1$. Every comparison bundle has $x>k'$ and $x+y>\bar C$, so is now safe by the preceding paragraph. The new second singleton is safe above $B'$ as before. This yields the same uniform separation and the low group's gap below $A$ in its second upgrade. For the high group of discounts with $B\to A$ the same argument permits the joint cut of $B,C$ at fixed $P,k$, since $A>B'+h'$ and therefore $C>C'+h'$ eventually. The premium argument is unchanged. No first-price bound is used in the subsequent crossing comparison. This proves $k\ge k'$ almost everywhere on earlier levels, contrary to hypothesis.

On the required positive areas, $x>P'+h'-\epsilon$ follows by subtracting $\ell'$. At $(t,r')$ the forward buyer therefore takes $X$ alone and the reverse second singleton has positive surplus, proving the stated purchase. Moreover
\[
        y>C'+h'-1-\epsilon
          > A+109/192-1-\epsilon=15/64-\epsilon.
\]
For sufficiently small $\epsilon$ these reports have fixed positive margins inside $y>L$, $x+y>A+L$. Thus Theorem 93 of Atashbar (2026a) gives $D\ge M+\xi$ there with a uniform $\xi>0$.

For the cluster assertion, if the earlier upgrades are at least $k'$ for positive-area discounted approximants arbitrarily close to the cluster, projection as in Corollary~\ref{F:verticallimit} gives its second alternative. The equality for earlier discounts when $B'\le109/192$ uses only the final contact argument there, independently of any bound on $P$. Thus failure supplies approximants with $k<k'$ on a positive length of earlier levels. Take the proved positive-area inequalities at these approximants and pass to successively smaller neighborhoods to obtain the asserted tests and bounds.
\end{proof}

\begin{fcorollary}\label{F:chainpress}
Start with a regular discounted menu at $(t_0,r_0)$, where $t_0>A$, $B_0<A$ and $k_0>A$. Put $H=h(B_0)>0$. One can pass between the two bidders at most $2\lceil 2(1-A)/H\rceil+2$ times until reaching either a strict premium or a discount whose first upgrade is no larger than the upgrades at almost all earlier second reports with that first report. At each passage one may choose the new report $(t_{n+1},r_{n+1})$ from a positive area satisfying
\[
 \begin{gathered}
   t_{n+1}>P_n+h(B_n)/2,\qquad
   r_{n+1}<\ell_n,\qquad B_{n+1}<r_n,\qquad k_{n+1}>t_n,\\
   t_{n+1}+r_{n+1}>C_n+h(B_n)/2 .
 \end{gathered}
\]
In particular every new menu has $B_{n+1}<A$ and first upgrade strictly above $A$. At each passage the new menu allocates the second item alone to the type $(t_n,r_n)$.
\end{fcorollary}
\begin{proof}
At every nonterminal menu apply Theorem~\ref{F:verticalpressure} with $\epsilon=h(B_n)/2$. The strict second singleton purchase implies $k_{n+1}>t_n$ by comparison with the bundle, and the remaining tests follow directly. Ties at any step are null by Fubini, choosing regular sections for both bidder labels. Since $r_{n+1}<\ell_n\le B_n<A$, all later second values stay below $A$ (the original value is at most $A$ by the reserve). At two successive passages $B_{n+2}<r_{n+1}<B_n$. Hence $h(B_{2j})\ge H$ on the even steps. For even $n\ge2$, the discount gives $P_n\ge k_n>t_{n-1}$ and so $t_{n+1}>t_{n-1}+H/2$. Also $t_2>t_0$ if the first two passages exist. To bound the number uniformly starting from $t_0$, one may instead use $t_1>P_0+H/2>A+H/2$ and the odd subsequence, obtaining at most $2\lceil 2(1-A)/H\rceil+2$ passages.
\end{proof}

\subsection{Simultaneous pressure from the two bidder orders}\label{F:s34}
Consider a fixed first good with $U_i=U_j=U$. Unlike the condition in Theorem~\ref{F:tiltclose}, the next price test permits drops in both orders at the same distant reports. Put
\[
 \mathcal P=\{(x,y):x>A,\ \max(B_i(x,y),B_j(x,y))<y\}.
\]
If $\mathcal P$ has positive area, there must be a positive area of strict premiums in one order $s$ satisfying
\[
  P_s(x,y)\le x-(y-B_s(x,y)),\qquad
  C_s(x,y)-P_s(x,y)\ge y>B_s(x,y).
\]
Indeed take a typical point of the support of the joint distribution of reports and both price triples on $\mathcal P$. If both labels strictly preferred some purchase containing $Y$ over both empty and the first singleton at the report itself, the same strict comparisons would persist on the product of two small positive-area neighborhoods, a capacity violation. At least one label therefore weakly prefers the first singleton to all three alternatives, proving the test. This argument works despite arbitrary behavior of the price fields on null diagonals.

\begin{ftheorem}\label{F:simultest}
Suppose $U>1/\sqrt6$, $\mathcal P$ is null, and $H_i=H_j=A+U$ on an initial interval. If $q_j(t)\le t\le q_i(t)$ locally, then either both schedules agree with the identity on an initial interval or
\[
             \limsup_{t\downarrow A}\frac{t-q_j(t)}{t-A}\ge 1-\frac{1}{6U^2}.
\]
\end{ftheorem}
\begin{proof}
Write $c=A+U$, $l=q_j$, $h=q_i$. On $t>A$ local and $t+r<c$, (F.6) gives the first prices $l(t),h(t)$. On $t+r>c$ both first prices exceed $A$ by a fixed positive margin. Indeed (F.3) can use pure witnesses at first coordinates in a fixed local interval where both pure bundle prices equal $c$ and both first upgrades are below $A$ by a fixed margin.

Write $\ell_s=C_s-P_s$ and $M_t(r)=\min_s\ell_s(t,r)$. On $t+r<c$, (F.9) gives
\[
 \ell_s(t,r)=\max(c-q_s(t),E_s(r)),\quad
 E_s(r)=\es_{\{x>A,\ B_{-s}(x,y)<r\}}y .
\]
The part $A<x\le q_s(t)$ is irrelevant by (F.1), and the term $J$ in (F.9) is zero. Consequently
\[
 M_t(r)=\max(c-h(t),E(r))+O(h(t)-l(t)),\qquad E=\min(E_i,E_j).
\]

\paragraph{Choosing a slowly expanding interval.}
Suppose the identity fails and the displayed upper limit is $\lambda<1-1/(6U^2)$. Choose $D>1/(1-\lambda)$ with $D<6U^2$ and a small $0<\xi<1/10$ such that
\[
                       3U^2(1-2\xi)>(D+4\xi)/2.
\]
We choose $b\downarrow A$ with $g=b-l(b)>0$, write $s=b-A$ and set
\[
     t_0=b-\xi g,\qquad m=b-(1-\xi)g,\qquad
     J=\{t>t_0:l(t)<m\},\qquad I=(l(t_0),m).
\]
We may ensure that $I,J$ and the two schedules there are within $O(g)$ of $b$, that $h(t)-t\le Dg$ on $J$, and that $d(t)=m-l(t)\le 3\xi g$ there.

For $\lambda>0$, take $g/s\to\lambda$. Fix $\lambda'>\lambda$ so close that
\[
  \frac{\lambda'}{1-\lambda'}\frac{1-(1-\xi)\lambda}{(1-\lambda')\lambda}<D ,
\]
reducing $\xi$ first if necessary. Then $l(t)\ge A+(1-\lambda')(t-A)$ locally so $t-A\le(m-A)/(1-\lambda')$ on $J$. Inversion gives $h(t)-t\le\lambda'(t-A)/(1-\lambda')\le Dg$. Also $m-l(t_0)\le 3\xi g$ by the same lower bound with $\lambda'$ sufficiently close. All other bounds follow by comparability of $g,s$.

For $\lambda=0$, reduce $\xi$ so $1+\xi<D$. There are arbitrarily small gaps with
\[
 \sup_{A<v\le b+5g}(v-l(v))\le(1+\xi)g .
\]
Otherwise start near $A$ and repeatedly choose an earlier point or one at most $5g$ farther right, with gap larger by a factor $1+\xi$. At each step the next distance above $A$ is at most the initial distance plus $5(1+\xi)g/\xi$ by geometric summation. Since each gap is little-oh of the distance above $A$, starting sufficiently near $A$ keeps every iterate inside twice the initial distance, impossible. Then $J$ ends by $b+2\xi g$ and $h(t)-t\le(1+\xi)g$ there by inversion. The remaining estimates follow from the same supremum bound.

Fubini gives
\[
 Z=\int_Jd(t)\,dt=\int_I(h(x)-t_0)\,dx\ge \xi^2g^2.
\]
Write $s=b-A$, $\eta=g/\sqrt{s}$, $R=c-b$, $W=R-3\eta$. Then $g=o(\eta)$ and $s\eta=o(g)$.

\paragraph{First bidder.}
Use the sum of the two labelings as in Theorem~\ref{F:tiltclose}. Against $t\in J$, $r<c-t$ distinguish two regions. On $r\ge c-h(t)-d(t)$ raise the first and bundle prices of label $j$ by $d(t)$, changing no other offers in either component. This only removes awards. The joint rate bound of Theorem~\ref{F:pricepressure} gives cost at most $(1/2+o(1))d(t)$ per slice. Its total cost is at most
\[
                  (1/2+o(1))(D+4\xi)g Z .
\]

On $r<c-h(t)-d(t)$ use (F.44) with price increment $d(t)$, $\beta=d(t)/\eta$, and $w_t$ replaced by $w=\ell_i(t,r)$. Thus the new planes are $x-m$, $2x-m-h(t)$ and $x-l(t)+\beta(y-w)$, leaving other pairs unchanged. As there, no new double first award is possible. Indeed at $x<h(t)$ the $j$ bundle paired with the $i$ singleton loses to the $j$ bundle alone. The $i$ bundle paired with the $j$ singleton loses to the tilt at $y<w$, while at $y\ge w$ the tilt weakly improves the old $j$ singleton. Two bundles cannot newly beat an old single first award since one can retain the $j$ singleton and pair it with the $i$ bundle.

A new first award from zero requires $y>w$, $x<l(t)$ and $x>l(t)-\beta(y-w)$. Comparison with the $i$ bundle alone gives
$(1-\beta)(y-w)\le h(t)-l(t)$. Thus $x$ is local with $x>b-O(g)$ and $x>A$ since $l(t)-A$ is bounded below by a positive multiple of $s$ and $\beta=o(1)$. If $x+y>c$, the opposing first prices have the fixed margin already proved. Otherwise $y\ge c-h(t)=R-O(g)$.

Any new second demand from the old single first cell or from a tilt with $x\le h(t)+d(t)$ has $x$ local, where neither reverse label sells anything containing $Y$ by (F.1) and $t+r<c$. Elsewhere the only possible new second demand comes from the original double first cell, and cannot be for two units since retaining one old singleton strictly improves any such pair. The tilt loses against the raised double first plane for $y<w$, $x>h(t)+d(t)$, and loses to the $i$ bundle paired with the $j$ singleton for $y\ge w$ there. Thus a new second award requires $y\ge M_t(r)-d(t)\ge c-h(t)-d(t)>r$. Both opposing bundles were impossible by the old double award, and $\mathcal P$ being null excludes simultaneous opposing second singletons.

\paragraph{Second bidder.}
Against $x\in I$, $y<W$ replace $h(x)$ by $t_0$ in just the paired double first price $l(x)+h(x)$. A new first award requires $t_0<t<h(x)$ and can add only one since $t_0>m>l(x)$. Then $t\in J$, $l(t)<x<m$, $h(t)>x$. If $t+r>c$ both opposing first prices have a fixed margin. Otherwise both opposing bundles have negative surplus of magnitude at least $\eta$, since $x+y<c-\eta$, and the second singletons have negative surplus by (F.1). On either changed region the first prices exclude any opposing first sale, including the tilt since $y<w-\eta$. Even the old cheaper first offer paired with a bundle loses since its surplus is $O(g)$. Thus capacity holds. No second awards are added.

To cover the new tilted first awards take $\rho=K g^2/\eta$ with sufficiently large fixed $K$. On $\max(A,b-Kg)<x<m$, $R-Kg<y<c-x$ raise the $i$ singleton price to
\[
       \max\left(h(x),\sup\{t\in J:l(t)<x+\rho\}\right)
\]
with the same increase in its bundle price, treating an empty supremum as zero. This region is disjoint from $y<W$ and is local. This discounted change only removes awards. It blocks the opposing $i$ first award at all the new tilted winners with $x+y<c$ by the estimates above and $t+r<c$. Its integrated cost is $O(g^2\rho)=o(gZ)$ by (F.4). Indeed for crossed levels $t\in J$, monotonicity and inversion put $x$ between $l(t)-\rho$ and $l(t)$ up to null sets. Levels below $t_0$ require $l(t_0+)-\rho\le x\le l(t_0+)$ and have total length $O(g)$ since $h(x)\ge x$. The height of the change region is $O(g)$. These tests give simultaneous feasibility.

\paragraph{Revenue.}
Put $N(r)=\max(R,E(r))$ and $V=\int_0^R N(r)\,dr\ge R^2$. For all relevant $x,t$ one has $M_t(r)=N(r)+O(g)$ and $M_x(y)=N(y)+O(g)$ in their respective ranges. The reverse cut at level $v\in(t_0,h(x))$ gains at least $(3v-2)M_x(y)$ per unit by the right-edge argument of Theorem~\ref{F:tiltclose}. Its integrated gain is therefore at least $(3t_0-2)VZ-o(gZ)$ since $s\eta=o(g)$.

To bound the first bidder's cost in the tilted region, first add the tilt alone. Any utility increase requires
\[
 y>w,\qquad x>l(t)-\beta(y-w),\qquad x+y<C_i(t,r)+\beta(y-w).
\]
Both widths are $O(g)$ and the gain in utility is $O(d(t))$, so the revenue cost is at most $O(g^2d(t))$ by (F.4). Then raise the two specified prices together. At intermediate increment $0<z<d(t)$ the right edge loses at rate at most $M_t(r)-z$ because the lower-upgrade bundle paired with the other first singleton wins against the double first plane above that height. Neither the single nor the tilt reaches the right edge. There is no top loss. For $y<M_t(r)-\eta$, the two changing cells cover $x>l(t)+z$. Indeed the tilt loses there, giving up the $j$ singleton loses at least $z$ before the rise, and any second purchase in $i$ loses at least $\eta$ relative to its preferred choice. For $M_t(r)-\eta<y<M_t(r)-z$, the double first offer wins at $x>h(t)+z$. Thus the rate of cost is at most
\[
        (3(l(t)+z)-2)(M_t(r)-z)+3(h(t)-l(t))\eta .
\]
Integration gives cost at most $(3m-2)VZ+o(gZ)$ since $g\eta=o(g)$ and $sg=o(g)$. Net gain after both corrections in sum units is at least
\[
       \left[3(1-2\xi)R^2-\tfrac12(D+4\xi)-o(1)\right]g Z>0 .
\]
Division by two and simultaneous repair contradict optimality.
\end{proof}

\subsection{A strict bundle floor above every rival value}\label{F:s35}
The generalized inverse comparison can give a positive margin over the rival's \emph{actual} value on the full range, even where the price falls short of that value. Use $m=m_i$ from Theorem~\ref{F:thm:newrange}. We can also replace it by any nondecreasing function with $A\le m(t)\le\min(t,P_i(t,r))$ almost everywhere for $t>A$. Define
\[
 \begin{gathered}
 \lambda_m(t)=\frac1{12}-\frac34(t-A)^2+\frac32(t-A)(m(t)-A),
 \\
 \nu_m(t)=\min\left(3/25,\frac{1/9-(t-A)(t-m(t))}{t}\right),
 \\
 F_m(t)=t+\max(\lambda_m(t),\nu_m(t)).\end{gathered}
\]

\begin{ftheorem}\label{F:horfloor}
In each orientation, almost everywhere on $t>A$,
\[
                      C_i(t,r)\ge F_m(t).
\]
In particular there exists a common $e>0$ such that $C_i(t,r)\ge\max(t,r)+e$ almost everywhere in both bidder orders, with no assumption of local identity. At a distant cluster,
$C_*\ge F_m(T-)$.
\end{ftheorem}
\begin{proof}
Both targets $t+\lambda_m(t)$ and $t+\nu_m(t)$ are nondecreasing. In fact, for fixed $m$ the first has derivative $1-3(t-m)/2\ge1/2$, and the unclipped second is $A+m+(1/9-Am)/t$, increasing in $t$. Both increase weakly with $m$. Also $\lambda_m(t)\le1/6$ and $\nu_m(t)\le3/25<1/6$. Thus $F_m(t)\le7/6$ and $F_m(t)>t$ on $A<t<1$.

On $t>A$ raise the bundle price to at least $F_m(t)$ and increase the second price by the same increment, stopping it at $A$ if originally below $A$, and leaving it fixed otherwise. At every changed menu $P>A$ and $PB\ge1/3$, hence $P+B>7/6$ since $P+1/(3P)$ is strictly increasing above $A$. The change stays discounted with the original second price, and only removes awards. Both upgrades stay below one as both singleton prices are at least $1/3$. For the reverse bidder at $(x,y)$ cut the first price to at most
\[
       \sup\big(\{A\}\cup\{v>A:\ m(v)\le x
                          \text{ or } F_m(v)\le x+y\}\big)
\]
where $v$ ranges over $(A,1)$. Any additional first award requires $x<m(t)$ and $x+y<F_m(t)$, so the changed forward menu cannot also give that item. As before the reverse cut only removes second awards.

At an intermediate price $C<s<F_m(t)$ put $M'=m(t)$, $l=s-M'$, $B_s$ the intermediate second price, $e'=P-M'$, $z=M'-A$, $u=s-t$, $v=t-A$. We have $0<l<1/2$. Use the reverse gain calculation of Theorem~\ref{F:thm:newrange} on $s-B_s<x<M'$, $y=s-x$. If this interval is empty, use zero as the lower bound on the reverse gain here. Otherwise the original bundle is sold since $x<P$, $x>C-B$ and $x+y>C$, and the price cut crosses $t$ almost everywhere by continuity of both monotone functions at almost every $t$. The length calculation over the corresponding set of $r$ therefore pays at least $(3t-2)(B_s-l)_+$ in both cases. Dropping the positive part gives the same combined rate formula as in that theorem, now valid also when $l>B_s$.

At $B_s=A$ this rate is
\[
 \tfrac13-2u+\tfrac32u^2-\tfrac32(t-M')^2
                  -\tfrac32[(P-A)^2-z^2].
\]
At $B_s=A+\alpha$ the difference is $-3u\alpha+3\alpha^2/2$ when $\alpha\le0$ and $3v\alpha-3\alpha^2/2$ otherwise. In the first case the difference is at least $-3(u_-)^2/2$. In the second it is at least $-3(u_+)^2/2$ by $\alpha\le v+u$ and concavity. Hence in all cases the rate is at least
\[
 \tfrac13-2u-\tfrac32(t-M')^2-\tfrac32[(P-A)^2-z^2]
 \ \ge\ 2(\lambda_m(t)-u),
\]
using $P\le1$. This proves positivity if $u<\lambda_m(t)$.

Suppose now $\lambda_m(t)\le u<\nu_m(t)$. Thus $0<u<3/25$. Use $P\le s$ in the exact expression at $A$, which gives the lower bound
\[
                      \tfrac13-3tu-3v(t-M').
\]
If $v\ge u$, the price correction above is nonnegative since $\alpha\le v+u\le2v$ when positive, so this suffices. If $v<u$, the correction is at least $-3(u^2-v^2)/2$. Since $0\le t-M'\le v<u$ and $t=A+v$, the resulting bound is at least $1/3-2u-6u^2>0$ for $u<3/25$, by substitution at $3/25$. This shows strict positivity throughout the changes. Optimality proves the price bound.

For $m=m_i$ the value $m(5/6)>A$ in every orientation by Theorem~\ref{F:thm:newrange}. Thus $\lambda_m(t)\ge1/16$ for $A<t\le5/6$ and $\lambda_m(t)\ge(m(5/6)-A)/4$ for $t>5/6$. Use $C\ge A+L$ when neither rival coordinate exceeds $A$, and take the minimum of the indicated positive constants in all orientations. The cluster assertion follows by approaching $T$ from the left.
\end{proof}

\begin{fcorollary}[A global monotone price and the source of short upgrades]\label{F:horglobal}
For all four orientations on the entire square, up to null sets,
\[
 \max(A,q_i(t),P_i(t,r))
    =\max\left(A,q_i(t),\es_{\{x>A:\ S<t+r,\ S-D<t\}}x\right).
\]
In particular the left side has a version nondecreasing in both variables. For the common $e$ in Theorem~\ref{F:horfloor}, chosen at most $L$, we have
\[
 \begin{aligned}
 P_i(t,r)&\le\max(A,q_i(t),t+r-e),\\
 C_i(t,r)-P_i(t,r)
 &\ge e-\max\big(0,q_i(t)-t,t+r-C_i(t,r)\big).
 \end{aligned}
\]
Moreover a failure of the high price comparison, $P_i(t,r)<t$ with $t>A$, necessarily has $C_i(t,r)-P_i(t,r)>e$. If $q_i(t)<t$ and $t>A$, then $P_i(t,r)<t$ for almost every $r<e$ at almost every such $t$.
\end{fcorollary}
\begin{proof}
At $x>q_i(t)$ the reverse first price $p$ is at least $t$ almost everywhere. Thus the two strict tests in the supremum make the reverse buyer strictly prefer the bundle to all alternatives. At $x>P_i(t,r)$ the forward buyer has a profitable nonempty purchase regardless of discount, proving the lower bound. A strict excess would allow a small cut in $P_i$ staying above the right side. At all newly introduced first awards, $x$ exceeds the right side. A reverse first singleton is impossible by the definition of $q_i$ and a reverse bundle is excluded by the supremum. Second demand only decreases. The strict gain at crossed prices above $A$ was shown in Theorem~\ref{F:thm:newrange}. This proves the identity.

In the supremum $x+e\le S<t+r$, proving the first inequality. Subtract from $C_i$ using $C_i\ge A+L$ and $C_i\ge t+e$ to get the second inequality. The remaining implications follow immediately from these bounds and $C_i\ge t+e$.
\end{proof}

In particular if both the excess $q_i(t)-t$ and the bundle deficit $t+r-C_i(t,r)$ are at most $b<e$ in all orientations almost everywhere, then every conditional problem on $r<e-b$ is pure. Indeed $S-p\ge e-b$ precludes any reverse bundle there, and $D\ge1/3$ precludes a reverse second singleton. Conversely an obstruction from reverse bundles on arbitrarily thin strips requires one of the two global discrepancies to have essential supremum at least $e$.

\subsection{An exact bundle comparison near the minimum price}\label{F:s36}
Write $q=A+L$ in this section. The next argument strengthens a comparison at sums near $q$ from a limiting estimate to exact dominance when the common threshold $M$ is at most $1/2$. The key point is to include in the revenue calculation the reports where a singleton price has already begun to change.

\begin{ftheorem}\label{F:exactsum}
If $M<1/2$, there exists $h>0$ such that in both bidder orders almost everywhere
\[
                     C_i(t,r)\ge\min(t+r,q+h).
\]
No high singleton comparisons or global discount hypothesis are imposed.
\end{ftheorem}
\begin{proof}
Use $D_X=\{x>A\}\cup\{x>L,\ x+y>q\}$ and its coordinate exchange $D_Y$. On $D_X$ the opposing first price is at least $M$ by definition of the common threshold, and similarly for the other good.

\paragraph{The common pressure function.}
Let $K(t)=L$ below $M$. On a sufficiently short interval $(M,M+\epsilon_0)$ with $M+\epsilon_0<1/2$, let $K(t)$ be the common $Q_f(t)$ of Theorem~\ref{F:common}. It is nondecreasing, $K(t)>L$ and $K(M+)=L$. These assertions follow from that theorem and Theorem 94 of Atashbar (2026a). For almost every $t$ in this interval and every orientation,
\[
                p(x,y)<t\quad\Longrightarrow\quad x\le K(t),\quad y>A
\]
up to null sets. Indeed the first bound is the definition. If $y\le A$, the pressure argument of Lemma~\ref{F:low}, in the indicated physical order, requires $x+y>A+u_f$ where $u_f>L$ is the opposite-order limiting height in Theorem~\ref{F:common}. To recall the argument, $p<t<1/2$ forces the other singleton above $A$ by the product test. The witnesses for this excess in Corollary~\ref{cor:bandform} have a first value above $A$ in the exchanged order and a first upgrade below $y\le A$. Applying (F.5) at levels decreasing to $A$ gives the claimed sum bound. It is impossible since $K(t)<u_f$ on shrinking $\epsilon_0$.

\paragraph{Prices eligible for comparison.}
All original menus with $C$ sufficiently near $q$ have both singleton prices at most $A$ by Theorem~\ref{thm:common}. They converge uniformly off null sets to $A,A$ as $C\downarrow q$. Indeed the no-sale area is at least $1/3$ and the rectangle $[0,A]^2$ cut by the line $x+y=q$ has exactly that area, with a strict loss if either side is shortened. Such menus are strictly discounted. Also for each fixed $0<\epsilon\le\epsilon_0$, all sufficiently low bundle prices require $t,r<M+\epsilon$ up to null sets. Otherwise take a regular level $t_0\in(M,M+\epsilon)$ and positive-area pressure $p<t_0$ reaching first values strictly above $L$ with a fixed margin. Since $y>A$, every sufficiently close menu to $(A,A,q)$ gives the bundle on those reports, contradicting the opposing positive purchase when $t\ge M+\epsilon$. The second coordinate works identically.

Use a square $D=(0,M+\epsilon)^2$, to be shrunk below. For $(t,r)\in D$ and a price $c$ close to $q$ define
\[
 P(c)=\min(A,c-K(r)),\qquad B(c)=\min(A,c-K(t)),\qquad
 f_{t,r}(c)=F(P(c),B(c),c).
\]
Take $q\le c\le q+d$ with $d>0$ small. The comparisons below use strictly discounted canonical triples with both singleton prices greater than $M+\epsilon_0$. For an original menu with $C$ in this range and reports in $D$, one has $P\le P(C)$, $B\le B(C)$. In fact if $t>M$, every $p<t$ has $y>A$, so whenever $x>C-B$ the forward buyer gets the bundle, a conflict. Thus $C-B\ge K(t)$, which for $t<M$ follows already from $B\le A$. Exchange coordinates for the other inequality. Raising the two singletons to these bounds at fixed $C$ increases revenue weakly by the discounted derivatives. We only need the resulting numerical upper bound.

If $2M<q$, the localization just proved with $2(M+\epsilon)<q$ proves the theorem directly. Henceforth $M\ge q/2>L$. The displayed menu at $c$ avoids all reverse singleton conflicts at the original prices. For $t>M$ the first threshold is at least $K(t)$, so $p<t$ precludes a first award. For $t<M$ a first award in $D_X$ is safe. A first award outside $D_X$ must be a singleton with $x>P(c)$ and $x+y\le q$. It has $y<M$ since $P(c)$ is uniformly close to $A$ and $q-A=L<M$. Lemma~\ref{lem:localtilt} gives $p>16/25>t$ there. The second-good argument is identical. Thus a joint variation installing these menus need only control opposing bundles, provided singleton cuts elsewhere do not interfere.

\paragraph{A common marginal cost.}
Put $a_{t,r}(c)=-f'_{t,r}(c)$. Direct differentiation gives
\[
 a_{t,r}(c)=\begin{cases}
 -3c^2/2+4c-7/3 & P(c)=B(c)=A,\\
 2c-3K(t)^2/2-5/3 & P(c)=A,\ B(c)<A,\\
 2c-3K(r)^2/2-5/3 & P(c)<A,\ B(c)=A,\\
 3(c^2-K(t)^2-K(r)^2)/2-1 & P(c),B(c)<A .
 \end{cases}
\]
The branches join continuously, since at $A$ the corresponding singleton derivative is zero. Throughout this interval the cost increases strictly with $c$ and is nonincreasing in each of $t,r$. At $q$ the cost is nonpositive. Fix $d$ small enough for all the earlier near-price statements, except the localization to $D$, which is only needed later at a still smaller scale. By decreasing $\epsilon$ ensure $a_{t,r}(q+d)>0$ on $D$, and let $c_*(t,r)$ be its unique zero on $[q,q+d]$. As $\epsilon\downarrow0$ these zeros converge uniformly to $q$.

By compactness and uniqueness of the monopoly optimum, prices $C\ge q+d$ have conditional revenue uniformly below $F(A,A,q)$. Indeed canonical triples form a compact set, the revenue is continuous by (F.4), and monopoly uniqueness is given in Appendix~\ref{app:reserve}. Choose $0<b<d$ so small, and $\epsilon$ so small, that all $f_{t,r}(q+b)$ exceed this upper bound and $c_*<q+b$. Define $v_{t,r}(c)=(a_{t,r}(c))_+$. Then the original conditional revenue throughout $D$ satisfies
\[
 F(P,B,C)\le f_{t,r}(c_*)-
             \int_q^{q+b} v_{t,r}(c)\,\mathbf1_{C>c}\,dc .
\]
For $C\le q+d$ this is the price comparison and monotonicity after $c_*$. For larger $C$ it is the strict bound just obtained. In particular a menu with $C<c_*$ incurs strict inequality.

\paragraph{Comparison between the two sum levels.}
Choose $0<h<b$ such that $C<q+h$ implies the rival report lies in $D$. In the following comparison it is useful also to know that all original menus with $C<q+b$ have singleton prices above $M+\epsilon$, as already ensured. For either bidder, let $z=(t,r)$ and $s=t+r$. Make these changes.
\begin{enumerate}
\item For $z\in D$ and $s<q+h$, install the displayed menu with $c=\max(c_*,s)$.
\item For $s\ge q+h$ and $C<q+h$, install the displayed menu with $c=\max(c_*,q+h)$. Such reports are in $D$.
\end{enumerate}
Step 2 increases all three prices weakly, so a new nonempty purchase there requires an old nonempty purchase. Also it cannot create a conflicting singleton against an unchanged opposing bundle. A step 1 purchase faces no unchanged opposing bundle, since such a bundle would have price below $q+h$ and so its menu would be changed. Opposing unchanged singletons are handled by the earlier pressure tests, in either step. When both menus change, both reports are in $D$ so only bundles can be sold. Two step 2 purchases would require two old purchases, necessarily old bundles by their near-floor prices. When one report has sum $s<q+h$, a bundle sold against it requires the other sum to exceed $s$, and the new price against that larger sum exceeds $s$. This proves feasibility after repair.

For all sufficiently small $h$,
\[
                 C_i(z)<q+h\quad\Longrightarrow\quad s<q+b
\]
almost everywhere. If $2M=q$, this follows by localization at a smaller $\epsilon$. Otherwise suppose a positive area of violations exists for arbitrarily small $h$, with a fixed label on a subsequence. Against almost every opposite report in $(0,M)^2$ with sum between $q+h$ and $q+2h$, this label's menu at every regular violation would sell the bundle. By Fubini the opposite menu on that strip has price at least $q+b$. Instead run steps 1 and 2 with $2h$ in place of $h$. Step 1 costs at most $O(h^2)$ per slice by the revenue bound since $v_{t,r}(q)=0$ with uniformly bounded slopes. On that strip it gains by at least a positive constant per slice, since $c_*=q$ there and $a_{t,r}$ has the first displayed branch. The strip has area bounded below by a constant times $h$. Step 2 costs at most $O(h^2)$ in total since $v_{t,r}(q)=0$ and its one-sided slopes are bounded uniformly. This contradicts optimality, as claimed.

For $q<s,c<q+b$ put
\[
 V(s,c)=\int_{\{t:(t,s-t)\in D\}}v_{t,s-t}(c)\,dt,
 \qquad
 J_i(s,c)=\operatorname*{ess\,sup}_{\{t:(t,s-t)\in D\}}
                 \mathbf1_{C_i(t,s-t)<c}.
\]
Use zero on empty sections. For almost every such pair,
$J_1(s,c)+J_2(c,s)\le1$.
Indeed two positive sections would produce a product of old bundle purchases, since their prices are below $q+b$ with singletons above the opposite coordinates in $D$. Fubini in the two sums excludes this. Moreover $V$ is nonincreasing in $s$ and nondecreasing in $c$, strictly in $c$ above any level with positive integral. For the first assertion translate both coordinates down equally. Every section at a larger sum maps inside the smaller section with unit Jacobian because the smaller sum exceeds $M+\epsilon$. The pointwise cost only rises. The other assertions follow from the slope formulas.

Integrate the conditional revenue bound for the two steps. Up to null ties, the total gain is at least
\[
 \sum_{i=1}^2\iint_{\substack{q<s,c<q+b\\\min(s,c)<q+h}}
          V(s,c)\big(\mathbf1_{c>s}-J_i(s,c)\big)\,dc\,ds .
\]
Indeed the new indicator of a price below $c$, wherever $v_{t,r}(c)>0$, is $\mathbf1_{c>s}$ on the step 1 range. On the step 2 range only levels below $q+h$ can contribute a loss, and the new indicator there is zero. Menus with $s\ge q+h$ left unchanged have old indicator zero on those levels. Sums above $q+b$ require no change, and sums below $q$ contribute only nonnegative gains. Replacing the old indicator by its section supremum only lowers the estimate.

Pair the term at $(s,c)$ for label 1 with $(c,s)$ for label 2. For $c>s$ its contribution is nonnegative since $V(s,c)\ge V(c,s)$ and at most one old indicator is present. It is strictly positive whenever $J_2(c,s)=1$ and $V(c,s)>0$. The same argument applies in the opposite direction. If a positive area violates the theorem, the prices there lie below $q+h$ and the sums lie between $q$ and $q+b$. Where an old price is below $c_*$, the conditional upper bound was already strict. Otherwise each violating report has a positive interval of levels strictly between its price and $\min(s,q+h)$, on which the weight is positive. Fubini gives strict positivity on a positive area of paired levels, again impossible. This proves the assertion.
\end{proof}

\begin{fcorollary}\label{F:exactmenu}
Under the same hypothesis there are $\epsilon,h>0$ such that both labels have identical menus almost everywhere on
\[
                    t,r<M+\epsilon,\qquad t+r<q+h.
\]
With $K$ and $c_*$ as in the proof their common prices are
\[
 c=\max(t+r,c_*(t,r)),\qquad
 (P,B,C)=(\min(A,c-K(r)),\min(A,c-K(t)),c).
\]
\end{fcorollary}
\begin{proof}
For $2M<q$, take $2(M+\epsilon)<q$. No reverse bundle is possible and the displayed menu at $c_*$ avoids reverse singleton conflicts. In fact the earlier argument that $y<M$ outside $D_X$ still applies since $M\ge1/3>L$, and similarly for $D_Y$. It achieves the conditional upper bound. For $2M\ge q$, take the parameters in the last comparison. Step 2 is now vacuous by Theorem~\ref{F:exactsum}. On step 1 the original bundle price is at least $t+r$, so the displayed menu maximizes the numerical upper bound, slice by slice. In either case equality holds almost everywhere by optimality. Strict monotonicity on either side of $c_*$, the strict gap beyond $q+d$, and strict increase of the discounted polynomial on raising a singleton below its cap force precisely these prices.
\end{proof}

\begin{ftheorem}\label{F:exactend}
Theorem~\ref{F:exactsum} and Corollary~\ref{F:exactmenu} also hold at $M=1/2$. More generally they hold at $M\ge1/2$ if the pure second prices on $0<t<A$ in every orientation are uniformly above $M$ up to null sets.
\end{ftheorem}
\begin{proof}
At $M=1/2$ the extra condition is automatic. Indeed these prices are $A,b,C$ with $A+b-C\ge\gamma>0$ by Corollary~\ref{cor:strict}, so $Ab\ge1/3+\gamma^2/2$ by the fee test.

First, $C\downarrow q$ still implies $t,r\le M+o(1)$. For a fixed level in $(M,M+\epsilon)$ there is positive-area pressure inside $D_X$. There $x\le A$ and $y>L$, so the monopoly buyer gets the bundle strictly. This persists on a subset of positive area for every sufficiently close menu, proving the assertion as before. Also $C\downarrow q$ implies $t+r\le q+o(1)$. Otherwise some sequence of positive areas with $C<q+h$, $h\downarrow0$, has sums above $q+b$ for a fixed $b>0$. As before, opposite menus against reports in $(0,M)^2$ of sums between $q+h$ and $q+2h$ must have price at least $q+b$. On just this central strip replace these opposite menus by $A,A,t+r$, and raise the first label's bundle prices to at least $q+2h$. The central purchases belong to the respective monopoly demand sets, so no competing singleton is possible by the definition of $M$. The raising only removes awards and costs $O(h^2)$ by the no-sale area estimate and the vanishing bundle derivative at monopoly. More explicitly, $P,B\le A$ and $(C-P)^2+(C-B)^2\le C^2-2/3$ imply $P,B=A+O(h)$. The replacement gains order $h$ by monopoly uniqueness, a contradiction.

We claim that $p<M+\epsilon$ requires $y>A$ for small $\epsilon$. Otherwise along positive areas with $y\le A$ and $p<M+o(1)$, the reserve gives $x\le A$, and Lemma~\ref{lem:localtilt} gives $y\ge M$ since $M<23/36<16/25$. Theorem 93 of Atashbar (2026a) yields $x+y\le q+o(1)$ since either $x\le L+o(1)$ or the sum has this bound. Thus $x\le q-M+o(1)<M$. On those reports use the pure response at $y$ with the goods exchanged, whose second price exceeds $M$ by a fixed margin. Raise its bundle price if needed to $q+o(1)$, choosing the excess to exceed every positive excess sum at rival menus priced below $x+y$, possible by the preceding paragraph. This preserves the first prohibition in the exchanged coordinates by only removing awards. Its second sales are safe because a bundle requires second value above $L$ and sum above $q$, and a second singleton below $A$ outside the demand set would face an opposing second singleton priced above $16/25$ by Lemma~\ref{lem:localtilt}, since the other value is then at most $q-M<M$. Thus the original second rival value $x<M$ is safe. Against any competing bundle the customer's two values are at most $M+o(1)$, below both singleton prices, and the sum is covered by the new bundle price. The comparison is feasible. The original menu also obeyed the pure prohibition at $y$: on a reverse first pressure report the rival has a positive first option, while a conflicting reverse second singleton would require its price below $x$. Indeed $B_i(t,r)<y\le A$ implies $P_i(t,r)>1/2>x$ by the product bound.

Write $D$ for the exchanged first price and $d=(S-D-p)_+$. At a premium, $D+d\le A$. Otherwise cut the bundle price slightly. The only added awards have $r>D+d-o(1)>A$, $t>p+d-o(1)>L$, $t+r>q$. Here $B_i>A\ge y$ and $P_i\ge M>x$, and an opposing bundle was already impossible by the old positive sale. This contradicts the profitable premium cut of Lemma~\ref{lem:prices}. But now increasing $D$ slightly has derivative
$(S-D)(2-3D)-3d^2/2>0$ since $S-D=p+d$ and $A-D\ge d$. It only adds awards of the other item at $t>p$, $r>D$, again in $D_X$ since $p+D\ge2/\sqrt3$. Hence $P_i\ge M>x$, and again the old positive sale excludes any opposing bundle. Thus the original menu is discounted.

The two menus on the pure problem at $y$ must have a uniform revenue gap. Indeed branch interpolation at weight $1/2$ as in the proof of Theorem~\ref{F:freechord} respects their common first prohibition, and here the second good is free. Since both menus are discounted with second prices at most $A$, it improves on the mean by
$3\int_0^A(\tau_1-\tau_2)^2/8$.
This is bounded away from zero by compactness. In any limit the pure threshold has a decreasing segment of length at least $\gamma$, ending at its second price. The other threshold is constant from its strictly smaller second price onward. As usual Fubini fixes a second coordinate on a positive-measure violation of the pure comparison. Thus the original revenue falls uniformly short of pure revenue, contradicting optimality given feasibility of the comparison within $o(1)$ of pure revenue.

This proves the pressure claim. For $M<t<M+\epsilon$ each pure menu has upgrade $k\to L$ by Theorem 94 of Atashbar (2026a), and $b\le A$. Since all pressure is above $A$ in the other coordinate, $k\ge Q(t)$ and the final optimization of Lemma~\ref{F:low} applies verbatim. Thus $k=Q(t)>L$, $H=G(k)$. The cheaper-singleton variation of Theorem~\ref{F:common} applies in either order because pressure is absent up to $A$. Hence all second prices agree and so do the upgrades by strict decrease of $G(k)-k$. This supplies the common pressure function. The proofs of Theorem~\ref{F:exactsum} and Corollary~\ref{F:exactmenu} now apply with $M+\epsilon_0<16/25$ instead of $1/2$ after the common pressure function is obtained.
\end{proof}

\subsection{A quantitative sum comparison without a threshold restriction}\label{F:s37}

We remove the extra pure-price condition for a first-order conclusion. We give a bound in terms of the width of the reports that have low bundle prices outside the central square. The corresponding qualitative conclusion under high singleton comparisons or under discounts appears in Theorem 72 and Corollary 279 of Atashbar (2026a). Here a comparison at two different price levels gives the estimate directly.

Retain $q=A+L$, write $D_0=(0,M)^2$, and define for $s>0$
\[
 \begin{aligned}
 \omega(s)&=\max_{i=1,2}\ \es_{\{C_i(t,r)<q+s\}}
                             (\max(t,r)-M)_+,\\
 H_i^{\rm sum}(s)&=\es_{\{C_j(t,r)<q+s\}} (t+r-q)_+,\qquad j\ne i .
 \end{aligned}
\]
Write $G_i=H_i^{\rm sum}$ in this section. These three functions are nondecreasing and left continuous.

\begin{ftheorem}\label{F:layers}
Suppose $M\ge1/2$. Then $\omega(s)\to0$ and for both bidders, for all sufficiently small $s>0$,
\[
   \frac{s}{1+K\omega(s)}\le G_i(s)\le s(1+K\omega(s)),
          \qquad K=\frac{8}{2M-q}.  \tag{F.49}
\]
At almost every report with $s=t+r-q>0$ sufficiently small the bundle price is at least $q+G_i(s)$. On $D_0$ the entire price triple is $(A,A,q+G_i(s))$ almost everywhere on these levels. If $s<0$ on $D_0$ the prices are $(A,A,q)$.
\end{ftheorem}

\begin{proof}
The first localization argument in the proof of Theorem~\ref{F:exactend} used only $M\ge1/2$. Thus $\omega(s)\to0$ and $G_i(s)\to0$. We recall two facts about the marginal cost. At a low price $C=q+h$ the singleton prices are at most $A$ and at least $A-O(h)$ by the no-sale inequality in that proof. Put
\[
 a(h)=-F_C(A,A,q+h)=\sqrt{2}\,h-\tfrac32 h^2 .
\]
For $0\le h$ sufficiently small we have $a'(h)\ge1$. At a menu with $q\le C\le q+h$, increasing the bundle price through $q+h$ while fixing the singletons has cost rate
\[
 -F_C(P,B,q+h)=a(h)+\tfrac32[(A-P)^2+(A-B)^2]\le2h . \tag{F.50}
\]
This is the discounted derivative, and the entire movement stays discounted.

\paragraph{The prices at central reports.}
For an opponent's report $z=(t,r)$ with $t+r=q+s$, where $s>0$ is small, suppose $C_i(z)<q+G_i(s)$. There is a positive area of reports $v$ with $C_j(v)<q+s$ and sum above $C_i(z)$. Both coordinates of $v$ are at most $M+\omega(s)$, strictly below the two singleton prices at $z$ since $M<A$. Hence the buyer reporting $v$ would take the bundle, whereas the other has a strictly positive option. By Fubini this excludes a positive area of violations.

On $D_0$ offer $(A,A,q+G_i(s))$ when $s>0$ is small. No competing bundle is possible at a sale. Indeed such a bundle would have $C_j(v)<q+s$, so $v$ has both coordinates below $A$ and sum at most $q+G_i(s)$. No competing singleton can conflict, since a sale of either good lies inside its monopoly demand set and each coordinate of $z$ is below $M$. For $s<0$ the same proof works with price $q$ because every reverse bundle costs at least $q$.

For sufficiently small positive $s$ this feasible menu attains the strict conditional revenue upper bound. For an original bundle price near $q$, the singleton prices are at most $A$ and raising either to $A$ increases the numerical revenue strictly if changed, by the discounted derivatives. Then $F(A,A,c)$ decreases strictly for $c>q$ near $q$. For prices bounded away from $q$ use compactness and monopoly uniqueness as in Theorem~\ref{F:exactsum}. This proves the asserted triples by conditional optimality, including the monopoly case.

\paragraph{A comparison above a chosen level.}
Take $s_1>0$ small and suppose
$G_1(s_1)>s_1(1+K\omega(s_1))$. Choose
\[
              s_1(1+K\omega(s_1))<u_0<G_1(s_1).
\]
Against central reports of sum $q+s$, $0<s<s_1$, cap bidder one's bundle price at $q+u_0$. Against all reports of sum $q+u$, $u>u_0$, raise bidder two's bundle price to at least $q+s_1$. Leave all singleton prices unchanged. These changes are feasible. The rise only removes awards by discount at the low prices being changed. A new award by bidder one is a bundle at a report of sum above $q+u_0$. Its rival cannot get a bundle by the rise, and competing singletons are again excluded by the central report and monopoly demand sets.

On these small positive excess sums the central section length is $w(s)=2M-q-s$, with Jacobian one using $t,s$. The gain from the cut equals
\[
                 \iint_{\mathcal R} w(s)a(u)\,du\,ds,\qquad
       \mathcal R=\{(s,u):0<s<s_1,\ u_0<u<G_1(s)\}.
\]
For the rise, at crossed level $q+s$ an original price strictly below this level requires $u\le G_1(s)$ and both report coordinates at most $M+\omega(s_1)$. The portion outside $D_0$ therefore has length at most $2\omega(s_1)$ at a given $u$. On the central section the cost rate is exactly $a(s)$ and on the remaining part it is bounded by $2s$ from (F.50). Integrating over crossed prices bounds total cost by
\[
                   \iint_{\mathcal R}
                    [w(u)a(s)+4s\omega(s_1)]\,du\,ds .
\]
The section bound need only hold for almost every pair of levels, which follows by Fubini. Since $w$ is decreasing and $w(s)\ge(2M-q)/2$ on this range,
\[
 w(s)a(u)-w(u)a(s)\ \ge\ \tfrac12(2M-q)(u-s)
              \ >\ 4s\omega(s_1)\qquad ((s,u)\in\mathcal R).
\]
Left continuity makes $\mathcal R$ of positive area, a contradiction. Interchange bidders for the other upper bound.

For the lower bound take $0<v<s/(1+K\omega(s))$. Then $G_j(v)<s$. In fact this holds at every smaller positive level too. The central price formula at those levels gives a positive area of reports of sums arbitrarily close to $q+v$ from below with $C_j<q+s$. Hence $G_i(s)\ge v$. Taking the supremum proves (F.49).
\end{proof}

\begin{fcorollary}\label{F:uniformnear}
For every value of $M$ the following comparison holds on the entire report square in both bidder orders.
\[
 \lim_{\delta\downarrow0}\ 
     \es_{\{q<t+r<q+\delta\}}
      \frac{(t+r-C_i(t,r))_+}{t+r-q}=0 . \tag{F.51}
\]
For $M\ge1/2$ the essential supremum is bounded by
$K\omega(\delta)/(1+K\omega(\delta))$ for sufficiently small $\delta$. Under Theorems~\ref{F:exactsum} or~\ref{F:exactend} it vanishes for all sufficiently small $\delta$.
\end{fcorollary}
\begin{proof}
Subtract the lower bound of Theorem~\ref{F:layers} from $q+s$ and use monotonicity of $\omega$. When the exact comparison is available, take $\delta<h$ there.
\end{proof}

\subsection{Exact prices on both sides of the central square}\label{F:s38}

We continue to write $q=A+L$. Assume $M\ge1/2$. We can transfer a comparison at the pure second price to all four orientations without imposing any high singleton comparison. Then the formula of Theorem~\ref{F:layers} extends outside $D_0$, with a correction given by pure prices and a second correction only near the lowest second singleton price.

For $M<t<A$ write $(A,b_i(t),c_i(t))$ for the pure menu with $X$ first. For this section the notation also covers the interval below $A$, unlike the notation for the initial interval above $A$. Put
\[
 K_i(t,c)=\es_{\{p(x,y)<t,\ x+y>c\}}x,\qquad
 D_i^*(t,r)=\es_{\{(x,y):\ \text{reverse buyer at }(t,r)
                      \text{ takes the bundle}\}}y .
\]
For $s\le0$ set $G_i(s)=\omega(s)=0$ in the notation of Theorem~\ref{F:layers}.

Write $U_{\min}$ for the smallest of the four limiting heights in (F.1), and
\[
 R_i^*(t,r)=\max\left(q,\ \es_{\{(x,y):\ \text{reverse buyer at }(t,r)
                      \text{ takes the bundle}\}}(x+y)\right).
\]
Both $R_i^*$ and $D_i^*$ have nondecreasing versions in $r$, since a strict bundle purchase persists when either of the buyer's values rises.

\begin{ftheorem}\label{F:lowmin}
At a deterministic unrestricted optimizer with $M\ge1/2$, one has $b_i(t)\ge M$ almost everywhere on $M<t<A$ in each orientation. For almost every
\[
                  M<t<A,\qquad 0<r<1/2,\qquad
                  t+r<A+U_{\min},
\]
the menu is discounted. Write $B_t(c)=\min(A,c-K_i(t,c))$. Its prices satisfy
\[
              P_i(t,r)=A,\qquad B_i(t,r)=B_t(C_i(t,r)).
\]
The bundle price $C_i(t,r)$ is the unique maximizer of $F(A,B_t(c),c)$ over
\[
 c\ge R_i^*(t,r),\qquad B_t(c)\ge\max(1/2,D_i^*(t,r)),\qquad
 c\le A+B_t(c).
\]
In particular both $C_i(t,r)$ and $B_i(t,r)$ have nondecreasing versions in $r$ throughout this band and are at least their pure counterparts.
\end{ftheorem}
\begin{proof}
We adapt the comparison of Proposition 73 of Atashbar (2026a). First both singleton prices are at most $A$. Indeed $q_i(t)\le A$ by the reserve. Any witness $x>A$, $S-D<t$, $S<t+r$ in Corollary~\ref{F:horglobal} would satisfy $S\ge A+U_j$ by (F.5) applied in reverse at countably many regular levels descending to $A$, since $S-D<A<q_j(v)$ at these levels $v$. This is impossible. Exchange goods for the second bound.
The original menu obeys the pure prohibition $p<t$. Indeed $p<t<A$ implies $D>1/2>r$ by the product bound, so a positive reverse first option forces a reverse purchase containing $X$. 

We spell out a second supply check that will be used several times. For our comparisons, a second sale either has $y\ge1/2$ or has $y>L$, $x+y>q$. In the latter region and also when $y\ge M$, $x+y>q$, the reverse second price is at least $M>r$ by the second monopoly demand set. If $y\ge M$ and $x+y\le q$, then $x\le q-M<M$, so the reverse second price is above $16/25$ by Lemma~\ref{lem:localtilt}. The same check applies with $y\ge1/2$ in place of $y\ge M$ since $q-1/2<M$. In particular every pure comparison menu has this property since its second price is at least $1/2$ by the product bound, and its bundle requires $x+y>q$, $y>L$.

\paragraph{Discount and the first price.}
At a premium of size $d=C-P-B>0$ one must have $P+d\le A$. Otherwise a sufficiently small bundle cut introduces only bundle purchases at $x>P+d-o(1)>A$ and $y>B+d-o(1)\ge 1/2-o(1)$, with $x+y>q$. Here $B\ge1/2$ by the product bound. A reverse first singleton is impossible by the reserve, and so is a reverse second singleton by the preceding demand-set test. A reverse bundle is excluded by the positive old sale at these new bundle purchases. Such a cut is profitable by the premium derivative in Appendix~\ref{app:reserve}. But for $P+d\le A$ increasing $P$ slightly has positive derivative
\[
                 (B+d)(2-3P)-3d^2/2>0.
\]
It can add only second awards at $x>P$, $y>B$ with $x+y>P+B\ge2/\sqrt3$, again feasible. Thus the menu is discounted. At a discount, raising $P<A$ slightly at fixed $B,C$ has positive derivative. It can add only second awards by a switch to the bundle, which requires $x+y>C\ge q$ and $y>C-A\ge L$, so this too is feasible. Hence $P=A$.

\paragraph{The lower bound in the pure problem.}
Choose $h>0$ so small that the strip $M<t<A$, $0<s=t+r-q<h$ is in the stated band. On this strip $t,r>L$, so that both singleton prices are at least $M$ by the monopoly demand sets. Suppose $b_i(t)\le M-\rho$ on a set $T\subset(M,A)$ of positive length, for some $\rho>0$. The original menus at $t\in T$, $0<s<h$ fall short of the pure revenue by a uniform positive amount. Indeed they satisfy the pure prohibition and $B\ge M$. Interpolate the two branch functions as in Theorem~\ref{F:freechord} at weight $1/2$ on the pure strip, where the second item is free. Both second prices are at most $A$ and the interpolation respects the first prohibition. Thus the gain over mean revenue is
\[
                 \frac38\int_0^A(\tau_1-\tau_2)^2\,dy .
\]
It has a fixed positive lower bound. The pure first threshold is $\max(c_i-b_i,\min(A,c_i-y))$ and has a decreasing segment ending at $b_i$ of length at least $\gamma>0$ by Corollary~\ref{cor:strict}. The other threshold with second price at least $b_i+\rho$ cannot agree with it throughout $[0,A]$, since agreement forces both the decreasing segment and its endpoint to coincide. Compactness gives uniformity. Such comparisons use Fubini as in Theorem~\ref{F:exactend}. In particular the interpolated revenue cannot exceed the pure revenue.

For $0<d<h$ replace the menus on $t\in T$, $0<s<d$ by the pure menus and simultaneously raise all reverse bundle prices below $q+d$ to $q+d$. The rise only removes awards and costs $O(d^2)$ by (F.50). On the strip no reverse bundle is now possible. Both singleton checks hold by the pure prohibition and the second supply argument. The gain is bounded below by a positive multiple of $d|T|$, impossible. This proves $b_i\ge M$.

\paragraph{The scalar problem.}
Write $D^*=D_i^*(t,r)$ and $R^*=R_i^*(t,r)$. Both coordinates of every reverse bundle report must be below the respective original singleton prices up to null sets, and its sum at most $C$. Thus $x\le A$ there and $B\ge D^*,\ C\ge R^*$. The first prohibition implies $C-B\ge K_i(t,C)$. If $B<A$ and this inequality is strict, raise $B$ slightly at fixed $A,C$. Any added first award replaces a second singleton by a bundle, so an opposing bundle was impossible, and the strict slack preserves the first prohibition. This contradicts the positive second-price derivative. Thus $B=B_t(C)$.

Conversely every listed triple is feasible on this conditional problem. Its prices are canonical and discounted since $1/2\le B_t(c)\le A$, $q\le c\le A+B_t(c)$. A first purchase requires either $x>A$, which excludes $p<t$, or $x+y>c$ and $x>c-B_t(c)\ge K_i(t,c)$, again excluding $p<t$. Every second purchase passes the preceding second supply check. On reverse bundle reports all three utilities from nonempty purchases are nonpositive. Thus conditional optimality yields maximality of the original triple.

Uniqueness also follows by interpolation. For any two equally optimal candidates use the mean of the two no-first branches and the mean of the two first branches, followed by the maximum. At reverse bundle reports both branches are nonpositive. The first threshold is the mean, which respects the pure prohibition. A second award from the no-first branch needs $y\ge1/2$. From the first branch it requires $y>L$ and $x+y>q$, since at $x\le A$ positive utility requires $x+y$ above at least one bundle price and at $x>A$ the height condition suffices. The gain over the mean revenue is again $3\int_0^A(\tau_1-\tau_2)^2/8$. Thus the thresholds agree. A strictly discounted menu is identified by the first threshold on this interval. Two separate menus have the same revenue only if their second prices coincide, since $B(1-B)$ is strictly decreasing on $[1/2,A]$.

For precision on measurability, the underlying set of competing discounted prices $(B,C)$ on a fixed slice can be described by the box and discount conditions, $B\ge D^*$, $C\ge R^*$, and
\[
                 \int_{p<t} (x-\max\{C-B,\min(A,C-y)\})_+\,dx\,dy=0 .
\]
This is a compact set with constraints continuous in the two prices and measurable in the slice. Its nonempty intersections with closed rational boxes are detected by minimizing the sum of constraint violations on the box using a countable dense set. The same applies with closed lower bounds on revenue, distance from the original menu or interpolation gain. Successive nested subdivisions thus select measurable competitors wherever needed. Comparing $B$ at fixed $C$ gives the scalar formulation above.

For two ordered regular $r$ values the feasible sets are nested. Further, $B_t(c)$ is nondecreasing in $c$ since $K_i(t,c)$ is nonincreasing. If the later optimal $C$ were smaller, the earlier choice would satisfy the later lower bounds as well. Uniqueness precludes this. The pure problem is the same problem with $R^*=q,D^*=0$, so both prices weakly exceed their pure counterparts.
\end{proof}

\begin{fcorollary}\label{F:lowoutside}
For some $h>0$, almost everywhere at $M<t<A$ and $s=t+r-q<h$,
\[
 b_i(t)\ge D_i^*(t,r)\quad\Longrightarrow\quad
 C_i(t,r)=\max\{c_i(t),q+G_i(s)\}.
\]
The hypothesis holds automatically when $s<0$ and uniformly on $M<t<M+\epsilon$ for some $\epsilon>0$. If it fails then
$M\le b_i(t)<D_i^*(t,r)\le M+\omega(s)$.
\end{fcorollary}
\begin{proof}
For small $h$ these reports fall within Theorem~\ref{F:lowmin}. At competing reverse bundles $S<t+r$, hence $x,y\le M+\omega(h)<A$ and $x+y\le q+G_i(s)$. When $s\le0$ a competing bundle is impossible. The claims about the hypothesis follow by the pure lower bound, Theorem~\ref{F:layers} and the convergence of the pure menus as $t\downarrow M$ in Theorem 94 of Atashbar (2026a).

Let $b_i(t)\ge D_i^*(t,r)$ and abbreviate $b=b_i(t),c=c_i(t)$ and $c_0=q+G_i(s)$. By Theorems~\ref{F:layers} and~\ref{F:lowmin}, $C\ge\max(c,c_0)$. If $c\ge c_0$ the pure menu is feasible and optimal. If $C>c_0>c$, take a small weight $\theta>0$ on the pure menu and use branches
\[
 (1-\theta)(y-B)_++\theta(y-b)_+,\qquad
 x-A+(1-\theta)(y-C+A)_++\theta(y-c+A)_+ .
\]
The singleton checks of Theorem~\ref{F:lowmin} still hold. At reverse bundle reports $y\le D_i^*(t,r)$ keeps the first branch at zero. For the other branch the original value is at most $-\min(A-M-\omega(h),C-c_0)<0$, so it remains negative for sufficiently small $\theta$. This interpolation strictly improves on the original, since the pure revenue is strictly greater by uniqueness in the pure problem. The contradiction proves the formula.
\end{proof}

\subsection{The response at a putative approach to the threshold}\label{F:s39}
Continue with $M\ge1/2$ and the notation of Theorem~\ref{F:lowmin}. Write $G(k)=5/6+3k^2/4$ for the quadratic, retaining subscripts $G_i$ for the sum schedules.

\begin{flemma}\label{F:nearMpressure}
For every $\rho>0$ there is $\eta>0$ common to all orders such that almost everywhere
\[
       p(x,y)<A,\quad y<M+\eta
       \quad\Longrightarrow\quad
       x+y<q+\rho,\qquad y\ge M,\qquad x\le q-M+\rho .
\]
\end{flemma}
\begin{proof}
From Theorem~\ref{F:layers} choose $\lambda>0$ so that $x+y\ge q+\rho$ implies $S\ge q+2\lambda$. Take $\lambda$ small enough that $2/\sqrt3>q+2\lambda$ and $L+2\lambda<1/3$. By Theorem 93 of Atashbar (2026a) choose $\eta>0$ so that on reports $(v,w)$ with $w>L+\lambda$ and $v+w>q+\lambda$ the opposing second singleton costs at least $M+\eta$.

Suppose $p<A$ on positive area violating the sum implication. On a discount, raising $p$ a little while keeping it below $A$ has positive derivative $(2-3p)(S-p)$. Any added second award replaces a first sale and requires $w>S-A$, $v+w>S$. The old sale excludes an opposing bundle, and the preceding separation excludes its second singleton.

At a premium put $d=S-p-D>0$. If $p+d>A$ a small bundle cut adds awards only at $v>p+d-o(1)>A$, $w>D+d-o(1)>1/3$, $v+w>q+\lambda$. The reserve excludes an opposing first singleton since $x\le A$ by $p<A$. The second singleton is excluded as before, and the old positive sale excludes the opposing bundle. This contradicts the strict premium cut gain. If $p+d\le A$, increase $p$ slightly. Its derivative is
$(D+d)(2-3p)-3d^2/2>0$.
Any new second award again replaces a first sale and has $v>p$, $w>D$, $v+w>p+D\ge2/\sqrt3$. The same separation proves feasibility. These strict gains prove the first implication.

Apply this implication with a smaller $\rho'>0$ satisfying $\rho'<\rho$, $q+\rho'-M<1/2$ and $q+\rho'<A+U_{\min}$, small enough also for Theorem~\ref{F:layers}. If $x>M$, then $x\le A$, $y<1/2$ and Theorem~\ref{F:lowmin} gives $p=A$ up to null sets. If $x<M$, $y<M$, the central formula of Theorem~\ref{F:layers} gives the same. Thus $y\ge M$ and subtraction proves the coordinate bound.
\end{proof}

\begin{ftheorem}\label{F:nearMexact}
For some $h,\epsilon>0$ and almost every $M<t<A$ with $b=b_i(t)<M+\epsilon$, put $c=c_i(t)$, $k=c-b$. Then
\[
             k=q_i(t),\qquad c=G(k),\qquad b=G(k)-k .
\]
At all such regular levels, for almost every $r>0$ with $s=t+r-q<h$ write $d=(D_i^*(t,r)-b)_+$. The full prices and conditional revenue satisfy
\[
       (P,B,C)=(A,b+d,c+d),\qquad F(P,B,C)=F(A,b,c)-d^2 .
\]
In particular the case omitted from the explicit formula of Corollary~\ref{F:lowoutside} has $B=D_i^*(t,r)$ and keeps the pure first upgrade exactly.
\end{ftheorem}
\begin{proof}
Fix $\epsilon_0>0$ with $M+\epsilon_0<A$. For pure menus with $b\le M+\epsilon_0$ the no-sale area bound and compactness give $c\ge q+4\rho$ for some common $\rho>0$. Indeed at $q$ shortening the second side of the monopoly exclusion rectangle strictly reduces its area below $1/3$. Shrink $\epsilon$ to be smaller than $\rho$, $\epsilon_0$, and half the $\eta$ of Lemma~\ref{F:nearMpressure} at $\rho$.

Since $b<A$ the pure price formula gives $K_i(t,c)=k$. On the pressure set $p<t$ there can be no $x>k$. Indeed $x+y\le c$ would be necessary by the pure prohibition, so $y<b$. But Lemma~\ref{F:nearMpressure} then gives $x\le q-M+\rho<k$. Thus $q_i(t)=k$. The contacts approaching $k$ from below on the pressure set therefore have $y\ge M+\eta$ once $x>q-M+\rho$. In particular
\[
                 K_i(t,z)=k\quad(c\le z<c+\eta/3).
\]
Both small joint changes in $b,c$ are feasible in the pure problem at fixed $k$, since $x\le k$ on the entire prohibition set and the pure discount is strict. The polynomial $F(A,z-k,z)$ differs from $-(z-G(k))^2$ by a constant independent of $z$, hence $c=G(k)$.

Shrink $h$ so that $q+G_i(s)<q+2\rho$, $\omega(s)<\min(\eta/3,A-M-\epsilon_0)$ for $0<s<h$. The candidate $(A,b+d,c+d)$ is admissible by Theorem~\ref{F:lowmin} and the bound $R_i^*\le q+G_i(s)$. Here $d\le\omega(s)$ and $B_t(c+d)=b+d$. The actual $C$ is at least $c$, and $C<c+d$ would violate $B\ge D^*$ by the constant $K_i$ just proved. Also $C<c+\eta/3$ after a possible further reduction of $h$. To verify uniformity, the candidate falls short of pure revenue by at most $\omega(s)^2$. The actual menu respects the pure prohibition, so the pure comparison by branch interpolation in Theorem~\ref{F:lowmin} forces the squared threshold distance on $[0,A]$ to go uniformly to zero as $h\downarrow0$. Compactness then forces $C-c\to0$, since the pure thresholds have a decreasing segment of uniformly positive length identifying the bundle price. The case $s\le0$ already has the pure menu by Corollary~\ref{F:lowoutside}. Hence the actual menu lies in the constant-$K_i$ range, where the quadratic is strictly decreasing above $c$. Optimality proves the formula.
\end{proof}

\subsection{Excluding equality at the lowest active price}\label{F:s40}
We close the endpoint case of Theorem~\ref{F:exactend} by adapting the jump comparison of Proposition 23 of Atashbar (2026a). Here the low price is an infimum only on the monopoly demand sets. The proof does not assume price dominance or discounts. In particular the cost of suppressing reverse premiums must be included.

\begin{ftheorem}\label{F:strictlow}
If $M\ge1/2$, there exists $\epsilon>0$ such that the pure second singleton prices are at least $M+\epsilon$ almost everywhere on $0<t<A$ in all four orientations.
\end{ftheorem}
\begin{proof}
The case $M=1/2$ was proved in Theorem~\ref{F:exactend}. Suppose $M>1/2$ and fix one orientation. Theorem~\ref{F:lowmin} and the monopoly formula below $M$ give the weak bound. Suppose the essential infimum is $M$. Use the pure prices $(P_t,B_t,C_t)$ and $k_t=C_t-B_t$. By Theorem~\ref{F:nearMexact}, as $B_t\to M$ with $t<A$,
\[
 (P_t,B_t,C_t)\longrightarrow f=(A,M,c_*),\qquad
 \kappa=A-\sqrt{4(M-1/2)/3},\qquad c_*=G(\kappa)=M+\kappa>q .
\]
In a fixed neighborhood of this limit on $t<A$ we have
$k_t=q_i(t)\le\kappa$, $C_t=G(k_t)$, and $V(t)\ge V_*:=F(f)$, where $V(t)$ denotes pure revenue. Indeed $G(k)-k$ decreases strictly and $W(k)$ decreases on $L<k<A$.

\paragraph{Ordered limits.}
On $(0,A+\epsilon_0)$ for small $\epsilon_0>0$ pure revenue is nonincreasing by nesting of the first prohibition. The pure problem is available for every $0<r<L-\epsilon_0$ on this interval since $t+r<q$ and $r<1/3$. The triples have one-sided limits along regular levels up to $A$, including the right limit at $A$. Indeed at two levels $v<w$, both triples are feasible for the earlier pure problem. Interpolating their branches with equal weights as in Theorem~\ref{F:freechord} respects the common first prohibition and has free second supply. The gain over mean revenue is $3\int_0^A(\tau_v-\tau_w)^2/8$ since both second prices are at most $A$. Thus
\[
          \tfrac34\int_0^A(\tau_v-\tau_w)^2\le V(v)-V(w).
\]
The tests extend from almost every pair to regular Lebesgue points by approximation. At a common one-sided limit of revenues the limiting thresholds agree. Their decreasing segments have length bounded below by Corollary~\ref{cor:strict}. With limiting first price $A$ these thresholds identify both other prices, proving the claim by compactness.

There is a uniform gap $B_t>M+\sigma$ just above $A$ for some $\sigma>0$. Choose a fixed interval of $r$ strictly inside $(L,\min(1/3,U_i,U_j))$. For $t>A$ sufficiently local, (F.6) and (F.9) give $P=P_t$, $C=C_t$ there. The term $E$ vanishes since $r<1/3$, and $J$ vanishes by (F.1) in reverse and $t+r<A+U_j$. Thus $\min(A,B)=B_t$ by (F.9) applied also on the pure strip. Theorem 93 of Atashbar (2026a) gives the uniform lower bound on this rectangle since $r>L$ and $t+r>q$ with fixed margins. Take $\sigma<A-M$.

Let $T$ be the supremum of regular $t<A$ with $V(t)\ge V_*$. The approach to $f$ gives $T>M$ by Theorem 94 of Atashbar (2026a). The left limit at $T$ is $f$. Indeed the approaching levels have revenue converging to $V_*$, and $V(t)$ between those levels and $T$ is squeezed between their revenue and $V_*$. The interpolation bound identifies the triples. If an approaching level equals $T$, use the Lebesgue point property from the left. Since $q_i(t)\le\kappa$ at levels tending to $T$ from the left,
\[
                         p(x,y)\ge T\qquad(x>\kappa) . \tag{F.52}
\]
Write $g=(A,B,C)$ for the right limit and $k=C-B$. Then $B>M$. For $T=A$ this follows from the uniform gap above $A$. If $T<A$ and $B=M$, the neighborhood comparison giving $V(t)\ge V_*$ would persist to the right, contrary to the definition of $T$.

\paragraph{The first upgrade cannot fall.}
If $k<\kappa$, smooth the first rival coordinate as in Lemma~\ref{F:floor}, exchanging the two coordinates in the smoothing itself. On pairs of evaluations crossing $T$ and $0<r<L-\epsilon_0$, raise only the paired price for the left second singleton and the right bundle. In that cell the reverse buyer makes no first purchase at the higher evaluation, hence none at the lower one by monotonicity. No reverse second purchase is possible since $r<1/3$ and the sum at both evaluations is below $q$. Changes occur only in that old cell up to ties. In the limiting pair the cell is
\[
 k<x<\kappa,\qquad
             \max\{M,C-x,C-A\}<y<1 .
\]
The two ways of obtaining its allocation have strictly different prices because $k<\kappa$. The cell misses the right edge and the gain derivative is
$3\int_k^\kappa[A-\max\{M,C-x,C-A\}]\,dx>0$,
using $B\le A$ and $C-A<A$. A fixed small price increase therefore gives uniform positive gain by (F.4), contradicting the quadratic smoothing cost on a crossing strip of linear width. Thus $k\ge\kappa$ and, writing $b=B-M>0$,
\[
                   C\ge c_*+b,\qquad C-G(k)\ge b .
\]

\paragraph{The forward change.}
Choose $w<L$ with $2w>7/18$, possible since $L>7/36$. Take $h>0$ small enough that all menus on $T<t<T+h$, $0<r<w$ are pure, using $h<L-w$. Replace them by
\[
              P_t,\qquad C_t-\delta-\widehat k_t,\qquad C_t-\delta,
                   \qquad \widehat k_t=\max(k_t,\kappa).
\]
Here $\delta>0$ is fixed sufficiently small before taking $h\downarrow0$. The triples are legal discounts since $\widehat k_t\le P_t$, $C>A$ and $B>M$. A new first award requires
\[
      x>\kappa,\quad C_t-\delta<x+y\le C_t,\quad
      x\le P_t,\quad y\le B_t .
\]
There is no second conflict or opposing bundle on this strip. By (F.52) a conflicting reverse singleton must have $T\le p<T+h$. Let $\rho_h\downarrow0$ exceed the essential deviations of $P_t,B_t,C_t$ from $A,B,C$ on the strip. We need only suppress reverse demand on
\[
 \begin{gathered}
 T\le p<T+h,\quad \kappa<x\le A+\rho_h,\quad y\le\min(A,B+\rho_h),\\
 C-\delta-\rho_h<x+y<C+\rho_h .
 \end{gathered} \tag{F.53}
\]
Fix $e>0$ with $C-2\delta>q+e$. On (F.53), $S>q+\lambda$ for a fixed $\lambda>0$ by the localization in Theorem~\ref{F:layers}. Hence $u=S-p>L+\lambda/2$ for small $h$.

\paragraph{Reverse changes and their cost.}
At $p>T$ in (F.53), add a fee $h$ to all nonempty options. The cost is $o(h)$ in total by (F.4), since the measure of $T<p<T+h$ tends to zero. On the atom $p=T$ we have $x\le A$ by the reserve. All changes below suppress first purchases on the indicated forward strip. At a reverse premium add the same common fee. By Corollary~\ref{cor:fullband} such a premium on $x,y\le A$ has $p,D<A$. Lemma~\ref{F:nearMpressure} and the strict sum margin in (F.53) give $y\ge M$. The limiting loss per unit $h$ is $3TD-1\le1/3$ by the entry fee derivative, since the no-purchase set is a rectangle.

At a discount with $y<M$ or $u>A+h$, raise only $p$ by $h$. A new second sale replaces a first purchase, with customer coordinates $(v,z)$ satisfying $z>u-h>L$, $v+z>S>q$. If $y<M$, the opposing second singleton costs at least $M$ by its monopoly demand set. If $u>A+h$ then $z>A\ge y$ and the reserve excludes the same conflict. The old first purchase excludes an opposing bundle. The new second sales are outside the modified forward strip. The limiting cost per unit $h$ is $-(2-3T)u\le0$.

At the remaining discounts raise $p,S$ by $h$. Write $j_0=S-D$, $\Delta=p-j_0$ and $W_0=\min((D-A)_+,\Delta)$. When $W_0>h$ include also the two options
\[
       (1-h/W_0,0)\ \text{at }p-hj_0/W_0,\qquad
       (1-h/W_0,1)\ \text{at }S-hj_0/W_0 .
\]
For $v\le j_0$ the new first branch is dominated by the no-first branch because its slope is nonnegative and it does not beat that branch at $j_0$. For $v>j_0$ the first branch falls by $\min(h,h(v-j_0)/W_0)$. Its internal second threshold stays $u$ and switching to the other branch cannot add a second award since $D\ge u$. For $v\ge p$ the full deduction is charged as $\Delta\ge W_0$. Thus the additional options do not defeat suppression on $T<t<T+h$, $r<w$.

For clarity we give the cost calculation from the jump comparison of Atashbar (2026a). The joint rise alone costs at the atom, per unit in the limit,
\[
                   2T-1+\tfrac32[(D-A)^2-(u-A)^2].
\]
If $D\le A$, then $u\le D$ and this is at most $1/3$. If $D>A$ and $u\le A$, then $W_0=D-A$. At deduction level $0<z<1$, in units of $h$, the extra options remove a strip of width $W_0z$ from the left of the bundle region of the deficit. Its area is $W_0z(1-D)+(W_0z)^2/2$, and its top edge length is $W_0z$. Thus (F.4) replaces $(D-A)^2$ in the cost by $\int_0^1(D-A-W_0z)^2\,dz=(D-A)^2/3$. The resulting upper bound is $1/3+1/18=7/18$. At any fixed discount with $u>A$ the first-price-only rule eventually applies.

All utility changes are bounded in absolute value by $h$, so the reverse cost divided by $h$ has a common integrable upper bound by (F.4). Only the atom $p=T$ contributes in the limit, and only $M\le y\le B$ can contribute positively. The limiting sum interval in (F.53) has width $\delta$. Thus the integrated reverse loss divided by $h$ has upper limit at most $(7/18)b\delta$.

\paragraph{Contradiction.}
The corresponding forward gain divided by $h$ tends to
\[
 w[F(A,B-\delta,C-\delta)-F(A,B,C)]
        =w[2(C-G(k))\delta-\delta^2]\ge w(2b\delta-\delta^2).
\]
Since $2w>7/18$, this exceeds the reverse cost for sufficiently small fixed $\delta$. Repair gives the contradiction. Taking the minimum of the four strict margins proves the theorem.
\end{proof}

\begin{fcorollary}\label{F:exactall}
Without a threshold, discount or symmetry hypothesis there is $h>0$ such that in both bidder orders almost everywhere
\[
                 C_i(t,r)\ge\min(t+r,A+L+h). \tag{F.54}
\]
The identical menu formula of Corollary~\ref{F:exactmenu} also holds on its stated region for every $M$.
\end{fcorollary}
\begin{proof}
For $M<1/2$ apply Theorem~\ref{F:exactsum} and Corollary~\ref{F:exactmenu}. For $M\ge1/2$ apply Theorem~\ref{F:strictlow} and Theorem~\ref{F:exactend}.
\end{proof}

\subsection{Which menus can depend on both reports?}\label{F:s41}

A price near $M$ now has a more precise location. This fact extends the region on which a single rival coordinate determines the entire menu. We continue to use $q=A+L$ and write the larger rival value first, $t\ge r$. The pure problem means the maximization subject only to the first prohibition on $\{p<t\}$, including at levels where the original sufficient strip $r<R(t)$ was empty.

\begin{ftheorem}\label{F:expanded}
There are positive constants $\rho,c,\epsilon_0,\epsilon_1,h$, with $\epsilon_1<\epsilon_0$, uniform over orientations, with the following properties.
\begin{enumerate}
\item For all sufficiently small $\delta>0$, up to null sets,
\[
           p(x,y)<M+\delta\quad\Longrightarrow\quad
              x\le L+c\sqrt{\delta},\qquad y>A+\rho .
\]
On the first monopoly demand set this requires $x>L$.
\item For almost every $r\le t$ with $t+r<q+h$, if $t<M+\epsilon_0$ the common formula in Corollary~\ref{F:exactmenu} holds. If $t>M+\epsilon_0$ and $r<M+\epsilon_1$ the menu is the pure reply at $t$, independent of $r$. The same pure conclusion holds throughout this sum range for $t>A$.
\item If $2M\ge q$, these alternatives cover almost every report of sum below $q+h$. If $2M<q$, the only uncovered reports there have $t,r>M+\epsilon_1$ and $t<A$. At these reports one may impose just two separate prohibitions, no first sale on $\{p<t\}$ and no second sale on $\{D<r\}$, in optimizing over canonical deterministic triples with $1/2\le P,B\le A$ and $C\ge q$. The original triple is the unique maximizing triple in that problem.
\end{enumerate}
\end{ftheorem}
\begin{proof}
The pressure arguments in Theorems~\ref{F:exactsum} and~\ref{F:exactend}, now applicable by Theorem~\ref{F:strictlow} when $M\ge1/2$, give $y>A$ and $x\le K(M+\delta)$ with $K(M+)=L$. Theorem 94 of Atashbar (2026a) bounds the excess of this pure upgrade by $c\sqrt{\delta}$, enlarging $c$ and using a regular level between $M+\delta$ and $M+2\delta$ if necessary.

In every orientation the actual menu at $A<t<A+\rho$, $r<L+\rho$ equals the pure menu for small $\rho$. Indeed (F.6) applies there and both additional terms in (F.9) vanish. The first vanishes by $r<1/3$ and the second by the reverse bound $S\ge H_j(x)$ for $x$ near $q_i(t)$, since $t+r<A+U_j$. The second price is at most $A$ by Corollary~\ref{F:horglobal} in exchanged coordinates, using $t+r<q+\beta$ and the fixed bundle gap at high coordinates. Thus (F.9) identifies the second price as well. On a fixed subinterval of $L<r<L+\rho$ the second price exceeds $M$ by a uniform margin by Theorem 93 of Atashbar (2026a). Independence of $r$ gives the same margin everywhere on this local rectangle. Apply this in the other physical order to $p$ at $(x,y)$ to prove part 1.

Choose $\epsilon_0$ small enough for Corollary~\ref{F:exactall}, with $M+\epsilon_0<A$. We record a uniform separation. For $M+\epsilon_0<t<A$ the bundle price $c_i(t)$ in the pure problem exceeds $q$ by a fixed positive amount. Indeed the localization of low bundle prices in Theorems~\ref{F:exactsum} and~\ref{F:exactend} applies on the pure strip of positive width as well. The pure prices here are $(A,b_i(t),c_i(t))$, with $1/2\le b_i(t)\le A$.

First let $M\ge1/2$. At $M+\epsilon_0<t<A$ and $t+r<q+h$, one has $r<1/2$ for small $h$. Any reverse bundle requires $S<q+h$, thus $x,y\le M+o(1)$ and $x+y\le q+h$ by (F.54). By Theorem~\ref{F:strictlow} and the separation of $c_i(t)$ the pure menu is empty there. It is therefore feasible by the singleton checks of Theorem~\ref{F:lowmin}. The actual menu obeys the pure prohibition. Conditional uniqueness proves equality.

For $M<1/2$ take $\epsilon_1<\epsilon_0$ so small that $M+\epsilon_1<1/2$. Again the actual menu obeys the pure prohibition since $p<t<A$ implies $D>1/2$. When $r<M+\epsilon_1$ a reverse pressure $D<r$ requires $y\le L+c\sqrt{\epsilon_1}$ by part 1. In the pure menu a second sale requires $y\ge c_i(t)-A$, uniformly larger than this bound after decreasing $\epsilon_1$. At a reverse bundle we have $x,y\le M+o(1)<1/2$ and $x+y\le q+h$ as before. Thus the pure reply is feasible and again uniqueness gives equality.

For $t>A$ and $t+r<q+h$ take $h<\rho$. The local rectangle above covers $t<A+\rho$. Otherwise $r<L$. A reverse bundle requires $S<t+r<q+h$, so $p\le A$ by Theorem~\ref{thm:common} for small $h$, whence $S-p\ge L>r$. Thus the reverse buyer cannot buy the bundle or the second singleton. The entire conditional constraint is exactly the pure prohibition. This also gives the asserted independence for such $t$ even when $t>\sqrt{2/3}$, by comparing regular sections using Theorem 220 of Atashbar (2026a).

Finally, if $2M\ge q$ take $h<\epsilon_1$ so that $r<M+\epsilon_1$. Otherwise the remaining reports have $t<A$ and $tr\le(q+h)^2/4<1/3$. Consequently both reverse singletons cannot be profitable together, and a profitable one forces purchase of the corresponding good. The two prohibitions are necessary. On a reverse bundle we have $x,y\le M+o(1)<1/2$ and $x+y\le 2M+o(1)<q$, so every candidate in part 3 is empty there. Thus the prohibitions suffice. Both actual singleton prices are at most $A$ by the same exchanged global comparison used above, hence at least $1/2$ by the product bound. Conditional uniqueness proves the final assertion. For the selection of competing triples one can use the nested closed boxes of Theorem~\ref{F:lowmin}, with both integrals of prohibited demand continuous in prices by absence of buyer ties almost everywhere.
\end{proof}

\subsection{The shape of the first price beyond the minimum active price}\label{F:s42}
On the strip studied here the first price can fall only if a reverse premium permits a switch from the first to the second singleton. We can localize all such switches to low second reports of the reverse menu, even when the forward report has passed $M$. This yields a single interval for the premiums and a single change of direction of the first price. We use the global comparison in Corollary~\ref{F:horglobal}.

Fix $d=11/50$ and a regular first coordinate $t>A$. Write $q=A+L$ solely for the minimum bundle price. In terms of the reverse prices define
\[
 \begin{aligned}
 E&=\{(x,y):x>A,\ y>d,\ p<t\},\qquad Q=\max(A,\es_E x),\\
 \Phi(r)&=\es_{\{x>A,\ y<d,\ p<t,\ r-D<t-p\}}x,\\
 \mathcal F_r&=\{t+r>S,\ t>S-D,\ r>S-p\},\\
 X(r)&=\es_{\mathcal F_r}x,\qquad Y(r)=\es_{\mathcal F_r}y .
 \end{aligned}
\]
Thus $\Phi$ is nonincreasing and $X,Y$ are nondecreasing. The reverse buyer purchases the bundle on $\mathcal F_r$.

\begin{ftheorem}\label{F:oneturn}
There is a common $\xi>0$ such that on $0<r<M+\xi$, for almost every $t>A$ in every orientation, the following hold up to null sets.
\begin{enumerate}
\item With $P=P_i(t,r)$ and $k=C_i(t,r)-B_i(t,r)$,
\[
                \max(P,k)=\max\{Q,\Phi(r),X(r)\}.
\]
The premium menus are precisely those with $P<Q$. If present they occupy a single interval and on this interval $k=Q$ and $C-P=U$ are constant, where
\[
            U=\lim_{n\to\infty}\ei_{E\cap\{x>Q-1/n\}} y .
\]
\item The first price has a version nonincreasing up to some point and nondecreasing thereafter, allowing either part to be empty. On the premium interval itself it is
\[
 P=\max\{A,\Phi(r),X(r),Y(r)+Q-U,Z,b\},\qquad
 Z=\es_{E\cap\{y-x<U-Q\}}x ,
\]
where $b$ is the positive root of $b(b+U-Q)=1/3$.
\item If $r_1<r_2$ and $P_2<P_1$, then $P_2<\Phi(r_1)\le P_1$, with equality on the right whenever $P_1\ne Q$. For every sufficiently small $\epsilon>0$ there is a positive area of reverse premium menus with
\[
  \Phi(r_1)-\epsilon<x\le \Phi(r_1),\qquad y<d,\qquad
  p<t<S-D,\qquad r_1<D+t-p<r_2 .
\]
In particular the reverse premium extends down to zero second reports at these first coordinates. If the reverse bidder has no premiums on $x>A,\ 0<y<d$, then $P$ is nondecreasing on the entire stated strip, and any forward premium interval there is initial.
\end{enumerate}
\end{ftheorem}

\begin{proof}
We first detail the margins for the comparison. Take a small $\delta>0$ with $\delta<\beta$ from the input bundle bound, $\delta<d-L$ and $1-4\delta>q+\delta$. By Theorem 93 of Atashbar (2026a) choose $\xi>0$ with $M+\xi<16/25$, $\xi<\delta$ such that
\[
                 y>d,\quad x+y>q+\delta
                 \quad\Longrightarrow\quad D\ge M+\xi .
\]
In particular this holds for $x>A,\ y>d$. Also $D>16/25$ on $x<M$ by Lemma~\ref{lem:localtilt}. On $x\le A,\ x+y\le q+\delta$ one has $p\le A$ by Corollary~\ref{F:horglobal}, since $q_j(x)\le A$ and its supremum would require a rival bundle below $q+\delta$ at a first coordinate above $A$. Hence $D\ge1/2$ by the product bound. It follows that for $0<r<M+\xi$
\[
 y>d,\ D<r\quad\Longrightarrow\quad
 r>1/2,\quad M>1/2-\delta,\quad x\ge M,\quad y\le q+\delta-M<M-\delta .
\]
When $r>1/2$, the original forward second price is at least $M$ by the definition of $M$, since $t>A$. Thus at any of the original menus a second singleton in reverse cannot interfere at $y>B-\epsilon$ for all sufficiently small $\epsilon>0$ whenever $B-\epsilon>d$.

\paragraph{The fixed upper threshold.}
At $x>P$, $y<d$, the forward buyer has a profitable first option and no profitable second singleton. This gives $P\ge\Phi$. Also $P\ge X$ since no forward purchase is possible against a bundle. On $E$ the reverse buyer obtains $X$, since the second singleton is unprofitable. Hence $\max(P,k)\ge Q$. If $P>\max\{Q,\Phi,X\}$, cutting $P$ slightly is safe. New first sales have $x$ above all three bounds. The reverse bundle, first singleton at $y<d$, and first singleton at $y>d$ are excluded respectively by $X,\Phi,Q$. No second demand increases and the gain is strict by Theorem~\ref{F:thm:newrange}. This proves the formula on discounts.

For a premium write $\ell=C-P>B$. There must be positive area on $E$ arbitrarily near $(k,\ell)$. Indeed use the first-branch tent of Theorem~\ref{F:premcorner} with radius smaller than $k-A$, $\ell-d$ and the premium, reduced further if needed. Near $x=k$ or above and $y$ near $\ell$ a reverse second singleton is impossible by the margin just proved. The old positive sale excludes the reverse bundle on the switches. The same strictly profitable tent therefore forces the first-price contacts. This argument applies also if $B\ge A$, since the tent gain uses only $P>A$ and the threshold on the tent. Consequently $k=Q$. On $E$ with $x>P$ the reverse first award forces the forward second singleton, so $y\ge B+x-P$. The contacts give $\ell=U$. This proves also the characterization by $P<Q$, using $Q\le P$ on discounts.

\paragraph{The premium price.}
On a premium $B=P+U-Q$. The lower bounds in part 2 follow from $P>A$, the first-price bounds already shown, the exclusion rectangle on $\mathcal F_r$, the prohibition on $E$ and the product test. For a strict excess reduce every nonempty price by a common small $a>0$. This preserves the comparisons among purchases and the two upgrades. The exclusion rectangle still covers $\mathcal F_r$. A new first purchase at $y<d$ is safe by $\Phi$, and at $y>d$ a conflict would require $x>P-a>A$ in $E$ with $y-x<U-Q$, excluded by $Z$. A new second purchase needs $y>B-a$ and is safe by the margin above. The revenue derivative is $3PB-1>0$, a contradiction. This gives the claimed formula.

\paragraph{No intervening discount.}
Take two premium reports $r_1<r_3$ and any intervening regular $r_2$. Write $P_*,B_*$ for the two prices at the endpoint with the larger $P$, hence also the larger $B$. The premium with those prices is feasible at $r_2$. Indeed its exclusion rectangle covers $\mathcal F_{r_2}$ by nesting and the prices at $r_3$. At $y<d$ use $\Phi(r_2)\le\Phi(r_1)\le P_*$. At $y>d$ the first prohibition on $x>A$ is fixed, and no first purchase is possible at $x\le A$. On a second purchase $y>B_*$, and when $r_2>1/2$ we have $B_*\ge B_3\ge M$. Thus the same margin excludes a competing second singleton.

If menu 2 is a discount then $P_2=Q$ by the formula already proved, since $\Phi(r_2)\le P_1$ and $X(r_2)\le P_3$. If strictly discounted, it satisfies $C_2\ge Q+U$. Otherwise on the contacts from $E$ approaching $(Q,U)$ it would give $X$ since $C_2-B_2<Q$ and $x+y>C_2$. Thus $B_2>U$ and $C_2-P_2\ge U$.

First suppose menu 2 is strictly discounted or is separate with $B_2\ge B_*$. Then it is feasible also at the selected endpoint. It is empty on that endpoint's reverse bundle set by the price bounds. A forward bundle would already have precluded either profitable reverse singleton at $r_2$. For the first singleton this prohibition is unchanged at the endpoint, and for the second use $y>B_*$ and the endpoint margin. A forward first singleton needs $x>Q$, so the definitions of $\Phi,Q$ at the endpoint exclude a reverse first singleton. A forward second singleton needs $y>B_*$ and is safe as well. Mutual feasibility forces equal revenues and contradicts uniqueness of deterministic conditional replies in Theorem 220 of Atashbar (2026a).

It remains to consider separate prices $Q,B_2$ with $B_2<B_*$. Offer instead $P_*,B_2,Q+B_2$ at $r_2$. Its first demand is contained in that of the feasible endpoint premium, since it keeps $P_*,Q$ and lowers $B$. Its second demand is contained in that of the original separate menu. For these menus the gain rate on decreasing the first price $a$ at fixed $B_2,Q$ is
\[
              (3a-2)(B_2+Q-a)+\tfrac32(Q-a)^2>0,
                  \qquad P_*<a<Q .
\]
Both upgrades stay at most one by $B_2<B_*$. This is a strict improvement, ruling out the last case.

\paragraph{The change of direction.}
All comparisons were for regular tuples by Fubini and conditional optimality. Thus the premium set is an interval up to null sets by choosing density points. For price sublevels at or below $Q$ use the premium formula on that interval, and for higher sublevels use the formula in part 1. Each strict sublevel is an interval modulo null sets, being the intersection of an initial and a terminal interval, possibly with the premium interval. Equivalently on a conull set each intermediate price is at most the maximum of the two endpoint prices. Taking a limit point of a minimizing sequence on this set gives the asserted change of direction, with the value at the point itself immaterial.

If $P_1>P_2$ and $P_1\ne Q$, then $P_1=\Phi(r_1)$ by the formulas and monotonicity of the other terms, using $X(r_2)\le P_2$ in all cases. If $P_1=Q>P_2$, then $\Phi(r_1)>P_2$. Otherwise the later premium is feasible earlier by the preceding proof, using $\Phi(r_1)\le P_2$ in place of the lower endpoint. The same mutual comparison or improvement of a separate menu then contradicts optimality.

Take the witnesses for $\Phi(r_1)$ close enough to have $x>P_2$. At $r_2$ the forward buyer gets $X$ since $y<d<B_2$. The reverse first option remains profitable, forcing the reverse second singleton and all the stated strict tests off ties. In particular $S-D>t>p$ is a premium. Theorem 164 and Corollary 221 of Atashbar (2026a) show that at almost every such $x$ this premium persists at almost every smaller second report. This proves part 3.
\end{proof}

\begin{fcorollary}\label{F:lowprop}
For the same $\xi$ and almost every $(t,r')$ with $t>A$, $r'<M+\xi$, $B'<A$ and $k'>A$, almost every $r<r'$ has $k\ge k'$. This holds for both premiums and discounts at the anchor. If neither bidder in this physical order has premiums on $x>A$, $0<y<d$, then neither has premiums on $t>A$, $r<M+\xi$.
\end{fcorollary}
\begin{proof}
The last assertion follows from the initial interval conclusion of Theorem~\ref{F:oneturn}. For discounted anchors Theorem~\ref{F:verticalpressure} would otherwise give positive area with $x>A$, $y>15/64-\epsilon>d$ and $D<r'$, contrary to the margin in Theorem~\ref{F:oneturn}.

For a premium anchor put $Q=k'$, $U=C'-P'$ and $s=Q-P'$. Let $H$ be the limiting essential upper height on $E$ as $x$ tends to $Q$ from below. Then $H\ge U$, $H>1/2$ and $Q+H\ge5/4$. To check the last two inequalities use the height calculation \eqref{eq:height} in the proof of Lemma~\ref{lem:prem}. For $H<A$ that perturbation subtracts from the two branches without and with the first item respectively
\[
 \theta\min((y-B')_+,A-B'),\qquad
 \theta\min(\max(s,y-B'),c-B'), \qquad H<c<A .
\]
Below $U$ the first threshold can only rise. Above $U$ new first awards are possible only at $y>c$ with $x$ arbitrarily near $Q$ from below, safe by the definition of $H$. A new second award requires $y>B'$ and is safe by the margin in Theorem~\ref{F:oneturn}. The utility only decreases, so no competing bundle intervenes. Thus (E.2) and the two algebraic implications there apply unchanged, since $P'>A$. If $H\ge A$ the bounds are immediate.

At an earlier discount with $k<Q$, the contacts at $(Q,H)$ force $C\ge Q+H$ and $B>H$. Indeed they have $p<t$ on $E$, forcing a reverse first award. Earlier premiums have $k=Q$ by Theorem~\ref{F:oneturn}. Throughout the interval $B\le A$ by truncated monotonicity. If $H\ge A$ this already finishes the proof. Otherwise repeat the separation argument of Theorem~\ref{F:verticalhigh} with the following feasibility checks. At all earlier reports a reverse bundle is impossible wherever $x>Q$ or $y>B'$, by the positive purchase at the anchor. Thus $Y$ alone is safe at $y>B'$ by the second-price margin there, and a bundle is safe whenever $x>Q,y>d$ since $p\ge t$ and $D\ge r'$ there.

For $k\uparrow Q$ from below take $\bar P=\max(P,Q)$, $\bar B=B-a$, $\bar C=Q+\bar B$ with fixed sufficiently small $a>0$. The initial change of $P,k$ costs $O(Q-k)$ and the joint cut of $B,C$ has strictly positive rate bounded away from zero since $B\ge H>1/2$. The final menu is feasible by the preceding checks, since $\bar B>B'$, $\bar C-\bar P\ge Q+H-a-1>d$ and $x>\bar P$ already received $X$. This gives uniform separation from $Q$. On this low group $\ell$ stays uniformly below $A$ since otherwise $B\to A$ and $P-k\to0$, and separate prices $P,(A+\max(B',1/2))/2$ give strict limiting gain as in Theorem~\ref{F:verticalhigh}. On the high group $B$ stays uniformly below $A$. For a discount approaching $A$ use the same joint cut at fixed $k\ge Q$, with final second upgrade at least $Q+B-a-1>d$. For a premium its second price is below $U\le H<A$. The crossing comparison and approximate continuity at $r'$ from Theorem~\ref{F:verticalhigh} now apply with these same separated groups. They exclude the low group on a positive length of earlier levels, as required.
\end{proof}

\subsection{Falling axis prices require atoms}\label{F:s43}

The change of direction in Theorem~\ref{F:oneturn} is in the second coordinate. We give a complementary restriction as the first coordinate varies, for premiums that persist to the axis. Use $E_t=\{p<t\}$ and let $V(t)$ be the maximal revenue among all conditional lotteries subject only to forbidding first sales on $E_t$. At almost every $t>A$ for which the premium interval reaches the axis, let $(P(t),B(t),C(t))$ denote the limiting prices as $r\downarrow0$, with
\[
 Q(t)=C(t)-B(t)=q_i(t),\qquad m(t)=B(t)-P(t).
\]
These assertions, the strictly positive limiting premium and optimality for $V(t)$ follow from Theorems 197 and 266 of Atashbar (2026a). No positive width of the pure strip at such a $t$ is required.

\begin{ftheorem}\label{F:axisatom}
At regular levels $u<v$ of these limiting premiums, if $P(v)<Q(u)$ then $m(v)\le m(u)$. If $P(v)<P(u)$, then
\[
 \frac{B(u)-1/(3P(u))}{2}\le m(u)-m(v),
 \qquad
 P(u)-P(v)\le \frac{3P(u)P(v)}{1+3P(u)P(v)}[m(u)-m(v)].
\]
Fix any open interval $I\subset (A,1)$ where the limiting premiums occur almost everywhere and their sizes are essentially bounded below by $\sigma>0$. The functions $P,B,m$ have bounded variation versions on $I$. The decreasing variation of $P$ is entirely at jumps. Each downward jump at $a\in I$ requires
\[
 V(a-)>V(a+),\qquad
 \left|\{(x,y):p(x,y)=a,\ f_-(x,y)>0\}\right|>0 ,
\]
where $f_-$ is the utility of the limiting menu from below. In particular, absent singleton atoms on $I$ in the reverse price distribution, $P$ is nondecreasing there.
\end{ftheorem}
\begin{proof}
At $x>P(v)$ on $E_v$ the positive first option must lose to the second singleton, so $y\ge x+m(v)$ almost everywhere. Since $E_u\subset E_v$ and the earlier contact $\big(Q(u),Q(u)+m(u)\big)$ lies in the essential closure of $E_u$ by Theorem 266 of Atashbar (2026a), this proves the first assertion.

Write $P=P(u)$, $B=B(u)$, $P'=P(v)$, $B'=B(v)$, assuming $P'<P$. The product bound gives $B\ge B'+P-P'>1/(3P)$. Apply Corollary 270 of Atashbar (2026a) to the pure optimum at $u$. For clarity, on $0\le y\le B$ the first threshold is $P$. The lower contact mass in that corollary is $3PB-1>0$, and its comparison level is $1/(3P)$. Thus the essential closure of $E_u$ meets the line $x=P$ at some
\[
                 y\le\frac{B+1/(3P)}{2}<B .
\]
The later constraint gives $y\ge P+m(v)$. Consequently $D=m(u)-m(v)\ge (B-1/(3P))/2$. Since
\[
 2D\ge B-\frac1{3P}
    \ge D+(P-P')+\frac{P-P'}{3PP'},
\]
we obtain $P-P'\le 3PP'D/(1+3PP')$.

Cut $I$ into finitely many consecutive intervals where the oscillation of $Q$ is less than $\sigma$, using the preimages of half-open bins of width $\sigma/2$ under the monotone function $Q$. Isolated endpoints are immaterial. On each piece $m$ is nonincreasing, and $P(u)-P(v)\le 3[m(u)-m(v)]$ for every pair of regular levels $u<v$. Thus $P-3m$ is nondecreasing and the asserted bounded variation follows. Use right continuous versions.

Here is a direct verification that the continuous part of the decreasing variation vanishes. On one such piece let $b_0(m)$ be the positive root of $z(z+m)=1/3$. It is strictly decreasing in $m$. At every continuity point of $P,m$ where $P=b_0(m)$, every later regular price is at least that value by the product bound and monotonicity of $m$. At a continuity point with strict inequality, the first bound on $D$ precludes any decrease on a short neighborhood since the oscillation of $m$ tends to zero there. For an explicit measure argument let $\mu$ be the signed derivative of $P$. On the union of the latter neighborhoods $\mu$ is nonnegative. For the remaining continuity points $a$ we have $\mu((a,b])=P(b)-P(a)\ge0$ for all $b>a$ in the piece. By one-sided differentiation of finite measures relative to $|\mu|$ this precludes negative variation there. Equivalently, at almost every point for the nonatomic part of the negative variation the ratio $\mu((a,b])/|\mu|((a,b])$ tends to $-1$ as $b\downarrow a$, in contradiction to these inequalities. Only the countable jump set and the finitely many cut points remain.

Fix a downward jump $a$ and let subscripts $-,+$ denote limits from the two sides. Both menus are strict premiums by the size bound. They are feasible for $E_a$ by nesting and passage to limits off ties, and their revenues are $V(a-),V(a+)$. Since $V$ is nonincreasing, $V(a-)=V(a)$ by the feasibility of the first menu. Theorem 151 of Atashbar (2026a) excludes a tie of two distinct premiums for that same problem. This proves the strict revenue loss. Applying the first comparison across the jump gives $m_+\le m_-$ and therefore $B_+<B_-$.

We adapt the fee comparison of Theorem 267 of Atashbar (2026a). For every point in the closed support of the joint law of $(x,y,p,D,S)$ with $S=p\le a$, one has $x\le P_+$ and $y\le B_+$. Indeed at regular $t>a$ and a regular $r>0$ tending to zero the reverse bundle strictly wins at such a point, since $r<1/3\le D$ and $t>p$. Strictness in a neighborhood forces the forward utility there to vanish. First let $r\downarrow0$ and then $t\downarrow a$ to obtain the rectangle. Thus there are $h_0,\eta>0$ with $\eta<1/3$ such that any reverse bundle purchase for $a<t<a+h_0$, $0<r<\eta$ requires $x<P_-$ and $y<B_-$ off null sets. Otherwise compactness would give a support point outside that open rectangle with $S-p=0$ and $S\le a$, a contradiction. The earlier premium is empty throughout this rectangle.

For $0<h<h_0$ offer $f_-$ at $a<t<a+h$, $0<r<\eta$. In reverse charge an extra fee $h$ on every nonempty purchase at $(x,y)$ with $f_->0$ and $a\le p<a+h$. The fee only removes purchases. On the changed strip the reverse second singleton cannot win, a reverse bundle was just excluded at every new purchase, and a competing first singleton is excluded by $E_a$ or by the fee. The old conditional revenue is at most $V(a+)$ since it obeys the pure constraint at $t$. By (F.4) the comparison and simultaneous repair give
\[
 \eta h [V(a-)-V(a+)]
        \le 5h\,|\{f_->0,\ a\le p<a+h\}|.
\]
Division and passage to the limit prove the required atom with the stated localization.
\end{proof}

\subsection{How much reverse pressure a persistent upgrade requires}\label{F:s44}

Contact in Theorem~\ref{F:highcommon} might appear compatible with pressure confined to neighborhoods of a single height. A joint change of both bidders' menus imposes a lower bound on the density of those contacts. Where the schedule has a strictly positive finite derivative this gives equality of the reverse first price to the forward report on a set of heights of positive length.

Fix $0<v<A$ and put $K(t)=K_i^v(t)$, $J(y)=(\min(y,A)-v)_+$. For a regular $t>A$ let $E_t$ in this section consist of the $r$ with a discounted forward menu satisfying
\[
                    k>A,\qquad B\le v<B+h(B).
\]
Here $h$ is the function of Theorem~\ref{F:highcommon}. Write $R_t=\es E_t$ for the essential upper endpoint. Define
\[
 \begin{aligned}
 \mathcal G(t)&=\frac{19}{32}K(t)\int_{E_t}\big[B+h(B)-v\big]\,dr,\\
 W_\delta(t)&=\int_v^1\frac1\delta
        \int_{K(t)-\delta J(y)}^{K(t)}
        \mathbf 1_{\{p(x,y)<t\}}\,dx\,dy ,
 \end{aligned}
\]
where the indicator is set to zero off the square.

\begin{ftheorem}\label{F:densitypress}
On any interval $(a,b)\subset(A,1)$ with $K(a+)>A$,
\[
       \int_{\{a<t<b:\ K(t)>K(a+)\}}\mathcal G(t)\,dt
       \ \le\ \liminf_{\delta\downarrow0}\int_a^b(3t-1)W_\delta(t)\,dt .
\]
For almost every $t$ with $K(t)>A$ outside the open intervals of constancy of $K$,
\[
        \mathcal G(t)\le (3t-1)\limsup_{n\to\infty}W_{1/n}(t).
\]
For an open maximal interval of constancy $(c,d)$ with $K(c)>A$, $c>A$ and $K(u)>A$ at some $u<c$, the first inequality holds with the whole interval $(c,b)$ on both sides whenever $c<b<d$. The latter assertion also holds if the right jump at $c$ places the constant level strictly above both $K(c)$ and $A$.

For almost every $t$ with $|E_t|>0$ and $0<K'(t)<\infty$, one has the stronger section test
\[
 \int_{\{y>v:\ p(K(t),y)=t,\ D(K(t),y)\ge R_t,\ S(K(t),y)\ge t+R_t\}}
                   J(y)\,dy\ \ge\ \frac{\mathcal G(t)}{3t-1} .
\]
These section statements hold for any fixed measurable versions of the prices.
\end{ftheorem}

\begin{proof}
By Theorem~\ref{F:highcommon}, $k=K(t)$ on $E_t$. Choose $0<\delta<1$. Change only the forward menus with $a<t<b$, $r\in E_t$, $K(t)>K(a+)+\delta$. In the two-branch variation of that theorem replace its $h$ by $h_0=v-B$, and take $\theta=\delta$. If $h_0=0$ use $D_a=0$. Both branches remain convex with legal slopes. As there, the second allocation never increases. A new first award replaces a second singleton and requires
\[
                  y>v,\qquad K(t)-\delta J(y)<x<K(t).
\]
This follows because $D_b-D_a=\min(y,A)-v$ for $y>v$. The directional gain per menu is bounded below by
\[
 \tfrac32 k(A-B)^2-\tfrac{19}{32}k(v-B)
             =\tfrac{19}{32}k\big[B+h(B)-v\big].
\]
Indeed the upper bound on the first-branch cost in Theorem~\ref{F:highcommon} is valid with any $0<h_0\le h(B)$, and the cost vanishes at zero. The perturbed utilities differ by at most $\delta$ in uniform norm. Dominated convergence in (F.4) therefore gives the left side of the interval inequality as a lower bound on limiting forward gain divided by $\delta$.

On the reverse menus with $x>K(a+)$, $y>v$ set
\[
 u(x,y)=\sup\big(\{a\}\cup\{s\in(a,b):K(s)<x+\delta J(y)\}\big).
\]
Charge an additional fee $(u-p)_+$ on every nonempty purchase. This removes awards only. At a new forward first award the original reverse buyer could not buy the bundle since the forward buyer already got the second good. The raised first price is at least $t$ since $u\ge t$. Thus both changes are simultaneously feasible. At crossed first prices $w$ the cost rate of the fee is at most $3w-1$. In fact the derivative of utility in the fee is minus the indicator of positive surplus off ties. This indicator is one along the entire right edge for $w<1$, and the positive-surplus area is at least $1-w$, so (F.4) gives the bound. This calculation does not require a discount or an upper bound of one on the other adjusted offers.

At these reverse reports $p\ge a$ by definition of $K$. For $p<w<u$, monotonicity gives $K(w)<x+\delta J(y)$ and $x\le K(w)$ almost everywhere by the definition of $K(w)$ and Fubini. The integrated fee cost is therefore bounded by $\delta\int_a^b(3w-1)W_\delta(w)\,dw$. Optimality and repair prove the interval inequality.

Apply the inequality to the sequence $\delta=1/n$ and bound the right side above by the integral of the pointwise upper limit, since $0\le W_\delta\le\int_v^1 J$. At a point $t$ outside all closed nontrivial constant intervals with $K(t-)>A$, take $a=t-\epsilon^2$, $b=t+\epsilon$. Then $K(w)>K(a+)$ throughout $t<w<b$. One-sided differentiation gives the pointwise assertion since the omitted endpoints are countable. For a constant interval with $K(u)>A$ somewhere to its left take $a\uparrow c$, $a<c$, discarding the extra nonnegative gain and bounding the extra cost uniformly by a constant times $c-a$. If the constant level exceeds $K(c)$ and $A$, the same argument works even without a high level to the left. In the construction use $x>\max(A,K(a+))$ and $K(t)>\max(A,K(a+))+\delta$.

Finally almost every $t$ with $0<K'(t)<\infty$ maps to a Lebesgue differentiation point in $x$ for the section integrals of the indicators $\mathbf1_{\{p<z\}}$ on $v<y<1$, with any continuous weight, for all rational $z$. Indeed a null set has null preimage on these levels by decomposing the domain into countably many short intervals and subsets on which $|K(t)-K(t')|\ge|t-t'|/n$ by the derivative lower bound at one endpoint. Countably many weights dense in uniform norm suffice. Equivalently one may include all rational subintervals in $y$ in the differentiation tests. Include also the indicators $\mathbf1_{\{D<z\}}$ and $\mathbf1_{\{S<z\}}$. At $x>K(t)$, $y>v$, a reverse first price below $t$ is impossible. In fact $D\ge R_t$ and $S\ge t+R_t$ there almost everywhere, since every menu on $E_t$ awards both goods and Fubini applies. Right differentiation therefore gives these inequalities and $p\ge t$ at $x=K(t)$ for almost every such $y$. For rational $z>t$,
\[
 \limsup_{\delta\downarrow0} W_\delta(t)
       \ \le\ \int_v^1 J(y)\,\mathbf1_{\{p(K(t),y)<z\}}\,dy .
\]
To justify the variable width, bound $J$ from above by step functions on rational subdivisions with uniform error tending to zero and apply left differentiation to each subinterval. Let $z\downarrow t$ and use the pointwise assertion to conclude.
\end{proof}

\begin{fcorollary}\label{F:heightspread}
Fix $1/2\le v<109/192$. At almost every discounted $(t,r')$ with $t>A$, $B'\le v$, $k'>A$ and $0<K'(t)<\infty$, at least one of the following holds.
\begin{enumerate}
\item A positive area of reverse menus has $x>P'$, $y<\ell'$, $p<t$, $r'-D>t-p$ and $S-D>t$.
\item There is a positive length of strict premiums on $0<r<r'$ at this $t$.
\item The set of $y>v$ where
\[
        p(k',y)=t,\qquad D(k',y)\ge r',\qquad S(k',y)\ge t+r'
\]
has length at least
\[
              \frac{19(109/192-v)r'}{48(3t-1)(A-v)} .
\]
\end{enumerate}
If reverse menus are discounted almost everywhere, $3t-1$ in the third test can be replaced by $2t-5/6$. In particular, if all menus are discounted and $v=1/2$, the length is at least $247 r'/1792$.
\end{fcorollary}
\begin{proof}
When the first alternative fails, apply Theorem~\ref{F:verticalhigh} with the fraction $1/2$ replaced by arbitrarily small positive fractions as in Corollary~\ref{F:verticallimit}. This gives $P\le P'$ almost everywhere at earlier levels. If the second alternative also fails, those earlier levels have $k=k'$ and $B\le\max(1/2,B')\le v$. Thus $R_t\ge r'$ and $\mathcal G(t)\ge 19(109/192-v)r'/48$ since $B+h(B)\ge109/192$. The section test of Theorem~\ref{F:densitypress} and $J\le A-v$ yield the bound.

For discounted reverse menus replace the fee by a joint rise of $p,S$ by $(u-p)_+$. It removes awards only. No new first award in the forward menu faces an opposing bundle because the old second purchase precluded one. At intermediate first level $w$ the cost rate is at most $2w-5/6$ as in the proof of Theorem~\ref{F:pricepressure}. The prices remain canonical, since $S-p\le D$ gives first upgrade at most $w$. This proves the stated improvement throughout the preceding argument. Finally $2t-5/6\le7/6$ gives the last numerical estimate.
\end{proof}

\begin{fcorollary}\label{F:liftedpressure}
For $v<w<1$ put $J_v^*(w)=\int_v^w J(y)\,dy$. At almost every $t$ outside intervals of constancy with $\mathcal G(t)>0$,
\[
        (3t-1)J_v^*(w)<\mathcal G(t)
          \quad\Longrightarrow\quad K_i^w(t)=K_i^v(t).
\]
On a constant interval $(c,d)$ as in Theorem~\ref{F:densitypress}, for $c<t<d$ the same conclusion follows if
\[
 J_v^*(w)\int_c^t (3z-1)\,dz<\int_c^t \mathcal G(z)\,dz .
\]
The coefficient $3z-1$ or $3t-1$ can be replaced by $2z-5/6$ or $2t-5/6$ when the reverse menus are discounted.

In particular suppose all menus are discounted, $v=1/2$, and $K$ has no interval of constancy containing $t$. At almost every such report with $B'\le1/2$, $k'>A$ and $r'\ge1/2$, the upgrade is $K_i^{13/20}(t)$. If also $t\le7/8$ it is $K_i^{A}(t)$ and indeed $K_i^{A+\epsilon}(t)$ for a common $\epsilon>0$.
\end{fcorollary}
\begin{proof}
If $K_i^w(t)<K(t)$, the strip defining $W_\delta(t)$ misses all pressure with $y>w$ for small $\delta$. Thus its upper limit is at most $J_v^*(w)$. On the constant interval the same bound applies uniformly to $W_\delta(z)$ on $c<z<t$ by monotonicity of $K_i^w$. Apply the preceding comparisons. The numerical tests use $\mathcal G(t)\ge247/18432$ by the proof of Corollary~\ref{F:heightspread}, which does not require a nonzero derivative for this bound, and
\[
     \tfrac76 J_{1/2}^*(13/20)=\tfrac76\cdot\tfrac9{800}
       <\tfrac{247}{18432},\qquad
     \tfrac{11}{12} J_{1/2}^*(A)=\tfrac{11}{12}\cdot\tfrac1{72}
       <\tfrac{247}{18432}.
\]
Continuity in $w$ gives the positive common margin. 
\end{proof}

\subsection{A common inverse near the minimum active price}\label{F:s45}

Here we use the menu identification to measure reverse price contacts without a derivative assumption. In particular we can include singular variation of the common pressure function, and we get a separate test inside every jump.

Take $\eta>0$ small. On $(M,M+\eta)$ let $K$ be the common left continuous pressure function in the proofs of Theorems~\ref{F:exactsum} and~\ref{F:exactend}. Set $K(M)=L$. For $L<x<K(M+\eta)$ write
\[
 \begin{aligned}
 T(x)&=\inf\{s\in(M,M+\eta):K(s)>x\},&
 w(s)&=\min(M,q-s),\\
 b(x)&=G(x)-x,&
 g(x)&=w(T(x))\,x[2-3b(x)] .
 \end{aligned}
\]
Thus $g(x)>0$ on this interval. Use the same $\rho$ as in Theorem~\ref{F:expanded}, shrinking $\eta$ as necessary. For each orientation, let $f$ be the reverse utility at $(x,y)$ and put
\[
 \begin{aligned}
 \chi(x,y)&=\int_0^1\big[\mathbf1_{\{f(1,z)>0\}}+
                         \mathbf1_{\{f(z,1)>0\}}\big]\,dz
                 -3\big|\{f>0\}\big|,\\
 H(x)&=\int_{A+\rho}^1\mathbf1_{\{p(x,y)=T(x)\}}\,\chi(x,y)\,dy .
 \end{aligned}
\]
The area in this expression is in the customer's value square. The quantity $\chi$ is the limiting revenue loss per unit increase of a common fee. In particular $0\le\chi\le 3pD-1$ almost everywhere. The lower bound follows because increasing the fee removes purchases only and a conditional gain is impossible. For the upper bound use edge lengths at most one and a no-sale area at most $pD$.

\begin{ftheorem}\label{F:inversepressure}
In every orientation $p(x,y)\ge T(x)$ almost everywhere on the indicated interval of $x$. For every $M\le a<b<M+\eta$,
\[
                  \int_{K(a)}^{K(b)} H(x)\,dx
                        \ge \int_{K(a)}^{K(b)}g(x)\,dx . \tag{F.55}
\]
At every right jump of $K$ at $s$ and every $K(s)\le z<K(s+)$ one also has
\[
                   \int_z^{K(s+)}H(x)\,dx
                        \ge \int_z^{K(s+)}g(x)\,dx . \tag{F.56}
\]
Outside the open jump intervals $(K(s),K(s+))$, for almost every $x$,
\[
 \big|\{y>A+\rho:p(x,y)=T(x)\}\big|
             \ge \frac{g(x)}{3T(x)-1}>0 . \tag{F.57}
\]
In particular, off the jump intervals the four labels and physical orders all attain the same lower price on positive lengths of the corresponding sections. These sets of heights may be different.
\end{ftheorem}
\begin{proof}
For a countable dense set of regular $s$, $p<s$ implies $x\le K(s)$ almost everywhere. This gives $p\ge T(x)$, since $x=K(s)$ is negligible at each of those levels. We have $T(x)>M$ from $K(M+)=L$. For $M<t<M+\eta$ and $0<r<w(t)$ the actual menu is
\[
                    (A,b(K(t)),G(K(t))).
\]
Indeed this is the pure menu. The reverse first prohibition is necessary since $t<A$, $p<t$ implies $D>1/2$ and $w(t)\le q/2<1/2$. No reverse bundle is possible because $t+r<q$. Also $D<r<M$ implies $y\le L$ by part 1 of Theorem~\ref{F:expanded} in the exchanged order, letting $\delta\downarrow0$. The pure menu requires $y>L$ on every second sale. Thus it is feasible, and conditional uniqueness applies.

Fix $a,b$ as in (F.55), and $0<\lambda<b-a$. At $a<t<b$, $0<r<w(t)$ use the same formula with $K(t)$ replaced by
\[
                      k_\lambda(t)=K(\max(a,t-\lambda)).
\]
The new menu still respects the second supply constraint. A first conflict requires $p<t$, $x>k_\lambda(t)$, hence $K(a)<x\le K(b)$, $y>A+\rho$ and $T(x)\ge\max(a,t-\lambda)$. At all reverse reports in this rectangle charge a common extra fee
\[
                 \big(\min(b,T(x)+\lambda)-p\big)_+
\]
on nonempty purchases. It makes the reverse first singleton unprofitable at every potential conflict and can only remove purchases. This proves joint feasibility off null sets.

For $W(x)=F(A,b(x),G(x))$ we have $-W'(x)=x[2-3b(x)]$. The forward gain divided by $\lambda$ is
\[
 \int_a^b\frac{w(t)}{\lambda}
       \int_{k_\lambda(t)}^{K(t)}[-W'(x)]\,dx\,dt .
\]
For almost every $K(a)<x<K(b)$ the inner strip covers that $x$ precisely at $T(x)<t<\min(b,T(x)+\lambda)$ up to endpoints. Indeed $K(t)>x$ holds exactly above $T(x)$ off the endpoint, and the lower threshold must be at most $x$. Left continuity ensures $T(x)<b$. By Fubini and dominated convergence the displayed gain tends to the right side of (F.55), including when $T(x)=a$ on a whole interval.

The fee is bounded by $\lambda$ almost everywhere. At $p>T(x)$ it eventually vanishes. At $p=T(x)$ with $T(x)<b$ it eventually equals $\lambda$, and the fee-changed utility is $(f-\lambda)_+$. Equation (F.4) gives the loss rate $\chi$ by dominated convergence, even at ties on an edge. The absolute loss divided by $\lambda$ is bounded by five. Thus the limiting integrated loss is the left side of (F.55), proving the inequality by optimality.

For (F.56) change only $s<t<s+\lambda$ and $0<r<w(t)$, using the fixed upgrade $z$. It suffices to raise the reverse first singleton to $s+\lambda$ by a common fee wherever $z<x\le K(s+\lambda)$, $y>A+\rho$ and $p<s+\lambda$. There $p\ge s$ almost everywhere. Dividing by $\lambda$ and taking the limit, the gain is $w(s)[W(z)-W(K(s+))]$ and the cost is $\int_z^{K(s+)}H$. Here $T(x)=s$ throughout the open jump interval. This proves (F.56).

By (F.55) the primitive of $H-g$ is nondecreasing on the range of $K$ and hence on its closure by continuity. The complement of the closure in the stated interval consists of the open jump intervals, by monotonicity. At every nonisolated point of the closure where the primitive is differentiable its derivative is nonnegative, by taking difference quotients along the closure. The isolated points are countable. Thus $H\ge g$ there almost everywhere. Use $\chi\le3p-1$ on $p=T(x)$ and $T(x)>M\ge1/3$ to prove (F.57).
\end{proof}

\subsection{Local identity when both second prices keep a margin}\label{F:s46}
We obtain local identity when both second prices keep a margin at distant reports, by changing a range of prices simultaneously. Integrating first in the crossed price avoids a separate error for each jump.

\begin{ftheorem}\label{F:nojumps}
Suppose $U_i<U_j$ and for some $\sigma>0$
\[
 \begin{aligned}
        B_j(x,y)&\ge U_i+4\sigma&&(x>A,\ y>U_i-4\sigma),\\
        B_i(x,y)&\ge U_i+4\sigma&&(x>A,\ y>U_j-4\sigma).
 \end{aligned} \tag{F.58}
\]
Then $q_i=q_j={\rm id}$ locally. In particular this holds if $U_i<U_j$ and both second prices are at least $U_i+4\sigma$ almost everywhere on $x>A$, $y>U_i-4\sigma$.
\end{ftheorem}
\begin{proof}
Write $U=U_i,c=A+U,F=H_i,h=q_i,l=q_j$. Theorem~\ref{F:bothX} in exchanged labels gives $l\le {\rm id}\le h$ locally by inversion. Reduce $\sigma$ to be much smaller than $U_j-U$ and the margins in (F.1). For local $t>A$, $t+r<c+\sigma$, (F.6) and (F.9) give $P_i=h(t),C_i=F(t)$ since (F.58) bounds $E$ by $U-4\sigma$ and $J$ vanishes by (F.1). Both second prices exceed $U+3\sigma$ and $C_j\ge A+U_j$. Both menus are discounted. For local $v>A$ we have
\[
   P_j(x,y)<v,\quad x>A\ \text{local}\quad\Longrightarrow\quad x+y\le F(v+). \tag{F.59}
\]
Indeed above that sum use (F.3) with pure menus of $i$ just above $v$, whose first upgrades are uniformly below $A$. Use a countable dense set and right limits for a common exceptional null set.

\paragraph{One interval of changes.}
Suppose discrepancies occur arbitrarily near $A$. Use the windows of Theorem~\ref{F:movingwindow}, whose selection uses only the ordering, inversion and the local inverse bound. Thus along $b\downarrow A$ take
\[
 \begin{gathered}
 s=b-A,\quad g=b-l(b)>0,\quad t_0=b-g/4,\quad m=b-g/2,\\
 I=(l(t_0),m),\quad J=\{t>t_0:l(t)<m\},\\
 \Omega=\{(t,x):t\in J,\ l(t)<x<m\}
         =\{(t,x):x\in I,\ t_0<t<h(x)\}\quad\text{a.e.}
 \end{gathered}
\]
Here $|I|,|J|=O(g)$, the levels in $I,J$ and their schedule values are within $Kg$ of $b$ for fixed $K$, and $Z=|\Omega|\ge g^2/8$. Also $l(t)-A$ on $J$ is at least a fixed multiple of $s$. Either $g$ is comparable to $s$ or we use (F.48) as there. Set
\[
              \eta=g/\sqrt s,\qquad W(t)=F(t)-b-(K+4)\eta .
\]
Thus $g=o(\eta)$, $s\eta=o(g)$, and $W$ is nondecreasing with uniform limit $U$ on $J$. We need no bound on the oscillation of $F$ relative to $g$. Work in sum units in the mixture of the two bidder labelings. Physical bidder one faces $(t,r)$ with own values $(x,y)$.

\paragraph{Bidder one.}
For $t\in J$, $t+r<c+\sigma$, put $p=P_j(t,r)$, $P=h(t)$ and $w=F(t)-P$. Change only when $p<m$. Write $d=m-p$, $\theta=d/\eta$. Use the lower rule of Theorem~\ref{F:movingwindow} everywhere on this set. Replace the $j$ first singleton paired with empty and the two first singletons paired together by
\[
           x-m,\qquad 2x-m-P,\qquad x-p+\theta(y-w) .
\]
Keep all other pairs unchanged. There is no surcharge. Since $l(t)\le p<m<t_0<P$, we have $d=O(g)$ and $\theta=O(\sqrt s)$. By (F.59) a change requires $t+r\le F(m+)=c+o(1)$.

The first supply calculation in Theorem~\ref{F:movingwindow} only uses $l(t)\le p<m$. There is no extra double first award, since below $P$ the raised double loses to the raised single, and the $i$ bundle paired with the $j$ first singleton loses to the tilt at $y<w$. At $y\ge w$ the tilt weakly improves the old single. A new single first unit from zero requires the tilt, with
\[
 p-\theta(y-w)<x<p,\qquad 0<y-w\le(P-p)/(1-\theta).
\]
Thus for some fixed large $K_1$,
\[
            A<x<m,\quad |x-b|\le K_1g,\qquad |x+y-F(t)|\le K_1g. \tag{F.60}
\]
Here $\theta g=o(s)$. For second supply at a local $x>A$, both reverse second singletons are excluded by (F.1), and the reverse $j$ bundle by $t+r\le c+o(1)$.
At more distant $x>P$ a new second unit requires $y\ge w-\eta>U-4\sigma$ by comparison with the raised planes. Both reverse bundles were impossible and (F.58) excludes the reverse $j$ second singleton. A pair with two second units cannot replace the affected cells since one can retain the $j$ first singleton paired with the proposed $i$ choice. Thus at most one extra second unit is needed.

\paragraph{Bidder two.}
In label $i$, for $x\in I$, cut $h(x)$ at fixed bundle and second prices to the lower endpoint of
\[
                   \{t_0<t<h(x):y<W(t)\}
\]
whenever this set has positive length. The set is a suffix interval up to endpoints. Here $x+y<c+\sigma$ and the cut is $O(g)$ so discount is preserved. Any new first purchase must have $(t,x)\in\Omega$, $y<W(t)$ and $t+r\le F(x)$. Indeed the original first upgrade is below $A$ and $t>A$, so a profitable original bundle already forced a first purchase. At these reports bidder one cannot buy the first item. If $p\ge m$ both first singletons are unprofitable. Otherwise $x<m$, $y<w-\eta$ and the tilt cannot win. Both bundles have negative surplus of magnitude at least $\eta$ since $x+y<F(t)-2\eta$ and $C_j\ge A+U_j$. Even paired with an old first surplus of order $g$, they lose. This cut adds no second awards.

To cover (F.60), for every $A<x<m$ with $|x-b|\le K_1g$ put
\[
       v_*(x,y)=\es\{t\in J:|x+y-F(t)|\le K_1g\},
\]
taking zero on null sections. In label $j$ raise $p_0=P_j(x,y)$ to $\max(p_0,v_*)$ at fixed other prices.
This is in the discounted local band with $y=U+o(1)$ when a change occurs. The $j$ bundle already costs more than $t+r$ in (F.60). Thus at every new tilt purchase up to null sets, bidder two has at most one first unit. Both changes in bidder two may act on the same menu pair. The cut adds first units only where bidder one obtains none and the rise removes first units.

A new second award from this rise at customer values $(t',r')$ requires $t'>A$ and $r'>A+U_j-v_*\ge U_j-o(1)$. Bidder one has no change there. The new award occurs in the labeling where bidder two has role $j$. In that labeling the old first purchase of bidder two excludes a bundle for bidder one, who has role $i$, and the second line of (F.58) excludes bidder one's second singleton, since $y=U+o(1)$. In the other labeling no change adds a second award, so at most one second unit is used there. Thus at most two second units are used in total. All the changes are measurable by section integration and inversion.

\paragraph{Cost of the correction.}
The rise at $p_0$ has rate $O(s)$ since the bundle price is fixed and the crossed prices are between $A$ and $b+O(g)$. Also $p_0\ge l(x)\ge b-O(g)$ throughout the change region. Indeed use $l(x)\ge x-2g$ by (F.48) when $g=o(s)$, and $l(x)\ge A$ when $g$ is comparable to $s$. For $p_0<v<v_*$ we have
\[
               F(v+)-K_1g\le x+y\le F(v+).
\]
The upper bound is (F.59), and the lower one follows by taking eligible $t>v$. Hence the cost integrated over $x,v,y$ is $O(sg^3)=o(gZ)$.

\paragraph{Matching the principal terms.}
At each changed $(t,r)$ bidder one's cost is bounded above by
\[
           d\big[(3m-2)w+O(g\eta+g^2)\big].
\]
Indeed adding the tilt alone increases utility on a set of both widths $O(g)$ and by $O(d)$, by comparison with empty and the $i$ bundle paired with the old $j$ singleton. At intermediate price increment $z\in(0,d)$ the right edge loss is at most $w-z$, with no top loss. Below $w-\eta$ the affected cells cover $x>p+z$, and up to $w-z$ the double first cell covers $x>P+z$. Substituting in (F.4) gives the bound as in Theorem~\ref{F:movingwindow}.

Integrate $d$ as the length of $p<x<m$. Every crossed pair belongs to $\Omega$, and at almost every such pair (F.59) gives $r\le F(x)-t$. The total cost including the correction is at most
\[
       (3m-2)\int_\Omega (F(x)-t)(F(t)-h(t))\,dt\,dx+o(gZ).
\]
The cut in label $i$ gains exactly
\[
       \int_\Omega (3t-2)(F(x)-t) W(t)\,dt\,dx .
\]
Since $F(t)-h(t)-W(t)=O(\eta)$ and $s\eta=o(g)$, the difference is at least
\[
             3(t_0-m)(U^2-o(1)) Z-o(gZ)>0 .
\]
Dividing by two and applying repair gives the contradiction.
\end{proof}

Under the standing assumption, Corollary~\ref{F:identityproved} gives local identity without either test. Its proof uses the present theorem only when both lines of (F.58) hold.

\subsection{Unequal heights with simultaneous low second prices}\label{F:s47}

The preceding comparison also works when the higher first schedule has a variable second upgrade on the region of the exchange. This isolates a simultaneous obstruction in the two labels, provided their first schedules are ordered in the indicated direction.

\begin{ftheorem}\label{F:jointgap}
Assume $U=U_i<U_j$ and $q_j\le {\rm id}\le q_i$ on an initial right interval. Suppose for some $\sigma>0$ both tests hold almost everywhere.
\begin{enumerate}
\item For $x>A$, $y>U-4\sigma$, one has $\max(B_i,B_j)(x,y)\ge U+4\sigma$.
\item For $x>A$, $y>U_j-4\sigma$, one has $B_i(x,y)\ge U+4\sigma$.
\end{enumerate}
Then both schedules are locally the identity. The second test holds for some $\sigma>0$ exactly when (F.2) fails for some $e>0$ in order $i$, that is, when $\mathcal D_i$ is empty. If $\mathcal D_i$ is empty and both labels are discounted at $x>A$, any failure of local identity with this ordering requires an essential cluster, at some $X>A$, of the form
\[
           x\longrightarrow X,\qquad y\longrightarrow U,\qquad
           \max(B_i(x,y),B_j(x,y))\longrightarrow U .
\]
\end{ftheorem}
\begin{proof}
Use the notation and windows of Theorem~\ref{F:nojumps}, decreasing $\sigma$ as there. On $t>A$ local and $t+r<c+\sigma$ we still have $P_i=h(t)$ and both second prices above $U+3\sigma$. But (F.9) now gives
\[
 C_i(t,r)=h(t)+w_t(r),\quad
 w_t(r)=\max(u_i(t),E(r)),\quad
 E(r)=\es_{\{x>A,\ B_j(x,y)<r\}} y .
\]
The extension down to $A$ in the supremum follows by (F.1), and the term $J$ in (F.9) is zero as before. Equation (F.59) is unchanged.

Use bidder one's planes from Theorem~\ref{F:nojumps} with $w=w_t(r)$. No double first award is added by precisely the same comparisons. A new single first award from zero satisfies $A<x<m$, $|x-b|\le K_1g$ and $x+y\ge F(t)-K_1g$ since $w_t(r)\ge F(t)-h(t)$. If $x+y>F(t)$, then $P_j(x,y)\ge t$ by (F.59) at continuity points of $F$. Thus we use exactly the old correction for bidder two on (F.60), with the same cost. At $t'>A$, $r'>U_j-o(1)$ the correction can add a second unit in label $j$. The old first purchase by bidder two in label $j$ precludes a bundle for bidder one in label $i$, and the second test precludes its second singleton as well. Thus at most one second unit is used by the other copy, and in the copy with the change no opposing second unit is used.

For new second units from bidder one's planes at a local $x>A$ the previous check is unchanged, since $t+r\le c+o(1)$. For distant $x>P$ a new second unit requires
\[
   y\ge\min(w_t(r),C_j(t,r)-p)-\eta>U-4\sigma
\]
by comparison with the raised planes. The two original first purchases preclude both reverse bundles and the first test leaves one second unit free. As before the replacement cannot change a pair awarding no second units to one awarding two. Bidder two's correction is absent at these customer values $t,r$ since under the correction any added second unit requires $r>U_j-o(1)$.

Use bidder two's same cut in $h(x)$ at $y<W(t)$, at each stage capping its bundle price by the sum of its singleton prices. This adds no second awards. Every additional first award requires $(t,x)\in\Omega$ and $y<W(t)$ by discount before and after the cut. Thus $x+y<F(t)-2\eta$ and $y<w_t(r)-\eta$ whenever the latter notation applies. When $t+r\le F(x)$ the old supply check applies. Even when $t+r>F(x)$ we have $p\ge x$ by (F.59) for almost all crossed pairs. The opposing $i$ first price is at least $h(t)>x$ by (F.1), the two bundle prices exceed $x+y$ by fixed multiples of $\eta$, and any activated tilt loses as before. This proves feasibility.

In the cost bound for bidder one use $w'=\min(w_t(r),C_j(t,r)-p)$ for the height of the double first cell. The tilt alone costs at most $O(dg^2)$ by its comparison with the $i$ bundle paired with the $j$ first singleton, even when $w_t(r)$ approaches one. At intermediate raise $z<d$ the right edge loss length is at most $w'-z$. The affected cells contain $x>p+z$ below $w'-\eta$ and the double first cell contains $x>P+z$ up to $w'-z$, since either component replacing its first singleton by the bundle loses at least $z$ there. The estimate of Theorem~\ref{F:nojumps} holds with $w'$ and hence with $w_t(r)$. Its total cost including correction is at most
\[
     (3m-2)\int_\Omega\int_0^{F(x)-t} w_t(r)\,dr\,dt\,dx +o(gZ).
\]
The cut earns at least
\[
      \int_\Omega(3t-2)\int_0^{W(t)}
                \big[h(x)-t+w_x(y)\big]\,dy\,dt\,dx .
\]
Indeed before reaching separate prices this is exact and afterwards the rate $2t-1$ dominates the integrand. The two inner integrals are
\[
 \begin{aligned}
 &(F(x)-t)u_i(t)+\int_0^{F(x)-t}(E(r)-u_i(t))_+\,dr,\\
 &W(t)(F(x)-t)+\int_0^{W(t)}(E(y)-u_i(x))_+\,dy ,
 \end{aligned}
\]
respectively. The second is at least the first minus $O(\eta)$ uniformly since $u_i(x)\le u_i(t)+O(g)$ by monotonicity of $F$ and $t>x$, $W(t)=u_i(t)+O(\eta)$ and $W(t)\ge F(x)-t-O(\eta)$. The first is at least $U^2-o(1)$. Thus the net gain is again at least $3(t_0-m)(U^2-o(1))Z-o(gZ)>0$.

The assertion about the second test follows from (F.1), (F.2) and compactness. For the discounted assertion, $\max(B_i,B_j)\ge y$ almost everywhere at $x>A$, by considering a positive-area set with both prices below a common rational number less than $y$ and pairing reports in that set. Failure of the first test for every $\sigma$ now gives the stated cluster, away from $A$ by (F.1).
\end{proof}

\begin{fcorollary}\label{F:driftslope}
Suppose $\mathcal D_i$ is empty and both labels are discounted at $x>A$. Let $U=U_i<U_j$ and $q_j\le {\rm id}\le q_i$ locally. Failure of local identity then requires
\[
              \limsup_{t\downarrow A}\frac{t-q_j(t)}{t-A}
                        \ge 1-\frac{1}{6U^2}.
\]
\end{fcorollary}
\begin{proof}
Suppose the upper limit is strictly smaller. Choose $D,\xi,b,g,m,t_0,I,J,Z$ as in the window argument of Theorem~\ref{F:simultest}. This selection uses only the assumed upper limit and the ordered inverse schedules. In particular $3U^2(1-2\xi)>(D+4\xi)/2$, $h(t)-t\le Dg$ and $d_0(t)=m-l(t)\le3\xi g$ on $J$. The bound $l(x)\ge b-O(g)$ for the correction still follows from that selection, using the lower linear estimate if $g$ is comparable to $s$ and the controlled supremum otherwise.

Repeat the proof of Theorem~\ref{F:jointgap} without the first test. Instead, where bidder one is changed and $r\ge F(t)-h(t)-d$, raise the $j$ first and bundle prices together by $d=m-p$. This only removes awards by discount. It blocks the opposite cut since $x<m$, $x+y<F(t)-2\eta$ wherever the cut adds a first unit. At every remaining change, a new second unit from the original double first cell with $x>P+d$ needs
\[
           y\ge\min(w_t(r),C_j(t,r)-p)-d\ge F(t)-h(t)-d>r .
\]
Indeed the tilt loses below $w_t(r)$ to the raised double at such $x$, and switching to either bundle requires the indicated height. Thus $\max(B_i,B_j)(x,y)\ge y$ suffices for second supply, while $x\le P+d$ is local when a new second unit is possible. The second test holds since $\mathcal D_i$ is empty, so the same correction remains valid.

By (F.59), $p<m$ requires $r\le F(m+)-t\le F(t)-t$. Thus each exceptional interval has length at most $h(t)-t+d_0(t)\le(D+3\xi)g$. The joint rise costs at most $1/2+o(1)$ per unit as in Theorem~\ref{F:simultest}. Keeping the same upper bound on all other costs, and noting that $t_0-m=(1-2\xi)g$, gives net gain at least
\[
  \big[3U^2(1-2\xi)-(D+3\xi)/2-o(1)\big]gZ>0.
\]
This contradiction proves the assertion.
\end{proof}

\subsection{High upgrades cannot fall along the first coordinate}\label{F:s48}

We give a propagation argument in the direction complementary to Corollary~\ref{F:lowprop}. The conclusion on the axis uses the pure problem for the entire interval $A<t<1$. We keep the common $\xi$ of Theorem~\ref{F:oneturn} and put
\[
          k(t,r)=C_i(t,r)-B_i(t,r),\qquad
          k^+(t,r)=\max(A,k(t,r)).
\]

\begin{ftheorem}\label{F:axisrise}
For each $d>0$ there is $\epsilon_d>0$ such that in every orientation, almost everywhere on $A<t_0<t_1<1$, $0<r<M+\xi$,
\[
       B_i(t_1,r)\le A+\epsilon_d
       \quad\Longrightarrow\quad
       k^+(t_0,r)-k^+(t_1,r)<d .
\]
Consequently for almost every such $r$ the truncated upgrade $k^+$ has a nondecreasing version in $t$ on the initial interval where $B_i(t,r)\le A$.
\end{ftheorem}

\begin{proof}
Take $d<1/3$ and put $\alpha=d/2$. At a fixed regular $r$ index two regular first coordinates in increasing order by $u,v$, writing $k_u,P_u$ and so forth. We use the common conull set on which the conditional constraints, conditional optimality, the contact estimates and truncated monotonicity hold. In particular $\max(A,B)$ is nondecreasing along this line by Corollary~\ref{F:horglobal} with the goods exchanged. Bounds below that use witnesses on a positive area apply at any pair of these regular levels, since for the two levels we may discard both exceptional null sets of buyer values.

\paragraph{Separation before a decline.}
Suppose
\[
 k_u\ge A+\alpha,\qquad k_v\le k_u-\alpha,\qquad B_v\le A+\epsilon,
                   \qquad 0<\epsilon<\alpha/4 .
\]
Then $B_u<A-\alpha/4$. Indeed otherwise $C_v<C_u-\alpha/2$ and $B_u\le A+\epsilon$. A small cut in $C_u$ at fixed singletons is feasible. Every new bundle requires $x>k_u-o(1)>A$, $y>C_u-P_u-o(1)>11/50$, since $C_u-P_u\ge k_u+B_u-1$. At the later level it gives the first good for sure by $x>k_v$, $x+y>C_v$, irrespective of premium or discount. No reverse first award is therefore possible at the earlier level either, by monotonicity in the rival buyer's own first value. A reverse second singleton is excluded by the margin $D\ge M+\xi$ on $x>A$, $y>11/50$ in Theorem~\ref{F:oneturn}. At a strict premium this cut is profitable by Appendix~\ref{app:reserve}. On a discount, including separation, with $z=P_u-k_u\ge0$ its rate is
\[
 2B_u-1+(3k_u-2)z+\tfrac32z^2+(2-3B_u)k_u>0 ,
\]
using $A-\alpha/4\le B_u\le A+\epsilon$. This proves the claim.

At each such $u$ let $H_u$ be the limiting essential upper height of the contacts $\{p<u,\ x>A,\ y>11/50\}$ as $x$ approaches $k_u$ from the left. For a discount Theorem~\ref{F:highcommon} gives $H_u\ge B_u+h(B_u)$. For a premium, with $s=k_u-P_u$, Theorem~\ref{F:oneturn} and the height test in Corollary~\ref{F:lowprop} give $H_u\ge B_u+s$ and, if $H_u<A$,
\[
 (H_u-1/2)^2\ge (B_u-1/2)^2+\tfrac32 k_u(A-H_u)^2
                 +(2-3P_u)s(B_u+s/2)-s^3/2 .
\]
Thus for a common $\mu=\mu(d)>0$ independent of $\epsilon$,
\[
            H_u\ge\max(B_u,C_u-P_u),\qquad H_u\ge B_u+\mu .
\]
In fact a vanishing gap in the premium case would force $s\to0$ with $B_u\le A-\alpha/4$, contradicting the displayed inequality by compactness.

At the contacts the reverse buyer takes the first item at $u$, since $D\ge M+\xi>r$. This remains true at every later regular level $v'$ at the same $r$. If $k_{v'}<k_u$, the later menu cannot be a premium since it would then give the first item at $x>k_{v'}$. It must satisfy
\[
        P_{v'}\ge k_u,\qquad C_{v'}\ge k_u+H_u,
          \qquad B_{v'}\ge B_u+\mu+k_u-k_{v'} .
\]
The first two inequalities follow by excluding $x>P_{v'}$ and $x+y>C_{v'}$ on the contacts near $k_u$.

\paragraph{A finite sequence test.}
Consider any increasing finite list of regular levels beginning at $t_0$ and ending at $t_1$, with $k^+(t_0,r)-k^+(t_1,r)\ge d$ and $B_i(t_1,r)\le A+\epsilon$. Record the first level and each subsequent strict new minimum of $k$ until the recorded value first falls below $k(t_0,r)-\alpha$. Every record before this last one satisfies the separation hypotheses with $v=t_1$. Thus each successive record increases $B$ by at least $\mu$. There can be at most $N=1+\lceil 1/\mu\rceil$ such changes. Some record drop has size at least $\lambda=\alpha/N$, and the adjacent drop immediately into this record is at least as large. Its starting level also satisfies the separation hypotheses with $v=t_1$. Choose $\epsilon_d<\min(\alpha/4,\lambda/4)$.

\paragraph{The gain at an adjacent drop.}
Write $1,2$ for the adjacent menus just obtained with $\epsilon=\epsilon_d$, and $\Delta=k_1-k_2\ge\lambda$. In their summed menu raise only the price of the pair consisting of the first menu's second singleton and the second menu's bundle. The strict cell of this pair is
\[
       k_2<x<k_1,\qquad y>m(x):=\max(B_1,B_1+x-P_1,C_2-x).
\]
Here $P_2\ge k_1$ and $C_2\ge k_1+\max(B_1,C_1-P_1)$, so $m(x)=C_2-x\le B_2\le A+\epsilon_d$. The right edge loses nothing, even at $k_1=1$, since the first bundle is then available at equal utility there on the cell closure. The other possible pairing with slopes $(1,2)$ costs $\Delta$ more. Thus the gain derivative by (F.4) in sum units is
\[
          3\int_{k_2}^{k_1}(A-m(x))\,dx
                 \ge 3\Delta(\Delta/2-\epsilon_d)>0.
\]
These bounds survive on the compact closure of the indicated pairs. By continuity of revenue a finite set of small positive price increments therefore gives a uniform strictly positive best gain. All changes take place on the old cell up to ties. Neither reverse evaluation there awards the second good, and the higher evaluation awards no first good either. Monotonicity of its first allocation excludes the first good at the lower evaluation as well.

\paragraph{From lists to smoothing.}
If the claimed implication failed on positive measure, pass to $z=-\log(1-t)$ in a bounded subinterval of the transformed domain. By Fubini some fixed spacing $l>0$ gives a positive area $E$ of $(z,r)$ for which the endpoints $z,z+l$ violate it. For every integer $n$ sample the $n+1$ equally spaced levels between these endpoints. Almost every such list consists of regular points, by translation and Fubini. The preceding test shows that the area of starting pairs for profitable adjacent drops at spacing $l/n$ is at least $|E|/n$, by taking the union of the $n$ translated sets.

Now smooth the first rival coordinate as in Lemma~\ref{F:floor}, choosing $\tau>0$ by $\log((1+\tau)/(1-\tau))=l/n$. The evaluations $t\pm\tau(1-t)$ have exactly this spacing, with the change from the lower transformed level to the center having Jacobian bounded below on the chosen bounded interval. On the profitable pairs apply the preceding uniform gain to the mean, dividing sum units by two. The reverse evaluations give zero allocations there, so the change is feasible. The gain of order at least $1/n$ contradicts the original smoothing cost $O(\tau^2)=O(n^{-2})$. This proves the implication. Intersecting over a sequence $d\downarrow0$ gives the monotone version by taking essential one-sided limits on the indicated initial interval.
\end{proof}

\begin{fcorollary}\label{F:axisterminal}
There is a nondecreasing left continuous function $K_i^{\rm ax}(t)$ on $A<t\le1$ equal to the truncated first upgrade in the deterministic pure optimum at $t$, even if the pure strip is empty. Almost everywhere,
\[
 K_i^{\rm ax}(t)=\operatorname*{ess\,lim}_{r\downarrow0} k^+(t,r),
 \qquad
 r<M+\xi,\quad B_i(t,r)<A\quad\Longrightarrow\quad k(t,r)\le K_i^{\rm ax}(t).
\]
In particular the pure problems with first upgrade strictly above $A$ occupy a terminal interval, possibly empty.

For a persistent cluster as in the second alternative of Corollary~\ref{F:verticallimit}, or any drop cluster with $R<M+\xi$, one has
\[
      K_i^{\rm ax}(1)\ge k_*,\qquad K_i^{\rm ax}(t)\ge k_*\quad(T<t<1).
\]
Thus any such cluster with $k_*>A$ forces a nonempty terminal interval of high pure upgrades, including when $T=1$. On that interval every pure first award requires $x>A$.
\end{fcorollary}
\begin{proof}
By Corollary 198 of Atashbar (2026a) a deterministic pure maximizer exists at every $t$. Theorem 151 of Atashbar (2026a) gives a common upgrade in case of a tie. Indeed its pair is a premium and a separate menu, and the small-price coordinate of the separate menu cannot be the first since the reverse first prohibition has essential first supremum $q_i(t)>A$. Thus the two first upgrades are both the larger separate price. Each pure second price is at most $A$. At strict discount one may otherwise cut the second price at fixed bundle price to improve revenue, shrinking first demand, and at separation one may optimize the second price independently. At a premium with $B>A$, $P\ge A$, one may cut $B,C$ jointly with positive gain rate by the premium calculation of Theorem~\ref{F:verticalhigh}. First demand only shrinks. If $P<A$, a pure premium with $B>A$ is also excluded by the same rate $2B-1-(3P-2)s-3s^2/2>0$, since $s\le1-B<1/3$.

For almost every $t$, Theorem 197 of Atashbar (2026a) gives convergence of conditional revenue to pure revenue as $r\downarrow0$ off null sets. Every cluster of regular triples is feasible for the pure problem, since $r<1/3$ and the allocations converge off buyer ties. Thus the truncated upgrade has the stated limit and $\limsup^{\rm ess}_{r\downarrow0}B_i(t,r)\le A$. Apply Theorem~\ref{F:axisrise} along common regular levels $r\downarrow0$ for almost every pair $t_0<t_1$, first at fixed $d$ and then letting $d\downarrow0$. This gives monotonicity almost everywhere. For any increasing sequence tending to $t$ from below, the pure constraints increase to the constraint at $t$ by $\{p<t\}=\bigcup_n\{p<t_n\}$. A cluster of pure maximizers from the left is feasible there and its revenue is at least the pure optimum by nesting, hence equal to it. The common upgrade therefore gives left continuity even at $1$, and monotonicity follows everywhere.

The second inequality follows from Corollary~\ref{F:lowprop} and the trace. For the first type of cluster take $e<R/2$ in the persistence statement and pass to the axis on the specified positive length of levels. For the second type, positive-area approximants have $B<A$, $r<M+\xi$ and $k>k_*-e$ for every sufficiently small $e$. Again use the trace inequality. In either case monotonicity and passage to the limit give the stated bounds, and left continuity at $1$ rules out a high upgrade confined to the endpoint. A discounted pure menu with $k>A$ needs $x>k$ for a first award. A premium in the trace has $P\ge A$ by the reserve. The same holds for pure maximizers selected as left limits. In the tie of Theorem 151 of Atashbar (2026a) the premium's second price is below $1/2$, hence $P>A$ by the product bound. This proves the last assertion.
\end{proof}

\subsection{Order of the entire upgrade on the axis}\label{F:s49}

The high-upgrade comparison has a stronger consequence if we restrict the second coordinate to $r<1/3$. This strip still reaches first reports arbitrarily close to one.

\begin{ftheorem}\label{F:fullaxis}
The conclusion of Theorem~\ref{F:axisrise} holds with $0<t_0<t_1<1$, $0<r<1/3$ and the actual upgrade $k$ in place of $k^+$. In particular the deterministic pure maximizing menus have a common first upgrade at any given level $0<t\le1$ in a given orientation. Denote this upgrade by $K_i^{\rm pure}(t)$. It is nondecreasing and left continuous on the entire interval, with $K_i^{\rm pure}(t)=L$ below $M$. Its truncation at $A$ agrees with $K_i^{\rm ax}$ above $A$.

At almost every ordered pair of reports $0<t_0<t_1<1$ with the same $r<1/3$, write $P_j,B_j,C_j,k_j$ for the prices and upgrades at $t_j$ for $j=0,1$. Then
\[
             P_0>A,\quad k_1<P_0
                          \quad\Longrightarrow\quad C_1\ge C_0 .
\]
In particular on any interval of first coordinates above $A$ on which the axis upgrade stays at or below $A$, the pure bundle price is also nondecreasing.
\end{ftheorem}
\begin{proof}
On $r<1/3$ the reverse buyer cannot buy the second singleton. At all regular menus $P\ge A$. For $t>A$ this is the reserve, and for $t\le A$ Theorem 84 of Atashbar (2026a) excludes premiums since $q_i(t)\le A$, and gives $P\ge A$.

For the bundle assertion a failure necessarily has $k_1<P_0$ and $C_1<C_0$. If $C_0=P_0$, a small cut of $P_0$ is possible at strict gain, since a new first award has $x>k_1$ and $x+y>C_1$. At the later report this forces a first award, so at the earlier evaluation the reverse buyer cannot take that good by own monotonicity. The cut adds no second demand. If $C_0>P_0$, choose $\max(0,C_1-P_0)<b<C_0-P_0$. The offer $(1,\theta)$ at $P_0+\theta b$ for small positive $\theta$ requires $x>P_0-\theta>k_1$ and $x+y>P_0+b>C_1$ whenever it wins strictly. Again there is no reverse first award, and thus no reverse purchase at all. The revenue derivative is positive because the old first singleton cell at each height has length at most $1-P_0<1/3$ and reaches the right edge whenever nonempty. In fact on a positive length of heights just below $C_0-P_0$ the first singleton is best on that edge, possibly tied with empty if $P_0=1$, by $C_0-B_0\le1$. The increment there is $\theta(y-b)_+$. Equation (F.4) gives the gain also in the edge tie case. This proves the implication.

\paragraph{No downward steps.}
Fix $0<d<1/3$ and put $\alpha=d/2$, allowing $0<\epsilon<\min(\alpha/4,L/4)$. As in Theorem~\ref{F:axisrise} take regular $u<v$ with $k_v\le k_u-\alpha$ and $B_v\le A+\epsilon$. The whole interval up to $v$ has $B\le A+\epsilon$ by truncated monotonicity, whence every $k$ there is at least $L-\epsilon$. We claim $B_u<A-\alpha/4$. Otherwise $C_v<C_u-\alpha/2$ and a small cut of $C_u$ is feasible by the bundle test of Theorem~\ref{F:axisrise}, now using $r<1/3$ directly to exclude a reverse second singleton. The cut has strictly positive gain at a premium as there. On a discount the gain rate is
\[
             -F_C=\tfrac13-\tfrac32(C_u-2A)^2+
                        \tfrac32[(P_u-A)^2+(B_u-A)^2]>0.
\]
Indeed $q<C_u\le 2A+1/3+\epsilon$ and $2A-q=\sqrt2/3$. This proves the claim.

At a discounted $u$, put $a=A-B_u$ and $h_0=k_u a^2/2$. In the proof of Theorem~\ref{F:highcommon} use $h_0$ in place of $h(B_u)$. This number is strictly between zero and $a$. The proof of feasibility in the absence of contacts is unchanged. Its first gain parenthesis is $3k_u a^2/2$, and its second parenthesis is at most $2h_0$ simply by $0\le D_a\le h_0$ and $T\le1$ in the notation there. Thus the test is strictly profitable in the absence of contacts. It forces reverse pressure at $x$ arbitrarily close to $k_u$ from below with $y>B_u+h_0$. In particular $h_0\ge L\alpha^2/64$ uniformly. For a premium $u$ the contact argument in Theorem~\ref{F:axisrise} applies unchanged since then $u>A$.

These contacts remain reverse first awards at any later regular level. Thus for a fixed $\mu>0$ as in Theorem~\ref{F:axisrise}, whenever $u'>u$ and $k_{u'}<k_u$,
\[
   P_{u'}\ge k_u,\qquad
   C_{u'}\ge k_u+\max(B_u+\mu,C_u-P_u).
\]
Indeed a later premium would give the first good above $k_{u'}$, and on a later discount the conclusion follows by taking the contact limit. This argument works also when the contact has first coordinate below $A$ since $r<1/3$.

Now use the finite lists in Theorem~\ref{F:axisrise} with $k(t_0,r)-k(t_1,r)\ge d$. Every record before first dropping by $\alpha$ meets the hypotheses just verified with $v=t_1$, as does the level immediately preceding any such new minimum up to and including the first drop by $\alpha$. Each record change increases $B$ by at least $\mu$. Hence some adjacent drop has size at least $\lambda=\alpha/(1+\lceil1/\mu\rceil)$. After imposing also $\epsilon_d<\lambda/4$, the cell and gain estimates and the translated-list smoothing in Theorem~\ref{F:axisrise} apply verbatim. This proves the full upgrade assertion on the strip.

The trace and left limit argument of Corollary~\ref{F:axisterminal} now gives the nondecreasing, left continuous untruncated upgrade on the whole axis. For $t\le A$ there is a pure strip and its maximizing discounted triple has first price $A$, second price at most $A$ and positive discount bounded below, by the pure results in Appendix~\ref{app:reserve}. These conclusions pass to all levels up to $A$ by the nested pure problems from the left. Theorem 151 of Atashbar (2026a) precludes an alternative to a strict discount. The pure monopoly formula below $M$ gives $L$.

For the final assertion, for $t>A$ every pure first price is strictly above $A$ by the reserve with the uniform bound $P_i(t,r)\ge A+\lambda_\delta$ at $t>A+\delta$ following from $q_j(A+)=A$. This holds for limits from the left, and also for any alternative in Theorem 151 of Atashbar (2026a) by the product bound and the listed form of a tie. If the pure upgrade is at most $A$, the pure menu is consequently strictly discounted and unique. Its triple is the essential limit as $r\downarrow0$. Apply the bundle comparison along regular $r$ tending to zero and use left continuity through the same nested pure limit argument.
\end{proof}

\subsection{Comparing both bidder orders by ranking pairs of reports}\label{F:s50}

The next comparison charges cuts in the high singleton and bundle prices to disagreements between the bidders. It uses the capacity of a mixture of four deterministic menus. Its two rankings may differ across goods. In this section $s$ is either bidder label, $g$ is the other, and $s(z),g(z)$ denote their menus against the same rival report $z=(t,r)$. Write $a_{s,m}(v,z)$ for the indicator of receiving good $m$ under the first of these menus at $v=(x,y)$. Work off ordinary ties, and use $F_s(z)$ for conditional revenue.

For each good $m$ choose any measurable relation $v\succ_m z$ which never holds in both directions, up to null sets. Choose a deterministic comparison menu $J(z)$ subject to
\[
 a_{J,m}(v,z)\le
 \max\{a_{g,m}(v,z),\mathbf1_{\{v\succ_m z\}}a_{s,m}(v,z)\} .
\]
Use $H$ from the global comparison in Theorem~\ref{F:twomenus}, whose awards are contained in both labels. The relations need not be transitive. Let $D$ denote a second deterministic comparison menu, with $a_{D,m}\le a_{s,m}$.

\begin{ftheorem}\label{F:rankclip}
Suppose that, up to null sets, the following additional restriction holds for each good.
\[
 a_{D,m}(v,z)=0
 \quad\text{if }a_{s,m}(v,z)=1,\quad
 a_{s,m}(z,v)=1,\quad
 a_{J,m}(v,z)+a_{J,m}(z,v)>0 .
\]
For all such measurable choices, with the first restriction $a_{D,m}\le a_{s,m}$ retained,
\[
 2\int (F_J-F_g)_+\le \int (F_s-F_D).
\]
The inequality also holds with $H$ throughout and with a different best choice among several admissible $J$ at each report. If the comparison uses a set $Z$ of rival reports only, the right side with $H$ can be restricted to $Z\cup N_s(Z)$ in the notation of the conflict comparison.
\end{ftheorem}
\begin{proof}
Use $g$ in place of $J$ wherever $F_J\le F_g$. This cannot create a new award of $J$ on a pair where both $s$ awards are one, by capacity in the original auction. Give each bidder the menu obtained by mixing $J,J,s,D$ in equal weights. The weights refer to expected allocations and payments. Conditional truthfulness follows by averaging the utility inequalities.

For capacity use units of one quarter. If both original labels give the same good to one side of the pair then neither gives it to the other, so all four comparison awards there are zero. Otherwise at most one original label gives the good on either side. If the good is awarded on both sides these two labels must coincide, since opposite labels already occur together in one labeling of the original mechanism. When only label $g$ gives the good on either side, $s,D$ have no awards and the two copies of $J$ use at most four units. If label $s$ gives it on both sides then $J$ can award on at most one side. When that happens $D$ must omit the good on both sides, leaving two units for $s$ and two for $J$. If $J$ gives nothing, the same total bound holds. A single side with any original award can use at most four units. This proves capacity, and simultaneous repair and optimality imply the inequality. The localization takes $J=g$ off $Z$ and $D=s$ off $Z\cup N_s(Z)$ by Fubini, with $D=H$ inside.
\end{proof}

\begin{fcorollary}\label{F:rankexplicit}
Write $k_s=C_s-B_s$ and $\ell_s=C_s-P_s$. Fix any $\alpha,\beta\in[0,1]$ and set
\[
 u=t+\min(r,\alpha),\qquad w=r+\min(t,\beta).
\]
At a given rival report select prices $P',B',C'$ as follows.
\begin{itemize}
\item Keep $P_g$ or reduce it to a price at least $\max(P_s,k_s,u)$. Keep $B_g$ or reduce it to a price at least $\max(B_s,\ell_s,w)$.
\item Keep $C_g$ or reduce it to a price at least
\[
 \max\{C_s, B'+k_s,P'+\ell_s, u+(B'-\alpha)_+, w+(P'-\beta)_+\}.
\]
\end{itemize}
Take the greatest conditional revenue $F_*$ of the resulting menus, using the actual offered prices even if an option becomes redundant. Then
\[
               2\int (F_*-F_g)\le\int(F_s-F_H).
\]
The localized version of Theorem~\ref{F:rankclip} holds with the same prices. In particular the following two tests are available.
\begin{enumerate}
\item Take $\alpha=\beta=0$. If $a=\max(A,t,P_s,k_s)<P_g$ then the gain $F_*-F_g$ is at least
\[
       \tfrac32\min(B_g,C_g-P_g)\big[(P_g-A)^2-(a-A)^2\big].
\]
There is a corresponding bound for a second price cut.
\item Take $\alpha=\beta=1$. Without changing the singleton prices one may cut the bundle price to
\[
             \min\{C_g,\max(C_s,t+r,B_g+k_s,P_g+\ell_s)\}.
\]
In particular, when both singleton prices of $g$ are weakly below those of $s$ the inner maximum reduces to $\max(C_s,t+r)$.
\end{enumerate}
\end{fcorollary}
\begin{proof}
Rank by $x+\min(y,\alpha)$ and $y+\min(x,\beta)$ for the respective goods, using strict comparison. A new first singleton award requires a strict cut of its price, since all other prices weakly decrease. It has $x>P'\ge\max(P_s,k_s,u)$, forcing a first award in $s$ and the strict rank. The second singleton is identical with goods exchanged. For a new bundle to win its price must have been cut, and $x+y>C'$, $x>C'-B'$, $y>C'-P'$. These force a bundle under $s$ and
\[
          x+\min(y,\alpha)=\min(x+y,x+\alpha)>u
\]
and the corresponding inequality for $w$. Thus every added award meets the ranking test. To maximize measurably, take countably many candidates by interpolating each original price toward the indicated lower bound clipped at the original price, first both singleton prices and then the bundle price, with rational weights in $[0,1]$. The revenue is continuous by (F.4). Apply the theorem to successive finite maxima and pass to the limit. For the numerical bound integrate the crossed-price gain from the proof of Theorem~\ref{F:thm:newrange}, which is at least $(3p-2)\min(B_g,C_g-P_g)$ at $a<p<P_g$. The bundle comparison follows by substitution.
\end{proof}

\begin{fcorollary}\label{F:rankone}
For any measurable set $Z$ of rival reports and
$a(z)=\min(P_g,\max(A,t,P_s,k_s))$,
\[
  3\int_Z\min(B_g,C_g-P_g)\big[(P_g-A)^2-(a-A)^2\big]
       \le \int_{Z\cup N_s^X(Z)}(F_s-F_D),
\]
where $N_s^X$ uses only $E_s^X$. At each report one may take $D$ to be the best of $H$, sale of just $Y$ at $\max(B_s,\ell_s)$, and, if $s$ is discounted, the three offers
\[
 \widehat P=\max(P_s,P_g,k_g),\qquad
 \widehat B=B_s,\qquad
 \widehat C=\max(\widehat P+\ell_s,B_s+k_g,C_g).
\]
\end{fcorollary}
\begin{proof}
Use just the first singleton cut to $a$ on $Z$. It adds no second award, so the $D$ test in Theorem~\ref{F:rankclip} is automatic for $Y$. For the last candidate both the first price and the first upgrade weakly increase from $s$ and dominate the respective values of $g$. Since the first threshold equals
$\min(P,C-y)+(y-B)_+$, it increases from $s$ by fixing $B$ and increasing $P,C$. It dominates the threshold of $g$ as well. For a discount use $\max(k_g,\min(P_g,C_g-y))$ and for a premium use its upper bound $k_g$. The second threshold is $\min(B_s,\widehat C-x)+(x-\widehat P)_+$, equivalently $\min(B_s+(x-\widehat P)_+,\widehat C-\min(x,\widehat P))$. Since $s$ is discounted, its second threshold is $\min(B_s,C_s-\min(x,P_s))$. Thus no second awards are added by $\widehat C-\widehat P\ge\ell_s$. The single-item candidate is also contained in $s$, since $y>\max(B_s,\ell_s)$ forces a second purchase. Now apply the preceding comparisons.
\end{proof}

\subsection{An endpoint for the exact sum comparison}\label{F:s51}

Write $q=A+L$ and define $a$ to be the minimum, over the four orientations, of the essential infimum of the first singleton price on the square $(0,A)^2$. Write $U_0$ for the least of the four $U_i$.

\begin{flemma}\label{F:fundsquare}
We have $M<a<A$. On $0<t<a$ the four pure menus coincide in their respective orders. With $G(k)=5/6+3k^2/4$ they are
\[
 (A,G(K(t))-K(t),G(K(t))),\qquad
 K(t)=\max(L,q_i(t)),\qquad G(K(t))-K(t)\ge a .
\]
Here $K=L$ below $M$ and $K>L$ on $(M,a)$.
\end{flemma}
\begin{proof}
Theorem~\ref{F:expanded} gives $a>M$. The common pure response just above $M$ has strictly smaller second price than $A$ and occurs inside the square, proving $a<A$. By definition and the reserve, for $t<a$ every pressure $p<t$ has $y>A$ and $x\le A$ almost everywhere. Thus the pure discounted response with prices $(A,b,c)$, $b\le A$, has first upgrade $k=c-b\ge\max(L,q_i(t))$. The menu at the latter upgrade with bundle price given by $G$ respects the entire prohibition. By the quadratic formula and strict decrease of $W(k)=F(A,G(k)-k,G(k))$ on $[L,A]$, it is the optimum. For $t<M$, any $p<t$ forces $x\le L$ by the monopoly demand set. For $t>M$ the same set gives $q_i(t)>L$.

At common regular levels below $a$ the cheaper-singleton test in Theorem~\ref{F:common} now applies to every pair. Indeed if their second prices differ, in the mixture tilt the cheaper second singleton paired with empty by $\delta(y-z)$ with the midpoint of their prices below $z$ and $z$ below the higher price. The entire old cell has $y<A$ and neither prohibition is present there. Outside the cell any new winner uses no first item. The second is free on the pure strip. The strictly positive gain of that test proves equality, which identifies $K$ by strict decrease of $G(k)-k$. The pure strip lies in the central square, giving the final price bound.
\end{proof}

Extend $K$ to $a$ by the left limit. Put
\[
 u=\sup\{w\le\min(a,U_0,15/32):w>0,\ K(w)\le U_0\},
 \qquad Z=A+u,\qquad d=\min\{Z,G(K(a))\}.
\]
In particular $u\ge\min(M,U_0,15/32)>L$ and $d>q$.

\begin{flemma}\label{F:priceconfine}
A bundle price $C<Z$ requires $t,r,P,B\le A$ almost everywhere. A price $C<d$ requires $t,r<a$.
\end{flemma}
\begin{proof}
The menu is strictly discounted since $C<Z\le A+15/32<2/\sqrt3\le P+B$. Its upgrade $k=C-B<A$ by Lemma~\ref{lem:discountlow}. Consequently $t>A$ would give $C\ge A+U_i$ by (F.5) along local levels decreasing to $A$, an impossibility. Exchange coordinates to obtain $r\le A$.

If $P>A$, Corollary~\ref{F:horglobal} requires a positive area of witnesses $x>A$, $S-D<t$, $S<t+r$, since $q_i(t)\le A$. Equation (F.5) applied in reverse gives $t+r>A+U_j$. On the other hand choose a compact interval of positive length inside $(C-A,u)$. For almost every $y$ there and $x>A$ sufficiently close to $A$, the forward buyer strictly purchases the bundle. Indeed $x<P$, $x>k$, and $x+y>C$. Thus $S(x,y)\ge t+r$ there. The reverse formula (F.9) on this rectangle gives
\[
                    \limsup_{x\downarrow A} S(x,y)\le A+U_j
\]
in the essential sense, uniformly off null sets. To see this, (F.6) applies in reverse since the upper endpoint is below $U_i$. The term $J$ vanishes by (F.1) since $x+y<A+U_i$ with a fixed margin. The term $E$ is bounded by $K(y)\le U_0$ by Lemma~\ref{F:fundsquare} in the exchanged order. This contradicts the strict sum inequality. The same proof gives $B\le A$.

If $t>a$, pressure at regular levels approaching $a$ from below requires $k\ge K(a)$ since $y>A\ge B$ and $D>A\ge r$ on those pressure sets. At any such low menu raising $B,C$ together has derivative
\[
                 2(G(k)-C)-\tfrac32(P-A)^2 .
\]
Raising also $P$ by the same amount adds $(2-3P)(C-P)\ge3(A-P)^2$ since $C\ge q$. A common fee only removes purchases. If $C<d$ the derivative would be strictly positive. This excludes $t>a$, and interchanging coordinates finishes the proof.
\end{proof}

\begin{ftheorem}\label{F:fullsquare}
For both labels on the entire report square one has almost everywhere
\[
                   C_i(t,r)\ge \min(t+r,d).
\]
Moreover, in $D_0=(0,a)^2$ put $k_0=\max(K(t),K(r))$, $c_0=\max(q,a+k_0)$ and $d_0=\min(d,2a)$. For $c_0<d_0$ define
\[
 P(c)=\min(A,c-K(r)),\qquad B(c)=\min(A,c-K(t)),\qquad
 f(c)=F(P(c),B(c),c)
\]
and let $c_*$ maximize $f$ on $[c_0,d_0]$. On $t+r<d_0$, $c_0<d_0$, $c_*<d_0$ the two actual menus coincide and are given by these formulas at $c=\max(t+r,c_*)$.
\end{ftheorem}
\begin{proof}
If $C<d$, Lemma~\ref{F:priceconfine} gives $(t,r)\in D_0$, so $t+r<2a$. Thus it suffices to prove the inequality with $d_0$. If $2a\le q$ it already holds in the required form. Assume $2a>q$.

For an original menu against any report in $D_0$, both singleton prices are at least $a$. Above $q$ and below $2a$ there can only be a strict discount. At every original price $C$, including larger ones, the prohibitions imply
\[
      \min(A,B)\le C-K(t),\qquad \min(A,P)\le C-K(r).
\]
Indeed on $p<t$ we have $y>A$ and $D>A$ in reverse price notation. If $x>C-\min(A,B)$, then $x+y>C$ and $x>C-B$, forcing a first purchase. When $K(t)=L$, use $C\ge q$ instead. This proves both bounds and $C\ge c_0$.

On $c_0<d_0$, $k_0<a$. Throughout $[c_0,2a]$ the displayed candidate is canonical, discounted and has singleton prices at least $a$, since $c\ge a+k_0$ and $c\le2a$. The four derivative formulas in Theorem~\ref{F:exactsum} apply. In particular $\alpha_{t,r}(c)=-f'(c)$ is strictly increasing up to $2a<2A$, and is nonincreasing in each report for fixed admissible $c$. The second property follows from the nonpositive partial derivatives in the relevant $K$ variables and continuity where the formulas join. Thus $c_*$ is unique.

We need a revenue bound even for large old prices. At fixed $C$ numerically cap each singleton exceeding $A$ at $A$. This cannot lower revenue, including for a redundant bundle. Indeed when cutting a first price above $A$ each horizontal section of its singleton cell reaches the right edge if nonempty and has length below $1/3$. Thus the right edge in (F.4) alone covers the area term, and likewise for the other item. For $C\le2a$ the menu after capping remains discounted since the capped prices are at least $a$, so one can then increase them to the candidate values at fixed $C$ without lowering revenue. For $C>2a$ the following argument avoids any increase of singleton prices in a premium. Keep the capped prices fixed and reduce $C$ to $2a$. While a premium persists, reducing the bundle price cannot hurt revenue. Indeed an active premium bundle occupies a rectangle with side lengths $j,l\le1-a\le2/3$, yielding gain rate $j+l-3jl\ge0$ in (F.4), and a redundant offer has zero rate. In the discount range the cost of increasing the price $c$ at fixed capped prices $\bar P,\bar B$ is
\[
 -F_C(\bar P,\bar B,c)=-3c^2/2+4c-7/3+
                 \tfrac32[(A-\bar P)^2+(A-\bar B)^2]\ge0
\]
for $q\le c\le 2A$. However the capped prices need not obey the candidate bounds at $2a$. To handle this, throughout the descent use instead the moving prices
\[
       \min(\bar P,P(c)),\qquad\min(\bar B,B(c)).
\]

At $C$ these are the capped prices by the prohibition inequalities. On a premium neither moving cap can bind, since $c-K(t)>c-a$ and the other price is at least $a$, and likewise for $K(r)$. Above $2A$ neither cap can bind either. Thus the preceding premium comparison is unchanged. For $2a\le c\le2A$ the candidate itself is discounted, since either one cap $c-K$ is active or both prices are $A$. On a discount the cost along the moving prices is at least $\alpha_{t,r}(c)$. Indeed lowering a candidate price while keeping it fixed as $c$ varies increases the squared deviation term in $-F_C$, and omits a nonpositive term $-F_P$ or $-F_B$ when the corresponding candidate price was varying. Hence when $c_*<d_0$ this descent does not lower revenue as $\alpha_{t,r}(c)>0$ above $d_0$. At $2a$ raise both singleton prices up to the candidate prices at fixed bundle price, remaining discounted. We conclude
\[
            F(P,B,C)\le f(\min(C,2a))\qquad(c_*<d_0).
\]
When $C<d_0$ the bound holds irrespective of $c_*$ by the direct price comparison.

For each label make the following changes, only in $D_0$ with $c_0<d_0$.
\begin{enumerate}
\item If $s=t+r<d_0$ and either $c_*<d_0$ or $C<d_0$, install the candidate at $\max(s,c_*)$.
\item If $s\ge d_0$ and $C<d_0$, install the candidate at $d_0$.
\end{enumerate}
Every old price below $d_0$ is included. All candidates respect the original singleton prohibitions since their upgrades are at least $K(t),K(r)$ respectively. Between changed menus only bundles can win since both reports belong to $D_0$. An unchanged reverse bundle cannot face a purchase on step 1 because its price is at least $d_0$. Step 2 raises all prices weakly, so any positive sale there was already positive, excluding an unchanged competing bundle and excluding two step 2 purchases. A pair involving step 1 among the changed menus is feasible by the ordering of sums just as in Theorem~\ref{F:exactsum}.

Define $v_{t,r}(c)=(\alpha_{t,r}(c))_+$ for $c_0<c<2a$ when $c_0<d_0$ and $c_*<d_0$, and set it to zero otherwise. For each report it is nondecreasing in $c$ below $2a$ and strictly increasing above any positive value. At fixed $c\in(q,2a)$ it is nonincreasing in each report in $D_0$. Indeed decreasing a report decreases $c_0$ weakly and increases $\alpha_{t,r}(d_0)$ weakly, so the condition $c_*<d_0$, equivalent to $\alpha_{t,r}(d_0)>0$ when $c_0<d_0$, persists.

With $V,J_i$ defined as in Theorem~\ref{F:exactsum} using the present $D_0$ and weights, the total revenue gain is at least
\[
 \sum_{i=1}^2\iint_{\substack{q<s,c<2a\\\min(s,c)<d_0}}
          V(s,c)\big(\mathbf1_{c>s}-J_i(s,c)\big)\,dc\,ds .
\]
Indeed when $c_*<d_0$ integrate the revenue bound from $c_*$ to $\min(C,2a)$ if the latter is larger. If it is smaller, strict increase up to $c_*$ gives a strict bound by $f(c_*)$. The new prices remove exactly the required positive-weight layers, while replacing the old indicators by section suprema weakens the estimate. If $c_*=d_0$ and $C<d_0$ the gain is strictly positive by monotonicity up to $d_0$. Sums below $q$ can only add nonnegative gains.

At these paired levels $J_1(s,c)+J_2(c,s)\le1$ since both singleton prices are at least $a$ in $D_0$. The same translation argument as in Theorem~\ref{F:exactsum} gives $V(s,c)\ge V(c,s)$ for $c>s$ since $s>q>a$, with strict inequality if $V(c,s)>0$. Pairing the two integrals proves nonnegativity. Any positive area with $C<\min(s,d_0)$ would either give strict gain in a conditional bound or have positive weight on levels strictly between $C$ and $\min(s,d_0)$, giving strict paired gain by Fubini. This proves dominance.

Finally on the stated common region install just the step 1 candidate. Feasibility now follows from dominance below $d_0$ and the same singleton checks. The old price is at least $s$, so the revenue bound is maximized uniquely at $\max(s,c_*)<d_0$, and strict gain follows from any strict deficiency in a singleton price below its candidate value by the discounted derivatives. The actual prices must agree there.
\end{proof}

\subsection{A comparison up to the limiting pure price}\label{F:s52}

Keep $a,K,U_0$ from Lemma~\ref{F:fundsquare} and put
\[
      d_*=G(K(a)),\qquad
      d_{\rm h}=\tfrac76-\tfrac13(\sqrt{7/6}-1),\qquad
      d_1=\min(d_*,d_{\rm h}).
\]
In particular $d_1\ge d$, since $d_{\rm h}>A+15/32$.

\begin{ftheorem}\label{F:limitprice}
We have $d_*\le A+U_0$ and in both bidder orders
\[
 C_i(t,r)\ge\min(t+r,d_1)\quad\text{a.e.},\qquad
 C_i(t,r)\ge\min(t+r,d_*)\quad\text{a.e. on }(0,A)^2 .
\]
The conclusions of Theorem~\ref{F:fullsquare} about common menus hold with $d_1$ substituted for $d$ throughout its statement. If $d_*>d_{\rm h}$ then $a<501/1000$. In every case, a sum violation with $C<d_*$ requires, after a possible exchange of goods,
\[
 t>A,\quad r\le A,\quad P>A,\quad B<1/2,\quad
               A<k=C-B\le P,\quad C>d_{\rm h}.
\]
Theorem~\ref{F:paircap} below shows that $d_*<d_{\rm h}$, so this exceptional case does not occur.

\end{ftheorem}
\begin{proof}
For $t>A$ sufficiently local on the pure strip the prohibition on $\{p<a\}$ requires $k\ge K(a)$ since there $y>A\ge B$. Raising $B,C$ together is feasible and has derivative
\[
               2(G(k)-C)-\tfrac32(P-A)^2 .
\]
Thus $C\ge d_*-\tfrac34(P-A)^2$, and taking the limit as $t\downarrow A$ gives $A+U_i\ge d_*$ in every orientation. In particular $d_*\le G(A)=7/6$.

\paragraph{Confinement on the central square.}
Consider an original menu with $t,r\le A$ and $C<d_*$. Suppose $P>A$. Then $P+B\ge P+1/(3P)>7/6$, so this menu is discounted. Necessarily $k\le A$. Otherwise $B<1/2$ and raising $B$ slightly at fixed $P,C$ has positive derivative $k(2-3B)$. A new first award must replace a second singleton, excluding a reverse bundle. It requires $x>A$, precluding a profitable reverse first singleton by the reserve and $t\le A$.

As in Lemma~\ref{F:priceconfine}, $P>A$ implies $t+r>A+U_j$ by Corollary~\ref{F:horglobal} and (F.5). In particular $r>U_j$. The reverse second price pressure at levels below $\min(r,a)$ also implies
\[
                        C-A\ge K(\min(r,a)).
\]
Indeed $D<\min(r,a)$ requires $x>A$, $p>A\ge t$ in the original orientation, so the reverse buyer must get the second good. If $y>C-A$ then $x+y>C$ and $y>C-P$, forcing a conflicting forward second award. The floor $C\ge q$ covers $K=L$. Now $C-A<d_*-A\le K(a)$ since $G(K(a))-K(a)\le A$. Thus $r<a$.

Take a compact interval of positive length strictly between $C-A$ and $U_0$. Every $y$ there is below $r<a$ and $K(y)\le K(r)\le C-A$. The proof in Lemma~\ref{F:priceconfine} now applies on this interval even if $C\ge Z$. Specifically, for $x>A$ near $A$ the forward buyer takes the bundle because $x>k$, $x<P$ and $x+y>C$. But in (F.9) for the reverse menu, $E\le K(y)\le C-A<U_0$, $J=0$, and (F.6) applies since $y<U_i$ by a fixed margin. Consequently $S(x,y)$ tends to $A+U_j<t+r$ uniformly off null sets, impossible. This excludes $P>A$, and by exchange also $B>A$.

If $t>a$, the full prohibition at $p<a$ on $y>A$ again gives $k\ge K(a)$, since $D>A\ge r$. Increase all nonempty prices by a common small fee. Its gain rate is
\[
 2(G(k)-C)-\tfrac32(P-A)^2
     +3(A-P)(C-P)-\tfrac32(C-P-B)_+^2 .
\]
The premium correction follows by differentiating the difference $(C-P-B)_+^3/2$ of the actual revenue and the discounted polynomial. Since $P,B\le A$, the product bound gives $B\ge1/2$ and $k=C-B<A$. Hence $(C-P-B)_+\le A-P$, while $C-P\ge A-P$. The rate is strictly positive, impossible. The same test in exchanged coordinates proves $t,r<a$ up to null sets.

\paragraph{What can occur outside the central square.}
Suppose $t>A$ and $C<d_*$. Then $P>A$, the menu is discounted as above, and (F.5) implies $k>A$ by the lower bound on the limiting pure bundle price. Thus $B<1/2$, so $r\le A$. The conditional inequality used in Theorem~\ref{F:higher} applies because $0\le P-k<3(P-A)/2$. It gives
\[
 C\ge k+\tfrac12-(P-k)(\sqrt{k+P/2}-1)
    \ge k+\tfrac12-(1-k)(\sqrt{k+1/2}-1)>d_{\rm h}.
\]
The last function has derivative $\sqrt{k+1/2}-(1-k)/(2\sqrt{k+1/2})>0$ for $k\ge A$, and takes the value $d_{\rm h}$ at $A$.

Thus $C<d_1$ always implies $t,r<a$ and $P,B\le A$. These are the only confinement conclusions required in the proof of Theorem~\ref{F:fullsquare}. Repeating it with $d_1$ gives the global bound and common menus asserted here. If $d_*>d_{\rm h}$, then $K(a)>19/30$ since $G(19/30)<d_{\rm h}$. Hence
\[
 a\le G(K(a))-K(a)=\tfrac12+\tfrac34(A-K(a))^2
                <501/1000 .
\]
In this case $2a<d_{\rm h}$, so the confinement proved on the central square gives $t+r<d_1$ whenever $t,r\le A$ and $C<d_*$. This completes the proof.
\end{proof}

We can also test individual higher levels without changing both menus. For $z>q$ let
\[
       K_z=K(\min(a,z-A)),\qquad
       R(z)=z^2-\tfrac23+(z-2/\sqrt3)_+^2 .
\]

\begin{fcorollary}\label{F:centrallevels}
At almost every central sum violation $t,r\le A$, $t+r>C=z\ge2a$, one has
\[
             K_z\le z-A\quad\text{or}\quad
             K(a)^2+K_z^2\le R(z).
\]
In particular no such violation with $A+a\le z<A+K(a)$ can satisfy $R(z)<2K(a)^2$. If $2a\le d_*$, $K_{d_*}>d_*-A$ and $R(d_*)<K(a)^2+K_{d_*}^2$, the central bound of Theorem~\ref{F:limitprice} extends to every $z_1>d_*$ with $z_1<A+K_{d_*}$ and $R(z_1)<K(a)^2+K_{d_*}^2$.
\end{fcorollary}
\begin{proof}
Take $t\ge r$ by exchange. Then $t>a$ and $r>z-A$. As in the proof of Theorem~\ref{F:limitprice}, singletons below $a$ give
\[
            z-\min(A,B)\ge K(a),\qquad
            z-\min(A,P)\ge K_z .
\]
Thus if $K_z>z-A$ both singleton prices are strictly below $A$ and the upgrades satisfy $k\ge K(a)$ and $\ell\ge K_z$. The no-sale area bound gives
\[
 \tfrac23\le 2PB-(P+B-z)_+^2
   = z^2-k^2-\ell^2+(z-P-B)_+^2 .
\]
Now $P+B\ge 2/\sqrt3$ proves the stated alternative. On $z\ge A+a$ use $K_z=K(a)$. For the final extension, the tests exclude every level on $[d_*,z_1)$ by monotonicity of $K_z$ and $R(z)$, and Theorem~\ref{F:limitprice} excludes the lower levels.
\end{proof}

\subsection{An upper bound from the two inverse schedules}\label{F:s53}

\begin{flemma}\label{F:extendinv}
Use $a,K$ from Lemma~\ref{F:fundsquare}. Define $T,g,w,b,\chi,H$ as in Theorem~\ref{F:inversepressure} on $L<x<K(a)$, with $a$ replacing $M+\eta$ and $A$ replacing $A+\rho$ in the lower limit for $H$. Then in every orientation
\[
             \int_z^{K(a)} H(x)\,dx\ge\int_z^{K(a)}g(x)\,dx
                     \qquad (L<z<K(a)). \tag{F.61}
\]
\end{flemma}
\begin{proof}
The proof of (F.55) applies on $M<t<a$. Indeed $p<t$ implies $y>A$ by definition of $a$ and the reserve. The pure menu of Lemma~\ref{F:fundsquare} remains the actual reply for $r<\min(M,q-t)$ by the same pure prohibition and second supply checks. At every intermediate upgrade in $[L,K(t)]$ the second upgrade is at least $L$. Thus the translation and fee work, as does (F.56) at each right jump before $a$. Let the upper endpoint of (F.55) increase to $a$. This gives (F.61) on the range of $K$ and by continuity on its closure. For a point in a gap add (F.56) to the bound from the upper end of the gap.
\end{proof}

\begin{ftheorem}\label{F:paircap}
We have $K(a)\le 14/25$. Thus $d_*=G(K(a))<A+15/32$ and Theorem~\ref{F:limitprice} holds with $d_1=d_*$. Every bundle price below $d_*$ has both rival reports below $a$ and both singleton prices at most $A$.
\end{ftheorem}
\begin{proof}
Suppose $K(a)>z=14/25$. Write $\bar b=b(z)=1/2+3(A-z)^2/4=1907/3750$. Then $a\le b(K(a))\le\bar b$ by Lemma~\ref{F:fundsquare}. Put $d'=z-\bar b>0$. On $I=(z,K(a))$, $T(x)<a$, and $w(T(x))\ge1/3$ since $M\ge1/3$ and $q-\bar b>1/3$. Consequently
\[
       g(x)\ge z(2-3\bar b)/3>(3\bar b-1)/6 . \tag{F.62}
\]
Fix a physical good. Let $E_i$ be the part of $I\times(A,1)$ where label $i$ has $p_i(x,y)=T(x)$, and write $D_i$ for its other price. If $(x,y)\in E_i$ and $(x',y')\in I\times(A,1)$ with $y'<D_i(x,y)+d'$, the buyer at $(x',y')$ facing this menu has a strictly profitable first option beating the second singleton since $x'-p_i>d'$. Thus this buyer receives the first good, possibly in the bundle. The two such directed sets of pairs, one for each label with roles exchanged, are disjoint almost everywhere by capacity.

Put $m(D)=(\min(1,D+d')-A)_+$. Computing the two volumes and dividing by $|I|$ yields
\[
           \sum_{i=1}^2\int_{E_i}m(D_i)\le |I|(1-A)^2 .
\]
On $E_i$ we have
\[
       \chi_i\le3\bar bD_i-1
             \le \frac{3\bar b-1}{1-A}\,m(D_i).
\]
For the last inequality, compare the affine functions at $D=A-d'$ and $D=1-d'$ using $3\bar b(A-d')<1$. Above the latter point use $D\le1$. Hence
\[
          2\int_I g(x)\,dx\le\sum_{i=1}^2\int_{E_i}\chi_i
                     \le |I|(3\bar b-1)/3
\]
by (F.61). This contradicts (F.62). The remaining conclusions follow by $G(14/25)<A+15/32<d_{\rm h}$ and the proof of Theorem~\ref{F:limitprice}.
\end{proof}

\subsection{Excluding one order when the limiting heights differ}\label{F:s54}

The next comparison uses discounts at distant reports and the absence of a drop in the lower order. It does not require the schedules to be ordered in advance.

\begin{ftheorem}\label{F:followgap}
Fix a physical first good and suppose $U=U_i<U_j$ and $\mathcal D_i$ is empty. If both labels have discounted menus almost everywhere at first reports above $A$, then
\[
                       q_i\le {\rm id}\le q_j
\]
on a right neighborhood of $A$. In particular, if also $q_j\le{\rm id}\le q_i$ there, both schedules are the identity there after possibly shrinking the neighborhood.
\end{ftheorem}

\begin{proof}
Let $l=q_j$, $h=q_i$, $F=H_i$. Since $\mathcal D_i$ is empty, (F.1) and the failure of (F.2) in order $i$ give some $\sigma>0$ with
\[
             B_i(x,y)\ge U+\sigma\qquad(x>A,\ y>U_j-\sigma).
\]
We also use $\max(B_i,B_j)(x,y)\ge y$ for $x>A$ as in Theorem~\ref{F:jointgap}. Suppose $l(b)<b$ arbitrarily close to $A$ on the right.

\paragraph{The intervals.}
Use $s=b-A$, $g=b-l(b)>0$, $\eta=g/\sqrt{s}$, $m=b-g/2$, $t_0=b-g/4$ and
\[
 J=\{t>t_0:l(t)<m\},\quad I=(l(t_0),m),\quad
 d_0(t)=m-l(t)\ (t\in J),\qquad Z=\int_J d_0(t)\,dt .
\]
The rectangle with $t_0<t<b$, $b-g<x<m$ gives $Z\ge g^2/8$. If the upper limit of $g/s$ is positive, take a sequence with $g$ comparable to $s$ and use the two linear bounds of Corollary~\ref{cor:twosided}. Otherwise the positive part of $v-l(v)$ is $o(v-A)$. Take the sequence of Theorem~\ref{F:movingwindow} with
\[
                \sup_{A<v\le b+12g}(v-l(v))\le 2g .
\]
Its doubling argument only uses positive gaps. In this case $h(v)\le v+2g$ up to $b+9g$ by inversion. In both cases $I$, $J$ and the values of $l,h$ there are within $O(g)$ of $b$, $l(t)-A$ is bounded below by a positive multiple of $s$ on $J$, and $l(x)\ge b-O(g)$ for local $x>A$ within the correction range $|x-b|\le K_1g$. Inversion identifies $\Omega$ as in Theorem~\ref{F:nojumps} up to null sets. In particular $h(x)>t_0>x$ on $I$ almost everywhere and $h(t)\ge t$ on $J$ by inversion and monotonicity. For the latter, at regular $t\in J$ use almost any $l(t)<x<m<t$ with $h(x)\ge t$. These are the only local order comparisons required below.

\paragraph{The comparison.}
We claim
\[
                    3U^2(t_0-m)Z\le o(gZ). \tag{F.63}
\]
Use the proof of Theorem~\ref{F:jointgap}, with the constant $K$ in $W(t)$ of Theorem~\ref{F:nojumps} large enough for these intervals. In that proof the local formulas for the two menus follow from the height gap, (F.1), (F.6) and (F.9), independently of the assumed ordering. Its second test, used by the correction, holds for $B_i$ by the first display above. We only have to replace the first test, used for new second awards at distant $x$.

As there, a change for bidder one requires $p=P_j(t,r)<m$, and then $d=m-p\le d_0(t)$ and $r\le F(m+)-t$ by (F.59). For $r<u_i(t)-d$ use the tilted planes. At $x>h(t)+d$ an extra second award from these planes requires
\[
       y\ge \min(w_t(r),C_j(t,r)-p)-d\ge u_i(t)-d>r .
\]
Indeed below this height the raised double first option dominates the tilt and all options containing the second item, by discount and the old double first choice. Also $C_j-p\ge U_j-o(1)$. The two old first awards preclude both reverse bundles, and at least one reverse second singleton is excluded by $\max(B_i,B_j)\ge y$. The range $A<x\le h(t)+d$ is local and needs no test by the proof of Theorem~\ref{F:jointgap}.

For $r\ge u_i(t)-d$ just raise $p$ to $m$ in label $j$ at fixed bundle and second prices. At each $t$ this part has length at most $h(t)-t+d_0(t)=O(g)$ since $F(m+)\le F(t)$. The rise adds a second unit only at $x>p>A$, $y>C_j-m\ge U_j-o(1)$. The reverse $i$ bundle was excluded by the old first sale and its second singleton by the first display above, since $r\le U+o(1)$. Bidder two's correction cannot add a second unit there since that requires $r\ge U_j-o(1)$, and the opposite cut adds none. This replacement costs $O(s)d$ by the singleton derivative and hence $O(sgZ)$ in total. It blocks the opposite first cut, since wherever that cut adds a first unit, $x<m$ and $x+y<F(t)-2\eta$ below both bundle prices. It introduces no new first sale. The correction for the tilt can be retained on the entire old correction set.

The remaining cost calculation integrates the same nonnegative upper bound for the tilted changes over the full old range. Namely the leading integrand before integrating in $r$ is $(3m-2)w_t(r)$ and the error is $O(g\eta+g^2)$ per unit of price change. The correction still costs $O(sg^3)$. The gain of the opposite cut and the comparison of the two inner integrals in Theorem~\ref{F:jointgap} are unchanged, giving (F.63).

Since $t_0-m=g/4$, (F.63) is impossible for small $s$. This proves $l\ge{\rm id}$ locally and inversion gives the claim for $h$.
\end{proof}

Under the standing assumption Corollary~\ref{F:identityproved} gives local identity without these hypotheses. Its proof does not use Theorem~\ref{F:followgap}.

\subsection{Using both coordinates of the common square}\label{F:s55}

We next prove a comparison to the rival report itself. No discount assumption is needed. Keep $a,K$ from Lemma~\ref{F:fundsquare} and write
\[
       k_0=K(a),\qquad b(k)=G(k)-k,\qquad d_*=G(k_0).
\]
Recall $k_0\le14/25$, $a\le b(k_0)$, and $M\ge1/3$. We first bound revenue at reports in $(0,a)^2$ by solving a numerical problem.

\begin{flemma}\label{F:numcap}
For $L\le k,l\le14/25$ let
\[
 c(k,l)=\max\{G(k),G(l),\sqrt{2/3+k^2+l^2}\},
\]
\[
 p(k,l)=\min(A,c(k,l)-l),\quad b(k,l)=\min(A,c(k,l)-k).
\]
Write $V(k,l)=F(p(k,l),b(k,l),c(k,l))$. This is the maximum revenue of a discounted menu whose first and second upgrades are at least $k,l$, respectively. It is continuously differentiable on the interior, with
\[
              -V_k(k,l)=k(2-3b(k,l)).
                                                        \tag{F.66}
\]
At almost every $(t,r)\in(0,a)^2$ the original revenue is at most $V(K(t),K(r))$, including when the original menu has a premium.
\end{flemma}

\begin{proof}
On a discount one may first cap singleton prices at $A$, keeping the bundle price fixed up to separation and thereafter keeping the prices separate. Revenue only increases by the singleton derivatives and the separate price formula. Both upgrade bounds survive, since before separation the opposite upgrade rises and on separation the moving upgrade is at least $A$. At fixed bundle price $c$ the largest legal singleton prices under the resulting caps are $\min(A,c-l),\min(A,c-k)$. They still give a discount if any discounted menu with this $c$ satisfies the bounds, and weakly raising each singleton to its cap increases revenue. The allowed range is $k+l\le c\le2A$.

Suppose $k\ge l$. When both prices move the marginal cost of raising $c$ is $3(c^2-k^2-l^2)/2-1$, when only the second moves it is $2(c-G(k))$, and after both stop it is $-3c^2/2+4c-7/3$. The costs join continuously as in Theorem~\ref{F:exactsum}. At $k+l$ the first expression is negative since $kl<1/3$. The last expression is nonnegative on $[A+k,2A]$. The square root in the statement exceeds $G(k)$ exactly when $l>G(k)-A$, by squaring. This gives the asserted maximizer in both cases. Differentiating at the optimum proves (F.66), since the cost is zero there and the singleton derivative vanishes at a change of cap. The exchanged argument covers $k<l$.

In the square, $p<t$ in reverse notation forces $y>A$, $D>A$. Consequently $x\le P$ at such pressure for an original discount and $\min(A,B)\le C-K(t)$ by Theorem~\ref{F:fullsquare}. The same inequalities hold with the goods exchanged. If $K(t)=L$, the bound $P\ge K(t)$ follows from $P\ge1/3$. Thus capping the original singletons as above gives the required bounds on the upgrades, even if a singleton was originally above $A$.

At a premium, removal of the premium gives an upper bound on revenue, since a price cut in the active premium region has rate $j+l'-3jl'\ge0$ for bundle rectangle sides $j,l'\le2/3$. As $PB\ge1/3$, separate revenue cannot exceed
\[
        \tfrac12-2(1/\sqrt3-1/2)^2 < 49/100 .
\]
Here use $P+B\ge2/\sqrt3$ and convexity of the square. In contrast $V(k,l)\ge V(14/25,14/25)>49/100$ by (F.66) and substitution. This proves the upper bound.
\end{proof}

\begin{ftheorem}\label{F:diagK}
For all $M\le v\le a$,
\[
                K(v)\le v .
\]
In both labels over the entire square we consequently have, almost everywhere,
\[
          P_i(t,r)\ge\min(t,a),\qquad B_i(t,r)\ge\min(r,a). \tag{F.67}
\]
In particular $K(a)\le(4-\sqrt6)/3$.
\end{ftheorem}
\begin{proof}
Suppose $k_*=K(v)>v$. We have $v\le a\le b(k_*)$. Thus $G(k_*)>2v$ and we can fix $v<z<k_*$ with $G(z)>2v$. Use either label with the same physical first item. For $0<t,r<v$ with $K(t)>z$, change the forward menu to that of Lemma~\ref{F:numcap} at $(z,K(r))$. In reverse, on $z<x<k_*$ and $y>A$ add $(v-p(x,y))_+$ to every nonempty price.

\paragraph{Feasibility.}
In the new forward menu the singleton prices are at least $a$, since $c(k,l)\ge G(k),G(l)$ and $b$ decreases on the range. Its bundle price exceeds $2v$. A reverse bundle would require $S<t+r<2v<d_*$ even before the fee. By Theorem~\ref{F:paircap} and the sum comparison this forces $x,y<a$ and $x+y<t+r$. The forward menu gives nothing there. At a potential reverse first singleton we have $p<t$, hence $x\le K(t)\le k_*$ and $y>A$ off null sets. The new forward first sale requires $x>z$, and the fee then makes the reverse first singleton unprofitable. The reverse second singleton at $D<r$ requires $y\le K(r)$ and so faces no second sale. The fee itself removes purchases only. This proves feasibility.

\paragraph{Forward revenue.}
Let $I=(z,k_*)$, and $T(x)=\inf\{s\in(M,v):K(s)>x\}$ there. By left continuity $T(x)<v$. For $x\in I$, put
\[
   B_0(x)=b(x),\qquad
   B_1(x)=\max\{G(k_*),\sqrt{2/3+x^2+k_*^2}\}-x,
\]
\[
   R_v(x)=x\left[\frac{2-3B_0(x)}3+
                         (v-1/3)(2-3B_1(x))\right].
\]
For $r<1/3$ the second price in (F.66) equals $B_0(x)$ since $K(r)=L$. Elsewhere on $r<v$ it is at most $B_1(x)$. Thus (F.66) and Fubini bound the forward gain from below by
\[
               \int_I (v-T(x)) R_v(x)\,dx .                       \tag{F.68}
\]
Indeed the length of levels $t<v$ where the integration in (F.66) crosses $x$ equals $v-T(x)$. No smoothness of $K$ is required.

\paragraph{Cost of the two reverse changes.}
Perform the comparison separately with the two labels and add the optimality inequalities. At each intermediate first price $w<v$ the active fee sets $E_i(w)$ in the two comparisons lie in
\[
          I_w\times(A,1),\qquad I_w=\{x\in I:T(x)<w\}
\]
up to null sets in the integration. Indeed $p<w$ there and $x\le K(w)$ for $w>M$, while $p<M$ would force $x\le L$. The equality $w=T(x)$ costs nothing by Fubini. Write $D'=\min(1,D+w-p)$ on such a set. The cost rate of the common fee is at most $3wD'-1$ by (F.4), since the two edge lengths are at most two in total and the area with no sale is at most $wD'$. This applies also after a price leaves the unit interval. Integrating the derivative is valid by the Lipschitz bound on the positive part utility.

At an affected report $(x,y)$ in either label, every customer $(x',y')$ in $I_w\times(A,1)$ with $y'<D'$ obtains the first good in the \emph{original} menu. Indeed $x'>z>v>w$ ensures that the first singleton strictly beats empty and the second singleton. Thus the two directed sets of such pairs are disjoint up to null sets by original capacity, as in Theorem~\ref{F:paircap}. Dividing the sum of their volumes by $|I_w|$ gives
\[
             \sum_i\int_{E_i(w)} (D'-A)_+\le |I_w|/9 ,
\]
trivially also for a null interval. For $v\le1/2$ bound $3wD'-1$ by $3(3v-1)(D'-A)_+$, using the line through the bounds at $A,1$. For $v\ge1/2$ use $2v-1+3v(D'-A)_+$ and $|E_i(w)|\le |I_w|/3$. The total reverse cost is therefore at most
\[
   \frac{3v-1+(2v-1)_+}{3}\int_0^v |I_w|\,dw
      =\frac{3v-1+(2v-1)_+}{3}\int_I(v-T(x))\,dx.                 \tag{F.69}
\]

\paragraph{The strict comparison.}
As $x\uparrow k_*$ we have $B_1(x)\to\sqrt{2/3+2k_*^2}-k_*$. This limit and $B_0(k_*)$ decrease with $k_*$ for $1/3\le k_*\le14/25$, since $2k_*^2<2/3$. The coefficients in (F.68) have positive limits, so it suffices to show
\[
 v\left[\frac{2-3b(v)}3+(v-1/3)
       \big(2-3(\sqrt{2/3+2v^2}-v)\big)\right]
                >\frac{3v-1+(2v-1)_+}{6}.
\]
Here $v\le b(k_*)<b(v)$ gives $v<(4-\sqrt6)/3<517/1000$. Divide the range at $43/100$ and $1/2$. Bound the square root minus $v$ above by $61/100,59/100,581/1000$, respectively, by squaring at each left endpoint. With these substitutions the three differences are cubics with positive second derivative throughout their respective intervals, negative derivative at the right endpoint, and value above $1/250$ there. This proves strictness.

For $z$ sufficiently close to $k_*$ the two lower bounds (F.68) therefore exceed (F.69) in sum. The weight integral is positive since $T(x)<v$ throughout $I$. This contradiction proves $K(v)\le v$. In each orientation, for a countable dense set $M<v<a$, $p<v$ implies $x\le K(v)\le v$ almost everywhere. At $p<M$ one has $x\le L<1/3\le p$ by Lemma~\ref{F:fundsquare}. Passing to the limits gives (F.67) after relabeling. Finally $k_0\le a\le b(k_0)$ gives the stated bound by solving the quadratic.
\end{proof}

\subsection{A bundle comparison with the entire pure menu}\label{F:s56}

Let $a,K,d_*$ be as in Lemma~\ref{F:fundsquare} and Theorem~\ref{F:paircap}. For $0<t<A$ denote the pure menu in each orientation by $(A,b_i(t),c_i(t))$. Theorem~\ref{F:fullaxis} and the pure results used there give a unique strictly discounted menu and $b_i(t)\le A$.

\begin{ftheorem}\label{F:pureclip}
At almost every report with $0<t<A$, $P\le A$ and $C\le P+B$, suppose the forward menu gives no first award on $p<t$ up to null sets. Then
\[
                      C_i(t,r)\ge c_i(t).
\]
The hypothesis on $p<t$ holds automatically if $tr\le1/3$, if $r<a$, or if almost every reverse menu is discounted. No assumption is made on the prohibition of second awards on $D<r$. Also $c_i(t)\ge d_*$ for almost every $a<t<A$.
\end{ftheorem}
\begin{proof}
If $tr\le1/3$, then $p<t$ implies $D>r$ by the product bound. If $r<a$, then $D<r$ implies $x>A$ by the definition of $a$ and the reserve, whence $p>A$. Thus in either case $p<t$ forces the reverse buyer to take the first item. At a reverse discount this holds directly. In each case capacity gives the required prohibition.

Suppose $C<c_i(t)$, and abbreviate $c_i(t),b_i(t)$ to $c,b$. Then $B\le b$. Otherwise cut $c$ slightly at fixed $A,b$ in the pure menu. Each new first sale requires $x>c-b-\delta>C-B$ and $x+y>c-\delta>C$ for a sufficiently small cut $\delta$. The actual menu gives the first item there and respects the prohibition. The pure cut is therefore feasible and has strictly positive rate $1/3-3(c-2A)^2/2+3(A-b)^2/2$ since $q<c\le2A$. This is impossible.

Put $l=C-P$ and consider the new menu
\[
               (P',b,c),\qquad P'=\min(A,c-l).
\]
All three prices weakly increase, so no reverse bundle can conflict. The menu is discounted since $b\ge B\ge l$ and $c\le A+b$. It is canonical since $c-P'=\max(c-A,l)\le A$ and $c-b\le A$. At $x>P'$ the old discounted menu already gave the first good, and all other first sales respect the pure prohibition since they have $x>c-b$, $x+y>c$. Second demand only shrinks, since $b\ge B$, $c>C$ and $c-P'\ge l$ in the two discounted menus.

It remains to check the cost of clipping the first price. For $C\le v\le c$ put $u(v)=\min(A,v-l)$ and
\[
                   J(v)=\int_{u(v)}^A (2-3w)(v-w)\,dw .
\]
This is nonincreasing. On the part where $u(v)<A$ its derivative is
$3(A-u(v))^2/2-3(A-u(v))(v-u(v))\le0$ since $v>A$. Thus by the discounted derivatives
\[
 F(P,B,C)\le F(A,B,C)-J(C)
          < F(A,b,c)-J(c)=F(P',b,c).
\]
Here $(A,B,C)$ is feasible in the pure problem because increasing $P$ only reduces first demand. The strict inequality follows from uniqueness of the pure maximizer and $C<c$. This contradicts conditional optimality.

For $t>a$ the pure menu obeys $c-b\ge K(a)$ by the pressure below $a$ at $y>A$. Raising $b,c$ jointly keeps that upgrade fixed and does not increase first demand. Its derivative is $2(G(c-b)-c)$ and hence $c\ge G(c-b)\ge d_*$. This also holds if $b=A$, either by the same test or by $G(c-b)-(c-b)\le A$.
\end{proof}

\begin{fcorollary}\label{F:purecut}
Set $k_0=K(a)$, $u_*=d_*-A$ and
\[
  d_2=\sqrt{2/3+2k_0^2},\qquad
  d_3=\min(d_{\rm h}, A+U_0, d_2),\qquad
  d_4=\min\left(d_3,\min_i\ei_{a<t<A}c_i(t)\right),
\]
where $i$ in the last minimum ranges over all four orientations. We have $d_4\ge d_*$, and
\[
                C_i(t,r)\ge\min(t+r,d_4)
\]
almost everywhere in both bidder orders. Every price $C<d_4$ requires $t,r<a$ and $P,B\le A$. If $A+U_0>d_*$ and $d_4=d_*$ then in some orientation the pure menus approach $(A,G(k_0)-k_0,d_*)$ essentially from the right at $a$.
\end{fcorollary}
\begin{proof}
The inequality $d_2>d_*$ follows from
\[
 d_2^2-d_*^2=k_0^2-u_*^2
\]
and $k_0>u_*$ by Lemma~\ref{F:fundsquare}. Theorems~\ref{F:limitprice}, \ref{F:paircap} and \ref{F:pureclip} give the other bounds.

Whenever $C<d_3$ the confinement argument of Theorem~\ref{F:limitprice} gives $t,r,P,B\le A$. To spell out the thresholds, a first report above $A$ forces $P>A$ and a strict discount since $C<d_{\rm h}<7/6$. Then (F.5) and $C<A+U_0$ give $C-B>A$, and the same high upgrade estimate forces $C>d_{\rm h}$. On the central square an excess $P>A$ still implies $C-B\le A$, $r>U_j$ and $K(\min(r,a))\le C-A$ as there. Since $C-A<U_0$ and $C-A<k_0$ this leads to the same contradiction on a compact interval inside $(C-A,U_0)$. Indeed $d_2<A+k_0$ since $k_0^2-2Ak_0+2/9<0$ on $L<k_0\le14/25$. Exchange coordinates for the other two bounds.

Such prices are discounted since $d_{\rm h}<2/\sqrt3$. For $t,r\le A$ with $P,B\le A$, pressure below $a$ gives
\[
          C-B\ge K(\min(t,a)),\qquad C-P\ge K(\min(r,a)).
\]
The no-sale bound $C^2-(C-B)^2-(C-P)^2\ge2/3$ therefore precludes $t,r\ge a$ together at $C<d_3$. Theorem~\ref{F:pureclip} excludes even one coordinate above $a$ at $C<d_4$. The proof of Theorem~\ref{F:fullsquare} now applies with $d_4$ in place of $d$ because every old price below it lies in the required square and both singleton prices are at most $A$ there.

Finally if $A+U_0>d_*$ and $d_4=d_*$, some orientation has pure prices arbitrarily close to $d_*$ on positive lengths above $a$. Since $c_i(t)\ge G(c_i(t)-b_i(t))$ and the upgrade is nondecreasing and at least $k_0$, its right limit is $k_0$. Along the minimizing sequence the menus converge to the stated triple. That triple is feasible in the pure problem at every level between $a$ and the lower limit of the sequence by nesting and passage off ties. If the lower limit is $a$, use instead the right limit of the pure optimal revenues. These are nonincreasing in $t$ and converge along the sequence to $W(k_0)$, so they tend to $W(k_0)$ from above $a$. In the first case the same revenue conclusion follows from the upper bound $W(k_0)$ and feasibility. The identity $F(A,b,c)=W(c-b)-(c-G(c-b))^2$ proves the right limit in either case.
\end{proof}

\subsection{Monotonicity of the pure bundle price up to the reserve}\label{F:s57}

\begin{ftheorem}\label{F:purebundleorder}
In each orientation $c_i(t)$ is nondecreasing and left continuous on $0<t\le A$. In particular the last minimum in $d_4$ in Corollary~\ref{F:purecut} is $\min_i c_i(a+)$.
\end{ftheorem}
\begin{proof}
At pure levels write $b=b_i(t)$, $c=c_i(t)$ and $k=c-b$. We have $c\ge G(k)$ by the joint increase of $b,c$ used in Theorem~\ref{F:pureclip}, now also at levels below $a$. Theorem~\ref{F:fullaxis} gives monotonicity of $k$ and the pure discount $A-k$ is bounded away from zero on this range.

\paragraph{Pressure away from the upgrade.}
For every $\alpha>0$ there is $\lambda>0$ such that at almost every regular level with $c-G(k)\ge\alpha$, each $h>0$ gives positive area with
\[
             p<t,\qquad x>k+\lambda,\qquad c-h<x+y\le c.
\]
Take $\lambda<\min(1/10,\alpha/20)$ smaller also than half the discount margin. Lower $b,c$ together by $\epsilon>0$, with $\epsilon<\lambda/4$, and in addition offer the lottery plane
\[
                  \frac{\epsilon}{\lambda}(y-b+2\lambda).
\]
Its second slope is legal, its first slope is zero and normalization holds since $b\ge1/2$. The second good is free of restrictions. The joint cut alone gains $2(c-G(k))\epsilon+O(\epsilon^2)$ by the discounted derivative. The plane can add utility only on $b-2\lambda<y<b+2\epsilon$ since above that range the reduced second singleton beats it. The increment there is at most $3\epsilon$, so its cost in (F.4) is at most $27\lambda\epsilon$. The total gain is strictly positive for small $\epsilon$.

Any new first purchase needs $x\le A$, $x>k$ and $c-\epsilon<x+y\le c$. If $x\le k+\lambda/2$, then $y>b-\lambda$ and the lottery gives more than $\epsilon$, defeating the bundle. Hence if the displayed pressure fails with $\lambda/2$ in place of $\lambda$, the variation is feasible by taking $\epsilon<h$, impossible. Renaming $\lambda/2$ proves the assertion. Here pure optimality against the lottery follows on the common actual strip $0<r<\min(1/3,\sqrt{2/3}-A)$, using the usual countable steps and repair.

At any later regular level with strictly lower bundle price $c'$, this pressure forces $k'\ge k+\lambda$. Indeed take $h<c-c'$. If $k'<k+\lambda$ the new pure menu would give the first good on the entire indicated set, contradicting its nested prohibition.

\paragraph{Ordering by smoothing.}
Suppose the bundle price drops by at least $d>0$ on a positive measure of ordered pairs of levels. In any finite increasing list of regular levels between such endpoints, record the initial level and each subsequent strict new minimum of $c$ until the price has fallen by at least $d/2$. At every record before the last,
\[
           c-G(k)\ge c-c_{\rm end}\ge d/2
\]
by the monotonicity of $k$ and $c_{\rm end}\ge G(k_{\rm end})$. Each record change therefore increases $k$ by at least $\lambda$ with $\alpha=d/2$. There are at most $N=1+\lceil 1/\lambda\rceil$ changes, so some adjacent pair has a drop of at least $d/(2N)$.

For such adjacent menus, indexed by $1,2$ in increasing order, raise just the price of the pair empty in menu 1 and bundle in menu 2 in the sum of the menus. Its strict cell has positive area. In fact
\[
 x<A,\qquad y<\min(b_1,b_2),\qquad c_2<x+y<c_1
\]
suffice since $A+\min(b_1,b_2)>c_2$ by both strict discounts and the price drop. This cell misses both upper edges because menu 1 is empty there. Thus raising this price gives a strict gain by (F.4). Uniformity follows also by compactness and utility continuity for a fixed positive increment, since the strict cell argument persists under these margins. Every changed profile had a bundle sale at the later evaluation. In the reverse menu a first award at the earlier evaluation would persist at the later one by monotonicity in the buyer's own first value. There is no reverse second award at either evaluation on the common pure strip. The change is therefore feasible.

Use $z=-\log(1-t)$ as in Theorem~\ref{F:axisrise}. Some fixed spacing $l>0$ gives positive length of starting points with the specified endpoint drop. For $n$ equal subdivisions, the union of the $n$ translates of the profitable adjacent pairs covers these starts off a null set, so their length is at least a constant times $1/n$. Smoothing with $\log((1+\tau)/(1-\tau))=l/n$ and applying the uniform gain divided by two over the common pure strip contradicts the cost $O(n^{-2})$. This proves the ordering almost everywhere. Nested pure problems and uniqueness give left continuity throughout, including at $A$, as in Theorem~\ref{F:fullaxis}.
\end{proof}

\begin{fcorollary}\label{F:purelimitcap}
For every orientation and $0<t\le A$ one has $c_i(t)\le A+U_i$. Choose an orientation whose height equals $U_0$. In that orientation at almost every $0<t<1/2$ one has
\[
    c_i(t)=G(\max(L,q_i(t))),\qquad
    b_i(t)=c_i(t)-\max(L,q_i(t)).
\]
\end{fcorollary}
\begin{proof}
If $c_i(A)>A+U_i$, then a common positive drop occurs between almost every pair of sufficiently close evaluations straddling $A$, by left continuity and the defining height limit. Apply the same price rise in the paired menu on a common pure strip of positive width. The later first price is now slightly above $A$ and tends to $A$. The strict cell in the proof of Theorem~\ref{F:purebundleorder} still contains a rectangle of uniformly positive area, because the later discount is bounded below by a positive constant and the price drop is bounded below. Neither upper edge meets the cell, and the same supply checks apply. At smoothing parameter $\tau$ the straddling evaluations occur on a length bounded below by a positive multiple of $\tau$. This contradicts the quadratic cost and proves the first assertion by monotonicity.

In the selected orientation the bound is at most $A$ plus the same bidder's limiting height with the goods interchanged. Thus Lemma~\ref{F:low}, in the corresponding physical order, gives the exact formula.
\end{proof}

\subsection{The actual prices on the common square}\label{F:s58}

Write $D_0=(0,a)^2$, $s=t+r$, $k=K(t)$ and $l=K(r)$. Retain $(p,D,S)$ for the opposing menu at $(x,y)$. For each label define the set
\[
  E=\{(x,y): S<s,\ S-D<t,\ S-p<r\},\qquad
  X=\es_E x,\quad Y=\es_E y,\quad Z=\es_E(x+y).
\]
These are the rival bundle purchases and their three coordinate and sum bounds. As usual empty suprema equal zero.

\begin{ftheorem}\label{F:exactslice}
Almost everywhere on $D_0$ the original menu is discounted. If $X,Y\le A$, with $c(k,l)$ from Lemma~\ref{F:numcap} the prices are
\[
  C=\max\{c(k,l),Z,X+l,Y+k\},\qquad
  P=\min(A,C-l),\qquad B=\min(A,C-k).
\]
This applies in particular for $s<A+U_0$, where $E$ is just $\{x,y\le A,\ S<s\}$ up to null sets. For $s<d_4$ from Corollary~\ref{F:purecut}, this simplifies to
$C=\max\{c(k,l),s\}$, with the same singleton formulas. In particular the two labels coincide there.
\end{ftheorem}

\begin{proof}
By Theorem~\ref{F:diagK} we have $k,l\le a$, using also $L<M$. A reverse price $p<t$ entails $y>A$, $D>A$ and $x\le k$. Thus the reverse buyer gets the first good. The exchanged statement holds on $D<r$. A bundle on $E$ precludes every forward sale, so the original prices satisfy $P\ge X,B\ge Y,C\ge Z$. As in Theorem~\ref{F:fullsquare} we have
\[
        \min(A,B)\le C-k,\qquad \min(A,P)\le C-l .
\]
Since $q_i(t)\le A$, Corollary~\ref{F:horglobal} gives $\max(A,P)=\max(A,X)$. Indeed for $x>A$ we have $p>A>t$, so the other two tests in $E$ imply $S-p<r$. Likewise $\max(A,B)=\max(A,Y)$.

Suppose first $X,Y\le A$. Then $P,B\le A$. Write $h=\max(Z,X+l,Y+k)$, so $C\ge h$ and $h\le2A$. Any price $v\ge\max(h,c(k,l))$ up to $2A$ with singleton prices $P'=\min(A,v-l),B'=\min(A,v-k)$ gives a legal discount with $P',B'\ge a$ by Lemma~\ref{F:fundsquare}. It precludes all sales on $E$. On $p<t$ it makes no first award since the first upgrade is at least $k$ and $x\le k$. Likewise it makes no second award on $D<r$. This covers every competing purchase, even with reverse premiums.

For an original discount the cap calculation of Lemma~\ref{F:numcap} bounds revenue by the value at $v=\max(h,c(k,l))$, using the monotonicity of the capped objective on either side of its maximum. For a premium put $v_0=\min(C,2A)$. Cutting to $v_0$ at fixed singletons weakly improves revenue in the premium range. Here $v_0\ge P+B\ge2/\sqrt3$ and $v_0\ge h$. Raising the two singletons to their caps at $v_0$ gives nonnegative increments $\Delta_P,\Delta_B$ and a discount because $v_0\ge k+l$. The discounted polynomial gains at least
\[
    \tfrac32(v_0-A)(\Delta_P^2+\Delta_B^2)
\]
by integrating the singleton derivatives. The premium correction lost is $d^3/2$ with $d=v_0-P-B\le\Delta_P+\Delta_B$, hence at most $d(\Delta_P^2+\Delta_B^2)$. Since $d\le2A-2/\sqrt3<3(v_0-A)/2$, the gain is strict for positive $d$. For $d=0$ from a strict premium with $C>2A$ the preceding bundle cut is strictly profitable in a neighborhood of separation. Thus an original premium is impossible. The feasible maximizing prices must hold by conditional uniqueness.

If either $X$ or $Y$ exceeds $A$, the original discount follows directly from Corollary~\ref{cor:fullband}. Such a case requires $s>A+U_0$. Indeed $x>A$ on $E$ gives $S-D<t<A$, so (F.5) in the reverse order along regular levels decreasing to $A$ gives $S\ge A+U_j$. The other coordinate works identically. At $s<A+U_0$ we therefore have only central reports on $E$, where $p,D\ge a$ and hence $S<s$ alone suffices. Finally if $s<d_4$, Corollary~\ref{F:purecut} gives $x,y<a$ and $x+y<s$ on $E$. Thus the candidate at $v=\max(c(k,l),s)$ satisfies every bound on $E$ since its singletons are at least $a$, and the original price is at least $s$. This proves the simplification.
\end{proof}

\begin{fcorollary}\label{F:scalarhigh}
On the remaining part of $D_0$ with $\max(X,Y)>A$, put
\[
 P(v)=\begin{cases} X&X>A,\\ \min(A,v-l)&X\le A,\end{cases}
 \qquad
 B(v)=\begin{cases} Y&Y>A,\\ \min(A,v-k)&Y\le A.\end{cases}
\]
Use the legal discounted triples $(P(v),B(v),v)$ satisfying
\[
\begin{gathered}
 P(v)\ge\max(a,X),\qquad B(v)\ge\max(a,Y),\qquad v\ge Z,\\
 v\ge\es_{p<t}\big(x+\min(y,B(v))\big),\qquad
 v\ge\es_{D<r}\big(y+\min(x,P(v))\big).
\end{gathered}
\]
The actual triple is the unique maximizer of $F$ among them, almost everywhere. The two additional suprema require evaluation only at the fixed high singleton prices. The comparison thus reduces to maximizing a piecewise cubic on finitely many closed intervals.
\end{fcorollary}
\begin{proof}
At a discount a first award occurs precisely when $x>P$ or $x+\min(y,B)>C$ off ties. This proves the necessity of the last two tests for the original triple. When $B(v)\le A$, the first test in the last line is automatic since $x\le k$ on $p<t$ and $v-B(v)\ge k$. The other test is analogous. By the preceding theorem and its proof, all high singleton prices are fixed. At $v=C$ any other singleton can be raised to its indicated cap without impairing either test. This keeps the menu discounted, respects the no-sale bounds on $E$ and weakly increases revenue by the discounted derivatives. Every candidate is feasible by the same checks. Conditional uniqueness gives the claim. Once the high singleton prices are fixed the remaining conditions are linear on each piece of the cap formulas, which proves the last assertion.
\end{proof}

\subsection{Where a central premium can survive}\label{F:s59}

\begin{ftheorem}\label{F:narrowprem}
At $0<t,r<A$ let $u$ be the essential supremum of $x$ where the reverse buyer buys only the first good, and let $v$ be the corresponding supremum of $y$ for the second singleton. At almost every strict premium one must have
\[
          q_i^X(t)+q_i^Y(r)\ \ge\ u+v>C>2/\sqrt3 .
\]
Here superscripts specify the first physical item for the corresponding pressure schedule. In particular a central premium requires $\min(t,r)>\min(a,2/\sqrt3-A)$ almost everywhere.
\end{ftheorem}
\begin{proof}
Both singleton prices are below $A$ by Corollary~\ref{cor:fullband}. We have $u,v\le A$ since singleton purchases require $p<t,D<r$ respectively, and the reserve applies. Put $c=\min(C,2A)$ and suppose $u+v\le c$. On the set of reverse first singleton purchases with $x+y>c$ put $k=\es x$, and similarly $l=\es y$ on reverse second singleton purchases with $x+y>c$. Then $k\le c-B$ and $l\le c-P$. Indeed for $C=c$ the bundle would otherwise strictly beat empty and the alternative omitting the contested good. If $c=2A$ use $u,v\le A$.

The new prices $P'=\min(A,c-l)$, $B'=\min(A,c-k)$ are at least the old singleton prices, and also at least $u,v$ respectively since $k\le u,l\le v$. They give a discount at $c$ because $k+l\le c$ and $c\le2A$. The first and second upgrades are at least $k,l$ respectively. The resulting menu avoids all conflicting singleton sales. Where a reverse bundle was sold the original buyer was empty, so $x\le P,y\le B,x+y\le P+B\le c$. This proves feasibility. The premium comparison in Theorem~\ref{F:exactslice} gives a strict revenue gain, impossible. Hence $u+v>c$ which also implies $c=C$. The strict lower bound on $C$ is the product bound and strict premium. The last claim follows from (F.67) and the reserve.
\end{proof}

\subsection{Coupled second prices below a common limiting height}\label{F:s60}

A failure of the local identity, which is assumed in Theorem~\ref{F:dualheight}, is excluded later by Corollary~\ref{F:identityproved}. For a fixed physical first good put
\[
 D_i(v)=\ei_{x>A,\ y>v} B_i(x,y),\qquad
 D_{\vee}(v)=\ei_{x>A,\ y>v}\max(B_i(x,y),B_j(x,y)).
\]
These functions distinguish two reasons a change of the first price may require an increase in the bundle price as well.

\begin{ftheorem}\label{F:dualheight}
Suppose both pure bundle prices equal $c=A+U$ locally above $A$, and both labels offer discounts at first reports above $A$. If local identity fails, then in some ordering with $l=q_j$, $h=q_i$, one has
\[
 \lambda=\limsup_{b\downarrow A}\frac{b-l(b)}{b-A}
 \ \ge\ 1-\frac1{6U^2}>0,\qquad
 \limsup_{v\uparrow U}\frac{U-D_i(v)}{U-v}
             \ \ge\ \frac{1+6U^2\lambda}{1-\lambda}\ge 36U^4 .
\]
Moreover both labels have a drop, every drop cluster in either label has first upgrade strictly above $A$, and there is a \emph{common} sequence of reports tending to $(X,U)$ with $X>A$ and both second prices tending to $U$, in the essential sense. Thus for example if both $D_i$ satisfy $D_i(v)\ge 2v-U$ just below $U$ and $U>2^{1/4}/\sqrt 6$, both schedules must be the identity locally.
\end{ftheorem}
\begin{proof}
There are arbitrarily small positive downward discrepancies by inversion. Choose the label with the larger upper limit of the normalized downward discrepancies, switching on a subsequence if both upper limits are zero. In the positive case choose $b\downarrow A$ with $g=b-l(b)>0$ and $g/s\to\lambda$, $s=b-A$. Corollary~\ref{cor:twosided} gives $\lambda<1$. For small fixed $\xi>0$ use
\[
 t_0=b-\xi g,\qquad m=b-(1-\xi)g,
 \qquad I=(l(t_0),m),\qquad J=\{t>t_0:l(t)<m\}
\]
as in Theorem~\ref{F:simultest}, with $d(t)=m-l(t)$ on $J$ and $Z=\int_J d(t)\,dt\ge\xi^2g^2$. All levels and both schedules on $I,J$ are within $O(g)$ of $b$, and $l(t)-A$ on $J$ is bounded below by a positive multiple of $s$. The proof there gives
\[
    d(t)\le 3\xi g,\qquad h(t)-t\le Dg\quad(t\in J),
\]
where $D$ can be taken arbitrarily close to $1/(1-\lambda)$ from above by taking $\xi$ small. These bounds use the upper limit for $l$ only, apart from the two-sided linear comparison.

If both upper limits vanish, use the geometric growth argument there with $\max(0,v-l(v),v-h(v))$, choosing $b$ and its maximizing label with
\[
 \sup_{A<v\le b+5g}\max(v-l(v),v-h(v))\le(1+\xi)g.
\]
The labels may be fixed along a subsequence. Inversion gives the upper bounds on both schedules up to $b+3g$, and the preceding estimates hold with $D=1+\xi$. For either construction on $I$ one has $l(x)\le l(b)<t_0<h(x)$ almost everywhere, and on $J$ one has $l(t)<m<t_0<t\le h(t)$ by inversion as in Theorem~\ref{F:followgap}. Thus no prior ordering is needed.

Repeat the proof of Theorem~\ref{F:simultest} with the same $\eta,R,W,M_t,N,V$, and the following replacement for the expensive adjustment. On $t\in J$, $0<r<c-t$, use the tilted change if
\[
                         r<D_{\vee}(c-h(t)-d(t)).
\]
Indeed the only second supply test at distant reports for that change needs at least one reverse second singleton excluded where $x>A$ and $y\ge c-h(t)-d(t)$. Both reverse bundles were already excluded there. The displayed test supplies exactly this exclusion. At local reports the old proof is unchanged.

On the remaining reports, use an increase of just $P_j$ to $m$ at fixed bundle and second prices if $r<D_i(c-m)$. Any new second award in that label replaces a first singleton and requires $x>A$, $y>C_j-m\ge c-m$. The old first award excludes the opposing $i$ bundle, while the displayed price test excludes its second singleton. The changes of the other bidder never add second units. In the remaining case use the original joint rise of $P_j,C_j$ by $d(t)$. Both replacements block the same opposing cut because $x<m$ and $x+y<c$ at that cut. Neither adds first units.

The only additional order bound in the correction of Theorem~\ref{F:simultest} is a lower bound on $h(x)$ for $x$ within $\rho=O(g^2/\eta)$ below $l(t_0+)$. Here $h(x)\ge b-O(g)$ by the two-sided linear bounds when $g$ is comparable to $s$, and by the simultaneous gap bound in the other case. Hence the cost of the correction remains $o(gZ)$.

By discount $D_{\vee}(v)\ge v$, as shown in Theorem~\ref{F:jointgap}. Thus the length where the tilt was replaced at each $t$ is at most $h(t)-t+d(t)=O(g)$. The fixed-bundle replacement costs $O(s)d(t)$ per menu by the singleton derivative. Its total cost is $o(gZ)$. The two main integral bounds of Theorem~\ref{F:simultest} therefore give
\[
 3(1-2\xi) U^2 g Z\le
 (1/2+o(1))\int_J d(t)
   \big[c-t-\max\{D_i(c-m),D_{\vee}(c-h(t)-d(t))\}\big]_+\,dt
       +o(gZ).
\]
In particular actual positive lengths of joint changes are required. This forces both second prices strictly below $U$ on common sets of positive area with $x>A$, $y>U-o(1)$. The reserve and (F.1) keep $x$ away from $A$, and $\max(B_i,B_j)\ge y$ gives $y\to U$. In particular both labels have drops. If either had a cluster with first upgrade $A$, inequality (F.21) in the proof of Theorem~\ref{F:direction} would give a fixed neighborhood of $U$ on which the opposite second price is at least $U$ for $x>A$, impossible. Theorem~\ref{F:atom} excludes all smaller upgrades. By Theorem~\ref{F:higher}, $U\ge m_\dagger>47/100$. The common sets also force $B_i,B_j\ge U$ almost everywhere at $x>A,y>U$ by pairing reports in opposite labels. If one second price stayed below $U-\epsilon$ on positive-area subsets along a subsequence, fix a common set with $y>U-\epsilon$ and restrict it to positive area with opposite price below $U-\epsilon'$ for some $\epsilon'>0$. Pair this with a sufficiently late deficient subset where $y>U-\epsilon'$. Discount forces both second sales, impossible. This proves the common cluster assertion by compactness.

Using the bound $(D+3\xi)g$ on the positive part and sending $\xi$ down to zero gives $6U^2\le1/(1-\lambda)$, which also excludes the case of two zero upper limits. For the second inequality bound the same positive part instead by $(c-t_0-D_i(c-m))_+$. Consequently
\[
 U-D_i(c-m)\ge s-\xi g+6(1-2\xi)U^2g-o(g).
\]
Divide by $s-(1-\xi)g$, let $b\downarrow A$ and then $\xi\downarrow0$. The resulting lower bound is increasing in $\lambda$, so substitution of its lower bound gives $36U^4$. This completes the proof.
\end{proof}

\subsection{The remaining order at unequal heights}\label{F:s61}

Corollary~\ref{F:identityproved} below gives the local identity at every deterministic optimum. The results of this section are intermediate steps, proved without it. 

\begin{ftheorem}\label{F:highdir}
Suppose $U_i>U_j=U$, both labels are discounted at first reports above $A$, and $q_j\le{\rm id}\le q_i$ on an initial interval. By Theorem~\ref{F:followgap} the last condition holds if $\mathcal D_j$ is empty. Put
\[
 F=H_j,\qquad E(r)=\es_{x>A,\ B_i(x,y)<r}y .
\]
Assume that $F(v)>A+U$ at every sufficiently close $v>A$, and
\[
                    E(U-)\le U,\qquad E(U+)<U_i .
\]
Then both schedules equal $t+o(t-A)$ as $t\downarrow A$. If also $u_j$ is nonincreasing on an initial interval and $E(r)\le r$ locally to the left of $U$, both schedules are the identity locally.
\end{ftheorem}
\begin{proof}
Write $l=q_j\le {\rm id}\le q_i=h$ locally. Suppose there are positive gaps $g=b-l(b)$ arbitrarily close to $A$, put $s=b-A$ and let $\lambda$ be the upper limit of $g/s$. We shall first exclude $\lambda>0$. The case $\lambda=0$ with positive gaps will be treated only under the additional assumptions in the last sentence.

Use $b,t_0,m,I,J,d,Z$ from Theorem~\ref{F:dualheight} with fixed small $\xi>0$, taking $g/s\to\lambda$ in the positive case. On these intervals we have
\[
   \sup_{x\in I}(h(x)-t_0)\le C_0\xi g,\qquad
   \sup_{t\in J} d(t)\le3\xi g,\qquad
   \sup_{x\in I,t\in J}(l(t)-l(x))\le(1+C_0\xi)g
\]
for all sufficiently late terms with $C_0$ independent of $\xi$. Indeed in the positive case $l(v)\ge A+(1-\lambda-o(1))(v-A)$ locally and $m=b-(1-\xi)g$ imply $h(m)\le b+(\xi/(1-\lambda)+o(1))g$. Use $l(x)\ge x-(\lambda+o(1))(x-A)$ for $x\le b$ and $m-x\le3\xi g$. For zero upper limit use the selected gap bound directly, which gives $h(m)\le b+2\xi g$.

Choose
\[
        w=\min\{U,F(t_0)-m\}-\xi g .
\]
It tends to $U$ from below, and $w\le u_j(t)-d(t)-\xi g$ on $J$. For $x\in I$, $y<w$, (F.6) gives $P_i(x,y)=h(x)$ since $H_j(h(x)+)-x\ge F(t_0)-m$. At the same reports and throughout $t\in J$, $0<r<U+o(1)$, the price formulas in label $j$ give
\[
 P_j(t,r)=l(t),\qquad \ell_j(t,r)=\max(u_j(t),E(r)),
\]
and similarly at $(x,y)$. Indeed (F.6) applies by the strict height gap, the term $J$ of (F.9) vanishes by (F.1) in the opposite order, and the extra part of the supremum defining $E$ is absent by (F.1) since $U_i>U$.

On these same reports $P_i(t,r)\to A$ uniformly off null sets. To prove the upper bound, fix any small $\delta>0$ and a regular $A<v<A+\delta$ with $F(v)>A+U$. In (F.3) each potential witness with first coordinate above $A+\delta$ has $S-D<t<q_j(v)$ for late terms, and (F.5) would imply $S\ge F(v)>t+r$. Hence $P_i(t,r)\le A+\delta$ eventually. Thus the second upgrade in label $i$ is at least $U_i-o(1)$ by (F.1). In particular it exceeds $\ell_j$ by a fixed margin, by $E(U+)<U_i$.

\paragraph{Changes and supply.}
Set
\[
       v_* = \max\big(\es_{x\in I} u_j(x),E(w)\big)+C_0\xi g,
        \qquad a_* = F(t_0)-m .
\]
Here $v_*\to U$ by $E(U-)\le U$. In sum units against $(x,y)\in I\times(0,w)$ add the double first plane $2t-t_0-l(x)$ as in Theorem~\ref{F:bothX}. An extra first unit requires $t_0<t<h(x)$ and $r<\ell_j(x,y)+h(x)-t_0\le v_*$. It only removes second awards. Against $(t,r)\in J\times(0,v_*)$ raise the first price of $j$ to $m$, leaving its other prices unchanged except on
\[
               r\ge a_*,\qquad r\ge E(w)-3\xi g .
\]
On this exceptional part raise the bundle price by the same amount $d(t)$. The two changes block every first conflict since $x<m<t_0\le h(t)$ and $x+y<F(t_0)$ below both bundle prices.

The joint rise removes awards only. For the fixed rise any new second purchase in label $j$ replaces a first singleton and requires $x'>l(t)>A$ and
\[
      y'>\ell_j(t,r)-d(t)\ge a_* .
\]
Moreover $y'\le\ell_j(t,r)$ since the old first singleton beat the bundle. Hence label $i$ there gives no second unit. In fact the upper bound on $y'$ is below the second upgrade of $i$ and thus also below its second singleton by discount. On the fixed part $y'>r$, since either $r<a_*$ or $r\ge a_*>w$ and $y'>E(r)-d(t)\ge E(w)-3\xi g>r$.

For local $x'>A$, the reverse second singletons are excluded by (F.1) in both labels when $r$ lies below both limiting heights plus the fixed price margin, as it does here. The reverse $i$ bundle is excluded by the old $j$ first purchase. Thus at most one reverse second unit is used. For distant $x'$ both reverse bundles are excluded since the old menu in each label sold the first good by $P_i(t,r)\to A$ and discount. At least one reverse second singleton is excluded by $\max(B_i,B_j)(x',y')\ge y'>r$. The changes on $I$ cannot add a second unit. This proves simultaneous feasibility since $I$ and $J$ are disjoint.

\paragraph{Revenue.}
The exceptional length is at most
\[
 [v_*-\max(a_*,E(w)-3\xi g)]_+
           \le (1+O(\xi))g .
\]
Indeed $u_j(x)\le F(t_0)-l(x)$ on $I$ and $m-l(x)\le (1+O(\xi))g$. The joint cost is therefore at most $(1/2+o(1))(1+O(\xi))gZ$ by the joint rate in Theorem~\ref{F:pricepressure}. The fixed cost is at most
\[
             (3m-2) Z\int_0^{v_*}\max(\es_{t\in J}u_j(t), E(r))\,dr.
\]
The gain is at least $(3t_0-2)Z w\inf^{\rm ess}_{x\in I}u_j(x)$ by the right-edge and area calculation of Theorem~\ref{F:bothX}, using the strict ordering of second upgrades.

If $\lambda>0$, the integral and the product multiplying the respective first-price rates both tend to $U^2$ by $E(U-)\le U$, and $s=O(g)$. If $\lambda=0$ under the additional hypotheses, all $u_j$ on $I,J$ are at most $U$ and differ from $w$ by $O(g)$, by nonincrease and the bound on the oscillation of $l$ together with monotonicity of $F$. Here $E(w)\le w$, and $v_*=w+O(g)$. Up to $w$ one has $E(r)\le w$, so the two factors are both $w^2+O(g)$. In either case optimality implies on letting $b\downarrow A$ and then $\xi\downarrow0$ that $3U^2\le1/2$. But Theorems~\ref{F:bothX} and~\ref{F:higher} give $U\ge m_\dagger>47/100$ from a discounted higher cluster in label $i$. This is impossible. Inversion transfers the vanishing first-order discrepancy, or the local identity, to the other schedule.
\end{proof}

\subsection{The effect of the common threshold on high reports}\label{F:s62}

Corollary~\ref{F:identityproved} below gives the local identity at every deterministic optimum. The results of this section are intermediate steps, proved without it. We apply (F.67) at distant reports. The comparisons below allow premiums away from the local band.

\begin{ftheorem}\label{F:lowboth}
Fix a physical first good.
\begin{enumerate}
\item If $U_i=U_j=U\le a$ and both pure bundle prices are constant locally above $A$, both schedules are locally the identity.
\item If $U_i>U_j=U$ and $U<a$, then locally $q_j\le {\rm id}\le q_i$, and both schedules equal $t+o(t-A)$ as $t\downarrow A$. Both equal the identity locally if $H_j$ is Lipschitz on an initial interval, or if $u_j$ is nonincreasing there.
\item For arbitrary heights with $U=\min(U_i,U_j)<a$, a failure of local identity implies $K(U+)\ge U$.
\end{enumerate}
\end{ftheorem}
\begin{proof}
For $s<a$ the second-price pressure
$E(s)=\es_{x>A,\ B_i(x,y)<s} y$ satisfies $E(s)\le s$ by (F.67), and likewise with labels exchanged. It also satisfies $E(s)\le K(s)$, by Lemma~\ref{F:fundsquare} with the goods exchanged. If $K(U+)<U$ there is consequently a fixed margin above $U$ for both second prices at $x>A$, $y>U-\epsilon$, for some $\epsilon>0$. For equal heights this excludes (F.2). For unequal heights label the higher one $i$. Theorem~\ref{F:bothX} excludes $q_i>{\rm id}$ arbitrarily close to $A$, and Theorem~\ref{F:nojumps} with exchanged labels gives local identity. This proves part 3.

For part 1 use the intervals and tilted comparison of Theorem~\ref{F:dualheight}, including the selection when both normalized upper limits are zero. At any positive gap, $c-m<c-A=U\le a$, where $c=A+U$. Everywhere the tilt is replaced one has
\[
              r<c-t<c-m\le D_i(c-m).
\]
Thus the fixed bundle replacement always suffices. The only other use of discount outside the band in the comparison is $D_{\vee}(v)\ge v$ at $v=c-h(t)-d(t)<U$, which also follows from (F.67). Hence the exceptional length is zero and $3(1-2\xi)U^2gZ\le o(gZ)$ is impossible.

For part 2 first repeat the proof of Theorem~\ref{F:followgap} with the orders exchanged. In its notation the low order has no drop since a report in (F.2) would require a price close to or below $U$ with second report at least $U_i-o(1)$, contradicting (F.67). The exclusion of one reverse second singleton in the tilted change uses $y>r$ with $r\le U+o(1)<a$, so again (F.67) suffices. The fixed bundle change and correction use just the price margin from absence of the drop. All modified menus are local discounts. Thus (F.63) holds, a contradiction, yielding $q_j\le{\rm id}\le q_i$ locally.

Suppose this ordering has positive gaps arbitrarily close to $A$. By Theorem~\ref{F:bothX} a cluster in order $i$ has $B_*\le U$. Thus $U\ge1/3$ by the product bound. Equality is impossible. It would give $P_*=1$, $B_*=1/3$ and $C_*\le4/3$. Discounted approximants are excluded by Lemma~\ref{lem:discountlow}, so $C_*=4/3$. At all sufficiently close approximants a sale of just the second good at $1/2$ only removes awards since $\max(B,C-P)<1/2$. Its revenue exceeds the limiting revenue $2/9$, impossible.

Use the same intervals, $l=q_j,h=q_i,F=H_j$, and $C_0$ as in Theorem~\ref{F:highdir}. For the first-order conclusion take a sequence with $g/s$ tending to a positive upper limit. For the exact conclusion with vanishing upper limit take the other sequence in that proof. Now put
\[
 a_*=F(t_0)-m,\quad w=a_*-\xi g,\qquad
 v_*=\max\big(\es_{x\in I}u_j(x),w\big)+C_0\xi g .
\]
These three levels tend to $U<a$. On $I$ below $w$ the higher order still has first price $h(x)$ by (F.6) and its second upgrade exceeds $U$ by a fixed margin. On $I$ below $w$ and on $J$ below $v_*$ the lower order has first price $l$ and second upgrade $\max(u_j,E)$ as there, using $E(z)\le z$ and the strict height gap. In particular no upper bound on $P_i$ on $J$ is required.

Make the same double first offer against $I$ below $w$, raising the $j$ first price to $m$ on $J$ below $v_*$. Raise its bundle price by the same increment just for $r\ge a_*$. The first supply proof of Theorem~\ref{F:highdir} is unchanged, since $x+y<F(t_0)$ and $E(w)\le w$. Where the bundle is fixed, an additional second unit requires $x'>l(t)>A$, $y'>C_j(t,r)-m\ge a_*>r$. The reverse $i$ second singleton is excluded by (F.67) and its bundle by the old first sale in $j$. This checks the second item within that labeling alone. The double first offer can only reduce second demand.

The joint rise has length at most $(1+O(\xi))g$ by the interval bounds there. Its cost rate is at most
\[
          J_U+o(1),\qquad J_U=1/2-3(A-U)^2/2 .
\]
Indeed the intermediate first price tends to $A$, its bundle price to $A+U$, and the other price lies in $[1/3,1]$. Apply the discounted derivatives $-F_P-F_C$ in Theorem~\ref{F:fullsquare}. The fixed cost and opposite gain are bounded as in Theorem~\ref{F:highdir}. For $g$ comparable to $s$ the respective factors tend to $U^2$ since $E(r)\le r$. For $g=o(s)$ under either additional hypothesis the values of $u_j$ on $I,J$ differ from $w$ by $O(g)$, using the bounds on $l$ and either Lipschitz continuity of $F$ or nonincrease of $u_j$ and nondecrease of $F$. Consequently $v_*=w+O(g)$ and both factors are $w^2+O(g)$. Passing to the limit and sending $\xi$ to zero gives $3U^2\le J_U$. But $3U^2-J_U=(3U-1)(9U-1)/6>0$. This proves the claims for $l$, and inversion gives those for $h$.
\end{proof}

\subsection{How often the first schedules can disagree}\label{F:s63}

Corollary~\ref{F:identityproved} below gives the local identity at every deterministic optimum. The results of this section are intermediate steps, proved without it. In particular the set of disagreements in (F.70) is empty near $A$ at a deterministic optimum. We now allow both pure bundle prices to vary and to have the same limiting height. No assumption on premiums is needed. The relevant height restriction uses the threshold $a$ in (F.67).

\begin{ftheorem}\label{F:thinset}
Fix a first good with $U=\min(U_i,U_j)<a$. Put
\[
   \Gamma(t)=\max(0,t-q_i(t),t-q_j(t)),\qquad
   D=\{t>A:\Gamma(t)>0\}.
\]
Then both schedules equal $t+o(t-A)$ as $t\downarrow A$. For some finite constant $C_0$ and all sufficiently small $s>0$,
\[
 \int_{D\cap(A,A+s)}\frac{dt}{t-A}
    \le C_0 \sum_{\nu=i,j}\big[H_\nu((A+2s)+)-A-U_\nu\big].
                                                               \tag{F.70}
\]
In particular the set of disagreements has finite logarithmic measure near $A$. Both schedules are the identity locally if both bundle prices are locally Lipschitz with a common finite constant on an initial interval. More generally, this conclusion holds if they are locally absolutely continuous on the open interval and
\[
    \lim_{s\downarrow0}\ \es_{A<v<A+s}(v-A)\big(H_i'(v)+H_j'(v)\big)=0 .
\]
\end{ftheorem}

\begin{proof}
Suppose positive gaps occur arbitrarily close to $A$. Then $U>1/3$. For unequal heights this was proved in Theorem~\ref{F:lowboth}. For equal heights (F.2) gives the same lower bound and the same exclusion of equality by the comparison with selling just the second good. In particular
\[
               3U^2>J_U=\tfrac12-\tfrac32(A-U)^2 .
\]

\paragraph{Scales for the comparison.}
Take $b\downarrow A$ with $s=b-A$, $g=\Gamma(b)>0$, and pass to a subsequence with $l=q_j$, $h=q_i$, $g=b-l(b)$. Fix a small $\xi>0$. We use two choices.
\begin{enumerate}
\item To exclude a positive upper limit $\lambda$ of $\Gamma(b)/s$, take $g/s\to\lambda$. By Theorem~\ref{F:lowboth}, only equal heights need consideration here.
\item Once this upper limit is zero, consider any sequence with
\[
       \sup_{|v-b|\le 12g}\Gamma(v)\le(1+\xi)g .                 \tag{F.71}
\]
In this case let $\Delta$ be the sum of the oscillations of $H_i,H_j$ on $[b-10g,b+10g]$, including their one-sided limits. We will exclude $\Delta=o(g/s)$.
\end{enumerate}
Use $t_0=b-\xi g$, $m=b-(1-\xi)g$, $I=(l(t_0),m)$, $J=\{t>t_0:l(t)<m\}$ and $\Omega,Z$ from Theorem~\ref{F:nojumps}. In particular $Z\ge\xi^2g^2$. As in Theorem~\ref{F:highdir}, with a constant $C_1$ independent of small $\xi$,
\[
 \begin{aligned}
  &0<h(x)-t_0\le C_1\xi g,\qquad m-l(x)\le(1+C_1\xi)g
                                      &&(x\in I),\\
  &0<m-l(t)\le 3\xi g,\qquad h(t)\ge t &&(t\in J).
 \end{aligned}
\]
The estimates hold off null sets. For the first choice use the lower linear bound with coefficient $1-\lambda-o(1)$ on both schedules, and $\lambda<1$ by Corollary~\ref{cor:twosided}. For the second choice use (F.71) and inversion, in particular $h(m)\le b+2\xi g$. For choice 2 all levels in $I,J$ and their images under the two schedules then lie within $4g$ of $b$ for small $\xi$. No global ordering is used.

\paragraph{The double first offer.}
For the first choice use $w=U-\sqrt{s}$. For the second choice suppose first that $H_j(b)-H_i(b)$ is bounded above by a fixed multiple of $\Delta+g$ along the sequence. Write $R=H_j(b)-b$, and choose $w=R-C_2(\Delta+g)$ with $C_2$ sufficiently large and fixed. In both cases $w\to U$. Indeed in the second case $U_j\le U_i$ in the limit. At $x\in I$, $y<w$, both first prices are the pure ones and both second upgrades are the pure ones by (F.6) and (F.9). To check this, $x+y$ is below both opposite bundle barriers at the corresponding first prices, including the left limits, so the term $J$ of (F.9) vanishes. Also the term $E$ is at most $y$ by (F.67), and $w$ is below both pure second upgrades. For the first choice the bounds follow from $H_\nu\ge A+U$ and the linear schedule bounds. For the second they follow from the definition of $\Delta$ and the choice of $C_2$.

In the two-label mixture add the double first plane $2t-t_0-l(x)$ against these reports as in Theorem~\ref{F:bothX}. Put
\[
       v_*=\es_{x\in I}u_j(x)+C_1\xi g .
\]
Any extra first unit requires $t_0<t<h(x)$ and $r<v_*$, by comparison with the old $j$ first option and with the $j$ bundle paired with the $i$ singleton. This change only removes second awards. For $t\in J$, $r<v_*$, raise $p=P_j(t,r)$ to $m$ where $p<m$. Raise $C_j(t,r)$ by the same amount only if $r\ge C_j(t,r)-m$. The first cut is covered since $x<m<h(t)$ and $x+y$ lies below both pure bundle prices at $t$. The joint rise removes awards by the local discount. A new second sale at fixed bundle replaces a first sale and requires $x'>p>A$ and $y'>C_j(t,r)-m>r$. The opposing $i$ bundle was excluded by the old first sale, and its second singleton by (F.67) since $v_*<a$. This proves feasibility.

At each $t$ the joint rise has length in $r$ at most
\[
   (v_*-H_j(t)+m)_+\le (1+2C_1\xi)g,
\]
since $H_j(x)\le H_j(t)$ on the two intervals. On that rise $C_j\le r+m\le A+U+o(1)$, so the rate bound $J_U+o(1)$ of Theorem~\ref{F:lowboth} applies. For the first choice the fixed rise costs at most $(3m-2)(U^2+o(1))Z$. Indeed up to $w$ the upgrade in $j$ tends uniformly to $U$ by the same formulas, and the remaining width is $o(1)$. For the second choice it costs at most $(3m-2)(R^2+O(\Delta+g))Z$, since up to $w$ the upgrade is $R+O(\Delta+g)$ and $v_*-w=O(\Delta+g)$. These estimates integrate the price increments bounded by $m-l(t)$. The gain by the edge calculation of Theorem~\ref{F:bothX} is at least
\[
       (3t_0-2) Z w\ \ei_{x\in I}\min(u_i(x),u_j(x)).
\]
The factor after $Z$ is $U^2+o(1)$ and $R^2+O(\Delta+g)$ in the respective cases. Since $s=O(g)$ in the first case and $s(\Delta+g)=o(g)$ in the second, optimality would require
\[
             3(1-2\xi)U^2\le (1+2C_1\xi)J_U .
\]
Fix $\xi$ small enough to contradict this. This proves the vanishing upper limit and excludes the specified second case.

\paragraph{The other relative order.}
The remaining possible subsequence for choice 2 has
\[
      \gamma=H_j(b)-H_i(b)>0,\quad
      (\Delta+g)/\gamma\to0,\qquad \Delta=o(g/s).
\]
In this case $U_i=U$. Write $F=H_i$, $R=F(b)-b$, and choose $\eta$ with $g=o(\eta)$, $\eta=o(\gamma)$, $s\eta=o(g)$, for example $\eta^2=g\min(\gamma,g/s)$. Use the comparison in Theorem~\ref{F:nojumps} with these $I,J$ and constant cutoff $W=R-4(\eta+\Delta)$.

Here are the details for the possibly vanishing height margin. For $t\in J$ and $p=P_j(t,r)<m$ we have $t+r\le F(m+)$ by (F.59). Therefore $P_i=h(t)$, and (F.9) gives the $i$ second upgrade $w_t(r)=\max(u_i(t),E(r))$ where $E(r)\le r$ by (F.67). Indeed the reverse $j$ barriers in (F.6) and (F.9) exceed $F(m+)$ by $\gamma-O(\Delta)$. In particular $w_t(r)=R+O(\Delta+g)$ and $C_j(t,r)-p$ exceeds $w_t(r)$ by at least $\gamma/2$ eventually. Both local second singleton prices stay above $U$ by a fixed margin.

Use the three planes of Theorem~\ref{F:nojumps} with $w=w_t(r)$ and $d=m-p$ when $r<u_i(t)-d$. In this tilted range $w_t(r)=u_i(t)$ by (F.67). When $r\ge u_i(t)-d$ just raise $p$ to $m$ at fixed bundle price. The latter region has width at most $h(t)-t+m-l(t)=O(g)$ by $F(m+)\le F(t)$. Here $C_j-m>r$ by the height margin, so the preceding fixed rise check applies. In the tilted region at $x>h(t)+d$ a new second unit requires $y\ge w_t(r)-d>r$ by comparison with the raised double plane. Hence (F.67) suffices. For smaller $x$ where a new second unit can arise, $x>A$ is local. The reverse second singletons are unavailable and the reverse $j$ bundle costs more than $t+r$, since $H_j(x)>F(m+)$ there. These first coordinates lie within $5g$ of $b$ by the estimates for the tilt in Theorem~\ref{F:nojumps}.

Against $x\in I$, $y<W$ cut $P_i$ from $h(x)$ to $t_0$ at fixed remaining prices. The original second upgrade here is $u_i(x)$ by (F.9) and (F.67), and the original first upgrade is below $A$ by a fixed margin, since the second singleton price is separated from $U$ by (F.1). The cut therefore preserves discount. The first supply proof there applies since $x+y<F(t)-2\eta$ and $y<w_t(r)-\eta$ wherever needed, and the fixed rise blocks the cut as well.

New first sales from zero under the tilt have $x<m$, $|x-b|\le 5g$, and $x+y\ge F(t)-O(g)$. As in Theorem~\ref{F:jointgap}, for $x+y>F(t)$ the reverse $j$ price is already at least $t$ by (F.59) at continuity levels. Otherwise make the same correction as in Theorem~\ref{F:nojumps} on (F.60), restricting the first-coordinate range to $|x-b|\le5g$. Its cost is still $O(sg^3)$ by (F.59), integration in the crossed price and (F.71). Any extra second award from this correction requires $t'>A$ and
\[
        r'\ge H_j(x)-b-O(g)\ge R+\gamma-O(\Delta+g)>y,
\]
where $y=R+O(\Delta+g)$ on the correction set. There is no bidder one change there since $t'\in J$ would give $t'+r'>F(m+)$. The old first sale excludes the reverse $i$ bundle, and (F.67) excludes its second singleton since $y<a$. This checks the correction including simultaneous changes.

Finally the fixed rises cost $O(sgZ)$. The integrated tilted cost is at most
\[
      (3m-2)(R^2+O(\Delta+g))Z+O((g\eta+g^2)Z)
\]
by the edge calculation there, using $r\le F(m+)-t$. The opposite gain is at least $(3t_0-2)(R^2-O(\Delta+\eta))Z$ by the singleton derivative. The error terms, including the correction, are $o(gZ)$. The positive difference $3(t_0-m)(U^2-o(1))Z$ gives a contradiction. This excludes the last subsequence.

\paragraph{From oscillation to measure.}
For this fixed $\xi$ there are $c_1,\delta>0$ such that at every $b\in D\cap(A,A+\delta)$ satisfying (F.71),
\[
       \Delta\ge c_1\Gamma(b)/(b-A).                            \tag{F.72}
\]
Otherwise a sequence excluded by the two comparisons would exist. If $D$ is empty near $A$ the conclusions hold directly.

Every point $u$ of $D$ sufficiently close to $A$ is within $12\Gamma(b)/\xi$ of a point $b$ as in (F.72). Indeed whenever (F.71) fails, move to a point within $12\Gamma$ with gap larger by a factor $1+\xi$. The bound on total distance to each new point follows by geometric summation. Because $\Gamma(v)=o(v-A)$, every step remains above $A$ and inside $(A,A+2(u-A))$ for sufficiently small starting distances. For example, at the first possible exit the step bound first puts the point below $A+3(u-A)$ and then the total distance estimate gives the sharper bound. Indefinite growth is impossible.

Take the open intervals of radii $10\Gamma(b)$ centered at these points $b$ obtained from $u<A+s$. Select disjoint intervals so every original interval meets a selected one of at least half its radius, by the usual decreasing dyadic size selection. Thus a fixed enlargement of the selected intervals covers $D\cap(A,A+s)$. The centers can be taken below $A+3s/2$ by the same distance bound for small $s$. The original intervals then lie in $(A,A+2s)$, and on the enlarged intervals $t-A$ is comparable to $b-A$ by sublinearity. The integral on the left of (F.70) is consequently bounded by a constant times the sum of $\Gamma(b)/(b-A)$ on the selected family. By (F.72) this is bounded by a constant times the sum of the two variations, with a possible factor two for shared endpoints. This proves (F.70).

Under either derivative condition in the statement, $\Delta=o(g/s)$ uniformly for the intervals in (F.71) by integration. Thus (F.72) and the covering procedure preclude positive gaps near $A$. Here $D$ detects all local disagreements. For example $q_i(t)>t$ implies $q_i(v)>t$ at some $v<t$ by left continuity, forcing $q_j(t)\le v$ by inversion, using nearby regular pairs and monotonicity. Finally inversion implies the two first-order estimates from $\Gamma(t)=o(t-A)$, by applying $q_\nu(v)\ge A+(1-\epsilon)(v-A)$ in reverse and letting $\epsilon\downarrow0$. It gives local identity in exactly the same way when $\Gamma$ vanishes.
\end{proof}

\subsection{Where the pure bundle price can fall above the reserve}\label{F:s64}

Use the pure problem and its optimal value $V$ as in Theorem~\ref{F:axisatom}. In the next result the discount hypothesis is only on the pure solutions in the indicated interval. In particular it requires no positive width of an actual pure strip there.

\begin{ftheorem}\label{F:bundleatom}
Let $I\subset (A,1)$ be an open interval where a discounted deterministic pure maximizer exists at almost every level. Write $(P(t),B(t),C(t))$ for its left continuous version. If $C$ is not nondecreasing, some $a\in I$ satisfies
\[
 C_+<C_-,\qquad B_+< B_-,\qquad k_+\ge P_-,\qquad V(a+)<V(a),
\]
where $-$ denotes the value at $a$ and $+$ the right limit, and $k=C-B$. At each such drop, at least one of the following holds.
\begin{enumerate}
\item $|\{p=a,\ f_->0\}|>0$, with $f_-$ the utility of the pure menu at $a$.
\item The closed support of the law of $(x,y,p,D,S)$ contains a point with
\[
            S=p=a,\qquad P_-<x\le P_+,\qquad y\le B_+,\qquad x+y\le C_+ .
\]
This requires $P_-<a-e$ for the uniform margin $e$ in Theorem~\ref{F:horfloor}. It also requires $a\ge q+\beta$ for the high-report bundle margin in Section~\ref{F:s2}.
\end{enumerate}
Consequently if the opposite first price has no atoms in $I$, and either $P(t)\ge t-e$ throughout $I$ or $I\subset(A,q+\beta)$, the pure bundle price is nondecreasing on $I$.
\end{ftheorem}
\begin{proof}
A discounted pure optimum is unique among discounted deterministic choices by Theorem 151 of Atashbar (2026a). Limits from the left exist by compactness and nesting as in Theorem~\ref{F:fullaxis}. They give such an optimum everywhere inside $I$ and $V$ is left continuous there. We have $P(t)\ge q_i(t)>A$, since a discounted menu gives the first good for $x>P(t)$. In fact $P(t)=q_i(t)$ since cutting a strict excess at fixed bundle price only adds first awards above the prohibition and gives positive gain. If necessary along the cut, cap the bundle price at the new sum of the singleton prices. On that separate part the gain rate is $2P-1>0$.

The right limits also exist. Indeed $P,k,V$ have right limits by monotonicity. For fixed $P,k$ the discounted revenue at $(P,c-k,c)$ has derivative in $c$ equal to
\[
              2(G(k)-c)-\tfrac32(P-A)^2.
\]
The price $C$ lies on the weakly decreasing side of this quadratic, since raising $B,C$ together does not increase first demand, and $B\le A$ by Corollary~\ref{F:axisterminal} and its proof. Thus these three limits determine $C$ uniquely, by continuity, and then also $B$. The right limiting menu is feasible for the pure problem at $a$ and earns $V(a+)$. Hence at a negative jump of $C$, the strict loss in $V$ follows from uniqueness among discounts. Monotonicity of $k$ gives $B_+<B_-$.

Whenever $u<v$ in $I$ and $k(v)<P(u)$, we have $C(v)\ge C(u)$. Use the first singleton tilt in Theorem~\ref{F:fullaxis} directly in the pure problem. Under a strict decrease every new first sale would have $x>k(v)$ and $x+y>C(v)$, which implies an old first sale at $v$, hence safety by nesting. There is no second prohibition. This gives $k_+\ge P_-$ at a negative jump.

We verify that a decrease must contain a negative jump. If $C(u)>C(v)$ for $u<v$ and there is no negative jump on $[u,v)$, for every $w$ strictly between these values let $s(w)$ be the infimum of the levels in $[u,v]$ with $C<w$. Left continuity at $v$ and the right limit at $u$ give $u<s(w)<v$. By left continuity, the right limit and absence of a negative jump we have $C(s(w))=C(s(w)+)=w$. Discard the countably many $w$ attained at a right jump of $k$. For every remaining $w$ one must have $k(s(w))=P(s(w))$, since otherwise the preceding tilt comparison excludes levels with $C<w$ immediately to the right. At separation the pure second price is $1/2$ by optimizing it independently. Thus $w=k(s(w))+1/2$. This is impossible for two different such $w$, since $s$ is nonincreasing and $k$ is nondecreasing.

Finally fix a negative jump at $a$. Every support point with $p=S\le a$ satisfies $x\le P_+, y\le B_+, x+y\le C_+$. Indeed at regular $t>a$, $0<r<1/3$, the reverse bundle wins strictly at that point, so the actual forward utility must vanish there by the support test in Theorem~\ref{F:axisatom}. For passage to the limit one may use $t\downarrow a$ through regular levels, with $r\downarrow0$ first at each level. In case of a tie between a premium and a separate pure optimum at $t$, the trace might select the premium. By Theorem 151 of Atashbar (2026a), however, each of the three prices of the tied premium is no higher than that of the separate optimum. Thus the no-sale region of every trace limit is contained in that of the discounted pure menu. The inequalities follow by passing through regular $t$ to the right limit.

Suppose the second alternative fails. For any support point with $S=p<a$, we have $x\le P_-$ by the definition of $q_i(a)$, and the same inequality holds at equality by the failure assumed. Consequently $f_-=0$ at all support points with $S=p\le a$, using $B_+<B_-$ and $C_+<C_-$. Take $\delta>0$ small enough that $(f_--\delta)_+$ still earns strictly more than $V(a+)$. By compactness, for some $h_0,\eta>0$ with $\eta<1/3$, reverse bundle victories on $a<t<a+h_0$, $0<r<\eta$ require $f_-<\delta$ almost everywhere. Otherwise a convergent sequence of support points would have $S\le a$, $S-p=0$ and $f_-\ge\delta$.

Install $(f_--\delta)_+$ at $a<t<a+h$, $0<r<\eta$, with $0<h<h_0$. As in Theorem~\ref{F:axisatom}, charge a reverse fee $h$ wherever $f_->0$ and $a\le p<a+h$. The fee only removes sales. Reverse bundles are excluded at new purchases by the compactness test, reverse second singletons by $r<1/3$, and reverse first singletons by the fee or the prohibition at $a$. The old forward revenue is at most $V(a+)$ since the pure prohibition is necessary. The gain is bounded below by a positive constant times $h$, whereas the cost is at most $5h|\{f_->0,\ a\le p<a+h\}|$. Letting $h\downarrow0$ proves the first alternative. At a point in the second alternative $x>P_->A$, so the two bundle margins pass to that point and give the asserted restrictions.
\end{proof}

\subsection{A restriction at the upper end of a terminal interval}\label{F:s65}

The comparison here allows premiums in the interior. It uses the translation in Theorem 257 of Atashbar (2026a) at the upper edge of the rival's report square. In particular, it is unnecessary to identify the pure problem at one with a limit taken along that edge.

\begin{ftheorem}\label{F:endvalue}
Fix one orientation. Put $K=K_i^{\rm pure}(1)$, and take $e$ from Theorem~\ref{F:horfloor}. Use the reverse menu $(p,D,S)$ and let $m(r)$ be the area of reports $(x,y)$ at which the reverse buyer does not take the first good in the limit $t\uparrow1$ at fixed $r$. Then
\[
                  \int_0^1m(r)\,dr\ge\tfrac16\min(e,1-K)^2 .
\]
Take any measurable family of deterministic maximizers of the corresponding limiting response problems of Theorem 257 of Atashbar (2026a). Denote its prices by $(P,B,C)$ at $r$, write $a=1-P$, and let $s_X(r)$ be its first sale probability. Define $D_*(r)$ as follows. For discounts, with $d=P+B-C\ge0$, put
\[
 D_*=-a^2-\tfrac32ad^2-\tfrac12d^3+(3B-2)(ad+d^2/2).
\]
For premiums, with $s=C-P-B>0$, put
\[
 D_*=s\big[(2-3s/2)B-1+s-s^2/2\big]
            -(a-s)(a-s+3Bs+3s^2/2).
\]
In both formulas subtract also $(1/2-\max(B,C-P))_+^2$. Then
\[
        0\le\int_0^1(m-s_X)\,dr\le\int_0^1 D_*\,dr .
\]
If $K<1$, every such family has at least one of the following two events on a set of positive length.
\begin{enumerate}
\item A strict discount with $B>A$ and $0<d\le 3B-2$.
\item A premium with $B\ge(1-s+s^2/2)/(2-3s/2)$.
\end{enumerate}
When $K<1$ but $D_*\le0$ almost everywhere, one must have $m=s_X$ almost everywhere. If neither event occurs with strict inequality on positive length, on almost the entire interval $0<r<e/2$ the first event then occurs with $P=1$, $d=3B-2\ge1-K$.

If both events are null for one family then $m=0$ almost everywhere. Every pure maximizer at one sells only the second good at price $1/2$, and $K_i^v(1)=1$ for every $0<v<1$.
\end{ftheorem}

\begin{proof}
Take a deterministic pure maximizer at one. Its second price is at most $A$ by the proof of Corollary~\ref{F:axisterminal}. Thus on $x>K$, $y>A$ it gives the first good, since $x+y>C$ and $x>C-B$. The pure prohibition implies $p=1$ there. For such a reverse menu, the length in $r$ on which the limiting buyer does not take the first item is at least $S-1$ by the table before Theorem 257 of Atashbar (2026a). On $x>1-e$ this is at least $x+e-1$ by Theorem~\ref{F:horfloor}. Integration over $x>\max(K,1-e)$, $y>A$ gives the claimed bound, using $eh-h^2/2\ge h^2/2$ for $h=\min(e,1-K)$.

Write $V(r)$ for the maximum conditional responding revenue at the edge and $W(r)$ for its value if the first good is prohibited everywhere. Theorem 257 of Atashbar (2026a) with the entire square as the extra prohibition gives
\[
          \int_0^1 m(r)\,dr\le\int_0^1(V(r)-W(r))\,dr.
\]
In the chosen response, $y>z=\max(B,C-P)$ forces a second award at every first value off ties. Thus $W\ge z(1-z)+(1/2-z)_+^2$ by selling only the second item at $\max(z,1/2)$. Direct subtraction gives
\[
     V-s_X-z(1-z)-(1/2-z)_+^2=D_* .
\]
For a discount this is the calculation in Theorem 237 of Atashbar (2026a). For a premium the first singleton, second singleton and bundle areas are respectively
\[
 a(B+s)-s^2/2,\qquad (1-B)(P+s)-s^2/2,\qquad(a-s)(1-B-s).
\]
Multiplying by prices, subtracting the first and third areas and the second-only revenue bound gives the stated expression. Since $s_X\le m$ by capacity, this proves the integral test.

For a discount with $d>0$, positivity requires $3B-2>d$ since replacing $3B-2$ by $d$ gives at most $-a^2-ad^2/2$. At separation positivity is impossible. For a premium $a\ge s$ by canonicity, giving the other necessary inequality.

If $D_*\le0$ almost everywhere the integral test forces $m=s_X$ and $D_*=0$ almost everywhere. Every available first unit is therefore used by the selected response almost everywhere. In a discount, equality requires either $d=0$ and $P=1$, or $0<d\le 3B-2$. In a premium it requires the second inequality and, if this is equality, $a=s$. The first case at separation makes no first sales. Thus if both events are null almost everywhere, $m=0$ almost everywhere as well.

Suppose $K<1$ and $D_*\le0$ almost everywhere. For $x>K$ and $y>1-e/2$ we have $p=1$ and $S\ge y+e>1+e/2$, so the first item is available and used for almost every $r<e/2$. Taking $y$ to one in the first-demand threshold of the selected response gives $C-B\le K$. If the two event inequalities are nowhere strict up to null sets, a premium here would require $a=s$, contradicting $C-B<1$. The equality case for the discount forces $P=1$ and $d=3B-2\ge1-K$.

Finally if $m=0$ almost everywhere, then on $x>1-e$ one has $p<1$ almost everywhere by $S>1$ and the edge table. This gives $K_i^v(1)=1$ for every $v<1$ as stated. At one the pure prohibition covers this entire strip off a null set. Own-coordinate monotonicity then excludes all first sales almost everywhere. The unrestricted single-good optimum for the second good has the unique threshold $1/2$ up to ties, by the one-dimensional uniform revenue identity.
\end{proof}

\begin{fcorollary}\label{F:edgerigid}
Suppose $K<1$ and neither event in Theorem~\ref{F:endvalue} occurs with strict inequality on positive length. Then for some constant $3e\le\kappa\le K$ the chosen response has
\[
        (P,B,C)=(1,1-\kappa/3,1+2\kappa/3)
                   \qquad\text{almost everywhere on }0<r<e/2 .
\]
In this case $G(K(a))\le1$ in the notation of Theorem~\ref{F:paircap}, and
\[
               \lim_{r\downarrow0}\es_{\{S-p<r\}}y
                    =1-\kappa/3>A.
\]
\end{fcorollary}
\begin{proof}
The absence of both strict inequalities forces $D_*\le0$ by the formulas. Thus $m=s_X$ and the prices on $0<r<e/2$ have the displayed form with possibly variable $\kappa=C-B\le K$. Throughout $y>1-e/2$ we have $S-p>e/2$ almost everywhere by Theorem~\ref{F:horfloor}. On this rectangle the available first supply for $0<r<e/2$ is precisely $\mathbf1_{\{p=1\}}$. Indeed an opposing first singleton at the limit is profitable just when $p<1$ and no rival second purchase is made. Since the response uses exactly this supply, its threshold $\max(\kappa,C-y)$ agrees almost everywhere in $y$ for any two regular $r$ in the interval. Letting $y\uparrow1$ proves that $\kappa$ is constant.

In the integral comparison $W$ must equal its lower bound almost everywhere. At the edge, second supply is forbidden just where $S-p<r$, off ties. Consequently $W$ is the single-good uniform revenue with a lower bound $\es_{\{S-p<r\}} y$ on the posted price. In fact when no first unit may be sold the utility depends on the second value alone, and monotonicity prevents every sale below that bound. Maximizing over the remaining thresholds gives the claim, also for lotteries by the one-dimensional revenue identity. Since $W=B(1-B)$ with $B>A$, that lower bound equals $B$ for almost every $0<r<e/2$. This proves the limit. On its defining sets with $y>A$ we have $y+e\le S<1+r$, giving $B\le1-e$ and $\kappa\ge3e$. By Theorem~\ref{F:paircap}, $S\ge G(K(a))$ at $y>A$, proving the final price restriction.
\end{proof}

\subsection{When a zero second upgrade is excluded}\label{F:s66}

\begin{fcorollary}\label{F:zerobar}
For every orientation the following bound holds almost everywhere.
\[
        t>A\quad\Longrightarrow\quad
        C_i(t,r)\ge A+\min(U_i,15/32).
\]
In Theorem~\ref{F:bundleatom}, the second alternative is impossible if the reverse label's limiting height for this physical first good is at least $1/3$. In Corollary~\ref{F:edgerigid}, the reverse label's limiting height with the second good listed first must be at most $1/3$.
\end{fcorollary}
\begin{proof}
If the bundle price is below $A+15/32$, the product bound gives $P+B\ge2/\sqrt3>A+15/32$, so the menu is discounted. Lemma~\ref{lem:discountlow} gives $B\ge15/32$. Consequently $C-B<A$ and (F.5) on local levels decreasing to $A$ gives $C\ge A+U_i$. This proves the bound. It passes to support points with first report strictly above $A$. A point in the second alternative of Theorem~\ref{F:bundleatom} has $x>P_->A$ and $S<1$. The limit in Corollary~\ref{F:edgerigid} requires $y>A$ and $S<1+r$ for arbitrarily small $r>0$. The two implications follow by choosing the corresponding physical coordinate.
\end{proof}

\subsection{Strict separation of the common upgrade from the diagonal}\label{F:s67}

Write $K_+(v)=K(v+)$ for $M\le v<a$ and $K_+(a)=K(a)$. The strict comparison uses the cost of suppressing a first singleton. For a discount we adjust the suppression on the bundle region. For a premium the expensive changes in opposite bidder orders cannot both be concentrated at high second prices.

\begin{ftheorem}\label{F:strictdiag}
There exists $\sigma>0$ such that
\[
            K_+(v)\le v-\sigma \qquad (M\le v\le a).
\]
Consequently in every orientation $p<a$ implies $x\le p-\sigma$ almost everywhere, after reducing $\sigma$ if necessary. In particular $K(a)<(4-\sqrt6)/3$.
\end{ftheorem}

\begin{proof}
The weak bound is Theorem~\ref{F:diagK} and $K(M+)=L<M$. Suppose $K_+(v)=v$ for some $M<v\le a$. Then
\[
   1/3<v\le K(a)\le(4-\sqrt6)/3<517/1000,\qquad
   d_*=G(K(a))\ge G(v)\ge2v
\]
by $a\le G(K(a))-K(a)$ and monotonicity of $G(k)-k$.

\paragraph{The forward comparison.}
Take $z<v$ approaching $v$ from below and $b>v$ approaching $v$ from above with $b<a$, using $b=v$ when $v=a$. Thus $K(b)>z$ and $K(b)\le b$. Put $h=b-z$ and fix $0<\delta<v-1/3$. On
\[
       t<b,\qquad r<v-\delta,\qquad K(t)>z
\]
use the menu of Lemma~\ref{F:numcap} at $(z,K(r))$. The gain is bounded below by
\[
 (R_\delta(v)+o(1))\,N,\qquad
 N=\int_z^b (K(w)-z)_+\,dw>0,
\]
where $\rho(r)=L$ for $r<1/3$ and $\rho(r)=r$ otherwise, and with $c$ from Lemma~\ref{F:numcap},
\[
 R_\delta(v)=v\int_0^{v-\delta}
       [2-3\min(A,c(v,\rho(r))-v)]\,dr .
\]
Indeed integrate (F.66) between $z$ and $K(t)$ and use $K(r)\le\rho(r)$, the monotonicity of $c$ in its second argument and uniform continuity on this compact range. Left continuity gives $N>0$, including if $b=a$.

As in Theorem~\ref{F:diagK}, the new singletons cost at least $a$ and the bundle costs at least $G(z)>t+r$ for small $h$. An original competing bundle would require $S<t+r<d_*$, hence $x,y<a$ and $x+y<t+r$ by Corollary~\ref{F:purecut}. The new menu sells nothing there. A competing second singleton has $D<r$ and therefore $y\le K(r)$, precluding a new second award. A first conflict can only occur at
\[
                    x>z,\qquad p<b,\qquad y>A.
\]
Here $x\le K(b)\le b$, $D>A$ and $p\ge x$ by (F.67). We suppress the competing first award at precisely these reverse reports, using three different changes. Each has size $H=b-p\le h$.

\paragraph{Discounted reverse menus.}
At a discount write $u=S-p$, $j=S-D$ and $W=\min((D-A)_+,D-u)$. The reverse customer has values $(l,m)$. Keep the no-first branch $(m-D)_+$ and lower the first branch $l-p+(m-u)_+$ by $H$. If $W>H$ also offer the first branch with deduction $H(l-j)/W$ instead, taking the maximum of all branches. This is the tilted joint rise of Theorem~\ref{F:strictlow}. Its first slopes are legal, and for $l\le j$ the extra branch is dominated by the no-first branch. For $l>j$ the deduction is $H\min(1,(l-j)/W)$. Thus neither award increases, since $u\le D$. At $l\ge p$ the full deduction is made. On the changed forward reports $m=r<D$ and $l+m=t+r<d_*\le S$ at these reverse menus, so no first purchase remains.

The revenue cost is at most
\[
 H\left(2p-1+\tfrac32\left[\int_0^1 (D-A-Ws)^2\,ds-(u-A)^2\right]\right)+O(H^2).
\]
For detail, without the tilt the rate is $2p-1+3[(D-A)^2-(u-A)^2]/2$ by the discounted polynomial. With the tilt the removed part of the utility loss, in units of $H$, is obtained by averaging the strips $j<l<j+Ws$ in the old first cell over $0<s<1$. Each strip has area $Ws(1-D)+(Ws)^2/2$ and top length $Ws$, with no right contact. This gives the displayed correction by (F.4). The loss computed in the old cell differs in the interior by at most $H$ on a strip of horizontal width $H$ at each height. On the edges using the old cell gives an upper bound for the loss. If $W\le H$ the omitted correction is $O(H^2)$ in revenue. All errors are uniform.
For $u\le A$ the bracket is at most $(D-A)^2/3$. For $u>A$, writing $d=D-A$, $e=u-A$, it equals $(d^2+de-2e^2)/3\le3d^2/8$. Thus the rate is at most $2v-1+1/16+O(h)$.

\paragraph{Premium reverse menus.}
First try the joint rise of $p,S$ by $H$. This removes first awards and suppresses them on the required forward reports. For premium size $s=S-p-D>0$ the cost rate at an intermediate first price $p'$ is
\[
                 2p'-1-(3D-2)s-3s^2/2\le2b-1 .
\]
This follows from the premium polynomial, or from (F.4) on the first cell. For small $h$ the first upgrade stays below one since $b+s\le b+1-D<1$. The only possible new second award is a second singleton replacing a first singleton. Where this conflicts on a positive area we call the reverse menu exceptional and use instead the common fee $H$ on all nonempty purchases. The fee adds no awards and has cost at most $H(3vD-1+O(h))$ by the fee estimate in Theorem~\ref{F:diagK}. The classification is measurable by integration. At any exceptional menu there is a positive area of witnesses $(l,m)$ with
\[
         l>p,\quad m>D,\quad m-l>D-b,\quad B_i(l,m)<y .
\]
Indeed the old first sale excludes a competing bundle and the new second singleton must beat the raised first option. These witnesses have $m>A$, hence their opposing menus were unchanged in the forward comparison. On the changed forward reports there is no new second award from the reverse change. This completes the feasibility check.

\paragraph{Pairing the exceptional menus.}
Perform the comparison for each label separately. At a fixed crossed level $z<w<b$ the reverse menus paying a cost have $x>z$, $p<w$, and thus lie in $I_w\times(A,1)$, with $I_w=(z,K(w))$ interpreted as empty for $K(w)\le z$. Write $E_i$ for the exceptional subset in each comparison at this level. A pair in $E_1\times E_2$ cannot satisfy
\[
                 y_1<D_2-h,\qquad y_2<D_1-h .
\]
Indeed take the two witnesses $(l_i,m_i)$ in the preceding paragraph. At the matched witness profile the buyer of values $(l_1,m_1)$ faces a second price below $y_2$ and a first price at least $z$ by (F.67), since $l_2>p_2>z$ and $z<a$. Thus its second option is positive and beats the first singleton by $m_1-l_1>D_1-b>y_2-z$. The same argument for the other buyer forces two second awards on a product of positive areas, impossible.

For $|I_w|>0$ let $n_i=|E_i|/|I_w|\le1/3$. Integrating the two disjoint inequalities over pairs gives
\[
     \sum_i\int_{E_i} (1-D_i)\ge
                 |I_w|\,[n_1n_2-h(n_1+n_2)] .
\]
Indeed for each point in $E_i$ the part of $E_j$ with $y_j<D_i-h$ has area at least $|E_j|-|I_w|(1-D_i+h)$. Sum the two directed volumes and bound by $|E_1||E_2|$.
Put $c_0=(2v-1+1/16)_+$. Spreading each cost bound uniformly over $p<w<b$, the total cost at level $w$ is therefore at most $|I_w|$ times
\[
   2c_0/3+(3v-1-c_0)(n_1+n_2)-3v n_1n_2+O(h)
                \le (3v-1+c_0)/3+O(h).
\]
The bilinear expression takes its maximum at a corner of $[0,1/3]^2$, and $0\le 3v-1-c_0\le v$. Integrating gives the same bound multiplied by $N$. Optimality in the two comparisons, followed by $h\downarrow0$ and $\delta\downarrow0$, requires
\[
                       2R_0(v)\le(3v-1+c_0)/3 .
\]

\paragraph{The numerical contradiction.}
For $r<1/3$ the second price used in (F.66) at first upgrade $v$ and second upgrade $K(r)=L$ is $G(v)-v$. On $1/3\le r\le v$ an upper bound on that price is $b_1=\sqrt{2/3+2v^2}-v$. On $37/100\le r\le v$ this upper bound can be reduced by $5(v^2-r^2)/12$, since $37/100>G(v)-A$ and the two square roots in the difference sum to less than $12/5$.

Partition $[1/3,517/1000]$ at $43/100$, $15/32$ and $1/2$. On these four intervals use respectively $d=610,590,583,581$ divided by $1000$ as upper bounds for $b_1$, by monotonicity and squaring at the left endpoints. On the first two put $J=0$ and on the last two put $J=\int_{37/100}^v5(v^2-r^2)/4\,dr$. Then a lower bound for the difference of the two sides is
\[
  2v\left[\frac{2-3(G(v)-v)}3+(v-1/3)(2-3d)+J\right]
                  -(3v-1+c_0)/3 .
\]
On each interval the polynomial has positive second derivative, negative derivative at the right endpoint and value there greater than $1/1000$, by substitution. This contradicts optimality.

The right version of a nondecreasing function is upper semicontinuous, with the given endpoint convention here. Thus $v-K_+(v)$ has strictly positive minimum on $[M,a]$. For $M\le p<a$ let regular levels decrease to $p$ in $x\le K(t)$ on $p<t$. For $p<M$, $x\le L$ while $p\ge1/3$, giving the uniform assertion. Finally $K(a)<a\le G(K(a))-K(a)$ proves the strict numerical bound.
\end{proof}

\subsection{A confinement test below one}\label{F:s68}

Let $R=15/32$. For each choice of bidder and first physical item, write $K_f^{\rm pure}$ for the nondecreasing first upgrade from Theorem~\ref{F:fullaxis}. We will use the following test even when the two physical items have different price schedules.

\begin{flemma}\label{F:smallconfine}
Fix $R\le v\le1/2$. Suppose that $K_f^{\rm pure}(v+)\ge v$ for all four orders. If $v=1/2$, suppose also that in every order
\[
             \lim_{s\downarrow v}\es_{p<s,\ D>A}x\ \ge v .
\]
Then almost everywhere,
\[
       C_i(t,r)<969/1000\quad\Longrightarrow\quad
               t,r\le v,\qquad P_i(t,r),B_i(t,r)\le A.
\]
\end{flemma}
\begin{proof}
The pure bundle at regular levels $s<A$ is at least $G(K_f^{\rm pure}(s))$ by the joint price derivative in Theorem~\ref{F:pureclip}. By Corollary~\ref{F:purelimitcap}, $A+U_0\ge G(v)\ge G(R)>969/1000$. In the notation of Lemma~\ref{F:priceconfine} we have $u=\min(U_0,R)$ by Theorem~\ref{F:diagK} and $K(w)=L$ below $M$. Hence $Z=A+u>969/1000$. That lemma gives $t,r,P,B\le A$ at the menus in question.

Suppose $t>v$. Use regular $s<t$ tending to $v$ from above. Use only reverse pressures $p<s$, $D>A$. For $v<1/2$ choose $s<1/2$, so the second condition is automatic by the product bound. The reverse buyer therefore receives the first item. If $y\le A$, the global horizontal comparison in the other order forces $x+y>A+U_0$ just as in Lemma~\ref{F:low}. In detail, the reserve gives $x\le A$, and $D>A$ requires a positive area of witnesses at a second report above $A$ with bundle price below $x+y$ and second upgrade below $y\le A$. Apply (F.5) to the witnesses in this order. Thus on the restricted pressure set either $y>A\ge B$ or $x+y>A+U_0>C$. In both cases $x>C-B$ would force the first good in the forward menu, since $x+y>C$. This yields $C-B\ge\es_{p<s,\ D>A}x$.

The pure first upgrade is at most $\max(L,q_i(s))$ by comparison with the feasible menu at this latter upgrade and strict decrease of $W$, as in Corollary~\ref{F:pressureeq}. Since $C-B\ge L$, we obtain $k=C-B\ge v$ in the limit, using the additional hypothesis at $v=1/2$. The menu is strictly discounted by $C<2/\sqrt3$. The gain rate from a common fee on positive purchases is
\[
  2(G(k)-C)-\tfrac32(P-A)^2+3(A-P)(C-P)>0 ,
\]
using $C>A$ and $P\le A$. This fee only removes purchases, a contradiction. Interchange the goods for $r$.
\end{proof}

\subsection{The first possible loss of the price margin}\label{F:s69}

Fix $X$ as the high physical coordinate. For $i$ in either order put
\[
 E_i(s)=\es_{t>A,\ B_i(t,r)<s} r,\qquad
 U=\min(U_1,U_2),\qquad R=15/32 .
\]
Here $E_i(s+)$ is the decreasing limit from above. We use $Y$ first in the pure response to this pressure.

\begin{ftheorem}\label{F:firsthighloss}
Suppose $a\le U$. Let $a\le v\le\min(U,1/2)$ and assume $E_i(s)\le s$ for $a<s<v$ in both orders.
\begin{enumerate}
\item On $t\le A$ one has $B_i(t,r)\ge v$ almost everywhere. On $M<s<v$ the two pure $Y$ menus coincide, with prices
\[
        A,\quad G(K_Y(s))-K_Y(s),\quad G(K_Y(s)),\qquad
        K_Y(s)=E_1(s)=E_2(s)\le s .
\]
\item If $d_4\ge v+R$ then $K_Y(v-)<v$. In particular, at a first loss of strict separation $\max_i E_i(v+)\ge v$, there must be an upward jump of at least one of the two high-report pressure functions. This applies whenever $K(a)\ge17/40$ since $G(17/40)>1/2+R$.
\end{enumerate}
\end{ftheorem}

\begin{proof}
On $s<a$ the inequalities $E_i(s)\le s$ follow from (F.67). Suppose a regular menu at $t\le A$ has $B_i<v$. Then $P_i>A$ by the product test, and $t+r>A+U_j$ by the argument of Lemma~\ref{F:low}. Choose a closed interval of positive length inside $(B_i,v)$. At reverse reports $(x,y)$ with $x>A$ sufficiently close to $A$ and $y$ in this interval, (F.6) and (F.9) give
\[
              p=q_j(x),\qquad
              S\le q_j(x)+\max\{u_j(x),E_i(y)\}.
\]
Indeed $x+y<A+U_i$ by a fixed margin, so the term $J$ vanishes. This upper bound tends uniformly from above to at most $A+U_j$ since $E_i(y)\le y<v\le U_j$. Thus $S<t+r$, while $p>A\ge t$. The reverse buyer must get $Y$. The forward buyer must also get $Y$ since $x<P_i$ and $y>B_i$, impossible.

Consequently on $M<s<v$ every prohibition for the first good in the pure $Y$ problem has other coordinate above $A$. The proof of Lemma~\ref{F:fundsquare} gives the stated menus. In detail, the upgrade must be at least $E_i(s)$ since the other price is at most $A$, and the response with upgrade $E_i(s)>L$ is feasible. The cheaper-singleton comparison in that lemma applies to the two orders because neither pressure set meets the square below $A$. The equal prices identify the equal upgrades by strict monotonicity. These identities pass to left limits of the pressure functions.

For part 2, if $v=a$ use Theorem~\ref{F:strictdiag} directly. Otherwise suppose $K_Y(v-)=v$. Apply its comparison in the $Y$ order with $b=v$, $z\uparrow v$ and second report restricted to $0<r<R-\delta$, where now $r$ denotes the value for $X$ and $0<\delta<R-37/100$. We give the details that allow this application beyond the common square.

A reverse first singleton priced below $t<v$ requires $y>A$ in this order by part 1, so its other price exceeds $A$ and it forces the first award. A reverse second singleton priced below $r<a$ similarly requires $x>A$ and forces the second award. Thus the revenue bound of Lemma~\ref{F:numcap} applies with upgrades $K_Y(t),K(r)$ whenever $K_Y(t)>z$, by exactly its two prohibition tests and premium bound. Both upgrades are at most $1/2$. The replacement prices with upgrades $z,K(r)$ are at least $G(1/2)-1/2>1/2\ge a$. A competing bundle would require $S<t+r<v+R-\delta\le d_4-\delta$. By Corollary~\ref{F:purecut} its reports are both below $a$, with sum below $t+r$. The replacement bundle costs at least $G(z)>t+r$ for late $z$, since $G(v)\ge v+1/2$. This checks the bundle test.

In the premium witness comparison the lower bound on the first singleton used at the paired witness reports still holds. Indeed part 1 and $E_i(s)\le s$ for $s<v$ imply $p(x,y)\ge\min(x,v)$ by countable approximation in the new physical order. This replaces (F.67) when $z>a$. Thus all reverse changes and cost estimates of Theorem~\ref{F:strictdiag} apply with $I_w=(z,K_Y(w))$ for $z<w<v$. As there the integrated weight is strictly positive by the supposed left limit.

Sending $z\uparrow v$ and then $\delta\downarrow0$, optimality implies
\[
 2v\int_0^R [2-3\min(A,c(v,\rho(r))-v)]\,dr
         \le (3v-1+2v-1+1/16)/3 ,
\]
with $\rho$ as in Theorem~\ref{F:strictdiag}. Its square-root comparison on $37/100\le r\le R$ gives the following lower bound for the difference of the two sides, since $\sqrt{2/3+2v^2}-v\le583/1000$ on $[R,1/2]$.
\[
 2v\left[\frac{2-3(G(v)-v)}3+
 (R-1/3)(2-3\cdot583/1000)+
 \frac54\int_{37/100}^R(v^2-r^2)\,dr\right]
           -(5v-2+1/16)/3.
\]
This cubic has positive second derivative on the interval, negative derivative at $1/2$ and value greater than $1/1000$ there. This is impossible.
\end{proof}

\subsection{Ruling out the first loss below one half}\label{F:s70}

Use the notation of Theorem~\ref{F:firsthighloss}. The following argument includes a jump of the pressure function at the first possible loss. In the proof, reports and prices are written with $Y$ first. Thus the reverse prices at $(x,y)$ are $(p,D,S)$ with $p$ the price of $Y$. We index a forward pure problem by $f$, and use $Q_f(t)=\es_{p<t}x$ and $E_f^h(t)=\es_{p<t,\ y>A} x$. The two $E_f^h$ are precisely the two $E_i$ of the previous section, indexed by the corresponding response.

\begin{ftheorem}\label{F:nojumpbelow}
Let $a\le v\le U$ and $v<1/2$. Suppose $E_i(s)\le s$ in both orders for $a<s<v$. Then $\max_i E_i(v+)<v$.
\end{ftheorem}
\begin{proof}
Theorem~\ref{F:firsthighloss} gives $p\ge\min(x,v)$ almost everywhere, by adding (F.67) and taking a countable dense set of levels. Moreover $p\ge v$ at $y\le A$. For $v<t<1/2$, on the pressure set $p<t$ we have $x\le A$, $D>A$ by the product test, and
\[
                 y\le A\quad\Longrightarrow\quad x+y>A+U_f\ge A+v
\]
by Lemma~\ref{F:low}, where $U_f$ denotes the height in the original $X$ order of the forward label. In particular these central pressure points have $x>v$ and their menus are discounted by Corollary~\ref{cor:fullband}. The discount follows here from the high singleton price $D$ and the central rival report.

Let $d_f=Q_f(v+)$, $e_f=E_f^h(v+)$, and let $k_f,c_f$ be the right limits at $v$ of the pure first upgrade and bundle price. They exist by Theorems~\ref{F:fullaxis} and~\ref{F:purebundleorder}. We have
\[
              e_f\le k_f\le d_f,\qquad c_f\ge G(k_f).
\]
Indeed the high pressure forces the first inequality since the pure second price is at most $A$. The other two follow as in Lemma~\ref{F:low} and Corollary~\ref{F:other}, by the feasible upgrade $Q_f(t)$ and the joint price rise. These arguments apply at regular levels $v<t<1/2$ before passing to limits. In particular $d_f>L$ since $v>M$.

\paragraph{The cost of central pressure.}
For each order one has
\[
                     (c_f-G(k_f))^2/3\le (A-v)^2/32 .
\]
To prove this, take $b=v+h<1/2$. On $v<t<b$, $0<r<1/3$ replace the menu by $(A,G(k)-k,G(k))$ with
$k=\max(k_f,E_f^h(b))\to k_f$. The original problem here is pure since $t+r<5/6<q$, $D\ge1/3$ and hence no reverse bundle or second singleton is possible. The gain divided by $h$ tends to the left side by the revenue identity in Corollary~\ref{F:other}. Only central pressure with $x>k$ can conflict. There $p\ge v$, and on $p<b$ use the discounted suppression of Theorem~\ref{F:strictdiag} with $H=b-p$. This only removes awards. Its full deduction for first values above $p$ suffices since $S\ge q>t+r$. Its cost is at most $h(1/16+O(h))$ per changed menu by $v<1/2$. The central pressure occupies area at most $(A-v)^2/2$. This proves the bound.

\paragraph{Identifying the two limits.}
Suppose $\max_f e_f\ge v$. If both $d_f>v$, then for every regular $t$ sufficiently close above $v$ both $Q_f(t)>t$. Corollary~\ref{F:pressureeq} gives equal exact pure menus with first upgrades $Q_f(t)$ in both orders. Its proof gives $E_f^h(t)=Q_f(t)$ there as well. Thus both orders have $d_f=e_f=k_f=k>v$.

Otherwise take $f$ with $d_f\le v$. Then $k_f\le v$ and $c_f<A+v$ by the central cost bound, since
\[
       (A+15/32-G(14/25))^2/3>(A-15/32)^2/32 .
\]
Hence the exact formula of Lemma~\ref{F:low} applies near $v$ from above, giving $k_f=d_f$. The stronger hypothesis of Theorem~\ref{F:common} holds there since $k_f\le v\le U_f$ and $G(k_f)-k_f<A$. The other order $g$ has $k_g\ge k_f$. If $k_g>k_f$, write $z=A-k_f$, $w=A-k_g$. That theorem gives
\[
 A+v\le c_g,\qquad
 v\le \tfrac12+\tfrac34z^2-z/3,\qquad
 w\ge(\sqrt3-1)z/2 .
\]
Here the middle inequality follows from $v\le c_g-A\le\mu$ in its notation. Since $z\ge1/6$, convexity and the two endpoint values at $1/6$ and $3/10$ show $z>3/10$. Thus $k_g<14/25$, contradicting the same central cost bound. Therefore $k_g=k_f$. The common second price implies $c_g=c_f<A+v$, and Lemma~\ref{F:low} gives $d_g=k_g$ too. Consequently $d_f=d_g=v$.

\paragraph{A vanishing central set.}
In the case $d_f=v$ the area of $\{p<b,\ y\le A\}$ tends to zero as $b\downarrow v$, since $v<x\le Q_f(b)$. On $v<t<b$, $0<r<1/3$, install the pure candidate with upgrade $k'=\max(L,E_f^h(b))$. It suffices again to suppress central pressure by a fee $b-p$, costing $o(b-v)$. Thus $W(k')$ in the limit is at most $W(v)$, so $e_f=v$ by strict decrease of $W$. This finishes the identification.

\paragraph{The joint comparison.}
Write $k$ for the common limit $d_f=e_f=k_f\ge v$. When $k<v+1/16$ the stronger hypothesis of Theorem~\ref{F:common} holds just above $v$, since
\[
    (A-(G(k)-k))/2\ge(A-(G(15/32)-15/32))/2>1/16 .
\]
Thus all four pure upgrades at $v+$ are at least $k$. Indeed Theorem~\ref{F:common} gives equality of the second prices and the upgrade comparison with the exact order. In the case $k=v$ that order has $c_f<A+v$ near the limit, and in the case $k>v$ the exactness follows from Corollary~\ref{F:pressureeq}. Lemma~\ref{F:smallconfine} applies.

Use $z\uparrow k$, taking $z>v$ when $k>v$. Take $b\downarrow v$ from above so that $\max_f Q_f(b)\le k+o(k-z)$. For $w<v$ use $E_f^h(w)=K_Y(w)$ on $M<w<v$. Set
\[
 N=\int_{\min(z,v)}^b\left(\max_f Q_f(w)-z\right)_+\,dw .
\]
It is at least $(b-v)(k-z)>0$. Replacing $\max_f Q_f(w)$ by either $E_f^h(w)$ changes $N$ by $o(N)$, since below $v$ the pressures coincide for both labels, and above $v$ all four functions lie between $k$ and $k+o(k-z)$.

For each comparison change the forward menus with $t<b$, $E_f^h(t)>z$, and $0<r<r_0$, where
\[
 r_0=15/32\quad(k<v+1/16),\qquad r_0=9/25\quad(k\ge v+1/16).
\]
In the first case use the menu of Lemma~\ref{F:numcap} at $(z,K(r))$. Its discounted numerical calculation also holds up to $k\le 9/16+o(1)$, $l\le15/32$, since the bounds used there are $k,l\le A$ and $kl<1/3$. The original menus are discounted by Theorem~\ref{F:narrowprem} since $r<15/32$. As in Theorem~\ref{F:firsthighloss}, $p<t$ on $y>A$ and $D<r$ force the respective prohibitions, so the old revenue is at most $V(E_f^h(t),K(r))$. A reverse bundle would require $S<t+r<969/1000$ for sufficiently small $b-v$, hence $x,y\le v$ by Lemma~\ref{F:smallconfine}. The new singletons cost at least $1/2$ and the bundle costs at least $G(z)>2v$ for late $z$. In the second case no reverse bundle is possible since $b+9/25<q$ for small $b-v$. Use $(A,G(z)-z,G(z))$. Here $G(z)-A>9/25$ for late $z$ since $k\ge15/32+1/16$. Hence $D<r$ forces $y\le K(r)\le \max(L,r)$ and the new menu makes no second sale there. The original revenue is at most the pure optimum, at most $W(E_f^h(t))$, since $p<t$ implies $D>A$.

In both cases suppress reverse first awards on $x>z$, $p<b$. At central pressure points the cost is $o(N)$ by the common fee. Indeed $p\ge v$, and if $k=v$ the central points lie in $v<x\le v+o(k-z)$. If $k>v$ there are no such points for small $b-v$. To see this, pair one with opposite pressure at $x'>b$, $p'<b$. The central menu is discounted, so the buyer at $(x',y')$ takes the first item. The buyer at $(x,y)$ must also take it since $x>z>b>p'$ and $y\le A<D'$, impossible.

On the high set use the changes and exceptional pairs of Theorem~\ref{F:strictdiag}. The full deduction in the discounted change suffices since a high report with $x>z$ cannot have $S<t+r$ in the first case by Lemma~\ref{F:smallconfine} since $y>A>v$, and in the second case by the minimum bundle price. In both cases $p\ge\min(z,v)$, so the error in the pairing is bounded by $b-\min(z,v)=o(1)$. Indeed a witness has first value $l>p\ge\min(z,v)$ and the opposite witness price is at least $\min(z,v)$ by the initial price bound. At a crossed level $w$ use the common interval $(z,\max_f Q_f(w))$, interpreted as empty if reversed. The integrated two-label cost is at most
\[
           N\left[(5v-2+1/16)/3+o(1)\right] .
\]

If $k<v+1/16$, the gain divided by $N$ in each order is at least the integral on the left of the last comparison in Theorem~\ref{F:firsthighloss} for a single order, up to $o(1)$. In fact $c(u,l)-u$ decreases for $u\le A$ at fixed $l$ by the three formulas for $c$, so replacing the limiting first upgrade $k$ by $v$ only lowers the gain bound from (F.66). This contradicts the strict cubic inequality there. If $k\ge v+1/16$, the two gains divided by $N$ have lower limit at least
\[
       2(9/25)(v+1/16)\left[2-3(G(v+1/16)-v-1/16)\right].
\]
Subtracting $(5v-2+1/16)/3$ gives a cubic with negative first and second derivatives at $15/32$, negative third derivative and value $1047/204800$ at $1/2$. It is strictly positive on the entire interval. Both cases contradict optimality.
\end{proof}

\subsection{The price margin at one half}\label{F:s71}

\begin{ftheorem}\label{F:nojumphalf}
The conclusion of Theorem~\ref{F:nojumpbelow} holds also for $v=1/2$.
\end{ftheorem}
\begin{proof}
Keep the hypotheses and notation there, with $v=1/2$. The factor $3pD-1$ in the fee calculation now allows us to ignore one part of the pressure, even though prices $p$ just above $v$ no longer imply $D>A$.

\paragraph{Restricting the pressure.}
For every forward order $f$, including those with the other good listed first, put
\[
              Q_f^*(t)=\es_{p<t,\ D>A}x,
       \qquad d_f=Q_f^*(v+).
\]
For $b=v+h$ with small $h>0$, suppress pressure on $p<b$, $D\le A$ by charging the common fee $b-p$ on nonempty purchases. The product bound gives $p\ge v$, hence this costs $O(h^2)$ integrated over the reverse reports by the fee estimate of Theorem~\ref{F:diagK}. Indeed at an intermediate price $w\le b$ the cost rate is at most $3b(A+h)-1=O(h)$, and the fee is at most $h$. It only removes sales.

At $v<t<b$, $0<r<1/3$, the original problem is pure for $h$ small, since $b+1/3<q$. After the fee, new first sales need only avoid $p<t,D>A$ and the second good is free. All limits below use this common strip. A positive gain bounded below independently of $h$ on each such slice contradicts optimality, since it gives a gain of order $h$ against a cost of order $h^2$. This applies to the mixture of any two orders by first charging the fees in the two relabeled copies. We consistently designate the buyer facing the changed strip as the forward buyer, applying the permutations before taking the mixture. In each copy the fee changes only the reverse buyer's menu. Upon changing the summed forward utility we divide by two as in Theorem~\ref{F:common}.

Let $k_f,c_f,b_f=c_f-k_f$ denote the right limits of the pure upgrade, bundle price and second price as before. Write $e_f=E_f^h(v+)$ for the two orders with $Y$ first, using the superscript $h$ in $E_f^h$ to designate high reports as in Theorem~\ref{F:nojumpbelow}. In every order
\[
  c_f\ge G(k_f),\qquad
  W(k_f)-(c_f-G(k_f))^2\ge W(\max(L,d_f)).
\]
The second inequality follows by installing the pure candidate at $\max(L,Q_f^*(b))$ after the fee. In particular $k_f\le\max(L,d_f)$. We also have $e_f\le k_f$ for the two $Y$ orders. At central pressure in these two orders, $p<b$, $D>A$, $y\le A$ imply $x\le A$ by the reserve and $x+y>A+U_f\ge A+v$ by the high price comparison in Lemma~\ref{F:low}. The last comparison uses only $D>A$ at the central report. Thus $x>v$ there and the menu is discounted.

\paragraph{Pressure in the two orders with $Y$ first.}
Assume $\max_f e_f\ge v$ for these two orders. In any one with $d_f\le v$, the central pressure after the fee is contained in $v<x\le Q_f^*(b)$ and has area tending to zero. By Theorem~\ref{F:firsthighloss}, $p\ge v$ there. A further common fee of $b-p$ therefore costs $o(h)$ and leaves only the high pressure. The pure candidate at $\max(L,E_f^h(b))$ is now feasible, so
\[
      k_f=\max(L,e_f),\qquad c_f=G(k_f) .
\]
Here $e_f>L$ since $v>M$ and all pressure just below $v$ is high by Theorem~\ref{F:firsthighloss}.

If both $d_f>v$, then in both orders all the central pressure remaining after the first fee lies at $x\le b$ up to null sets. Otherwise pair an offending menu with a positive area of opposing pressure at $x'>b$, $p'<b$, $D'>A$. The first menu is discounted and the second faces a buyer with second value $y\le A$, so both give the first good. This contradicts capacity. Hence $e_f=d_f$ in each order. The revenue bounds above now imply $k_f=e_f$ and $c_f=G(k_f)$ for both.

In either case there exists an order $f$ with $k_f=e_f$, $c_f=G(k_f)$ and such that for every fixed $a'<A$ there is no restricted pressure at $y\le a'$ for sufficiently small $h$. Indeed in the second case central pressure has $x\le b$ and $x+y>A+v$. In the first case use the order with $d_f\le v$ and its additional fee.

\paragraph{Comparison with every other order.}
We claim $b_g=b_f$ for every order $g$. Otherwise use the cheaper second singleton paired with empty from Theorem~\ref{F:common}, choosing $(b_f+b_g)/2<a'<A$ strictly between the midpoint and $A$. Add $\delta(y-a')$ to that plane in the summed utility. At the limiting prices the old strict cell misses both upper edges and has mean second coordinate at most $(b_f+b_g)/2$. Its area is positive since the upgrades are at least $L$ and the two limiting prices differ. This proves strict gain in the limit. The altered plane requires no first item, and on its old cell at $y<a'$ at most one first item can be required after the change, just as in Theorem~\ref{F:common}. This is available after the fees since $f$ has no remaining pressure there. A fixed small $\delta$ works throughout the strip by continuity of revenue in the plane parameters. This contradicts optimality. In particular $k_g\ge k_f$ by $b_g\ge G(k_g)-k_g$ and strict decrease of $G(u)-u$.

In the case of two $d_f>v$, the two $Y$ orders consequently have identical upgrades. Otherwise take $f$ with $d_f\le v$ and $g$ the other $Y$ order. We show $c_g<A+v$. Suppose instead $c_g\ge A+v$. Then $k_g>k_f$ as $c_f=G(k_f)\le G(v)<A+v$. Put $z=A-k_f$, $w=A-k_g$ and $B=b_f=b_g$. Since $B=1/2+3z^2/4$,
\[
  w\le B-v=3z^2/4<(\sqrt3-1)z/2 ,
\]
using $z\le\sqrt2/3$. It follows that
\[
   \mu=B-\frac{z^2+zw+w^2}{3(z+w)}<B-w=c_g-A .
\]
Use the bundle in $f$ paired with empty in $g$ as in Theorem~\ref{F:common}, choosing $\mu<a'<c_g-A$. Its cell at the limit has mean second coordinate $\mu$ and misses both upper edges. Adding $\delta(y-a')$ to this plane gives strict gain at the limit. Below $a'$ a change is confined to the old cell with $x<A$ and cannot require two first goods since the $g$ bundle is worse than empty by a fixed margin there. Above $a'$ a newly winning plane needs only one first good. Its victory requires $y\le b_g(t)+2\delta$, by pairing the bundle in $f$ with the second singleton in $g$, where $b_g(t)$ is the current second price. Since $B<A$, one first good is available throughout all these changes for a fixed small $\delta$ and all small $h$. Again this contradicts optimality.

With $c_g<A+v$, the restricted central pressure $x+y>A+v$ in $g$ forces $k_g\ge d_g$ together with the high pressure. Indeed at close regular levels every pressure point with $x$ above the current upgrade would obtain the first good, either by its sum or by $y>A$. Consequently $k_g=d_g$, $c_g=G(k_g)$ and $k_g=k_f$ by equality of second prices. Since $\max(e_f,e_g)\ge v$, both upgrades equal $v$. The preceding vanishing-area argument then gives both $e_f=e_g=v$.

\paragraph{The joint comparison at the endpoint.}
We have shown that the two orders with $Y$ first have the common limiting value $k=k_f=d_f=e_f\ge v$ and all four orders have $d_g\ge k_g\ge k$. Thus Lemma~\ref{F:smallconfine} applies. Run the joint comparison of Theorem~\ref{F:nojumpbelow} with $Q_f^*$ in place of $Q_f$ in $N$ and in the choice of $b$, requiring also $b-v=o(k-z)$. Retain the common fee on $p<b,D\le A$ whenever $x>z$. Its cost is $O((b-v)^2)=o(N)$, and these menus cannot interfere by a reverse second singleton since $D\ge 1/(3b)>15/32$. In the case $r<9/25$ the original pure upper bound still holds since $p<t<b$ implies $D\ge1/(3b)>r$. In the case $r<15/32$ the two upgrade bounds still follow from the high pressure and $D<r$, respectively. The strict central premium exclusion in the forward menu is unchanged by $t>1/2$ since $t<A$ and $r<15/32$. All other central pressure costs are $o(N)$ by the same width estimates, and the high pressure pairing is unchanged. The same strict gain inequalities hold at $v=1/2$, a contradiction.
\end{proof}

\subsection{Exact local identity without a regularity hypothesis}\label{F:s72}

The first part of the next corollary gives the local identity in some cases. Its second part and Corollary~\ref{F:heightfloor} assume that the local identity fails, which Corollary~\ref{F:identityproved} excludes later. 

\begin{fcorollary}\label{F:halflocal}
Fix the physical first item and let $U=\min(U_i,U_j)$. If $U\le1/2$ or $U<a$, both schedules are exactly the identity on some right neighborhood of $A$. No continuity or derivative bound on the pure bundle prices is required.

More precisely, when $U\ge a$, for $a\le s\le\min(U,1/2)$ both high-report pressure functions of Theorem~\ref{F:firsthighloss} satisfy $E_i(s+)<s$. Their gaps from the identity have a common strictly positive lower bound on this interval whenever it is nonempty. If the identity fails arbitrarily close to $A$, then
\[
 \tfrac12<U<349/600,\qquad U\ge a,\qquad
 \max_{i} E_i(U+)\ge U.                                      \tag{F.73}
\]
In that case both labels charge at least $1/2$ for the second good alone at almost every report whose first coordinate is at most $A$.
\end{fcorollary}
\begin{proof}
If $U<a$, apply Theorem~\ref{F:strictdiag} and part 3 of Theorem~\ref{F:lowboth}, using $K=L$ below $M$ and $L<U$. Otherwise on the indicated compact interval the first failure of the strict bound would occur at a minimum $v$, since the right limits of the two nondecreasing functions are upper semicontinuous. All smaller levels meet the hypotheses of Theorem~\ref{F:nojumpbelow}. That theorem and Theorem~\ref{F:nojumphalf} exclude the failure, including at the endpoints. Upper semicontinuity gives the uniform margin.

Whenever $\max_i E_i(U+)<U$, choose $\sigma>0$ small enough that $E_i(U+4\sigma)<U-4\sigma$ for both labels. At equal heights this rules out (F.2), so Theorem~\ref{F:main} gives local identity. At unequal heights name the labels so that $U_i=U<U_j$. The choice of $\sigma$ gives $B_i,B_j\ge U+4\sigma$ almost everywhere on $x>A$, $y>U-4\sigma$. This contains both lines of (F.58), since $U_j>U$, and Theorem~\ref{F:nojumps} applies. This proves the conclusion for $U\le1/2$ and the pressure assertion in (F.73). The upper bound is Corollary~\ref{F:uppernumber}. For the last assertion apply Theorem~\ref{F:firsthighloss} with $v=1/2$ if $a\le1/2$. If $a>1/2$, use the definition of $a$ on the central square and the reserve when the second report exceeds $A$.
\end{proof}

\begin{fcorollary}\label{F:heightfloor}
If local identity fails in the order with $X$ first, there is $\epsilon>0$ such that every drop cluster in (F.2) for this item, in either bidder order, satisfies
\[
        R\ge U_j>1/2,\qquad B_*\ge1/2+\epsilon,\qquad
        C_*\ge7/6+\epsilon.                                \tag{F.74}
\]
In at least one bidder order $f$ with $Y$ first, $K_f^{\rm pure}(s)\ge U$ for every $U<s\le1$. In that order the limiting height with $Y$ first is at least $1/6+3U^2/4$.
\end{fcorollary}
\begin{proof}
We have $E_i((1/2)+)<1/2$ for each label. Indeed use Corollary~\ref{F:halflocal} if $a\le1/2$. For $a>1/2$ use Theorem~\ref{F:strictdiag} and $E_i(s)\le K(s)$ below $a$, with $K=L$ below $M$. Consequently $t>A$ and $r\ge1/2$ imply $B_i(t,r)\ge1/2+\epsilon$ almost everywhere for some common $\epsilon>0$. Equation (F.73), the definition of a cluster and $k_*\ge A$ from Theorem~\ref{F:atom} give (F.74).

Choose a label attaining the maximum in (F.73). For every regular $U<s<A$ the reverse pure $Y$ problem at $s$ forbids first purchases on the corresponding pressure set. This set has its other coordinate above $A$, at least the second price of the pure menu. The first upgrade is therefore at least $E_i(s)\ge U$. Theorem~\ref{F:fullaxis} extends the inequality to all $s>U$. The pure bundle price at the regular levels below $A$ is at least $G(U)$, so Corollary~\ref{F:purelimitcap} gives the height bound.
\end{proof}

\subsection{What the pure endpoints force at the top corner}\label{F:s73}

For each bidder $i$ and each physical first good $g$ let $k_{ig}$ be $K_i^{\rm pure}(1)$ in that order. Take $k=\max_{i,g}k_{ig}$. The following conclusion uses no ordering of the prices and permits premiums. In particular it does not require either bidder to have a symmetric menu.

\begin{ftheorem}\label{F:endtriangle}
The price in bidder $j$'s menu for good $g$ alone is one at almost every rival report of sum greater than $1+k_{ig}$, where $i$ is the other bidder. Almost everywhere on $t+r>1+k$ both bidders' menus in their respective rival reports are
\[
                      (1,1,t+r).
\]
For $t+r\le 1+k$ the bundle price is at most $1+k$ in both labels almost everywhere. In particular $k>1/2$. Whenever $k<1$, each of the four limiting response problems used in Theorem~\ref{F:endvalue} has the unique maximizing normalized utility $(x+y-1-r)_+$ for almost every $r>k$, even allowing lotteries.
\end{ftheorem}
\begin{proof}
Choose a deterministic pure maximizer at one for $i$ with $g$ first. Write its prices as $(P,B,C)$. Since $C=B+k_{ig}\le1+k_{ig}$, at $x+y>1+k_{ig}$ the bundle beats both empty and the second singleton, using $x>k_{ig}$. Hence the first item is awarded, even under a premium. The pure prohibition implies $p(x,y)=1$. This proves the first assertion.

Write $s_z$ for the sum at $z$, $H=\max(3/2,1+k)$ and $T=\{z:s_z>H\}$. Both menus already sell only a bundle on $T$ up to null sets. Set their prices there to $s_z$. On the complement cut every bundle price above $H$ down to $H$, leaving singletons unchanged. When both reports are outside, each cut leaves the choices unchanged because the new bundle cannot give positive utility. When exactly one report is in $T$, the buyer with the lower sum cannot buy. When both reports are in $T$, only the higher sum can win. This proves feasibility off ties.

\paragraph{The marginal value of a bundle cut.}
Put $h(s)=3s/2-1$. For any menu with fixed singleton prices $P,B$, at an intermediate bundle price $H<s<2$ in a cut write $d=P+B-s$, $b=P-B$ and $l=2-s$. Then $-l\le d\le l$, since $s-1\le P,B\le1$. The gain rate is
\[
 -F_C(P,B,s)=\tfrac13-\tfrac32(s-2A)^2+
       \tfrac32[(P-A)^2+(B-A)^2]-\tfrac32(-d)_+^2
       \ \ge\ h(s)d_+ .
\]
For $d\ge0$ the difference equals
\[
       \tfrac34 b^2+\tfrac14(l-d)[4-3(l+d)]\ge0 .
\]
For $d\le0$ the rate with $3b^2/4$ removed is a strictly concave quadratic in $d$, equal to zero at $-l$ and strictly positive at zero. In particular every nonempty interval of cuts gives strictly positive gain, since $d=-l$ can hold at most at one level for fixed $P,B$.

\paragraph{Matching gains with losses.}
On $T$ the original conditional revenue at price $c\in[1,2]$ is $f(c)=c(2-c)^2/2$ and $-f'(c)=(2-c)h(c)$. The density of sums in that range is $2-c$. Thus the total cost of the price increases for bidder $i$ is exactly
\[
    \int_{z\in T}\int_D \mathbf1_{\{C_i(z)<s_v<s_z\}}h(s_v)\,dv\,dz ,
               \qquad D=[0,1]^2 .
\]
At each counted pair, bidder $i$ at $v$ purchased the bundle facing $z$. Consequently bidder $j$ at $z$ facing $v$ purchased nothing, so
\[
       z_1\le P_j(v),\quad z_2\le B_j(v),\quad s_z\le C_j(v)
\]
almost everywhere on the counted pairs. At fixed $v$ integrate in $s=s_z$ and $z_1$. The section in $z_1$ has length at most $(P_j(v)+B_j(v)-s)_+$. The range of $s$ lies inside the cut from $C_j(v)$ down to $\max(H,s_v)$, and $h(s)>h(s_v)$. Thus the total gain from these cuts pays for every increase, with strict surplus if any increase has positive cost. This uses the rate inequality for the cuts both inside and outside $T$. Applying the argument in both directions uses each cut only once. Consequently there are no increases, and then no cuts, on positive area.

If $k\le1/2$, the resulting bundle-only rule on $s_z>3/2$ contradicts the proposition entitled \emph{The width of the upper triangle} in Atashbar (2026a). Thus $k>1/2$ and $H=1+k$.

\paragraph{The limiting response.}
For almost every $r>k$ the approaching conditional revenues are eventually $f(1+r-\delta)$ at $t=1-\delta$ off null sets. The integrated trace of Theorem 257 in Atashbar (2026a) gives limiting maximum $f(1+r)$ almost everywhere on this interval. Along a sequence $t\uparrow1$ of regular levels the original bundle replies converge off buyer ties to the reply at price $1+r$, proving feasibility for the limiting demands. On $H<x+y<1+r$ the opposite buyer takes both goods in the limit. Any feasible normalized utility $u$ therefore has zero gradient almost everywhere on this open strip. It vanishes there by convexity, since a zero gradient gives a minimum and $u(0,0)=0$. Coordinate monotonicity then gives zero on $x+y\le1+r$ by continuity.

Put $g=(x+y-1-r)_+-u$. This function is nonnegative and nondecreasing in each coordinate, by the gradient bounds above the line and vanishing below. Each of its two edge integrals is at least $(1-r)^{-1}\int_D g$ by monotonicity and the support width. Thus (F.4) gives a revenue gap of at least $(2/(1-r)-3)\int_D g$. This is strictly positive unless $u$ equals the bundle utility everywhere, as claimed.
\end{proof}

\subsection{Separate thresholds for the two bidders at the corner}\label{F:s74}

Write $s_z=t+r$ for $z=(t,r)$ and put
\[
 R_{iX}(u)=\es_{P_i(z)<u}s_z,\qquad
 R_{iY}(u)=\es_{B_i(z)<u}s_z,\qquad
 L_i(u)=\es_{C_i(z)<u}s_z .
\]
Denote $R_{ig}(1)$ by $R_{ig}$ and set $H_i=\max(4/3,R_{iX},R_{iY})$. These are thresholds for each bidder's price field separately. The notation $H_i$ here is a scalar, unrelated to the local pure bundle function.

\begin{flemma}\label{F:bundlesupport}
Fix any binary supply bounds for the two items as functions of the customer's report. Suppose $u=(x+y-c)_+$, $4/3<c\le2$, maximizes conditional revenue over normalized truthful utilities that respect those bounds almost everywhere. Then every feasible normalized utility vanishes on $x+y\le c$ and $u$ is the unique maximizer.
\end{flemma}
\begin{proof}
Let $f$ be feasible. If $c=2$ the optimal revenue is zero. A nonzero $f$ would permit charging a positive entry fee on a set of positive area by using $(f-h)_+$ with $0<h<\max f$. Payments there were already nonnegative by truthfulness and normalization. Hence we may assume $c<2$.

Write $M_v=\max_{x+y\le v} f(x,y)$ for $1<v\le c$. If $M_c>M_{4/3}$, choose $M_{4/3}<h<M_c$. The utility $\max(u,f-h)$ is feasible, since away from ties it selects one of two feasible gradients and at differentiability points on ties their gradients agree. Its increment $g=(f-h-u)_+$ vanishes for $x+y\le4/3$ and is convex along each line $x+y=s$, since $u$ is constant on that line. Integration below the chord gives
\[
  3\int_{s-1}^1 g(x,s-x)\,dx
       \le \tfrac32(2-s)\,[g(1,s-1)+g(s-1,1)] .
\]
The factor is strictly below one for $s>4/3$. Since $g$ is positive on a relatively open set, integrating this bound gives strict gain by (F.4).

If $M_c=M_{4/3}=M>0$, convexity along $x+y=4/3$ and monotonicity give $f(1,1/3)=M$ or its transpose. Take the first case. Then $f(1,y)=M$ throughout $0\le y\le c-1$, since it is convex, nondecreasing and constant from $1/3$ to $c-1$. Also $f(0,y)\le y f(0,1)\le(c-1)M$ on this interval. Thus for $0<\epsilon<(2-c)M$ and $1-\epsilon<x<1$ the first derivative is positive almost everywhere there, by $f(x,y)\ge M-\epsilon$ and convexity. Binary supply therefore allows the full first good there. For $y>c-1$ and $x$ in the same strip, either $u$ already sells the bundle or $c-1<y<c-1+\epsilon$. In the latter interval $f(0,y)\le(c-1+\epsilon)M$, so the same argument applies by choosing $\epsilon$ smaller so that $M-\epsilon>(c-1+\epsilon)M$. Consequently $\max(u,x-1+\epsilon)$ is feasible. The utility gain on the right edge is at least $(c-1)\epsilon$ and the area integral of the gain is at most $\epsilon^2$. This is strictly profitable for small $\epsilon$, again impossible.

Hence $M_c=0$. By the slope bounds $g=u-f$ is nonnegative and nondecreasing in both coordinates. Its support has width at most $2-c$ on each horizontal or vertical line. Each of the two upper edge integrals of $g$ is therefore at least $(2-c)^{-1}\int g$. Since $2/(2-c)>3$, (F.4) gives uniqueness.
\end{proof}

\begin{ftheorem}\label{F:onecorner}
Let $j$ be the other bidder. Then $R_{ig}\le 1+k_{jg}$ and $\max_i H_i>3/2$. Almost everywhere,
\[
  C_j(v)\le\max(s_v,H_i).
\]
On $s_z>H_i$, both singleton prices of $i$ are one and
\[
 C_i(t,r)=\max\big\{s_z,R_{jX}(t),R_{jY}(r),L_j(s_z)\big\}.
\]
In particular $C_i=C_j=s_z$ above the larger threshold. On $r>H_i-1$ the limiting response at $t=1$ for bidder $i$ has the unique maximizing normalized utility, even over lotteries,
\[
 (x+y-c_{iX}(r))_+,\qquad
 c_{iX}(r)=\max\{1+r,R_{jX},L_j(1+r)\}
\]
for almost every $r$. Exchange $X,Y$ for the other edge. Thus the two limiting prices of a bidder can differ on this interval only where the larger one is constant. If $R_{jX}=2$ and $H_i<2$ then bidder $i$ makes no sales in the limiting problem for almost every $r>H_i-1$.
\end{ftheorem}
\begin{proof}
The first bound follows from Theorem~\ref{F:endtriangle}. For a single assignment of the labels raise only the bundle price of $i$ to $\max(C_i(z),s_z)$ on $s_z>H_i$. Here $P_i=B_i=1$ by definition. For $j$ cut $C_j(v)$ to $\min(C_j(v),\max(H_i,s_v))$ everywhere. Every new purchase by $j$ requires $s_z>\max(H_i,s_v)$, where bidder $i$ cannot buy after the change. Thus capacity holds.

The marginal inequality and strict gain for any nonempty cut in Theorem~\ref{F:endtriangle} hold down to $4/3$, since $l\le2/3$ gives $4-3(l+d)\ge0$ and the strict concavity argument is unchanged. Every pair counted in the cost of increasing $C_i(z)$ again has $z_1\le P_j(v)$, $z_2\le B_j(v)$ and $C_i(z)<s_v<s_z\le C_j(v)$. In particular $s_z$ belongs to the cut interval at $v$ up to endpoints. The same section integration as in that theorem covers the cost strictly when positive. Thus no increase and no cut occurs on positive area. This proves the two one-sided bounds. In both label assignments together they force the exact rule on $s_z>\max_i H_i$, so the width argument of Theorem~\ref{F:endtriangle} gives $\max_i H_i>3/2$.

At any regular $z$ on this triangle for $i$, meaning $s_z>H_i$, a positive purchase by $j$ occurs precisely on the union of the three price sublevels in the displayed maximum, off ties. Hence $C_i(z)$ dominates the maximum. A strict excess would allow a cut down to it, feasible by definition and strictly profitable by the bundle revenue formula. This proves the identity.

Take $t\uparrow1$ along the diagonal $z=(t,r-1+t)$ from Theorem 257 of Atashbar (2026a). By Fubini and left continuity of the three sublevel suprema the limiting bundle price is the indicated expression, since $B_j(v)<r$ implies $C_j(v)\le 1+B_j(v)<1+r$. The limiting utility is feasible by convergence off ties. Optimality follows by the same diagonal convergence in Theorem 257 of Atashbar (2026a), since every feasible limiting response is feasible at regular approaching points along the diagonal. Apply Lemma~\ref{F:bundlesupport} to obtain uniqueness and vanishing of every feasible utility up to that sum. The assertions comparing the two edges follow from their formulas.
\end{proof}

\subsection{A projection that isolates the cost of split sales}\label{F:s75}

Here we drop the standing hypothesis of a deterministic maximizer for one comparison. Write $s_v=v_1+v_2$ and $g(w)=(3w-1)/2$. For a normalized conditional utility $u$ put
\[
       J(u)=\tfrac12\int_0^1[u(w,0)+u(0,w)]\dd w .
\]
For $4/3\le H<2$ set $T_H=\{z:s_z>H\}$. Starting from any normalized feasible mechanism with utility $u_i(v,z)$ for bidder $i$ facing $z$, use the following replacement for both bidders.
\[
 \widehat u_i(v,z)=
 \begin{cases}
 (s_v-s_z)_+ & z\in T_H,\\
 \max\{u_i(v,z),s_v-H\} & z\notin T_H.
 \end{cases}
\]
It remains feasible. With both reports outside, choices are unchanged. With just one inside, the other bidder cannot win anything. With both inside, the larger sum wins both items. These assertions off ties suffice by repair.

At a profile with higher sum above $H$ write $v$ for its higher report and $z$ for the lower, using the actual bidder labels. Write $\alpha,\beta$ for their respective original allocations and $u$ for the higher buyer's original utility there. Put
\[
 E=\{s_z>H\}\cup\{u\le s_v-H\},\qquad
 G_H=\mathbf1_E\sum_m g(v_m)(1-\alpha_m)-\sum_m g(z_m)\beta_m.
\]
Set $G_H=0$ elsewhere. All profiles are integrated once with their original probability.

\begin{ftheorem}\label{F:splitcharge}
For any optimum, including randomized ones, one has
\[
 \mathbb E[(-G_H)_+]\ \ge\ \mathbb E[(G_H)_+]
             +\sum_i\int_{T_H}J(u_i(\cdot,z))\dd z .
\]
At $H=3/2$ the left side exceeds the right side by more than $153/10^6$. Consequently in every optimum the two bidders both receive positive expected quantities on a set of profiles of probability greater than $122/10^6$ with the larger sum above $3/2$. At $H=4/3$ the excess and the corresponding probability with larger sum above $4/3$ both exceed $0.00371$.

In the deterministic case $J=((1-P)^2+(1-B)^2)/4$, and all negative contributions to $G_H$ come from splitting the goods. On $s_v>H$ suppose the lower buyer gets only $X$ and the higher buyer only $Y$, and write $B$ for the higher buyer's price for $Y$. The negative part at these profiles is
\[
 \begin{cases}
  g(z_1)_+ & s_z\le H,\quad v_1+B<H,\\
  \tfrac32(z_1-v_1)_+ & \text{otherwise}.
 \end{cases}
\]
The same formula applies with items exchanged. At $H=3/2$ such negative contributions must occur with probability greater than $153/10^6$ in total and at $H=4/3$ they must occur with probability greater than $0.00371$. If the lower buyer takes the bundle instead, the positive contribution is exactly $3(s_v-s_z)/2$.
\end{ftheorem}

\begin{proof}
Integration by parts in the two coordinates gives the identity
\[
 {\cal R}(u)=
 \int_{[0,1]^2}\big[g(x)\partial_x u+g(y)\partial_y u\big]\dd x\dd y-J(u).
\]
Indeed $g(1)=1$, $g(0)=-1/2$ and $2g'=3$, giving (F.4). The axis term in the deterministic case follows by integrating the two posted-price utilities. Under the change, axes on the outside are unchanged, while both disappear on $T_H$. The new allocation to the higher buyer is both items on $E$ and unchanged otherwise. On ties of positive measure between the old utility and the added plane their gradients agree almost everywhere. Thus the revenue change is exactly the expectation of $G_H$ plus the displayed axis savings.

For the two cutoffs use the proof of \emph{The width of the upper triangle} in Atashbar (2026a). For $N=36$ the cells with $k+l\ge NH$ and $i+j+2\le k+l$ in the notation of that proof have both awards to the lower bidder equal to zero after projection, off cell boundaries. In each such cell one may drop that bidder's score from the maximum for each good. Subtracting one unit for rounding in each nonnegative saving, summing over the two physical goods and both disjoint orders and using the same factor of two in the endpoint units as in that proof gives an upper bound for the projected revenue of
\[
    0.877964-\frac{n_H}{1679616000000000000000000},\qquad
    \begin{aligned}
    n_{3/2}&=1914045777432263938082,\\
    n_{4/3}&=7888761159390068651238.
    \end{aligned}
\]
The program \prog{deterministic/corner/check_corner.py} reproduces both integer sums and the upper certificate used in that proof. Subtract the displayed bounds from the lower bound $0.87697798291547$ of Appendix~\ref{app:lower}. The differences exceed $153/10^6$ and $0.00371$, respectively.

On $s_v>H$ both $g(v_m)$ are positive. Hence $G_H<0$ requires $\beta\ne0$. If $\alpha=0$, the supporting plane of zero slope and normalization give $u=0$, so the higher buyer gains both items. Their total weight $3s_v/2-1$ strictly exceeds $\sum_m g(z_m)_+$, which is at most $\max(1,3s_z/2-1)$. Thus $\alpha\ne0$ is necessary as well. At $H=3/2$ outside $E$, the loss is at most $\max(1,3H/2-1)=5/4$. On $E$ capacity bounds the loss by $3\sum_m(z_m-v_m)_+/2$, at most $3/4$ since only one coordinate can decrease and $v_m>1/2$. At $H=4/3$ the respective bounds are $\max(1,3H/2-1)=1$ and $3(2-H)/2=1$. This proves both probability bounds.

For a deterministic split as in the statement $u=v_2-B$, so outside $E$ is precisely the first case. Inside $E$ the only change transfers $X$ to the higher buyer. At either cutoff both losses are at most one. If the lower buyer takes the bundle, the higher one was empty and the difference of weights gives the last formula.
\end{proof}

\subsection{A high terminal interval in every order}\label{F:s76}

A comparison for just one bidder and one item at a time gives a restriction that is invisible in the sum of the two bidders' allocations. Write $(u,v)$ for a selected bidder's values and $(x,y)$ for the other bidder's values, listing the chosen item first. Write $a_X,a_Y$ for the selected bidder's allocation probabilities. Set
\[
 \mathcal T_h=\{x>A+h,\quad x+y>4/3+h,\quad u<1-h\},
 \qquad d=(a_X-a_Y)_+ .
\]
In the next theorem we allow arbitrary optimal auctions, including randomized ones.

\begin{ftheorem}\label{F:imbalance}
For each bidder and each choice of first good separately, every optimum satisfies
\[
 \mathbb E[d\,\mathbf1_{\mathcal T_0}]>\frac1{50000},\qquad
 \mathbb E[d\,\mathbf1_{\mathcal T_{1/2000}}]>\frac1{10^7},\qquad
 \mathbb E[d\,\mathbf1_{\mathcal T_{1/4000}}\mathbf1_{\{y>4/9\}}]>
                  \frac1{10^6}.
\]
In particular in the deterministic case each expectation is the probability of a sale of the first item alone on the specified event.
\end{ftheorem}

\begin{proof}
We give a continuum upper bound with an explicit correction term. The calculation uses the flux construction and the joint threshold argument of Atashbar (2026a). The two bidders have different fields and only the selected bidder has a score correction. We specify both the analytical reduction and the integer computation.

\paragraph{Fields.}
Use $N=36$, $D=10^8$, and cell indices $i,j,k,l$ of $(u,v,x,y)$ starting at zero. For the second bidder use the same formulas with the two reports exchanged, so the indices of the customer always come first. Use the arrays $H^0,H^1$ in \prog{deterministic/verifyforce/field0.z} and \prog{deterministic/verifyforce/field1.z}, respectively, with the selected bidder numbered zero. Each has dimensions $(N-1,N-1,N,N)$ with the first two indices running from $1$ to $N-1$. Extend by zero at own vertices $0,N$. All three data files in this calculation are zlib-compressed, signed 32-bit little-endian integers in row-major order, last index fastest. Put
\[
 b_{0j}=0,\qquad b_{ij}=\frac{3i}{2N}-\frac N2
 \begin{cases}1/i&j<i,\\ i/[j(j+1)]&j\ge i\end{cases}\quad(i>0).
\]
For the bidder in question take the corresponding $H$ and put
\[
 \begin{aligned}
 F^X_{ij;kl}&=b_{ij}+(H_{i,j+1;k,l}-H_{i,j;k,l})/D,\\
 F^Y_{ij;kl}&=b_{ji}-(H_{i+1,j;k,l}-H_{i,j;k,l})/D .
 \end{aligned}
\]
These are the left and bottom face values. Interpolate each to the opposite face linearly in its own value. The normal components agree across faces and have traces zero and one at the two ends. The two mixed differences cancel. In the divergence, the forward differences of the fractions in $b$ cancel off the diagonal, vanish on $i=j>0$ and sum to two at $i=j=0$. Thus divergence equals three except on that first square where it equals $3-N^2$. Integration by parts against each conditional utility, as in (F.4), bounds revenue above by the integral of these scores times the respective allocations. The slack for a conditional utility $f$ is $\int f(3-\operatorname{div}F)$.

Now round each $b$ up to the next multiple of $1/D$, including equality. Replace every decreasing segment of a score by its mean on its own interval. The first change raises the integral by nonnegativity and the second by nonpositive covariance of a decreasing score with the nondecreasing own allocation. These steps occur after the divergence argument.

\paragraph{One correction.}
Let $L_{ijkl}$ be the $N^4$ entries of \prog{deterministic/verifyforce/charges.z}. They are nonnegative and vanish unless $k\ge24$ and $k+l\ge48$. On each cell subtract $\lambda=L_{ijkl}/(2D)$ from the selected bidder's first score and add it to that bidder's second score. If $B$ bounds the integral of the corrected scores times allocations, then for any auction
\[
             \mathrm{Rev}\le B+\mathbb E[\lambda d].                 \tag{F.75}
\]
Indeed the exact correction to add back is $\lambda(a_X-a_Y)$. The support of $\lambda$ lies in $\mathcal T_0$ up to null sets.

\paragraph{The joint threshold calculation.}
For each item separately, fix the two other value cells, one per bidder. Take $K=8$, $m=NK$ and use own values for this item at $(s+\alpha)/m,(t+\beta)/m$, for $0\le s,t<m$, with independent common offsets $\alpha,\beta$ uniform in $(0,1)$. Averaging the array mean over the offsets integrates over the two values exactly. For each offset and other values, truthfulness gives nondecreasing allocation probabilities along rows for bidder zero and columns for bidder one. For a common uniform $w$, give a point to bidder zero if its probability exceeds $w$, and to bidder one if its probability is at least $1-w$. These choices are disjoint by capacity and preserve the means. They give suffixes of rows and columns, possibly empty.

For corrected scores $A_{st},B_{st}$ at these points the maximum sum over such disjoint suffixes is $J(0,0)$ from the recursion
\[
 J(s,t)=\max\left\{
 J(s,t+1)+\max_{b\ge s}\sum_{a=b}^{m-1} A_{at},\
 J(s+1,t)+\max_{b\ge t}\sum_{a=b}^{m-1} B_{sa}
 \right\},
\]
with zero at $s=m$ or $t=m$. A path of right and up steps chooses each suffix at or beyond the step's current coordinate. The later step cannot claim the intersection with an earlier one. Conversely if row starts are $b_t$, place the up step for row $t$ at $\min_{a\ge t}b_a$. These positions are nondecreasing. If column $s$ starts at $c_s<m$, all $b_a$ for $a\ge c_s$ exceed $s$, so its right step occurs by height $c_s$. This gives the converse, with empty suffixes starting at $m$.

The maximum is convex in the two offsets as a maximum of affine functions. The mean at the four corners, using the extensions of each cell's own affine scores, therefore bounds its integral above. The scores at these corners have units $1/(2DK)$. Summing over both items, all ordered pairs of other cells, and all four corners gives
\[
 B=\frac{603312063646917332}{8DN^4K^3}
  =\frac{603312063646917332}{687970713600000000}.
\]
The first item contributes $300532139160909744$ to the numerator. The factor in the denominator includes the two other cell lengths, the array average, the four offsets and the score units. No item or bidder multiplicity is assumed. The program \prog{deterministic/verifyforce/check.py} checks the charge signs and support, constructs the scores and evaluates the bound with either of two implementations of the recurrence. All bounds are integer or rational computations. The use of common offsets is why the result applies to continuous types.

\paragraph{Margins.}
The maximum entry of $L$ is $330285928$. Its sums on $i=35$, $k=24$, $k+l=48$, and $l<16$, respectively, are
\[
 400763134900,\quad174053979253,\quad46458982059,\quad4734174468.
\]
Call the sum of the first three numbers $E$ and the fourth $F$. For $h\le1/2000$ the integral of $\lambda$ removed by passing to $\mathcal T_h$ is at most $hE/(2DN^3)$. Each of the first three boundaries loses at most a fraction $Nh$ in the listed cells, by slicing in one coordinate. Removing $y\le4/9$ costs at most $F/(2DN^4)$ more. For an optimum, subtract $B$ and the relevant losses from the revenue lower bound $0.87697798291547$ of Appendix~\ref{app:lower} and divide by $330285928/(2D)$. By (F.75) this gives the three strict lower estimates stated above. Relabeling the original auction before the calculation permits any choice of the two labels.
\end{proof}

\begin{fcorollary}\label{F:forcedhigh}
In a deterministic optimum all four orders satisfy
\[
 K_i^{\rm pure}(t)>A+1/2000
          \qquad(1-1/2000\le t\le1).                             \tag{F.76}
\]
Thus every deterministic optimum has such a terminal interval in all four orders, whether or not there is a drop cluster.
\end{fcorollary}
\begin{proof}
Apply Theorem~\ref{F:imbalance} to bidder $j$ opposite $i$. For $h=1/2000$, a positive area of reports $(x,y)$ has $x>A+h$, $x+y>4/3+h$ and $p(x,y)<1-h$, since a first singleton sale requires $u>p$. At every indicated level the pure problem of $i$ prohibits giving the first good there. In a deterministic pure maximizer the second price is at most $A$ by the proof of Corollary~\ref{F:axisterminal}. If its first upgrade were at most $A+h$, the bundle price would be at most $4/3+h$. The bundle would strictly beat both empty and the second singleton throughout this set. Every winning option would give the first good, a contradiction.
\end{proof}

\subsection{Reverse premiums forced by drops near the upper edge}\label{F:s77}

\begin{ftheorem}\label{F:reverseforce}
Let $h=1/4000$. Fix a bidder $i$ and a first good. There is a common set $W$ of rival reports $(x,y)$ of area greater than $10^{-6}$ with
\[
     x>A+h,\quad y>4/9,\quad x+y>4/3+h,\quad p<1-h .
\]
For almost every forward report with $t\ge1-h$, $k=C-B\le A+h$ and $C\le4/3+h$, almost everywhere on $W$ one has
\[
       x>P,\quad y<C-P,\quad r-D>t-p,\quad S-D>t .
\]
In particular $C-P>4/9$ and $r>1/3$. The reverse menus there have a strict premium.

For a drop cluster of (F.2) with $T\ge1-h$ and $k_*\le A+h$, the same $W$ satisfies almost everywhere
\[
 \begin{gathered}
  y<C_*-P_*,\qquad x>P_*+17/200,\qquad
  R-D\ge T-p>0,\qquad S-D\ge T,\\
  P_*<A+h+349/600-4/9,\qquad T-P_*>19/100 .                    \tag{F.77}
 \end{gathered}
\]
If $T=1$, the reverse upgrade $S-D$ is exactly one on that set almost everywhere. In addition, with $m=\max(P_*,k_*)<29/36$, almost everywhere on the entire band $x>m$ one has
\[
 \begin{aligned}
 \max(p,S-D)&\ge T,\\
 y>C_*-P_*\quad&\Longrightarrow\quad p\ge T,\quad D\ge R,\quad S\ge T+R .
 \end{aligned}
\]
Thus at $T=1$ the reverse first singleton price or the reverse first upgrade equals one on almost all of a band of area greater than $7/36$. The persistence alternative of Corollary~\ref{F:verticallimit} cannot by itself avoid reverse premiums in this range.
\end{ftheorem}
\begin{proof}
Take all reports with the four strict inequalities defining $W$. Its area exceeds the stated bound by the third estimate of Theorem~\ref{F:imbalance} for the reverse bidder, since a deterministic sale of just the first item requires $p<u$. At these reports $x>k$ and $x+y>C$, so the forward buyer must receive the first item. The reverse buyer has a profitable first singleton option since $t>p$, so cannot be empty. Capacity forces a split. Comparing the two winning singletons with their respective alternatives gives all four strict inequalities off ties. In particular $r>D\ge1/3$ and $S-D>t>p$.

For a cluster, take a sequence of regular forward reports and their prices converging to the cluster, using the essential cluster definition and Fubini. The approximating reports need not satisfy the three restrictions at equality. For almost every fixed point of $W$, however, $x>k$, $x+y>C$ and $t>p$ eventually hold along the sequence. Indeed $C_*=k_*+B_*\le A+h+U_i<A+h+349/600$ by Corollary~\ref{F:uppernumber}. The split inequalities therefore pass to weak limits, with the horizontal line $y=C_*-P_*$ negligible. In particular
\[
 x-P_*>4/3+h-C_*>2/3-349/600=17/200 .
\]
The lower bound on $y$ gives the upper bound on $P_*$, which implies the last price gap since $T\ge1-h$. The canonical upgrade cap proves the equality at $T=1$.

For the band bound note $A+h+349/600-4/9<29/36$. Fix $x>m$. Along the same sequence $x>P$ and $x>k$ eventually, forcing the first good for the forward buyer regardless of the second value. At $p<T$ the reverse buyer eventually has positive utility, so can take only the second singleton. Its comparison with the bundle gives $S-D\ge T$ in the limit. If $y>C_*-P_*$ the forward buyer eventually takes the bundle, forcing all three reverse no-sale inequalities. These statements hold simultaneously off null sets along the countable sequence. At $T=1$ the asserted band conclusion now follows from the price and upgrade caps.
\end{proof}

\subsection{Excluding small upgrades near the terminal edge}\label{F:s78}

A single menu can prohibit a whole range of sales by the other bidder. A bundle sale at $(x,y)$ excludes every reverse sale to the actual type $(T,R)$. Thus the reverse first singleton price is at least $T$ and the reverse bundle price at least $T+R$. We charge separately for first singleton and bundle sales that these two inequalities would preclude. The loss from moving the second boundary is quadratic near the selected diagonal.

\begin{ftheorem}\label{F:quadprice}
In every orientation write $P,B,C$ for the forward prices at $(T,R)$, and put
\[
 k=C-B,\qquad \rho=\max(B,C-P),\qquad d=(3/2-T-R)_+ .
\]
Almost everywhere, and at every point of the essential support of the reports and their price triples, if $d\le1/36$ then
\[
 \begin{split}
  0.02267(k-A)_+ +0.02130(\rho-7/12)_+ \\
  {}+0.03138(1-T)+0.211d^2 &> 0.000315 .
 \end{split}                                                     \tag{F.78}
\]
The comparison permits premiums in either direction.
\end{ftheorem}
\begin{proof}
For a regular forward report $(T,R)$ and almost all $(x,y)$ with $x>k$, $y>\rho$, the forward buyer strictly chooses the bundle. Indeed $x+y>k+B=C$ and the two upgrade tests hold. At these reverse menus
\[
                 p\ge T,\qquad D\ge R,\qquad S\ge T+R .
\]
Now consider the reverse bidder at arbitrary own values $(u,w)$, with allocations $\alpha,\beta$ of the first and second items. Throughout this region, up to null sets,
\[
 u<T\ \Longrightarrow\ (\alpha-\beta)_+=0,
 \qquad u<T,\quad u+w<T+R\ \Longrightarrow\ \alpha=0 .
\]
The first assertion uses determinism. The second rules out both ways to receive the first item. Regular reports for these comparisons form a full measure set by Fubini.

\paragraph{A bound for two different charges.}
Use the fields and rounding construction in the proof of Theorem~\ref{F:imbalance}, with the reverse bidder selected, the arrays in \prog{deterministic/bound/} and indices $i,j,m,n$ for $u,w,x,y$. Again $N=36$, and in the computation only write $D_0=10^8$ for the field denominator. In units of $1/(2D_0)$ let $[a,b],[c,e]$ be the two first-score intervals after rounding and averaging decreasing segments, selected bidder first. Write $[f,g],[h,l]$ for their second-score intervals. All endpoints are integers. With $\lambda$ the entry of \prog{deterministic/bound/charges.z}, define
\[
 z=\begin{cases}
  \min(7D_0/5,(b-\max(0,c))_+),&m\ge24,\ n\ge21,\ i+j\le52,\\
  0,&\text{otherwise},
 \end{cases}
 \qquad W=\lambda+z.
\]
The array $\lambda$ is nonnegative and vanishes unless $m\ge24$, $n\ge21$, $i+j>52$. Subtract $W$ from the selected first score and add $\lambda$ to the selected second score. The other scores are unchanged. If $J$ bounds the integral of the two corrected item maxima with a zero option, then
\[
 \mathrm{Rev}\le J+\frac1{2D_0}\mathbb E\big[\lambda(\alpha-\beta)_++z\alpha\big].
\]
This follows by adding back the charges and using capacity separately for the two items. The flux and covariance steps of Theorem~\ref{F:imbalance} precede the corrections.

\paragraph{Exact calculation.}
On each cell the two scores for one item are independent uniform random variables on their intervals, allowing degenerate intervals. Write $M(a,b,c,e)$ for the ceiling of $10^{10}$ times the mean of their maximum with zero. For $b_0=\max(0,b,e)$ that mean is
\[
 b_0-\int_0^{b_0} F_{a,b}(s)F_{c,e}(s)\,ds,
\]
where $F$ denotes the uniform distribution function, including point masses. Both factors are piecewise affine. Sum
$M(a-W,b-W,c,e)+M(f+\lambda,g+\lambda,h,l)$ over all cells and divide by $2D_0\cdot10^{10}N^4$. The result is
\[
     J=\frac{2944913898824546794060581}{3359232000000000000000000}.
\]
The feasible lower bound $0.87697798291547$ in Appendix~\ref{app:lower} exceeds this by more than $0.00031513$.

The integer sums needed for the add-back term are
\[
\begin{array}{lr}
\toprule
 \text{Quantity}&\text{Sum}\\
\midrule
 \text{Largest sum of } W\text{ at fixed }m &211462779684\\
 \text{Largest sum of } W\text{ at fixed }n &198695791275\\
 \text{Largest sum of } W\text{ at fixed }i &292811813684\\
 \text{Sum of }z\text{ on }i+j=52 &108903919508\\
\bottomrule
\end{array}
\]
The program \prog{deterministic/bound/check.py} checks the signs, supports, sum of ceilings and these four sums with integer arithmetic. The two fields have the storage order specified in Theorem~\ref{F:imbalance} and the charge array uses $i,j,m,n$ in that order.

\paragraph{From cells to the full square.}
The union of $x\le k$, $y\le\rho$, $u\ge T$ costs at most the first three sums divided by $2D_0N^3=9331200000000$ and multiplied by $(k-A)_+$, $(\rho-7/12)_+$ and $1-T$, respectively. This follows by integrating one coordinate at a time, using the support of $W$. Outside this union, only $z$ can contribute and only for $u+w\ge T+R$. The support of $z$ ends at $u+w=3/2$. For $d\le1/N$ only cells with $i+j=52$ contribute, over a triangle of relative area $(Nd)^2/2$. Thus the last sum times $N/(4D_0N^3)$ bounds the coefficient of $d^2$. Rounding the four coefficients upwards proves (F.78). The integral of the union bound before estimation is continuous in $k,\rho,T,R$ by dominated convergence. Its lower bound $0.00031513$ therefore holds at essential limits too, even if the approximating $d$ exceed $1/N$. The same estimates at the limit finish the proof.
\end{proof}

A failure of the local identity, which is assumed in the next corollary, is excluded later by Corollary~\ref{F:identityproved}. 

\begin{fcorollary}\label{F:nosaturated}
Suppose local identity fails for a physical first good. Every drop cluster in (F.2) for that good obeys the following restrictions.
\begin{enumerate}
\item If $T\ge0.996$ then $k_*>A+1/200$.
\item If $T=1$ then $k_*>A+0.0079$. If also $P_*\ge k_*$ then $k_*>A+0.0138$.
\item If $T\ge0.991$ and $\max(B_*,C_*-P_*)\le7/12$ then $k_*>A$.
\end{enumerate}
In particular the cluster alternative of Theorem~\ref{F:reverseforce} is impossible in this case.
\end{fcorollary}
\begin{proof}
We have $R>1/2$ by (F.74), $P_*\ge A$ by the reserve and $B_*\le U_i<349/600$ by (F.2) and Corollary~\ref{F:uppernumber}. Thus $d\le1-T$ and
\[
 (\rho-7/12)_+\le(k_*-A-1/600)_+ .
\]
For the first assertion a violation bounds the left side of (F.78) by
$0.02267/200+0.02130/300+0.03138/250+0.211/250^2
=0.000313246$.
For the two endpoint violations the bounds are respectively $0.000311863$ and $0.000312846$, using $\rho=B_*$ in the second case. For the last assertion a violation gives $0.000299511$. All four contradict (F.78).
\end{proof}

\subsection{A strict central margin above one half}\label{F:s79}

\begin{flemma}\label{F:strictcentralhalf}
There is $\eta>0$ such that in each of the four orders,
\[
       t,r\le A,\qquad P\le A
                 \quad\Longrightarrow\quad B\ge 1/2+\eta
\]
almost everywhere.
\end{flemma}
\begin{proof}
Suppose otherwise and take regular menus with $B\to1/2$, fixing an order by passage to a subsequence. Then $P\to A$ by $PB\ge1/3$. The no-sale bound gives $(P+B-C)_+\to0$. Also $(C-P-B)_+\to0$. Indeed if the premium stays bounded below, add $A-P$ to every nonempty price and then increase the second price alone by a fixed sufficiently small amount, retaining a premium. The fee removes only sales. The second change adds first awards only at $x>A$, replacing a second singleton. This precludes a reverse bundle by the original sale, and $p>A\ge t$ precludes a reverse first singleton. The second demand cannot increase. The gain rate in the second change is
\[
          (C-B)(2-3B)-3(C-P-B)^2/2
\]
at the current prices, bounded below by a positive constant since the first upgrade initially is at most one and the limiting premium is at most $1/3$. The fee costs $o(1)$ by (F.4), a contradiction. Thus $C\to A+1/2$.

At the same first report denote the pure prices by $(A,b,c)$ and write $k=c-b$. As in Theorem~\ref{F:purebundleorder}, there is a uniform $\gamma>0$ with $k\le A-\gamma$, and $c\ge G(k)$. In particular $b\ge1/2+3\gamma^2/4$. We claim that $\liminf c\ge A+1/2$. If $c\le A+1/2-\delta$ along a subsequence for some $\delta>0$, raise $B$ alone with $P,C$ fixed by a small step $h<\min(\delta,\gamma)/4$. The gain rate is uniformly positive on both sides of separation by the singleton derivatives. A new first award replaces a second singleton, hence $y>B$ and
\[
        x>\min(P,C-B-h)>k,\qquad x+y>c
\]
for late terms. The pure menu awards the first good there, whence $p\ge t$ by its prohibition. A reverse bundle is impossible by the old purchase and second demand does not increase. This proves the claim.

Now use the pure prices with the bundle alone increased by
\[
        e=\max\{0,C-c,C-P-(c-A)\}=o(1).
\]
This is still a discount. It satisfies the pure first prohibition, and all three prices are at least the original ones, so a reverse bundle cannot conflict. Every new-menu second award was also an old second award. Indeed either $y>b>\max(B,C-P)$, or $x+y>c+e\ge C$ and $y>c+e-A\ge C-P$. These inequalities suffice even if the original menu carried a premium. The comparison is feasible. By the last comparison in Theorem~\ref{F:taper}, the pure revenue exceeds separate sale at $(A,1/2)$ by at least $(A-k)^3/2\ge\gamma^3/2$. The bundle increase costs $o(1)$ and the original revenue converges to that separate-sale revenue, a contradiction.
\end{proof}

A failure of the local identity, which is assumed in the next corollary and in Theorem~\ref{F:centralprotect}, is excluded later by Corollary~\ref{F:identityproved}. Lemma~\ref{F:strictcentralhalf} does not assume it.

\begin{fcorollary}\label{F:firsthighabovehalf}
If local identity fails with $X$ first, both labels have $B_i\ge1/2+\epsilon$ almost everywhere on $t\le A$ for some $\epsilon>0$. Moreover let $v$ be the first $s\in[1/2,U]$ with $\max_i E_i(s+)\ge s$ and let $a_Y$ be the lesser of the two essential infima of $B_i$ over $t,r\le A$, $P_i\le A$. Then $v>1/2$, $a_Y>1/2$, and part 1 of Theorem~\ref{F:firsthighloss} extends in this order up to $\min(v,a_Y)$.
\end{fcorollary}
\begin{proof}
The existence and strict lower bound for $v$ follow from (F.73), the proof of Corollary~\ref{F:heightfloor} and upper semicontinuity. Take $a_Y=1$ for empty sets. Lemma~\ref{F:strictcentralhalf} bounds it strictly above $1/2$. At $t\le A$, $P_i>A$ the proof of Theorem~\ref{F:firsthighloss} excludes $B_i<v$ without using $v\le1/2$. Indeed $t+r>A+U_j$, and on a fixed interval strictly inside $(B_i,v)$ the reverse upper bound from (F.6) and (F.9) is still at most $A+U_j+o(1)$ since $E_i(y)\le y$ there. The latter inequality below one half follows from Corollary~\ref{F:halflocal} and (F.67). For $P_i\le A$ use the definition of $a_Y$ and the reserve when $r>A$. Hence there are no central prohibitions in the pure $Y$ problems below $\min(v,a_Y)$, and the identical menu comparison of part 1 of Theorem~\ref{F:firsthighloss} applies unchanged.
\end{proof}

\begin{ftheorem}\label{F:centralprotect}
In the setting of Corollary~\ref{F:firsthighabovehalf} put $h_0=\min(v,a_Y)$. Almost everywhere on $t,r<A$ the following statements hold.
\begin{enumerate}
\item If $r<h_0$ the menu is discounted.
\item On discounts with $P\le A$, if $r<h_0$ or $C-P<h_0$, then
\[
                   C\ge c_i(t),\qquad B\ge b_i(t).
\]
\end{enumerate}
In particular if $a_Y\le v$ and a sequence of regular central menus with $P\le A$, $B\to a_Y$ retains a discount bounded away from zero, then
\[
       a_Y=\min_i\ei_{0<t<A} b_i(t).
\]
\end{ftheorem}
\begin{proof}
For $r<h_0$, $D<r$ requires $x>A$ by Corollary~\ref{F:firsthighabovehalf} and its proof. It also requires $y\le r$ almost everywhere by $E_j(r)\le r$, using (F.67) below $a$. Consequently $q_i^Y(r)\le r$. At a strict premium one has $P,B<A$, hence $B\ge a_Y$. Theorem~\ref{F:narrowprem} gives
\[
     P+B+s=C<A+r,\qquad s=C-P-B>0.
\]
Since $B>r$ we have $P+s<A$. Increase $P$ slightly at fixed $B,C$, retaining the premium. A new second award replaces an old first purchase at $y>B$. The old sale excludes a reverse bundle and $y>r$ excludes a reverse second singleton. First demand only decreases. But the gain derivative is
\[
            (2-3P)(C-P)-3s^2/2>0 ,
\]
contradicting optimality.

For the second assertion we show that the first prohibition of the pure problem is respected. If $p<t$ the reverse buyer has positive utility. A forward first purchase would require a split, with the reverse buyer taking $Y$ only. This requires $D<r$, $S-D\ge t>p$, hence a reverse premium. For $r<h_0$ this is impossible since $D<r$ gives $x>A$ and thus $p>A$. In the other case $x\le A$ by $p<t$ and the forward first singleton requires $y\le C-P<h_0$. The first assertion applied to the reverse menu rules out the premium. Theorem~\ref{F:pureclip} now yields $C\ge c_i(t)$.

Suppose $B<b_i(t)\le A$. Raise $B$ slightly at fixed $P,C$. The menu remains discounted, including if it started at separation. A new first award replaces a second singleton and requires
\[
        x>C-B-\delta>c_i(t)-b_i(t),\qquad x+y>C\ge c_i(t)
\]
for sufficiently small step $\delta$. Thus the pure menu gives the first good there, excluding $p<t$. The old purchase excludes a reverse bundle. Second demand decreases and the derivative $(C-B)(2-3B)$ is positive, a contradiction. Finally all the pure second prices on the strip are at least $a_Y$ almost everywhere by definition. Along the indicated sequence $C-P<h_0$ eventually. Taking limits gives the equality.
\end{proof}
\subsection{Excluding a central approach to separation}\label{F:s80}

A failure of the local identity, which is assumed in Theorem~\ref{F:centralseparation}, is excluded later by Corollary~\ref{F:identityproved}. 

\begin{ftheorem}\label{F:centralseparation}
In the setting of Theorem~\ref{F:centralprotect}, suppose $a_Y\le v$, so $h_0=a_Y$. If regular menus with $t,r<A$, $P\le A$ satisfy
\[
            B\to h_0,\qquad C-P-B\to0 ,
\]
then $h_0=\min_i\ei_{0<t<A} b_i(t)$. In particular, if that minimum is strictly larger than $h_0$, there exist $\delta,\sigma>0$ such that almost everywhere on the same central set
\[
             B<h_0+\delta\quad\Longrightarrow\quad
             C-P-B\ge\sigma,\qquad r\ge h_0 .
\]
\end{ftheorem}
\begin{proof}
Fix an order along a subsequence. Write $h=h_0$, denote the actual prices by $(P_n,B_n,C_n)$ and the pure prices at the same first report $t_n$ by $(A,b_n,c_n)$. Suppose the asserted equality fails. Take limits
\[
 t_n\to t_*,\qquad P_n\to P,\qquad C_n\to C=P+h,
       \qquad b_n\to b>h,\qquad c_n\to c.
\]
Here $h<A$, and $P>0$ by the product bound.

\paragraph{Pressure near a single horizontal line.}
For every fixed $\epsilon>0$, outside a common null set,
\[
          p<t_n,\quad x>P+\epsilon
              \quad\Longrightarrow\quad
           h\le y\le C_n-P_n
\]
for all large $n$. Indeed $x>\max(P_n,C_n-B_n)$ forces a first award. The reverse buyer has strictly positive utility, hence only a split is possible. The forward buyer takes the first singleton and the reverse buyer takes the second singleton at a strict premium since $S-D\ge t_n>p$. As $p<t_n\le A$ implies $x\le A$, Theorem~\ref{F:centralprotect} in reverse rules out $y<h$. This proves the implication. Passing to the limit, $p<t_*$ is impossible almost everywhere on $x>P+\epsilon$, since it would put $y$ on the line $y=h$.

We claim that, for $F$ the discounted revenue,
\[
                         F(A,b,c)\ge F(A,h,C).                 \tag{F.79}
\]
If $P=A$, the right side is separate sale and the last comparison of Theorem~\ref{F:taper} gives strict inequality. Indeed the pure discounts $A-(c_n-b_n)$ are uniformly positive, and separate sale at $(A,1/2)$ earns at least as much as at $(A,h)$.

For $P<A$ take $0<\epsilon<A-P$. The discounted candidate $(A,h,C+\epsilon)$ awards the first good only at $x>P+\epsilon$. If $t_n\le t_*$ on a subsequence it is feasible in the pure problem there. Otherwise let $t_n>t_*$. In the reverse menus on
\[
                L_n=\{x>P+\epsilon,\ p<t_n\}
\]
add $t_n-p$ to all nonempty prices. This only removes sales, and costs at most $5(t_n-t_*)|L_n|=o(t_n-t_*)$ by (F.4) and the shrinking strip. Replace the forward menus by the candidate on
\[
                t_*<t<t_n,\qquad
                0<r<\min(1/3,\sqrt{2/3}-A).
\]
There is no reverse second award there, even before the fee, by the singleton and bundle floors. A reverse first singleton is now impossible at $x>P+\epsilon$, since its price is at least $t_n$ there. Thus the changes are jointly feasible. The mean original pure revenue over this interval tends to $F(A,b,c)$, as pure optimal revenue is nonincreasing by nesting and has this right limit along $t_n$. The strip has fixed positive width in $r$. Optimality therefore yields $F(A,b,c)\ge F(A,h,C+\epsilon)$ in either case. Sending $\epsilon$ to zero proves (F.79).

\paragraph{Comparison on the original slices.}
We must have $c\ge C$. Otherwise $c-b<P$. Raise $B_n$ alone by a fixed sufficiently small $d>0$. A new first award replaces a second singleton and satisfies
\[
     x>\min(P_n,C_n-B_n-d)>c_n-b_n,\qquad
     x+y>\min(C_n,P_n+B_n)>c_n
\]
for all large $n$. The pure menu thus excludes $p<t_n$ and the old sale excludes a reverse bundle. Second demand decreases. The revenue derivative stays positive on both sides of separation by continuity and the limiting rate $P(2-3h)>0$ at step zero. This is a contradiction.

Set
\[
 M_n=\max(B_n,C_n-P_n),\qquad
 c'_n=\max\{c_n,C_n,M_n+\max(P_n,C_n-B_n)\},
 \qquad P'_n=\min(A,c'_n-M_n).
\]
Use $(P'_n,b_n,c'_n)$. Here $c'_n-c_n\to0$, so the strict pure discount margin gives $c'_n-b_n<A$, while $M_n<b_n$ eventually. The new menu is a legal discount. All prices weakly increase, excluding conflicts with reverse bundles. First awards at $x>c'_n-b_n$, $x+y>c'_n$ respect the pure prohibition. The remaining first awards require $x>P'_n$. If $P'_n=A$, the pure prohibition again holds. Otherwise $x>\max(P_n,C_n-B_n)$ gives an original first award. Every second award requires either $y>b_n>M_n$, or $x+y>c'_n\ge C_n$ and $y>c'_n-P'_n\ge C_n-P_n$. Both imply an original second award even at a premium.

As in Theorem~\ref{F:pureclip}, put
\[
 J(w)=\int_{\min(A,w-h)}^A (2-3z)(w-z)\,dz .
\]
The revenue gain tends to $F(A,b,c)-F(A,h,C)+J(C)-J(c)$. When $P=A$ this is positive by the strict case of (F.79). If $P<A$ and $c>C$, then $J(C)>J(c)$ by the derivative in Theorem~\ref{F:pureclip}, since $C>A$ and $C-h=P<A$. Finally if $c=C$, increasing the second price from $h$ to $b$ at $A,C$ strictly increases discounted revenue. Thus the gain is always strict, impossible. This proves the equality. The uniform assertion follows by subsequences, using Theorem~\ref{F:centralprotect} for a strict limiting discount and for $r<h_0$.
\end{proof}

\subsection{A lottery comparison and the other item's price}\label{F:s81}

\begin{ftheorem}\label{F:halftrade}
For a regular pure response $(A,b,A+u)$ below $A$, or a limit of pure responses from just above $A$, put $d=b-u$. If $u>1/2$ then
\[
              (u-1/2)^2\le d^2(1-d),\qquad
              d\ge u-1/2+\tfrac12(u-1/2)^2 .                  \tag{F.80}
\]
\end{ftheorem}
\begin{proof}
Let $m=1/2$ and allow a first price $P$ near $A$, with prices $(P,b,P+u)$ and $m<u<b\le A$. The utility is the maximum of $b_0(y)=(y-b)_+$ and $x+a_0(y)$ with $a_0(y)=-P+(y-u)_+$. For small $\delta>0$ take instead
\[
 \begin{aligned}
 a_\delta(y)&=a_0(y)+\delta(\min(y,u)-m)_+,\\
 b_\delta(y)&=\max\{0,\delta(y-m),y-b+\delta(u-m)\}.
 \end{aligned}
\]
The slopes in each branch are nondecreasing and in $[0,1]$. The maximum is normalized, and $b_\delta-b_0\ge a_\delta-a_0$ pointwise. Thus the first threshold $\tau=b_\delta-a_\delta$ increases weakly and the second good is free in the pure problem. This is a feasible lottery.

At $\delta=0$ the derivative of $b_\delta$ is $(y-m)_+$ below $b$ and $u-m$ above $b$, off the break. The threshold derivative is $(y-u)\mathbf1_{\{u<y<b\}}$, and vanishes at one. Use the branch revenue identity of Theorem~\ref{F:freechord}. Since $\tau_0=P-(y-u)$ on $(u,b)$ the right derivative is
\[
 \begin{aligned}
 &(2b-1)(u-m)-(b-m)^2+\int_0^d(2-3P+3z)z\,dz\\
 &\hspace{15mm}=(u-m)^2-d^2+d^3+(2-3P)d^2/2 .
 \end{aligned}
\]
The thresholds are interior for small steps and differentiation uses bounded difference quotients. This derivative must be nonpositive on regular pure strips. Taking $P=A$ or letting $P\to A$ gives the first bound. For the second use $(1-d)^{-1/2}\ge1+d/2$ and then $d\ge u-m$.
\end{proof}

\begin{fcorollary}\label{F:otherprice}
At any drop cluster in (F.2) with $X$ first, write $u'$ for the limiting second upgrade from above $A$ for bidder $j$ with $Y$ first. In this other orientation,
\[
 R\le K^{\rm pure}_{jY}(A)\le K^{\rm pure}_{jY}(A+)<A .
\]
If $u'>1/2$, then
\[
 R+u'\le 7/6-\tfrac12(u'-1/2)^2 .
\]
Thus the latter bound holds for drops in both physical orders if both fail local identity, a case that Corollary~\ref{F:identityproved} excludes later.
\end{fcorollary}
\begin{proof}
Choose a countable regular sequence approaching the cluster. On $B_*<y<A$ with $x$ in a sufficiently short common pure strip at zero, the forward buyer eventually purchases $Y$, since $P_*\ge A$ and $y>B_*$. The reverse menu is the pure menu of bidder $j$ with $Y$ first at level $y$. Its other singleton costs at most $A$, so the reverse buyer has strictly positive utility since $T>A$. With $Y$ unavailable this buyer takes only $X$. Comparing to the bundle and passing to the limit gives $R\le K^{\rm pure}_{jY}(y)$ for almost every such $y$. The interval is nonempty by Corollary~\ref{F:uppernumber}. Apply Theorem~\ref{F:fullaxis} and the uniform local discount margin. The right limit is $A-d$ for the pure limit in this orientation, so (F.80) gives the last assertion.
\end{proof}

\subsection{A common contact height for large upgrades}\label{F:s82}

\begin{ftheorem}\label{F:highglobal}
In this section put $V_0=349/600$. At every regular discounted menu with $k=C-B\ge 11/12$ and $B<A$, the set
\[
             k-e<x<k,\qquad y>V_0,\qquad p(x,y)<t
\]
has positive area for every $e>0$. In particular, when $B\le V_0$ one has $k=K_i^{V_0}(t)$. Every regular menu at $t'\ge t$ with $\max(B',C'-P')\le V_0$ has $C'-B'\ge k$.
\end{ftheorem}
\begin{proof}
For $B\ge V_0$ this follows from Theorem~\ref{F:highcommon}. Otherwise use the same perturbation of the two branches with $h=V_0-B$ in place of $h(B)$. Again $0<h<d=A-B$, so the feasibility argument applies unchanged in the absence of the asserted contact. Write $q=1-k\in[0,1/12]$ and $a=A-V_0=17/200$. The resulting gain rate is bounded below by
\[
 \tfrac32 (1-q)(a+h)^2-
 h\left[q+(1-3q)(1-V_0+h/2+q/2)+\frac{q^3}{2(q+h)}\right],
\]
since the cost increases with $z=P-k\le q$. Expanding and using $h/(q+h)\le1$ gives the lower bound
\[
 h^2+\left[1-2V_0-q/2+3q^2/2\right]h
   +\tfrac32 (1-q)a^2-q^3/2.
\]
Both the linear and constant coefficients decrease over the stated range of $q$. At $q=1/12$ this quadratic is
\[
            (h-467/4800)^2+12397/69120000>0.
\]
This contradicts optimality. The last two claims follow from bundle feasibility exactly as in Theorem~\ref{F:highcommon}.
\end{proof}

Use $K_i^{V_0}(1+)=K_i^{V_0}(1)$ at the endpoint.
\begin{fcorollary}\label{F:highglobalcluster}
At every drop cluster approached by discounted menus with $k_*>11/12$,
\[
        K_i^{V_0}(T)\le k_*\le K_i^{V_0}(T+).
\]
In particular all such clusters at $T=1$ in the same orientation have the identical upgrade $K_i^{V_0}(1)$. At any regular $t'>T$ with $\max(B',C'-P')\le V_0$ one has $C'-B'\ge k_*$.
\end{fcorollary}
\begin{proof}
By Corollary~\ref{F:uppernumber}, $B_*\le U_i<V_0$. Apply Theorem~\ref{F:highglobal} to regular approximants and pass to the limit as in Corollary~\ref{F:highcluster}.
\end{proof}

\begin{flemma}\label{F:sharpheight}
Let $(P,B,C)$ be a deterministic strict premium maximizing revenue against all lotteries in the pure problem, with $s=C-P-B>0$, $Q=P+s>A$ and $U=B+s$. Put
\[
 H=\lim_{\epsilon\downarrow0}
 \es_{\{p<t,\ x>Q-\epsilon\}} y .
\]
If $H<A$ then
\[
 (\tfrac32 Q-s)s^2\ \ge\
 (U-1/2)^2+\tfrac32 Q(A-H)^2-(H-1/2)^2 .
\]
Under the same hypothesis $H<A$ we also have $H>53/100$ and $B<2H-A$. In particular $H<349/600$ implies $B<149/300$, $Q>73/100$ and $s>1/30$, and if also $Q\ge11/12$ then $s>49/1000$.
\end{flemma}
\begin{proof}
By the pure contact and height tests of Lemmas~\ref{lem:prices} to~\ref{lem:prem}, applied as in Theorem~\ref{F:propagate}, $Q=q_i(t)$, $U\le H$ and $H>1/2$. For $H<c<A$ use the maximum of $b_\delta(y)$ and $x+a_\delta(y)$, where
\[
 \begin{aligned}
 b_\delta(y)&=\max\{0,y-B-\delta\min(y-U,A-U)\},\\
 a_\delta(y)&=-P+(y-U)_+-\delta\min((y-U)_+,c-U).
 \end{aligned}
\]
For $0<\delta<\min(1,B/U)$ the zero of the nonconstant part of $b_\delta$ is $(B-\delta U)/(1-\delta)\in(0,B)$. Its successive slopes after taking the maximum are $0,1-\delta,1$ with the last break at $A$. The slopes of $a_\delta$ are also $0,1-\delta,1$, with breaks at $U,c$. Thus the utility is normalized and convex with admissible allocations. Below $U$ only the no-first branch can increase. On $[U,c]$ the two changes agree. Above $c$ the first threshold falls by at most $\delta(A-c)$ from $Q$, so small $\delta$ gives feasibility by the definition of $H$.

On $y>U$ the common change per unit $\delta$ is $-\min(y-U,c-U)$. By (F.4) its revenue contribution is
\[
 2\int_U^1\min(y-U,c-U)\,dy-(c-U)
 =(U-1/2)^2-(c-1/2)^2 .
\]
The additional decrease on $x<Q$, $y>c$ contributes
$Q[3\int_c^1\min(y-c,A-c)\,dy-(A-c)]=3Q(A-c)^2/2$.
When $Q=1$ the first branch $x+a_\delta$ retains the right edge above $U$, giving the same calculation. Below $U$ the only change to first order is the increase $U-y$ on $B<y<U$, $x<Q-(U-y)$. This costs
\[
 3\int_0^s (Q-v)v\,dv=\tfrac32 Qs^2-s^3 .
\]
The difference quotients are uniformly bounded on the square and both upper edges. The sum of the contributions is nonpositive by optimality. Letting $c\downarrow H$ gives the inequality.

For a second test keep $a_0$ fixed and use $\max\{0,y-B-\delta\min(y-c,A-c)\}$ in the other branch. Its slopes are again $0,1-\delta,1$ for small $\delta$. First demand only shrinks below $c$, and above $c$ feasibility follows as before. On $y>U$ the gain rate is
$3Q[(A-c)^2-(c-U)^2]/2$ by the area and top terms. At $Q=1$ the right edge may give an additional nonnegative term. The cost below $U$ is $3\int_0^s (Q-v)(c-U+v)\,dv$. Hence in the limit
\[
 0\ \ge\ \tfrac32 Q[(A-H)^2-(H-B)^2]+\tfrac32(H-U)s^2+s^3 .
\]
This forces $B<2H-A$.

Finally suppose $H\le53/100$. Since $A<Q\le1$, the first test gives
\[
 s^2\ge 4/225+\tfrac23[s^3+(U-1/2)^2],
 \qquad U\ge s+\frac1{3(1-s)}
\]
using $PB\ge1/3$ from the fee test in Theorem~\ref{F:propagate}. Here $4/225=(A-53/100)^2-(3/100)^2$. Starting with $s>2/15$, substituting the lower bound for $U$ into the first inequality gives successively $s>139/1000$, $s>141/1000$ and $s>142/1000$ by squaring. The second inequality now yields $U>53/100$, a contradiction.

If $H<349/600$, this requires
\[
 \tfrac32 Q\big[(17/200)^2-s^2\big]+s^3-(49/600)^2<0 .
\]
For $0<s<17/200$ the left side increases in $Q$ and decreases in $s$. At $(Q,s)=(A,1/42)$ it is $1/463050$ and at $(11/12,49/1000)$ it is $730841/9000000000$. Thus $s>1/42$ always in this range of $H$, and $s>49/1000$ for $Q\ge11/12$.

Suppose $Q\le73/100$. The tangent to $1/(3P)$ at $P=7/10$ gives
\[
 U-1/2\ge m s-D(Q),\qquad
 m=247/147,\quad D(Q)=1/42+(100/147)(Q-7/10)>0 .
\]
Put $d=219/200-1/42$. Keeping the square $(U-1/2)^2$ in the first test and completing the square in $s$ gives
\[
 \tfrac32 Q(17/200)^2-(49/600)^2
 < d s^2-(m s-D(Q))_+^2\le \frac{dD(Q)^2}{m^2-d}.
\]
The left side minus the rightmost side is concave and by substitution exceeds $1/25000$ at both $A$ and $73/100$, a contradiction. At $(Q,s)=(73/100,1/30)$ the earlier cubic expression equals $13457/216000000>0$, proving $s>1/30$.
\end{proof}

\begin{ftheorem}\label{F:pureovershoot}
Consider a drop cluster with $k_*\ge A$ and $P_*\ge k_*$. For $A<t\le T$ let $Q=K_i^{\rm pure}(t)>k_*$. Any deterministic pure maximizing premium $(P,B,C)$ there satisfies
\[
 Q>73/100,\qquad s=Q-P>1/30,\qquad
 \min(Q-k_*,P_*-k_*)<B_*-53/100.
\]
If $Q\ge 11/12$ then every deterministic pure maximizer is a strict premium with $s>49/1000$. Thus for $k_*\ge11/12$ and persistence as in Corollary~\ref{F:verticallimit}, at $T=1$ either the pure endpoint upgrade is exactly $k_*$ or every pure endpoint maximizer has a premium of width greater than $49/1000$.
\end{ftheorem}
\begin{proof}
Pure maximizers exist at these levels by Corollary 198 of Atashbar (2026a), as in Corollary~\ref{F:axisterminal}. Choose a countable sequence of regular approximants. The strict limiting bundle cell excludes $p<T$ there almost everywhere as in Theorem~\ref{F:propagate}. In particular for $E_t=\{p<t\}$ its limiting essential upper height $H$ as $x$ approaches $Q$ from below satisfies
\[
 H\le \max(C_*-Q,C_*-P_*)
     =B_*-\min(Q-k_*,P_*-k_*)\le B_*<V_0.
\]
For a premium, apply Lemma~\ref{F:sharpheight} to this upper bound on $H$. This gives $Q>73/100$, $B<149/300$ and the claimed lower bound on $s$. Since $H>53/100$ the bound on the minimum follows as well.

Suppose $Q\ge11/12$ and the pure menu is discounted, allowing separation. By Corollary~\ref{F:axisterminal} and its proof, $B\le A$. For $B<A$ the proof of Theorem~\ref{F:highglobal} applies directly to the pure problem. Indeed the second good is free, and new first awards in that test are outside $E_t$ because they have $x>Q-\delta>k_*$ for arbitrarily small steps and $y>V_0>B_*$, hence lie in the strict limiting bundle cell. The case $B\ge V_0$ uses the test in Theorem~\ref{F:highcommon} with $B+h(B)>V_0$ and $0<h(B)<A-B$. Thus $B=A$. Now cut $C$ by a small amount $\delta>0$, keeping both singleton prices fixed. New first awards require $x>Q-\delta>k_*$ and
\[
 y>C-P-\delta\ge A-1/12-\delta>V_0.
\]
All these points lie in the strict limiting bundle cell, so the cut is feasible. The gain rate is
\[
 \tfrac13+\tfrac32[(P-A)^2-(Q-A)^2]\ge\tfrac13
\]
by the discounted polynomial, a contradiction. The endpoint conclusion follows from Corollary~\ref{F:axisterminal}.
\end{proof}

\begin{fcorollary}[Only one bidder can have the premium exception]\label{F:oneexception}
For each physical first item, at least one bidder has a discounted pure maximizer at one with first price one. More precisely, if bidder $i$ has any deterministic pure maximizer at one with first price $P<1$, then
\[
   p(x,y)=1\quad\text{a.e. on }x>P,\ 0<y<1/3 .
\]
At every $P<x\le1$, bidder $j$ has a discounted pure maximizer with first price one and $q_j(x)=1$.

Consequently, at a persistent cluster of Theorem~\ref{F:pureovershoot} with $T=1$ and $k_*\ge11/12$, the strict inequality $K_i^{\rm pure}(1)>k_*$ forces this conclusion for the opposite bidder on the entire interval $951/1000\le x\le1$. If both bidders have such persistent clusters for the same first good, at least one bidder has equality between the pure endpoint upgrade and the corresponding cluster upgrade.
\end{fcorollary}
\begin{proof}
The endpoint pure menu has $B\ge1/3$ by the common fee test. For clarity, on a discount with $P<1$ and $B<1$ both upper edges are active almost everywhere. The derivative for a common fee is one minus three times the no-sale area by (F.4). This gives $PB\ge1/3$, as at a premium. If $B=1$ the bound on $B$ is immediate. On $x>P$, $y<1/3$ only alternatives containing $X$ can win, so the pure prohibition $\{p<1\}$ gives the asserted rectangle.

For almost every $x>P$ take a subsequential limit of the reverse menus at this $x$ as $y\downarrow0$ through regular values. The pure revenue convergence in Theorem 197 of Atashbar (2026a), as used in Corollary~\ref{F:axisterminal}, shows that it maximizes in the pure problem. Its first price is one, hence it is discounted by the upgrade cap. For any particular $x>P$ pass up to $x$ from below along such levels. The nested prohibitions increase to the prohibition at $x$, so a convergent subsequence still gives a maximizing triple there by the same left-limit argument as in Corollary~\ref{F:axisterminal}. A discounted pure first price of one forces $q_j(x)=1$. Otherwise reduce this price slightly while keeping it above $q_j(x)$. At strict discount hold the bundle price fixed and use the positive cut rate $(3p-2)(S-p)$ below one. At separation keep the sale separate and use the rate $2p-1$. In both cases all added first purchases respect the prohibition, a contradiction.

Finally, if $K_i^{\rm pure}(1)>k_*$ in the indicated case, every pure maximizer has $P=Q-s<1-49/1000$ by Theorem~\ref{F:pureovershoot}. Thus the opposite bidder has a discounted endpoint maximizer, ruling out the same strict inequality in that order. Corollary~\ref{F:axisterminal} supplies the lower bound under persistence.
\end{proof}
\subsection{Clipping a high singleton price in one bidder order}\label{F:s83}

Fix the first good and one forward bidder. Write $z=(t,r)$, $v=(x,y)$ and retain $P,B,C$ at $z$ and $p,D,S$ in reverse at $v$. We can charge a strict gain to an interval of underpriced first purchases even when the original purchases split the goods. In this comparison the only splits that can interrupt the reverse revenue charge are those at a reverse premium.

Choose any measurable $P'$, equal to $P$ except on $t>A$, $P<t$, where $P\le P'\le t$. On a changed discount let $e(z)$ be the essential supremum of $y$ over reports $v$ where the forward buyer originally received only $X$ and the reverse buyer only $Y$, with zero for the empty case. Put
\[
            B'=B,\qquad C'=\max(C,P'+e(z)).
\]
On a changed premium add $P'-P$ to each of the three nonempty prices, retaining the offers even if redundant. Leave other triples unchanged. Denote conditional revenues by $F,F'$ and put
\[
 \begin{aligned}
 W&=\{(z,v):P<x<P',\quad 0<y<\min(B,C-x)\},\\
 L(z)&=F-F'-\int_P^{P'}(3x-2)\min(B,(C-x)_+)\dd x .
 \end{aligned}
\]
Let $N$ consist of points of $W$ where a positive area of reports $(u,w)$ with $u>t$ still give $X$ to type $v$ in the changed forward menu at $(u,w)$. Let $Q$ consist of points of $W$ where the reverse menu has a strict premium and $p<t$.

\begin{ftheorem}\label{F:onesideclip}
Every deterministic optimum satisfies
\[
       3\int_W(t-x)\dd z\dd v
       \ \le\ \int L(z)\dd z+
             \int_{N\cup Q}(3t-2)\dd z\dd v .
\]
Here $Q$ contains only original splits up to null sets. At the full choice $P'=\max(P,t)$ for $t>A$, every witness to $N$ must be a sale of the bundle in the changed menu. On a changed discount,
\[
 L(z)\le\int_C^{C'}\!\left\{\tfrac13-\tfrac32(s-2A)^2
              +\tfrac32[(P'-A)^2+(B-A)^2]\right\}\dd s ,
\]
with equality when $P'\le C$. In particular the cost $L$ vanishes at unchanged bundle prices on discounts.
\end{ftheorem}

\begin{proof}
At changed discounts $e\le C-P\le B$, so the new triple is a legal discount. No first sale is added since only the prices of alternatives containing $X$ rise. An added second award must replace an original first singleton. At an original split it cannot do so by a bundle, since $y\le e\le C'-P'$, or by a second singleton, since $y\le B$. On premiums the common fee only removes purchases. Thus the changes respect the original reverse field.

At reverse report $v$, let $a(v)$ be the maximum of $A,x$ and the essential supremum of $u$ over $(u,w)$ where the changed forward menu awards $X$ at $v$. Cut $p$ to $p'=\min(p,a(v))$. Keep $D$ fixed. If originally discounted put $S'=\min(S,D+p')$, otherwise put $S'=S-(p-p')$. This never adds a second award. Indeed at final separation from a discount the original second threshold was at most $D$. On a strict premium of size $s=S-p-D$, the reverse second threshold at own first value $u$ is $D+\min((u-p)_+,s)$, which can only increase under the joint cut. The first threshold at own second value $w$ becomes $p^{\prime}+\min((w-D)_+,s)$. Every added first award requires $t>a(v)$, including when the new menu sells separately. Thus both changes together are feasible off null sets. All the sets and suprema here are measurable by section integration.

At an intermediate reverse first price $t$ with $a(v)<t<p$ the revenue gain rate is nonnegative. On an original discount it is
\[
    2t-1\quad(t<S-D),\qquad (3t-2)(S-t)\quad(t>S-D).
\]
On a strict premium the joint cut gives the rate
\[
   2t-1-(3D-2)s-\tfrac32s^2\ge 2t-1-s+\tfrac32s^2\ge3t-2 .
\]
Indeed differentiate the premium revenue at $(t,D,t+D+s)$. With $U=D+s$ and $Q'=t+s$ the first singleton, second singleton and bundle cells have areas $(1-t)U-s^2/2$, $(1-D)Q'-s^2/2$ and $(1-Q')(1-U)$. We have $D+s\le1$ and $t+s\le p+s\le1$.

On $W$ the forward buyer originally took just $X$. Thus $p<t$ requires a reverse premium and a split. Fix $(v,t)$ and let $V$ be the section in $r$ of $W\setminus(N\cup Q)$. If it has positive length then $a(v)\le t\le p$ and the inequalities are strict almost everywhere in $(v,t)$ by Fubini. For a reverse discount with $t>S-D$ we have $S-t\ge\es V\ge|V|$, since the reverse buyer cannot take $X$ and the bundle strictly beats the second singleton. For a discount with $t<S-D$, use $2t-1\ge3t-2$ regardless of how often the reverse buyer takes $Y$. Consequently the gain at this one crossed price is at least $(3t-2)|V|$. Integrate in $v,t$, counting each reverse price level only once. Optimality after repair gives
\[
       \int_{W\setminus(N\cup Q)}(3t-2)\dd z\dd v
                \le \int(F-F')\dd z .
\]
Substitution gives the stated comparison. At full clipping an award at $u>t>x$ cannot be a singleton because its price is at least $u$. Finally expand the discounted revenue polynomial first along the singleton change and then along the bundle change. The first integral is $\int_P^{P'}(3x-2)(C-x)\dd x$, at most the term subtracted in $L$, and the second is the displayed bound. This is a polynomial identity even when the intermediate price $P'$ exceeds $C$.
\end{proof}

\begin{fcorollary}\label{F:clipwitness}
Suppose in this orientation that almost every forward menu with $t>A$, $P<t$ is discounted and satisfies $C\ge t+e(z)$. If a positive area of such violations exists, then on a positive volume of original first singleton sales with $P<x<t$, $y<C-x$, at least one of the following occurs.
\begin{enumerate}
\item The reverse buyer takes the other singleton at a strict premium, with $p<t$.
\item A positive area of other rival reports $(u,w)$ have $u>t$ and $C(u,w)<x+y<C(t,r)$, and sell the bundle to $(x,y)$ after full clipping.
\end{enumerate}
In particular, if neither event occurs then $P\ge t$ almost everywhere above $A$.
\end{fcorollary}
\begin{proof}
Use full clipping. The hypothesis gives $C'=C$, so $L=0$ everywhere. Each violation contributes a positive section of $W$ since $C\ge t$. A bundle witness to $N$ necessarily has the displayed strict sum inequalities. Apply Theorem~\ref{F:onesideclip}.
\end{proof}

\begin{fcorollary}\label{F:clipquantitative}
Under the hypotheses on the violating menus in Corollary~\ref{F:clipwitness}, put
\[
 m(t)=\ei_{\{(u,w):\,u>t,\ C(u,w)-B(u,w)<t\}} C(u,w)
\]
with value two for an empty set. For $A\le b<1$ write $Z_b=\{(t,r):t>b,\ P<t\}$ and put $\Delta=t-P$ there. Then
\[
\begin{aligned}
 &\int_{Z_b}\left[\tfrac32(C-t)\Delta^2+\Delta^3\right]\dd z\\
 &\qquad\le\int_{Z_b}(3t-2)\left[
 \Delta(C-m(t))_+
 + e(z)\,\big(\min(t,q_i(t))-P\big)_+\,\mathbf1_{\{r>1/(3t)\}}\right]\dd z .
\end{aligned}
\]
Consequently, if $P\ge q_i(t)$ and $C\le m(t)$ on $Z_b$ up to null sets, then $Z_b$ has measure zero.
\end{fcorollary}
\begin{proof}
Clip fully just on $Z_b$. This leaves $C$ unchanged and $L=0$. Every witness to $N$ has $u>t>b$, so its first singleton price after clipping is at least $u$. It must sell the bundle and satisfy $C(u,w)-B(u,w)<x<t$ and $C(u,w)<x+y$. At each $P<x<t$ this bounds the length in $y$ of the $N$ section by $(C-m(t))_+$. On $Q$ we have $p<t$, hence $x\le q_i(t)$ almost everywhere. Also $r>D\ge1/(3p)>1/(3t)$ and $y\le e(z)$ by the split. These two bounds control the exceptional term in Theorem~\ref{F:onesideclip}. Since $C\ge t$ and $C-P\le B$, the left side uses
\[
 3\int_P^t(t-x)(C-x)\dd x=\tfrac32(C-t)\Delta^2+\Delta^3 .
\]
This proves both assertions.
\end{proof}

\begin{ftheorem}[Charging splits at reverse premiums]\label{F:clipsplit}
In Theorem~\ref{F:onesideclip} one can replace $Q$ by the following subset $Q_0$ of $Q\setminus N$. Require a positive area of reports $(u,w)$ with
\[
             u>t,\qquad w>D+t-p
\]
whose changed forward menu gives $Y$ to type $v$. Almost all those witnesses sell only $Y$. In particular, in Corollary~\ref{F:clipquantitative}, define
\[
      \mu(t)=\ei_{\{(u,w):\,u>t,\ w>1/(3t)\}} B(u,w).
\]
One can replace the factor $e(z)$ in the second term of the upper bound by $(e(z)-\mu(t))_+$. Thus if almost everywhere on $Z_b$ one has $C\le m(t)$ and at least one of
\[
         P\ge q_i(t),\qquad e(z)\le\mu(t),\qquad r\le 1/(3t),
\]
then $Z_b$ has measure zero.
\end{ftheorem}
\begin{proof}
Keep the forward changes of Theorem~\ref{F:onesideclip} and all reverse changes at discounts. At a reverse premium of size $s=S-p-D$ keep $a(v)$ from that proof and put
\[
\begin{aligned}
 b(v)&=\es_{\{(u,w):\ \text{changed forward menu awards }Y\text{ at }v\}}
                \min(u,p+w-D),\\
 s_0&=\min\{s,(\max(a(v),b(v))-p)_+\},
\end{aligned}
\]
using zero for an empty set. First reduce $S$ alone to $p+D+s_0$. The first and second thresholds at premium size $h$ are
\[
             p+\min((w-D)_+,h),\qquad D+\min((u-p)_+,h).
\]
Thus, if this cut is nonempty, an added first award requires $u>p+s_0\ge a(v)$ and an added second award requires both $u>p+s_0$ and $w>D+s_0$. This last pair of inequalities is impossible at forward second awards since $p+s_0\ge b(v)$. Next reduce the first and bundle prices together to $p'$ and $p'+D+s_0$ as before. This only shrinks second demand, and every added first award requires $u>a(v)$. Both changes are therefore feasible off null sets.

The joint cut gives the earlier bound at all its crossed prices, with $s_0$ in place of $s$. For the preceding bundle cut use the crossed first upgrade $p+s_0<t<p+s$. Differentiating the premium revenue at $(p,D,t+D)$ gives the gain rate
\[
 -F_C(p,D,t+D)=2t-1-(3t-2)(D+t-p)\ \ge\ (3t-2)(1-D-t+p).
\]
It is nonnegative since $t>a(v)\ge A$ and $D+t-p\le1$.

At fixed $(v,t)$ consider the section in $r$ of $W\setminus(N\cup Q_0)$, assumed to have positive length. When $t<p$ the earlier proof applies. When $p<t$ the original split gives $r>D+t-p$ and $t<p+s$. Absence of $N$ and $Q_0$ gives $a(v),b(v)\le t$, strictly off the graphs of these functions. Thus $p+s_0<t<p+s$, and the length of this section is at most $1-D-t+p$. The bundle cut pays for this section by the last display, on an interval of levels disjoint from the joint cut. Integration proves the stronger comparison.

Since $N$ is absent on $Q_0$, the additional witnesses sell the second singleton alone. Under the tail clipping in Corollary~\ref{F:clipquantitative} its price is unchanged. We have $w>D+t-p>1/(3t)$, so $\mu(t)<y\le e(z)$ almost everywhere on $Q_0$. Using this shorter length in the same integral proves the last claims.
\end{proof}

\paragraph{A further restriction on the later reports.}
In Theorem~\ref{F:clipsplit}, under the hypotheses of Corollary~\ref{F:clipquantitative}, one can use the larger lower bound
\[
 \mu_P(z)=
 \ei_{\{(u,w):\ u>t,\ w>1/(3t),\ C(u,w)-B(u,w)>P(z)\}} B(u,w)
\]
with value one for the empty set. Indeed at the witnesses to $Q_0$, the original forward buyer also receives $Y$. On unchanged menus this follows directly, and on changed discounts it follows from $y>B(u,w)$, since the second price stays fixed. The reverse buyer at $(u,w)$ has strictly positive utility because $u>t>p$. Capacity forces the original purchases to be $Y$ alone and $X$ alone, respectively. Hence $C(u,w)-B(u,w)>x>P(z)$ off ties. This gives $y>\mu_P(z)$ almost everywhere as claimed. In particular the obstruction from these splits requires both a later fall of the second price below $e(z)$ and a later first upgrade above $P(z)$ at the same report.

\subsection{A computer-assisted bound for deterministic menus}\label{F:s84}\label{F:sec:computer}
We use the same numerical field for the two labels. Each label retains its own choice of menu at each report.

\begin{ftheorem}[A conditional revenue ceiling]\label{F:conditional-ceiling}
Consider a deterministic DSIC auction with ex post participation. Use normalized canonical prices and fix one physical item $X$ as first good. Suppose the following tests hold for both bidder labels almost everywhere. Write $k=C-B$.
\begin{align*}
 &P,B\ge1/3,\qquad C\ge 86192/100000,\\
 &t>A\ \Longrightarrow\ P\ge A,\qquad r>A\ \Longrightarrow\ B\ge A,\\
 &t,r<A\ \Longrightarrow\ P,B\ge 15/32,\\
 &t>A\ \Longrightarrow\ C\ge109/96,\\
 &t>A,\ k<A\ \Longrightarrow\ C\ge7/6.
\end{align*}
Then
\[
 \mathrm{Rev}\ \le
 \frac{61017344880033675584}{69578470195200000000}
 <\frac{87695727}{10^8}.                                      \tag{F.81}
\]
The ceiling allows both bundle discounts and premiums.
\end{ftheorem}
\begin{proof}
Normalization subtracts the utility at zero from the utility function and increases payments by that amount. Thus it suffices to bound the normalized revenue. The files referred to below are in the \prog{deterministic/menu/} directory.

\paragraph{Scores for the continuous distribution.}
Use $n=48$, $D=10^8$. Indices $(i,j)$ denote the own value cells of $(x,y)$ and $(k_0,l)$ the rival cells of $(t,r)$, each starting at zero and of length $1/n$. The field $H$ and signed charges $W$ in \prog{field.z} and \prog{charges.z} are zlib-compressed signed 32-bit little-endian integers. In row-major order the indices are $(k_0,l,i,j)$ with the last index fastest. For $H$ the last two indices are interior own vertices $1,\ldots,n-1$, extended by zero at boundary vertices. For $W$ all four indices are cell indices. At each fixed rival cell suppress its indices in $H$.

Set $b_{0j}=0$ and for $i>0$ put
\[
 b_{ij}=\frac{3i}{2n}-\frac n2
 \begin{cases}1/i&j<i,\\ i/[j(j+1)]&j\ge i.\end{cases}
\]
The scores on the left and bottom faces are respectively
\[
 F^X_{ij}=b_{ij}+(H_{i,j+1}-H_{ij})/D,\qquad
 F^Y_{ij}=b_{ji}+(H_{ij}-H_{i+1,j})/D.
\]
Interpolate to the opposite faces linearly in the corresponding own value. For each bidder this is the construction in Theorem~\ref{F:imbalance}, with the file indices rearranged. Normal components agree between cells. Boundary traces at zero and one are zero and one. Mixed differences cancel, and the divergence is $3-n^2$ on the first own square and $3$ elsewhere. Indeed the two differences of the fractions in $b$ cancel off the diagonal and are zero on its positive part, with both equal to one at the origin. Integrating against the gradient of a normalized utility $f$ gives (F.4) plus $n^2$ times the integral of $f$ on that first square. This proves the upper bound before rounding.

Round each $b_{ij}$ up to a multiple of $1/D$, then replace any decreasing score segment by its mean. These operations increase the integral weakly by nonnegativity of allocations and monotonicity in the corresponding own value, respectively. If the two rounded face values are $a/D,b/D$, the new endpoints in units $1/(2D)$ are $\min(2a,a+b),\max(2b,a+b)$.

\paragraph{Which awards are impossible.}
Write $x^+=(i+1)/n$, $y^+=(j+1)/n$, $t^-=k_0/n$, $r^-=l/n$. Define the cell tests
\begin{align*}
 T_X&=\{t^-\ge A,\ x^+\le A\},\qquad T_Y=\{r^-\ge A,\ y^+\le A\},\\
 D_0&=\{t^-<A,\ r^-<A\},\\
 I_X&=\{x^+\le1/3\}\cup T_X\cup(D_0\cap\{x^+\le15/32\}),\\
 I_Y&=\{y^+\le1/3\}\cup T_Y\cup(D_0\cap\{y^+\le15/32\}),\\
 I_2&=\{x^++y^+\le86192/100000\}
     \cup\{t^-\ge A,\ x^++y^+\le109/96\}.
\end{align*}
The grid contains $A$ as a boundary. In the interior $I_X,I_Y,I_2$ prohibit the first singleton, second singleton and bundle respectively. There is no first award on $J_X$ and no second award on $J_Y$, where
\[
 J_X=(I_X\cap I_2)\cup(T_X\cap\{x^++y^+\le7/6\}),\qquad
 J_Y=I_Y\cap I_2 .
\]
Indeed a bundle at $x<A$ needs $k<x$ off ties, by comparison with the second singleton. This explains the extra term in $J_X$.

Subtract $W/D$ from the first score and add it to the second. The verifier checks all $n^4$ entries. A positive entry requires $I_X$, a negative entry requires $I_Y$, and any nonzero entry is off $J_X\cup J_Y$. Thus the change times the allocation is nonnegative, since in $I_X$ a first award entails a second award, and conversely in $I_Y$. Set the corresponding scores on $J_X,J_Y$ to $-4$ since their allocations vanish. Write the resulting scores as $S$.

\paragraph{Integration by translated grids.}
Let $K=4$, $m=nK=192$. In each coordinate sample $(h+u)/m$ for $0\le h<m$, with one common offset $u$ for that entire coordinate. Take four independent uniform offsets in $(0,1)$. The expected average over the $m^4$ profiles is the exact integral. Almost surely all profiles are regular and off own ties by absolute continuity and a finite union. At fixed offsets keep their allocation pattern fixed. Its score sum is affine in the four offsets inside the cube. It equals the multilinear interpolation of its sixteen corner values, taken by extension from the same cells. For each corner we bound this sum for \emph{every} pattern possible at interior offsets. The interpolation coefficients are nonnegative and each has expectation $1/16$. No incentive constraint at an artificial boundary report is used.

For one item let $s_1,s_2$ be the two corner scores. Form a capacity price
\[
 \lambda(s_1,s_2)=
 \begin{cases}
 (3\min(s_1,s_2)+\max(s_1,s_2))/4,&\min(s_1,s_2)>0,\\
 0,&\text{otherwise}.
 \end{cases}
\]
By capacity, $s_1a_1+s_2a_2\le\lambda+\sum_i(s_i-\lambda)a_i$ for awards $a_i$. Sum the two capacity prices once per profile. For the rest, maximize separately for each label and each fixed rival grid point. All $m^2$ own points there must use a single deterministic menu. The two sums of these bounds over all corners and rival points are equal by exchanging indices and offsets, because the field and tests are identical under bidder exchange. Therefore we can use weights $2(S-\lambda)$ and compute only one such sum. This is a symmetry of the numerical bound.

\paragraph{Bounding the score of a whole menu.}
Use microindices $i,j=0,\ldots,m-1$ in this paragraph and denote the two weights by $X_{ij},Y_{ji}$ at $(i,j)$. For $0\le h\le m$ let $F_h$ sum the $X$ weights with $i\ge h$, and $G_h$ sum the $Y$ weights with $j\ge h$. With $u,v$ the two \emph{interior} own offsets, put
\[
 p=\lceil mP-u\rceil,\quad b=\lceil mB-v\rceil,\quad
 k'=\lceil m(C-B)-u\rceil,\quad l'=\lceil m(C-P)-v\rceil.
\]
All are between zero and $m$. All comparisons below hold away from ties. Nonbinding comparisons can also be taken strict since the conditional menu has only finitely many equality lines.

On a discount, let $s=\lceil mC-u-v\rceil$. We have $-1\le s\le2m$, $k'\le p$, $k'+b,p+l'\in\{s,s+1\}$. The first award starts at $k'$ on $i+j\ge s$ and at $p$ elsewhere. The second starts at $l'$ on that same half and at $b$ elsewhere. Restrict $F_h,G_h$ to $i+j\ge s$ to obtain $a_h,b_h$. The exact sum is
\[
    (a_{k'}+G_b-b_b)+(F_p-a_p+b_{l'}).
\]
Scan $i$ upwards as the candidate $p$. At each $i$ update the running maximum of the first parenthesis by trying $k'=i$ and $b=s-i$ or $s-i+1$. Add the best second parenthesis for $p=i$, $l'=s-i$ or $s-i+1$. Discard out-of-range indices. This includes every true menu with its exact score, even though the scan relaxes the other ordering $l'\le b$.

On a premium, let $d=\lceil m(P-B)-u+v\rceil$. Since $P,B\in[1/3,1]$, $-m\le d\le m$. Now $p\le k'$ and $p-b,k'-l'\in\{d-1,d\}$. When $i-j\ge d$ the first singleton beats the second. The first award starts at $p$ there and at $k'$ elsewhere. The second starts at $l'$ there and at $b$ elsewhere. Restrict $F_h$ to $i-j<d$ for $a_h$, and $G_h$ to $i-j\ge d$ for $b_h$. The sum becomes
\[
     (F_p-a_p+G_b-b_b)+(a_{k'}+b_{l'}).
\]
This time insert $p=i$, $b=i-d$ or $i-d+1$ into the running maximum and evaluate the second parenthesis at $k'=i$, $l'=i-d$ or $i-d+1$. All index restrictions follow from adding or subtracting quantities rounded up. Take the maximum over both scans and zero. Row suffix sums compute all restricted sums for a cut in linear time, so the total per menu grid is $O(m^2)$.

\paragraph{Integer computation.}
In \prog{verify.cpp}, the first interpolations give units $1/(2DK)$, and capacity prices and net weights use $1/(8DK)$. At a rival base cell, each rival coordinate has $K+1$ interpolation positions. The endpoint positions have multiplicity one and interior positions multiplicity two, representing the two corners of each of the $K$ small intervals. Own corners are retained separately because the menu couples the full own grid. The capacity prices for each item are constant across the $K$ subdivisions of the other own coordinate within the same cell. This accounts for the factor $K$ on the capacity-price sum alone. The denominator is $16m^4(8DK)$.

There are $1\,495\,869$ nonzero charges. The largest absolute adjusted endpoint in units $1/(2D)$ is $800\,000\,000$. The verifier requires a bound of $2\cdot10^{10}$ before interpolation. Face arithmetic fits signed 64 bits since the field entries are signed 32-bit integers, promoted before subtraction, and the base numerator is bounded by $4n^3D$. After interpolation each net weight has magnitude at most $16K(2\cdot10^{10})$. Even sixteen sums of $m^2$ such terms total less than $10^{18}$. This covers the intermediate sums, with a running-maximum initializer $-2^{60}$ replaced before use. Weighted block sums and totals use signed 128 bits, with the final cross products below $10^{34}$. The $48$ row totals in \prog{results.txt} sum to the numerator in (F.81). The executable also compares the scan with direct enumeration of all relaxed cuts on $1\,152$ signed arrays of sizes one through nine. These checks supplement the proof of the recurrence.
\end{proof}

\paragraph{An elementary feasible comparison.}
We give a separate lower bound so that the exclusion itself does not require any lottery construction. Use the base part of Appendix~\ref{app:lower}. In this paragraph put
\[
 \begin{gathered}g(u)=5/6+3u^2/4,\quad h=.440107,\quad e=.189654,\\
 d=g(h)-h,\quad c=d-e,\quad b_0=.861983,\quad T=h+e .\end{gathered}
\]
Decimals here denote rationals. For a rival report $w$ put $t=\max w$, $r=\min w$, $z=t+r$, listing the higher coordinate first (good two first on a tie). Against $t\le d$ charge $\max(A,z-c)$ for either singleton and $\max(b_0,z)$ for the pair. For $t>d$ charge
\[
 P=\max(A,t+\min(e,(r-c)_+)),\quad
 C=\max(z,t+c,g(t-e)),\quad B=C-t+e .
\]
In both regions offer empty for zero. Use empty whenever maximum utility is zero and otherwise any fixed order of maximizing choices. These menus give DSIC and ex post participation once capacity is checked.

All singletons cost at least $d$ and at least the corresponding rival value. Also $C\ge z$ and $C\ge b_0$ in both regions. Thus positive singleton purchases cannot conflict with each other, and two positive bundle purchases are impossible. Suppose $v$ buys the bundle against $w$ and a coordinate $w_j>d$ could be used to buy a singleton in reverse. Necessarily $t>d$. Comparing to the other singleton shows $v_j\ge w_j-e$, because $C-B=t-e$ and $C-P\ge r-e$. A reverse price of the form $B$ is at least $v_j+e$. For either remaining form it suffices to consider $w_j>A$. We then have $\sum v_i>C\ge w_j+c$. At a low reverse report the price is at least $\sum v_i-c>w_j$. For a high reverse report with $j$ listed first the price is at least $\min(v_j+e,\sum v_i-c)\ge w_j$. This proves compatibility, including ties.

For the integral, cap singleton prices at one, which changes choices only on null sets. The triples satisfy the discount inequalities and canonical bounds. In the low region use $2d<2A$ and $2d-c<1$. In the high region use $P\ge t$, $C\le t+1$, $C\ge P$ (at $P>A$ use $c>e$), and $C-B=t-e$ before clipping. The conditional revenue is the discounted polynomial of Section~\ref{F:s2}. By sorting reports and summing both bidders, integrate it with factor four. In the low region the density in $z$ before this factor is $\min(z,2d-z)/2$, with breaks $d,b_0,A+c$. In the high region use outer breaks $d,T,A,1-e,1$. Here $g(t-e)-t$ decreases up to $T$, takes value $c$ there and stays below $c$ up to one by convexity and the endpoint check. For $d<t<A$ the internal breaks in $r$ are $\max(c,g(t-e)-t),A+c-t,d$. For $A<t<1$ they are $c,\min(d,1+c-t),d,\min(t,1-e)$. These follow by comparing the displayed price formulas and clipping thresholds. The inner polynomials have degree at most three, and after integration the outer degree is at most eight. Exact moment quadrature in \prog{deterministic/corner/lower/lower.py}, function \prog{base}, gives revenue strictly above $87697466/10^8$, already exceeding (F.81). In particular this feasible deterministic rule violates the last two tests of Theorem~\ref{F:conditional-ceiling} at $t$ just above $A$ and $0<r<c$, since $C=t+c$ and $k=t-e$. There can be no unconditional interpretation of (F.81).

\begin{fcorollary}[Both physical items]\label{F:identityproved}
In any deterministic auction attaining $V$, for each physical item taken first,
\[
   \min(U_1,U_2)<\tfrac12,\qquad
   q_1(t)=q_2(t)=t\quad(A<t<A+\eta)                          \tag{F.82}
\]
for some $\eta>0$ common to both items.
\end{fcorollary}
\begin{proof}
Suppose both heights for a fixed item are at least $1/2$. The product bound, the bundle floor $(4-\sqrt2)/3>86192/100000$, the reserve and Lemma~\ref{lem:discountlow} imply the first three lines of Theorem~\ref{F:conditional-ceiling}. In particular the $15/32$ floor applies on the central square, including any premiums there. Corollary~\ref{F:zerobar} gives $C\ge A+15/32=109/96$ at $t>A$. If $k<A$, apply (F.5) along a fixed countable sequence of regular levels tending down to $A$ to obtain $C\ge A+U_i\ge7/6$ there. This establishes the final two lines for both bidders.

The feasible auction of Appendix~\ref{app:lower} earns strictly more than $87697798291547/10^{14}$. The script \prog{deterministic/menu/check.py} recomputes its rational integral and the upper bound. The lower benchmark exceeds (F.81) by more than $2/10^5$. This contradicts optimality. Now apply Corollary~\ref{F:halflocal} separately with either good first and take the shorter interval.
\end{proof}

Thus the case of Theorem~\ref{F:main} in which the schedules disagree near $A$ cannot occur. This does not exclude distant price decreases as in (F.2) that arise without local disagreement.
\subsection{The four pure menus through one half}\label{F:s85}\label{F:sec:fournew}
For fixed first good $X$, retain the bidder labels and $E_i$ of Section~\ref{F:s69}. In particular $E_i(s)$ is the essential supremum of $r$ on $t>A,\ B_i(t,r)<s$. Use lowercase $b_i(t),c_i(t)$ for the pure second and bundle prices at $t\le A$ in this section.

\begin{flemma}[A central price floor in one label]\label{F:lowerlabel}
Choose $i$ with $U_i=\min(U_i,U_j)$. For some $\delta>0$, almost everywhere on $t\le A$,
\[
                      B_i(t,r)\ge1/2+\delta .
\]
In fact, on $P_i(t,r)>A$ there one has $B_i(t,r)\ge\min(b_i(t),7/12)$.
\end{flemma}
\begin{proof}
Put $U=U_i<1/2$ by (F.82). For each $h\in\{i,j\}$ we have $E_h(U+)<U$. For $U\ge a$ use Corollary~\ref{F:halflocal}. For $U<a$ use $E_i(s)\le K(s)$ below $a$, Theorem~\ref{F:strictdiag} at and above $M$, and $K=L<U$ below $M$.

Take $P>A$, $B<7/12$. We have $t+r>A+U_j$ by Corollary~\ref{F:horglobal} and (F.5) in reverse, since $q_i(t)\le A$ and a witness has $x>A$, $S-D<t\le A$. Write $k=C-B$. If $k>A$, raise $B$ slightly at fixed $P,C$. New first awards must replace old second singletons at $x>\min(P,k-h)>A$ for a step $h$. The old purchase excludes reverse bundles, and $p>A\ge t$ excludes reverse first singletons. Second demand cannot increase. The gain rate is $k(2-3B)-3(C-P-B)_+^2/2>0$, since $(C-P-B)_+\le1-P<1/3$. Hence $k\le A$.

Suppose $C<A+U$. Choose $y$ on a closed interval of positive length strictly inside $(C-A,U)$ and $x>A$ sufficiently close to $A$. The forward menu gives both items since $x<P$, $x>k$ and $x+y>C$. In reverse, (F.6) gives $p=q_j(x)$ and (F.9) applies with $J=0$, since $x+y<A+U$ by a fixed margin and (F.1) bounds the opposing bundle price close to the first threshold. The remaining pressure term is at most $E_i(U+)<U\le U_j$. Thus $S\le A+U_j+o(1)<t+r$ uniformly up to null sets. This forces a reverse purchase, a contradiction.

It follows that $C\ge A+U\ge c_i(t)$ by Corollary~\ref{F:purelimitcap}. If $B<b_i(t)$, raise $B$ by $h<\min(b_i(t)-B,A-B)$ with $P,C$ fixed. This is a discount since $k\le A<P$. Each new first award requires $x>k-h>c_i(t)-b_i(t)$ and $x+y>C\ge c_i(t)$. The pure menu gives the first item there, excluding $p<t$. The old second sale excludes a reverse bundle. This feasible change has strictly positive rate $k(2-3B)$, proving the second assertion.

For $k_0=c_i(t)-b_i(t)$ the proof of Theorem~\ref{F:purebundleorder} gives $A-k_0\ge\gamma>0$ and $c_i(t)\ge G(k_0)$, so $b_i(t)\ge1/2+3\gamma^2/4$. Lemma~\ref{F:strictcentralhalf} covers $P\le A$ on the central square, and the reserve covers $r>A$.
\end{proof}

\begin{flemma}[Confinement in both labels]\label{F:confine-both}
For either order, on $t,r<A$ with $B<1/2$, almost everywhere
\[
              t\ge a,\qquad C\ge d_*=G(K(a)).
\]
\end{flemma}
\begin{proof}
The product bound gives $P>A$, so $t+r>A+U_j\ge d_*$ by the preceding witness argument and Theorem~\ref{F:limitprice}. That theorem gives $C\ge d_*$ on the central square. Suppose $t<a$. Then $k=C-B>d_*-1/2\ge K(a)\ge K(t)$. Here the middle inequality uses $G(w)-w\ge1/2$ on $[L,A]$. A small increase of $B$ at fixed $P,C$ can add first awards only at $x>\min(P,k-h)>K(t)$, where $p<t$ is excluded by Lemma~\ref{F:fundsquare}. As before the original second purchase excludes a competing bundle, and the gain rate is strictly positive. This contradiction proves the claim.
\end{proof}

\begin{ftheorem}[Agreement through one half]\label{F:fourhalf}
There is a common nondecreasing left continuous $K$ on $0<s\le1/2$ extending the original schedule on the overlap with $(0,a]$. For all four orders, the pure menu and the first pressure obey
\[
   (A,b_f(s),c_f(s))=(A,G(K(s))-K(s),G(K(s))),\qquad
   \max(L,q_f(s))=K(s).                                      \tag{F.83}
\]
The coordinates in each triple are written with its selected physical good first.
\end{ftheorem}
\begin{proof}
The case $s\le a$ is Lemma~\ref{F:fundsquare} and left continuity. Suppose $a<1/2$. For $a<s<1/2$ work at common regular levels. The pure response holds on the full strip $0<r<1/3$, since $s+r<5/6<A+L$ rules out a reverse bundle and the second singleton costs at least $1/3$. For each orientation $g$, write $\mathcal P_g(s)=\{(x,y):p(x,y)<s\}$ for its reverse first-price prohibition, $k_g=c_g-b_g$ for its pure upgrade and $Q_g=q_g(s)$.

\paragraph{A reference menu and a common second price.}
Choose the bidder of Lemma~\ref{F:lowerlabel} as opposing bidder and interchange the physical items. The resulting order $f$ has no points of $\mathcal P_f(s)$ at $y\le A$, up to null sets. Therefore the argument of Lemma~\ref{F:fundsquare} gives $k_f=\max(L,Q_f)=:K(s)$ and $c_f=G(K(s))$. This fixed reference works for every $s$ in the interval. In particular $L<K(s)<A$ by $s>M$ and the pure discount margin.

The proof of Theorem~\ref{F:common} now gives the common second price
\[
            b_g=b=G(K(s))-K(s),\qquad k_g\ge K(s).
\]
For clarity, the only use of the stronger hypothesis of that theorem in its two plane perturbations is the absence of $\mathcal P_f(s)$ up to the heights used there. Here absence holds all the way to $A$. In the first perturbation tilt the cheaper second singleton paired with the other empty choice at a height between the midpoint of the prices and the dearer price. The old cell is below $A$, so half the first item is available. This proves equality of second prices. The inequality on upgrades follows from $c_g\ge G(k_g)$ and strict decrease of $G(k)-k$ for $k<A$.

\paragraph{A disagreement must have a fixed size.}
Suppose $k_g>K(s)$. Put $z=A-K(s)$ and $w=A-k_g$, so $b=1/2+3z^2/4$. We must have $K(s)<s$. Otherwise both $Q$'s in the physical order of $g$ are at least $s$ and one is larger, since $Q_h\ge k_h$ for every $h$ by the feasible upgrade comparison in Corollary~\ref{F:pressureeq}. That corollary gives $c_g=G(k_g)$, contrary to the common second price. Hence $1/6<z\le\sqrt2/3$.

Apply the second plane perturbation in Theorem~\ref{F:common}, pairing the reference bundle with empty in $g$. Again its required half unit is available below $A$. The mean height of the old cell is
\[
                 \mu=b-\frac{z^2+zw+w^2}{3(z+w)} .
\]
For every $\epsilon>0$ there is positive area in $\mathcal P_g(s)$ with $x<A$, $y<\mu+\epsilon$ and $c_g-\epsilon<x+y\le c_g$. Indeed otherwise a tilt at a height just above the mean gives strictly positive revenue derivative as in that theorem. This forces $b-w\le\mu$. It also forces $\mu\ge a$ by Lemma~\ref{F:confine-both}, applied with the two items exchanged at those reverse menus. They have first price $p<s<1/2$ and both coordinates below $A$.

Write $\rho=w/z$. The two inequalities imply
\[
 \rho\ge(\sqrt3-1)/2,\qquad
 0\le 1/32+3z^2/4-z\,\frac{1+\rho+\rho^2}{3(1+\rho)} .
\]
The fraction increases in $\rho>0$. At the lower endpoint it equals $(\sqrt3-1)/2> 9/25$. Replacing it by $9/25$ makes the quadratic negative at $1/6$ and $3/10$, hence between them. At $\rho=7/10$ the quadratic is negative at $1/6$ and $59/125>\sqrt2/3$, hence throughout the range of $z$. We conclude that
\[
                   z>3/10,\qquad w<7z/10 .                      \tag{F.84}
\]

\paragraph{The first disagreement.}
If the union of disagreement sets has positive measure, let $v$ be its essential infimum on $(a,1/2)$. Choose a sequence of regular discrepant levels $s=v+h\downarrow v$ with the same $g$. Use $K,z,w,b$ at these levels and their right limits as $h\downarrow0$. The limits exist by monotonicity of the pure upgrades in Theorem~\ref{F:fullaxis}, and satisfy the weak versions of (F.84). In particular the upgrade gap cannot tend to zero.

On $v<t<s$, $0<r<1/3$ replace the menu in order $g$ by
\[
             (A,G(k)-k,G(k)),\qquad k=k_g(s).
\]
By the quadratic revenue formula in Section~\ref{F:s6}, the gain divided by $h$ tends to
\[
       \frac{(b+k-G(k))^2}{3}
          =\frac{3}{16}(z^2-w^2)^2                         \tag{F.85}
\]
with right limits understood. We now bound the cost of making this change feasible.

A conflict requires a reverse first purchase, hence $p<s$ and $x\le A$. The new first award then needs $x>k$ and $x+y>G(k)$. At the endpoint level $s$ the old pure menu respected the whole prohibition, so $x+y\le c_g(s)=b+k$ since $x>k$. Thus $y<b\le A$, and Lemma~\ref{F:confine-both} implies $y\ge a$. Also $p\ge v$. Otherwise take an earlier regular level $s'$ between $p$ and $v$ at which the four menus agree. The old pure menu at $s'$ has upgrade at most $k$ and bundle price at most $G(k)$, so would award the first item on its own prohibition. A countable dense set of earlier levels suffices. Consequently the reports requiring a change lie in
\[
    v\le p<s,\qquad x>k,\qquad a\le y,\qquad x+y\le b+k .
\]
The last three inequalities enclose area at most $(b-a)^2/2$.

Apply the discounted suppression in the proof of Theorem~\ref{F:strictdiag} at these reverse reports. Here $p<s<1/2$ implies $D>A$ by the product bound, and these are central discounts by Corollary~\ref{cor:fullband}. For completeness, write $u=S-p$, $j=S-D$, $H=s-p$, $W=\min(D-A,D-u)$. Keep the no-first branch and deduct $H$ from the first branch. If $W>H$ allow also the alternative deduction $H(l-j)/W$ at first own value $l$, taking the higher utility. This only removes allocations and gives the full deduction when $l\ge p$. It prevents the conflicting award since $t+r<5/6<S$, $t<s$ and $r<D$. The cost estimate there is at most $H(2p-1+1/16)+O(H^2)$, with uniform error. Thus the total cost divided by $h$ is at most $(b-a)^2/32+o(1)$.

This cannot cover (F.85). Indeed at the right limits
\[
 \frac{(b-a)^2}{32}
 \le \frac1{32}\left(\frac34+\frac{25}{72}\right)^2z^4
 <\frac3{16}(1-49/100)^2z^4
 \le \frac3{16}(z^2-w^2)^2 .
\]
The indicated simultaneous change, followed by repair, contradicts optimality. This rules out all disagreements of the pure menus up to null sets.

\paragraph{Identifying the pressure.}
At any regular $s<1/2$ with $s>M$, the common menu has $G(K(s))\le A+U_0$ by Corollary~\ref{F:purelimitcap} in all four orders. On $p<s$ either $y>A$ or $x+y>A+U_0$ by the product bound and the argument of Lemma~\ref{F:low}. If $x>K(s)$ the pure menu would give the first good in either case. Thus $Q_g\le K(s)$, while $Q_g\ge k_g=K(s)$. The left continuous versions from Theorems~\ref{F:fullaxis} and~\ref{F:purebundleorder}, and left continuity of the pressure schedules, give (F.83) through the endpoint.
\end{proof}

\begin{fcorollary}[A larger common square]\label{F:enlarged}
Put $\kappa=K(1/2)$, $d_{1/2}=G(\kappa)$ and $\beta=d_{1/2}-\kappa>1/2$. For either bidder, in either physical order,
\[
          P<1/2\quad\Longrightarrow\quad
          t\le\kappa,\quad r>\beta,\quad B>A .
\]
In particular all four singleton schedules are at least $1/2$ on $(0,\beta)^2$. On the central square $t,r<A$,
\[
          C<d_{1/2}\quad\Longrightarrow\quad
          t,r\le1/2,\quad P,B\le A .
\]
\end{fcorollary}
\begin{proof}
By (F.83) and Corollary~\ref{F:purelimitcap}, $d_{1/2}\le A+U_0$. Also $\kappa<A$ by the pure discount margin and $\beta=1/2+3(A-\kappa)^2/4\le A$. A price $P<1/2$ gives $t\le\kappa$ by (F.83) with labels exchanged, and $B>A$ by the product bound. If $r\le A$, the high singleton comparison of Lemma~\ref{F:low} in the other physical order gives $t+r>A+U_0\ge d_{1/2}$, hence $r>\beta$. The claim holds also for $r>A$.

For the second assertion take $t,r<A$ with $C<d_{1/2}$. Suppose $P>A$. Then $t+r>A+U_j$ as in Lemma~\ref{F:lowerlabel}, so $r>U_j$. The menu is discounted since $P+B\ge P+1/(3P)>7/6>d_{1/2}$. We must have $k\le A$ since otherwise $B<1/2$ and a profitable rise of $B$ is possible as in the same lemma. We claim
\[
                        C-A\ge K(\min(r,1/2)).
\]
Indeed $D<\min(r,1/2)$ implies $p>A$, so the reverse buyer takes the second good. On this set either $x>A$ or $x+y>A+U_0$ by the first argument. If $y>C-A$ then $y>C-P$ and $x+y>C$, forcing a conflicting second award. Use (F.83) and $C\ge A+L$ for the claim. Since $C-A<d_{1/2}-A\le\kappa$, we have $r<1/2$.

Take a nontrivial compact interval inside $(C-A,U_0)$. For $y$ there, $K(y)\le K(r)\le C-A<U_0$. For $x>A$ close to $A$ the forward buyer gets the bundle. For the reverse menu (F.6) and (F.9) apply, as in Lemma~\ref{F:lowerlabel}, with $J=0$ and the pressure term at most $K(y)$ by (F.83). Thus $S\le A+U_j+o(1)<t+r$, impossible. Exchanging goods gives $P,B\le A$.

Finally if $t>1/2$, the reverse first-price prohibition $p<1/2$ implies $D>A$ and either $y>A$ or $x+y>A+U_0$. Thus $x>k$ there would give $x+y>C$ and a conflicting first award. Hence $k\ge\kappa$ by (F.83) and $C-B\ge L$. The common fee calculation in Theorem~\ref{F:limitprice} gives gain rate
\[
  2(G(k)-C)-\tfrac32(P-A)^2+3(A-P)(C-P)-\tfrac32(C-P-B)_+^2>0.
\]
Indeed $k<A$ follows from $B\ge1/2$ and $C<7/6$, while $(C-P-B)_+\le A-P\le C-P$. The fee only removes awards. This excludes $t>1/2$ and similarly $r>1/2$.
\end{proof}

\subsection{Scope of the result}\label{F:s86}
The remaining problem is global. A deterministic maximizer would have to violate, on positive area in at least one orientation, at least one of the two comparisons
\[
           P_i(t,r)\ge t\quad(t>A),\qquad C_i(t,r)\ge t+r .
\]
This follows from Corollary 66 of Atashbar (2026a). The local theorem and (F.1) force the first comparison near $A$. They leave reports farther above $A$ and do not imply the bundle comparison at arbitrary sums. The pure menus solve a problem with one prohibition. A rival who can buy the second good or the bundle imposes additional constraints, so (F.83) cannot be substituted for a general two-dimensional menu.

The last two hypotheses in Theorem~\ref{F:conditional-ceiling} are critical to its use. When one height is below $1/2$, (F.5) need only give $C\ge A+U_i$ on $t>A,\ k<A$. For $U_i<15/32$ the fourth line is not available either, since Corollary~\ref{F:zerobar} then gives only $C\ge A+U_i$. Some profiles excluded in $J_X$ could then have first awards. Applying the same ceiling to those auctions without a new justification would be invalid. In particular (F.81) is not a bound on $V_{\rm d}$. We have neither proved $V_{\rm d}<V$ nor exhibited a deterministic auction attaining $V$.

\paragraph{What the calculations check.}
The integer computation includes a second implementation that constructs the endpoints independently and uses the reverse scan with prefix sums. Both reproduce the same 48 row totals. The menu with lotteries used in the proof of Corollary~\ref{F:identityproved} is feasible at all reports by Appendix~\ref{app:lower}. The simpler deterministic menu used for comparison is proved feasible in Section~\ref{F:sec:computer}. Both revenues are checked by rational integration. The proof also uses the analytical and computer-assisted results cited in Section~\ref{F:s2}. The code checks specified calculations. It is not a formal verification of the analytical reductions, of the cited results, or of the measure and feasibility arguments. The sections above adapt arguments of Atashbar (2026a) and of Appendices~\ref{app:lower} and~\ref{app:reserve}.

\section{Can an optimal auction be computed at every report?}\label{app:exact}

\paragraph{What is proved.}
This appendix separates three tasks: to compute the optimal revenue, to select an optimal auction through its moments, and to evaluate one
version of that auction at every report. The first has an ordinary algorithm, as Corollary~\ref{cor:finitebox} already shows. The last two cannot
be done by an ordinary algorithm in general. We describe them relative to an exact zero test for real numbers, which is not computable.

Sections~\ref{G:s1} and~\ref{G:s2} treat one buyer and one good. They construct a fixed smooth positive density on $[0,1]$ for which no optimal
auction has allocation probabilities, or expected payments, that one program computes at all rational reports. Section~\ref{G:s3} treats algorithms
that receive exact answers to finitely many questions about the law. Sections~\ref{G:s4} to~\ref{G:s8} give the conditional exact rule for every law
of Theorem~\ref{thm:box} with effective data. Sections~\ref{G:s9} to~\ref{G:s12} give prices and scores for two bidders and two uniform goods when
one bidder reports both values at most $1/3$, an event of probability $17/81$. Sections~\ref{G:s13} to~\ref{G:s15} give a family of laws with an
explicit optimal auction, one law with two bidders and two goods for which the obstruction also holds, and exact examples. The main results are
collected in Theorem~\ref{thm:exact}.

\paragraph{Model of computation.}
A real number is \emph{computable} if an algorithm, given $k$, returns a rational number within $2^{-k}$ of it. A family of reals is
computable \emph{uniformly} if one program takes the index of the family as a further input. So an allocation is computable uniformly at the
rational reports if one program serves all of them. A smooth density is called computable if there are
algorithms for uniform approximations to the density and to each of its derivatives. No limit is placed on running time. Optimality always means
maximum expected revenue among all measurable, dominant-strategy truthful, ex post individually rational auctions, lotteries included.

\paragraph{Which laws.}
Theorem~\ref{G:smooth} concerns one specially constructed density and Theorem~\ref{G:queries} concerns positive polynomial densities, both for one
buyer and one good. Lemmas~\ref{G:rows}, \ref{G:test} and~\ref{G:slices}, Corollary~\ref{G:value} and Theorems~\ref{G:select}
and~\ref{G:conditional} are for the laws of Theorem~\ref{thm:box}, in both allocation models, with the data of Section~\ref{G:s4}.
Theorem~\ref{G:region} and Lemmas~\ref{G:insert} to~\ref{G:weak} are for independent unit uniforms only, with two additive bidders and two goods
(one buyer in Lemma~\ref{G:onebuyer}). Theorem~\ref{G:family} is for the separated supports stated there.

\paragraph{What stays open.}
The obstruction does not concern the four unit uniforms. A closed formula for that example remains possible. When each bidder has a
value above $1/3$, which has probability $64/81$, this appendix gives only the conditional rule for it.

\paragraph{Notation.}
Some letters have a local meaning in this appendix. In Sections~\ref{G:s1} to~\ref{G:s3} the letter $R$ is the revenue curve of posted prices, and in
Sections~\ref{G:s4} to~\ref{G:s6} it is the revenue of an auction. The letter $\nu$ is a distribution of prices, $\mathcal K$ the set of optimal prices,
$\Gamma$ a cost measure and $\mathsf Z$ the zero test. The letter $D$ is a box of moments in Sections~\ref{G:s5} and~\ref{G:s6} and a length in
Sections~\ref{G:s13} and~\ref{G:s14}. As in the main text, $K$ is a bound on values.

The statements are numbered G.1 to G.19 on one counter for theorems, lemmas, propositions and corollaries, and the equations are numbered (G.1)
to (G.10).

\subsection{One good already contains a selection problem}\label{G:s1}
Take one buyer with value $t\in[0,1]$ and one good. Let $x(t)$ be the sale probability, $p(t)$ the expected payment and $u(t)=tx(t)-p(t)$. As in
the proof of Theorem~\ref{thm:iron}, the two incentive inequalities at $s<t$ give
\[
 (t-s)x(s)\le u(t)-u(s)\le (t-s)x(t),
\]
so $x$ is nondecreasing and $u(t)=u(0)+\int_0^t x(r)\,dr$. Participation gives $u(0)\ge0$. At an optimum $u(0)=0$, since subtracting a positive
$u(0)$ from the utility raises revenue. The payments of Lemma~\ref{lem:boxrestore} implement the change in each outcome.

Let $F$ be a continuous distribution function on $[0,1]$ and put $R(r)=r(1-F(r))$, the revenue of the posted price $r$. Use the right limits of
$x$ on $[0,1)$ as the cumulative function of a measure $\nu$ on $[0,1)$, including any mass at zero. Its total mass is at most one.

\begin{glemma}[Optimal lotteries mix monopoly prices]\label{G:mix}
Suppose $R_{\max}=\max R>0$ and let $\mathcal K=\{r:R(r)=R_{\max}\}$. An auction for one buyer and one good is optimal if and only if
\[
 u(0)=0,\qquad \nu([0,1))=1,\qquad \nu(\mathcal K)=1 .
\]
In every truthful auction, for reports $0<a<b<1$,
\[
 \nu((a,b))\le x(b)-x(a)\le \nu([a,b]).
\]
\end{glemma}
\begin{proof}
Changes of $x$ at its discontinuities and at $1$ have no effect on revenue, because $F$ is continuous. For almost every $t$, Fubini gives
\[
 p(t)=\int_{[0,t]} r\,d\nu(r)-u(0),\qquad
 \E p=\int r(1-F(r))\,d\nu(r)-u(0)=\int R\,d\nu-u(0).
\]
Hence $\E p\le R_{\max}\nu([0,1))\le R_{\max}$. A posted price in $\mathcal K$ earns $R_{\max}$, so an auction is optimal exactly when these inequalities and $u(0)\ge0$ hold
with equality. This is the stated condition. At a jump, truthfulness allows any intermediate value of $x$, and monotonicity gives the last
display.
\end{proof}

\begin{glemma}[A point of the maximizing set]\label{G:extract}
Suppose in addition that $\mathcal K\subset[1/4,3/4]$. If the sale probabilities $x(q)$ of some optimal auction are computable uniformly in the rational
report $q$, that is, by one program for all $q$, then $\mathcal K$ contains a computable point.
\end{glemma}
\begin{proof}
Start with the interval $[1/8,7/8]$. By Lemma~\ref{G:mix} the increment of $x$ over it is one. At each step consider the left and the right
closed two-thirds of the current interval. They overlap and cover it, so by monotonicity at least one of them has a positive increment.
Approximate both increments until one of them has a strictly positive lower bound, and keep that interval. By Lemma~\ref{G:mix} it meets $\mathcal K$. The
lengths shrink by the known factor $2/3$. The common point is therefore computable, and it belongs to $\mathcal K$ because $\mathcal K$ is closed.
\end{proof}

The argument uses probabilities only. It never asks whether two numbers are equal, what a payment is, or which price would be chosen without a
lottery. If $\mathcal K$ contains no rational number, none of the reports used is itself an optimal price.

\subsection{A smooth law with no computable optimal rule}\label{G:s2}
\begin{gtheorem}[A smooth law without a computable optimal rule]\label{G:smooth}
Consider one buyer and one good with values in $[0,1]$. There is a fixed strictly positive $C^\infty$ density, computable together with all its
derivatives, such that for every auction that maximizes revenue among all dominant-strategy truthful, ex post individually rational auctions,
lotteries included, neither the allocation probability $x(q)$ nor the expected payment $p(q)$ is computable uniformly in the rational report $q$.
The optimal revenue is $1/8$.
\end{gtheorem}
\begin{proof}
\emph{Step 1, a closed set without computable points.}
Number all programs $e=0,1,\ldots$. Run them concurrently, asking program $e$ for a rational approximation within $2^{-k}$, where $k=e+6$.
Whenever it returns a rational $q$, remove the open interval $(q-2^{1-k},q+2^{1-k})$ from $[1/4,3/4]$. The sum of the removed lengths is at most
$\sum_e2^{-e-4}=1/8$. Every computable real in $[1/4,3/4]$ is removed through one of its programs. The remaining compact set $\mathcal K$ is nonempty, has
no computable point, and has a complement that an algorithm can enumerate as a union of rational open intervals. Steps 2 and 3 work for every
nonempty closed set in $[1/4,3/4]$ whose complement can be enumerated, with or without computable points.

\emph{Step 2, a flat revenue maximum.}
Put $B(s)=e^{-1/s}$ for $s>0$ and $B(s)=0$ otherwise. For $a=1/16$ and $b=3/16$ set
\[
 \theta(s)=\frac{B(b-s)}{B(b-s)+B(s-a)},\qquad
 \psi(w)=\int_0^w \theta(s)\,ds,\qquad R_0(p)=\psi(p(1-p)).
\]
The function $\theta$ decreases from $1$ to $0$ on $[a,b]$ and $\theta(s)+\theta(a+b-s)=1$. Thus $R_0$ has the maximum $(a+b)/2=1/8$, attained exactly on
$[1/4,3/4]$. The survival function $S_0(p)=R_0(p)/p$ equals $1-p$ near both endpoints. With $w=p(1-p)$ its density is
\[
 -S_0'(p)=\frac{\psi(w)-w\theta(w)}{p^2}+\theta(w)\ \ge\ \frac1{16} .
\]
Indeed $\psi(w)\ge w\theta(w)$, and for $w\ge a$ the displayed expression is at least $\psi(w)\ge a$. For $w<a$ the density is one.

\emph{Step 3, removing the unwanted maximizing prices.}
Enumerate rational open intervals $I_j=(l_j,r_j)$, $j\ge1$, that cover $(1/8,7/8)\setminus \mathcal K$ and have closures inside this open set. A finite
subcover test against the enumerated intervals of the complement gives such an enumeration. Set $b_j(p)=B(p-l_j)B(r_j-p)$ and choose an integer
$D_j\ge1$ that bounds the sup norms of the derivatives of $b_j$ through order $j+1$. Put
\[
 h(p)=\sum_{j\ge1}2^{-j-6}\, \frac{b_j(p)}{D_j},\qquad S=S_0-h,\qquad F=1-S .
\]
For an explicit bound $D_j$, write $B^{(k)}(s)=e^{-v}P_k(v)$ on $s>0$ with $v=1/s$, $P_0=1$ and $P_{k+1}=v^2(P_k-P'_k)$. Replace each monomial
$c v^r$ by $|c|\,r!$ and apply the product rule. The series of each derivative has a geometric tail with a known bound, so the density $-S'$ and
all its derivatives are computable. In particular $\|h'\|_\infty\le1/64$, so $-S'\ge 1/16-1/64>0$, and the values of $S$ at both endpoints are
unchanged. The maximum of $pS(p)=R_0(p)-p\,h(p)$ is $1/8$ and is attained exactly on $\mathcal K$, because $h$ is positive on $(1/8,7/8)\setminus \mathcal K$ and
zero on $\mathcal K$.

\emph{Step 4, the contradiction.}
If the sale probabilities of an optimal auction were computable at rational reports, Lemma~\ref{G:extract} would give a computable point of $\mathcal K$.
For expected payments use the same construction of intervals. Since $\nu(\mathcal K)=1$ and $\mathcal K$ has no rational point, $x(q)=\nu([0,q])$ at every
rational $q\in(0,1)$. With $u(0)=0$ and $p(q)=qx(q)-\int_0^q x(r)\,dr$ this gives $p(q)=\int_{[0,q]}r\,d\nu(r)$, so the payment increment
between rational reports $a<b$ is $\int_{(a,b]}r\,d\nu$. It is positive on the starting interval, one of the two overlapping parts again has a
positive increment, and a positive increment implies that the closed interval meets $\mathcal K$.
\end{proof}

\paragraph{What the theorem does not say.}
It denies one program for all rational reports. It says nothing about a single given report: posting a price in $\mathcal K$ is optimal, and it gives each
rational report the allocation $0$ or $1$. The optimal revenue is a known number, and near-optimal auctions are computable by
Corollary~\ref{cor:finitebox}. The density is built from an enumeration of all programs. The theorem does not apply to the uniform law or to a law with
a unique optimal price, and it treats no other fixed numbers of bidders and goods. Theorem~\ref{G:twotwo} treats one further case.

\subsection{Finitely many exact queries can miss the decision}\label{G:s3}
\begin{gtheorem}[Finitely many exact queries]\label{G:queries}
Consider one buyer, one good and the class of strictly positive polynomial densities on $[0,1]$ with a unique optimal price. The uniform density
is one of them. No bound on the degree is given. Suppose a deterministic algorithm may ask, one question after another, for exact values of the
distribution function, of the density and of any of its finite derivatives at specified points, and for exact integrals of the density against
specified bounded measurable functions. If it stops after finitely many questions on every density of the class, then it cannot guarantee an error
strictly below $1/2$ in the optimal allocation probability at the report $1/2$.
\end{gtheorem}
\begin{proof}
\emph{Two laws that cannot be told apart.}
Run the algorithm on the uniform density and fix its finite list of questions. For a changed survival function $S(p)=1-p+g(p)$ the requirement
that all answers stay the same gives finitely many homogeneous linear constraints on $g$. Include $g(0)=g(1)=0$. Their linear map $\mathcal T$ is
continuous on $C^r[0,1]$ for some finite $r\ge2$. Point constraints involve finitely many derivatives of $g$ at a point, and the integral
constraints have the form $\int \kappa\,(-g')=0$ with $\kappa$ bounded.

Choose one sign and let $p_0=1/2\pm\delta$. Use a smooth cutoff $\chi$ supported within $\delta/3$ of $p_0$ and identically one within
$\delta/6$, with $0\le\chi\le1$ and derivative $O(1/\delta)$. Write $R_U=p(1-p)$. Set
\[
 g_\delta(p)=\frac{\chi(p)}p\big[1/4+\delta^2-(p-p_0)^2-R_U(p)\big],
\]
extended by zero off the support. For sufficiently small $\delta$ the support contains none of the points used in the questions, and it does not
contain $1/2$. The $C^1$ norm of $g_\delta$ is $O(\delta)$ and the $L^1$ norm of its derivative is $O(\delta^2)$. The changed revenue is at each
point a convex combination of $R_U$ and the displayed shifted parabola. Its maximum is unique and nondegenerate and lies at $p_0$.

Let $V$ consist of the smooth functions with compact support away from the endpoints, from all points used in the questions and from $1/2$. Fix
finitely many members of $V$ whose images span $\mathcal T(V)$. Since $g_\delta\in V$, a linear combination of these fixed functions cancels $\mathcal Tg_\delta$.
Its coefficients are $O(\delta^2)$, by a fixed right inverse on the finite-dimensional image. The supports of the fixed functions stay at a
positive distance from $1/2$, where the uniform revenue is below its maximum by a fixed amount. The correction therefore preserves the unique
maximum for small $\delta$, and the density stays strictly positive.

\emph{Polynomials with the same answers.}
Polynomials are dense in $C^r$, as one sees by approximating the highest derivative and integrating with matching initial values. Their images
under $\mathcal T$ span the whole finite-dimensional image. Approximate the corrected $g$ by polynomials, and subtract combinations of fixed polynomials
that span this image so that the constraints hold exactly. The corrections tend to zero in $C^r$. Strict positivity persists, and so does a
unique maximum on the chosen side, by strict concavity near the peak and a positive gap on the compact remainder.

For the uniform density itself only the fact that the algorithm stops was used. Doing this for both signs leaves the algorithm with the same answers and hence the same output. By Lemma~\ref{G:mix} the optimal sale probability
at $1/2$ is $1$ when the unique optimal price is below $1/2$ and $0$ when it is above. No output is within less than $1/2$ of both.
\end{proof}

A known finite list of coefficients, or a primitive that returns a global maximizer, is different information. The theorem does not apply to such
inputs.

\subsection{A common system for allocations and scores}\label{G:s4}
\paragraph{Data.}
Take the model of Theorem~\ref{thm:box}. Write $d=nm$, $\Omega=[0,1]^d$ and $v=a+w\odot y$ with $w>0$, where $\odot$ is the entrywise product.
Let $\lambda$ be normalized Lebesgue measure and $d\mu=g\,d\lambda$ with $g>0$ almost everywhere. All measures below are in normalized
coordinates, while $\nabla_i$ and $D_i^2$ differentiate in physical values, so each coordinate derivative brings a factor $1/w_{ij}$. Take a
rational $K>1$ that bounds all absolute physical values. The \emph{effective data} are computable endpoints and an algorithm that returns
rational polynomials $g_k$ with $\|g-g_k\|_1\le 2^{-k}$. Such polynomials exist for every $g$ by density, but the assumptions on $g$ alone do not
supply an algorithm for them.

Let $\mathcal P$ be the polytope of feasible allocations of Section~\ref{sec:model}: nonnegative matrices with column sums at most one, and with
row sums at most one for unit-demand bidders, whose values are nonnegative. In either model write $\mathcal V$ for the finite set of its
vertices. They are integral and include the empty assignment, and every point of $\mathcal P$ is a lottery over $\mathcal V$
(Lemma~\ref{lem:boxrestore}).

\paragraph{Primal rows.}
Record the moments of $X_{ij}=x_{ij}\lambda$ and $U_i=u_i\lambda$ on the normalized cube. The following hold Lebesgue-almost everywhere, the last
one on triples $(t,r,z)$ of two own reports and common rivals. Here $t$ and $r$ are normalized.
\[
 \begin{split}
 x&\in \mathcal P,\qquad 0\le u_i(t,z)\le (w_i\odot t)\cdot x_i(t,z),\\
 u_i(t,z)&\ge u_i(r,z)+(w_i\odot(t-r))\cdot x_i(r,z).
 \end{split} \tag{G.1}
\]
For the expected revenue $R$ impose, for every $k$,
\[
 \left|R-\sum_i\int g_k\,(v_i\cdot dX_i-dU_i)\right|\le mK\,2^{-k}. \tag{G.2}
\]
The bounds in (G.1) give $a_i\cdot x_i\le p_i\le v_i\cdot x_i$ and $|\sum_i p_i|\le mK$ by column capacity. Thus the rows (G.2) together say
exactly that $R$ is the expected revenue.

\paragraph{Dual rows.}
Record the moments of a signed vector measure $\Phi_i$, a nonnegative measure $\alpha_i$, a positive semidefinite matrix measure $M_i$, and one
common nonnegative cost measure $\Gamma$. For every polynomial $f$ and every vertex $Q$ impose
\[
 \int\nabla_i f\cdot d\Phi_i =
 \int(v_i\cdot\nabla_i f-f)\,d\mu+\int f\,d\alpha_i+\int D_i^2f:dM_i, \tag{G.3}
\]
\[
 \Gamma\ge Q\cdot\Phi,\qquad \Gamma(\Omega)=R . \tag{G.4}
\]
Equation (G.3) is \eqref{eq:balance} on the physical box. Its coefficients $\int(v_i\cdot\nabla_i f-f)\,d\mu$ are computable, since replacing $g$ by
$g_k$ changes them by at most $2^{-k}\max|v_i\cdot\nabla_i f-f|$. All rows therefore have computable coefficients. Condition (G.4) is an inequality of measures for each $Q$ and includes the singular
part of the scores. The optimal revenue does not enter these rows as a known number.

\subsection{From countably many rows to scalar tests}\label{G:s5}
\paragraph{Moments.}
Record $\int y^\beta\,d\eta$ for every multi-index $\beta$ and every measure component $\eta$ above. For a positive measure require nonnegativity
against every $y^\beta(1-y)^\gamma$. This suffices, because Bernstein polynomials of a nonnegative continuous function are nonnegative
combinations of these tests. In detail, let $\Lambda$ be the moment functional on polynomials and $B_k$ the Bernstein operator. Then
$\Lambda(B_k p)\to \Lambda(p)$ for each fixed polynomial $p$, since Bernstein approximation converges coefficient by coefficient in a space of
fixed degree (use the factorial moments of the binomial law). Thus $\Lambda$ is positive on nonnegative polynomials and
$|\Lambda(p)|\le \Lambda(1)\|p\|_\infty$. Extension and the Riesz representation give the measure.

Use these tests on all inequalities, including (G.1) after multiplication by Lebesgue measure. A report that does not occur in a term of a triple
integral integrates out by $\int_0^1 t^k\,dt=1/(k+1)$. Domination by $\lambda$ gives the densities of $X$ and $U$, with the bound $2mK$ for $U$.
Test $b^\top M_i b$ for rational vectors $b$, using symmetry and polarization. For the signed scores record two positive measures per component
whose difference is $\Phi_{ij}$. In (G.3) monomials suffice, by linearity and by polynomial approximation in $C^2$ on boxes, for instance with
Bernstein polynomials and the finite-difference formulas for their derivatives.

\paragraph{Bounds.}
The constant test in (G.3) gives $\alpha_i(\Omega)=1$, and the linear tests give $\Phi_{ij}(\Omega)=\int v_{ij}\,d\alpha_i$. The vertex with the
single entry $(i,j)$ in (G.4) bounds the positive variation of $\Phi_{ij}$ by $R\le mK$, hence its total variation by $V_\Phi=(2m+1)K$. Use the
Jordan decomposition for existence, and bound each of the two positive measures in the representation by $V_\Phi$. The test $f=|v_i|^2/2$ bounds
$\operatorname{tr} M_i(\Omega)$ by $mKV_\Phi$, using the actual variation of the difference and the nonnegativity of the other terms on the
right. Positivity bounds the variation of each matrix entry by the trace. The mass of $\Gamma$ is $R$. All moments therefore lie in known compact
intervals.

\begin{glemma}[The rows describe the optimal pairs]\label{G:rows}
The rows (G.1) to (G.4) with these bounds have a joint solution. In every joint solution $R$ is the optimal revenue $R^*$, the pair $(x,u)$ is an
optimal normalized auction up to null sets, and $(\Phi,\alpha,M)$ is a minimizing certificate of Theorem~\ref{thm:boxdual} at zero penalty.
\end{glemma}
\begin{proof}
Let $\rho=\mu+\sum_{ij}|\Phi_{ij}|$. The least cost measure for $\Phi$ is
\[
 dC_*=\max_{Q\in\mathcal V}\left(Q\cdot\frac{d\Phi}{d\rho}\right)d\rho ,
\]
and its mass is the dual objective \eqref{eq:dualobj} at $\tau=0$ with $\mathcal P$ in place of $\A$. Every $\Gamma$ as in (G.4) dominates $\Gamma_*$, as
one sees from a measurable partition according to a maximizing vertex. Theorems~\ref{thm:box} and~\ref{thm:boxdual} supply an optimal normalized
auction and a minimizing certificate of equal value, so the rows have a solution with $\Gamma=\Gamma_*$. Conversely, a pair as in (G.1) has a feasible
version at every report by Lemma~\ref{lem:boxrestore}, so $R\le R^*$. Weak duality gives $R^*\le \Gamma_*(\Omega)\le \Gamma(\Omega)=R$. Hence every
solution is optimal on both sides. The argument covers general joint laws and signed additive values, because the two theorems do.
\end{proof}

\paragraph{The test.}
Rescale all moments to a countable product of unit intervals and write the rows, each of which involves finitely many moments, as $\mathsf L_j(z)\le0$
with affine $\mathsf L_j$. Split equalities in two. Take a closed coordinate box $D$ obtained by finitely many rational cuts. Enumerate the finitely
supported lists $\lambda^k$, $k\ge1$, of nonnegative rational multipliers, and define
\[
 A_k(D)=\min_{z\in D}\sum_j\lambda_j^k \mathsf L_j(z),\qquad
 \Theta(D)=\sum_{k\ge1}2^{-k}\min\{1,[A_k(D)]_+\}. \tag{G.5}
\]
The minimum is a finite sum of endpoint terms: a coefficient $c$ contributes $\min(cl,cu)$ on the interval $[l,u]$. The series has a geometric
error bound, so $\Theta(D)$ is a real number with computable approximations from below and from above.

\subsection{How hard is exact selection?}\label{G:s6}
\begin{glemma}[An inconsistency test]\label{G:test}
$\Theta(D)=0$ if and only if the box $D$ contains a joint solution of the rows.
\end{glemma}
\begin{proof}
If there is a solution, evaluating at it shows that all $A_k(D)\le0$. Otherwise compactness gives a finite inconsistent list of rows. The image
of the box under the affine functions of this list is compact and convex and does not meet the closed negative orthant. Strict separation gives
nonnegative multipliers with a strictly positive minimum. A nearby list of nonnegative rational multipliers keeps this property, so $\Theta(D)>0$. No
grid of reports is used.
\end{proof}

The next statement restates Corollary~\ref{cor:finitebox} of the main text for the effective data used here.
\begin{gcorollary}[The optimal revenue is computable]\label{G:value}
There is one algorithm that computes $R^*$ to any requested precision from the effective data of Section~\ref{G:s4}, for all finite $n,m$ and
both allocation models.
\end{gcorollary}
\begin{proof}
Inconsistency of the rows in a box can be confirmed in finite time, by approximating $\Theta(D)$ from below until it is positive. For a requested
precision, enumerate the rational open intervals $(l,u)$ of that width. For each interval run the inconsistency tests for the additional rows
$R\le l$ and $R\ge u$, in parallel over all intervals. By Lemma~\ref{G:rows} every solution has $R=R^*$. So an interval with two successful tests
appears, and it contains $R^*$.
\end{proof}
Corollary~\ref{cor:finitebox} also gives a truthful auction of nearly optimal revenue. What the proof above adds is a test without a grid of
reports.

\paragraph{Selection with exact zero tests.}
To select one joint solution, pass repeatedly through the coordinates $1,\dots,j$ for $j=1,2,\ldots$ and bisect the interval of the current
coordinate. Keep the lower closed half if its value of $\Theta$ is zero, and otherwise the upper one. Fix the enumeration in advance, for example by
total degree, field index and lexicographic order, with $R$ first. Compactness of the nested boxes gives a single moment vector. Each requested
precision of a moment needs finitely many \emph{exact zero tests}, applied to the numbers $\Theta(D)$. In general, better approximations
do not decide whether a real number is exactly zero.

\begin{gtheorem}[Selecting moments is choosing a monopoly price]\label{G:select}
Consider two tasks. The first is to select, from the effective data of Section~\ref{G:s4}, the moments of one joint solution of the rows. The
second is to select a monopoly price for a strictly positive smooth density on $[0,1]$, given by algorithms for uniform approximations to the
density and each derivative. Each task reduces to the other: a uniform
algorithm solves it with the help of one solution of the other task. Each is equivalent in this sense to choosing a point of a nonempty closed
subset of $[1/4,3/4]$ that is presented by an enumeration of its open complement.
\end{gtheorem}
\noindent The last task is known as compact closed choice (Brattka, de Brecht and Pauly \cite{closedchoice}). The theorem concerns moments,
before any individual report is evaluated. Its lower bound already holds for one buyer and one good. In particular, for the density of
Theorem~\ref{G:smooth} no optimal allocation has computable moments, hence none is computable in $L^2$.
\begin{proof}
\emph{From a price to moments.} Encode the coordinates by binary digits, interleaved in the order of the bisection. Map the resulting bits $\epsilon_j$
to the Cantor point $1/4+\frac12\sum_{j\ge1}2\epsilon_j3^{-j}$. The bits can be computed from the point on the range of this map, since sibling Cantor
intervals are separated. Remove the Cantor gaps and every prefix for which (G.5) is strictly positive, using open neighborhoods that do not meet
the other cylinders of the same level. Running all tests in parallel enumerates the complement of a nonempty closed set. Steps 2 and 3 of the
proof of Theorem~\ref{G:smooth} attach a smooth law to this set. One monopoly price for that law is a point of the set, and it yields all
coordinates.

\emph{From moments to a point.} Given a closed set as in the statement, form the same law and apply the first task with one buyer and one good.
The moments of an optimal allocation give the measure $\nu$ of Section~\ref{G:s1} on the interior through $\int f\,d\nu=-\int f'x\,dt$ for smooth
$f$ with compact support. The last integral is computable from the moments by uniform polynomial approximation of $f'$. Start with $(1/8,7/8)$ and
keep one of the two overlapping open two-thirds intervals with positive mass, which is confirmed by a positive integral of a smooth bump on it.
The nested closures yield a point of the closed set by Lemma~\ref{G:mix}.

\emph{From a point to a price.} The maximizers of a computable smooth revenue function on a compact interval form a closed set whose complement
can be enumerated, since the maximum is computable by uniform approximation. Rescaling the interval reduces the second task to the choice of a
point. This completes the reductions.
\end{proof}

\subsection{Reading the moments at every report}\label{G:s7}
Theorem~\ref{thm:box} and Lemma~\ref{lem:boxrestore} already give a rule at every report, by limits and countably many tests. What is added here is a
fixed number of layers of one test, and scores that are selected jointly with the allocation.

This section and the next describe an exact rule that is \emph{conditional on} an additional operation $\mathsf Z(a)=\one_{\{a=0\}}$ for nonnegative reals
given by approximations, also for reals that were computed with earlier uses of $\mathsf Z$. To test countably many decidable conditions $P_j$ at once,
use $\mathsf Z(\sum_{j\ge1}2^{-j}\one_{\neg P_j})$. Negation gives countable disjunctions. A comparison $b\le c$ is $\mathsf Z([b-c]_+)$. This specifies the
additional operation, including the case of equality. It does not turn it into an ordinary algorithm.

\paragraph{Utilities from integrals of polynomials.}
For a measure $\eta$ write $\eta[h]=\int h\,d\eta$. For $N\ge1$ let
\[
 k_N(t,r)=\frac{(1-(t-r)^2)^N}{\int_0^1(1-(t-s)^2)^N\,ds},\qquad
 \Pi_N(y,y')=\prod_{\ell=1}^d k_N(y_\ell,y'_\ell).
\]
Put $u_{iN}(y)=U_i[\Pi_N(y,\cdot)]$ and $x_{iN}(y)=X_i[\Pi_N(y,\cdot)]$. These are finite sums of moments at each $N$, and the denominator is a finite
polynomial integral. Uniformly in $t$ it is at least $c/\sqrt N$, as one sees on a one-sided interval of length $1/(2\sqrt N)$. The kernel $k_N$ is
bounded by $C\sqrt N e^{-N(t-r)^2}$, so its first absolute moment about $t$ is of order $N^{-1/2}$.

Average (G.1) with independent own draws about $t$ and $r$ and \emph{the same} rival draw about $z$. With a constant that depends only on the box
and the dimension,
\[
 u_{iN}(t,z)\ge u_{iN}(r,z)+(w_i\odot(t-r))\cdot x_{iN}(r,z)-O(N^{-1/2}). \tag{G.6}
\]
Capacity holds jointly at every smoothed profile. The lower and upper bounds on utility in (G.1) hold up to an error of the same order. Exchanging
$t$ and $r$ gives a Lipschitz bound in own reports up to such an error.

\paragraph{Keep or discard an entire rival slice.}
Call $z$ \emph{good} for $i$ if the sequence $u_{iN}(t,z)$ is Cauchy at every rational own vector $t$. On a good slice, finite nets and (G.6) give uniform
convergence in $t$ to a continuous function $u_i^*(t,z)$. For precision $2^{-k}$ take the first $N$ for which all later pairs differ by at most
$2^{-k}$ at the requested point, and return the $N$th term. The Cauchy test has the form $\forall k\,\exists N\,\forall p,q\ge N$ and uses the
comparison above. On a slice that is not good, set the entire row of the allocation and its utility to zero, and put $u_i^*=0$.

\begin{glemma}[Utilities on good slices]\label{G:slices}
For each bidder $i$ almost every rival vector is good, and $u_i^*=u_i$ almost everywhere.
\end{glemma}
\begin{proof}
The Gaussian bound gives convergence at the Lebesgue points of the densities, by integration over concentric annuli. In detail, near such a point the total
variation of the error from replacing the measure by its local density times volume is $o(r^d)$ on balls of radius $r$. On radii $2^j/\sqrt N$ the
resulting errors are dominated, up to a factor that tends to zero, by a summable multiple of $2^{jd}e^{-4^{j-1}}$ for $j\ge1$. The innermost ball
uses the uniform bound, and the far tail decays exponentially. By Fubini, on almost every rival slice the sequence converges at a dense set of
own types to $u_i$. By (G.6) this is enough for convergence at every own type.
\end{proof}

\subsection{Corrected scores, joint ties and payments}\label{G:s8}
\paragraph{Allocation.}
At the report $y$ take $q\in \mathcal P$ with zero rows for the bidders whose slice is not good. For each other row impose, for every rational normalized own report
$r$,
\[
 (w_i\odot(r-y_i))\cdot q_i\le u_i^*(r,y_{-i})-u_i^*(y_i,y_{-i}). \tag{G.7}
\]
Select $q$ by the test (G.5) and bisection with preference for the lower half in the finite cube of entries, now with the local rows (G.7) and capacity.

\paragraph{Scores.}
Use the vector
\[
 s_N(y)=\frac{\Phi[\Pi_N(y,\cdot)]}{\mu[\Pi_N(y,\cdot)]},
\]
whose denominator is positive. If the sequence is Cauchy, take its limit $s$ by the precision rule of Section~\ref{G:s7}, and otherwise put
$s=0$. Keep $s$ if $s\cdot q=\max_{Q\in\mathcal V}s\cdot Q$, and set it to zero otherwise.

\paragraph{Lottery.}
Enumerate the affinely independent lists of at most $d+1$ vertices in $\mathcal V$, in order of size and then lexicographically. Use the first list
whose barycentric equations for $q$ give nonnegative weights with sum one, and give each listed vertex its weight.

\paragraph{Payments.}
In the outcome $Q$ charge bidder $i$ the amount $v_i\cdot Q_i-u_i^*(y)$.

\begin{gtheorem}[A conditional exact rule at every report]\label{G:conditional}
Let the data of Section~\ref{G:s4} be given for a law of Theorem~\ref{thm:box}, with additive bidders or with unit-demand bidders and nonnegative
values. Suppose the test $\mathsf Z(a)=\one_{\{a=0\}}$ is available for nonnegative reals given by approximations. Then seven nested layers of $\mathsf Z$ determine,
at every profile, an allocation, a lottery over integral assignments, outcome payments and corrected scores, by the instructions of
Sections~\ref{G:s4} to~\ref{G:s8}. The resulting Borel auction is feasible, dominant-strategy truthful in expectation over the seller's lottery,
individually rational in every truthful outcome, and revenue maximizing among all measurable, dominant-strategy truthful, ex post individually
rational auctions. The allocation maximizes the corrected scores at every profile. Almost everywhere these scores are the ordinary part of a
minimizing certificate of Theorem~\ref{thm:boxdual}.
\end{gtheorem}
\begin{proof}
\emph{Allocation.} To see that the rows for $q$ are consistent, take a joint accumulation point of $x_N(y)$, apply (G.6), and set the rows on slices that are not good to
zero. No search over auctions is made at the reported profile. By continuity (G.7) holds for all test types. At almost every joint report the
utility is differentiable in own type on each good slice. At such interior points the supporting physical slope is unique. Differentiation of $X$
and (G.6) show that it is the original $x_i$ almost everywhere. All selections are Borel, since they are made by countably many tests.

\emph{Scores.} The differentiation argument for Lemma~\ref{G:slices} applies to signed measures as well, and the singular part has density
zero almost everywhere. Since $g>0$ almost everywhere, the ratio recovers the density of the absolutely continuous part of $\Phi$ with respect to $\mu$ almost
everywhere. By Theorem~\ref{thm:boxdual} the final reset affects at most a null set. This fixes a representative at every report and leaves the full measure in (G.3) unchanged. The scores alone
need not select a truthful tie, which is why the allocation is chosen from (G.7).

\emph{Lottery.} Convex hull representation and removal of affine dependence show that the list exists. All positive weights are on maximizing vertices, since otherwise the weighted score would
fall below the maximum. The vertices are integral by Lemma~\ref{lem:boxrestore}: additive vertices assign each good to at most one bidder, and unit-demand vertices are partial
matchings.

\emph{Incentives and optimality.} The expected payment is $v_i\cdot q_i-u_i^*(y)$. At truth each outcome gives the utility $u_i^*(y)\ge0$. For a deviation the expected
utility is at most the truthful utility by (G.7), or it is zero throughout a discarded slice. Capacity holds outcome by outcome. In the unit-demand model an auction
that gives several goods to one bidder is covered by the reduction to the reported favorite in Lemma~\ref{lem:boxrestore}. The rule agrees almost everywhere with the selected
solution of the rows, so Lemma~\ref{G:rows} gives global optimality.

\emph{Layers.} Layer 1 selects the moments. Layer 2 compares terms of the kernel sequences. Layers 3 to 5 handle the quantifiers of the Cauchy tests, with rational
reports and precision combined. Layer 6 selects $q$ from (G.7). Layer 7 checks the compatibility of the scores and the signs of the barycentric weights, with fixed rational inverses.
\end{proof}

\noindent\emph{This is not an algorithm.} No program can perform the exact zero test $\mathsf Z$ on all inputs, and by Theorem~\ref{G:smooth} no algorithm can
replace it here on all inputs. Already layer 1 can involve a test that no algorithm decides. The number seven bounds the nesting of zero tests and
says nothing about cost.

\subsection{Two uniform bidders: the optimal auction when one bidder has two low values}\label{G:s9}
From here to the end of Section~\ref{G:s12}, except in Corollary~\ref{G:sampler}, both bidders are additive and all four values are independent unit uniforms. Set
\[
 a=\frac23,\qquad c=\frac{2-\sqrt2}{3},\qquad b=a+c=\frac{4-\sqrt2}3,\qquad
 E=[0,1/3]^2 .
\]
\begin{gtheorem}[The optimal auction when one bidder reports both values at most $1/3$]\label{G:region}
\emph{Two additive bidders, two goods, four independent unit uniforms.} There is an auction on the whole type space that maximizes revenue among all measurable,
dominant-strategy truthful, ex post individually rational auctions, lotteries included, and that has the following outcome at \emph{every} profile in
which at least one report lies in $E$. This event has probability $1-(8/9)^2=17/81$. The bidder with the report in $E$ receives and pays zero. The
other bidder, with report $(x,y)$, takes a maximizing branch of
\[
 U(x,y)=\max\{0,\ x-a,\ y-a,\ x+y-b\}, \tag{G.8}
\]
with equal probabilities on the maximizing branches, and pays the price of the branch, which is $0,a,a,b$ respectively. If both reports are in $E$, both
bidders are excluded.

Some minimizing certificate of the full two-bidder problem has, at every such profile, zero scores for the bidder with the report in $E$ and the scores
(G.10) for the other one.
\end{gtheorem}
The proof ends in Section~\ref{G:s12}. The theorem prescribes the auction only on the stated profiles and asserts that it extends to an optimal auction.
The rule on these profiles is not an auction by itself, because a bidder in $E$ who faces a rival outside $E$ could deviate to reports at which no
formula is given.

\paragraph{What was known and what is added.}
By Theorem~\ref{thm:recursive} and the paragraph on two goods in Section~\ref{sec:unibench}, every optimal auction already agrees with this allocation and
these payments at almost every such profile. Three things are added: a version that is valid at every single profile, ties and
boundaries included; the expanded formula (G.10) for the scores; and the proof that these scores belong to a minimizing certificate of the full
problem.

\paragraph{What explicit means.}
At rational or real algebraic reports all comparisons with $1/3$, $a$, $b$ and $c$ are decidable, so the outcome is computed exactly. For a report that is given
only by approximations, the comparisons at the boundaries are not decidable.

For a fixed rival let $f$ be a nonnegative convex utility on the square with slopes in $[0,1]^2$. By \eqref{eq:boundary} its conditional revenue is
\[
 \mathcal L(f)=\int_0^1[f(1,s)+f(s,1)]\,ds-3\int_{[0,1]^2}f. \tag{G.9}
\]

\begin{glemma}[Inserting the menu at every such profile]\label{G:insert}
Every optimal auction that is valid at every report can be changed, without loss of revenue, into an optimal auction with the prices and allocations of Theorem~\ref{G:region} at every
profile with a report in $E$.
\end{glemma}
\begin{proof}
Start from an optimal auction that is valid at every report (Theorem~\ref{thm:main}). First charge each bidder the additional fee $d_0=f(e)$, $e=(1/3,1/3)$, on every rival slice, as in Section~\ref{sec:gexcl}. Here is the argument in the uniform case. A supporting slope $q\ge0$ at $e$ shows
$f(t)\ge d_0$ whenever $q\cdot(t-e)\ge0$. This event has probability at least $2/3$, by the calculation for weighted sums in the proof of
Proposition~\ref{prop:excl}. The case of zero slope is immediate. Thus $\mathcal L(\min(f,d_0))\le 2d_0-3\cdot\frac23d_0=0$. Replace $f$ by $(f-d_0)_+$, keep the old slopes only where $f>d_0$, and use zero elsewhere.
This preserves truthfulness, only frees capacity and weakly raises revenue. It removes every report in $E$, including the boundary, because $f$ is nondecreasing. Apply it to both bidders of an optimal auction at once. The result is still optimal.

Now replace the entire own menu of each bidder by (G.8) whenever the \emph{rival} belongs to $E$, in the spirit of Theorem~\ref{thm:recursive}. The menu (G.8) also excludes $E$, since $a>1/3$ and $b>2/3$. The change
depends only on the rival's report, so it preserves all comparisons of own reports. The rival receives nothing, so capacity holds. The conditional revenue cannot fall, by Lemma~\ref{G:onebuyer}.
\end{proof}

\paragraph{Example.}
At the reports $(9/10,c)$ and $(1/5,1/4)$ the first bidder is indifferent between good 1 alone and the pair. The allocation probabilities are $(1,1/2)$. The charge
is $2/3$ or $(4-\sqrt2)/3$, each with probability $1/2$. The truthful utility is $7/30$ in either outcome.

\subsection{A direct formula for the two corrected scores}\label{G:s10}
Against a rival in $E$ put $s_1(x,y)=S(x,y)$ and $s_2(x,y)=S(y,x)$. With $r_+=\max(r,0)$ the formula is
\[
 S(x,y)=
 \begin{cases}
 3(x-a)_+,&y\le c,\\[2pt]
 \frac32\big(\min(x,a)-b+y\big)_+
       +\big(3-\frac92(y-c)\big)(x-a)_+,&c<y<a,\\[2pt]
 \frac94\big(\min(x,a)-c\big)_+^2+\frac32(x-a)_+,&y\ge a .
 \end{cases} \tag{G.10}
\]
This is the averaged field $\bar W$ of Section~\ref{sec:unibench} in closed form, with a choice at the boundaries. A score is positive exactly when every maximizing branch
of (G.8) contains that good. The menu resolves the zero scores.

\begin{glemma}[The scores of a single buyer]\label{G:onebuyer}
\emph{Two uniform goods.} The scores (G.10) with $\alpha=3\one_{\{U=0\}}\,dx\,dy$ and $M=0$ solve (G.3) for a single buyer. They prove that the menu (G.8) is optimal among
all truthful menus, lotteries included. Its revenue is
\[
 R_1=\frac49+\frac{2\sqrt2}{27}.
\]
\end{glemma}
\begin{proof}
Let $\mathcal Z=\{U=0\}$ and $W=\{x,y\ge c,\ x+y\ge b\}$, and write $S_x(x,y)=\partial_x S(x,y)$ almost everywhere. In the first singleton region $x>a$,
$y<c$, one has $S_x(x,y)=3$ and $S_x(y,x)=0$. The transpose covers the second one. On $W$, if both values are below $a$ or both above, the two
derivatives are $3/2$ each. For $x<a<y$ they are $\frac92(x-c)$ and $3-\frac92(x-c)$, and the other cross region is symmetric. All are
nonnegative, since $a-c=\sqrt2/3$. Thus
\[
 S_x(x,y)+S_x(y,x)=3\one_{\mathcal Z^c}\quad\text{a.e.},\qquad
 S(0,y)=0,\quad S(1,y)=1 .
\]
The last equality uses $1-a=1/3$ and $\frac94(a-c)^2=1/2$. Integration along each coordinate gives, for smooth tests and also for Lipschitz convex
utilities,
\[
 \int \nabla f\cdot s=\mathcal L(f)+3\int_{\mathcal Z} f .
\]
This is (G.3) with the stated $\alpha$ and $M$. Every feasible $f$ has $\mathcal L(f)\le \int(s_1+s_2)$, with equality at (G.8), because $U$ vanishes on $\mathcal Z$ and every good with a positive score is sold. This proves optimality,
also against arbitrary lotteries.

Each singleton region has area $(1-a)c$, and $|W|=(1-c)^2-(a-c)^2/2$. Hence $R_1=2a(1-a)c+b|W|$, which is the stated number.
\end{proof}

\paragraph{Revenue and examples.}
The event in Theorem~\ref{G:region} contributes
\[
 \frac{2R_1}{9}=\frac8{81}+\frac{4\sqrt2}{243}
\]
to expected revenue. The factor $2/9$ counts each of the two possible inactive rivals, and the overlap in which both are inactive earns zero. This amount, approximately $0.12204467$, is only a part of the optimal revenue.

\begin{center}\small
\begin{tabular}{@{}llll@{}}\toprule
Own report & Scores & Allocation & Expected payment\\\midrule
$(9/10,1/10)$ & $(7/10,0)$ & $(1,0)$ & $a$\\
$(4/5,4/5)$ & $(7/10,7/10)$ & $(1,1)$ & $b$\\
$(9/10,c)$ & $(7/10,0)$ & $(1,1/2)$ & $(a+b)/2$\\
$(a,c)$ & $(0,0)$ & $(2/3,1/3)$ & $(a+b)/3$\\
\bottomrule\end{tabular}
\end{center}

\subsection{Why these scores fit a global minimizer}\label{G:s11}
Optimality of a conditional problem does not by itself give a part of a minimizing certificate for the full problem. We prove that (G.10) does, by relaxing capacity for a moment. Write
$O_i=\{y:y_i\in[0,1/3)^2\}$, which is relatively open in the four-dimensional cube. In a continuous field $q$ let row $i$ be unrestricted on $O_i$. At each
profile require the remaining rows to be nonnegative and to have column sums at most one. Denote this closed convex set of fields by
$\mathcal B$.

\begin{glemma}[The scores of the weak bidder vanish]\label{G:weak}
\emph{Two bidders, two goods, independent unit uniforms.} There is a minimizing certificate $(\Phi,\alpha,M)$ of the full problem with $\Phi_i|_{O_i}=0$ as a measure for both bidders $i$.
\end{glemma}
\begin{proof}
\emph{The relaxation has the value $R^*$.}
Maximize the sum over bidders of (G.9), integrated over rivals, over smooth nonnegative utilities that are convex in own coordinates and whose joint own gradient
lies in $\mathcal B$. The supremum is at least $R^*$ by smoothing an optimal auction as in Theorem~\ref{thm:dual}. For the reverse, on each slice replace $f$ by the maximum of zero and all tangent
planes based outside $[0,1/3)^2$. This envelope equals $f$ outside the removed square and is no larger inside. It is convex and nondecreasing with slopes in
$[0,1]^2$. The upper edges are unchanged, so (G.9) weakly increases. The envelope is measurable, since a countable dense family of base points in the closed
complement suffices.

Apply the fee of Lemma~\ref{G:insert} to the envelope, and choose zero on the entire closed low square. Wherever the new utility is positive, the old
tangent at the reported type is still a support, since that type lies outside the low square. Use the original gradient there, and zero elsewhere. This gives an auction that is feasible
and truthful at every report, with weakly higher revenue. Thus the supremum is exactly $R^*$.

\emph{Separation.}
In the product of the spaces of continuous functions for values, symmetric matrices and gradients put
\[
 \mathcal Tf=(f,D^2_{\rm own}f,\nabla_{\rm own} f),\qquad
 \mathcal C=C_+\times C_{\rm psd}\times\mathcal B
\]
with one value and one own Hessian per bidder. Write $J(f)$ for the integrated revenue. The interior of $\mathcal C$ meets the image of $\mathcal T$: take
each $f_i$ equal to a positive constant plus a sufficiently small positive multiple of $\sum_j(t_j+t_j^2)$. Separate this interior from the convex set
$\{\mathcal Tf:J(f)>R^*\}$ by a nonzero continuous functional $\Lambda$, oriented so that
\[
 \sup_{\mathcal C}\Lambda\le\inf_{J(f)>R^*}\Lambda(\mathcal Tf).
\]
Here the closure of the interior is $\mathcal C$. Varying $f$ along $\ker J$ and scaling show that $\Lambda \mathcal T=\beta J$ with $\beta\ge0$. If $\beta=0$, a point in the interior of $\mathcal C$ maximizes a nonzero linear functional, which is
impossible. Rescale to $\beta=1$.

By the representation of functionals by measures and boundedness above on the positive cones, $\Lambda=(-\alpha,-M,\Phi)$ with $\alpha\ge0$ and $M\succeq0$. Its identity on smooth functions
is (G.3). Its support cost on ordinary continuous feasible fields is at most $R^*$, because these fields belong to $\mathcal B$. By the formula with continuous fields in the proof of
Theorem~\ref{thm:dual}, this cost is the full dual objective, including singular parts. Weak duality forces equality, so the certificate is minimizing. Arbitrary signed continuous changes of row $i$
with support in $O_i$ preserve $\mathcal B$. Hence $\Phi_i|_{O_i}=0$.
\end{proof}

\subsection{Patching, replication and scope}\label{G:s12}
\begin{proof}[Proof of Theorem~\ref{G:region}]
Lemma~\ref{G:insert} gives the auction. For the scores start with the certificate of Lemma~\ref{G:weak}. For $i\ne j$ restrict the identity (G.3) of bidder $i$ to $O_j$. This is legitimate, because multiplying a test by a smooth function of the rival's report only
does not affect its own derivatives. The resulting signed measures on rival reports are equal, so they can be restricted to any Borel set of rival reports. The cost of the certificate
on $O_j$ involves only row $i$, since the other scores vanish there. It is at least $|E|R_1$. To see this, test the restricted identity with smooth
approximations of (G.8) in own type, obtained by contracting the square and smoothing. Their gradients lie in $[0,1]^2$, the participation and curvature terms are
nonnegative, and the revenue converges to $|E|R_1$.

Replace all three measures of row $i$ on $O_j$ by the certificate of Lemma~\ref{G:onebuyer} times the uniform law of the rival restricted to the low square. Its cost is exactly
$|E|R_1$. Its scores vanish on the overlap $O_i\cap O_j$, so the replacements for the two bidders do not interfere. They preserve (G.3) and cannot raise the total
cost. Weak duality forces equality, and the new certificate is minimizing. Give the ordinary scores the same formulas on the boundaries of the low squares, which are null sets. This convention
leaves the singular parts unchanged.
\end{proof}

\paragraph{Selecting this version in the conditional rule.}
For the uniform example start with Sections~\ref{G:s4} to~\ref{G:s8} and add the restrictions $\Phi_i|_{O_i}=0$. They can be imposed by tests against
monomials times $\prod_{j=1}^2(1/3-y_{ij})_+$, a multiplier that is positive exactly on $O_i$. Use uniform polynomial approximations with explicit
errors, multiplied by the variation bound $V_\Phi$, to express each equality by countably many closed linear rows. For a Lipschitz test with constant $L$ in $d$ variables, Bernstein approximation of degree $k$ in each variable has error at most $L\sqrt{d/(4k)}$, by the bound on the
binomial variance. Lemma~\ref{G:weak} shows that the enlarged system is consistent.

Apply the changes of Lemma~\ref{G:insert} to the selected auction. Where the utility after the fee is positive, the expected payment is the old one plus the fee. Where it is zero, the bidder receives and pays
zero. Off the inserted menus use the outcome payments of Section~\ref{G:s8}. Replace the scores as in the proof above, and keep the old ordinary scores elsewhere unless they are
incompatible with the new allocation, in which case use zero. By Theorem~\ref{thm:boxdual} this last convention changes at most a null set. The event that both reports are
outside $E$ has probability $64/81$. There the construction still requires exact zero tests. We claim no formula and no ordinary algorithm for these
reports. Theorem~\ref{G:smooth} does not decide whether one exists for uniform values.

\paragraph{What the programs check.}
The programs in \prog{exact/} check the algebra of (G.8) to (G.10), the contribution to revenue and the lotteries at ties, and they evaluate the auction of Theorem~\ref{G:region} at
rational reports and at the stated cutoffs. They also check the examples of Section~\ref{G:s15}. The arguments on separation, computability and selection are mathematical proofs. No numerical
test is used as evidence for them.

\paragraph{Random sampling does not help.}
\begin{gcorollary}[Sampling the outcome]\label{G:sampler}
For the law of Theorem~\ref{G:smooth}, no algorithm with access to fair random bits samples the sale decision of an optimal auction with the correct probability at every rational report and
halts almost surely at each of them.
\end{gcorollary}
\begin{proof}
Such an algorithm would also compute the sale probability. Enumerate its terminating strings of coin flips and add up separate lower bounds for sale and for no sale, until the
remaining mass is below the requested error. This contradicts Theorem~\ref{G:smooth}.
\end{proof}

\subsection{An exact family with several bidders and goods}\label{G:s13}
In the following setting the calculation gives a short rule. The same setting carries the obstruction over to a market with genuine competition.

\begin{gtheorem}[An exact family]\label{G:family}
Let $n\ge m\ge2$ and let all values be independent. Assign a distinct designated bidder $j$ to each good $j=2,\ldots,m$. The other bidders, including bidder 1, are called
ordinary. Fix $D,\delta,L>0$ and $H$ with
\[
 H-2L>\delta,\qquad H-L>D+\delta .
\]
For a designated bidder $j$ let $v_{jj}$ be uniform on $[H,H+L]$ and $v_{j1}$ uniform on $[0,D]$. Every value of a bidder for a good among $2,\ldots,m$ that is not designated to that bidder has a positive
continuous density on a compact interval contained in $[0,\delta]$. The first value of each ordinary bidder $i$ has a positive continuous density on $[0,B_i]$, $B_i>0$.

Then the following auction is optimal among all dominant-strategy truthful, ex post individually rational auctions, in the additive and in the unit-demand
model.
\begin{enumerate}
\item Each designated good goes to its designated bidder at the price $H$.
\item The score of an ordinary bidder $i$ for good 1 is the ironed score $\bar\phi_i$ of Theorem~\ref{thm:iron}. The score of a designated bidder for good 1 is $(2v_{j1}-D)_+$ in the additive model.
\item Good 1 goes to the largest strictly positive score for good 1, among all bidders in the additive model and among the ordinary bidders in the unit-demand model. It is withheld if there is no positive
score, and ties go to the lowest bidder index. The winner pays the infimum of the winning reports, with the rivals' reports fixed, in addition to any payment for a designated good.
\end{enumerate}
\end{gtheorem}

\paragraph{The scores.}
Give every value of goods $2,\ldots,m$ that is not designated the value itself as score. For a designated bidder write $z=v_{j1}$ and $h=v_{jj}$. The two remaining scores are
\[
\begin{array}{c|cc}
 &s_{j1}& s_{jj}\\\hline
\text{additive}& (2z-D)_+ & h-2(H+L-h)\one_{\{z<D/2\}}\\
\text{unit demand}& z &2h-H-L .
\end{array}
\]
If the first values of the ordinary bidders are uniform, their scores are $2t-B_i$. For arbitrary laws of these values the ordinary ironing step keeps the selection problem of
Section~\ref{G:s2}, although all other scores are elementary.

\subsection{Proof of the family and a two-good obstruction}\label{G:s14}
\begin{proof}[Proof of Theorem~\ref{G:family}]
\emph{Incentives.} Each allocation of a single good is monotone in the own value for that good, and the assignment of a designated good does not depend on the reports. The critical prices therefore give dominant-strategy truthfulness and ex post individual rationality,
by addition over the goods in the additive model. In the unit-demand model the two groups of bidders receive different goods, so no bidder receives two.

\emph{Score maximization.} In the additive model each designated bidder's score for the designated good is at least $H-2L>\delta$ and so exceeds all other scores for that good. For unit demand compare entire
matchings. In any matching move all missing designated bidders back to their designated goods at once. If $k>0$ of these edges were missing, the added weight is at least $k(H-L)$, and the
removed weight is at most $k\delta+D$, because there is only one first good. The improvement is strict. Hence every maximizing matching gives each designated good to its
designated bidder. Only good 1 and the ordinary bidders remain, and the largest strictly positive ordinary score, or no sale, is optimal there. In
the additive model the rule for good 1 maximizes the score of that good among all bidders.

\emph{Certificate for a designated additive bidder.}
Hold all other coordinates fixed. The divergence in $(z,h)$ of the two displayed scores is three off the line $z=D/2$. The normal component across this line is continuous. At
$z=0$ and $z=D$ the first score equals $z$, and at $h=H+L$ the second equals $h$. At $h=H$ it equals $H-2L\one_{\{z<D/2\}}$. Integration by
parts on the rectangle therefore gives
\[
 \E_{z,h}[\nabla f\cdot s]=
 \E_{z,h}[v\cdot\nabla f-f]+\frac{2}{D}\int_0^{D/2} f(z,H)\,dz ,
\]
where the coordinates with unchanged scores cancel. This is (G.3) with zero curvature. At $h=H$ and $z<D/2$ the bidder's utility in the auction is zero, so the participation term
vanishes.

\emph{Certificates for the other bidders.}
For a designated unit-demand bidder integrate only in $h$, with the usual uniform virtual value and participation at $h=H$, again at zero utility. For ordinary bidders integrate only
in the first value, with the one-dimensional certificate of Theorem~\ref{thm:iron}. With all other reports fixed, their allocation is constant inside each open ironing interval,
and their utility is zero at first value zero. Hence all slack terms vanish, and the four equality tests of Theorem~\ref{thm:boxdual} give global optimality.
\end{proof}

\begin{gtheorem}[The obstruction with two bidders and two goods]\label{G:twotwo}
Take $n=m=2$, $H=4$ and $D=L=\delta=1$ in Theorem~\ref{G:family}. Let $v_{11}$ have the law of Theorem~\ref{G:smooth} and let $v_{12}$ be uniform on $[0,1]$. In the additive and in the
unit-demand model the following holds.
\begin{enumerate}
\item No optimal auction has allocation probabilities whose moments $\int y^\beta x_{ij}\,dy$ are computable uniformly in $\beta$.
\item No algorithm that reads bit streams for independent uniform normalized reports and independent fair random bits halts almost surely and samples, for almost every report, the allocation of one fixed optimal auction.
\end{enumerate}
\end{gtheorem}
\begin{proof}
\emph{1.} Write $z=v_{21}$ and $h=v_{22}$, and take any optimal auction. By Theorem~\ref{thm:boxdual} its allocation maximizes the total score almost everywhere, so good 2 goes to bidder 2 almost everywhere by the strict margin. For fixed
$(v_{12},z,h)$ the effective charge $p_1-v_{12}x_{12}$ of bidder 1 for the first good satisfies the one-dimensional incentive and participation constraints in $v_{11}$. Its expectation over $v_{11}$ is at most that of
$\bar\phi_1(v_{11})x_{11}$. The difference is nonnegative on each slice and has mean zero at an optimum, since the bound by the total score is attained. For $z<1/2$,
score maximization gives $\bar\phi_1(v_{11})x_{11}=(\bar\phi_1(v_{11}))_+$ almost everywhere in either model. So on almost every such slice the first good earns the monopoly optimum $1/8$, and Lemma~\ref{G:mix} applies.

The average of $x_{11}$ over these reports $(v_{12},z,h)$ is therefore a mixture of optimal threshold distributions, all carried by $\mathcal K$. Computable joint moments would give computable moments of this
curve, by approximating the indicator of $z<1/2$ in $L^1$ by polynomials, since $0\le x_{11}\le1$. The second part of the proof of Theorem~\ref{G:select} would then compute a point of $\mathcal K$, a contradiction.

\emph{2.} Suppose there were such an algorithm. To compute a Lebesgue moment of $x_{11}$, run it on independent uniform reports and check whether the allocation gives good 1 to bidder 1. In addition require that a further independent
uniform draw falls below the given monomial of the report, which is decided almost surely by approximation. The probability of the joint event is the moment. Enumerating terminating prefixes
as in Corollary~\ref{G:sampler} computes it, which contradicts part 1. The law and Lebesgue measure have the same null sets, so the argument also covers almost sure termination under the actual law. If
a unit-demand auction assigns a set of goods, keep only the reported favorite as in Lemma~\ref{lem:boxrestore}, which is almost surely unambiguous.
\end{proof}
Rival slices of measure zero can be altered, so the theorem does not force an outcome at a specified rational report of the rival.
It says nothing about four unit uniforms.

\subsection{Exact examples}\label{G:s15}
\begin{gproposition}[Two polynomial laws with opposite decisions]\label{G:poly}
On the unit interval let
\[
 S_{\pm}(p)=1-p\ \pm\ 4(2p-1)^3[4p(1-p)]^6,\quad
 f_\pm=-S_\pm',\qquad R_\pm=pS_\pm .
\]
The two densities are above $1/5$ on $[0,1]$. The survival functions and their first two derivatives agree with those of the uniform law at $0$, $1/2$ and $1$, and both laws have mean $1/2$.
Under both laws the raw virtual value $p-S(p)/f(p)$ vanishes at $1/2$. Each law has a unique monopoly price. At the report $1/2$ every optimal auction sells under $S_-$ and withholds under $S_+$.
\end{gproposition}
\begin{proof}
The integrals of $S_\pm$ are $1/2$ by odd symmetry of the perturbation, and the derivatives at $0,1/2,1$ follow from its zeros there. The program \prog{exact/verify.py} checks $f_\pm>1/5$ by counting roots of
polynomials with rational coefficients. One has
\[
 R_-(3/8)=\frac{537488355}{2147483648}>\frac14,\qquad
 R_+(5/8)=\frac{560269605}{2147483648}>\frac14 .
\]
On the opposite half each revenue is at most $1/4$ by the sign of the perturbation. The program divides the revenue derivative by $2p-1$ and counts two
simple roots on the favored half and none on the other. Since $R_\pm''(1/2)=-2$, only the outer one on the favored half is a local maximum there. So each law has a unique monopoly price, below $1/2$ for $S_-$ and above for $S_+$. Lemma~\ref{G:mix} gives the last claim.
\end{proof}
Theorem~\ref{G:queries} treats an arbitrary finite list of questions. This fixed example shows why even an exact zero of the unadjusted virtual value does not settle the decision.

\begin{gcorollary}[Two uniform first values and a high second value]\label{G:high}
Take the parameters of Theorem~\ref{G:twotwo}, with $v_{11}$ uniform on $[0,1]$ instead. In the additive model an optimal auction sells good 1 by a second-price auction with reserve $1/2$. In
the unit-demand model only bidder 1 can buy good 1, at the price $1/2$. In both models bidder 2 always buys good 2 at the price $4$. The optimal revenues are
\[
 R_{\rm add}=4+2\int_{1/2}^1(2t-1)t\,dt=4+\frac5{12},\qquad
 R_{\rm unit}=4+\int_{1/2}^1(2t-1)\,dt=4+\frac14 .
\]
\end{gcorollary}
\begin{proof}
This is Theorem~\ref{G:family} with the scores $2v_{11}-1$ and $(2v_{21}-1)_+$ for good 1. Good 2 earns $4$, and the expected positive part of the largest eligible score for good 1 gives the integrals.
\end{proof}
For example, take $(v_{11},v_{12})=(7/10,3/5)$ and $(v_{21},v_{22})=(4/5,9/2)$. In the additive model bidder 2 wins both goods and pays $47/10$ in total. With unit
demand bidder 1 pays $1/2$ for the first good and bidder 2 pays $4$ for the second. The capacity restriction changes both who wins and what the seller collects. The
separated intervals here differ from the four unit uniforms of Sections~\ref{G:s9} to~\ref{G:s12}.

\setcounter{section}{10}
\renewcommand{\thesection}{\arabic{section}}
\renewcommand{\theHsection}{how.\arabic{section}}
\section{How this work was carried out}\label{sec:how}

\subsection{Version 1.5}

{\sloppy Version~1.5 adds Section~\ref{sec:exactrule} with Theorem~\ref{thm:exact}, Appendix~\ref{app:exact} with the
statements G.1 to G.19, a list of the new calculations in Appendix~\ref{app:source}, and the programs in \prog{exact/}.
The new results say what can and what cannot be computed about an optimal auction at a given report. The use of AI systems in this
work is described in the statement reproduced in Section~\ref{sec:record}.

The new material was read completely in two parts, each by one reader, against the statements of this text that it uses. No statement was found to be false. The
readings led to these changes:
\begin{itemize}
\item Theorem~\ref{G:smooth} now names its scope: one buyer, one good, one fixed density, and one program for all rational reports. The text says what this leaves open: a single given report, the uniform law, and other
fixed numbers of bidders and goods. Theorem~\ref{G:queries} names its class of densities and the inputs on which the algorithm must stop.
\item The formula for the expected payment at a rational report, used in the proof of Theorem~\ref{G:smooth}, is derived. It had been stated for almost every report only.
\item The dual rows are shown to have computable coefficients, and the inputs of the pricing task in Theorem~\ref{G:select} are stated, with the consequence for moments.
\item The conditional rule is stated as Theorem~\ref{G:conditional}, with the remark that it needs a test that no program can perform and is not an algorithm.
\item Theorem~\ref{G:region} says that it describes an optimal auction on the whole type space, and that the rule on the stated profiles is not an auction by itself.
\item The comparison of matchings in the proof of Theorem~\ref{G:family} has its last step, for good 1. The second part of Theorem~\ref{G:twotwo} speaks of one fixed optimal auction, since the optimum need not be unique.
\item Symbols that have another meaning in the main text were renamed or declared local.
\end{itemize}
Three results of the appendix restate or extend earlier ones, and the text says so. Corollary~\ref{G:value} restates Corollary~\ref{cor:finitebox}. A rule at every report by limits and countably many tests was
already given by Theorem~\ref{thm:box} and Lemma~\ref{lem:boxrestore}. The outcome in Theorem~\ref{G:region} was already known up to null sets, by Theorem~\ref{thm:recursive} and Section~\ref{sec:unibench}. What is added there is the
validity at every single profile, the expanded score formula, and the proof that the scores belong to a minimizing certificate of the full problem.

The three programs in \prog{exact/} were read in full before they were run. They only compute and print. The run used Python~3.11.0 with SymPy~1.14.0. The program
\prog{exact/verify.py} ended without an error, and its output is the same as the stored \prog{exact/checks.txt}. All its checks are exact, without floating-point numbers. They cover the
polynomial laws of Proposition~\ref{G:poly}, the example of Corollary~\ref{G:high}, the algebra and the revenue of the score formula (Lemma~\ref{G:onebuyer}), the probability $17/81$ in
Theorem~\ref{G:region}, the divergence identities in the proof of Theorem~\ref{G:family}, and the rule of that theorem for $n=m=2$ with uniform first values. The last check uses 150
grid profiles in each of the two models, with misreports of the first value only. The other two programs evaluate a rule at a given profile and are not checks. Their results for three examples agree with the text.

A separately written exact test of \prog{exact/uniform_region.py} used 83 profiles at which a bidder reports both values at most $1/3$. The tests include 28 cases with ties. Feasibility, participation in every
outcome of the lottery and the menu (G.8) were confirmed. In 27,536 comparisons with misreports, truthful reporting was never worse. Misreports that lead to a profile at which both bidders report outside $[0,1/3]^2$ could not be
tested, because the program has no rule there. That part rests on the written proof. All 64 tested profiles of this kind and 6 malformed inputs were refused.

The following rest on written proofs only: Theorems~\ref{G:smooth} and~\ref{G:queries}, the selection of moments (Theorem~\ref{G:select}), the conditional rule (Theorem~\ref{G:conditional}), for which there is no program, the optimality
of the auction in Theorem~\ref{G:region} on the whole type space, and Theorem~\ref{G:family} in general. For two uniform goods no rule is computed at the profiles, of total probability $64/81$, at which both bidders report outside $[0,1/3]^2$.

There is no formal proof verification. The author is responsible for the content and for any errors. The results have not yet been peer
reviewed.\par}

{\setlength{\emergencystretch}{8em}

\textbf{Status of the results added in version 1.5:}
\begin{itemize}
\item Theorem~\ref{thm:exact} (what can be computed about an optimal auction): analytic. It collects results of Appendix~\ref{app:exact}. Item 2 is conditional on an exact zero test.
\item Theorem~\ref{G:conditional} is conditional on exact zero tests, which are not algorithms in general.
\item Proposition~\ref{G:poly}: computer-assisted, by exact root counts in \prog{exact/verify.py}.
\item The other statements of Appendix~\ref{app:exact}: analytic. They use Theorems~\ref{thm:main}, \ref{thm:box}, \ref{thm:boxdual} and~\ref{thm:iron},
Lemma~\ref{lem:boxrestore}, Proposition~\ref{prop:excl} and the smoothing and continuous-field formula in the proof of Theorem~\ref{thm:dual}.
The programs in \prog{exact/} check the algebra of the explicit formulas.
\end{itemize}

\textbf{Limits of version 1.5:} The obstruction holds for two specially constructed laws, one with one buyer and one good and one with two bidders and two goods. It does not concern unit uniforms. The explicit rule for two
bidders and two uniform goods covers reports of total probability $17/81$. The conditional rule is not an algorithm, and nothing is said about running times.

\textbf{Programs added in version 1.5:} \texttt{python3 exact/verify.py} runs all checks and prints the lines stored in \prog{exact/checks.txt}. It needs
Python~3 with SymPy. The older suites and their stored outputs are unchanged. The numbering check in \prog{revision/} now also covers version~1.4.

\textbf{Changes from version 1.4:} Besides the additions above, the abstract, the introduction, the reading guide, the description of the scope
and the paragraph on the least-norm selection in Section~\ref{sec:diameter} gained short passages on the new material, Section~\ref{sec:ledger} gained one sentence, one reference was added, and this section was rearranged. No numbered
statement or equation of versions~1.0 to~1.4 changed or was renumbered.

}

\subsection{Record of versions 1.0 through 1.4}\label{sec:record}
The accounts below are reproduced as published. The first is that of version~1.4. The second is that of version~1.3, and ``this version'' there means
version~1.3.

\paragraph{Version 1.4.}

{\sloppy Version~1.4 adds Section~\ref{sec:detopt} with Theorem~\ref{thm:detopt}, Appendix~\ref{app:detopt} with the
statements F.1 to F.138, a list of the new calculations in
Appendix~\ref{app:source}, and the programs in \prog{deterministic/}. The new results concern two bidders, two goods and
independent uniform values. They say what a deterministic auction would have to satisfy in order to be optimal
among all truthful auctions, without assuming that the bidders are treated alike. The use of AI systems in this
work is described in the statement reproduced in Section~\ref{sec:record}.
The stored calculations of Appendix~\ref{app:detopt} were run again and reproduce the stored results. The certificate of
Theorem~\ref{F:conditional-ceiling} was checked with integers and rational numbers. The numerical search that produced it was not repeated.

Appendix~\ref{app:detopt} was read in seven parts. The reading found one faulty step in the draft, shared by the proofs of six
statements. After a rise of one bidder's price for the first good at an unchanged price for the pair, the proofs bounded the
second price of one bidder only, and a third unit of the second good could have been sold in the mixture of the two bidder orders, where two are available. The six statements appear here in corrected form.
In the notation of the appendix, with $A=2/3$:
\begin{itemize}
\item Theorem~\ref{F:stair}: the two schedules differ from the identity by $o((t-A)^2)$, not $o((t-A)^3)$, and the bound on
the length of the constant intervals is $C(b-A)g$ instead of $C(b-A)^2g$.
\item Theorem~\ref{F:nojumps}: condition (F.58) has a second line, so that it bounds the second prices of both bidders.
\item Theorem~\ref{F:jointgap}: the second test concerns the order with the lower height, and the part on discounts assumes that this order has no drop.
\item Corollary~\ref{F:driftslope}: it now assumes that the order with the lower height has no drop.
\item Theorem~\ref{F:followgap}: it has the same new assumption, and the second case of its proof, with two equations, was removed.
\item Theorem~\ref{F:highdir}: the order of the two schedules is now assumed.
\end{itemize}
Of these six statements, the results collected in Theorem~\ref{thm:detopt} use only Theorem~\ref{F:nojumps}. Its corrected hypothesis
holds at both places where they use it, in part 3 of Theorem~\ref{F:lowboth} and in Corollary~\ref{F:halflocal}. Smaller gaps in the proofs of
Theorems~\ref{F:common}, \ref{F:eliminate} and~\ref{F:onesideclip} were closed, and one sentence in the statement of the last was corrected.

There is no formal proof verification. The results of Atashbar (2026a) used in Appendix~\ref{app:detopt} are
inputs. The cited statements were compared with version~1.4 of that text, but their proofs were not derived again. The author is
responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

{\setlength{\emergencystretch}{8em}

\textbf{Status of the results added in version 1.4:}
\begin{itemize}
\item Theorem~\ref{thm:detopt} (conditions on a deterministic optimum): computer-assisted. It collects results of
Appendix~\ref{app:detopt}. Items 1 to 4 are conditional on the existence of a deterministic optimum, which is open.
\item Theorems~\ref{F:splitcharge}, \ref{F:imbalance}, \ref{F:quadprice} and~\ref{F:conditional-ceiling}:
computer-assisted, by the programs in \prog{deterministic/}. The reductions from continuous values to integers are
proved in the text.
\item The other statements of Appendix~\ref{app:detopt}: analytic arguments that use the computer-assisted results of
Appendix~\ref{app:reserve} and of Atashbar (2026a), and, where they are cited, the four theorems just named.
\end{itemize}

\textbf{Limits of version 1.4:} The question whether lotteries are necessary for two bidders and two uniform goods
without bidder symmetry is not decided. The revenue ceiling of Theorem~\ref{F:conditional-ceiling} holds only
under its price conditions. The constant $\eta$ of Theorem~\ref{thm:detopt} is not explicit.

\textbf{Programs added in version 1.4:} \texttt{sh deterministic/rerun.sh} runs all calculations of
Appendix~\ref{app:detopt} and compares each output with the stored one. It needs a POSIX shell, Python~3 with SymPy and a GNU
C++17 compiler. The older suites and their stored outputs are unchanged. The numbering check in \prog{revision/} now
also covers version~1.3.

\textbf{Changes from version 1.3:} Besides the additions above, the abstract, the introduction, the reading guide and the
description of the scope gained short pointers to the new material, Section~\ref{sec:ledger} gained one paragraph, the reference to
Atashbar (2026a) now names its version~1.4, and this section was rearranged. No numbered statement or equation of versions~1.0
to~1.3 changed or was renumbered.

}

\paragraph{Version 1.3.}

{\sloppy Version~1.3 adds Theorems~\ref{thm:box} to~\ref{thm:ddt}, Lemmas~\ref{lem:boxrestore}
to~\ref{lem:boxtransfer}, Propositions~\ref{prop:boxface} to~\ref{prop:gkexp} and
Corollaries~\ref{cor:finitebox} and~\ref{cor:ddt}, with the subsections that contain them, and the table of
Section~\ref{sec:ledger}, which records the distributional scope of every numbered statement of
versions~1.0 to~1.2. The new results extend the construction to values on different compact intervals with
general densities, including a joint density positive almost everywhere, and to unit-demand bidders; they
give the dual on physical boxes, carry the exclusion, lottery and recovery results to unequal laws, and
derive the ironed scores for one good, the transport dual for one buyer, the menu for two truncated
exponentials and the straight-jacket auction in score form. These results, their proofs and the programs
were obtained with \mbox{Astra~6.3} (OpenAI) under the author's direction, and separate checks were made
with \mbox{Claude Fable~5.2} (Anthropic): the new material was read in five separate readings, one for each
part of the text; the new checks of the script \prog{verify_revision.sh} were run again from a copy, step by
step, and gave the stored outputs; and the references new in this version were compared with their
sources. The old suites, \prog{verify.sh} and \prog{reserve/verify.sh}, were not run again for this
version, since their programs, certificates and stored outputs are unchanged. The program
\prog{buyer/discover.py}, which found the calibrated list, was not run; it is not needed, since
\prog{buyer/verify_sja.py} checks the list on its own. Of the new references, the bibliographic data of
Cai, Devanur and Weinberg (2016), Cai, Daskalakis and Weinberg (2013), Carroll (2017) and Haghpanah and
Hartline (2021) were confirmed from the publishers' records and the arXiv pages; their full texts could
not be opened. Theorem~6 and
Corollary~3 of Basford and Condorelli (2026) were compared with the text; their proofs were not checked.
Corollary~2 of Giannakopoulos and Koutsoupias (2018) was confirmed in the arXiv version only, not in the
journal version. These readings led to corrections: the abstract names the class of auctions (dominant-strategy
incentive compatible and ex post individually rational), says that the rule is implicit in general and that
unit-demand values are nonnegative; Theorem~\ref{thm:box} requires the proxy boxes to lie in $[-K,K]$,
names the reverse map that moves the lift to the original box and states that the moved lift is truthful
and ex post individually rational there, names the optimum for the law $\mu$ on the original box, says
that its dyadic averages are normalized Lebesgue averages, and names the norm of its least-norm limit;
Lemma~\ref{lem:boxrestore} names its space and the measure of its null sets; the multipliers of the
unit-demand response and the cycle budget of Section~\ref{sec:weighted} are renamed; Lemma~\ref{lem:boxrepair}
states its conclusions and the meaning of $y/r_*$, and its proof shows that the repaired pair meets the
hypothesis of Lemma~\ref{lem:boxtransfer}; the proof of Lemma~\ref{lem:boxstop} writes out the score bound;
the payment bound of Section~\ref{sec:transferbox} names the bound on widths; Lemma~\ref{lem:boxtransfer}
is stated for auctions feasible at every report, under the histogram law and with histogram weights; one
step of the convergence proof of Theorem~\ref{thm:box} is restated for a penalty that changes with the
stage; Theorem~\ref{thm:boxdual} states which vertices an optimal allocation uses and which matchings
count, and its proof smooths in normalized coordinates; in Section~\ref{sec:gexcl} six symbols are renamed
to avoid clashes with earlier notation, the bound $p_i\le1/2$ needed by the quantile argument is stated,
the inactive sets are placed in the exclusion box, the quantities of the deletion argument are taken for the
given laws, and the hypotheses that Proposition~\ref{prop:gexcl} uses are named; in
Sections~\ref{sec:random} and~\ref{sec:accuracy} the dependence of the finite test on the law data is
stated, the simple lottery witness and the propagation to larger bidder counts are restricted to the uniform
model with a substitute for other laws, the change of measure in Proposition~\ref{prop:garrays} is
described, the independence assumption of the three new subsections is stated in one form, a density
approximation and the constants of the $m$-dimensional bound in the proof of Proposition~\ref{prop:gentilt}
are defined, the group in Proposition~\ref{prop:gdiam} applies one permutation of goods to all bidders, the
remark after Corollary~\ref{cor:orbitgap} now states the equality of Proposition~\ref{prop:symdiam} for
every subgroup and gives the reason, a density ratio is renamed, the deficit used in the search of
Proposition~\ref{prop:gdiam} is given, and one paragraph says which unnumbered estimates use the uniform
grid; Theorem~\ref{thm:iron} writes out the minimizing certificate, explains its derivative convention, names
the two slacks that vanish, and its least-norm claim cites Theorem~\ref{thm:boxdual}; Theorem~\ref{thm:ddt}
assumes a density positive almost everywhere and compares its convex order with that of Daskalakis,
Deckelbaum and Tzamos; one letter in the straight-jacket proof is renamed; the straight-jacket result is
credited to Basford and Condorelli in the introduction and in Sections~\ref{sj:one}
and~\ref{sec:unibench}, and
their preprint is dated and said not to be refereed; Section~\ref{sec:computed} says that only its last column
bounds the continuous optimum, reports the uninformative certified interval of its coarse stage, defines its
grid step and smoothing width, and says why the grid value exceeds the optimum; two formulas of
Sections~\ref{sec:computed} and~\ref{sec:unibench} name their terms, and the comparison with the Bayesian
interval gives its reason; the literature review cites Cai, Daskalakis and Weinberg (2013), Cai, Devanur
and Weinberg (2016), Carroll (2017) and Haghpanah and Hartline (2021) and says how the scores here differ;
the citation of Giannakopoulos and Koutsoupias names the version whose numbering it uses; and the preamble
of the table in Section~\ref{sec:ledger} names the rows that also hold for joint densities and unit demand.
The author has read the statements of the new results and followed the overall structure of the proofs,
but has not checked every argument line by line. The author is responsible for the content and for any
errors. The results have not yet been peer reviewed.\par}

{\setlength{\emergencystretch}{8em}

\textbf{Status of the results added in version 1.3:} Each new analytic statement was re-derived in one
separate reading. Followed in outline only, not re-derived in full: in the straight-jacket proof of
Section~\ref{sj:one}, the monotonicity of the prices after the cap, the product form of the purchase
regions and the trade probability. The Bayesian upper column of Table~\ref{tab:bench} was not recomputed
by hand in this version.
\begin{itemize}
\item Theorem~\ref{thm:box} (heterogeneous values and general joint densities): proved; analytic. The
programs in \prog{weighted_code/} compute small finite stages exactly; they illustrate the construction and
are not premises of the proof.
\item Lemmas~\ref{lem:boxrestore} (normalization, completion and matching), \ref{lem:boxrepair} (weighted
cycle repair), \ref{lem:boxstop} (weighted stopping bound) and~\ref{lem:boxtransfer} (two weighted
comparisons): proved; analytic.
\item Proposition~\ref{prop:boxface} (the weighted optimal face) and Corollary~\ref{cor:finitebox} (a finite
certificate without a penalty): proved; analytic. \prog{weighted_code/unpenalized.py} solves the finite
problem of the corollary for the example of Section~\ref{sec:computed}.
\item Theorem~\ref{thm:boxdual} (attainment and allocation at a score margin): proved; analytic.
\item Propositions~\ref{prop:gexcl} (a common box and a coupling), \ref{prop:garrays} (weighted finite
obstructions and selection), \ref{prop:gentilt} (a weighted deterministic interval and lottery bounds)
and~\ref{prop:gdiam} (weighted diameter and orbit tests): proved; analytic. They assume bidders independent
of each other.
\item Theorem~\ref{thm:iron} (the ironed scores): proved; analytic. The numbers of the ironing example
($52/15$, $209/60$ and the loss $1/60$) are checked in exact arithmetic by \prog{ironingcheck/check.py}.
\item Theorem~\ref{thm:ddt} (one-buyer scores and convex order) and Corollary~\ref{cor:ddt} (the finite-menu
test): proved; analytic. The certificate of the menu on $[4,16]\times[4,7]$ (score cost $88/9$) is checked
by \prog{ironingcheck/check.py}, which tests the balance identity on all monomials of degree at most ten.
\item Proposition~\ref{prop:gkexp} (two truncated exponentials): proved; analytic. No program checks it.
\item The straight-jacket result of Section~\ref{sj:one} (unnumbered) is due to Basford and Condorelli
(2026) and is rederived here in score form. It is analytic for every number of goods given Theorem~6 of
Basford and Condorelli (2026), a preprint not yet refereed. For at most 82 goods that input is replaced by
the computer-assisted check \prog{buyer/verify_sja.py}, which verifies outward integer intervals for the
calibrated list and for 78 capped price lists.
\item The grand-bundle result of Section~\ref{sj:high} (unnumbered): proved; analytic. No program checks it.
\item The numbers of Section~\ref{sec:computed} (unnumbered): computer-assisted, by
\prog{weighted_code/unpenalized.py} (grid optimum), \prog{weighted_code/integrate_lift.py} (lift revenue)
and \prog{weighted_code/face_bound.py} (bounds on the continuous optimum). The last program computes the
upper bound formula only; its validity rests on the argument in the text.
\item The table of Section~\ref{sec:ledger} records scope only and is not a theorem.
\end{itemize}

\textbf{Limits of version 1.3:} The general results assume a law with a density positive almost
everywhere on a compact box; atoms and unbounded supports are not covered. The optimal rule is implicit in
general: it is the limit of finite stages, and there is no finite stopping rule for the allocation at an
arbitrary report. Sections~\ref{sec:gexcl}, \ref{sec:garrays}, \ref{sec:gentilt} and~\ref{sec:gdiam} and
Theorem~\ref{thm:iron} assume bidders independent of each other. Only additive and unit-demand values are
treated. Bayesian incentive compatibility is not treated, apart from the one-good comparison in the proof
of Theorem~\ref{thm:iron} and the Bayesian upper bounds of Table~\ref{tab:bench}.
The constants of Propositions~\ref{prop:gentilt} and~\ref{prop:gdiam} grow as the smallest density
decreases. Theorems~7 to~10, Propositions~3 and~8 to~10, Lemmas~5 to~14 and Corollaries~6 to~10 remain
results for the uniform model or for equally weighted grids, as marked U in Section~\ref{sec:ledger}; so do
the numerical interval for two bidders and two goods and Table~\ref{tab:bench}. The straight-jacket result
for more than 82 goods rests on Theorem~6 of the preprint of Basford and Condorelli (2026). In the example
of Section~\ref{sec:computed} the certified interval of the coarse stage is uninformative.

\textbf{Programs added in version 1.3:} \prog{weighted_code/} holds the weighted score iteration and lift
(\prog{general_scores.py}, \prog{general_lift.py}, \prog{run_general.py}), its tests against exhaustive
enumeration (\prog{test_general.py}) and the three programs of Section~\ref{sec:computed}. The files in
\prog{ironingcheck/} verify the one-good example on $[3,6]$ and the one-buyer menu on
$[4,16]\times[4,7]$. \prog{buyer/verify_sja.py} gives the integer intervals of Section~\ref{sj:one}, and
\prog{buyer/sja_roots.txt} holds the list it checks. \prog{revision/check_numbering.py} compares the text and
number of every numbered statement and equation of versions~1.0 to~1.2 with the current text, and the rows of
the scope table with \prog{revision/Scope.csv}. \texttt{sh verify\_revision.sh} runs these checks and
compares each output with the stored one; \texttt{sh verify\_revision.sh all} also runs the two old suites.
The new checks use Python~3.11 or later and its standard library only; the longest, \prog{buyer/verify_sja.py},
takes about two minutes. The numerical examples do not establish convergence or incentive compatibility in
the continuum; those conclusions rest on the proofs.

\textbf{Changes from version 1.2:} Version~1.3 adds the statements listed above in
Sections~\ref{sec:restorebox}, \ref{sec:weighted}, \ref{sec:transferbox}, \ref{sec:boxrecover},
\ref{sec:boxdual}, \ref{sec:gexcl}, \ref{sec:garrays}, \ref{sec:gentilt}, \ref{sec:gdiam},
\ref{sec:ironing}, \ref{sec:ddt} and~\ref{sec:gkexp}; new subsections on the straight-jacket auction in any
dimension, the grand bundle on shifted boxes and a heterogeneous two-bidder calculation; the table of
Section~\ref{sec:ledger}; six references; and the programs listed above. The subtitle is now ``Virtual
Values and Dominant Strategies for Any Number of Additive or Unit-Demand Bidders with General Value
Densities''. No numbered statement or equation of versions~1.0 to~1.2 changed or was renumbered. The
abstract, the introduction and the literature review were rewritten for the general model; the remark after
Corollary~\ref{cor:orbitgap} now states the equality of Proposition~\ref{prop:symdiam} for every subgroup;
the benchmark discussion credits the straight-jacket result to Basford and Condorelli; and this section
gained the account above, while the record of versions~1.0 to~1.2 below is kept as published.

}

\paragraph{Versions 1.0 to 1.2.}
The account below is the record of versions~1.0 to~1.2 as published in version~1.2. Its references to the
abstract, the programs and the checks concern those versions only.

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems,
\mbox{Astra~6.3} (OpenAI) and \mbox{Claude Fable~5.2} (Anthropic), along with his own AI modeling tool,
Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under
the author's direction and step-by-step guidance. The author chose the problem, directed the work at each
stage, decided which results to pursue and set the standards of verification. Under that direction the
results, their proofs, the programs and the first version of the text were obtained with Astra, building on
the author's earlier text (Atashbar, 2026a); separate checks, made with \mbox{Claude Fable~5.2}, went through
the proofs in separate readings, one for each part of the text, reran from a copy every check
of the script \prog{verify.sh} (the optional search programs were not run), recomputed the lower end of the certified interval for two bidders and two goods with a separately
written program, and compared the cited results with their sources, and led to corrections: the abstract
now states the setting and the class of auctions among which the rule is optimal; the claim on separate
reserves is restricted to two or more goods, in the abstract and in Section~\ref{sec:bench}; the common
exclusion region is stated for almost every rival report; the gap on the three-value grid is described as
the result of an exact computation; the hypothesis of the lower comparison of Section~\ref{sec:transfer}
(nonnegative utilities and prices) is stated; the limit allocation of Theorem~\ref{thm:main} is named as the
revenue-maximizing allocation of least $L^2$ norm, its parameters are assigned to the iteration and to the
transfer, and its recovery step is said to use the allocation averages as well; the reason why walk
utilities vanish at the least grid point is given; the source of the lower bound zero in the proof of
Theorem~\ref{thm:main} is named; two clashes of notation in Sections~\ref{sec:incentives}
and~\ref{sec:recover} and three in Appendix~\ref{app:upper} are removed; the zero set and the maximality
statement after Proposition~\ref{prop:allface} are made exact; the binomial identity after
Theorem~\ref{thm:recursive} now defines $R_n$ and starts its upper bound from an exact optimum; the reserve of
a sure bundle is stated as a lower bound; Theorem~\ref{thm:recursive} is stated for every optimal auction;
the quantitative bound in the proof of Theorem~\ref{thm:gap} is derived from the penalized comparison, not
from duality; the one-buyer, two-good menu and its calibration are credited to their sources; the sentence on
known single-buyer optima is restated; the bidders of the composite lower bound of Section~\ref{sec:bench} are
named; the earlier variations combined in Appendix~\ref{app:lower} are named one by one; one sentence on the
pair in Appendix~\ref{app:lower} is restated and one missing step in its revenue computation is added; the
comparison with the dual of Atashbar (2026a) and the report of its lottery result for symmetric optimizers are
corrected; and in the references one link is pinned to a release, three titles are completed, bibliographic
data are added and the sentences on Okada and Mikami (2026) and Thelen (2026) are corrected. The threshold
program of Appendix~\ref{app:upper} was rerun from a copy that reads its input array already decompressed;
its two outputs agree with the stored ones digit for digit. For version~1.1 the added text was again
read in separate readings, one for each part, and every quick check of \prog{verify.sh}, including those of the ten new programs, was run
again from a copy and gave the stored outputs; the threshold program, unchanged since version~1.0 together with its input and output, was not run a second time. For version~1.2 the new appendix was read in two separate readings, one for each half, and the three supplementary notes in a third; the eight checks of \prog{reserve/verify.sh} were run again from a copy and gave the stored outputs. These readings led to further
corrections: the abstract now names the class of auctions, states that the threshold rule needs a positive
penalty, says that nested limits specify the deterministic and the least-randomized optimal auctions, and
states the grid convention of the finite examples; the coupling of purchases after
Corollary~\ref{cor:jointcouple} is stated for unrestricted optimizers whose menus are deterministic and
supermodular; Proposition~\ref{prop:jointlaw} names normalized utilities and the continuous test functions
of its order; the parameters of the two-good multiplier in Corollary~\ref{cor:amplify} are named and a
monotonicity claim in its proof is corrected; the density claim of Proposition~\ref{prop:selectdet} names
the two sets; a letter with three meanings in the proof of Corollary~\ref{cor:intensity} is replaced and
its near-tie step is written out; a threshold in the proof of Theorem~\ref{thm:tilt} is renamed; in
Section~\ref{sec:accuracy} the nearest-integer step of the one-dimensional test is corrected, the remark on
subgroups is restricted to what is proved, the lottery frequency in Corollary~\ref{cor:orbitgap} is
defined and two steps of the payment bound are written out; the robustness check of
Appendix~\ref{app:lottery} says that its density is constructed; and Appendix~\ref{app:source} names the two supplementary notes and their assumptions. The readings of version~1.2 led to the following corrections in Appendix~\ref{app:reserve}: the bidder whose first singleton price defines the prohibited set is named; in the proof of Lemma~\ref{lem:prices} the joint decrease of the two upgrades is stated; in the proof of Lemma~\ref{lem:prem} the case $H<A$ of the edge derivative is named and the intermediate prices are said to be used only as values of a polynomial; the two bounds on the onset value in the proof of Theorem~\ref{thm:reserve} are derived separately; the proof of Lemma~\ref{lem:exclusions} says that its contradictions rest on certified integer computations; the menu $(A,A,b_*)$ of Section~\ref{sec:Esep} is derived as the menu of the optimal auction rather than as the unique best deterministic reply; the lower bound on the upgrades at the start of Section~\ref{sec:Elocal} is derived; the constant of Corollary~\ref{cor:twosided} is renamed $M_0$, so that $M$ denotes only the common threshold; Corollary~\ref{cor:fullband} is cited by number; the common value of the four thresholds is stated; the rounding of the field weights, the fee loss rate in the proof of Theorem~\ref{thm:common} and a bundle exclusion in the threshold check are justified; and the conditional revenue ceilings are said not to bound every deterministic auction. The three supplementary notes of version~1.2 were corrected likewise: one title now states the result, the hypotheses of the two premium comparisons are completed, a tilted plane and a missing bound are written out, a displayed implication is made unambiguous, the reply whose limiting revenue is used is named, and the cited lemma of an earlier note is located. The author has read the statements of the results and
followed the overall structure of the proofs, but has not checked every argument line by line. The
line-by-line verification was delegated to a second AI system, \mbox{Claude Fable~5.2}, which checked the
arguments in separate readings and corrected them where needed. The author is responsible for the content
and for any errors. The results have not yet been peer reviewed.\par}

{\setlength{\emergencystretch}{8em}

\textbf{Status of the results:} Every numbered statement and the main unnumbered results stand as follows.
The analytic statements of Sections~\ref{sec:intro} to~\ref{sec:bench} and of the appendices were each
re-derived in one separate reading. The measurability details of Lemma~\ref{lem:restore} and the compactness
step in the proof of Theorem~\ref{thm:gap} that uses the theorem of Aldous and Hoover were followed in outline,
not re-derived in full. The same holds for the measurability of the selections of
Proposition~\ref{prop:selectdet} and of the couplings of Corollary~\ref{cor:jointcouple}, for the array
argument of Theorem~\ref{thm:gap} as reused in Theorem~\ref{thm:diameter}, and for the reverse inequality of
Proposition~\ref{prop:symdiam} (the jointly exchangeable array and its coloring and jitter steps). The cited
form of Corollary~7.23 of Kallenberg (2005) was confirmed through a secondary source only, and the cited form
of its Theorem~7.22 was not checked against the book. For the menu eliminations behind
Propositions~\ref{prop:threebythree} to~\ref{prop:eight}, the completeness of the candidate menu lists was
checked by reading the enumeration ranges, which the slice test justifies. Every number that a program of the repository produces was recomputed and agrees with
the text. Two numbers are quoted and are not produced by a program of the repository: the Bayesian interval
of Section~\ref{sec:bench}, taken from Atashbar (2026b), and the value $0.8765143484197$ for Jiarui Fang's
earlier rule in Appendix~\ref{app:source}, taken from Atashbar (2026a). In Appendix~\ref{app:reserve} the bound $0.876908$ of the threshold check is the revenue of the feasible auction of Atashbar (2026a), taken from that text; the programs only test the computed bound against it. The proofs have not been formally
verified.
\begin{itemize}
\item Theorem~\ref{thm:main} (construction and global optimality): proved in Sections~\ref{sec:incentives}
to~\ref{sec:recover}; the proof is analytic. The programs \prog{code/scores.py} and \prog{code/lift.py}
compute small finite stages exactly; they illustrate the construction and are not premises of the proof.
\item Lemmas~\ref{lem:restore} (relaxing and restoring comparisons), \ref{lem:repair} (truthful repair),
\ref{lem:stop} (finite stopping) and~\ref{lem:loss} (transfer error): proved; analytic.
\item Proposition~\ref{prop:allface} (all optimal allocations by changing the center): proved; analytic.
\prog{code/center_test.py} makes exact checks with an asymmetric center.
\item Theorem~\ref{thm:dual} (virtual surplus and curvature): proved; analytic.
\item Proposition~\ref{prop:excl} (a common exclusion region): proved; analytic.
\item Theorem~\ref{thm:recursive} (deleting inactive bidders): proved; analytic. The binomial identity
after it is argued in the text and carries no number.
\item Proposition~\ref{prop:jointlaw} (a joint restriction on optimal menus) and
Corollary~\ref{cor:jointcouple} (one coupling for all optimal menus): proved; analytic.
\item Theorem~\ref{thm:gap} (finite obstructions and least lottery frequency): proved; analytic. No finite
decision algorithm for the equality case is proved.
\item Corollary~\ref{cor:amplify} (binomial amplification): proved; analytic.
\item Proposition~\ref{prop:selectdet} (constructing two optimal auctions): proved; analytic. It supplies no
effective stopping criterion for its nested limits.
\item Theorem~\ref{thm:tilt} (two goods, including bundle premiums): proved; analytic. The grid value $T_b$
is a finite computation; \prog{code/tilted.py} computes it for $b\le3$, and these values are not used in
the text.
\item Corollaries~\ref{cor:cubic} (a cubic bound on lottery frequency) and~\ref{cor:intensity} (how far
the probabilities must be from zero or one): proved; analytic.
\item Proposition~\ref{prop:noquant} (a limit of common representative rounding): proved; analytic.
\item Theorem~\ref{thm:diameter} (diameter and effective recovery): proved; analytic.
\prog{code/stability.py} checks the one-dimensional value $B_{k,k^2}=3/(2k)$ and implements the rational
test for tiny grids.
\item Proposition~\ref{prop:symdiam} (symmetric diameter): proved; analytic. Its reverse inequality was
followed in outline, as stated above.
\item Corollary~\ref{cor:orbitgap} (orbit denominators and asymmetric lotteries): proved; analytic.
\item Proposition~\ref{prop:parity} (three-point obstruction): computer-assisted. \prog{code/check_grids.py}
checks the stored primal and dual grid certificates in exact rational arithmetic, and \prog{code/parity.py}
derives the contradiction modulo two.
\item The interval $0.87697798291547<\opt_{2,2}<0.87791789145341$ (unnumbered): computer-assisted. The lower
bound rests on the rational rule and the proof of Appendix~\ref{app:lower} and on exact quadrature by
\prog{code/lower.py}; the price search behind the rule was numerical. The upper bound rests on the argument of
Appendix~\ref{app:upper} and on the integer computation of \prog{code/upper.cpp}.
\item The bounds of Table~\ref{tab:bench} (unnumbered): computed by \prog{code/benchmarks.py}, rounded
outwards. The one-good formula of Section~\ref{sec:bench} is the known result of Myerson (1981); the
one-buyer, two-good menu is proved there by an explicit calibration.
\item Proposition~\ref{prop:threebythree} (three bidders and three items): computer-assisted.
\prog{code/idle.py} applies the slice test, and \prog{code/check_grids.py} checks the grid certificates.
\item Proposition~\ref{prop:twogoods} (two goods suffice on finite grids): computer-assisted.
\prog{code/check_grids.py} checks the unrestricted values and the integral optima of the smaller grids, and
\prog{code/two_goods.py} makes the menu eliminations.
\item Proposition~\ref{prop:eight} (exact two-bidder eight-point gap): computer-assisted.
\prog{code/menu8.py} checks the deterministic rule stored in \prog{certificates/menu8.txt}, and
\prog{code/eight.py} makes the exact search for the upper bound.
\item The finite-grid values of Appendix~\ref{app:lottery} (unnumbered): computer-assisted, checked by
\prog{code/check_grids.py} against stored primal and dual certificates. The minimum lottery frequency $2/81$
on three unequally spaced values and the revenue with lotteries on at most $k$ profiles (unnumbered) are
computer-assisted, by \prog{code/check_unequal.py} and by \prog{code/frontier.py} with
\prog{certificates/frontier.json.gz}. The robustness check outside the uniform model is analytic.
\item Appendix~\ref{app:reserve}: all its statements are necessary conditions on a deterministic auction
that attains the optimum for two bidders and two goods. Arguments of Atashbar (2026a) (its Theorems 87, 142,
277 and~278 and the integer witness of its Theorem~93) are adapted with the variations written out, so no
statement is conditional on a result of that text taken as a premise. Lemmas~\ref{lem:prices}
to~\ref{lem:prem}, \ref{lem:jump} to~\ref{lem:rank} and~\ref{lem:compare}, and the price bound $15/32$ of
Lemma~\ref{lem:discountlow}: proved; analytic. Lemma~\ref{lem:exclusions}: proved; computer-assisted, by \prog{reserve/code/check_reserve.py} and
\prog{reserve/code/check_large.py} with their replays \prog{reserve/code/replay_reserve.py} and
\prog{reserve/code/replay_large.py}, the certificates of \prog{reserve/certificates/} and the benchmark of
\prog{code/lower.py}. Lemma~\ref{lem:localtilt}: proved; computer-assisted, by
\prog{reserve/code/check_threshold.py} and \prog{reserve/code/replay_threshold.py}. Theorems~\ref{thm:reserve},
\ref{thm:inverse} and~\ref{thm:bundlefloor}, Corollaries~\ref{cor:strict} to~\ref{cor:bandform} and the second assertion of Lemma~\ref{lem:discountlow}:
proved; computer-assisted through Lemma~\ref{lem:exclusions}. Theorem~\ref{thm:common} and Corollary~\ref{cor:wide}:
proved; computer-assisted through Lemmas~\ref{lem:exclusions} and~\ref{lem:localtilt}. Followed in outline
only, not re-derived in full: the restoration and measurable selection of Section~\ref{sec:Ebasic}, the mixture
step (accepted as standard), the smoothing step in the proof of Lemma~\ref{lem:jump}, the numerical steps of
Lemma~\ref{lem:exclusions}, the contents of the witness files, the full algebra of the replay programs and
their index convention, and the proof of the benchmark of Appendix~\ref{app:lower}.
\end{itemize}

\textbf{What remains open:} There is no finite stopping rule for the allocation at an arbitrary report in
the unregularized auction; the finite stopping rule covers revenue and the regularized allocation in mean
square only. No finite decision algorithm is proved for the equality case $\Delta_{n,m}=0$ of the test of
Theorem~\ref{thm:gap}; the test is a one-sided search that terminates only when a strict gap exists. The
terminating mean-square search of Proposition~\ref{prop:symdiam} for the unregularized rule assumes that the
optimum is unique within the symmetric class; this hypothesis is not established in general. We do
not know whether a deterministic auction attains the optimal revenue in the continuous two-bidder, two-good
problem; a bidder-symmetric optimizer there must use lotteries (Theorem 67 of Atashbar, 2026a, through computer-assisted steps), but an asymmetric
deterministic optimum is neither proved nor excluded, and neither averaging over permutations nor the finite
examples of Appendix~\ref{app:lottery} answer it. The two supplementary notes named in
Appendix~\ref{app:source} derive necessary price restrictions for such an optimum under stated premises and leave the question open. The same holds for Appendix~\ref{app:reserve} and its three supplementary notes: their necessary conditions do not decide whether a deterministic auction attains the optimum.

\textbf{Limits:} The results cover any finite numbers of bidders with additive values and of goods, with
values independent and uniform on $[0,1]$, dominant-strategy incentive compatibility and participation
against every report of the others, with only the seller's lottery averaged. Universal truthfulness after
disclosing a random seed is a different constraint and is not treated. The cost bound of the algorithm is
deliberately conservative and is not a polynomial-time claim in the numbers of goods and bidders. No finite
precision assertion about an individual tie follows from the norm convergence. The numerical interval, the
bounds of Table~\ref{tab:bench} and the finite-grid examples rest on exact computations with the accompanying
certificates. The upper column of Table~\ref{tab:bench} uses only the radial relaxation. The obstruction of
Propositions~\ref{prop:parity} and~\ref{prop:threebythree} to~\ref{prop:eight} concern finite grids
$\{1/b,\dots,1\}$ and do not settle the gap at continuous uniform values; the first grid requiring lotteries
does not imply that all finer grids require them. Theorem~\ref{thm:tilt} and Corollaries~\ref{cor:cubic}
and~\ref{cor:intensity} are for two goods; the finite enumeration behind Theorem~\ref{thm:tilt} is
exponential, and no claim is made that it resolves a gap of the size of the numerical examples at practical
cost. Proposition~\ref{prop:noquant} concerns a single representative map and does not preclude other
deterministic approximations. The robustness check of Appendix~\ref{app:lottery} gives one constructed
density, not every smooth density. The conditional revenue ceilings of Appendix~\ref{app:reserve} and its threshold computation bound only auctions subject to the stated restrictions; they do not bound every deterministic auction.

\textbf{Programs and saved outputs:} The repository root holds \prog{code/} (the programs),
\prog{certificates/} (the certificates and expected outputs), \prog{audit/} (the comparison with the source
repository) and \prog{verify.sh}, which runs all checks and compares each output with the stored one;
\prog{paper/} holds this text. The checks need a POSIX shell and \prog{diff}. The quick checks
(\texttt{sh verify.sh quick}) use Python~3.11 or later and its standard library and take about a quarter of an
hour on one thread, of which \prog{code/check_grids.py} takes about five minutes; the full
run adds the threshold program (C++17 with OpenMP and zlib), whose two runs took 23 and 79 seconds on eight
threads. \prog{code/scores.py} computes graph walks,
cycle means, projected scores, certified stopping and box averages (Section~\ref{sec:alg});
\prog{code/lift.py} evaluates truthful finite-stage allocations and payments (Section~\ref{sec:transfer});
\prog{code/center_test.py} checks an asymmetric center (Proposition~\ref{prop:allface});
\prog{code/deterministic.py} makes the exhaustive integer upper tests and the penalized vertex enumeration
for tiny grids (Section~\ref{sec:random}); \prog{code/lower.py} gives the two lower bounds
$0.87697786058277$ and $0.87697798291547$ of Appendix~\ref{app:lower}; \prog{code/upper.cpp}, with the array
\prog{certificates/stream.z}, gives the upper bound $0.87791789145341$ of Appendix~\ref{app:upper} (and the
earlier fraction at $K=64$); \prog{code/benchmarks.py} gives the bounds of Table~\ref{tab:bench};
\prog{code/check_grids.py} gives the grid values of Appendix~\ref{app:lottery}; and \prog{code/parity.py}
gives the contradiction in the proof of Proposition~\ref{prop:parity}. Ten programs are new in version~1.1:
\prog{code/stability.py} computes the paired diameter test, its symmetric version and the distance from the
allocation lattice (Section~\ref{sec:accuracy}); \prog{code/tilted.py} computes strict price cycles,
deterministic value bounds and the all-report lift for two goods (Theorem~\ref{thm:tilt});
\prog{code/idle.py} gives the proof of Proposition~\ref{prop:threebythree}; \prog{code/two_goods.py} makes
the menu eliminations of Proposition~\ref{prop:twogoods}; \prog{code/eight.py} and \prog{code/menu8.py},
with \prog{certificates/menu8.txt}, give Proposition~\ref{prop:eight}; \prog{code/check_unequal.py} and
\prog{code/frontier.py}, with \prog{certificates/frontier.json.gz}, give the minimum lottery frequency on three
unequally spaced values; and \prog{code/check_upper.py} and \prog{code/check_wide.py}, with
\prog{certificates/stream.z}, give the field bound and the savings of the supplementary note
\prog{supplements/singleton_floor.tex}. The grid certificates \prog{certificates/grid_2_2_4.json.gz} to
\prog{certificates/grid_2_2_7.json.gz} of version~1.0 were replaced by integral witnesses with the same values.
\prog{verify.sh} compares nine outputs with the stored ones. Their saved outputs are in \prog{certificates/}. The programs of Appendix~\ref{app:reserve} are in the folder \prog{reserve/}: \prog{reserve/code/check_threshold.py} and \prog{reserve/code/replay_threshold.py} give the threshold check of Lemma~\ref{lem:localtilt}; \prog{reserve/code/check_reserve.py}, \prog{reserve/code/check_large.py}, \prog{reserve/code/replay_reserve.py} and \prog{reserve/code/replay_large.py} give the bounds of Lemma~\ref{lem:exclusions} and the table of Appendix~\ref{app:reserve}; their certificates are in \prog{reserve/certificates/}, and \prog{reserve/search/} holds the optional search programs. \texttt{sh reserve/verify.sh} runs eight checks, including \prog{code/lower.py} and \prog{code/check_upper.py}, and compares each output with the stored one. They use Python~3.11 or later and its standard library only; each check takes between about half a minute and five minutes.

\textbf{Earlier work:} The one-good result of Section~\ref{sec:bench} is the uniform auction of Myerson
(1981), and the one-buyer, two-good menu verifies the calibration in Annex~E.2 of Atashbar (2026a). The
straight-jacket prices of Giannakopoulos and Koutsoupias (2018) give $\Delta_{1,m}=0$ in their range. The
array argument of Section~\ref{sec:random} uses the theorem of Aldous and Hoover in the form of Corollary~7.23
of Kallenberg (2005), its symmetric version in Section~\ref{sec:accuracy} uses Theorem~7.22 of Kallenberg
(2005), the variance cost of Theorem~5 of Atashbar (2026a) is bounded after Corollary~\ref{cor:intensity},
and the iteration of Section~\ref{sec:alg} is related to the conditional-gradient
method of Frank and Wolfe (1956). This text builds on Atashbar (2026a). Sections~\ref{sec:incentives}
to~\ref{sec:recover} rederive and extend in dimension the normalization, outcome-wise implementation, shared
offsets, smoothing and exceptional-slice repair of its Annex~A; its entry-fee argument of Annex~E.2 extends
to all dimensions; Appendix~\ref{app:lower} reoptimizes the reciprocal price change of its Section~B.2.1
and combines it with both variations of its Section~E.6; and Appendix~\ref{app:upper} uses its integer array with a finer offset mesh and smaller outward
rounding. Appendix~\ref{app:source} gives the full comparison. The general Hessian identity, the score iteration with its gap bound, and the array proof
are presented with proofs rather than priority claims.

\textbf{Changes from version 1.0:} Version~1.1 adds a joint restriction on all optimal menus with a common
coupling, the scaling of randomization costs when inactive bidders are added, the selection of an optimal
deterministic auction and of a least-frequently randomized optimum, the deterministic value with two goods and
any number of bidders with cubic bounds on the frequency and extent of randomization, a limit of the rounding
method for three or more goods, a new Section~\ref{sec:accuracy} on the recovery of allocations and payments,
and, in Appendix~\ref{app:lottery}, the first equally spaced grids requiring lotteries and the exact minimum
lottery frequency on three unequally spaced values. No statement of version~1.0 changed, except that
Proposition~\ref{prop:excl} now states that the common region equals the cube $[0,a]^m$, with the reverse
inclusion added to its proof, and that Appendix~\ref{app:source} now refers to Section~\ref{sec:bench} for the
calibration and to the two supplementary notes. The statement numbers of version~1.0 are kept, new statements
take the next free numbers, and the benchmarks and this section are now Sections~\ref{sec:bench}
and~\ref{sec:how}.

\textbf{Changes from version 1.1:} Version~1.2 adds Appendix~\ref{app:reserve}, with
Theorems~\ref{thm:reserve} to~\ref{thm:common}, Lemmas~\ref{lem:prices} to~\ref{lem:localtilt},
Corollaries~\ref{cor:strict} to~\ref{cor:wide} and equations (E.1) to (E.6), and three supplementary notes,
\prog{supplements/premium_onset.tex}, \prog{supplements/mixed_ranks.tex} and \prog{supplements/first_jump.tex},
together with the programs and certificates in \prog{reserve/}. No statement of version~1.0 or~1.1 changed or was
renumbered. Otherwise the abstract was shortened and gained one sentence on Appendix~\ref{app:reserve}; the
introduction gained one sentence in the paragraph that lists the results and one in the reading guide; and in
this section the account of the checks and corrections, the status list, the open question, the limits and the
list of programs were extended; the command \texttt{sh verify.sh quick}, printed without its spaces in version~1.1, is now printed with them.

}

\clearpage
\subsection{Distributional scope of all 44 earlier statements}\label{sec:ledger}
The comparison class has additive bidders, independent across bidders,
each with a positive continuous density on its own compact box. Rows
T1, T2, P1 and L1--L4 also hold for a joint density positive almost
everywhere and for unit demand, by Theorems~\ref{thm:box}
and~\ref{thm:boxdual}. The
letters T, P, L and C denote theorem, proposition, lemma and corollary.
\textbf{S} means the statement holds as written on its stated domain.
\textbf{M} means that the displayed change of formula, constants or
hypotheses is needed for the extension proved here. \textbf{U} marks a
uniform-only result in this manuscript, including results specific to
an equally weighted finite grid. The table identifies where the proof
uses that law. This classification makes no impossibility claim about
other proofs. In particular C3 and C4 retain explicit mesh bounds for
continuous densities, with cubic rates proved here under a Lipschitz bound.
The symbols in each row are local to the cited result.

The table covers the statements of versions~1.0 to~1.2. Theorem~\ref{thm:detopt} and all of
Appendix~\ref{app:detopt}, added in version~1.4, are for independent unit uniforms only. Of the
statements added in version~1.5, Theorem~\ref{G:region}, Lemmas~\ref{G:insert} to~\ref{G:weak} and item 3 of Theorem~\ref{thm:exact} are for independent unit
uniforms only.

\begingroup\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{longtable}{@{}p{0.08\linewidth}p{0.08\linewidth}p{0.785\linewidth}@{}}
\toprule
Result & Scope & Formula or use of the uniform law\\
\midrule
\endhead
\bottomrule
\endfoot
T1 & M & Use Theorem~\ref{thm:box}. Base correction $\lambda(s-t)/\pi_{(s,z)}$, weighted norm, budget $(2mK+m)/\kappa$, revenue width $\delta+E_g+2\Xi+\tau m/2$. Only symmetries preserving primitives are guaranteed.\\[3pt]
T2 & M & Keep (7)--(8) on physical boxes with the true measure and rival marginal. The additive optimizer formula is unchanged. For unit demand use Theorem~\ref{thm:boxdual} and matching.\\[3pt]
T3 & M & Section~\ref{sec:gexcl} gives deletion on inactive boxes. Replace $p^{n-k}$ by $\prod_{i\notin S}\varpi_i$ in (10). The initial segment needs positive masses along the chain.\\[3pt]
T4 & M & Proposition~\ref{prop:garrays} adds $m\xi_b+(2mK+\lambda)v_b$ to the weighted relaxed upper tests. Use $\lambda=0$ for deterministic revenue and the new lower certificate in (11). Equality (12) survives.\\[3pt]
T5 & M & Proposition~\ref{prop:gentilt} gives the interval $[T_h-2K(1-s)-J_h,T_h+2K(1-s)]$. The original telescoping sum and interior uniformity give the sharper $13n/(2b)$.\\[3pt]
T6 & M & Add $2km\xi_b+(2m+4kmK)v_b$ to the weighted relaxed pair maximum, use $k(V_0-L_k)\to0$ and replace (14) by the lower-corner estimate of Proposition~\ref{prop:gdiam}.\\[3pt]
T7 & U & The reserve uses the uniform field exclusions of L8, the jump comparison L9 and the uniform price derivatives of L10--L11.\\[3pt]
T8 & U & The inverse schedule uses the uniform crossing comparison L12, L8 and the lower bound $P_B\ge1/3$.\\[3pt]
T9 & U & The bundle line cuts off uniform area $1/3$. The lottery gain uses $3p-2$.\\[3pt]
T10 & U & The pure prices and transfer costs use uniform areas and the fourth numerical certificate through L14.\\[3pt]
P1 & M & Proposition~\ref{prop:boxface} uses $P_\tau(S+\tau\chi)$, $L^2(g)$ and the stopping numerator $4(mK+m)C_s$.\\[3pt]
P2 & M & Proposition~\ref{prop:gexcl} gives $p_i=1-\sum_j c_j/A$, normalized box $[0,p_i]^m$ and price bound $a\cdot q+Q_{p_i}(w\odot q)$. The mass may vanish.\\[3pt]
P3 & U & The separate discrete three-point distribution gives the integer objective lattice with denominator 2187.\\[3pt]
P4 & M & Replace (9) by the density comparison of Proposition~\ref{prop:gexcl}, with auxiliary face weights $c_j/A$ and corner weight $p_i$.\\[3pt]
P5 & M & Use the nested objectives with true cell weights, weighted distances and slack $2m\xi_b$ in Proposition~\ref{prop:garrays}. Divide the recovered integrals by cell masses.\\[3pt]
P6 & S & The obstruction is geometric on the stated physical domain. Equivalent densities preserve its null sets. Unequal coordinate dilations would change the physical contrasts.\\[3pt]
P7 & M & For a supplied symmetry group add $(2m+4kmK)p_b$ to the T6 correction and use slack $2m(\xi_b+Hh)$ as in Proposition~\ref{prop:gdiam}.\\[3pt]
P8 & U & The fixed equal three-point masses give the objective lattice in units of $1/59049$.\\[3pt]
P9 & U & The integral assignments and eliminations of zero net revenue use equally weighted finite priors. The first grid may depend on the masses.\\[3pt]
P10 & U & The eight-point gap uses equal profile weights in the exact dual and branching witnesses.\\[3pt]
L1 & M & Lemma~\ref{lem:boxrestore} normalizes at $a_i$ with $0\le u_i\le(t_i-a_i)\cdot x_i$. The two measures have the same null sets.\\[3pt]
L2 & M & Lemma~\ref{lem:boxrepair} uses $y/r_*$ and mean-cycle slack $\kappa=h^2w_* /(2r_*)$.\\[3pt]
L3 & M & Lemma~\ref{lem:boxstop} uses $J_s=K+W(N+B_w)/\min\pi$ and $C_s=4dJ_s^2/\tau$ in the round bound.\\[3pt]
L4 & M & Lemma~\ref{lem:boxtransfer} replaces the uniform loss by $E_g$ with $T=\min(1,dJL)$, $e=m(W/w_*)h/L$. Add $\Xi$ for each change of input.\\[3pt]
L5 & U & The singleton derivative $(2-3P)(C-P)$, bound $P_B\ge1/3$ and cubic diagonal integral use flat densities.\\[3pt]
L6 & U & The localized tent has positive derivative above $2/3$ by the uniform right edge minus three times area.\\[3pt]
L7 & U & The premium regions, two-branch height perturbation and common zero-set area $1/3$ use uniform mass.\\[3pt]
L8 & U & The cell masses and continuous score integrals of the three numerical exclusions use uniformity.\\[3pt]
L9 & U & The endpoint smoothing cost, squared-threshold identity and cubic atom bound use flat densities.\\[3pt]
L10 & U & The coefficients $3P-2$ use uniform singleton widths. Relabeling uses symmetry.\\[3pt]
L11 & U & Paired perturbations compare affine section widths under the uniform edge identity and symmetric relabelings.\\[3pt]
L12 & U & The reverse payment rate $(3v-2)(C-v)$ and crossing-width integral use uniform measure.\\[3pt]
L13 & U & The fee and fractional-offer derivatives count uniform vertical areas and upper edge lengths.\\[3pt]
L14 & U & The localized tilt and fourth integer witness use flat own densities and independent equal cell masses.\\[3pt]
C1 & M & Use a uniform auxiliary interior coupled to upper faces with weights $c_j/A$ and corner mass $p_i$, as in Proposition~\ref{prop:gexcl}.\\[3pt]
C2 & M & Section~\ref{sec:gexcl} replaces the binomial multiplier by a sum over $k$-subsets with weights $\prod_{i\notin K}\varpi_i/\binom{n-r}{k-r}$.\\[3pt]
C3 & M & Proposition~\ref{prop:gentilt} gives $\gamma\le\Gamma_h+2Kn\rho/(lh^2)$. For Lipschitz densities $\rho\ge l\gamma^3/(16KnC^2)$.\\[3pt]
C4 & M & The same proposition gives $\gamma\le\Gamma_h+K(1+376/(lh^2))\nu$ and, for Lipschitz densities, $\nu\ge\gamma^3/[8K(1+376/l)C^2]$ for positive gaps.\\[3pt]
C5 & M & Use $g=|G|$, the corrected P7 maximum and the $a_j$ after Proposition~\ref{prop:gdiam}. A trivial group is admissible.\\[3pt]
C6 & U & The separate-menu limit $B\to1/2$, height perturbation and small-premium certificate at $s=0$ require uniformity.\\[3pt]
C7 & U & The two-sided comparison uses T8 and L12 at the common uniform threshold.\\[3pt]
C8 & U & Uses T7--T8 and premium derivatives from uniform cell areas.\\[3pt]
C9 & U & The singleton cut derivative $3p-2+3(y-B)_+$ comes from the uniform edge formula.\\[3pt]
C10 & U & Uses the threshold inverse from T8 and the separation at the specific uniform bundle floor from T10.\\[3pt]
\end{longtable}
\endgroup

{\sloppy}
\end{document}